\documentclass[11pt,a4paper]{article}
\usepackage[left=27mm,right=27mm,top=22mm,bottom=25mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newpxtext,newpxmath}
\usepackage[nopatch=footnote]{microtype}
\usepackage{booktabs,enumitem,tikz,needspace,array}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{arrowblue}{HTML}{174CA0}
\usepackage[colorlinks,allcolors=.,citecolor=arrowblue]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Functional Encryption for all Circuits and More from Learning with Errors},
  pdfauthor={Jeffrey Champion, Valerio Cini, Giulio Malavolta},
  pdfsubject={Short-input indistinguishability obfuscation and three applications},
  pdfdisplaydoctitle=true,
  bookmarksopen=true
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\negl}{\operatorname{negl}}
\newcommand{\bits}{\{0,1\}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Ob}{\mathsf{Obf}}
\newcommand{\Ev}{\mathsf{Eval}}
\newcommand{\sio}{\mathsf{siO}}
\newcommand{\Sim}{\mathsf{Sim}}
\newcommand{\Gar}{\mathsf{Garble}}
\newcommand{\cat}{\mathbin\Vert}
\newcommand{\Send}{\mathsf{Send}}
\newcommand{\Read}{\mathsf{Read}}
\newcommand{\Setup}{\mathsf{Setup}}
\newcommand{\Encrypt}{\mathsf{Enc}}
\newcommand{\Decrypt}{\mathsf{Dec}}
\newcommand{\KeyGen}{\mathsf{KeyGen}}
\newcommand{\pub}{\mathsf{pk}}
\newcommand{\master}{\mathsf{msk}}
\newcommand{\keyF}{\mathsf{sk}}
\newcommand{\ctFE}{\mathsf{ct}}
\newcommand{\FEadv}{{\operatorname{Adv}_{\rm FE}}}

\newcommand{\head}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\papertitle}[2]{\href{#1}{\textcolor{arrowblue}{#2}}}
\newcommand{\Desc}{\mathsf{Desc}}
\setlist[enumerate]{leftmargin=2em,itemsep=3pt,topsep=5pt,parsep=0pt}
\numberwithin{equation}{section}
\hypersetup{bookmarksdepth=3,bookmarksnumbered=true,bookmarksopenlevel=1}
\bookmarksetup{open,openlevel=1}
\tikzset{box/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,font=\small,fill=white},arr/.style={-{Stealth[length=2mm]},semithick},note/.style={font=\footnotesize,align=center}}
\setlist[itemize]{leftmargin=1.7em,itemsep=4pt,topsep=5pt,parsep=0pt}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt}

\begin{center}
  {\LARGE Functional Encryption for all Circuits and More\\[2pt]from Learning with Errors\par}
  \bigskip
  {\large Jeffrey Champion \qquad Valerio Cini \qquad Giulio Malavolta\par}
  \smallskip
  {\itshape Bocconi University\par}
\end{center}

\pdfbookmark[1]{Abstract}{abstract}
\begin{abstract}
\setlength{\parskip}{5pt}
\noindent
We construct the following primitives in the plain model from the
subexponential hardness of decisional Learning with Errors (LWE).
\begin{itemize}[label=\textbullet,leftmargin=1.5em,itemsep=5pt,topsep=3pt,parsep=0pt]
\item \emph{Functional encryption.}
Our public-key scheme supports all polynomial-size Boolean circuits
and is adaptively secure against any polynomial number of colluding
key holders. Setup takes only the security parameter $\lambda$ and
the message length $n$. Public-key size, ciphertext length and
encryption time are polynomial in $\lambda$ and $n$, independently of
the size, depth and output length of the circuits.

\item \emph{Fully homomorphic encryption.}
A single key supports circuits of every polynomial depth, without
an a priori depth bound or a circular security assumption.

\item \emph{Multiparty non-interactive key exchange.}
Each user publishes $\lambda^{o(1)}$ bits once, without common setup
or an advance bound on group size. Any polynomial-size group of
honest users can derive a common $\lambda$-bit key. We prove selective
security even if the adversary corrupts all users outside the target
group and requests keys for other groups containing malicious public
keys.
\end{itemize}

\noindent
Our main technical result is an indistinguishability obfuscator for
polynomial-size circuits on polylogarithmically many input bits.
For a public circuit topology of size $g$, the obfuscated program has
size $g\,\lambda^{o(1)}$.

\noindent
All three constructions use the same LWE assumption.
In dimension $d$, we use a modulus $q=\poly(d)$, a uniform secret and discrete
Gaussian errors of parameter $d$. Fix any exponent $0<\rho<1$.
We assume that nonuniform classical circuits of size $2^{d^\rho}$
have distinguishing advantage at most $2^{-d^\rho}$.
\end{abstract}

\vspace{1em}
\begin{quote}
  \small
  \setlength{\fboxsep}{9pt}
  \colorbox{black!6}{%
    \begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}
      \textbf{AI Use.}\enspace AI discovered all of this paper's original results and proofs.
    \end{minipage}%
  }
\end{quote}

\clearpage
\pdfbookmark[1]{Contents}{manuscriptcontents}
\section*{Contents}
\begingroup
\newcommand{\entryline}[2]{%
  \par\noindent\hyperref[#1]{\makebox[2em][l]{\ref*{#1}}#2\leaders\hbox to .55em{\hss.\hss}\hfill\enspace\pageref*{#1}}\par}
\newcommand{\entrymain}[2]{\par\addvspace{5pt}{\bfseries\entryline{#1}{#2}}}
\newcommand{\entrysub}[2]{\noindent\hspace*{2em}\hyperref[#1]{#2\leaders\hbox to .55em{\hss.\hss}\hfill\enspace\pageref*{#1}}\par}
\setlength{\parskip}{0pt}\fontsize{10.5}{13.5}\selectfont
\entrymain{sec:intro}{Introduction}
\entrysub{sec:results}{Our results}
\entrysub{sec:overview}{Technical overview}
\entrysub{sec:related}{Related work}
\entrymain{sec:prelim}{Preliminaries}
\entrysub{sec:assumption}{Security levels and Learning with Errors}
\entrysub{sec:gen}{Two generators from the same LWE distribution}
\entrysub{sec:joint}{Binary trees and joint replacement}
\entrysub{sec:rows}{Garbling with one selected input}
\entrymain{sec:lwe}{Indistinguishability obfuscation for small inputs}
\entrysub{sec:interface}{The finite obfuscation result}
\entrysub{sec:list}{A long list with a common binary secret}
\entrysub{sec:table}{Modular pads and hints from the list}
\entrysub{sec:params}{Parameters for small programs}
\entrysub{sec:extend}{Circuits of polynomial size}
\entrymain{sec:fe}{Functional encryption for all circuits}
\entrysub{sec:model}{Security and compactness}
\entrysub{sec:construction}{The encryption and key algorithms}
\entrysub{sec:isolate}{Isolating a single tag}
\entrysub{sec:adaptive}{Unrestricted key queries and adaptive messages}
\entrysub{sec:sizes}{Parameters and proof of Theorem~\ref*{thm:main}}
\entrymain{sec:fhe}{Fully homomorphic encryption}
\entrysub{fhe:params}{Parameters and key material}
\entrysub{fhe:refresh}{Evaluating a gate under the next key}
\entrysub{fhe:scheme}{The encryption scheme}
\entrysub{fhe:security}{Security}
\entrymain{sec:nike}{Multiparty non-interactive key exchange}
\entrysub{nike:model}{Model and result}
\entrysub{nike:hashes}{Parameters and two hash functions}
\entrysub{nike:scheme}{Publication and derivation}
\entrysub{nike:proof}{Security}
\smallskip
\noindent\textbf{\hyperref[sec:references]{References\hfill\pageref*{sec:references}}}\par
\medskip
\noindent\textbf{\hyperref[guide:proofs]{Appendices on the finite obfuscation construction\hfill\pageref*{guide:proofs}}}\par
\entrysub{part:tools}{Finite bounds and compression}
\entrysub{part:scheme}{From compression to circuit obfuscation}
\entrysub{part:function}{Labels, modular lookups and pads}
\entrysub{part:generator}{The quadratic generator}
\entrysub{part:shift}{Construction and security of the noise}
\entrysub{part:assembly}{The two scales and the modular lookup reduction}
\entrysub{app:modular}{A modular lookup with one pointer per bit}
\entrysub{app:scheme}{From modular pads to finite obfuscation}
\entrysub{v:smaller}{Smaller levels for short inputs and selective messages}
\endgroup
\newpage
\section{Introduction}\label{sec:intro}

Can a single public key support encryption for circuits whose size
and depth are unknown when the key is generated? In functional
encryption (FE), the holder of a key for a circuit $F$ can recover
$F(x)$ from an encryption of $x$. If we issue keys for $F_1,\ldots,F_Q$,
we want any two messages $x_0,x_1$ to remain indistinguishable as long as
\[
             F_j(x_0)=F_j(x_1)\qquad\text{for every }j\in[Q].
\]
The goal is to support arbitrary polynomial-size circuits and any
polynomial number of keys, while keeping encryption independent of
the circuits and of the number of keys.

An obstacle arises even in the simple case of two keys. A garbling
of $F_1$ allows the evaluator to compute $F_1(x)$ given one input
label for each bit of $x$. A garbling of $F_2$ needs a different
set of labels. The encryptor knows neither circuit, and the second
key may be issued long after the ciphertext was created. How can
one short ciphertext supply the labels for both computations?

Our solution gives the ciphertext one seed per input bit. Each key
uses the same seed to obtain a different label. To make this work
for arbitrarily many encryptions, a functional key must describe
many garblings, and the public key must supply matching seeds.
A short tag selects which garbling to use. Following the approach
of Lin and Tessaro~\cite{LT17}, we use indistinguishability
obfuscation (iO) for programs on polylogarithmically many input bits.
The message and the description of $F$ can both be much longer.

This restriction on the input length still permits two other
applications. A short index can specify a level in a chain long
enough to evaluate any polynomial-depth circuit homomorphically.
It can also describe a single step in a computation by a group of
users, even if the group itself is too large to fit in the
obfuscated program's input. Both applications use
Proposition~\ref{prop:small} directly.

\subsection{Our results}\label{sec:results}

We give three constructions in the plain model. Our only computational
assumption is decisional LWE with a quantitative subexponential guarantee
(Assumption~\ref{ass:lwe}). For each fixed $0<\rho<1$,
we assume advantage at most $2^{-B}$ against tests of size $2^B$
for $B=\lfloor d^\rho\rfloor$ at LWE dimension $d$.
The same $\rho$ suffices for all three results.
The security conclusions are against nonuniform classical
polynomial-size adversaries. A bound on the number of queries or
users can enter a reduction without entering key generation.

\begin{theorem}[Functional encryption, informal]\label{intro:fe}
There is adaptively secure public-key FE for all polynomial-size
Boolean circuits. For $n$-bit messages, setup, public-key size,
encryption and ciphertext length are bounded by fixed polynomials
in $\lambda$ and $n$. The same public key supports any polynomial
number of encryptions and functional keys.
\end{theorem}

The adversary can request keys before and after choosing its two
challenge messages. The keys can reveal the circuits. Security
requires equality of the complete outputs, including for keys issued
before the challenge. With selective message choice, encryption
circuit size and ciphertext length can be made linear in $n$ up to
a factor polynomial in $\lambda$.

\begin{theorem}[Fully homomorphic encryption, informal]\label{intro:fhe}
There is an IND-CPA secure, compact public-key fully homomorphic
encryption (FHE) scheme. Its key generator takes only $1^\lambda$.
One key supports every polynomial depth, with ciphertext length
and decryption cost per output bit independent of the evaluated circuit.
\end{theorem}

The evaluation key describes a chain of transitions between keys.
All transitions go forward. The construction supports a finite
number of levels that grows faster than every polynomial in $\lambda$.
For any polynomial size bound, except with negligible probability
over key generation, evaluation is correct for all circuits within
the bound and for all inputs and encryption coins simultaneously.

\begin{theorem}[Multiparty key exchange, informal]\label{intro:nike}
There is a selectively secure multiparty non-interactive key exchange
(NIKE) scheme without setup. Users publish independently, once each.
Any polynomial-size group of honest users can derive a common
$\lambda$-bit key from these publications and their own secrets.
Each publication has length $\lambda^{o(1)}$.
\end{theorem}

The target group is fixed before publication. The adversary can
corrupt arbitrary users outside that group and register malicious
public keys. It can ask for the key computed by a designated honest
member of any other group. The designated member matters because
malicious publications may lead different members to different
outputs. We require agreement for every honest group.

\begin{table}[htbp]
\centering
\caption{Parameters for any fixed $0<\rho<1$. Write
$L=\lceil\log(\lambda+2)\rceil$. The table gives sufficient choices
of input length, with rounding as in the corresponding proofs.}\label{tab:bounds}
\smallskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcl@{}}
\toprule
Construction & Input to the obfuscator & Length bound & Proof\\
\midrule
FE & Encryption coins or tag & $L^{u+o(1)},\ u>1/\rho$ & Theorem~\ref{thm:main}\\
FHE & Level number & $L^\tau,\ \tau>1$ & Theorem~\ref{thm:fhe}\\
NIKE & State or row with a path & $L^{v+o(1)},\ v>1/\rho^2$ & Theorem~\ref{thm:nike}\\
\bottomrule
\end{tabular*}
\end{table}

\head{How the assumption enters}
Proposition~\ref{prop:small} gives a small-program obfuscator at level
$T$ with cost $2^{T^{o(1)}}$. Hence any fixed power of $\log\lambda$
strictly above one can serve as $T$. FHE can choose its level index
directly. The FE tag must hold the output of a public generator
secure against polynomial-size observers. NIKE must additionally
pay for a guess of the group digest. These requirements affect the
lengths in Table~\ref{tab:bounds}. For adaptive FE we also use a
separate dimension polynomial in $\lambda+n$ to pay for guessing
two $n$-bit messages. The degree of that polynomial depends on $\rho$.
The adaptive proof uses a fixed positive exponent. For selective
messages and short-input iO, Section~\ref{v:smaller} also gives
exponents tending to zero.

\subsection{Technical overview}\label{sec:overview}

\subsubsection{From noisy linear forms to short-input iO}\label{overview:io}

Publishing a truth table gives perfect obfuscation on
$O(\log\lambda)$ input bits. For our applications this domain
is too small. In FE, for instance, anyone who can find coins
producing the challenge tag can recover both labels at each
message position. With only logarithmically many coins an adversary
can try them all.
At the same time, our security proof will make a separate comparison
for every input to the program. How can we afford to sum the losses
over a domain that is too large to enumerate?

Fix $0<\rho<1$ and write $L=\lceil\log(\lambda+2)\rceil$.
The key is to separate the security level $T$ of the obfuscator
from the cost of running it. For programs with at most $T$ input bits and
size $\poly(T)$,
Proposition~\ref{prop:small} gives distinguishing advantage at most
$2^{-T}$ against tests of size $2^T$, at cost $2^{T^{o(1)}}$.
To see the effect, take any superlogarithmic input bound $b$ with
$b\le L^{O(1)}$ and put $T=4b$. Then
\[
   2^b\cdot 2^{-T}=2^{-3b}
   \qquad\text{and}\qquad
   2^{T^{o(1)}}=2^{L^{o(1)}}=\lambda^{o(1)}.
\]
Even after summing over all the inputs, the advantage is negligible.

We first describe how the compression and path-hiding arguments
of~\cite{note18,note33} turn a saving over the truth table into iO.
We then explain how to obtain this saving from noisy linear forms
for every fixed $\rho$.

\head{Compressing one bit of a garbling}
Write an address as a row $w$ and a column $i$, fixing any remaining
address bits for now. At each address we want a randomized encoding
of the value of the circuit at that address. We use an encoding in
which one output bit is a function of five bits,
\[
                 \gamma(b_1,\ldots,b_5)=b_1b_2b_3+b_4+b_5
                 \quad\text{over }\mathbb F_2 .
\]
Each argument is the sum of a row bit, a column bit and a coin
generated for that column from a short row seed. A description of
these functions is called a \emph{cell program}. Listing all row
and column data can be cheap, but publishing the data would expose
the particular computation used to obtain the table.

Consider computing such a table by a sequence of quadratic steps
$t_j=v_j+q_j(t_1,\ldots,t_{j-1})$. Everything here is a table, and
we perform each operation entry by entry. Guess every intermediate
table $\mu_j$ and choose random multipliers $\varphi_j$. Encode
the last table by
\[
       \mu_r+\sum_{j=1}^r\varphi_j
       \big(\mu_j+v_j+q_j(\mu_1,\ldots,\mu_{j-1})\big).
\]
At a fixed point all guesses are right with probability $2^{-r}$,
in which case the expression equals $t_r$. Otherwise the first
wrong guess has residual one and the corresponding multiplier makes
the answer uniform. The expression therefore retains a bias toward
the correct value. It also never multiplies two input tables.
The latter fact lets us choose the spaces of guesses and multipliers
so the whole expression lies in a low-dimensional linear space,
even when the exact solution would leave it.

For privacy we add two independent biased noise tables.
They allow the proof to change one representation of a computation
into another with the same output, one entry at a time. Their biases
multiply the existing bias, so repetition still permits decoding.
To compress the result, publish only a list of evaluations in a
public set. At any point whose evaluation functional lies in the span
of the listed ones, the reader can recover the encoded bit by linear
algebra. A public test recognizes these points. Randomly translating
the address and repeating makes each requested address usable with
high probability.

\head{What compression buys}
To compare equivalent circuits, first replace the rule for one row
by its literal table. Equality of the tables justifies the change
under compression. No program now needs the seed for that row.
Replace its expanded coins by truly random coins and invoke the
privacy of the randomized encoding separately at each column. The
two circuits agree at every column, so we can reverse the argument
with the second circuit. Repeating over rows gives an obfuscator
smaller than its truth table.

Think of a longer input as a path in a binary tree. A node program
accepts a branch bit and a short address. Over all addresses its
answers let the evaluator assemble an obfuscated program for the
chosen child. To avoid a size increase at every level, a garbled
computation produces the child obfuscation. Each of its gates is
itself generated from one small garbling and public data.
Compression makes room in the address space for the child description
and the level index. Thus the evaluator can descend to one leaf
without writing out the entire tree.

To hide the choice of circuit, place a threshold in the lexicographic
order on leaves. Below the threshold use the second circuit and
at or above it use the first. Moving the threshold one place changes only
one path. The sibling states on that path agree, and the two leaf
outputs agree by equivalence. The path-hiding argument protects
exactly this change. Summing over the $2^l$ leaves for an $l$-bit
input costs a factor $2^l$ in advantage. The honest algorithms
only process the chosen path.

\head{Two uses of noisy linear forms}
The compression argument needs structured pseudorandom tables. Its
public data describe spaces of functions, and the proof must hide
many related entries at once. Our starting distribution is a long
list of pairs
\[
                (c_j,t_j),\qquad t_j=c_j k+\xi_j\bmod q
\]
with a single binary column $k\in\bits^K$ and $|\xi_j|<q/8$.
The LWE assumption gives only polynomially many samples with a
uniform modular secret. To obtain the list we reuse one random
matrix across many independent secrets. Swapping two identically
distributed errors at each position makes the entire dependence
on $k$ go through one column $Ak$. We replace that column
statistically once, before forming any of the rows.
Section~\ref{sec:list} gives the two LWE comparisons on either side
of this step.

First we use the list to generate \emph{pads}. Shift $t_j$ to
$t'_j=t_j+(q/2)\mu_j$ for an independent random bit $\mu_j$.
The shifted list hides all the $\mu_j$, yet the holder of $k$ can
recover them by rounding. Write
$D_q(u)=\operatorname{MSB}((u+q/4)\bmod q)$ for rounding to the
nearer center among $0$ and $q/2$, with ties fixed by the formula.
Each bit of a proposed key $p$ selects one of two residues.
At row $j$ the pad is
\[
 \operatorname{pad}_j(p)=D_q\left(\sum_{i=1}^K S_i(p_i,j)\right),
 \qquad S_i(e,j)=[i=1]\,t'_j-c_{j,i}e\pmod q .
\]
The bound on $\xi_j$ gives $\operatorname{pad}_j(k)=\mu_j$.
The formula also defines the pad at every other key, where the
phase can be arbitrary.

Second, we use the list to hide a bit in a \emph{hint} experiment.
A circuit generates one label per input bit. The observer gets the
circuit and both candidate labels at every position. One of the
two labels is the circuit's output for that position at a hidden
input. The other is uniform. Can one efficient observer predict
the first input bit with an advantage on every instance?

To see how a predictor would distinguish the list, set the first
input bit to an independent coin and put $k$ in the next $K$
positions. Sample both labels of every pair first. For bits $y_0,y_1$
at the same position of a pair the selected bit is
$y_0+(y_1-y_0)x_i$. The reduction can write $x_i$ as a known
constant or a coordinate of $k$. It thus translates the row so
that its phase at the true key is
$\xi_j+(q/2)(y_0+(y_1-y_0)x_i)$. Hardwire only these translated
rows in a circuit that extracts the proposed key from its input
and rounds. At the hidden input it recovers every selected label.
The unused labels remain uniform given that input and circuit.
With uniform rows the observer sees no information about the first
bit, even given every pair of labels.

\head{From one pad sample to a shared table}
We adapt the shared-table argument of~\cite{note75}.
In a pad sample the public tables can depend on the secret key.
Sampling again gives another set of tables. For the noise construction
we need many independent seeds evaluated with the \emph{same} public
data. The reduction in Appendix~\ref{app:scheme} garbles the label
circuit using the pads as masks. It hides the coefficients of the
garbling while retaining its value at a secret point. A distinguisher
for that value gives a predictor for the hidden input bit. Once the
public data have been separated from the seed, a hybrid over the
seeds gives the desired joint distribution.

The garbling evaluates a pad at a key obtained by shifting a wire
label. The proof must therefore control the entire function
$\operatorname{pad}_j(p)$ as both $j$ and $p$ vary. Knowing that
the pad is correct at $p=k$ alone would give no information about
these other evaluations.

\head{Decoding a modular sum}
Split the row address $Y$ into blocks. A referee sees $Y$ and a
short digest $\zeta(p,Y)$, linear in $p$ for each fixed $Y$. Player
$i$ sees $p$ and every block except $Y_i$. We want the pad to be
the XOR of a referee bit and a sum of products of player bits,
with one factor from each player in a product. In the shared table
proof the referee bit can be stored in a small table, and the
omitted block in each factor lets us mask that factor separately.
The digest must be the same for every choice of residue tables.

We first treat the sum \emph{before} rounding. Using bilinear maps
in the digest, we rewrite a binary monomial as a term visible to
the referee or one player, together with terms of lower degree in
one of two sets of variables. To lift a binary identity
$M=\bigoplus_j M_j$ to the integers, write
\[
          M=\sum_j M_j+2\Delta,\qquad
          \Delta=(M-\textstyle\sum_j M_j)/2 .
\]
For $q=2^\ell$ it suffices to handle $\Delta$ at precision
$\ell-1$. The degree may increase again, but the precision has
decreased. Keeping track of which players know the coefficients
through each step gives a decomposition of the sum in $\Z_q$ as
$V_0+\eta$, where the referee knows $V_0$ and $\eta$ is a sum of
player values.

Rounding can mix the referee and player values. The functions $B_j(t)=\binom{t\bmod q}{j}\bmod 2$ for
$0\le j<q$ form a basis for bits on $\Z_q$. Expand $D_q(V_0+\eta)$
in this basis in $\eta$. For a term $\sigma B_j(\eta)$ the referee
knows $\sigma$. A fresh team of players decomposes the modular
sum multiplied by $\sigma$. The addition formula
\[
       B_j(A+B)=\bigoplus_{i=0}^j B_i(A)B_{j-i}(B)
\]
has a useful feature. In each summand one index is at most
$\lfloor j/2\rfloor$. Splitting the sum at that index lets us
separate a function of the two teams' values from terms whose
remaining index in $\eta$ is at most $\lfloor j/2\rfloor$
(see~\eqref{v:eq7}). The first function has no referee coefficient,
so enumerating just those two teams' answers expresses it as a sum
of products of player bits. After $\log q$ rounds only the referee
term remains to be computed. Lemma~\ref{v:main} gives the resulting
identity for arbitrary residue tables.

\head{Choosing the dimension}
The obfuscator uses two scales. A generator at the smaller scale
must have a seed short enough to include in a program at the larger
one. Write $n_1$ for the number of coordinates at the larger scale
and $\omega$ for the overhead in the exponent of the number of rows.
At LWE dimension $d$, the modular decomposition gives
\[
  \log(\omega n_1)=(\log d)^{3/4+o(1)}
  \qquad\text{and hence}\qquad \omega n_1=d^{o(1)}
\]
by~\eqref{v:eq9}. Take a rational $r>1/\rho$ and round $T^r$ up
to a power of four for $d$. Then $B=\lfloor d^\rho\rfloor$ dominates
both $T$ and $\omega n_1$. This pays for the comparisons at both
scales, while the honest cost $2^{O(n_1)}$ is $2^{T^{o(1)}}$.

\head{Larger circuits}
FE needs one more step. Its key program has a short input but
contains a garbling algorithm for an arbitrary polynomial-size
circuit. We garble that entire computation afresh at each short
input, deriving wire randomness from binary trees. A program
producing a single garbled row needs only the trees of its incident
wires. We obfuscate each such program separately. To change one
input in the proof we puncture every tree at that input and
replace its siblings and leaf jointly, using the same replacement
everywhere the tree occurs. This leaves one fresh garbling, whose
privacy allows the change. The number of small programs grows
linearly in the size $g$ of the public topology. For
$g=\poly(\lambda)$ and $L=o(b)$ with $b\le L^{O(1)}$,
Theorem~\ref{thm:sio} gives total cost
$g\lambda^{o(1)}$ and bounds both the distinguishing advantage
and the simultaneous correctness error by $2^{-4b}$.

\subsubsection{Functional encryption}

Suppose the holder of a key for $F$ could turn a ciphertext of $x$
into a fresh garbling of $F$ together with the input labels for $x$.
This would suffice for decryption. Furthermore, the garbling and
these labels can be simulated from $F$ and $F(x)$. The difficulty is
that the sender knows neither $F$ nor how many keys will eventually
be issued. How can one short ciphertext supply the appropriate labels
for \emph{every} such garbling?

\head{Translating a ciphertext into labels}
We start from the token in the iO construction of Garg and
Srinivasan~\cite[Section~2]{GS16}. We call it a tag $t$. At this tag, a pseudorandom function
shared by the public encryption program and the key programs supplies
a bit $\pi_i$ and two seeds $k_{i,0},k_{i,1}$ per message position $i$.
The encryptor gets both choices and keeps just one in the ciphertext,
\[
             (u_i,k_{i,u_i}),\qquad u_i=x_i\oplus\pi_i .
\]
We call $u_i$ the color. It tells a recipient which of two entries
to use. The bit $\pi_i$ hides the correspondence between colors
and message bits.

A key for $F$ consists of a fresh identifier $j$, the circuit $F$
and an obfuscated program. On input $t$ the program generates its
own garbling of $F$ with input labels $\ell^F_{i,0},\ell^F_{i,1}$.
It publishes the garbled table and, for each $i$, the two entries
\[
  D^F_{i,u}=\ell^F_{i,u\oplus\pi_i}\oplus P_{k_{i,u}}(j),
  \qquad u\in\bits ,
\]
where $P$ is a pseudorandom function. The ciphertext gives exactly
the seed needed to remove the pad at $u_i$. A second key uses a
different identifier, so the very same seed supplies a new pad
(Figure~\ref{fig:fe}). The sender's work is independent of the
sizes of both circuits.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  box/.style={draw=black!55,inner sep=5pt,align=center},
  arr/.style={-{Stealth[length=2mm]},draw=arrowblue,semithick}]
\node[box,text width=6.9cm] (root) at (0,0)
 {Ciphertext at tag $t$, position $i$\\Color $u$ and seed $k$};
\node[box,text width=6.3cm] (l) at (-3.72,-1.75)
 {Functional key for $F$, identifier $j$\\
 $D^F_{i,u}\oplus P_k(j)=\ell^F_{i,x_i}$};
\node[box,text width=6.3cm] (r) at (3.72,-1.75)
 {Functional key for $F'$, identifier $j'$\\
 $D^{F'}_{i,u}\oplus P_k(j')=\ell^{F'}_{i,x_i}$};
\draw[arr] (root.south) -- ++(0,-.27) -| (l.north);
\draw[arr] (root.south) -- ++(0,-.27) -| (r.north);
\end{tikzpicture}
\caption{A single seed supplies a different garbled label to each key.
The two key programs compute their masked labels $D$ at the same tag.}
\label{fig:fe}
\end{figure}

\head{Why the public program takes coins}
If anyone could ask the public program for both choices at the
challenge tag, the color would identify the message bit immediately.
Instead the program takes a random tape $\sigma$ and derives
$t=G(\sigma)$, where $G\colon\bits^a\to\bits^{2a}$ is a public
pseudorandom generator. Thus only the tape and the tag enter the
two obfuscations as variable inputs. The encryptor selects the
appropriate entries for $x$ outside the program.

In the proof we sample the challenge tape before setup and compute
the challenge using the shared secret. We can now replace $G(\sigma)$
by a uniform $t_*$ at the cost of one generator comparison.
With probability at least $1-2^{-a}$ no tape maps to $t_*$.
We can therefore puncture the shared function at $t_*$ in the
public program without changing any answer. In each key program
we puncture the functions that supply the seeds and the garbling
coins, and store the actual output at $t_*$ as a constant.
Short-input iO justifies these changes even when the adversary
inspects all the code. We then replace the shared function value
at $t_*$ by one fresh collection of bits and seeds for the entire
interaction. Every key uses this collection for both colors.
We can issue such a key before the challenge messages are known.

\head{Paying for adaptivity}
For a fixed challenge input $x$, the seed for color $1-u_i$ occurs
only through evaluations of $P$ at issued identifiers. Replacing
this function once for each $i$ makes all unused entries uniform
at distinct identifiers. What remains of each garbling can now be
simulated from its authorized output.

To handle adaptive messages, partition acceptance by the ordered
pair announced at the challenge. Within one summand we know $x$
from the outset. Summing over the $2^{2n}$ pairs for $n$-bit
messages multiplies only the cost of replacing $P$ and simulating
the garblings. We can make these errors sufficiently small by
increasing the seed length while keeping the inputs to both
obfuscated programs short.

For a rational $u>1/\rho$ we use a tag dimension of order $L^u$
and a separate dimension of order $(\lambda+n+2)^u$ for the long
seeds. The tag has $L^{u+o(1)}$ bits, so Theorem~\ref{thm:sio}
applies. At the long dimension, the level grows as
$(\lambda+n+2)^{u\rho}$, which absorbs the message loss since
$u\rho>1$. For selective messages the proof needs only one pair.
We can then choose the long dimension independently of $n$.
Section~\ref{sec:fe} gives the reduction.

\subsubsection{Fully homomorphic encryption}

Suppose that two ciphertexts under a secret key $s_0$ encrypt
bits $\mu,\mu'$. How can we evaluate a gate $f$ and, at the same
time, remove the error accumulated in its inputs? Following
Gentry~\cite{Gen09}, we encrypt $s_0$ under a new public key $P_1$.
With the two input ciphertexts fixed, decrypting them and applying
$f$ is a function of $s_0$ alone. Evaluating this function on the
encrypted secret gives a ciphertext of $f(\mu,\mu')$ under $P_1$.
We can use the same encryption of $s_0$ for every gate in the layer.

\head{One link per layer}
Repeat with a new key at each layer. Let $x_{i-1,j}$ be bit $j$ of
$s_{i-1}$. The evaluator needs random access to the function
\[
  i\longmapsto (P_i,X_{i,1},\ldots,X_{i,t}),\qquad
  X_{i,j}=\text{an encryption of }x_{i-1,j}\text{ under }P_i .
\]
As in~\cite{CLTV15,BS23,BDJ25}, we obfuscate a program for this
function. The short index suffices here, as observed in~\cite{LT17}. A single tree supplies the random tapes. Leaf $i$ gives
the new key pair and encryption coins, and leaf $i-1$ gives the
old secret. We store $s_0$ separately for the first link. Thus even
the last link costs just two tree evaluations to generate.

\head{How to evaluate the gate}
A ciphertext on a wire is a vector. To decrypt, take its inner
product with $(s_{i-1},1)$ and round to the nearer of $0$ and $q/2$.
Writing the old secret in binary and rounding the public coefficients
expresses the two decryption decisions as a lookup at
\[
   z=a_0+\sum_{j=1}^t x_{i-1,j}a_j
\]
in a polynomial-size two-dimensional table. Each address stores the
gate value for the two decisions at that address. For bit $j$, the
evaluator uses the matrix ciphertext $X_{i,j}$ to select between
the current table and a copy shifted by $a_j$. After all selections
the entry at $a_0$ encrypts the desired bit. Each selection carries
forward the error of just the selected entry and adds a bounded new
error. The old ciphertexts determine only the offsets $a_j$, so
the output error bound is independent of the layer number.

\head{Why the index can be short}
We replace encryptions of secrets by encryptions of zeros, starting
at the last link. At step $i$, every later link already encrypts zeros.
We can therefore puncture the tree at $i$ and hardwire link $i$
without changing any output of the program. Short-input iO justifies
this rewrite. We can now randomize the missing tape, apply ordinary
encryption security to the hardwired link, and undo the rewrite.

For a $b$-bit index the proof pays for $2^b-1$ such steps.
Take $b=\lceil L^\tau\rceil$ for a rational $\tau>1$. The chain
then covers every polynomial depth. At level $T=4b$ the program
costs $\lambda^{o(1)}$, and the total loss for the chain is
$O(2^b\,2^{-4b})$. At dimension $d=\Theta(T^r)$ with $r>1/\rho$,
a ciphertext stores an index and a vector of $O(d\log d)$ bits.
For any fixed $\varepsilon>0$ we can choose $\tau,r$ so that
$\tau r<1/\rho+\varepsilon$. The resulting ciphertext length per
bit is $O_{\rho,\varepsilon}(L^{1/\rho+\varepsilon})$.

\subsubsection{Non-interactive key exchange}\label{overview:nike}

Consider three users in a fixed order. The first knows a seed $s_1$.
The second must be able to compute $s_2$ using its own secret, while
the first must obtain the same $s_2$ using $s_1$ and the second user's
publication. Once they agree on $s_2$, these two users can be treated
as a single user when processing the third publication. Repeating
this step lets a program with a fixed input length serve groups of
arbitrary polynomial size.

\head{A public state for each prefix}
Let $G_A$ double the length of its seed and let $F_{K_i}$ be a
puncturable pseudorandom function. For a moment suppose everyone
uses the same matrix $A$. At position $i>1$ set
\[
 u_i=(\mathsf{next},t_i,c_{i-1}),\qquad
 (s_i,k_i)=F_{K_i}(u_i),\qquad c_i=G_A(s_i).
\]
Here $t_i$ labels the entire group, including users after $i$.
The first user has a separate input with no predecessor.
A public program computes $c_i$ on input $u_i$. Thus user $i$ can
compute the public prefix up to $c_{i-1}$ and apply its private
$F_{K_i}$. A second program, on input $(t_i,s)$, returns
$F_{K_i}(\mathsf{next},t_i,G_A(s))$. This gives every earlier
member the same pair on input $s_{i-1}$. The final key comes from
the last $k_i$. Keeping $k_i$ separate lets us publish the state
$c_i$ without using the key itself.

Why can these two programs be released together? In the proof we
replace the preceding target state $c_{i-1}^*$ by a uniform string.
With overwhelming probability it has no preimage under $G_A$.
The second program then never evaluates $F_{K_i}$ at the target
point $u_i^*$. We can puncture there, keeping only the literal
answer $c_i^*$ in the first program. Now we can replace the missing
pair by fresh randomness and $c_i^*$ by a uniform string. This is
exactly the hypothesis we need at position $i+1$.

\head{Removing the common matrix}
In the plain model, the predecessor chooses its own $A_{i-1}$.
The second program must verify the image of the proposed seed
under that matrix. Taking the entire matrix as an input would
exceed the input bound we choose below.
We include a short tree root for $A_{i-1}$ in $u_i$ and split the
pair into shares
\[
                    W_1\oplus\cdots\oplus W_M=(s_i,k_i).
\]
The program releases $W_j$ on a row and a path to the root, provided
the proposed seed produces the claimed response bits for row $j$.
An earlier member knows a seed that passes every check.

For the proof, we change the tree keys so that each row at the
target root is uniquely determined, even for an unbounded search
over paths. For every proposed seed, at least one share must now
be unavailable at the uniform target state. With uniform masks
we can change the total to zero by changing only that share.
The two resulting programs agree everywhere. The missing row
may depend on the seed, so we apply this argument one seed at a
time using a threshold and a punctured mask function.

One further issue is that the group label hashes the publications
we are changing. Section~\ref{nike:proof} separates the experiment
according to a single group digest. Each comparison uses a fixed
candidate digest and counts toward the advantage only when the
published strings really hash to it. This accounts for the extra
security required of the second LWE dimension in Section~\ref{nike:hashes}.

To see how the costs fit together, choose rational exponents
$v>1/\rho^2$, $1/\rho<u<\rho v$ and $v<w<2v$. Use dimensions
of order $L^u$ for the group digest and $L^v$ for the public
expansion. The digest has $L^{u+o(1)}$ bits, so the level of order
$L^{v\rho}$ at the second dimension pays for all digest choices.
A state or an individual row with its path takes $L^{v+o(1)}$
bits, whereas the whole matrix takes $L^{2v+o(1)}$ bits.
Obfuscating at level $T=\lceil L^w\rceil$ accommodates the row
checks and pays for the comparisons over seeds. For the local trees
we take a dimension of order $T^\xi$ with $\xi>1/\rho$, so their
LWE level dominates $T$. The publication length remains
$\lambda^{o(1)}$.

\subsection{Related work}\label{sec:related}

\head{Short inputs and the three applications}
Lin and Tessaro~\cite[Theorem~4]{LT17} show how to obtain compact,
adaptively secure, collusion-resistant public-key FE for all
polynomial-size circuits from iO on $b=\omega(\log\lambda)$ input
bits and public-key encryption. They require distinguishing advantage
at most $2^{-b}\negl(\lambda)$ against polynomial-size adversaries
for both primitives. They also point out that a short input
suffices to index the levels in the FHE construction
of~\cite{CLTV15}, and that their FE gives a route to NIKE through
the work of Garg et al.~\cite{GPSZ17}.

For every superlogarithmic $b\le(\log\lambda)^{O(1)}$, the iO
advantage in Theorem~\ref{thm:sio} is at most $2^{-4b}$.
This meets the above requirement since $2^{-3b}$ is negligible.
We give direct reductions from our LWE-based obfuscator for all
three applications. The reductions use different features of the
obfuscator. FE needs to hide constants in a program as large as
the circuit being garbled. FHE and NIKE use smaller programs
but make many security comparisons. Theorem~\ref{thm:sio}
controls the cost per gate in the first case, and
Proposition~\ref{prop:small} gives the security margin in the other two.

\head{Compressing truth tables}
Short inputs already suffice for applications to succinct
randomized encodings~\cite{BGLPT15}. Lin, Pass, Seth and
Telang~\cite{lpst} introduced exponentially efficient iO (XiO).
For an $m$-bit input, XiO reduces the $2^m$ factor in the
truth-table size to $2^{(1-\varepsilon)m}$ for some $\varepsilon>0$,
allowing polynomial factors in the circuit size and security parameter. They show how
to obtain weakly sublinearly compact FE from XiO on logarithmic
inputs and LWE, and how to reach general iO under stronger
quantitative hypotheses. Section~\ref{sec:extend} uses their
input-by-input argument to handle arbitrary polynomial-size topologies.
Bitansky et al.~\cite{BNPW16} relate
XiO to secret-key FE and replace the auxiliary LWE assumption
in the bootstrapping step by public-key encryption.
Building on the connection between multi-input FE and
obfuscation~\cite{GGG14}, Komargodski and Segev~\cite{KS17}
derive iO for circuits of subpolynomial size on polylogarithmically
many inputs from quasi-polynomially secure private-key FE.
Kitagawa, Nishimaki and Tanaka~\cite{KNT18} derive single-key FE
from variants that also save on obfuscation time.
Asharov et al.~\cite{AEKP18} study correctness amplification
and the limits of black-box uses of compressing obfuscation.

The finite construction here adapts the compression and noise
arguments of~\cite{note18}, the path-hiding construction
of~\cite{note33} and the shared-table argument of~\cite{note75}.
Related notes give iO under subexponential assumptions on
Goldreich's function~\cite{note18}, LPN~\cite{note22},
noisy 3-XOR~\cite{note29} and random 3-SAT refutation~\cite{note74}.
For LWE the decoder must round a sum modulo a growing modulus.
Appendix~\ref{app:modular} decomposes this sum, and
Appendix~\ref{app:scheme} uses the decomposition to build the pads
for a common public table. Section~\ref{sec:table} obtains the
two hint distributions from the same LWE parameters.
The appendices include the proofs of the ingredients we use.

\head{General iO and the role of the assumption}
Barak et al.~\cite{BGIRSVY12} introduced iO. Garg et al.~\cite{GGH13}
proposed a candidate for general circuits. Jain, Lin and
Sahai~\cite{JLS21,JLS22} built general iO under combinations of
subexponential assumptions. Their second construction uses LPN over
prime fields, the decisional linear assumption in bilinear groups
and a polynomial-stretch generator in $\mathsf{NC}^0$.
Ragavan, Vafa and Vaikuntanathan~\cite{RVV24} replace the local
generator assumption with sparse binary LPN.
For collusion-resistant public-key FE for all circuits,
Jain, Lin and Sahai need only polynomial hardness of their
respective assumptions.

Lattice-based approaches to general iO include split FHE~\cite{BDGM20}
and oblivious LWE sampling~\cite{WW21}. Subsequent proposals use
circular security with random openings~\cite{HJL25}, NTRU and
equivocal LWE~\cite{CLW25}, or LWE with structured
preimages~\cite{AMYY26}. Our assumption supplies ordinary decisional
LWE samples at the parameters of Section~\ref{sec:assumption}.
The obfuscated circuits may have arbitrary polynomial size, but
their variable inputs have polylogarithmic length.

There are other ways to restrict the obfuscation problem.
Lockable and compute-and-compare obfuscation from
LWE~\cite{GKW17,WZ17} exploit a hidden comparison value.
For null-iO, security concerns circuits computing the zero
function. Brakerski et al.~\cite{BJKPW18} and Jo~\cite{Jo26}
give LWE-based constructions with exponential savings over
enumeration in that setting. Our guarantee covers every pair of
equivalent fillings of a public topology. Work on quasi-linear
and succinct obfuscation~\cite{MDS25,JJMP26} uses proofs of
equivalence. In Theorem~\ref{thm:sio} the factor
$\lambda^{o(1)}$ multiplies the full topology size, and equivalence
alone suffices.

\head{Functional encryption and collusions}
We use the indistinguishability formulation of
FE~\cite{ON10,BSW11}. Early constructions for general circuits
include the single-key scheme of Sahai and Seyalioglu~\cite{SS10}
and the bounded-collusion scheme of Gorbunov, Vaikuntanathan and
Wee~\cite{GVW12}. Goldwasser et al.~\cite{GKP13} obtain reusable
garbling and succinct single-key FE from LWE, with ciphertext size
depending on circuit depth. Agrawal and Rosen~\cite{AR17} treat
bounded collusions for arithmetic circuits. Ananth and
Vaikuntanathan~\cite{AV19} achieve ciphertext size linear in the
prescribed collusion bound from public-key encryption.
Dynamic bounded-collusion FE lets the encryptor choose this bound
separately for each ciphertext~\cite{AMVY21,GGLW22,GGL24}.
In Theorem~\ref{thm:main} neither setup nor encryption needs a
bound on the number of functional keys.

Who generates these keys is a separate choice. In registered
FE~\cite{FFM23,DPY24}, each user generates a key pair and registers
the public key together with a function. A curator holds no secret.
Francati et al.~\cite{FFM23} give a construction for general circuits
from iO and somewhere statistically binding hashes. Other constructions
for circuits fix a collusion bound at setup~\cite{ZCHZ24} or allow
the sender to choose it~\cite{ZYYS26}. Champion, Wu and
Yamada~\cite{CWY26} obtain succinct bounded-collusion registered FE
from decomposed LWE in the random-oracle model. Our setup retains a
master secret for issuing functional keys.

Other lattice constructions allow many keys by restricting what
they compute. One example is inner-product FE~\cite{ABDP15,ALS16}.
Roy and Dutta~\cite{RD26} study a permissive variant with unbounded
vector length in the random-oracle model. Predicate encryption from LWE~\cite{GVW15}
supports circuits up to a prescribed depth and protects the
attribute against keys whose predicates reject both challenges. Our admissibility condition
also allows both outputs to be one, or any two equal strings.
Agrawal, Kumari and Yamada~\cite{AKY24} study compact FE for
pseudorandom functionalities under LWE and evasive LWE.
Cini et al.~\cite{CLUW26} give secret-key FE for low-norm
constant-degree polynomials under a tensor-structured assumption.

\head{Adaptivity, compactness and iO}
Garg et al.~\cite{GGH13} give selectively secure FE using general
iO. Waters~\cite{Wat15} obtains adaptive security with polynomial
loss using punctured programs~\cite{sw}. Garg, Gentry, Halevi and
Zhandry~\cite{GGHZ16} construct adaptive FE directly from assumptions
on composite-order multilinear maps. Ananth et al.~\cite{ABSV15}
study the selective-to-adaptive transformation. Beyond circuits,
Ananth and Sahai~\cite{AS16} treat Turing machines, and Ananth
et al.~\cite{ACFQ22} combine collusion-resistant FE for circuits
with doubly efficient private information retrieval to support
random access machines.
Garg and Srinivasan~\cite{GS16} and Li and Micciancio~\cite{LM16}
give transformations from single-key FE to security against
collusions. Kitagawa et al.~\cite{KNTY19} show how to obtain
adaptive, succinct, collusion-resistant FE starting with weakly
selective, sublinearly succinct single-key FE.

Lin and Tessaro~\cite[Section~5]{LT17} use short-input iO to
lift single-key FE to security against collusions. We instead start
with the token and garbling construction of~\cite[Section~2]{GS16}.
A fresh key identifier converts the same ciphertext seeds into
labels for different garblings.
In~\eqref{eq:security}, guessing the two challenge messages costs
a factor $2^{2n}$ only in the comparisons involving the long seeds.
The short-input iO comparisons keep their original loss.
In the reverse direction, results deriving general iO from
FE~\cite{AJ15,BV15,AJS15,LPST15} impose quantitative conditions
on compactness and security. Our FE theorem gives polynomial
security. The advantage bound for the short tags does not give
$2^{-\lambda^\delta}$ security for any fixed $\delta>0$.

\head{Fully homomorphic encryption}
Gentry~\cite{Gen09} introduced bootstrapping. In leveled FHE
from LWE~\cite{BV11,BGV12,BV14}, key generation receives a depth
bound. A chain of independent keys can refresh a ciphertext once per
level. Closing the chain by encrypting a secret key under its own
public key requires a circular security guarantee. Canetti et
al.~\cite{CLTV15} instead obfuscate a program that generates
individual links of a long acyclic chain. Branco et al.~\cite{BDJ25}
show that obfuscation for identical pseudorandom functions suffices
for this approach. Bitansky and Solomon~\cite{BS23} bootstrap via FE
under polynomial hardness for uniform adversaries, with an additional
complexity assumption for nonuniform security. Other routes use
sparsifiable inputs~\cite{ACH20} or polynomially secure iO together
with function secret sharing, time-lock puzzles and
DDH~\cite{DHJQ26}.

In our scheme a $b$-bit level index gives a chain of $2^b-1$
links. For $b=\lceil L^\tau\rceil$ with $L=\lceil\log(\lambda+2)\rceil$
and $\tau>1$, this exceeds every polynomial depth bound. The refresh operation uses
GSW ciphertexts~\cite{GSW13,AP14} as selectors in a lookup
related to the FHEW accumulator~\cite{DM15} and the TFHE
controlled multiplexer~\cite{CGGI20}. Section~\ref{fhe:refresh}
keeps the table explicit and bounds the error for every supported
choice of coins.

The distinction between leveled and full evaluation also arises
under other assumptions. Recent work gives leveled FHE from sparse
LPN~\cite{JL26,note30}. Constructions based on lattice
isomorphism~\cite{BMM25}, subset sum~\cite{MM26} and combinations
of DCR and LPN~\cite{GRV26} consider circular security for the
passage to full evaluation.

\head{Multiparty non-interactive key exchange}
Diffie and Hellman~\cite{DH76} and Joux~\cite{Jou00} give the
two- and three-party starting points. Boneh and
Silverberg~\cite{BS03} generalize the idea using multilinear forms,
and Garg, Gentry and Halevi~\cite{GGHmap13} propose a candidate
based on graded encodings. Early lattice key-exchange protocols
include~\cite{DXL12,Pei14}. Recent work studies efficient two-party
NIKE~\cite{GKQ24,LZL26} and the cost of proving security when
many pairs reuse the same publications~\cite{Lang23,LTr26}.
Here one key must be shared by an entire group.

Boneh and Zhandry~\cite{BZ14} obtain multiparty NIKE from iO.
Khurana, Rao and Sahai~\cite{KRS15} support groups of unbounded
size. Hofheinz et al.~\cite{HJK16} obtain adaptive NIKE in the
random-oracle model using universal samplers. Ma and
Zhandry~\cite{MZ17} use universal samplers to build encryptor
combiners for NIKE. A different approach uses ring
key-homomorphic weak PRFs~\cite{AMP23}.

Garg et al.~\cite{GPSZ17}
obtain setup-free NIKE for unbounded groups from polynomially
secure public-key FE via universal samplers. Their static experiment
gives the adversary the honest group's publications and a real or
random key. Section~\ref{nike:model} also allows malicious
registrations and queries for a designated honest member's key
in any other group, even one containing target members. Two groups can
begin with the same members in the public ordering. Each transition
uses a digest of the entire group, so even these members see distinct
inputs except in the collision event analyzed in
Section~\ref{nike:proof}.

Adaptive target selection is a separate issue. Rao~\cite{Rao14}
treats a bounded population. Koppula, Waters and Zhandry~\cite{KWZ22}
and Nassar and Waters~\cite{NW26b} allow unbounded populations
with bounds on group size and dynamic corruptions. The latter
construction combines polynomially secure iO with key-accumulative
PRFs, which can be based on Ring-LWE. In separate work, Nassar and
Waters~\cite{NW26} use subexponentially secure iO and FHE to
support unbounded groups with bounded dynamic corruptions in the
standard model. They also give a random-oracle compiler that
removes the corruption bound.
Our target is fixed before publication. We impose no advance bound
on group size or on the number of corruptions outside that target.

\head{Organization}
Section~\ref{sec:prelim} gives our assumptions and common tools.
Section~\ref{sec:lwe} proves the two forms of short-input iO.
Sections~\ref{sec:fe}, \ref{sec:fhe} and~\ref{sec:nike} can then
be read independently. The appendices give the full finite construction,
including how to generate its public data. A guide on
page~\pageref{guide:proofs} lists where each ingredient is proved.

\clearpage
\section{Preliminaries}\label{sec:prelim}

All logarithms are binary. We write $[n]=\{1,\ldots,n\}$, $\bits^k$ for
$k$-bit strings, $U_k$ for a fresh uniform string in $\bits^k$ and
$\Z_q$ for the integers modulo $q$. We use fixed-width binary encodings
and specify an order whenever a string represents several objects.
A negligible function of $\lambda$ is eventually smaller in absolute
value than $\lambda^{-c}$ for every constant $c>0$. Algorithms are
uniform. Adversaries are classical and may be nonuniform.

\subsection{Security levels and Learning with Errors}\label{sec:assumption}

For distributions $X,Y$ on bit strings of the same length, write
$X\approx_L Y$ if for every Boolean circuit $D$ of size at most $2^L$,
\[
  \big|\Pr[D(X)=1]-\Pr[D(Y)=1]\big|\le 2^{-L}.
\]
We round levels down to integers. Fixing the coins of a randomized
test gives the same bound. In the finite reductions a randomized
circuit of size $s$ is a uniform choice from a finite indexed family
of circuits of size at most $s$, independent of the input
(Definition~\ref{pke-from-three-xors:prelim:def:circ}). For each
fixed choice we count the gates that produce the auxiliary data
from the input and run the continuation of the experiment.
The honest algorithms generate their random tapes within the stated
time bounds. We write $\Delta$ for statistical distance, equal to
half the $\ell_1$ distance.

\begin{assumption}[Decisional LWE at exponent $\rho$]\label{ass:lwe}
Fix $0<\rho<1$. For every sufficiently large power of four $d$, put
\[
  \ell=8\log d,\qquad q=2^\ell=d^8,\qquad
  m=4(d+1)\ell,\qquad B=\lfloor d^\rho\rfloor.
\]
Let $A\in\Z_q^{m\times d}$, $s\in\Z_q^d$ and $v\in\Z_q^m$ be
independent and uniform. Independently sample $e\in\Z^m$ with
independent coordinates of mass proportional to $\exp(-\pi j^2/d^2)$
at $j\in\Z$. We assume
\begin{equation}\label{eq:lwe-fe}
                  (A,As+e\bmod q)\ \approx_B\ (A,v).
\end{equation}
\end{assumption}

The distribution is the decisional Learning with Errors distribution
of Regev~\cite{Reg09}, with the parameters fixed above. We assume
the quantitative bound in~\eqref{eq:lwe-fe} directly. Taking fewer
samples is allowed by projection. For the three main results we fix the
same $\rho$ at every dimension. All dimension choices use rational
exponents satisfying strict inequalities, so the algorithms need
no real-valued input. In particular a rational $r>1/\rho$ gives
$B=\Theta(T^{r\rho})$ at $d=d_4(T^r)$, where $d_4$ rounds up to
a power of four. Thus $T=o(B)$ even when $\rho$ is small.

\head{Circuits and uniformity}
We measure tests by their number of fan-in-two gates. Constants and
projections are free as in Definition~\ref{pke-from-three-xors:prelim:def:circ}.
A bound for a program topology also counts inputs, hardwired slots
and designated outputs. A filling is
an assignment to the hardwired slots. Equivalent fillings give the same
output on every variable input. We pad all implementations in a
comparison to the same bounds, including the space for intermediate
programs used only in the proof. A fixed failure value handles invalid
encodings. All asymptotic statements concern sufficiently large lengths.
On the finite initial range where an encoding does not fit, we can
use clear evaluation with the same functionality.

\begin{definition}[Indistinguishability obfuscation]\label{def:io}
An obfuscator consists of a randomized algorithm $\Ob$ and a deterministic
evaluator $\Ev$. The public dimensions specify input length, gate
bound and output length. For each eligible circuit $C$, simultaneous
correctness with error $\eta$ means that with probability at least
$1-\eta$ over $\widehat C\gets\Ob(C)$, one has
$\Ev(\widehat C,z)=C(z)$ for every input $z$. For any two circuits
of the same public dimensions computing the same function, the
distributions of their obfuscations must be indistinguishable.
We specify the test size, advantage and running time in each use.
In the public-topology version the two circuits are fillings of
the same topology. We write $\widehat C(z)$ for $\Ev(\widehat C,z)$.
\end{definition}

\head{Averaging a pointwise guarantee}
Suppose an experiment samples auxiliary data $z$ and prepares two
equivalent programs $C_0(z),C_1(z)$ before drawing fresh obfuscation
coins. Fix $z$ as advice to the test that runs the rest of the
experiment. A pointwise iO bound applies to this test, so it also
applies after averaging over $z$. If equivalence holds outside an
event of probability $\delta$, the total gap increases by at most
$\delta$. We need no algorithm for recognizing that event. This
observation will let us work with programs issued in response to
adaptive queries.
\subsection{Two generators from the same LWE distribution}\label{sec:gen}
For real $x\ge1$ let $d_4(x)$ denote the least power of four at least $\max(4,x)$. At
dimension $d$ take $\ell,q,m,B$ from Assumption~\ref{ass:lwe}. Define
\begin{equation}\label{eq:seedlengths}
 r_d=\lceil m\log(2d^2+1)\rceil+2d,\qquad
 a_d=d\ell+r_d,\qquad k_d=md\ell+a_d .
\end{equation}
All lengths can be obtained by integer operations, for instance by taking the bit length of $(2d^2+1)^m-1$ for the ceiling.

\head{Finite Gaussian sampling}
Truncate each error to $[-d^2,d^2]$ and normalize. At $d^2+j$ for $j>0$ its original
mass is at most $\exp(-\pi d^2-2\pi j)$, and likewise in the negative tail. The
distance on $m$ errors is $2^{-\Omega(d^2)}$. Compute rational approximations to the
normalized probabilities with absolute error at most $2^{-12d}$. Subtract $2^{-12d}$,
clip at zero, round down to a multiple of $2^{-10d}$, and assign the deficit to zero.
This removes at most $2\cdot 2^{-10d}$ per point before redistribution. The distance
for $m$ independent draws is at most $2m(2d^2+1)2^{-10d}$.

For explicit polynomial-time arithmetic, use $\pi=16\arctan(1/5)-4\arctan(1/239)$ and
the alternating series for the two arctangents. To check the identity, the tangent of
$4\arctan(1/5)$ is $120/119$, so subtracting $\arctan(1/239)$ gives angle $\pi/4$. For
each integer $u$ on the support, evaluate the exponential series at $-\pi u^2/(4d^4)$
and take the $4d^2$-th power. The series argument has magnitude below one. Taking
$100d$ terms of each series using exact rationals gives error below $2^{-40d}$ before
powering for large $d$. Powering costs a factor at most $4d^2(1+2^{-40d})^{4d^2}$ in
absolute error. The normalizer is at least one, so normalization still gives the stated
precision. All numerators and denominators have polynomial bit length.

To sample the product with $r_d$ coins, partition $[0,1)$ into consecutive half-open
intervals of the product masses in lexicographic order. Draw a uniform grid point of
mesh $2^{-r_d}$. Read one coordinate at a time by subdividing the current interval
according to the one-coordinate masses. All endpoints are dyadic of bit length at most
$10dm+1$. The sum of rounding errors is at most $(2d^2+1)^m 2^{-r_d}\le 2^{-2d}$. Thus
the entire deterministic sampler on $r_d$ bits costs $\poly(d)$ and has distance
$2^{-\Omega(d)}$ from the required law.

\head{The public map}
A seed of $a_d$ bits specifies a uniform $s$ and the error tape just described. Sample
the full matrix $A$ uniformly and publish it. Define $G_A$ by taking the first $2a_d$
bits of the fixed-width binary encoding of $As+e\bmod q$. For our modulus,
\[
       \frac{a_d}{m\ell}=\frac{d}{m}
              +\frac{\log(2d^2+1)}{\ell}+O\!\left(\frac{d}{m\ell}\right)
              \le \frac14+o(1).
\]
Thus there are enough bits. Given $A$, distinguishing this output from uniform costs at
most $2^{-B}+2^{-\Omega(d)}$ in advantage for tests with the projection overhead
included in $2^B$.

\head{A deterministic generator}
On a $k_d$-bit seed parse the first $md\ell$ bits as $A$ and the remainder as above.
Retain the first $k_d+1$ bits of $(A,As+e\bmod q)$. This stretches by one bit with the
same bound. Starting from a uniform seed, repeat $k_d$ times, using the first $k_d$
bits of each result as the new seed and emitting the last bit. Concatenate the emitted
bits and the final seed to define $H_d$. To compare with uniform, make successive
one-bit steps uniform starting with the first. The next comparison has a uniform seed
independent of the emitted prefix. Its continuation is polynomial time. For all
sufficiently large $d$ the resulting bound is
\begin{equation}\label{eq:hbound}
 H_d\colon\bits^{k_d}\longrightarrow\bits^{2k_d},\qquad
 \epsilon_H(d)\le 2^{-B/2}\quad\text{for tests of size at most }2^{B/2}.
\end{equation}
Indeed $k_d(2^{-B}+2^{-\Omega(d)})\le2^{-B/2}$ eventually. The matrix in $H_d$ is part
of the seed. There is no shared public matrix for these calls.

In the next two subsections write $H$ for one such generator, $\kappa$ for its seed
length, and $\epsilon_H$ for its distinguishing bound. This convention applies locally
for whichever dimension is used.

\subsection{Binary trees and joint replacement}\label{sec:joint}
Let $H(s)=H_0(s)\cat H_1(s)$ with equal halves. Define $F_s(\varnothing)=s$ and
$F_s(pb)=H_b(F_s(p))$, as in the construction of Goldreich, Goldwasser and
Micali~\cite{ggm}. For a fixed $p=p_1\cdots p_i$ define
\[
  D_p(s)=\bigl(F_s(p_1\cdots p_{j-1}(1-p_j))\bigr)_{j=1}^i .
\]
This list is the punctured key. For $p'\ne p$ at depth $i$, take the sibling at the
first differing position and follow the remaining bits of $p'$.

\begin{lemma}[Joint replacement on one path]\label{lem:joint}
For uniform $s$ and independent uniform seeds $U_1,\ldots,U_i,U$, the two distributions
\[
  (D_p(s),F_s(p))\quad\text{and}\quad ((U_1,\ldots,U_i),U)
\]
differ in acceptance probability by at most $i\epsilon_H$ for tests within the
generator bound, including the cost of computing the rest of the path.
\end{lemma}
\begin{proof}
After $j$ steps the first $j$ siblings and the continuing seed at depth $j$ are
independent uniform. Derive the rest of the path by the genuine generator. To pass to
step $j+1$, sample the first $j$ siblings and use one challenge pair as the two
children of the continuing seed. Keep the appropriate sibling and expand from the other
child. The parent itself is never needed. The two challenge distributions produce the
two consecutive laws, so summing the $i$ gaps proves the claim. At $i=0$ the empty list
and the uniform root already have the required law.
\end{proof}

Keeping the original sibling distribution and replacing only the leaf has the bound
$2i\epsilon_H$ by projection and the triangle inequality. The proof of short-input
obfuscation uses the joint statement directly. Whenever a root has been punctured, the
reduction uses one common tuple for every occurrence of its siblings and target. In
particular it recomputes all off-path values from the very same siblings.

\head{Adaptive queries and stretch}
A tree evaluated only at depth $d'$ is a PRF. Expand children lazily and retain the
result for revisits. In a hybrid with the first $j$ expansions random, the parent for
the next new expansion is an unused independent seed. The query sequence can depend on
previous leaf values, but no internal seed has been returned. Insert a generator
challenge at this expansion and derive its descendants normally. With at most $a$
queries, pad the comparison with idle steps if needed. The final tree has independent
leaves and the loss is at most $ad'\epsilon_H$.

Write $\mathsf{Expand}_L$ for expansion to $L$ bits. Retain the left half as the next
seed, append the right half to the output, and truncate at $L$. Replacing successive
pairs by uniform pairs costs at most $\lceil L/\kappa\rceil\epsilon_H$ by the same
reasoning.

At a leaf use $\mathsf{Expand}_L$ on its seed to obtain the prescribed $L$ bits. For a
tree on $b$ bits with a puncture, the loss for replacing just this expanded output is
at most
\[
        (2b+\lceil L/\kappa\rceil)\epsilon_H .
\]
First replace the leaf seed by a uniform seed independent of the actual siblings, then
expand it. With $P_k$ on $\lambda$-bit identifiers the corresponding bound for at most
$Q$ calls is $Q(\lambda+\lceil h/\kappa\rceil)\epsilon_H$. Replace the reached leaf
seeds first, then replace each distinct expansion once, retaining it for repeated
calls.

\subsection{Garbling with one selected input}\label{sec:rows}
We give the garbling explicitly because the size of one row matters in
Section~\ref{sec:extend}. We use the usual privacy experiment for one selected
input~\cite{BHR12}. Let $B$ be a public circuit on at least one input. Use binary truth
tables, including constant truth tables, and unary copies. Implement unary gates other than copies by
binary gates ignoring the second parent. If a constant needs a
parent, feed it from the first input with a truth table ignoring
that input. Make output taps distinct by terminal copies. Now
count all input occurrences, including dummy parents, copies and
both positions of a repeated-parent gate. Replace high fan-out
by a binary tree of unary copies with one leaf per occurrence.
Every wire feeds at most two gate inputs. The extra gates are
linear in the original circuit size and add no external inputs.

For each wire $v$ independently choose a uniform bit $\tau_v$ and independent uniform $\kappa$-bit seeds $k_{v,0},k_{v,1}$. Write
\[
          L_v(e)=(c,k_{v,c}),\qquad c=e\oplus\tau_v .
\]
Expand each seed by $\mathsf{Expand}_{4(\kappa+1)}$ to four pads of $\kappa+1$ bits
indexed by an outgoing occurrence $a\in\{1,2\}$ and a color $c'\in\bits$, in
lexicographic order. For a binary gate $v$ with parents $u,w$, occurrence numbers
$a,a'$ and truth table $f_v$, the public row indexed by $(c,c')$ is
\begin{equation}\label{eq:garble}
 L_v\big(f_v(c\oplus\tau_u,c'\oplus\tau_w)\big)
 \oplus \mathsf{Pad}(k_{u,c},a,c')
 \oplus \mathsf{Pad}(k_{w,c'},a',c).
\end{equation}
For a unary copy $v$ fed by occurrence $a$ of $u$, publish two rows, one for each $c\in\bits$,
\begin{equation}\label{eq:copy}
           L_v(c\oplus\tau_u)\oplus\mathsf{Pad}(k_{u,c},a,0).
\end{equation}
The other pad at this occurrence is unused. Publish the output permutation bits. Given
the selected input labels, the evaluator reads the row indexed by the available colors
and cancels its pads. Induction on the gate order gives the correct label on every
wire, including a copy. Removing the output permutations returns $B(m)$ for every
choice of coins.

\begin{lemma}[One set of selected labels]\label{lem:garble}
For any fixed $B,m$, the public garbling together with the selected input labels is
simulatable from $B$ and $B(m)$, with loss $O(V)\epsilon_H$ for $V$ wires.
\end{lemma}
\begin{proof}
Call the colors in the computation on $m$ active. Replace all pads of each inactive
color by independent uniform strings in topological order. An inactive input seed is
never supplied. For an internal wire, any row containing its inactive label has an
inactive parent. Such a row already has an independent uniform pad and can be sampled
uniformly without the seed. The occurrence and color indices ensure that this pad
occurs only once, including for repeated parents. For a copy the inactive row uses
exactly the unique pad of its inactive color in~\eqref{eq:copy}. Thus one expansion
comparison suffices per wire, at cost at most $\lceil
4(\kappa+1)/\kappa\rceil\epsilon_H$.

At the endpoint sample one independent active color and active seed per wire. Supply
the active input labels. In each active row mask the chosen active output label with
the pads computed from the active parent labels. Sample every other row independently
uniformly. Set each output permutation bit to its active color XOR its required output
bit. This samples the final distribution using only the indicated data.
\end{proof}

\clearpage
\section{Indistinguishability obfuscation for small inputs}\label{sec:lwe}

We first obfuscate a circuit whose size is polynomial in the input
length bound $T$. The running time is subexponential in $T$, and the
security level is $T$. This is the form we use for FHE and NIKE.
For FE, the inputs are still short but a single circuit may contain
an entire garbling algorithm for an arbitrary function. We treat
these larger circuits in Section~\ref{sec:extend}.

\begin{proposition}[Small programs]\label{prop:small}
Fix $0<\rho<1$. Under Assumption~\ref{ass:lwe} there are uniform
algorithms $\Ob,\Ev$ for circuits on $1\le l\le T$ input bits with
any fixed polynomial gate and output bound in $T$. Obfuscation,
description length and evaluation each cost $2^{T^{o(1)}}$.
In particular, for every fixed $\theta>0$ the cost is at most
$2^{O(T^\theta)}$.
For every such $C$,
\[
 \Pr_{\widehat C\gets\Ob(C)}
   [\,\exists z\in\bits^l:\Ev(\widehat C,z)\ne C(z)\,]\le 2^{-T}.
\]
For equivalent circuits $C_0,C_1$ with matching public dimensions,
$\Ob(C_0)\approx_T\Ob(C_1)$. No external common string is required.
\end{proposition}

We use one bit of a hidden key to select one of two residues at
each position. The sum of the selected residues determines a pad.
The same list of noisy linear forms also hides the input bit in a
second experiment, the hint problem. We first specify exactly what
the obfuscator needs from these two experiments. We then construct
them and set the dimension as a function of $T$ and $\rho$.

\subsection{The finite obfuscation result}\label{sec:interface}

We separate the distributions used to prove security from the
public data needed to run the obfuscator. This distinction matters
because the distributions may have many more bits than the running
time of obfuscation. In this subsection $m_0$ measures a circuit
size bound on a logarithmic scale, whereas $m$ in
Assumption~\ref{ass:lwe} counts samples.

\head{Circuit descriptions}
Write $D=l+t+r$. A string in
$\Desc(l,t,r)=\bits^{4D^2}$ gives a binary truth table $c_{ij}$
for every ordered pair $0\le i,j<D$. Set the first $l$ wire values
to the input. To form wire $i\ge l$, start with an accumulator
equal to zero and, for $j=0,\ldots,i-1$, replace its value $u$ by
$c_{ij}(u,v_j)$, where $v_j$ is wire $j$. The last $r$ wires form
the answer. A fan-in-two gate can copy its earlier parent into the
accumulator and apply the gate's truth table at its later parent,
leaving the accumulator unchanged elsewhere. Constant wires and output
copies use the same format. Thus the representation includes any
circuit with $t$ gates, counting hardwired bits as extra gates.
For repeated parents use the unary restriction of the truth table.
For a common bound $t$ on gates and outputs, pad unused gates
and extra output positions by zeros. The evaluator discards those
extra outputs. Equivalent circuits then give equivalent descriptions
in $\Desc(l,t,t)$.

\head{Dimensions and scales}
Take a sufficiently large power of four $d$ and fix
$\ell=8\log d$, $q=2^\ell$ and $K=4(d+1)\ell-1$.
Let $E$ be the absolute integer of
Definition~\ref{pke-from-three-xors:uniform:def:setting}. Set
\begin{equation}\label{eq:params}
\begin{aligned}
 D&=\log d,\qquad r_0=\lceil\log D\rceil,\qquad P=D r_0^3,\\
 j&=4\left\lceil P^{3/4}\lceil\log r_0\rceil/4\right\rceil,\qquad
 W=\lceil\log K\rceil+3,\\
 \omega&=2^j,\qquad U=\omega^E,\qquad m_0=U^2,\qquad n_1=U^2m_0 .
\end{aligned}
\end{equation}
We use two scales $z=m_0$ and $z=Um_0$. Each has its own number
of coordinates $N$, two hint lengths $v,y$ and level $L_z$,
defined for a target level $\beta$ by
\begin{equation}\label{eq:scales}
 N=Uz,\qquad v=\lfloor z/(8j)\rfloor,\qquad y=(W+1)z,\qquad
 L_z=a(\beta+n_1)+c^*\omega N .
\end{equation}
The constants $a,c^*$ are specified by the next lemma.
The reason for this choice of $j$ is the modular decomposition
in Appendix~\ref{app:modular}. It gives enough room to encode the
pad at both scales while keeping $\log(\omega n_1)=o(\log d)$.

\begin{lemma}[Finite obfuscation from modular pads and hints]\label{lem:bridge}
There are absolute positive integers $a,c^*$ for which the
following holds. Use~\eqref{eq:params} and~\eqref{eq:scales}.
Suppose that at each scale we have the following two properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Modular pads.}
Put $J=2^{\omega N}$. A random sample consists of a key
$k\in\bits^K$ and tables $S_i(e,r)\in\Z_q$ for $i\in[K]$,
$e\in\bits$ and $r\in[J]$. Encode each entry by its $q$-bit
unit vector. The sample uses a finite uniform random tape and
its law is invariant under common
permutations of the addresses $r$. For any candidate key $p$ set
\begin{equation}\label{eq:modpad}
 \mathsf{pad}_r(p;S)=D_q\left(\sum_{i=1}^{K} S_i(p_i,r)\right),
 \qquad D_q(t)=\operatorname{MSB}((t+q/4)\bmod q).
\end{equation}
For $Z=(\mathsf{pad}_r(k;S))_{r\in[J]}$ we require
$(S,Z)\approx_{L_z}(S,U_J)$. The tables may depend on $k$.
\item \emph{Hints.}
For each $h\in\{v,y\}$ put $M=2^h$. Let
$f\in\Desc(M,M^3,M^2)$ and $x=(x_1,\ldots,x_M)\in\bits^M$,
with $x_i$ on wire $i-1$. Split $f(x)$ into
$M$ labels of $M$ bits. Set $Y_{i,x_i}=f(x)_i$ and draw
$Y_{i,1-x_i}$ independently and uniformly for all $i$.
No single randomized circuit of size at most $2^{L_z}$, given
$f$ and all pairs $(Y_{i,0},Y_{i,1})$, predicts $x_1$ with
probability at least $1/2+2^{-L_z}$ for \emph{every} $f,x$.
\end{enumerate}

For $1\le l,t\le2^{m_0}$ there is a uniform obfuscator for
$\Desc(l,t,t)$ with obfuscation and evaluation time $2^{O(n_1)}$.
Except for a fraction $2^{-2^{m_0}}$ of common strings, each fixed
common string gives perfect correctness for every circuit, input
and random tape, and advantage at most $2^{l-\beta}$ at size
$2^\beta$ for equivalent descriptions.
\end{lemma}

\begin{proof}
We first describe the algorithms, then show how the two hypotheses
give security. We use $n=n_1$, $z_+=Um_0$ and $\mu=2^{m_0}+4$.
In this proof $\ell_+=\omega^2z_+$ is a compression parameter,
unrelated to the bit length of the modulus in
Assumption~\ref{ass:lwe}.

\head{Public data}
Divide a uniform common string into four independent parts
$(y_+,y_-,\mathbf x,\varpi)$, with the padding specified in
Theorem~\ref{pke-from-three-xors:uniform:thm:engine}. From $y_+$
run Proposition~\ref{pke-from-three-xors:uniform:prop:scale} at
scale $z_+$ and retain its noise system. From $y_-$ run it at
scale $m_0$ and retain its one-bit-stretch generator $G_0$.
Use $\mu$ as the sampling parameter in both calls. On rejection
use zero maps of the prescribed lengths. Otherwise put
$G(\sigma,\sigma')=(\sigma',G_0(\sigma))$ for a fresh block
$\sigma'$ of $\mu$ bits. Each use of $G$ takes both blocks as
its seed. The second scale is essential here. The length of a seed
of $G_0$ is bounded by $2^{Um_0-1}$, small enough to be included
in the programs at scale $z_+$.

The noise system supplies a linear space of tables, circuits for
sampling biased noise and a test for membership in a public set.
If $p_+$ is its bias parameter, put
\[
  \Delta=2^{p_++1},\qquad d_+=2^{n-8\ell_+},\qquad
  M_+=2\mu\Delta d_+.
\]
Read $\mathbf x$ as $M_+$ points of $\bits^n$.
Theorem~\ref{pke-from-three-xors:block:thm:texts} with
$J=\mu$ and $J'=\ell_+$ constructs four maps. The first
preprocesses a public seed. The second encodes a cell program by
recording masked evaluations at the listed points. The last two
test whether a requested position is readable and decode it by
linear combinations followed by majority. The sizes of preprocessing,
encoding and reading are bounded respectively by
\[
              2^{4n}-1,\qquad 2^{n-3\ell_+},\qquad 2^{24n}.
\]
The bound on the middle quantity pays for the repeated samples
required for correctness.

\head{Obfuscating a description}
We now have a compression scheme and a generator. For clarity,
there are two different input lengths. A circuit to be obfuscated
has $l$ inputs. An auxiliary program used to generate a child in a
tree has $5n$ inputs, split into a $4n$-bit slice index and an
$n$-bit table address. Use Construction~\ref{pke-from-three-xors:obf:con:weak}
on these auxiliary programs. On each slice it encodes the individual
bits of the randomized encoding of
Lemma~\ref{pke-from-three-xors:obf:lem:loc}. Slices share one
preprocessing computation per repetition. The cost before the
polynomial overhead is at most
\[
           2^{4n}+2^{4n}2^{n-3\ell_+}.
\]
The margin calculation of
Theorem~\ref{pke-from-three-xors:uniform:thm:engine} bounds the
overhead by $2^{\ell_+}$. This leaves the room required by
Theorem~\ref{pke-from-small-obfuscator:obf:thm:path}.
As in Lemma~\ref{pke-from-three-xors:obf:lem:exact}, expand one seed
into blocks and XOR each block with its own block of $\varpi$.
For each fixed seed, the shifted blocks are independent and uniform
over the choice of $\varpi$. Take a bitwise majority of the answers.

For the requested $c\in\Desc(l,t,t)$, form the initial state $a(c)$
of Proposition~\ref{pke-from-small-obfuscator:obf:prop:thr}. It
stores the description, an initial threshold and the empty prefix.
Apply Construction~\ref{pke-from-small-obfuscator:obf:con:path}.
The output consists of public slot strings $e$, the selected labels
$\ell_0$ for the slots and an auxiliary obfuscation $\Theta_0$ of
the root program. To evaluate at $x$, start with $(\ell_0,\Theta_0)$.
For this traversal write $x=(x_0,\ldots,x_{l-1})$. At depth
$i=0,\ldots,l-1$, evaluate $\Theta_i$ on branch $x_i$ at every
short address. The current layer gives the garbled gates that compute
$\Theta_{i+1}$. On later layers remove the pads derived from
$\ell_i$ to recover the selected labels for the child. After $l$
iterations return the designated output of $\Theta_l$ at zero.
All wiring, pad lengths and the order of the slots are specified in
Appendix~\ref{pke-from-small-obfuscator:obf:sec:path}. The running
time is polynomial in $2^n$ since $l,t\le2^{m_0}$ and the evaluator
processes one node at each depth.

\head{Simultaneous correctness}
At depth $i$, the labels $\ell_i(g)$ agree with the slot bits for
addresses $g=(h,j)$ with $h\ge i$. Earlier layers are no longer used.
The current program obfuscates the state at the prefix already read.
The two update rules preserve this invariant by
\eqref{pke-from-small-obfuscator:obf:eq:U} and
\eqref{pke-from-small-obfuscator:obf:eq:W}. The final state gives
$[c](x)$. This reasoning holds for all tapes once the auxiliary
obfuscator is perfectly correct. Each public sampler rejects with
probability at most $2^{1-\mu}$. A fraction at most $2^{-\mu}$ of
point lists can violate the compression guarantee, and the same
bound holds for the fraction of bad shifts conditional on successful
earlier choices. The union bound is $6\cdot 2^{-\mu}\le 2^{-2^{m_0}}$.
It is unnecessary to recognize the full set of good strings.

\head{Security at a fixed scale}
Set $L_0=a(\beta+n)$ with $a$ as in
Theorem~\ref{pke-from-three-xors:uniform:thm:engine}. We verify
Definition~\ref{pke-from-three-xors:uniform:def:hyp} at level $L_0$
for each $z$. The constants permit $W,j$ to grow. Indeed
$2^j$ eventually exceeds both $c_0^2(j+2)$ and
$4c_0^2(W+12)^2$ for the constant $c_0$ of
Definition~\ref{pke-from-three-xors:uniform:def:setting}.
The number of coordinates at scale $z$ is $N=Uz$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Shallow evaluation.}
Keep $2^{4N+3}$ addresses and draw an independent uniform key
$r'\in\bits^K$. The evaluation point at address $r$ contains
$r'\oplus k$ and the one-hot encodings of the $2K$ residues in
that row. At fixed sample coins each point is $1$-local in $r'$.
The shift $r'\oplus k$ is uniform independently of the sample.
The function recovers $k$, selects the corresponding vectors and
computes their cyclic convolution, followed by $D_q$. Thus the
answers are the pads. Lemma~\ref{pke-from-worst-case-mcsp:lem:shallow}
gives the depth, width and branching program bounds.
\item \emph{Pads for a shared table.}
Theorem~\ref{pke-from-worst-case-mcsp:thm:tied} uses the modular
pads and the hint condition at $v$ at level $L_z=L_0+c^*\omega N$.
It constructs the pads required for every truncated tree at level
$L_0$. Its garbling evaluates~\eqref{eq:modpad} also at keys
other than $k$. Lemma~\ref{v:main} handles precisely these
evaluations. It writes the answer as a function of the address
and a short linear image of the pointers, plus a sum of products
whose factors each omit a prescribed address block. It applies
to arbitrary residues, including phases near a rounding boundary.
\item \emph{Hints.} The second instance, at $y$, is the third
condition directly, since $L_z\ge L_0$. The description convention
is Definition~\ref{pke-from-three-xors:prelim:def:desc}.
\end{enumerate}
The honest algorithms need only the public parameters and coins
described above. The distributions in the two hypotheses enter
only in the security proof.

\head{Total loss}
We can now apply the security calculation of
Theorem~\ref{pke-from-three-xors:uniform:thm:engine} to each good
common string. In detail, the two scales give security for the noise
and the generator at $L=2\beta+100c_0n$. Compression leaves
$L'=L-2n-1$. The size overhead $Q$ in
Theorem~\ref{pke-from-three-xors:obf:thm:io} satisfies
$Q\le2^{25c_0n}$ and $(2^\beta+1)Q\le2^{L'}$.
Adjacent thresholds agree off a single path and give the same
leaf output. Summing the cost of the $2^l$ path changes therefore
gives advantage at most $2^lQ\,2^{-L'}\le2^{l-\beta}$ at size
$2^\beta$. This proves the lemma.
\end{proof}

\subsection{A long list with a common binary secret}\label{sec:list}

Brakerski et al.~\cite{BLP13} and Micciancio~\cite{Mic18} give
reductions to binary-secret LWE. Here we give a direct calculation
for the longer list we need, allowing the error
distribution to change. The secret bits that select one of two
residues at each position of a table row will also form part of the
hidden input in the hint experiment. All matrix products in this
subsection are over $\Z_q$.

\begin{lemma}\label{lem:list}
Take $d,\ell,m,B$ from Assumption~\ref{ass:lwe}, set $p=m-1$ and
let $J\le 2^{B/16}$. Choose $k\gets\bits^p$ uniformly. For
$r\in[J]$ independently draw a uniform row $c_r\in\Z_q^{1\times p}$
and an integer $\xi_r$ distributed as the sum of $p+1$ independent
errors truncated to $[-d^2,d^2]$. Put
\begin{equation}\label{eq:list}
 t_r=c_r k+\xi_r\bmod q.
\end{equation}
The list $((c_r,t_r))_{r\in[J]}$ is indistinguishable from uniform
at level $\lfloor B/4\rfloor$. Moreover $|\xi_r|\le md^2<q/8$
for every row.
\end{lemma}

\begin{proof}
We first use the untruncated error law. In this proof $A$ is written with samples in columns. Draw a common uniform
matrix $A\in\Z_q^{d\times p}$. For each row draw a fresh uniform
$s\in\Z_q^d$ and independent error rows $e,f$ of length $p$
and scalar error $g$. Consider the transformation
\begin{equation}\label{eq:transform}
 w=s^\top A+e,\qquad
 c=w+f,\qquad t=wk+f(\mathbf{1}-k)+g ,
\end{equation}
where $\mathbf{1}$ is the all-ones column. We release only $(c,t)$
for each row. Replacing the $J$ rows $w$ by independent uniform
rows costs at most $J2^{-B}$ by~\eqref{eq:lwe-fe}. For each
comparison, use the challenge matrix for all rows, sampling all
other secrets independently. With $w$ uniform, $c$ is uniform
independently of $f,g,k$ and
\[
 t-ck=f(\mathbf{1}-2k)+g.
\]
Symmetry of each error gives the untruncated list law.

We next show that the original output of~\eqref{eq:transform}
is close to uniform. For each $i$ with $k_i=0$ interchange $e_i$
and $f_i$. This preserves their joint distribution. After this interchange the noise in
$t$ is $e\mathbf{1}+g$, since the terms indexed by zero bits of $k$ now use $e_i$. Thus
\[
 (c,t)=s^\top[A\mid Ak]+(f,g)+(e,e\mathbf{1}).
\]
Here $k$ occurs only through $Ak$. For distinct binary columns
$k,k'$ at least one entry of $k-k'$ is a unit. Thus
$\Pr_A[Ak=Ak']=q^{-d}$. For a uniform $u\in\Z_q^d$ independent of
$A$ this gives
\[
 \Delta((A,Ak),(A,u))\le \tfrac12\sqrt{q^d\,2^{-p}}.
\]
Indeed, the collision bound gives expected squared $\ell_2$
distance from uniform at most $2^{-p}$, and Cauchy--Schwarz
converts this into the displayed estimate. We replace this
\emph{one} column before generating any of the $J$ rows.

Now $[A\mid u]$ is a uniform matrix with $m$ columns. A second
row-by-row hybrid using~\eqref{eq:lwe-fe} makes
$s^\top[A\mid u]+(f,g)$ uniform at cost $J2^{-B}$. The independent
additive shift $(e,e\mathbf{1})$ preserves that law. Each test
includes $J\poly(d)$ overhead, within $2^B$ at the asserted size.
For each comparison we can fix all independent side coins and
then average the bound. The untruncated side errors enter only
through their residues modulo $q$, so every fixing gives a finite
circuit. The truncation in the statement has cost at
most $Jm2^{-\Omega(d^2)}$. Since $p=4(d+1)\ell-1$ and $B=o(d)$,
the sum of these errors, the two hybrid costs and the statistical
distance above is at most $2^{-\lfloor B/4\rfloor}$ for large $d$.
The support bound follows from $m=O(d\log d)$ and $q=d^8$.
\end{proof}

\subsection{Modular pads and hints from the list}\label{sec:table}

Fix either scale in~\eqref{eq:scales}. In this subsection assume
$\omega N,y=o(B)$ and $\log d=o(v)$, as verified in
Section~\ref{sec:params}. In particular $K+1\le 2^v$.
The decoder $D_q$ of~\eqref{eq:modpad} returns the bit whose
center $0$ or $q/2$ is closer modulo $q$, taking value one at
$q/4$ and zero at $3q/4$.

\head{Modular pads}
Use Lemma~\ref{lem:list} with $J=2^{\omega N}$ and $p=K$.
For each address $r$ draw a fresh fair bit $\mu_r$, put
$t'_r=t_r+(q/2)\mu_r$, and define
\[
 S_i(e,r)=[i=1]\,t'_r-c_{r,i}e\pmod q
 \qquad(i\in[K],\ e\in\bits).
\]
On the true key the sum in~\eqref{eq:modpad} is
$t'_r-c_r k=\xi_r+(q/2)\mu_r$. Thus the output equals $\mu_r$
for every choice of the noise in its support. The law of $(k,S)$
is invariant under permutations of the rows since the rows are
independent and identically distributed given $k$.

To compare $(S,\mu)$ with $(S,U_J)$, replace the original
list by uniform rows before shifting. Each shifted row is then
uniform even conditional on $\mu$, so we can replace the exposed
bits by fresh bits. Reverse the list comparison, keeping the
fresh bits separate. Computing all tables and their one-hot
encodings costs $J\poly(d,q)$ gates. Both comparisons fit at
level $\lfloor B/4\rfloor$ for tests of size
$2^{\lfloor B/8\rfloor}$ since $\omega N=o(B)$ and
$\log d=o(B)$. For each row use a fresh $r_d$-bit tape for the
entire $m$-coordinate sampler of Section~\ref{sec:gen} and sum its
coordinates over the integers. Rounding the joint distribution may
correlate coordinates within a row. The comparison with the exact
product law costs $2^{-\Omega(d)}$ per row, and summation cannot
increase this distance. The support bound and permutation symmetry
still hold. Including this change on both sides, the total gap is at most
\[
  2\cdot 2^{-\lfloor B/4\rfloor}+2J\,2^{-\Omega(d)}
       \le 2^{-\lfloor B/8\rfloor}.
\]

\head{Hints}\label{sec:hints}
Fix $h\in\{v,y\}$ and write $M=2^h$. Take $J=M^2$ rows, one
per label bit. Let the hidden input be
\[
 x=(\theta,k,0,\ldots,0)\in\bits^M,
 \qquad x_i=b_i+p_i^\top k ,
\]
where $\theta$ is an independent fair bit. Here $b_1=\theta$,
all other $b_i$ are zero, and $p_i$ is a coordinate vector on
the secret positions and zero elsewhere. The equality holds over
the integers. We use the affine message translation of Applebaum
et al.~\cite{ACPS09} to encode the selected label bit without knowing $k$.
Sample \emph{both} labels in every pair independently
and uniformly. For bit $j$ of pair $i$, denote the two sampled
bits by $y_0,y_1$ and define
\begin{equation}\label{eq:hint}
 D=\tfrac q2(y_1-y_0),\qquad
 c'=c-Dp_i^\top,\qquad t'=t+\tfrac q2 y_0+Db_i.
\end{equation}
Here $(c,t)$ is the row assigned to $(i,j)$. Hardwire only the
translated pairs $(c',t')$ in the description of $f$. On input
$x'$ the circuit extracts the proposed secret $k'$ from its
designated substring and outputs $D_q(t'-c'k')$
at that position. In particular the circuit ignores its first
input bit. The reduction can construct the description without
knowing $k$.

With the real list, the phase at the hidden input satisfies
\[
 t'-c'k=\xi+\tfrac q2 y_0+D(b_i+p_i^\top k)
        =\xi+\tfrac q2 y_{x_i}\pmod q .
\]
This recovers the active bit exactly. Moreover, conditional on
$x$, all labels and all noises, the $c'$ are independent uniform
rows. Each $t'$ is then determined by $c'$, the secret, the noise
and the active bit alone. Hence conditional on $x,f$ the unused
labels are still independent and uniform. The resulting view
is a mixture of legal hint instances.

With uniform rows, translation preserves uniformity even conditional
on all sampled labels and $\theta$. The entire solver input is
independent of $\theta$. A solver with the stated worst-case
guarantee would therefore distinguish the lists by testing whether
its answer equals $\theta$. The $M^2$ modular dot products and
their constants cost $M^2\poly(d)<M^3$ slots. Writing the padded
description takes $\poly(M,d)$ time. Since $h=o(B)$, the test
fits within Lemma~\ref{lem:list} at solver level $\lfloor B/8\rfloor$,
contradicting its bound. This proves both hint conditions.

\subsection{Parameters for small programs}\label{sec:params}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
Fix a rational $r>1/\rho$. Take $d=d_4(T^r)$ and
$\beta=2T+2$. Then $B=\Theta(T^{r\rho})$, so $T=o(B)$.
The choice in~\eqref{eq:params} gives
\[
 \log(\omega n_1)=(4E+1)j=(\log d)^{3/4+o(1)},
 \qquad \omega n_1=d^{o(1)}=T^{o(1)} .
\]
To see where the exponent enters, fix $\rho$ before taking
$T$ large. With $D=\log d$, the floor in $B$ gives
\[
 \frac{\omega n_1}{B}\le 2^{1+(4E+1)j-\rho D}=o(1),
 \qquad
 \frac{T}{B}=O(T^{1-r\rho})=o(1).
\]
Here $j=o(D)$ and $E$ is absolute. At both scales $N\le n_1$,
$v\ge\lfloor U^2/(8j)\rfloor$ grows faster than $D$, and
$v\le y=(W+1)z\le\omega N$, since $W=O(D)$ and $N=Uz$.
Consequently, for all sufficiently large $T$, simultaneously at
both scales,
\[
 \max\{\omega N,2v,2y\}\le\lfloor B/16\rfloor,\qquad
 L_z\le a(2T+2+n_1)+c^*\omega n_1\le\lfloor B/8\rfloor .
\]
The first bound covers the list of $2^{\omega N}$ rows for the
pads and the $2^{2h}$ rows for each hint length $h\in\{v,y\}$.
The second gives both hypotheses of Lemma~\ref{lem:bridge} at
their required levels by Section~\ref{sec:table}. The threshold
for $T$ may depend on $\rho$ and $r$. Finally $m_0/\log T\to\infty$,
so the input length and every fixed polynomial bound on gates
and outputs fit below $2^{m_0}$.

Sample the common string independently, include it in the
obfuscation and run the algorithm of Lemma~\ref{lem:bridge}.
For each good string fix it in the test. Averaging over the
string and allowing for the exceptional event gives a gap
at size $2^T$ of at most
\[
                2^{l-\beta}+2^{-2^{m_0}}\le 2^{-T}.
\]
Only the second term is needed for simultaneous correctness.
Time and length are $2^{O(n_1)}=2^{T^{o(1)}}$.
\end{proof}

\subsection{Circuits of polynomial size}\label{sec:extend}
\begin{theorem}[Short inputs and a public topology]\label{thm:sio}
Fix $0<\rho<1$ and suppose Assumption~\ref{ass:lwe} holds at this
exponent. Let $b$ be a public bound with $b=\omega(\log\lambda)$ and
$b\le(\log\lambda)^{O(1)}$.
For a public topology of size $g=\poly(\lambda)$ with at most $b$ variable inputs,
there is a uniform obfuscator $\sio$ with simultaneous correctness error at most
$2^{-4b}$. For any two equivalent fillings its advantage against polynomial-size
circuits is at most $2^{-4b}$. The description length and circuit sizes of obfuscation
and evaluation are at most $g\,\lambda^{o(1)}$.
\end{theorem}
\begin{proof}
A circuit with no variable inputs can be evaluated once and its output published. Take
a topology with $1\le p\le b$ variable input bits, fixed gates, hardwired input slots
and designated outputs. Count input slots, gates and outputs in its size
$g=\poly(\lambda)$. Equivalent fillings of the slots must give the same answer on every
variable input. We may disclose the topology. Normalize fan-out as in
Section~\ref{sec:rows}. Set
\[
           T=20(b+\lceil\log(g+2)\rceil+1).
\]
Use Proposition~\ref{prop:small} at level $T$. For the local trees
and the garbling use $H_d$ with $d=d_4(T^r)$ for a fixed rational
$r>1/\rho$. The seed length is polynomial in $T$. Since
$B=\Theta(T^{r\rho})$ and $T=o(B)$,~\eqref{eq:hbound} bounds the
advantage at size $2^T$ by $2^{-T}$ for all sufficiently large $T$.

\head{Obfuscation and evaluation}
Regard the topology as a public circuit on $(c,z)$, where $c$ is the filling and
$z\in\bits^p$ the argument. Draw three independent tree roots per wire. Use the values
of the first two trees at $z$ as the two seeds on that wire and the first bit of the
third tree value as its permutation. Form the following list of functions of $z$.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item One function for each row in~\eqref{eq:garble} or~\eqref{eq:copy}.
 \item One selected label for each bit of $c$ and each bit of $z$.
 \item One output permutation bit for each output tap.
\end{enumerate}
Each function needs a constant number of roots. A label uses at most one bit of $c$. A
row uses the public truth table and occurrence indices. Thus each function fits a
circuit of size $\poly(T)$, including room for threshold comparisons, two choices of a
fixed bit, punctured keys and one literal output. Use a common padded bound. Publish
the topology and an independent small obfuscation for each function in this order. The
evaluator runs all these programs at $z$ and evaluates the resulting garbling. Write
$V$ for the wire count and $J_*$ for the number of items. Both are $O(g)$.

\head{Equivalent fillings}
Use the threshold method of~\cite{lpst}. For two equivalent fillings $c_0,c_1$ and
threshold $a\in\{0,\ldots,2^p\}$, use $c_1$ for $z<a$ in binary order and $c_0$
elsewhere. Only selected constant labels use this test. At the two endpoints
introducing or removing the threshold syntax preserves the function of each item.

For one adjacent pair $a,a+1$, rewrite every item using its roots punctured at $a$ and
its actual hardwired value at $a$. Off this point use the identical test $z<a$ and the
same two choices of constant bits on both sides. Each rewrite preserves the item's
function. Apply Proposition~\ref{prop:small} one item at a time, keeping all other
obfuscations consistent with the roots. Its bound holds for every fixed choice of roots
and other coins.

Every use of a root is now through siblings or the literal at $a$. For each of the $3V$
roots in turn apply the joint replacement of Lemma~\ref{lem:joint}. Use one new tuple
of siblings and target for all occurrences of this root, computing every affected
literal from that same target. Other roots retain their current tuples. This costs at
most $p\,2^{-T}$ per root. After all replacements, the off-point data are independent
of the list of literals.

That list is one fresh garbling with the selected labels for $(c_0,a)$ on one side and
$(c_1,a)$ on the other. The circuit is public and the two outputs agree.
Lemma~\ref{lem:garble} gives the same simulated list on both sides. Insert it as the
literal data before obfuscating the item programs. Reverse the joint replacements and
equivalent rewrites on the second side. This proof supplies only one selected input for
each garbling.

\head{Cost}
The two endpoint comparisons and all adjacent comparisons give
\begin{equation}\label{eq:itemcost}
 \epsilon_O\le\big[2J_*+2^p(2J_*+6Vp+O(V))\big]\,2^{-T}
                    \le 2^{-4b},\qquad \eta\le J_*2^{-T}\le2^{-4b}
\end{equation}
eventually. The correctness bound is a union bound over programs, each already correct
on its entire domain outside its failure event. A single comparison, including the
other obfuscations, fits size $2^T$ for any polynomial-size observer since
$b/\log\lambda\to\infty$. The evaluator and the obfuscator each perform
$O(g)$ computations of cost $2^{T^{o(1)}}$, including the generation
of the item circuits. The same bound holds for bit length and circuit
size. For a fixed topology the connections to the roots are fixed,
wire addresses take $O(\log(g+2))$ bits, and any polynomial overhead
in $T$ per item is absorbed in $2^{T^{o(1)}}$.
Since $T\le(\log\lambda)^{O(1)}$, we have
$T^{o(1)}=o(\log\lambda)$. The cost per item is $\lambda^{o(1)}$.
\end{proof}

A universal circuit gives the usual statement for equivalent circuits with the same
size, input and output bounds. Its topology is fixed and its private inputs describe
the gates and their wiring. For example, multiplexers can select each gate's two
parents from all earlier wires, with polynomial overhead. In the applications we can
use fixed topologies directly.

\clearpage
\section{Functional encryption for all circuits}\label{sec:fe}

We construct public-key functional encryption (FE) for Boolean
circuits with an arbitrary polynomial number of outputs. The two
programs in the construction have short inputs, but they may
generate long outputs. In particular, a program in a functional key
generates a complete garbling of the authorized circuit. We therefore
use the extension to polynomial-size topologies in
Theorem~\ref{thm:sio}.

\subsection{Security and compactness}\label{sec:model}

A functional key for $F$ allows its holder to compute $F(x)$ from a
ciphertext of $x$. We use indistinguishability security for the
message~\cite{ON10,BSW11}. The key may reveal the circuit $F$ and its
wiring.

\head{Syntax}
Let $\lambda$ be the security parameter and $n\ge1$ the message length.
The four algorithms have the following interfaces.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\Setup(1^\lambda,1^n)$ samples a public key $\pub$ and a
  master secret $\master$.
\item $\KeyGen(\master,F)$ samples a key $\keyF_F$ for a circuit
  $F\colon\bits^n\to\bits^{o(F)}$ with $o(F)$ output bits.
  Issuance is stateless and uses fresh coins on every invocation.
\item $\Encrypt(\pub,x;\sigma)$ produces a ciphertext $\ctFE$ for
  $x\in\bits^n$ using a fresh uniform tape $\sigma$.
\item $\Decrypt(\pub,\keyF_F,\ctFE)$ deterministically produces an
  output string. On malformed inputs the algorithms may return a
  fixed failure symbol.
\end{enumerate}
The message length, circuit sizes, output lengths and numbers of
requests may grow as arbitrary polynomials in $\lambda$. A scheme
is compact here if fixed polynomials in $\lambda,n$ bound setup,
public-key length, encryption and ciphertext length, independently
of every circuit for which a key will be issued.

\head{Simultaneous correctness}
Allow a polynomial number of requests for keys, where each request
may depend on the public key and all earlier answers. Except with
negligible probability over setup and issuance, every issued key
must satisfy
\[
  \Decrypt(\pub,\keyF_F,\Encrypt(\pub,x;\sigma))=F(x)
       \qquad\text{for all $x\in\bits^n$ and all tapes $\sigma$}.
\]
Thus a single event guarantees correctness for repeated uses of
the keys, including on encryptions chosen after seeing them.

\head{Adaptive security}
Fix an observer $\mathcal A$ and a side $\iota\in\bits$. The
experiment gives $\pub$ to $\mathcal A$ and answers functional-key
requests using $\KeyGen$. At a time of its choice $\mathcal A$
announces an ordered pair $(x_0,x_1)\in(\bits^n)^2$ and receives one
fresh encryption of $x_\iota$. It may continue requesting keys.
At the end it returns a bit. The experiment returns that bit if
exactly one challenge occurred and
\begin{equation}\label{eq:fe-legal}
       F(x_0)=F(x_1)\qquad\text{for every requested circuit $F$}.
\end{equation}
It returns zero otherwise. The equality is of complete output
strings and applies also to keys requested before the challenge.
Write $p_\iota$ for the probability that the experiment returns one.
The advantage is $\FEadv=|p_0-p_1|$. In the selective version the
observer fixes the pair before setup. Key queries remain adaptive.
In both versions the observer can run the public encryption
algorithm throughout the experiment.

\Needspace{11\baselineskip}
\begin{theorem}[Compact public-key FE]\label{thm:main}
Fix $0<\rho<1$. Under Assumption~\ref{ass:lwe} at exponent $\rho$,
the algorithms of
Section~\ref{sec:construction} satisfy simultaneous correctness and
have negligible advantage in the adaptive experiment for every
polynomial-size observer. Setup, public-key size, encryption and
ciphertext length are bounded by $\poly(\lambda+n)$. Key generation
and decryption cost $\poly(\lambda,n,|F|)$, where $|F|$ includes the
outputs of $F$. Setup takes no bound on the number of keys,
encryptions or colluding parties.

For selective challenge messages, a second parameter choice gives
public key, ciphertext and encryption circuit sizes
$O(n\,\poly(\lambda))$. In both cases the ciphertext has exactly
$b+n(1+\kappa)$ bits with the parameters of Section~\ref{sec:sizes}.
\end{theorem}

\subsection{The encryption and key algorithms}\label{sec:construction}

In the iO construction of Garg and Srinivasan~\cite[Figures~2--4]{GS16},
a public program generates a token and a key for deriving garbled input
labels. A functional key takes the token and produces a garbling.
We keep these two program inputs short. At each tag the sender now
gets two seeds per bit. A functional key uses its own identifier to
translate the selected seeds into labels for its own garbling.
Figure~\ref{fig:fe} illustrates this conversion for two keys.

\subsubsection{Ingredients and lengths}\label{sec:ingredients}

Use independent coins for the following components unless the
construction explicitly shares a value.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Sample a public map $G=G_A\colon\bits^a\to\bits^b$ as in
  Section~\ref{sec:gen}, with $b=2a$. Its value on a uniform
  seed is pseudorandom given the map.
\item Use the trees of Section~\ref{sec:joint} with $\kappa$-bit
  roots. Each output consists of a leaf seed expanded to a fixed
  length with $\mathsf{Expand}$. Trees $R$ and $S$ take $b$-bit
  tags. Write $P_k(j)$ for the tree with root $k$ on
  $\lambda$-bit identifiers $j$ and output length $h=\kappa+1$.
\item Use the garbling of Section~\ref{sec:rows}. For each $F$
  fix a normalization and an ordering of wires, occurrences,
  rows and output taps. If there are $V(F)$ normalized wires,
  the tape has $(1+2\kappa)V(F)$ bits. The table $T$ includes
  the output decoding information. The two input labels
  $\ell_{i,0},\ell_{i,1}$ at position $i$ each have $h$ bits.
\item Use $\sio$ from Theorem~\ref{thm:sio} on public topologies
  with at most $b$ variable input bits. Each invocation samples
  fresh coins and includes its evaluation data in its output.
  We write $\widehat C(z)$ for evaluation of $\widehat C=\sio(C)$.
\end{enumerate}

One root for $R$ is shared by the public encryption program and all
functional keys. At a tag $t$, parse its $n(1+2\kappa)$ output bits as
\begin{equation}\label{eq:bundle}
 R(t)=\big(\pi_i(t),k_{i,0}(t),k_{i,1}(t)\big)_{i=1}^{n}.
\end{equation}
Suppress $t$ when clear. The two seeds for position $i$ are indexed
by a bit called the \emph{color}. A bit value $v$ selects the outer
label
\begin{equation}\label{eq:outerlabel}
     L_{i,v}=(u,k_{i,u}),\qquad u=v\oplus\pi_i .
\end{equation}
The first subscript of $L_{i,v}$ gives the position and the second
gives the bit value. In contrast, the second subscript of $k_{i,u}$
is the color. This convention ensures that both the sender and every
recipient can locate the right seed. The inner labels $\ell_{i,v}$
belong to an individual garbling.

\subsubsection{Setup and encryption}

\head{$\Setup(1^\lambda,1^n)$}
Sample $G$ and the root of $R$ independently. Form a circuit $\Send$
with these constants. On input $\sigma\in\bits^a$ it computes
$t=G(\sigma)$, evaluates~\eqref{eq:bundle} and returns
$(L_{i,0},L_{i,1})_{i=1}^n$ in order of bit value. Set
$\widehat{\Send}=\sio(\Send)$ and return
\[
   \pub=(1^\lambda,1^n,G,\widehat{\Send}),\qquad
   \master=(1^\lambda,1^n,\operatorname{root}(R)).
\]
In particular, the public program takes the coins for generating
a tag. It has no input for specifying a tag directly.

\head{$\Encrypt(\pub,x)$}
Draw $\sigma\gets U_a$, set $t=G(\sigma)$, and evaluate
$\widehat{\Send}(\sigma)$. From each pair of labels select the
one indexed by $x_i$. Return
\begin{equation}\label{eq:ct}
              \ctFE=(t,(L_{i,x_i})_{i=1}^n).
\end{equation}
Discard the tape and the unselected labels. The message selection
uses ordinary multiplexers outside the obfuscation.

\subsubsection{Key generation and decryption}

\head{$\KeyGen(\master,F)$}
Draw an identifier $j\gets U_\lambda$ and a fresh root for $S$.
Its output at a tag has the tape length for $F$. Construct
$\Read_{j,F}$ with constants $j,F$ and the roots of $R,S$.
On input $t\in\bits^b$ it computes~\eqref{eq:bundle} and
\begin{align}
 (T,(\ell_{i,0},\ell_{i,1})_{i=1}^n)&=\Gar(F;S(t)), \label{eq:gc}\\
 D_{i,u}&=\ell_{i,u\oplus\pi_i}\oplus P_{k_{i,u}}(j)
       \quad(i\in[n],\ u\in\bits).\label{eq:wrapper}
\end{align}
The program returns $(T,(D_{i,u})_{i,u})$. Issue
\[
     \keyF_F=(F,j,\widehat{\Read}_{j,F}),\qquad
     \widehat{\Read}_{j,F}=\sio(\Read_{j,F}).
\]
Each issuance uses a new $j$, tree and obfuscation coins even for
a repeated request for $F$. Repeated evaluations of a single key
at the same tag return the same table and masked labels.

\head{$\Decrypt(\pub,\keyF_F,\ctFE)$}
Parse the ciphertext as $(t,(u_i,k_i)_{i=1}^n)$ and evaluate
$\widehat{\Read}_{j,F}(t)$. Recover the label
$\ell_i=D_{i,u_i}\oplus P_{k_i}(j)$ for each $i$. Evaluate the
garbled circuit on the table $T$ and labels $(\ell_i)_i$ and return
the decoded output.

\subsubsection{Correctness and program sizes}\label{sec:correct}

Assume that both obfuscations are correct on their entire domains.
The two programs use the same $R$ at the ciphertext tag. Consequently
$k_i=k_{i,u_i}$ and $u_i\oplus\pi_i=x_i$, which gives
\[
   D_{i,u_i}\oplus P_{k_i}(j)
       =\ell_{i,u_i\oplus\pi_i}\oplus P_{k_{i,u_i}}(j)\oplus P_{k_i}(j)
       =\ell_{i,x_i}.
\]
All labels therefore belong to the same garbling and encode the
same input $x$. Correctness of the garbling for every tape gives
$F(x)$. The identity continues to hold if tags or identifiers repeat.

For a polynomial bound $Q$ on the number of issued keys, let $\eta$
bound the simultaneous error of each obfuscation. Condition on the
history and private state just before each issuance, including the
circuit to be authorized and the constants for its program. The
new obfuscation has fresh coins, so the probability of failure at
that step is at most $\eta$. A union bound including the public
program gives $(Q+1)\eta$. There is no sum over inputs or tapes.

\head{Preparing the two topologies}
The proof will change how each program evaluates its trees at one
tag. We describe the padding explicitly so that each comparison
uses two fillings of one topology. Represent all private data by
hardwired input slots. Include a mode bit, an exceptional tag and
slots for the root and all $b$ sibling seeds of each tree used on
tags. For an ordinary evaluation, follow the path from the root.
For a punctured evaluation at a different tag, select the sibling
at the first differing bit and follow the remaining path. At the
exceptional tag the punctured version of $\Send$ returns a fixed
dummy string. The punctured version of $\Read$ returns a literal
string of its full output length from additional slots. The test
in $\Send$ compares the exceptional tag with $G(\sigma)$.
Set every unused slot, in particular each superseded root, to zero.
The public topology for a functional key can depend on $F$, which
is the same in both fillings.

\head{Program sizes}
For $\Send$ the generator and the path computation cost
$\poly(a,b,\kappa)$ gates. Expanding one leaf to
$n(1+2\kappa)$ bits takes $O(n)$ calls to the length-doubling
generator. Choosing the order of the two outer labels costs
$O(\kappa)$ per input bit. Thus even with padding, the size is
$O(n\,\poly(a,b,\kappa))$. For $\Read$ one also generates the
garbling tape, constructs the table and computes $2n$ pads on
$\lambda$-bit identifiers. Its size, including the literal slots,
is polynomial in $\lambda,n,b,\kappa,|F|$. The obfuscator incurs
a factor of $\lambda^{o(1)}$ for both topologies.

\subsection{Isolating a single tag}\label{sec:isolate}

We first prepare the public key and all functional keys for a
change at the challenge tag. The observer sees the code of every
obfuscation. Thus the change must be carried out in the programs
before obfuscation, including in keys issued before the challenge.
We use puncturing in the sense of Sahai and Waters~\cite{sw}.

Fix $\mathcal A$, a side $\iota$ and a polynomial upper bound $Q$
on the number of requests. Index the requests in order of issuance.
Write $F_s,j_s,S_s$ for the circuit, identifier and tree at request
$s$. The following errors include the cost of constructing the
rest of the experiment and running $\mathcal A$. For a varying
program size or output length use the largest bound required by
the experiment.
\begin{center}
\begin{tabular}{@{}lp{.77\linewidth}@{}}
\toprule
Symbol & Comparison\\ \midrule
$\eta$ & Failure of simultaneous correctness of $\sio$\\
$\epsilon_G$ & $(G,G(U_a))$ versus $(G,U_b)$\\
$\epsilon_O$ & Obfuscations of equivalent fillings of one topology\\
$\epsilon_R$ & One expanded value of $R$ or $S_s$ versus uniform given its punctured key\\
$\epsilon_P$ & $P_k$ versus a random function on at most $Q$ adaptive queries\\
$\epsilon_Y$ & One garbling with selected input labels versus its simulator\\
\bottomrule
\end{tabular}
\end{center}
For the two parts of the proof define
\begin{align}
 A_* &= \eta+\epsilon_G+2^{a-b}+(Q+1)(\epsilon_O+\epsilon_R)
             +\binom Q2 2^{-\lambda},\label{eq:firstcost}\\
 B_* &= n\epsilon_P+Q\epsilon_Y .\label{eq:secondcost}
\end{align}
Our goal is to pay $A_*$ once on each side of the security
experiment, regardless of the choice of messages.

\begin{lemma}[One shared collection of seeds]\label{lem:isolate}
For each side, even with adaptive choice of the challenge pair, the
probability of acceptance changes by at most $A_*$ upon making the
following modifications.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Draw a uniform tag $t_*\gets U_b$ before issuing the public
  key. Puncture the trees $R,S_s$ there in every program in which
  they occur. Use the same punctured key for $R$ throughout. On
  $G(\sigma)=t_*$ the public program gives the dummy answer.
\item Draw once an independent uniform string $R_*$ of the length
  in~\eqref{eq:bundle}. Compute the challenge ciphertext directly
  from $t_*,R_*$ and the requested message.
\item On issuing key $s$, draw an independent uniform garbling
  tape $\omega_s$. Use $R_*,\omega_s$ in place of $R(t_*),S_s(t_*)$
  in~\eqref{eq:gc}--\eqref{eq:wrapper}. Hardwire only the resulting
  table and masked labels as the answer at $t_*$.
  Abort with result zero on a repeated identifier.
\end{enumerate}
At all other tags the programs use the punctured trees to perform
the original computations.
\end{lemma}

\begin{proof}
We change the experiment in five steps. In every step the observer
receives the obfuscations of the programs specified for that step.

\head{Sampling the challenge}
Presample the challenge tape $\sigma$ independently of setup.
When the observer chooses its messages, compute the labels for
$x_\iota$ directly using $R(G(\sigma))$. Couple this experiment
with the original by using all the same coins. They agree whenever
the public obfuscation is correct on its entire domain, so this
change costs at most $\eta$.

The experiment now uses $\sigma$ only through $G(\sigma)$.
Replace this value by $t_*\gets U_b$. Given a generator challenge
$(G,y)$, a test chooses all the tree roots itself, creates the
public program with $G$ and answers all requests normally. At the
challenge it computes the outer labels from $R(y)$ and returns
$y$ with the selected labels. This test simulates the two experiments
on the two distributions of $y$ and costs $\epsilon_G$ in advantage.

\head{Puncturing the public program}
Replace the root of $R$ in $\Send$ by the puncture at $t_*$ and
use the dummy branch there. For each fixed map $G$,
\[
   \Pr[t_*\in{\rm im}(G)\mid G]
    = |{\rm im}(G)|\,2^{-b}\le 2^{a-b}.
\]
On the complementary event, every input $\sigma$ gives a tag
different from $t_*$. The two fillings of the public topology
therefore agree on every input. Fix the data determining these
fillings as advice to a test that uses the supplied obfuscation
in $\pub$ and runs the rest of the interaction, including key
generation from the full secret. Averaging the pointwise iO bound
costs $\epsilon_O$ on equivalent fillings. On the exceptional
event the absolute difference is at most one. This proves an
unconditional bound $\epsilon_O+2^{a-b}$. All subsequent games
continue to sample $t_*$ uniformly, without testing membership in
the image.

\head{Puncturing the functional keys}
For $s=1,\ldots,Q$ change request $s$ to use the punctures of
$R,S_s$ and the literal
\[
  W_s=\Read_{j_s,F_s}(t_*)
\]
computed by the original algorithm. For the moment this literal
uses the actual $R(t_*)$ and $S_s(t_*)$. The two programs agree at
$t_*$ by the definition of $W_s$ and everywhere else by puncturing
correctness. This holds for every choice of roots.

Two successive experiments have identical distributions up to the
moment of forming the obfuscation for request $s$. If this request
occurs, fix the preceding history, the private state, $F_s,j_s$ and
the root of $S_s$. The test supplies the challenged obfuscation
as part of the key and can then answer every further request.
The test includes any subsequent dependence of the challenge pair
on this key. Fresh obfuscation coins give a gap of at most
$\epsilon_O$ after averaging. A request that never occurs makes
no change. The sum is at most $Q\epsilon_O$.

\head{Replacing the missing values}
Write $R^{\setminus *}$ for the sibling list at $t_*$, and use
analogous notation for each $S_s$. At this point the experiment
requires the root of $R$ only through
\[
                (R^{\setminus *}, R(t_*)).
\]
Indeed, the public program and every functional key use the same
sibling list. The challenge ciphertext and the literals $W_s$
use the second component. No program contains the full root.

Fix $t_*$, which was drawn independently of $R$. Given a punctured
key and a candidate expanded value $w$, a reduction generates
the public program using this punctured key. For each request
it computes $W_s$ using $w$ in~\eqref{eq:wrapper}. This computation
produces \emph{both} colors and requires no knowledge of the
challenge messages. When the challenge occurs it also uses $w$
in~\eqref{eq:outerlabel}. Thus a single comparison replaces
$R(t_*)$ by $R_*$ in every use, at cost $\epsilon_R$.
The sibling list keeps its original law.

For each $s$, the only remaining uses of the corresponding root
are through $(S_s^{\setminus *},S_s(t_*))$. Its root is fresh
once $F_s$ is specified, so we may fix the preceding history and
the required tape length. Replacing the second component by a
uniform tape $\omega_s$ in the computation of $W_s$ costs
$\epsilon_R$ per issuance. These comparisons work whether the
challenge precedes or follows request $s$.

\head{Excluding repeated identifiers}
One can sample $Q$ independent identifiers before the interaction
and use them in order. Even with adaptive stopping, the probability
of a repetition is at most $\binom Q2 2^{-\lambda}$. Returning zero
on this event and adding all the costs proves~\eqref{eq:firstcost}.
\end{proof}

\subsection{Unrestricted key queries and adaptive messages}\label{sec:adaptive}

We now analyze the literals $W_s$. All other parts of the programs
can be generated without $R_*$ or the tapes $\omega_s$. The next
lemma fixes the input $x$ used in the challenge. We will apply it
to individual summands of the adaptive experiment.

\begin{lemma}[Fixed input]\label{lem:fixed}
Fix $x\in\bits^n$ as the challenge plaintext in the experiment
of Lemma~\ref{lem:isolate}. At cost at most $B_*$ in acceptance
probability one can sample the challenge pairs independently
and uniformly, and construct each literal $W_s$ using $x$ only
through $F_s(x)$. The comparison permits a test that checks a
fixed ordered pair of challenge messages and rejects any
inconsistent transcript.
\end{lemma}

\begin{proof}
Parse $R_*$ as in~\eqref{eq:bundle}. For a position $i$ let
$u_i=x_i\oplus\pi_i$, $\bar u_i=1-u_i$,
$k_i^+=k_{i,u_i}$ and $k_i^-=k_{i,\bar u_i}$. For fixed $x_i$
the correspondence
\[
       (\pi_i,k_{i,0},k_{i,1})\longleftrightarrow
       (u_i,k_i^+,k_i^-)
\]
is a bijection. Hence all the variables on the right are mutually
independent uniform, also across positions. We may sample them
before the first request. The challenge pairs are $(u_i,k_i^+)_i$.
Write $\ell^{(s)}$ for the labels of the independent target
garbling of $F_s$. The two entries at position $i$ in $W_s$ are
\begin{align*}
 D^{(s)}_{i,u_i}&=\ell^{(s)}_{i,x_i}\oplus P_{k_i^+}(j_s),\\
 D^{(s)}_{i,\bar u_i}&=\ell^{(s)}_{i,1-x_i}\oplus P_{k_i^-}(j_s).
\end{align*}

\head{Replacing one function for each unused color}
For each $i$ in turn replace $P_{k_i^-}$ by a fresh random
function from $\bits^\lambda$ to $\bits^h$. Use this function
consistently across all requests. For the comparison at $i$, the
reduction samples $u_i,k_i^+$ and all the other variables it
needs. Whenever a request occurs, the reduction queries its
function oracle at $j_s$ to form the second entry above. This
is the only place where it needs the hidden seed $k_i^-$.
In particular, the program contains the already masked label
in a literal, and all computations at other tags use punctured
keys independent of $R_*$. The oracle reduction can therefore
supply the entire obfuscated program to the observer. It need
only remember the values already used for any random functions
that it simulates itself. The total cost for the $n$ comparisons
is at most $n\epsilon_P$.

\head{Simulating one garbling for each request}
At any issuance reached without an abort, $j_s$ is a new input
to each random function. Its values are independent uniform
strings even given the earlier transcript and the fresh garbling.
XOR with the unused labels leaves exactly the same uniform law.
Hence the unused entries can be sampled directly, and the only
garbling data still required are the table and the selected
labels. Apply Lemma~\ref{lem:garble} once for each issued key.
Specifically, the new computation of $W_s$ is
\begin{align*}
  (\widetilde T_s,(\widetilde\ell_i)_i)
       &\gets\Sim(F_s,F_s(x)),\\
  \widetilde D^{(s)}_{i,u_i}
       &=\widetilde\ell_i\oplus P_{k_i^+}(j_s),&
  \widetilde D^{(s)}_{i,\bar u_i}&\gets U_h .
\end{align*}
Use independent coins for every uniform entry and for the
simulator. Store the resulting table and both entries per position
as the literal. This table is generated once at issuance, so every
evaluation of the program at $t_*$ is consistent.

For the comparison at request $s$, fix the history and the private
state up to the choice of $F_s,j_s$, including the active pairs.
The tape $\omega_s$ is independent of these data and is used only
to generate this garbling. A test given the table and selected
labels can form the literal, obfuscate the key program and continue
the interaction. Thus the cost of the $Q$ comparisons is at most
$Q\epsilon_Y$. The final experiment never uses $\pi_i$ or $k_i^-$.
It depends on $x$ in the key answers only through the specified
outputs, and its total cost is~\eqref{eq:secondcost}.
\end{proof}

\Needspace{7\baselineskip}
\begin{proposition}[Quantitative security]\label{prop:security}
The selective and adaptive advantages satisfy
\begin{equation}\label{eq:security}
 \operatorname{Adv}_{\rm FE}^{\rm sel}\le 2A_*+2B_*,
 \qquad
 \operatorname{Adv}_{\rm FE}^{\rm ad}\le 2A_*+2^{2n+1}B_* .
\end{equation}
\end{proposition}
\begin{proof}
For selective messages apply Lemmas~\ref{lem:isolate}
and~\ref{lem:fixed} on each side. Couple the final experiments
by using the same coins. The challenge ciphertext now consists
of the same tag and active pairs on both sides. On each admissible
request the two simulators receive identical inputs by
\eqref{eq:fe-legal}, so they give identical answers. Any violating
request can be rejected immediately with result zero. Induction
over the interaction gives equal final acceptance probabilities.

For adaptive messages first apply Lemma~\ref{lem:isolate} to the
entire experiment on each side. Let $p_\iota^*$ be the resulting
acceptance probability, with $|p_\iota-p_\iota^*|\le A_*$.
For $v=(v_0,v_1)\in(\bits^n)^2$ define
\[
 p_\iota^*(v)=\Pr[\text{the modified experiment accepts and
              the announced pair equals }v].
\]
Since acceptance requires exactly one challenge,
$p_\iota^*=\sum_v p_\iota^*(v)$. Each summand is an unconditional
probability.

Fix $v$ as advice to a test. It returns zero as soon as a requested
$F_s$ violates $F_s(v_0)=F_s(v_1)$, even before the challenge.
At the challenge it returns zero if the announced pair differs
from $v$. These extra stopping rules preserve exactly the event
counted by $p_\iota^*(v)$. A premature violation precludes an
accepting transcript with this pair, whatever the observer would
have done next. We can therefore use $x=v_\iota$ from the outset
in Lemma~\ref{lem:fixed}. The same coupling as in the selective
case gives a common simulated acceptance probability for this
summand. Hence $|p_0^*(v)-p_1^*(v)|\le 2B_*$ and
\[
  |p_0-p_1|
    \le 2A_*+\sum_{v\in(\bits^n)^2}|p_0^*(v)-p_1^*(v)|
    \le 2A_*+2^{2n+1}B_* .
\]
An individual reduction runs a single test for a fixed pair.
The sum appears only in the analysis.
\end{proof}

\head{Several encryptions}
Consider a polynomial number $J$ of left-or-right encryption
requests using one common side. Require~\eqref{eq:fe-legal} for
every pair and every requested key. In hybrid $r$ the first $r$
answers encrypt the right messages and the remaining answers
encrypt the left messages. A reduction comparing hybrids $r-1$
and $r$ uses its single challenge at request $r$. It encrypts all
other messages publicly on their prescribed sides and forwards
all key requests. It checks admissibility for each new query
against all earlier ones of the other kind. If fewer than $r$
requests occur, these paths have the same weight in the two
hybrids. The reduction can return zero on them. If a challenge
is required, submit an identical dummy pair in the adaptive game
and ignore the reply. In the selective game commit before setup
to the $r$th pair from the fixed list and use that pair even on
an early stop, again returning zero. Summing the gaps costs a factor of at most $J$.

\subsection{Parameters and proof of Theorem~\ref{thm:main}}\label{sec:sizes}

We use two dimensions because the terms of~\eqref{eq:firstcost}
and~\eqref{eq:secondcost} have different accuracy requirements.
Only the second group of terms must absorb the number of ordered
message pairs. These terms concern seeds, masks and garbling
coins, all of which are generated inside the programs. Increasing
their lengths does not increase the number of variable inputs to
either program.

Fix a rational $u>1/\rho$ and put $L=\lceil\log(\lambda+2)\rceil$.
The same exponent $u$ suffices for both dimensions. We use $L^u$
to keep the tag short and a polynomial in the security parameter
and message length for the long seeds. With $a_d,k_d$ as
in~\eqref{eq:seedlengths}, set the parameters as follows.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Use & Parameters\\
\midrule
Public map $G_A$ & $d_{\rm tag}=d_4(L^u)$, $a=a_{d_{\rm tag}}$, $b=2a$\\
Identifier $j$ & $\lambda$ independent uniform bits per issuance\\
Trees $R,S,P$ and garbling of $F$ & $H_D$, $\kappa=k_D$, $h=1+\kappa$\\
Selective challenge & $D=d_4((\lambda+2)^u)$\\
Adaptive challenge & $D=d_4((\lambda+n+2)^u)$\\
Obfuscation of each topology & Theorem~\ref{thm:sio} with its own $g$ and common $b$\\
\bottomrule
\end{tabular}
\end{center}
The inner trees and garblings of the obfuscator itself use the
local parameters in Section~\ref{sec:extend}. All common strings
required by that construction are sampled as part of the individual
obfuscations and included with them.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We verify the costs of the preceding comparisons, then the
efficiency claims.

\head{Short inputs}
At dimension $d_{\rm tag}$ the LWE level and the tag length satisfy
\[
  B_{\rm tag}=\Theta(L^{u\rho}),\qquad
  b=2a_{d_{\rm tag}}=L^{u+o(1)} .
\]
Indeed $d\ell\le a_d=O(d(\log d)^2)$ by~\eqref{eq:seedlengths}.
Since $u\rho>1$ and $u>1$, both $B_{\rm tag}$ and $b$ grow
faster than $L$. Section~\ref{sec:gen} therefore gives
$\epsilon_G\le 2^{-\Omega(L^{u\rho})}$ for tests of any fixed
polynomial size in $\lambda$. The image term is $2^{-b/2}$.

Both variable input lengths $a$ and $b$ are polylogarithmic.
The topologies in Section~\ref{sec:correct} have polynomial size
in $\lambda$ for any fixed polynomial bounds on $n,|F|$.
Applying Theorem~\ref{thm:sio} with the common bound $b$ gives
$\eta,\epsilon_O\le 2^{-4b}$ for each topology. In particular
$(Q+1)\eta$ is negligible, proving simultaneous correctness.

\head{Long seeds}
Set $M=\lambda+2$ for the selective case and $M=\lambda+n+2$
for the adaptive case. At dimension $D$ the level is
$\Theta(M^{u\rho})$. For an observer making at most $Q$ queries,
let $V$ bound the number of normalized wires of any queried
circuit. Put
\[
  L_{\max}=(1+2\kappa)\max\{n,V\}.
\]
This bounds the length of every expanded value of $R$ or $S_s$.
The estimates in Sections~\ref{sec:joint} and~\ref{sec:rows} give
\begin{align*}
  \epsilon_R &\le (2b+\lceil L_{\max}/\kappa\rceil)\epsilon_H(D),\\
  \epsilon_P &\le Q(\lambda+\lceil h/\kappa\rceil)\epsilon_H(D),\\
  \epsilon_Y &\le V\lceil 4h/\kappa\rceil\epsilon_H(D).
\end{align*}
For each fixed observer all these factors are polynomial in
$\lambda+n$. This includes the cost in a test of generating the
obfuscations containing a challenged value. By~\eqref{eq:hbound}
the sum of the three errors is at most
$\poly(\lambda+n)\,2^{-\Omega(M^{u\rho})}$.

Combining the two scales with the identifier collision bound
makes $A_*$ negligible in both cases. In the selective case $B_*$
is negligible. For the adaptive case,
\[
       2^{2n+1}B_*\le
         \poly(\lambda+n)\,2^{2n+1-\Omega((\lambda+n+2)^{u\rho})}
\]
is negligible because $u\rho>1$ and $2n+1\le 2M$.
Thus both security claims follow from Proposition~\ref{prop:security}.

\head{Compactness}
The seed length is $k_D=O(M^{2u}(\log M)^2)$. The public map
has size $\poly(\log\lambda)$. In the selective case $D$ depends
only on $\lambda$, so the bound for $\Send$ in
Section~\ref{sec:correct} is $O(n\,\poly(\lambda))$. In the
adaptive case the bound is $\poly(\lambda+n)$. The obfuscation
overhead of Theorem~\ref{thm:sio} preserves these bounds. The
additional cost of encryption is one evaluation of $G$ and
$n$ selections on $h$-bit strings. The functional key and its
evaluation are polynomial in $\lambda,n,|F|$.
Finally,~\eqref{eq:ct} contains a $b$-bit tag and $n$ pairs of
one color and one $\kappa$-bit seed. Neither the algorithms
nor the ciphertext need to encode $Q$ or $V$.
\end{proof}

\Needspace{20\baselineskip}
\section{Fully homomorphic encryption}\label{sec:fhe}
\begingroup
\newcommand{\fhelink}{\mathsf{Link}}
\newcommand{\fhedigits}{\mathsf{digits}}

Gentry's bootstrapping method~\cite{Gen09} allows an evaluator to move
from one key to the next using an encryption of the old secret key
under the new public key. We follow the idea of compressing this chain
by obfuscation~\cite{CLTV15}, in the form described by Bitansky and
Solomon~\cite[Section~1.2]{BS23}. Lin and Tessaro~\cite{LT17} observe
that the program takes only a level number. Branco et
al.~\cite[Section~4.1]{BDJ25} implement the chain using obfuscation
for identical pseudorandom functions. Here we use short-input iO. We choose the index length so that the chain
exceeds every polynomial in the security parameter, while the
obfuscator of Proposition~\ref{prop:small} can still handle an entire
link. This application uses the small-program case of
Section~\ref{sec:lwe} directly.

\begin{theorem}[Fully homomorphic encryption]\label{thm:fhe}
Fix $0<\rho<1$ and $\varepsilon>0$. Under Assumption~\ref{ass:lwe}
at exponent $\rho$ there is a compact public-key fully
homomorphic encryption scheme in the plain model, IND-CPA secure
against nonuniform polynomial-size adversaries. Key generation takes
only $1^\lambda$. For every polynomial size bound, except with
negligible probability over key generation, evaluation is correct
simultaneously for all Boolean circuits of that size or smaller,
all inputs and all encryption coins.
The ciphertext of each fresh or evaluated bit has length
$O_{\rho,\varepsilon}((\log\lambda)^{1/\rho+\varepsilon})$.
\end{theorem}

\head{Syntax and correctness}
The public key includes all data needed for evaluation. For
$(\pub,\mathsf{sk})\gets\KeyGen(1^\lambda)$, encrypt a string $x$
one bit at a time. Write $\Encrypt(\pub,x;\xi)$ for the resulting
list of ciphertexts with coins $\xi$. The deterministic algorithm
$\Ev$ returns one ciphertext per output bit of its input circuit,
and $\Decrypt$ acts componentwise. For each polynomial $p$ we require
that, except with negligible probability over key generation,
\begin{equation}\label{fhe:correctness}
 \Decrypt\bigl(\mathsf{sk},
     \Ev(\pub,C,\Encrypt(\pub,x;\xi))\bigr)=C(x)
\end{equation}
holds for every Boolean circuit $C$ of size at most $p(\lambda)$,
every input $x$ of the appropriate length and every $\xi$.
The time to evaluate is polynomial in $\lambda$ and $|C|$.
Compactness means that the length and decryption cost of one output
ciphertext are bounded by fixed polynomials in $\lambda$, independently
of $C$.

\head{Security}
In experiment $\iota\in\bits$, the adversary receives $\pub$ and
chooses two equal-length messages $x_0,x_1$. Given a fresh
$\Encrypt(\pub,x_\iota)$, it returns a bit. Its IND-CPA advantage
is the absolute difference in acceptance probabilities between
the two experiments. The adversary can run both encryption and
evaluation throughout. In particular, its view includes the code of
the obfuscated program, and it may evaluate it at indices far beyond
the depth of any circuit it can compute.

\subsection{Parameters and key material}\label{fhe:params}

Choose rationals $\tau$ and $r$ such that
\[
  \tau>1,\qquad r>1/\rho,\qquad \tau r<1/\rho+\varepsilon .
\]
First choose $r$ strictly between $1/\rho$ and
$1/\rho+\varepsilon$. Then the interval $(1,(1/\rho+\varepsilon)/r)$
for $\tau$ is nonempty. Put
\begin{equation}\label{fhe:parameters}
 L=\lceil\log(\lambda+2)\rceil,\quad
 b=\lceil L^\tau\rceil,\quad D=2^b-1,\quad
 T=4b,\quad d=d_4(T^r).
\end{equation}
There are $D$ transitions, indexed by the nonzero $b$-bit strings.
Encryption starts at level zero. Use the parameters $\ell,q,m,B$ from
Assumption~\ref{ass:lwe} at dimension $d$. Write
\[
  N=(d+1)\ell,\qquad t=d\ell,\qquad \kappa=k_d,
\]
where $k_d$ is defined in~\eqref{eq:seedlengths}. Thus $m=4N$.
Here $N$ is the bit length of a ciphertext vector, $t$ is that of a
secret key at a single level and $\kappa$ is the number of coins
needed to generate a key pair.

The three strict inequalities on $\tau,r$ serve different purposes.
Since $b/L\to\infty$, $D$ exceeds every polynomial in $\lambda$
eventually and $2^{-b}$ is negligible. At level $T=4b$,
Proposition~\ref{prop:small} costs $2^{T^{o(1)}}=\lambda^{o(1)}$
because $T$ is a fixed power of $L$ up to a constant factor.
Since $r\rho>1$, we have $B=\Theta(T^{r\rho})$ and $T=o(B)$.
This leaves enough security for the tree and link comparisons.
The upper bound on $\tau r$ controls the length of one ciphertext.

\head{Vector ciphertexts}
Parse a $\kappa$-bit tape into a matrix $A$, a secret $s$ and an
error tape as in Section~\ref{sec:gen}. Form
\[
  P=[-A\mid As+e]^\top\in\Z_q^{(d+1)\times m},
  \qquad w=(s^\top,1)^\top,\qquad w^\top P=e^\top .
\]
The public key at this level is $P$ and the secret key is $s$.
The sampler ensures $\|e\|_\infty\le d^2$ on every tape. On a
uniform tape the error distribution has statistical distance at most
$\delta_{\rm sam}=2^{-\Omega(d)}$ from the Gaussian product in the assumption.
Let $h$ be the last standard basis vector of $\Z_q^{d+1}$.
Encrypt $\mu\in\bits$ using fresh uniform $\zeta\in\bits^m$ by
\begin{equation}\label{fhe:vector}
  c=P\zeta+\mu(q/2)h .
\end{equation}
Call $w^\top c$ the \emph{phase} of $c$. For even $a$, define
$\delta_a(u)$ to be the bit whose center in $\{0,a/2\}$ lies closest
to $u$ modulo $a$, breaking ties toward zero. We use circular distance,
so the distance between $u$ and $v$ is
$\min_{k\in\Z}|u-v-ka|$. Decryption returns $\delta_q(w^\top c)$.
For a fresh ciphertext,
\[
  w^\top c=\mu q/2+e^\top \zeta\pmod q,\qquad |e^\top \zeta|\le md^2.
\]
At later levels we only require that the phase be within $q/16$
of the proper center. This leaves room for rounding in the next gate.

\head{Encrypting the preceding secret}
For $v\in\Z_q^k$ write $\fhedigits(v)$ for its $k\ell$ bits, coordinate
by coordinate and least significant bit first, using representatives in
$[0,q-1]$. Define
\[
 G=I_{d+1}\otimes(1,2,\ldots,2^{\ell-1})\in\Z_q^{(d+1)\times N},
 \qquad G^{-1}(z)=\fhedigits(z)\in\bits^N .
\]
The notation $G^{-1}$ denotes a particular binary decomposition,
so $GG^{-1}(z)=z$ in $\Z_q^{d+1}$.

A link uses a tape $\sigma$ of length $R=\kappa+tmN$. Its first
$\kappa$ bits give a new key pair $(P,s)$, with $s=s(\sigma)$.
Parse the remaining bits into $t$ matrices $R_j\in\bits^{m\times N}$.
For $x\in\bits^t$, set
\begin{equation}\label{fhe:link}
 \fhelink(\sigma,x)=(P,X_1,\ldots,X_t),\qquad
 X_j=PR_j+x_jG.
\end{equation}
In an honest link $x=\fhedigits(s_{\mathrm{old}})$. We use the
matrix ciphertexts of~\cite{GSW13,AP14} as encrypted selectors.
Indeed, for any vector $z$, with $y=G^{-1}(z)$,
\[
 w^\top X_jy=x_jw^\top z+e^\top R_jy\pmod q.
\]
Thus $X_jy$ has phase close to zero if $x_j=0$ and close to the
phase of $z$ if $x_j=1$. The matrices occur only in the link.
Each wire still carries a single vector.

\begin{lemma}[Privacy of a link]\label{fhe:privacy}
Let $(x,Z)$ be arbitrary data independent of a uniform tape $\sigma$.
Given $(x,Z)$, the distinguishing advantage between
$\fhelink(\sigma,x)$ and $\fhelink(\sigma,0^t)$ is at most
\[
  \epsilon_{\mathrm{link}}=2(2^{-B}+\delta_{\rm sam})+tN\,2^{(N-m)/2}.
\]
For a single vector ciphertext under an independently generated key,
the IND-CPA advantage is at most
$\epsilon_{\mathrm{enc}}=2(2^{-B}+\delta_{\rm sam})+2^{(N-m)/2}$.
Both bounds hold for tests of size $2^{B/2}$ for sufficiently large $d$.
\end{lemma}
\begin{proof}
Fix $x,Z$. Replacing $P$ by a uniform matrix changes the acceptance
probability by at most $2^{-B}+\delta_{\rm sam}$. Indeed, given an LWE
challenge $(A,u)$, the reduction forms $[-A\mid u]^\top$, samples
the $R_j$ independently and computes all the $X_j$ itself.
Transposition and negating $A$ preserve uniformity. On the LWE side,
the only change is the sampler error $\delta_{\rm sam}$ for the entire key.
The additional work is polynomial in $d$ and fits in the difference
between the size bounds $2^{B/2}$ and $2^B$.

Suppose now that $P$ is uniform. If two binary columns $\zeta,\zeta'$ differ,
their difference contains a unit modulo $q$. Conditioning on all
other columns of $P$ leaves one independent uniform column, so
$\Pr_P[P\zeta=P\zeta']=q^{-(d+1)}=2^{-N}$. Write $p_P$ for the distribution
of $P\zeta$ for a uniform binary $\zeta$, and $U$ for the uniform distribution
on $\Z_q^{d+1}$. With independent $\zeta,\zeta'$,
\begin{align*}
 \mathbb E_P\sum_z(p_P(z)-2^{-N})^2
 &=\Pr_{P,\zeta,\zeta'}[P\zeta=P\zeta']-2^{-N}\\
 &=2^{-m}+(1-2^{-m})2^{-N}-2^{-N}\le 2^{-m}.
\end{align*}
Cauchy--Schwarz over the $2^N$ possible outputs and then over $P$
gives $\mathbb E_P\Delta(p_P,U)\le\tfrac12\,2^{(N-m)/2}$.

The $tN$ columns making up all the $PR_j$ use the same matrix $P$.
Conditional on that matrix, the columns are independent. Changing
one column at a time and then averaging gives
\[
 \mathbb E_P\Delta(p_P^{\otimes tN},U^{\otimes tN})
 \le tN\,\mathbb E_P\Delta(p_P,U)
 \le \tfrac{tN}{2}\,2^{(N-m)/2}.
\]
Adding the columns of $x_jG$ preserves the independent uniform law.
Reverse the comparisons with $x=0^t$ and average over $x,Z$.
This proves the first assertion.

For~\eqref{fhe:vector}, the reduction gives the adversary $P$ before
receiving its two bits. Conditional on $P$ and the adversary's state
at that point, adding either message offset to $P\zeta$ preserves its
distance from uniform. Applying the same estimates with one column
on each side proves the second assertion.
\end{proof}

\subsection{Evaluating a gate under the next key}\label{fhe:refresh}

Consider a binary gate $f$ with input ciphertexts $c,c'$ under
$s_{\mathrm{old}}$. The evaluator first expresses the gate value
as a lookup in a table whose address is a linear function of the
old secret bits. It then uses the link matrices to carry out that
lookup under the new key.

\begin{lemma}[Gate evaluation]\label{fhe:gate}
Suppose both input phases are within $q/16$ of the centers for their
respective bits $\mu,\mu'$. Given $c,c'$ and an honest link to the
next key, the following algorithm returns a ciphertext with phase
within $tmNd^2\le q/16$ of $(q/2)f(\mu,\mu')$ for all sufficiently
large $d$. It takes time polynomial in $d,\ell$.
\end{lemma}
\begin{proof}
\textbf{Computing the offsets.}
Write $x=\fhedigits(s_{\mathrm{old}})$ and
$w_{\mathrm{old}}=(s_{\mathrm{old}}^\top,1)^\top$.
In $(\mathbb R/\Z)^2$ the two normalized phases are
\[
  \frac{(w_{\mathrm{old}}^\top c,w_{\mathrm{old}}^\top c')}{q}
   =\alpha_0+\sum_{j=1}^t x_j\alpha_j,
\]
where all coefficients on the right are public. Explicitly,
\[
  \alpha_0=\frac{(c_{d+1},c'_{d+1})}{q},\qquad
  \alpha_{(a-1)\ell+k+1}=\frac{2^k(c_a,c'_a)}{q}
  \quad(1\le a\le d,\ 0\le k<\ell).
\]
Set $M=64(t+1)$ and compute $a_j=\lfloor M\alpha_j+1/2\rfloor\bmod M$
coordinatewise for $0\le j\le t$. Define the address
$z_*=a_0+\sum_{j=1}^t x_j a_j\in\Z_M^2$. The evaluator knows the
offsets $a_j$ but need not know $z_*$. Since the factors $2^k$ were
included before rounding, each rounding error is multiplied by at
most one. In either coordinate the distance between $z_*/M$ and the
normalized phase is at most $(t+1)/(2M)=1/128$. It follows that
\[
 \bigl(\delta_M((z_*)_1),\delta_M((z_*)_2)\bigr)=(\mu,\mu'),
 \qquad\text{since}\qquad 1/16+1/128<1/4 .
\]

\head{Computing the lookup}
For $z=(z_1,z_2)\in\Z_M^2$ let
$g(z)=f(\delta_M(z_1),\delta_M(z_2))$.
Initialize a table of vectors by $C_0(z)=(q/2)h\,g(z)$.
For $j=1,\ldots,t$, compute all entries of a new table from the
previous one. At address $z$ take $u=C_{j-1}(z)$,
$v=C_{j-1}(z+a_j)$ and set
\begin{equation}\label{fhe:update}
 C_j(z)=u+X_j G^{-1}(v-u).
\end{equation}
Return $C_t(a_0)$. This is a controlled multiplexer as in
TFHE~\cite{CGGI20} applied at each entry. As in the FHEW
accumulator~\cite{DM15}, the encrypted bit determines whether
to shift. Here the table consists of explicit LWE vectors indexed
by two coordinates, and the same bit selects $z$ or $z+a_j$
at every entry.

\head{Phase invariant}
For $y=G^{-1}(v-u)$, the phase under the new key satisfies
\begin{align}
 w^\top C_j(z)
 &=w^\top u+x_j w^\top Gy+e^\top R_j y\notag\\
 &=(1-x_j)w^\top u+x_j w^\top v+e^\top R_j y\pmod q .
 \label{fhe:phase}
\end{align}
The last term has an integer representative of magnitude at most
$mNd^2$, since $R_j,y$ are binary and $\|e\|_\infty\le d^2$.
We claim that for every $j,z$ the phase has the form
\[
 w^\top C_j(z)=
 \tfrac q2\, g\Bigl(z+\sum_{k\le j} x_k a_k\Bigr)+E_j(z)\pmod q,
 \qquad |E_j(z)|\le jmNd^2 .
\]
At $j=0$ this follows from $w^\top h=1$. At step $j$,
equation~\eqref{fhe:phase} retains precisely the preceding phase
at $z+x_ja_j$. Its error has magnitude at most $(j-1)mNd^2$ by
induction, to which we add at most $mNd^2$. At $j=t$ and $z=a_0$
the claimed bit is $g(z_*)=f(\mu,\mu')$, and the error bound is
\[
 tmNd^2=4d^3(d+1)^2\ell^3=o(q).
\]
The inputs affect the offsets and the rounding margin. No input
error enters the recurrence for $E_j$. All estimates are deterministic,
so reusing the same matrices in every gate of the layer preserves
them. The evaluator alternates two tables of $M^2$ vectors and performs
$tM^2$ updates. Rounding uses exact integer arithmetic with polynomial
bit lengths, and every update has cost polynomial in $d,\ell$.
\end{proof}

\subsection{The encryption scheme}\label{fhe:scheme}

Use the tree of Section~\ref{sec:joint} with generator $H_d$.
For a root $K\in\bits^\kappa$ and an index $1\le i\le D$ encoded
in $b$ bits, let
\[
  \sigma_i=\mathsf{Expand}_R(F_K(i)),\qquad s_i=s(\sigma_i).
\]
Thus a single leaf supplies both the new key pair and the matrices
of coins in~\eqref{fhe:link}, in disjoint blocks. Use an independent
key tape at level zero.

\head{Key generation}
Draw $(P_0,s_0)$ from a uniform key tape and sample $K$ independently
and uniformly. For $0\le \nu\le D$ define the program
\begin{equation}\label{fhe:program}
 Q_\nu(j)=
 \begin{cases}
  0^{Nm+tN^2} & j=0,\\
  \fhelink(\sigma_j,\fhedigits(s_{j-1})) & 1\le j\le \nu,\\
  \fhelink(\sigma_j,0^t) & \nu<j\le D .
 \end{cases}
\end{equation}
The program stores $K,\nu$ and $s_0$, with the $s_0$ slot cleared for
$\nu=0$. Key generation returns
\[
   \pub=(P_0,\widehat Q),\qquad \widehat Q\gets\Ob(Q_D),
   \qquad \mathsf{sk}=(s_0,K).
\]
All dimensions are public. The obfuscator samples its own coins,
including the public string in Proposition~\ref{prop:small}.

Only $Q_D$ is used in the actual scheme. It computes the requested
link by expanding $\sigma_j$ and, for $j>1$, reading the secret
from $\sigma_{j-1}$. There is no need to evaluate any earlier link.
Since $P$ has $Nm$ bits and each $X_j$ has $N^2$ bits, a full link
has $Nm+tN^2$ bits. We pad all programs to support the descriptions
used in the security proof, including $b\kappa$ bits of sibling seeds,
an exceptional index, one literal link and a mode bit. Unused slots
are zero. The $b$-bit comparisons, at most two tree evaluations,
key generation from a tape and matrix calculations all have size
$\poly(T)$. Consequently a single polynomial bound covers the
gate count, constant slots and outputs of every program.

\head{Encryption}
For each input bit, sample fresh independent $\zeta\in\bits^m$, use
\eqref{fhe:vector} under $P_0$ and append the level zero in $b$ bits.

\head{Evaluation}
Arrange the circuit in layers, assigning each binary gate one plus
the maximum level of its two parents. Insert projection gates on
edges that skip a layer. Each projection can take the same input
twice. Public constants have the representation $\mu(q/2)h$ at any
level. At layer $i$ compute $\widehat Q(i)$ once. Apply
Lemma~\ref{fhe:gate} to the two input vectors and the truth table
of each gate, always using this same link. Assign level $i$ to all
resulting vectors. Output each designated vector together with its
$b$-bit level, including level zero if an input is also an output.
Reject depths above $D$.

\head{Decryption}
Given a vector $c$ with level $i$, take $s_0$ at level zero and
regenerate $s_i$ from $K$ otherwise. Return
$\delta_q((s_i^\top,1)c)$. Computing the secret uses at most one
path and one expansion, independently of $i$.

\head{Correctness}
Fix the initial key and root. By Proposition~\ref{prop:small},
with probability at least $1-2^{-T}$ the public program returns
the correct link on every positive index. On this single event,
all fresh encryptions have phase error at most $md^2\le q/16$ for
large $d$. Inductively, if the vectors at level $i-1$ have error
at most $q/16$ under $s_{i-1}$, the link at $i$ contains exactly
the selectors for that key. Lemma~\ref{fhe:gate} gives the same
bound for all gates at level $i$ under $s_i$. Thus~\eqref{fhe:correctness}
holds simultaneously for all circuits of depth at most $D$, inputs
and coins. The proof holds for every initial key and root in the
support, even though the $D$ tapes come from a common tree. For a
fixed polynomial $p$, we have $p(\lambda)\le D$ eventually.

\head{Complexity}
Inserting copies increases the number of gates by at most the
original number of edges times the depth. Each used layer costs
one obfuscated evaluation and $\poly(T)$ operations per gate.
The key generator creates one program and never enumerates the
chain. The decryption circuit has size $\poly(T)$ per bit. Since
$d=\Theta(L^{\tau r})$ and $\ell=8\log d$, the length of one
fresh or evaluated ciphertext is
\begin{equation}\label{fhe:length}
 b+N=b+(d+1)\ell=O(L^{\tau r}\log L)
       =O_{\rho,\varepsilon}(L^{1/\rho+\varepsilon}).
\end{equation}
The strict inequality $\tau r<1/\rho+\varepsilon$ absorbs the
factor $\log L$.

\subsection{Security}\label{fhe:security}

Fix a single-bit challenge and a side $\iota$. Denote by
$\mathcal H_\nu^\iota$ the experiment that uses
$(P_0,\Ob(Q_\nu))$ as the public key and encrypts the adversary's
chosen bit on side $\iota$ under $P_0$. The real experiment is
$\mathcal H_D^\iota$. In $\mathcal H_0^\iota$ every link encrypts
zeros, so $s_0$ is absent from the program. Our aim is to move
from $D$ to zero while keeping the challenge side fixed.

The order of the replacements matters. In $Q_D$ the tape
$\sigma_i$ determines the key and encryption coins of link $i$.
For $i<D$ it also determines the message $\fhedigits(s_i)$ of link
$i+1$. Once this latter message has been replaced by zeros,
the tape is needed at only one address. We use this property to
replace the answer at that address inside the published program.

\begin{lemma}[One transition]\label{fhe:transition}
For either side $\iota$ and any $1\le i\le D$, the difference in
acceptance probabilities between $\mathcal H_i^\iota$ and
$\mathcal H_{i-1}^\iota$ is at most
\[
 2\epsilon_O+2\epsilon_P+\epsilon_{\mathrm{link}},
 \qquad
 \epsilon_O=2^{-T},\qquad
 \epsilon_P=(2b+\lceil R/\kappa\rceil)\epsilon_H(d).
\]
The bound holds uniformly over $i$ for every fixed polynomial-size
adversary at sufficiently large $\lambda$.
\end{lemma}
\begin{proof}
Let $D_i(K)$ be the sibling seeds on the path to the $b$-bit
encoding of $i$. Given these seeds, $s_0$ and a literal link $Z$,
form the program
\begin{equation}\label{fhe:punctured}
 Q^*_{i,Z}(j)=
 \begin{cases}
   0^{Nm+tN^2} & j=0,\\
   \fhelink(\sigma_j,\fhedigits(s_{j-1})) & 1\le j<i,\\
   Z & j=i,\\
   \fhelink(\sigma_j,0^t) & i<j\le D .
 \end{cases}
\end{equation}
The program contains no root. For $j<i$, the tape at $j$ and any required
predecessor tape have indices less than $i$. For $j>i$, only the tape at $j$ is
needed. In particular there is no request for $s_i$ when $j=i+1$.
All these tapes can be obtained from the sibling seeds by following
the path from the first differing bit. A request at $i$ in an
unused branch of the circuit returns a dummy tape.

For a tape $\sigma$ set
\[
 Z^+(\sigma)=\fhelink(\sigma,\fhedigits(s_{i-1})),\qquad
 Z^-(\sigma)=\fhelink(\sigma,0^t).
\]
For every fixed initial key and root we have the pointwise identities
\[
 Q_i=Q^*_{i,Z^+(\sigma_i)},\qquad
 Q_{i-1}=Q^*_{i,Z^-(\sigma_i)} .
\]
They hold on the entire $b$-bit domain, including the endpoint cases. At $i=D$ there are no later links.
At $i=1$ the second punctured program stores $s_0$ but never uses
it, so that its behavior is identical to $Q_0$. Both punctured
descriptions use the same test for $j=i$ and the same threshold.
The only difference between them is in the literal slot.

\head{Isolate the answer}
Replace $Q_i$ by $Q^*_{i,Z^+(\sigma_i)}$ before obfuscating.
Fixing the initial key and the root gives equivalent descriptions
with the same public dimensions. A test given the obfuscation
forms the public key with $P_0$, runs the adversary to obtain its
pair of bits and performs the public encryption on side $\iota$.
It then runs the adversary to completion. Proposition~\ref{prop:small}
bounds the difference by $\epsilon_O$ for every fixed choice of
the data, hence also on average.

\head{Randomize the tape}
Change the literal to $Z^+(U_R)$ for an independent uniform tape
$U_R$. A reduction receives the sibling seeds together with either
the genuine expanded leaf or a fresh tape. It samples $(P_0,s_0)$
independently. For $i>1$ it obtains $s_{i-1}$ from the sibling
seeds, and for $i=1$ it uses $s_0$. It can therefore compute
$Z^+$ on the supplied tape, build~\eqref{fhe:punctured} using the
same sibling seeds, and obfuscate it. All further actions of the
experiment use just this public key and fresh coins. Lemma~\ref{lem:joint}
and the expansion bound in Section~\ref{sec:joint} give the stated
cost $\epsilon_P$. In particular the sibling seeds retain their
genuine joint law.

\head{Change the encrypted message}
Replace $Z^+(U_R)$ by $Z^-(U_R)$. At this point the tape in the
literal is independent of $(P_0,s_0)$ and the entire punctured key.
These data determine both the preceding secret and all other slots
of the program. Apply Lemma~\ref{fhe:privacy} with these data as
auxiliary information. The test inserts the supplied link, runs
the obfuscator itself and continues the challenge experiment. It
does not need the new secret or the coins behind the supplied link.
The gap is at most $\epsilon_{\mathrm{link}}$.

\head{Restore the program}
Apply the expanded-leaf comparison in reverse with the message
fixed to $0^t$. We obtain $Q^*_{i,Z^-(\sigma_i)}$ at cost
$\epsilon_P$. Its equivalence to $Q_{i-1}$ allows the last rewrite
at cost $\epsilon_O$. This gives $\mathcal H_{i-1}^\iota$.

Each individual test stores a single $b$-bit index. The test builds
at most one obfuscation and needs only a constant number of tree
paths in addition to the work of the adversary. Its size, including
circuit simulation overhead, is
$\poly(\lambda)\,2^{T^{o(1)}}=2^{o(T)}$. Thus it fits both the
$2^T$ bound for obfuscation and the $2^{B/2}$ bounds for the
generator and Lemma~\ref{fhe:privacy}. Summing the five comparisons
proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fhe}]
Correctness and compactness were established in
Section~\ref{fhe:scheme}. For security we go from
$\mathcal H_D^0$ down to $\mathcal H_0^0$, change the challenge
side and then go from $\mathcal H_0^1$ up to $\mathcal H_D^1$.
At the middle step the reduction can sample $\Ob(Q_0)$ from an
independent root given $P_0$ alone. The $s_0$ slot is zero.
It gives the resulting public key to the adversary and forwards
its chosen pair to the single-vector challenger.
Lemma~\ref{fhe:privacy} bounds this step by $\epsilon_{\mathrm{enc}}$.

By~\eqref{eq:hbound}, $\epsilon_H(d)\le 2^{-B/2}$. The factor
$2b+\lceil R/\kappa\rceil$ is polynomial in $T$, and $B/T\to\infty$.
Also $2^{(N-m)/2}=2^{-3N/2}$ and $\delta_{\rm sam}=2^{-\Omega(d)}$, with
$N,d$ both superlinear in $T$. Thus each of $\epsilon_P$,
$\epsilon_{\mathrm{link}}$ and $\epsilon_{\mathrm{enc}}$ is at most
$2^{-T}$ eventually. Summing Lemma~\ref{fhe:transition} on both
sides gives a total gap of at most
\[
 2D(2\epsilon_O+2\epsilon_P+\epsilon_{\mathrm{link}})
       +\epsilon_{\mathrm{enc}}
  \ \le\ (10D+1)2^{-4b}<10\cdot 2^{-3b}.
\]
The number of transitions enters this sum only. Each reduction
constructs a program for its own comparison by means of a threshold.

For messages of length at most a polynomial $p(\lambda)$, let
experiment $k$ encrypt the first $k$ positions from the second
message and the rest from the first, stopping at the actual length.
In a comparison of $k-1$ and $k$, the reduction forwards the two
bits at position $k$ and encrypts all other positions publicly.
If the chosen messages are shorter than $k$, it submits a dummy
pair and ignores the reply. The loss is at most $p(\lambda)$ times
the single-bit bound, which remains negligible.
\end{proof}
\endgroup

\Needspace{20\baselineskip}
\section{Multiparty non-interactive key exchange}\label{sec:nike}
\begingroup
\newcommand{\nTag}{\mathsf{Tag}}
\newcommand{\nPart}{\mathsf{Part}}
\newcommand{\nRoot}{\mathsf{Root}}
\newcommand{\nDer}{\mathsf{Derive}}
\newcommand{\nPub}{\mathsf{Publish}}
\newcommand{\nStart}{\mathsf{first}}
\newcommand{\nNext}{\mathsf{next}}
\newcommand{\nStretch}{\mathsf{Stretch}}
\newcommand{\nHam}{\operatorname{dist}_{\rm H}}

A publication serves two purposes. It lets anyone update a public
state associated with a group, and it lets a member who knows a secret
for the preceding state update that secret. The publisher itself can
compute the new secret directly. We formalize this construction in the
plain model of multiparty NIKE~\cite{BZ14,KWZ22}, with the following
choice of security experiment.

\subsection{Model and result}\label{nike:model}

All algorithms receive $1^\lambda$, which we suppress in
derivation and evaluation. In particular, this specifies the
output length even if two parameter choices have the same key
dimensions. The randomized algorithm $\nPub(1^\lambda)$ outputs a pair
$(\pub,\mathsf{sk})$. The deterministic algorithm
$\nDer(\pub,\mathsf{sk},S)$ receives the user's key pair and a nonempty
group $S$ containing $\pub$. It returns a $\lambda$-bit key or $\bot$.
A group is a set of distinct public key strings. The order used in its
encoding is determined by the strings themselves. Registering a copy of
a public key does not give a new group or a new secret key for that
publication.

\head{Simultaneous correctness}
Draw $N$ honest key pairs independently, for any polynomial $N$.
Except with negligible probability the public keys are distinct and,
for every nonempty subset $S$ of these keys, there exists a string
$K_S\in\bits^\lambda$ such that
\[
  \nDer(\pub_i,\mathsf{sk}_i,S)=K_S
          \qquad\text{for every }i\text{ with }\pub_i\in S .
\]
Thus even a group chosen after seeing all publications must agree.
We impose no agreement requirement on groups containing dishonest keys.

\head{Selective security}
The adversary commits to the honest registration slots of a nonempty
target group $S^*$ before seeing any publications. The challenger samples
their key pairs independently and releases the public keys. It then
answers the following adaptive requests.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Registration.} Generate a fresh honest key pair and reveal
its public key, or register a public string supplied by the adversary.
A malicious registration requires no proof of knowledge of a secret.
\item \emph{Corruption.} Return the secret of any honest user outside
$S^*$.
\item \emph{Key query.} For a registered group $S\ne S^*$ and a
designated honest member $j$ of $S$, return
$\nDer(\pub_j,\mathsf{sk}_j,S)$. The designated member may belong to
$S^*$. Its identity matters since malicious publications in $S$ can
cause different members to return different answers.
\item \emph{Test.} Once, return either the key derived by the last
member of $S^*$ in canonical order, or an independent $U_\lambda$.
The first three types of requests remain available after the test.
\end{enumerate}
The advantage is the absolute difference in acceptance probabilities
between the two test choices. We require negligible advantage for
every polynomial-size adversary. We reject malformed requests. If two
honestly generated public keys coincide we may stop with output zero,
at negligible cost by correctness. We use a fixed, polynomial-time
interpreter with prescribed input and output lengths to evaluate public
programs. A failure to parse, a timeout or a failed check causes
derivation to return $\bot$.

\begin{theorem}[Multiparty NIKE]\label{thm:nike}
Fix $0<\rho<1$. Under Assumption~\ref{ass:lwe} at exponent $\rho$,
there is a selectively secure multiparty NIKE scheme with
simultaneous correctness as above. It needs no common
setup and imposes no advance bound on the population, group size or number
of corruptions outside the target. Each publication has $\lambda^{o(1)}$
bits and the secret key has $\poly(\log\lambda)$ bits. Derivation takes
polynomial time in $\lambda$ and the group size.
\end{theorem}

There are two distinct uses of hashing. A short label for a group must
separate the target from the other groups in key queries. Here it
suffices that an efficient adversary cannot find a collision. A short
root for a matrix must let us prove that two programs agree on
\emph{every} input. Here we will need a stronger property, namely
uniqueness of the row at each position even for paths that an efficient
adversary could never find.

\subsection{Parameters and two hash functions}\label{nike:hashes}

The digest must be short enough that the proof can pay for a
guess of its value. The state and an authenticated matrix row
must in turn fit in a single input to the obfuscator.
Choose rational exponents satisfying
\[
  v>1/\rho^2,\qquad 1/\rho<u<\rho v,\qquad v<w<2v,\qquad \xi>1/\rho.
\]
The condition on $v$ makes the interval for $u$ nonempty.
Put $L=\lceil\log(\lambda+2)\rceil$ and set
\begin{equation}\label{nike:param}
 d_0=d_4(L^u),\qquad d_1=d_4(L^v),\qquad
 T=\lceil L^w\rceil,\qquad D=d_4(T^\xi).
\end{equation}
For $j=0,1$ let $\ell_j,q_j,m_j,B_j$ be the parameters of
Assumption~\ref{ass:lwe} at $d_j$. Write
\[
 h=d_0\ell_0,\qquad d=d_1,\quad q=q_1,\quad M=m_1,\quad
 a=a_{d_1},\quad r=(d+1)\ell_1 .
\]
The public map $G_A$ of Section~\ref{sec:gen} at dimension $d$ takes
$a$ bits and returns $2a$ bits. Set $\delta=2^{-B_1}+\epsilon_{\rm sam}$,
where $\epsilon_{\rm sam}=2^{-\Omega(d)}$ bounds the sampler's statistical
error on $M$ coordinates. For a uniform $A\in\Z_q^{M\times d}$, the joint
distributions $(A,G_A(U_a))$ and $(A,U_{2a})$ have distinguishing gap at
most $\delta$ for polynomial-size tests in $\lambda$. In addition, for
\emph{every} fixed $A$ we have
\begin{equation}\label{nike:image}
 \Pr[U_{2a}\in G_A(\bits^a)]\le 2^{-a}.
\end{equation}
The first property follows from LWE and the second from counting.

Use Proposition~\ref{prop:small} at level $T$. For both tree
functions below take $\kappa=k_D$.
Write $F_K$ for the tree function of Section~\ref{sec:joint} with
generator $H_D$, uniform $\kappa$-bit root $K$ and leaf expansion to
the specified output length. For any fixed input of length $p$, we
can replace its $\mu$-bit output by an independent uniform string,
retaining the actual punctured key, at cost
\[
 \big(2p+\lceil\mu/\kappa\rceil\big)\epsilon_H(D)\le 2^{-T}
\]
for $p,\mu=\poly(T)$. This follows from~\eqref{eq:hbound} since
$D^\rho=\Theta(T^{\xi\rho})$ and $\xi\rho>1$. The same bound
holds when the input is determined by random data independent of
$K$, by fixing these data.

We record the relations used throughout the proof.
\begin{equation}\label{nike:scales}
 L=o(B_0),\qquad h=o(B_1),\qquad h=o(a),\qquad
 a+r\log M=o(T).
\end{equation}
Indeed, $B_0=\Theta(L^{u\rho})$ with $u\rho>1$, so the reduction
at the digest dimension can incur any polynomial loss. At the
expansion dimension, $B_1=\Theta(L^{v\rho})$ dominates
$h=L^{u+o(1)}$ because $u<v\rho$. This pays for $2^h$ possible
digest values. We have $a=L^{v+o(1)}$ and
$a+r\log M=L^{v+o(1)}$, so $h=o(a)$ and $h+a=o(T)$.
Thus even $2^{h+a}$ comparisons with gap $O(2^{-T})$ have
negligible total cost. The row and path fit for every $w>v$.
We choose $w<2v$ to make the saving explicit. A full expansion
matrix occupies $Md\ell_1=L^{2v+o(1)}$ bits, which exceeds $T$.

\head{A digest for the whole group}
Given a uniform public matrix $B\in\Z_{q_0}^{m_0\times d_0}$ we compress $x\in\bits^{m_0}$
to the $h$ bits of $B^\top x\bmod q_0$. To obtain $D_B(w)$, start at
$0^h$ and process the bits of $w\,1\,0^{|w|}$ in order. Compress the
current state followed by the next bit and zero padding. This encoding
is suffix-free, since the number of trailing zeros determines $|w|$.

\begin{lemma}\label{nike:cr}
Given a uniform $B$, the probability that a polynomial-size circuit in
$\lambda$ outputs distinct strings of equal digest is negligible.
\end{lemma}
\begin{proof}
Trace the two computations backwards from the common final state.
Equal inputs at every step up to exhaustion of the shorter string imply
equal encodings by suffix-freeness. Otherwise we obtain a compression
collision and hence a nonzero $z\in\{-1,0,1\}^{m_0}$ with $B^\top z=0$.
Run the circuit on the matrix alone in the dimension-$d_0$ LWE experiment.
Call the response $b$. Since the output $z$ on success depends only
on $B$ and the circuit coins, $b^\top z=e^\top z\bmod q_0$ in the
real experiment, and $b$ is independent of $z$ in the uniform one.
Accept if it succeeds and the centered inner product of the response with
$z$ has magnitude at most $m_0d_0^2$. For a real response this holds
on success except for the Gaussian tail. For an independent uniform
response the inner product is uniform since one coefficient is a unit.
Thus, if $p$ denotes success probability,
\[
 p\left(1-\frac{2m_0d_0^2+1}{q_0}\right)
 \le 2^{-B_0}+2^{-\Omega(d_0^2)}.
\]
The fraction tends to zero and the reduction fits in size $2^{B_0}$
by~\eqref{nike:scales}.
\end{proof}

\head{A digest for the predecessor's matrix}
Somewhere statistically binding hashes~\cite{HW15,OPWW15}
give local openings with binding at a hidden position.
Khurana, Rao and Sahai~\cite{KRS15} use this property in NIKE.
Here the quantifiers differ. We fix the matrix $A$ before sampling
the tree keys in the proof. At the root of this particular matrix
we need binding at every position simultaneously.

A receiver samples an independent matrix $P\in\Z_q^{(d+1)\times 2r}$
at each internal vertex of a complete binary tree with
$2^{\lceil\log M\rceil}$ leaves. Let $\mathcal P$ be the list of these
matrices. Each vertex maps the concatenation $y\in\bits^{2r}$ of its two
children to the $r$ bits of $Py\bmod q$. The first $M$ leaves hold the
rows of $A$ in order, appending $\ell_1$ zero bits per row. Remaining
leaves are $0^r$.
Write $\nRoot_{\mathcal P}(A)$ for the root. To verify a row $X$ at
position $j$, recompute the root from the padded row and the list $\pi$ of
sibling strings. For $p_M=\lceil\log M\rceil$, use the $p_M$ low-to-high
bits of $j-1$ to decide at each level whether the current value is the
left or the right child. Each of the $p_M$ siblings has exactly $r$ bits.
The verifier accepts if the recomputed root is the claimed one.

\begin{lemma}[Binding all positions]\label{nike:bind}
Fix $A$ independently of the tree keys. Given $A$ one can sample
$\mathcal P$ with distinguishing gap at most $2M\delta$ from uniform
for polynomial-size tests, even given $A$, so that every verifying path
at position $j\in[M]$ to $\nRoot_{\mathcal P}(A)$ has row $A_{j,\cdot}$.
The property holds simultaneously for all positions and all candidate paths.
\end{lemma}
\begin{proof}
We first give one specified input a unique preimage for its
hash value. For a fixed child pair $y^*\in\bits^{2r}$ set $R=2r$, $\Delta=\lfloor q/(4R)\rfloor$
and draw
\[
 P=\begin{pmatrix}
 C\\
 v^\top C+e^\top+\Delta(\mathbf 1-2y^*)^\top
 \end{pmatrix},
 \qquad C\in\Z_q^{d\times R},\quad v\in\Z_q^d
\]
with $C,v$ independent uniform. Take the first $R$ errors of the sampler
of Section~\ref{sec:gen}. Since $R\le M$, transposing and restricting the
LWE instance and adding the prescribed shift gives gap at most $\delta$.
In detail, for a challenge $(C^\top,b)$ with $R$ samples, use
$b^\top+\Delta(\mathbf 1-2y^*)^\top$ as the last row. When $b$ is
uniform, so is that row conditioned on $C$. When $b$ is real this
gives the desired distribution up to the sampling error.

For a binary $y$, each product $(1-2y^*_j)(y_j-y_j^*)$ is exactly
$\mathbf 1[y_j\ne y_j^*]$. If $Py=Py^*$, subtracting the linear combination with coefficients $v$
of the first $d$ rows from the last gives
\[
  e^\top(y-y^*)+\Delta\,\nHam(y,y^*)=0\pmod q .
\]
Let $b'=\nHam(y,y^*)$. For $b'>0$ the left side before reduction
modulo $q$ is bounded below by $b'(\Delta-d^2)>0$ and above by
$R(\Delta+d^2)<q/2$, since $R=O(d\log d)$ and $q=d^8$. Hence
$b'=0$. This conclusion holds for every possible output of the
bounded sampler.

Change the vertex distributions from the leaves upwards, using at each
vertex the two children computed for $A$. They are fixed before its key
is drawn. Each comparison can generate all subsequent vertices given
the challenged key. There are fewer than $2M$ vertices to change.
Now take any path with the prescribed root. At the root, both
purported child strings must be the actual child strings, by the
single-vertex property. At the next vertex down the path, the output
is therefore the actual output there and both children are again
forced. Continuing to the leaf gives exactly the padded row of $A$.
The same tree keys give this conclusion at all positions.
\end{proof}

\subsection{Publication and derivation}\label{nike:scheme}

\head{Publication}
User $i$ independently samples a uniform $h$-bit ordering string $o_i$, a
digest matrix $J_i$ distributed as $B$ above, an expansion matrix
$A_i\in\Z_q^{M\times d}$ uniformly, a uniform list of tree keys
$\mathcal P_i$, and two independent function keys $K_i,R_i$.
Its output is
\[
  \pub_i=(o_i,J_i,A_i,\mathcal P_i,\widehat{\nTag}_i,\widehat{\nPart}_i),
  \qquad \mathsf{sk}_i=K_i.
\]
The two hats denote independent obfuscations of the programs below.
Each uses fresh randomness, including its own public string.
Use fixed-length representations, padding a length-prefixed description
to the public bound if needed. The mask key $R_i$ is used only inside
the second program.

Encode an input $u$ in one of the forms
\[
 (\nStart,t),\qquad (\nNext,t,c,z),
 \quad t\in\bits^{2h},\quad c\in\bits^{2a},\quad z\in\bits^r .
\]
Use a mode bit and zero padding to length $p_u=1+2h+2a+r$. Write
$F_{K_i}(u)=(s_i(u),k_i(u))$ for two $a$-bit strings. The first program
computes
\begin{equation}\label{nike:tag}
                   \nTag_i(u)=G_{A_i}(s_i(u)).
\end{equation}
The second program $\nPart_i(u,s,j,X,\pi)$ takes a continuation input
$u=(\nNext,t,c,z)$, an $a$-bit seed $s$, a row index $j\in[M]$ encoded as $j-1$ on $p_M$ bits,
a candidate row $X\in\Z_q^d$ and a path $\pi$. Both programs reject
noncanonical inputs. Use fixed-length encodings with a success bit
to distinguish a valid output from $\bot$. For a first input the second program always returns $\bot$.
On a continuation it checks two conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The row and path verify at position $j$ to $z$ under $\mathcal P_i$.
\item Parse $s$ as the secret vector $v(s)$ and error tape defining
$e(s)$ in $G$. Among the first $2a$ response bits, those belonging to
row $j$ in $c$ agree with the corresponding bits of $Xv(s)+e_j(s)\bmod q$.
If no bits of row $j$ are retained, this condition is vacuous.
\end{enumerate}
On failure return $\bot$. Otherwise return $W_j$, where the $M$ strings
of length $2a$ are defined by
\begin{equation}\label{nike:shares}
 (W_1,\ldots,W_{M-1})=F_{R_i}(u,s),\qquad
 W_M=F_{K_i}(u)\oplus\bigoplus_{j<M} W_j .
\end{equation}
The output lengths of $F_{K_i}$ and $F_{R_i}$ are $2a$ and $2a(M-1)$,
respectively. The tuple of shares is determined by $(u,s)$ alone.
In particular two accepted paths at the same position return the same
share. Different seeds use different mask inputs, even when they are
presented with the same $u$. This distinction is essential in
Lemma~\ref{nike:erase}.

\head{Derivation}
Sort the public keys by ordering string, breaking ties lexicographically
by the remaining bits. Number the members $1,\ldots,g$ in this order
and let $S$ also denote the concatenation of the ordered, fixed-length
public keys. Use distinct prefixes for group and matrix inputs. Set
\begin{equation}\label{nike:labels}
 t_i(S)=\big(D_{J_1}(0\cat S),\, D_{J_i}(1\cat J_1)\big),\qquad
 z_i=\nRoot_{\mathcal P_i}(A_{i-1})\quad(i>1).
\end{equation}
All members use the same first digest. The second digest ties
the choice of the first matrix to the key of member $i$.
The root $z_i$ is a separate value, computed with the \emph{receiver's}
tree keys on the \emph{predecessor's} matrix. No publisher had to know
that matrix at the time of publication.

To derive the key, member $b$ computes its input $u_b$ using only public
data. Starting at $u_1$, it applies the following rule for $1\le i<b$.
\begin{equation}\label{nike:path}
 u_1=(\nStart,t_1(S)),\quad c_i=\widehat{\nTag}_i(u_i),\quad
 u_{i+1}=(\nNext,t_{i+1}(S),c_i,z_{i+1}).
\end{equation}
The member then computes $(s_b,k_b)=F_{K_b}(u_b)$ directly. For $i=b+1,\ldots,g$
it sets $c_{i-1}=G_{A_{i-1}}(s_{i-1})$, forms $u_i$ as
in~\eqref{nike:path}, and computes
\begin{equation}\label{nike:derive}
 (s_i,k_i)=\bigoplus_{j=1}^M
       \widehat{\nPart}_i(u_i,s_{i-1},j,(A_{i-1})_{j,\cdot},\pi_j),
\end{equation}
where $\pi_j$ is computed from $A_{i-1}$ and $\mathcal P_i$. The member
uses the actual outputs of the published programs at all these steps,
including when other parties supply malicious keys. In particular
the state used after position $b$ comes from expanding the seed just
obtained, even if a published tag would yield a different value.
Figure~\ref{fig:derivation} shows the two computations of the same pair.
For $b=g$ the direct computation already supplies $k_g$.

Return $\nStretch_{A_g}(k_g)$. With $x_0=k_g$ and $m'=\lceil\lambda/a\rceil$,
compute
\[
      (x_j,y_j)=G_{A_g}(x_{j-1}),\qquad j=1,\ldots,m',
\]
and take the first $\lambda$ bits of $y_1\cat\cdots\cat y_{m'}$.
Only the second half of each expansion is emitted.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 cell/.style={draw=black!55,align=center,inner sep=5pt,minimum width=3.0cm,minimum height=1cm},
 arr/.style={-{Stealth[length=2mm]},draw=arrowblue,semithick}]
\node[cell] (a) at (-4.65,.85) {Member $i$\\secret key $K_i$};
\node[cell] (b) at (-4.65,-.85) {Earlier member\\seed $s_{i-1}$};
\node[cell,text width=4.8cm] (c) at (0,.85) {Evaluate $F_{K_i}(u_i)$ using\\the public prefix state};
\node[cell,text width=4.8cm] (d) at (0,-.85) {Check each row and path\\and XOR all $M$ shares};
\node[cell] (e) at (4.72,0) {Next pair\\$(s_i,k_i)$};
\draw[arr] (a)--(c);
\draw[arr] (b)--(d);
\draw[arr] (c.east)--++(.29,0) |- (e.164);
\draw[arr] (d.east)--++(.29,0) |- (e.196);
\end{tikzpicture}
\caption{Derivation at an honest member $i>1$. Both computations use the
same group label, predecessor state and matrix root. Earlier members
can continue because the seed they hold passes every row check.}
\label{fig:derivation}
\end{figure}

\Needspace{6\baselineskip}
\head{Simultaneous correctness}
Suppose all $N$ honest ordering strings are distinct and all $2N$
obfuscations are correct on their entire domains. Take any honest group
$S$. Define a reference computation by using the underlying functions
in~\eqref{nike:path} for the whole group. Write $(s_i,k_i)=F_{K_i}(u_i)$
in this computation, so $c_i=G_{A_i}(s_i)$. A member $b$ gets exactly the
reference $u_b$ by correctness of the first $b-1$ tag programs, hence
the reference pair at $b$ by direct evaluation.

Suppose this member has obtained the reference pair at $i-1$.
It recomputes $c_{i-1}$ and hence the reference $u_i$. Its paths verify
by construction. Its row checks pass because all retained bits were
computed with $s_{i-1}$ and the rows of $A_{i-1}$. Correctness of
$\widehat{\nPart}_i$ gives the $M$ shares of~\eqref{nike:shares}, whose
XOR is $F_{K_i}(u_i)$. This proves the induction and gives every member
the same $k_g$. For a singleton the direct step alone suffices.
Since the event we fixed is independent of which subset is used, the
probability of \emph{any} agreement failure or repeated honest key is
bounded by
\[
                   \binom N2 2^{-h}+2N2^{-T}.
\]

\head{Lengths and running time}
The inputs to the two programs have lengths
\[
   p_u,\qquad
   p_{\rm part}=p_u+a+p_M+d\ell_1+p_M r .
\]
Each is at most $T$ for large $\lambda$ by~\eqref{nike:scales}.
Checking a path uses $p_M$ matrix products and the circuit can select
their matrices from its own list of fewer than $2M$ keys. The response
check computes the sampler on the seed tape and a single inner product.
These operations and the two tree evaluations take $\poly(T)$ gates.
Fix a common padded bound for each program large enough for all proof
variants, including a threshold, punctured keys, one exceptional input
and one tuple of $M-1$ masks.

Proposition~\ref{prop:small} bounds the length of each obfuscation and
its generation and evaluation time by $2^{T^{o(1)}}=\lambda^{o(1)}$,
since $T=\lceil L^w\rceil$ for fixed $w$.
The other public fields and the secret key each have $\poly(T)$ bits.
Sorting, computing the labels and constructing paths are all performed
outside the obfuscations. A member evaluates at most $g-1$ tag programs
and $(g-1)M$ share programs, then stretches once. Thus derivation is
polynomial in $\lambda$ and $g$.

\subsection{Security}\label{nike:proof}

We first compare a test returning the raw $a$-bit value $k_g$ with
one returning $U_a$. A failed real derivation still returns $\bot$.
All key queries for other groups return their usual $\lambda$-bit
answers or $\bot$. Write $\alpha=1$ for the raw real test and $\alpha=0$
for the raw uniform test. We apply the final stretch only after
comparing the two raw experiments. In this subsection the indices
$1,\ldots,g$ always refer to the target order.

\subsubsection{Preparing the two experiments}

\head{Separating queries for other groups}
In both experiments stop with output zero on a tie among target
ordering strings. This costs at most $\binom g2 2^{-h}$ per experiment.
For a group $S$, write $J(S)$ for its first member's digest matrix.
A target member $j$ in $S$ uses the label
\[
  t_j(S)=\big(D_{J(S)}(0\cat S),\, D_{J_j}(1\cat J(S))\big),
\]
where $j$ still denotes that user's identity, even if its position in
$S$ changes. At every key query $(S,j)$ to a target member, before
deriving the answer, stop with output zero if $t_j(S)=t_j(S^*)$.
There are two possibilities whenever this happens.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $J(S)=J_1$, the strings $0\cat S$ and $0\cat S^*$ are
distinct and collide under $J_1$.
\item If $J(S)\ne J_1$, the strings $1\cat J(S)$ and $1\cat J_1$
are distinct and collide under $J_j$. In this case $J(S)$ itself
can be completely adversarial.
\end{enumerate}
Both detected collisions are under honest matrices. A reduction
embeds its challenge matrix in a uniformly guessed target slot, samples
all remaining coins and runs the experiment, including the test and
every malicious registration. Its chance of guessing the relevant
slot is at least $1/g$ given a collision, since the joint distribution
is independent of the guess. By Lemma~\ref{nike:cr}, the probability
of the label abort in either experiment is negligible. We will not
need a collision bound after changing the programs.

\head{The test and the other queries}
For the real test compute the public target prefix internally, using
the underlying tag circuits in place of their obfuscations. Use the
last member's private evaluation at the resulting $u_g$ to obtain $k_g$.
This costs at most $(g-1)2^{-T}$ by simultaneous correctness, even if
the adversary chooses when to request the test. In all subsequent
experiments the test uses this internal computation by definition.
We will not need agreement of the modified programs.

In contrast, every other key query runs the actual algorithm of its
designated member, including evaluation of the currently published
programs on the given group. Its only private function call is the
direct evaluation of that member's $F_{K_j}$. If $j$ is a target member,
the label abort guarantees that this call differs from the target
input. The remaining evaluations, including any calls to programs
supplied by the adversary, use only public keys and the values computed
by the designated member. This describes the simulation both before
and after the test.

\head{Binding the target matrices}
When there is no ordering tie, we know the target order from the
independently sampled strings $o_i$ alone. For each $i>1$ change
$\mathcal P_i$ to the distribution of Lemma~\ref{nike:bind} for
$A_{i-1}$, using these keys both in the public data and in the share
program. We can sample all expansion matrices before generating any
tree keys. At a single comparison the reduction knows all secrets and
can form every program from the supplied tree keys, then compute group
labels on the resulting publications. The cost in each experiment is
at most $2(g-1)M\delta$.

\head{Fixing the group digest}
The programs we wish to change are themselves hashed in~\eqref{nike:labels}.
For each $\gamma\in\bits^h$ use the proposed target labels
\[
                    t_i^*=\big(\gamma,D_{J_i}(1\cat J_1)\big)
\]
in the internal target computation and on the target side of the
query abort rule. The other group in each query still uses its actual
label. Multiply the experiment's acceptance bit by
\[
                 I_\gamma=\mathbf 1[D_{J_1}(0\cat S^*)=\gamma]
\]
computed from the actual published strings. Write $p_{\alpha,\gamma,0}$
for the expectation of the resulting bit and $p_\alpha$ for the
acceptance probability before introducing $\gamma$. Then
\begin{equation}\label{nike:decomp}
                  p_\alpha=\sum_{\gamma\in\bits^h}p_{\alpha,\gamma,0}.
\end{equation}
Indeed, for fixed publications exactly one indicator is one, and for
that choice every label agrees with the original experiment. We
compare the summands \emph{without conditioning} on $I_\gamma=1$.
For a fixed $\gamma$ all proposed labels and roots are available
before we generate any function keys or obfuscations.

\subsubsection{The experiments for a fixed digest}\label{nike:hybrids}

For $b=0,\ldots,g$ let $p_{\alpha,\gamma,b}$ be the expected score,
including the indicator, after changing the first $b$ target members.
Choose $c_1^*,\ldots,c_b^*$ independently and uniformly in $\bits^{2a}$.
Form the target inputs in order using
\[
 u_1^*=(\nStart,t_1^*),\qquad
 u_i^*=(\nNext,t_i^*,c_{i-1}^*,z_i)\quad(i>1).
\]
For $i>b$, use the genuine rule
$(s_i^*,k_i^*)=F_{K_i}(u_i^*)$ and $c_i^*=G_{A_i}(s_i^*)$ to continue
the internal computation. The programs of these users are unchanged.
For each $i\le b$, puncture $K_i$ at $u_i^*$ and use the following
programs, with all checks and all off-point computations unchanged.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The tag program returns the literal $c_i^*$ at $u_i^*$.
\item The share program uses total $0^{2a}$ at $u_i^*$ in place of
$F_{K_i}(u_i^*)$ in~\eqref{nike:shares}. For $i=1$ the input is
already rejected by this program.
\end{enumerate}
Use that same puncture for any direct call in another key query to
user $i$. The query abort makes this possible. All programs are
obfuscated with fresh coins. If $b=g$ choose $k_g^*$ independently
uniform. Return $k_g^*$ in the real test and a fresh $U_a$ in the
uniform test. This gives
\begin{equation}\label{nike:endpoint}
                   p_{1,\gamma,g}=p_{0,\gamma,g}
\end{equation}
because $k_g^*$ is used nowhere else, including in the score indicator.

To pass from $b=i-1$ to $b=i$, the new point $u_i^*$ is independent
of both $K_i$ and $R_i$. The main difficulty is that the share program
uses $F_{K_i}(u_i^*)$ for many possible seeds. We next remove all
these uses while leaving the tag and the internal test unchanged.

\begin{lemma}[Changing the total]\label{nike:erase}
At step $i>1$ of the fixed-digest comparison, replace the total
$F_{K_i}(u)$ in~\eqref{nike:shares} by $0^{2a}$ whenever $u=u_i^*$.
The change in expected score is at most
\[
                   2^{-a}+(5\cdot 2^a+2)2^{-T}.
\]
\end{lemma}
\begin{proof}
Before applying the score indicator, $c_{i-1}^*$ is uniform independently
of $A_{i-1}$. Let $\mathcal B$ be the event that there exists an $s$
with $G_{A_{i-1}}(s)=c_{i-1}^*$. This event has probability at most
$2^{-a}$ by~\eqref{nike:image}. It depends only on data sampled in
the same way on the two sides of the lemma. The contribution of
$\mathcal B$ to the difference of the expected scores is therefore at
most $2^{-a}$ in total. We charge it once, before introducing any
intermediate programs.

Fix the ordering strings, matrices, tree keys and preceding uniform
states outside $\mathcal B$. This leaves the mask key $R_i$ independent
and uniform. For each $s\in\bits^a$ there is some $j_0=j_0(s)$ such that
\begin{equation}\label{nike:missing}
        \nPart_i(u_i^*,s,j_0,X,\pi)=\bot
                 \qquad\text{for every }X,\pi .
\end{equation}
Otherwise, for each index $j$ choose an accepted row and path.
Lemma~\ref{nike:bind} forces this row to be $(A_{i-1})_{j,\cdot}$.
The numerical checks for all these rows cover every bit retained by
$G_{A_{i-1}}$. Their success implies $G_{A_{i-1}}(s)=c_{i-1}^*$,
contrary to our choice of data. Notice that the accepting paths at
different positions need not be consistent with one another for this
argument.

\head{A threshold on the seed}
Identify $s$ with its binary integer. For $\tau=0,\ldots,2^a$ let
the total used by the share program on a continuation input be
\[
 V_\tau(u,s)=
 \begin{cases}
 0^{2a} & \text{if }u=u_i^*\text{ and }s<\tau,\\
 F_{K_i}(u)&\text{otherwise}.
 \end{cases}
\]
Introducing the threshold at $0$ and removing it at $2^a$ are
equivalent rewrites, costing at most $2\cdot 2^{-T}$ together.
The programs at $\tau$ and $\tau+1$ differ in their prescribed total
only at $(u_i^*,s)$ with $s=\tau$. We compare them in five steps.

\begin{enumerate}[label=\textup{(\roman*)}]
\item Puncture the mask key $R_i$ at $(u_i^*,s)$. Hardwire its actual
tuple of $M-1$ masks for that input and use the puncture elsewhere.
For each fixed key this preserves the program on every input, so
Proposition~\ref{prop:small} bounds the cost by $2^{-T}$.
\item Replace the literal masks by $M-1$ independent uniform
$2a$-bit strings. The comparison needs only the puncture and the
challenged tuple. The mask key occurs in no other program and is
never revealed. Section~\ref{sec:joint} gives cost at most $2^{-T}$.
\item Write $v=F_{K_i}(u_i^*)$. For the chosen pair the shares now
form a uniform tuple $W$ subject to $\bigoplus_j W_j=v$. Define
\[
            W'_j=W_j\quad(j\ne j_0),\qquad W'_{j_0}=W_{j_0}\oplus v .
\]
This is a bijection onto the tuples of XOR zero. In particular
$(W'_1,\ldots,W'_{M-1})$ has the required uniform law for the program
at $\tau+1$. If $j_0=M$, the literal masks are identical and the final
share changes. If $j_0<M$, exactly one literal mask changes and its
change cancels the change of total in the final share.

In either case, on every accepted input the returned share agrees
by~\eqref{nike:missing}. The two programs also agree on rejections
and away from $(u_i^*,s)$. Apply Proposition~\ref{prop:small} to
each fixed pair and average, at cost at most $2^{-T}$. The coupling
proves pointwise equivalence without requiring a reduction to find
$j_0$.
\item At the new threshold restore the actual masks given the same
puncture. This reverses the second comparison.
\item Restore the full $R_i$ by equivalence. The last two comparisons
cost at most $2\cdot 2^{-T}$ together.
\end{enumerate}
Each comparison includes the computation of $I_\gamma$ on the
current publications. The fixed external data can be supplied as
nonuniform advice, leaving the challenged coins fresh. Summing over
the $2^a$ adjacent thresholds, averaging over these data, and adding
the contribution of $\mathcal B$ proves the bound. No reduction tests
membership in the image.
\end{proof}

\subsubsection{Completing the reduction}

\begin{proof}[Proof of Theorem~\ref{thm:nike}]
Continue the comparison at member $i$. For $i>1$ apply
Lemma~\ref{nike:erase}. For $i=1$ the share program already rejects
every first input. We now work again with the full distribution of
the preceding states. The event used in the proof of the lemma places
no restriction on the next comparisons.

\head{Puncture the direct entry}
Use $K_i$ punctured at $u_i^*$ in both programs. The share program
already ignores the missing value. The tag program stores its exact
answer $G_{A_i}(s_i(u_i^*))$ there as a literal. For fixed keys the
two rewrites preserve the functions everywhere, so changing one
obfuscation at a time costs at most $2\cdot 2^{-T}$ by
Proposition~\ref{prop:small}. The direct evaluation in any other
query directed to this user is computed from the same puncture, since
a matching label would already have caused an abort.

\head{Replace the missing pair}
Use Section~\ref{sec:joint} to replace $F_{K_i}(u_i^*)$ by an independent
uniform pair $(s_i^*,k_i^*)$. Use $G_{A_i}(s_i^*)$ for both the literal
and the internal target computation. If $i=g$, use $k_g^*$ for the real
raw test. For $i<g$ the second half $k_i^*$ has no use. All other calls
to $F_{K_i}$ are through its puncture, and the point was chosen
independently of the key. The loss is at most $2^{-T}$.

\head{Make the public state uniform}
The only remaining use of $s_i^*$ is through $G_{A_i}(s_i^*)$.
Given a challenge $(A,y)$, set $A_i=A$ and use $y$ for both the
literal and the internal state. The reduction can sample the ordering
strings first and assign the supplied matrix to the user at position
$i$. In particular, if $i<g$ it can generate the modified tree keys
of receiver $i+1$ from $A$ alone. The raw test at $i=g$ uses the
independently sampled second half. All programs, interactions and
the indicator can therefore be generated without knowing a preimage
of $y$. This last change costs $\delta$ and gives exactly the
experiment defining $p_{\alpha,\gamma,i}$.

\head{Summing the comparisons}
Equations~\eqref{nike:decomp} and~\eqref{nike:endpoint} give
\begin{align*}
 |p_1-p_0|
 &\le \sum_{\gamma\in\bits^h}\sum_{\alpha=0}^1\sum_{i=1}^g
       |p_{\alpha,\gamma,i}-p_{\alpha,\gamma,i-1}|\\
 &\le 2g\,2^h\big(2^{-a}+(5\cdot2^a+5)2^{-T}+\delta\big).
\end{align*}
This is negligible since $h=o(a)$, $h+a=o(T)$, $h=o(B_1)$ and
$\log\lambda=o(h)$. The changes preceding the digest decomposition
also cost negligible advantage. Each comparison constructs just one
experiment. Its advice can specify the digest, current member,
threshold and any fixed external data. The cost of the public
evaluations and of the adversary's entire interaction is polynomial
in $\lambda$, hence within the bounds of the underlying tools. The
large number of comparisons enters the advantage bound alone.

\head{Stretching the key}
Apply $\nStretch_{A_g}$ to the raw challenge, preserving $\bot$ on
failure. This gives the real test on one side and the stretch of an
independent uniform seed on the other. In this latter experiment
replace the $m'$ successive generator outputs by uniform pairs,
starting at the first. At each comparison the continuing seed is
uniform and independent of the emitted prefix. The challenge matrix
can be assigned to the final target user using the ordering strings.
Given that matrix, the reduction can sample the original publications
and answer all other queries, including those after the test. For
the current expansion it uses the challenged pair and it evaluates
all subsequent expansions publicly. The cost is at most $m'\delta$
plus the negligible tie probability. The resulting emitted bits give
$U_\lambda$ after truncation. Together with the correctness and size
bounds in Section~\ref{nike:scheme}, this proves the theorem.
\end{proof}

\head{Choosing from a prescribed family}
Suppose the adversary chooses its target at test time from a fixed
family of $P$ distinct groups of honest registration slots.
The tested group must have no corrupted member, and no query
for its group key may occur at any time. Guess the
index uniformly before any publications. Simulate all slots outside
the guessed group by registering additional users. Stop with output
zero if a corruption or key query would disqualify the guess, or if
the test names a different group. For every legal transcript there
is exactly one guess on which the transcript contributes to the
acceptance probability. Thus the loss is $P$. This suffices for
polynomial $P$ and does not imply adaptive security for all subsets
of a polynomial population.
\endgroup

\clearpage
\bookmarksetup{startatroot}
\phantomsection\label{sec:references}

\clearpage
\phantomsection\label{guide:proofs}
\addcontentsline{toc}{section}{Guide to the proof of finite obfuscation}
\section*{Guide to the proof of finite obfuscation}

Lemma~\ref{lem:bridge} separates the finite obfuscation
construction from its LWE instantiation. Theorem~\ref{pke-from-three-xors:uniform:thm:engine}
gives the uniform algorithms. The two distributions used in their
security proof are constructed in Section~\ref{sec:table}. The order
below follows those distributions through the reductions.

\head{From modular pads to a shared table}
Each key bit selects a residue. Appendix~\ref{app:modular}
uses the exposing maps of Appendix~\ref{pke-from-three-xors:sec:table}
to decompose the rounded sum of these residues at every candidate
key. Appendix~\ref{app:scheme} constructs the shallow function
and uses the decomposition to generate many columns from one
public string. The argument uses the hint problem at length $v$
and the two-part forms of Appendix~\ref{pke-from-three-xors:sec:pads}.
The hint problem at length $y$ supplies the labels of
Appendix~\ref{pke-from-three-xors:sec:hint}.

\head{From these tables to noise}
The generator of Appendices~\ref{sec:generator-plan}--\ref{pke-from-three-xors:sec:quad}
supplies the table of coins for each row. The second requirement
is that certain additions to a table should preserve the distribution
seen on its public set. Appendix~\ref{sec:shift-plan} states which
changes are needed. Appendices~\ref{pke-from-three-xors:sec:forest}--\ref{pke-from-three-xors:sec:shift}
construct the spaces and reductions. Appendix~\ref{pke-from-three-xors:sec:identity}
proves shift invariance. Theorem~\ref{pke-from-three-xors:block:thm:system}
combines this result with the generator and checks the dimensions
and bias needed for compression.

\head{From noise to a readable encoding}
Appendix~\ref{pke-from-three-xors:sec:prelim} fixes finite security
conventions and proves the auxiliary tools. The definition of a cell
program and the requirements on a noise system appear together in
Appendix~\ref{pke-from-three-xors:sec:block}. For the central privacy
argument, see Theorem~\ref{pke-from-three-xors:block:thm:walk}.
For the list of points, the linear decoder and the cost of the
repetitions, see Theorem~\ref{pke-from-three-xors:block:thm:texts}.

\head{From an encoding to iO}
Appendices~\ref{pke-from-small-obfuscator:obf:sec:tree}--\ref{pke-from-small-obfuscator:obf:sec:path}
turn a sufficiently small obfuscator into a path-hiding encoding.
Appendix~\ref{pke-from-three-xors:sec:obf} constructs that small
obfuscator by compression. Appendix~\ref{pke-from-three-xors:sec:uniform}
sets all lengths, gives a uniform public sampler and accounts for
every loss at both scales. Substituting these bounds into
Section~\ref{sec:params} completes the proof from
Assumption~\ref{ass:lwe}.

\head{Attribution}
The compression, noise and two-scale arguments in Appendices A--B and F--T
adapt the public text of~\cite{note18}. Appendices C--E
adapt the path-hiding proof of~\cite{note33}. Appendix~\ref{app:scheme}
adapts the shared-table proof of~\cite{note75} to the modular
identity of Appendix~\ref{app:modular}. We use the CC0~1.0 release identified in the bibliography. The appendix letters,
theorem numbers and cross-references throughout are local to this
paper.

\clearpage
\appendix
\setlength{\emergencystretch}{3em}
\setlength{\tabcolsep}{3.1pt}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\setlist[description]{leftmargin=1.5em,labelindent=0pt}
\renewcommand{\theHtheorem}{appendix.\thesection.\arabic{theorem}}
\renewcommand{\theHequation}{appendix.\thesection.\arabic{equation}}
\allowdisplaybreaks[1]
\begingroup\makeatletter
\let\eps\undefined\newcommand{\eps}{\varepsilon}
\let\F\undefined\newcommand{\F}{\mathbb{F}_2}
\let\bits\undefined\newcommand{\bits}[1]{\{0,1\}^{#1}}
\let\Bl\undefined\newcommand{\Bl}{\mathcal{B}}
\let\TSA\undefined\newcommand{\TSA}{\mathsf{TSA}}
\let\ind\undefined\newcommand{\ind}[2]{\mathrel{\approx^{#1}_{#2}}}
\let\Sp\undefined\newcommand{\Sp}{\operatorname{Sp}}
\let\aux\undefined\newcommand{\aux}{\mathsf{aux}}
\let\blsim\undefined\newcommand{\blsim}[2]{\mathrel{\simeq^{#1}_{#2}}}
\let\blB\undefined\newcommand{\blB}{\mathfrak{B}}
\let\blA\undefined\newcommand{\blA}{\mathfrak{A}}
\let\obfe\undefined\newcommand{\obfe}[1]{\mathsf{e}_{#1}}
\let\PRG\undefined\newcommand{\PRG}{\mathsf{PRG}}
\let\hib\undefined\newcommand{\hib}[1]{\mathbf{#1}}
\let\hio\undefined\newcommand{\hio}{\mathsf o}
\let\tbB\undefined\newcommand{\tbB}{\mathsf B}
\let\tbP\undefined\newcommand{\tbP}{\mathcal P}
\let\Thin\undefined\newcommand{\Thin}{\mathsf{Thin}}
\let\hiv\undefined\newcommand{\hiv}{\mathsf v}
\let\hil\undefined\newcommand{\hil}{\mathsf l}
\let\hir\undefined\newcommand{\hir}{\mathsf r}
\let\step\undefined\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}}
\let\rwlo\undefined\newcommand{\rwlo}{\mathsf{lo}}
\let\low\undefined\newcommand{\low}{\operatorname{low}}
\let\rwcd\undefined\newcommand{\rwcd}{\mathsf{cd}}
\let\rwh\undefined\newcommand{\rwh}{\mathsf{hf}}
\let\rwRest\undefined\newcommand{\rwRest}{\mathsf{Rem}}
\let\rwCof\undefined\newcommand{\rwCof}{\mathsf{Cof}}
\let\blp\undefined\newcommand{\blp}{\mathfrak{p}}
\let\spS\undefined\newcommand{\spS}{\mathsf{S}}
\let\foop\undefined\newcommand{\foop}{\operatorname{op}}
\let\fowin\undefined\newcommand{\fowin}{\operatorname{win}}
\let\fox\undefined\newcommand{\fox}[1]{\mathbf x_{#1}}
\let\fostr\undefined\newcommand{\fostr}{\varsigma}
\let\fod\undefined\newcommand{\fod}{\mathsf d}
\let\foy\undefined\newcommand{\foy}{\mathsf y}
\let\focar\undefined\newcommand{\focar}{\operatorname{car}}
\let\rwV\undefined\newcommand{\rwV}{\mathsf V}
\let\set\undefined\newcommand{\set}[1]{[\![#1]\!]}
\let\foce\undefined\newcommand{\foce}{\mathsf{ce}}
\let\spC\undefined\newcommand{\spC}{\mathsf{C}}
\let\spM\undefined\newcommand{\spM}{\mathsf{M}}
\let\spL\undefined\newcommand{\spL}{\mathsf{L}}
\let\spB\undefined\newcommand{\spB}{\mathsf{B}}
\let\trIn\undefined\newcommand{\trIn}{\mathsf{In}}
\let\trG\undefined\newcommand{\trG}{\mathsf{Ga}}
\let\trTr\undefined\newcommand{\trTr}{\mathsf{Tr}}
\let\trP\undefined\newcommand{\trP}{\mathsf{Path}}
\let\trh\undefined\newcommand{\trh}{\mathsf{h}}
\let\spP\undefined\newcommand{\spP}{\mathsf{P}}
\let\nzX\undefined\newcommand{\nzX}{\mathcal{X}}
\let\nzed\undefined\newcommand{\nzed}{\mathrm{ed}}
\let\spH\undefined\newcommand{\spH}{\mathsf{H}}
\let\spQ\undefined\newcommand{\spQ}{\mathsf{Q}}
\let\lned\undefined\newcommand{\lned}{\mathsf e}
\let\nzcc\undefined\newcommand{\nzcc}{\mathsf{c}}
\let\nzt\undefined\newcommand{\nzt}{\mathsf{t}}
\let\lndw\undefined\newcommand{\lndw}{\mathsf{dw}}
\let\qdd\undefined\newcommand{\qdd}{\mathfrak{d}}
\let\shbelow\undefined\newcommand{\shbelow}{\operatorname{down}}
\let\rcEntry\undefined\newcommand{\rcEntry}{\mathtt{entry}}
\let\rcCopy\undefined\newcommand{\rcCopy}{\mathtt{copy}}
\let\rcReal\undefined\newcommand{\rcReal}{\mathtt{real}}
\let\rcRen\undefined\newcommand{\rcRen}{\mathtt{ren}}
\let\rcNrm\undefined\newcommand{\rcNrm}{\mathtt{nrm}}
\let\rcShr\undefined\newcommand{\rcShr}{\mathtt{shr}}
\let\rcCp\undefined\newcommand{\rcCp}{\mathtt{cov}}
\let\rcKey\undefined\newcommand{\rcKey}{\mathtt{key}}
\let\rcItem\undefined\newcommand{\rcItem}{\mathtt{item}}
\let\rcOp\undefined\newcommand{\rcOp}{\mathtt{end}}
\let\shks\undefined\newcommand{\shks}{\mathbf c}
\let\shto\undefined\newcommand{\shto}{\tau^\circ}
\let\shwing\undefined\newcommand{\shwing}{\operatorname{kw}}
\let\shx\undefined\newcommand{\shx}{\mathsf x}
\let\foLf\undefined\newcommand{\foLf}{\mathsf{Lf}}
\let\shLf\undefined\newcommand{\shLf}{\foLf}
\let\foRg\undefined\newcommand{\foRg}{\mathsf{Rg}}
\let\shRg\undefined\newcommand{\shRg}{\foRg}
\let\shq\undefined\newcommand{\shq}{\mathsf q}
\let\pad\undefined\newcommand{\pad}{\mathsf{pad}}
\let\shl\undefined\newcommand{\shl}{\mathsf l}
\let\shob\undefined\newcommand{\shob}[1]{\mathtt{#1}}
\let\shroute\undefined\newcommand{\shroute}{\operatorname{route}}
\let\shp\undefined\newcommand{\shp}{\mathsf p}
\let\shOwed\undefined\newcommand{\shOwed}{\mathsf{Err}}
\let\qdTy\undefined\newcommand{\qdTy}{\mathsf{Ty}}
\let\blc\undefined\newcommand{\blc}{\mathsf{c}}
\let\unH\undefined\newcommand{\unH}{\mathsf{Hyp}}
\let\quG\undefined\newcommand{\quG}{\mathcal{G}}
\let\quR\undefined\newcommand{\quR}{\mathcal{S}}
\providecommand{\bitmap}[2]{\begin{scope}[xshift=#1cm,x=0.24cm,y=-0.24cm]
\foreach \bmi in {#2}{\pgfmathtruncatemacro{\bmr}{\bmi/8}\pgfmathtruncatemacro{\bmc}{\bmi-8*\bmr}
\fill[black!65] (\bmc,\bmr) rectangle ++(1,1);}
\draw (0,0) rectangle (8,8);\end{scope}}
\let\N\undefined\newcommand{\N}{\mathbb{N}}
\let\Un\undefined\newcommand{\Un}{\mathsf{U}}
\let\maj\undefined\newcommand{\maj}{\operatorname{maj}}
\let\val\undefined\newcommand{\val}{\operatorname{val}}
\let\prout\undefined\newcommand{\prout}{\mathsf{out}}
\let\Desc\undefined\newcommand{\Desc}{\mathsf{Desc}}
\let\prcode\undefined\newcommand{\prcode}{\mathsf{code}}
\let\rk\undefined\newcommand{\rk}{\operatorname{rk}}
\let\Ex\undefined\newcommand{\Ex}{\mathbb{E}}
\let\prstr\undefined\newcommand{\prstr}{\mathsf{str}}
\let\prplace\undefined\newcommand{\prplace}{\mathsf{pos}}
\let\Dec\undefined\newcommand{\Dec}{\mathsf{Dec}}
\let\Sim\undefined\newcommand{\Sim}{\mathsf{Sim}}
\let\prl\undefined\newcommand{\prl}{\mathsf{l}}
\let\prr\undefined\newcommand{\prr}{\mathsf{r}}
\let\Gb\undefined\newcommand{\Gb}{\mathsf{Gb}}
\let\Ev\undefined\newcommand{\Ev}{\mathsf{Ev}}
\let\Hint\undefined\newcommand{\Hint}{\mathsf{Hint}}
\let\Tab\undefined\newcommand{\Tab}{\mathcal{R}}
\let\prgl\undefined\newcommand{\prgl}{\operatorname{gl}}
\let\Gen\undefined\newcommand{\Gen}{\mathsf{Gen}}
\let\Enc\undefined\newcommand{\Enc}{\mathsf{Enc}}
\let\Obf\undefined\newcommand{\Obf}{\mathcal{O}}
\let\Eval\undefined\newcommand{\Eval}{\mathsf{Eval}}
\let\coin\undefined\newcommand{\coin}{\mathsf{coin}}
\let\tab\undefined\newcommand{\tab}{\mathsf{tab}}
\let\make\undefined\newcommand{\make}{\mathsf{make}}
\let\good\undefined\newcommand{\good}{\mathsf{good}}
\let\rd\undefined\newcommand{\rd}{\mathsf{read}}
\let\bla\undefined\newcommand{\bla}{\mathsf{a}}
\let\obfT\undefined\newcommand{\obfT}{\mathsf{T}}
\let\Next\undefined\newcommand{\Next}{\mathsf{Next}}
\let\Out\undefined\newcommand{\Out}{\mathsf{Out}}
\let\obfsib\undefined\newcommand{\obfsib}[2]{#1\langle#2\rangle}
\let\Co\undefined\newcommand{\Co}{\mathsf{Co}}
\let\Read\undefined\newcommand{\Read}{\mathsf{Read}}
\let\frsg\undefined\newcommand{\frsg}{\operatorname{sgn}}
\let\frG\undefined\newcommand{\frG}{f}
\let\OW\undefined\newcommand{\OW}{\mathsf{OW}}
\let\frbias\undefined\newcommand{\frbias}{\operatorname{bias}}
\let\Z\undefined\newcommand{\Z}{\mathbb{Z}}
\let\hiW\undefined\newcommand{\hiW}{\mathcal W}
\let\ev\undefined\newcommand{\ev}{\operatorname{ev}}
\let\hiC\undefined\newcommand{\hiC}{\mathsf C}
\let\hiI\undefined\newcommand{\hiI}{\mathcal I}
\let\hiJ\undefined\newcommand{\hiJ}{\mathcal J}
\let\hip\undefined\newcommand{\hip}{\mathsf p}
\let\hiout\undefined\newcommand{\hiout}{\mathsf{out}}
\let\tbptr\undefined\newcommand{\tbptr}{\mathsf{ptr}}
\let\tblab\undefined\newcommand{\tblab}{\mathsf{idx}}
\let\tbD\undefined\newcommand{\tbD}{\mathcal D}
\let\tbVis\undefined\newcommand{\tbVis}{\mathsf{Vis}}
\let\tbLow\undefined\newcommand{\tbLow}{\mathsf{Low}}
\let\tbY\undefined\newcommand{\tbY}{\mathsf Y}
\let\tbZ\undefined\newcommand{\tbZ}{\mathsf Z}
\let\tbA\undefined\newcommand{\tbA}{\mathcal A}
\let\tbC\undefined\newcommand{\tbC}{\mathcal C}
\let\bel\undefined\newcommand{\bel}{\operatorname{bel}}
\let\dep\undefined\newcommand{\dep}{\operatorname{dep}}
\let\Own\undefined\newcommand{\Own}{\mathsf{O}}
\let\Mk\undefined\newcommand{\Mk}{\mathsf{M}}
\let\Tr\undefined\newcommand{\Tr}{\mathcal{T}}
\let\fl\undefined\newcommand{\fl}{\operatorname{sgm}}
\let\col\undefined\newcommand{\col}{\operatorname{col}}
\let\rwY\undefined\newcommand{\rwY}{\mathcal Y}
\let\rwE\undefined\newcommand{\rwE}{\mathcal E}
\let\rwk\undefined\newcommand{\rwk}{\mathsf k}
\let\rwP\undefined\newcommand{\rwP}{\mathfrak P}
\let\rworg\undefined\newcommand{\rworg}{\operatorname{org}}
\let\rwLeft\undefined\newcommand{\rwLeft}{\mathsf{Left}}
\let\rwRight\undefined\newcommand{\rwRight}{\mathsf{Right}}
\let\rwcl\undefined\newcommand{\rwcl}{\operatorname{cl}}
\let\rwCls\undefined\newcommand{\rwCls}{\mathsf{Cls}}
\let\rwc\undefined\newcommand{\rwc}{\mathsf c}
\let\rwCross\undefined\newcommand{\rwCross}{\mathsf{Cross}}
\let\rwS\undefined\newcommand{\rwS}{\mathfrak S}
\let\rwLet\undefined\newcommand{\rwLet}{\mathsf{Agg}}
\let\rwSh\undefined\newcommand{\rwSh}{\mathcal Z}
\let\rwside\undefined\newcommand{\rwside}{\operatorname{side}}
\let\rwt\undefined\newcommand{\rwt}{\mathsf t}
\let\rwlive\undefined\newcommand{\rwlive}{\operatorname{live}}
\let\rwpar\undefined\newcommand{\rwpar}{\operatorname{par}}
\let\rwKey\undefined\newcommand{\rwKey}{\mathsf{Key}}
\let\rwUni\undefined\newcommand{\rwUni}{\mathsf{Uni}}
\let\rwMk\undefined\newcommand{\rwMk}{\mathsf{Msk}}
\let\rwN\undefined\newcommand{\rwN}{\mathsf{Fac}}
\let\rwG\undefined\newcommand{\rwG}{\mathfrak G}
\let\rwcom\undefined\newcommand{\rwcom}{\mathsf{com}}
\let\rwown\undefined\newcommand{\rwown}{\mathsf{own}}
\let\rwmsk\undefined\newcommand{\rwmsk}{\mathsf{msk}}
\let\rwm\undefined\newcommand{\rwm}{\mathsf m}
\let\rwIt\undefined\newcommand{\rwIt}{\mathsf{It}}
\let\rwit\undefined\newcommand{\rwit}{\operatorname{it}}
\let\rwq\undefined\newcommand{\rwq}{\mathsf q}
\let\rwPrd\undefined\newcommand{\rwPrd}{\mathsf{Prd}}
\let\rwfac\undefined\newcommand{\rwfac}{\operatorname{fac}}
\let\rwfst\undefined\newcommand{\rwfst}{\mathsf{fst}}
\let\rwsnd\undefined\newcommand{\rwsnd}{\mathsf{snd}}
\let\rwPr\undefined\newcommand{\rwPr}{\mathsf{Pairs}}
\let\rwnd\undefined\newcommand{\rwnd}{\mathsf{nd}}
\let\rwgrow\undefined\newcommand{\rwgrow}{\operatorname{grow}}
\let\rwwd\undefined\newcommand{\rwwd}{\operatorname{wd}}
\let\rwPad\undefined\newcommand{\rwPad}{\mathsf{Pad}}
\let\rwCmp\undefined\newcommand{\rwCmp}{\mathsf{Cmp}}
\let\rwnm\undefined\newcommand{\rwnm}[3]{\langle #1,#2,#3\rangle}
\let\rwhf\undefined\newcommand{\rwhf}[1]{\langle #1\rangle}
\let\rwleg\undefined\newcommand{\rwleg}{\mathsf{arm}}
\let\rwri\undefined\newcommand{\rwri}{\mathsf{ri}}
\let\rwle\undefined\newcommand{\rwle}{\mathsf{le}}
\let\rwsh\undefined\newcommand{\rwsh}{\mathsf{sh}}
\let\rwanc\undefined\newcommand{\rwanc}{\operatorname{anc}}
\let\rwfall\undefined\newcommand{\rwfall}{\mathsf{dsc}}
\let\rwsg\undefined\newcommand{\rwsg}{\mathsf{sg}}
\let\rwrt\undefined\newcommand{\rwrt}{\mathsf{rt}}
\let\rwlf\undefined\newcommand{\rwlf}{\mathsf{lf}}
\let\rwcore\undefined\newcommand{\rwcore}{\mathsf{core}}
\let\qdsg\undefined\newcommand{\qdsg}{\operatorname{sign}}
\let\qdC\undefined\newcommand{\qdC}{\mathsf{Cm}}
\let\qdL\undefined\newcommand{\qdL}{\rwLet}
\let\qdPost\undefined\newcommand{\qdPost}{\mathsf{Post}}
\let\qdlet\undefined\newcommand{\qdlet}{\operatorname{agg}}
\let\qdRoom\undefined\newcommand{\qdRoom}{\mathsf{PostSp}}
\let\qdsrc\undefined\newcommand{\qdsrc}{\operatorname{payload}}
\let\qdOut\undefined\newcommand{\qdOut}{\mathsf{New}}
\let\qdMix\undefined\newcommand{\qdMix}{\mathsf{Mixed}}
\let\qdB\undefined\newcommand{\qdB}{\mathsf{B}}
\let\qdN\undefined\newcommand{\qdN}{\mathsf{N}}
\let\qdb\undefined\newcommand{\qdb}{\mathsf{b}}
\let\qdFac\undefined\newcommand{\qdFac}{\mathsf{Opn}}
\let\qdn\undefined\newcommand{\qdn}{\mathsf{n}}
\let\qdD\undefined\newcommand{\qdD}{\mathfrak{D}}
\let\qdKn\undefined\newcommand{\qdKn}{\mathsf{Known}}
\let\qdkind\undefined\newcommand{\qdkind}{\operatorname{kind}}
\let\qdstr\undefined\newcommand{\qdstr}{\operatorname{str}}
\let\qdWin\undefined\newcommand{\qdWin}{\mathsf{Win}}
\let\qdRo\undefined\newcommand{\qdRo}{\mathsf{Ro}}
\let\qdrole\undefined\newcommand{\qdrole}{\operatorname{role}}
\let\qdG\undefined\newcommand{\qdG}{\mathsf{G}}
\let\qdW\undefined\newcommand{\qdW}{\mathsf{W}}
\let\qdpl\undefined\newcommand{\qdpl}{\operatorname{sct}}
\let\qdview\undefined\newcommand{\qdview}{\mathsf{view}}
\let\qdTm\undefined\newcommand{\qdTm}{\mathfrak{C}_0}
\let\qdc\undefined\newcommand{\qdc}[1]{\mathsf{#1}}
\let\qdst\undefined\newcommand{\qdst}[1]{\Own\{#1\}}
\let\qdlen\undefined\newcommand{\qdlen}{\mathsf{len}}
\let\qde\undefined\newcommand{\qde}{\mathsf{e}}
\let\qdsz\undefined\newcommand{\qdsz}{c_*}
\let\qdSo\undefined\newcommand{\qdSo}{\mathsf{S}}
\let\qdCmp\undefined\newcommand{\qdCmp}{\mathsf{Cp}}
\let\qdso\undefined\newcommand{\qdso}{\mathsf{s}}
\let\qdcell\undefined\newcommand{\qdcell}{\operatorname{cell}}
\let\qdwin\undefined\newcommand{\qdwin}{\operatorname{win}}
\let\qdSg\undefined\newcommand{\qdSg}{\mathfrak{C}}
\let\foSy\undefined\newcommand{\foSy}{\mathsf{Sy}}
\let\focl\undefined\newcommand{\focl}{\operatorname{cl}}
\let\foPoly\undefined\newcommand{\foPoly}{\mathsf{Poly}}
\let\foMon\undefined\newcommand{\foMon}{\mathsf{Mon}}
\let\fok\undefined\newcommand{\fok}{\mathsf c}
\let\foc\undefined\newcommand{\foc}{\qdsz}
\let\foX\undefined\newcommand{\foX}{\circ}
\let\foNd\undefined\newcommand{\foNd}{\mathsf{Nd}}
\let\foco\undefined\newcommand{\foco}{\operatorname{co}}
\let\fom\undefined\newcommand{\fom}{\mathfrak m}
\let\foSt\undefined\newcommand{\foSt}{\mathsf{St}}
\let\fosrc\undefined\newcommand{\fosrc}{\operatorname{src}}
\let\focode\undefined\newcommand{\focode}{\operatorname{code}}
\let\fonm\undefined\newcommand{\fonm}{\operatorname{nm}}
\let\fost\undefined\newcommand{\fost}{\mathsf g}
\let\focut\undefined\newcommand{\focut}{\operatorname{cut}}
\let\fowd\undefined\newcommand{\fowd}{\operatorname{wd}}
\let\foOp\undefined\newcommand{\foOp}{\mathsf{Op}}
\let\foex\undefined\newcommand{\foex}{\operatorname{ex}}
\let\foEx\undefined\newcommand{\foEx}{\operatorname{Ex}}
\let\fogrp\undefined\newcommand{\fogrp}{\operatorname{grp}}
\let\foRs\undefined\newcommand{\foRs}{\mathsf{Rs}}
\let\foph\undefined\newcommand{\foph}{\operatorname{ph}}
\let\foemp\undefined\newcommand{\foemp}{\langle\rangle}
\let\foHc\undefined\newcommand{\foHc}{\mathsf{Hc}}
\let\foSb\undefined\newcommand{\foSb}{\mathsf{Sb}}
\let\foh\undefined\newcommand{\foh}{\mathfrak h}
\let\foR\undefined\newcommand{\foR}{\mathsf R}
\let\foL\undefined\newcommand{\foL}{\mathsf L}
\let\foLine\undefined\newcommand{\foLine}{\mathsf{Line}}
\let\fort\undefined\newcommand{\fort}{\mathsf{rp}}
\let\folt\undefined\newcommand{\folt}{\mathsf{lp}}
\let\foJ\undefined\newcommand{\foJ}{\mathsf J}
\let\fonear\undefined\newcommand{\fonear}{\operatorname{near}}
\let\fopay\undefined\newcommand{\fopay}{\operatorname{unk}}
\let\fon\undefined\newcommand{\fon}{\natural}
\let\fot\undefined\newcommand{\fot}{\mathbf t}
\let\foK\undefined\newcommand{\foK}{\mathcal K}
\let\foDis\undefined\newcommand{\foDis}{\mathsf{Dis}}
\let\foDisp\undefined\newcommand{\foDisp}{\mathsf{Dis}^+}
\let\foM\undefined\newcommand{\foM}{\mathfrak M}
\let\foCp\undefined\newcommand{\foCp}{\mathsf{Pc}}
\let\fob\undefined\newcommand{\fob}{\mathbf g}
\let\foht\undefined\newcommand{\foht}{{\mathsf{ht}}}
\let\foCe\undefined\newcommand{\foCe}{\mathsf{Ce}}
\let\foZn\undefined\newcommand{\foZn}{\mathsf{Stc}}
\let\foab\undefined\newcommand{\foab}{\mathsf{ab}}
\let\fous\undefined\newcommand{\fous}{\mathsf{us}}
\let\foRow\undefined\newcommand{\foRow}{\mathsf{Row}}
\let\foCh\undefined\newcommand{\foCh}{\mathsf{Ch}}
\let\fosp\undefined\newcommand{\fosp}{\mathsf{sp}}
\let\folaw\undefined\newcommand{\folaw}{\operatorname{sc}}
\let\forw\undefined\newcommand{\forw}{\mathsf{rw}}
\let\focf\undefined\newcommand{\focf}{\mathsf{cf}}
\let\foPd\undefined\newcommand{\foPd}{\mathsf{Pd}}
\let\foTk\undefined\newcommand{\foTk}{\mathsf{Tk}}
\let\foxi\undefined\newcommand{\foxi}{{\bar\xi}}
\let\fotk\undefined\newcommand{\fotk}{\mathfrak t}
\let\fofi\undefined\newcommand{\fofi}{\mathsf{fi}}
\let\fose\undefined\newcommand{\fose}{\mathsf{se}}
\let\foSH\undefined\newcommand{\foSH}{\mathfrak{Sh}}
\let\nzA\undefined\newcommand{\nzA}{\mathfrak{A}}
\let\nzB\undefined\newcommand{\nzB}{\mathfrak{B}}
\let\nzp\undefined\newcommand{\nzp}{\mathfrak{p}}
\let\nzz\undefined\newcommand{\nzz}{\mathsf{z}}
\let\nzneg\undefined\newcommand{\nzneg}{\operatorname{neg}}
\let\nzpc\undefined\newcommand{\nzpc}{\operatorname{pc}}
\let\nzF\undefined\newcommand{\nzF}{n_{\mathrm{tr}}}
\let\trf\undefined\newcommand{\trf}{\mathsf{f}}
\let\nzW\undefined\newcommand{\nzW}{W}
\let\wt\undefined\newcommand{\wt}{\mathsf{wt}}
\let\nzc\undefined\newcommand{\nzc}{\mathfrak{c}}
\let\nzCol\undefined\newcommand{\nzCol}{\mathsf{Col}}
\let\pl\undefined\newcommand{\pl}{\operatorname{pl}}
\let\cell\undefined\newcommand{\cell}{\operatorname{cell}}
\let\Al\undefined\newcommand{\Al}{\operatorname{Al}}
\let\ps\undefined\newcommand{\ps}{\operatorname{ps}}
\let\gr\undefined\newcommand{\gr}{\operatorname{gr}}
\let\pos\undefined\newcommand{\pos}{\operatorname{pos}}
\let\nzzero\undefined\newcommand{\nzzero}{\mathbf{0}}
\let\nx\undefined\newcommand{\nx}{\operatorname{nx}}
\let\push\undefined\newcommand{\push}{\operatorname{push}}
\let\trg\undefined\newcommand{\trg}{\mathsf{g}}
\let\nzs\undefined\newcommand{\nzs}{\mathfrak{s}}
\let\nzo\undefined\newcommand{\nzo}{\mathsf{o}}
\let\nzin\undefined\newcommand{\nzin}{\mathrm{in}}
\let\nzK\undefined\newcommand{\nzK}{\mathfrak{K}}
\let\nzP\undefined\newcommand{\nzP}{\mathfrak{P}}
\let\home\undefined\newcommand{\home}{\operatorname{prim}}
\let\nzk\undefined\newcommand{\nzk}{\mathsf{k}}
\let\nzO\undefined\newcommand{\nzO}{\mathfrak{O}}
\let\enc\undefined\newcommand{\enc}{\operatorname{enc}}
\let\nzsg\undefined\newcommand{\nzsg}{\operatorname{sg}}
\let\nzm\undefined\newcommand{\nzm}{\mathsf{m}}
\let\ins\undefined\newcommand{\ins}{\operatorname{ins}}
\let\nzL\undefined\newcommand{\nzL}{\mathcal{L}}
\let\btw\undefined\newcommand{\btw}{\operatorname{btw}}
\let\old\undefined\newcommand{\old}{\operatorname{old}}
\let\St\undefined\newcommand{\St}{\operatorname{St}}
\let\spR\undefined\newcommand{\spR}{\mathsf{R}}
\let\lnv\undefined\newcommand{\lnv}{\mathsf v}
\let\lnY\undefined\newcommand{\lnY}{\mathcal Y}
\let\lny\undefined\newcommand{\lny}{\mathbf y}
\let\lnw\undefined\newcommand{\lnw}{\mathsf w}
\let\lnEd\undefined\newcommand{\lnEd}{\mathsf{Ed}}
\let\lnlev\undefined\newcommand{\lnlev}{\operatorname{lev}}
\let\lnW\undefined\newcommand{\lnW}{\operatorname{win}}
\let\lnbit\undefined\newcommand{\lnbit}{\operatorname{bit}}
\let\lntail\undefined\newcommand{\lntail}{\operatorname{tail}}
\let\lndesc\undefined\newcommand{\lndesc}{\operatorname{desc}}
\let\lncf\undefined\newcommand{\lncf}{\mathsf{cf}}
\let\lnSk\undefined\newcommand{\lnSk}{\mathsf{Sk}}
\let\lninp\undefined\newcommand{\lninp}{\operatorname{inp}}
\let\lni\undefined\newcommand{\lni}{\mathfrak i}
\let\lnf\undefined\newcommand{\lnf}{\mathsf f}
\let\lnitem\undefined\newcommand{\lnitem}{\operatorname{item}}
\let\lnq\undefined\newcommand{\lnq}{\mathfrak q}
\let\lnrd\undefined\newcommand{\lnrd}{\operatorname{rd}}
\let\lnnum\undefined\newcommand{\lnnum}{\operatorname{num}}
\let\lnx\undefined\newcommand{\lnx}{\mathfrak x}
\let\lntw\undefined\newcommand{\lntw}{\mathsf{tw}}
\let\lne\undefined\newcommand{\lne}{\mathfrak e}
\let\lnnext\undefined\newcommand{\lnnext}{\operatorname{next}}
\let\lnn\undefined\newcommand{\lnn}{\mathfrak n}
\let\lncw\undefined\newcommand{\lncw}{\mathsf{cw}}
\let\lnid\undefined\newcommand{\lnid}{{\mathrm{un}}}
\let\lnr\undefined\newcommand{\lnr}{\mathfrak r}
\let\lnsel\undefined\newcommand{\lnsel}{\mathsf{sel}}
\let\lnup\undefined\newcommand{\lnup}{\mathsf{up}}
\let\lnrn\undefined\newcommand{\lnrn}{\mathsf{rn}}
\let\lnsc\undefined\newcommand{\lnsc}{\mathsf{sc}}
\let\lnfl\undefined\newcommand{\lnfl}{\mathsf{fl}}
\let\lnnm\undefined\newcommand{\lnnm}[1]{\ulcorner #1\urcorner}
\let\lnp\undefined\newcommand{\lnp}{\mathbf x}
\let\lnmid\undefined\newcommand{\lnmid}{\mathsf{mid}}
\let\lnHo\undefined\newcommand{\lnHo}{H^{\circ}}
\let\lnknown\undefined\newcommand{\lnknown}{\mathsf{known}}
\let\lnDb\undefined\newcommand{\lnDb}{\mathsf{Er}}
\let\lnfac\undefined\newcommand{\lnfac}{\mathsf{fac}}
\let\lncount\undefined\newcommand{\lncount}{N_{\mathrm{fac}}}
\let\lnk\undefined\newcommand{\lnk}{k_{\mathrm{fac}}}
\let\shlev\undefined\newcommand{\shlev}{\ell}
\let\shih\undefined\newcommand{\shih}{{\hat\imath}}
\let\shjh\undefined\newcommand{\shjh}{{\hat\jmath}}
\let\sho\undefined\newcommand{\sho}{\mathsf{dg}}
\let\shWo\undefined\newcommand{\shWo}{W^\circ}
\let\shdp\undefined\newcommand{\shdp}{\bar d}
\let\shht\undefined\newcommand{\shht}{\foht}
\let\shseg\undefined\newcommand{\shseg}{\operatorname{seg}}
\let\shk\undefined\newcommand{\shk}{\fok}
\let\shfm\undefined\newcommand{\shfm}{\mathsf{fm}}
\let\shrc\undefined\newcommand{\shrc}{\operatorname{rc}}
\let\shsh\undefined\newcommand{\shsh}{\operatorname{sh}}
\let\shSt\undefined\newcommand{\shSt}{\mathsf{Sh}}
\let\shce\undefined\newcommand{\shce}{\foce}
\let\shinp\undefined\newcommand{\shinp}{\operatorname{inp}}
\let\shkd\undefined\newcommand{\shkd}{\operatorname{kn}}
\let\shh\undefined\newcommand{\shh}{\mathfrak o}
\let\shs\undefined\newcommand{\shs}{\chi}
\let\shbit\undefined\newcommand{\shbit}{\operatorname{bit}}
\let\shboth\undefined\newcommand{\shboth}{\operatorname{both}}
\let\shdec\undefined\newcommand{\shdec}{\mathsf{dec}}
\let\shct\undefined\newcommand{\shct}{\mathsf{ct}}
\let\shu\undefined\newcommand{\shu}{\mathsf u}
\let\shid\undefined\newcommand{\shid}{\mathsf{id}}
\let\shplane\undefined\newcommand{\shplane}{\operatorname{prod}}
\let\shy\undefined\newcommand{\shy}{\mathsf y}
\let\shpay\undefined\newcommand{\shpay}{\wp}
\let\shf\undefined\newcommand{\shf}{\mathsf f}
\let\shw\undefined\newcommand{\shw}{\mathsf w}
\let\shtw\undefined\newcommand{\shtw}{\operatorname{tw}}
\let\she\undefined\newcommand{\she}{\mathsf e}
\let\shtail\undefined\newcommand{\shtail}{\operatorname{tail}}
\let\shxo\undefined\newcommand{\shxo}{x^\circ}
\let\rcCell\undefined\newcommand{\rcCell}{\mathtt{cell}}
\let\shV\undefined\newcommand{\shV}{\mathsf Y}
\let\rcShift\undefined\newcommand{\rcShift}{\mathtt{shift}}
\let\rcLink\undefined\newcommand{\rcLink}{\mathtt{link}}
\let\shsy\undefined\newcommand{\shsy}{\mathsf{sy}}
\let\shd\undefined\newcommand{\shd}{\mathsf d}
\let\shRt\undefined\newcommand{\shRt}{\mathsf{Rt}}
\let\shvs\undefined\newcommand{\shvs}{\boldsymbol\upsilon}
\let\shwd\undefined\newcommand{\shwd}{\operatorname{word}}
\let\shix\undefined\newcommand{\shix}{\operatorname{ix}}
\let\shtg\undefined\newcommand{\shtg}{\operatorname{ac}}
\let\shname\undefined\newcommand{\shname}{\operatorname{name}}
\let\shPC\undefined\newcommand{\shPC}{\operatorname{cut}^{\rm pl}}
\let\shNC\undefined\newcommand{\shNC}{\operatorname{cut}^{\rm nf}}
\let\shREN\undefined\newcommand{\shREN}{\mathsf{Ren}}
\let\shSH\undefined\newcommand{\shSH}{\mathsf{Shr}}
\let\shtag\undefined\newcommand{\shtag}{\operatorname{tag}}
\let\shlist\undefined\newcommand{\shlist}{\operatorname{list}}
\let\shF\undefined\newcommand{\shF}{\mathfrak F}
\let\shAdm\undefined\newcommand{\shAdm}{\mathsf{Adm}}
\let\shout\undefined\newcommand{\shout}{\operatorname{out}}
\let\shrest\undefined\newcommand{\shrest}[1]{\varrho^{\mathrm{#1}}}
\let\shfst\undefined\newcommand{\shfst}{u}
\let\shsnd\undefined\newcommand{\shsnd}{v}
\let\shcv\undefined\newcommand{\shcv}{\mathsf{cv}}
\let\shCP\undefined\newcommand{\shCP}{\mathsf{Cov}}
\let\shKeys\undefined\newcommand{\shKeys}{\mathsf{Keys}}
\let\shOut\undefined\newcommand{\shOut}{\mathsf{Post}}
\let\shmix\undefined\newcommand{\shmix}{\operatorname{mix}}
\let\shCross\undefined\newcommand{\shCross}{\mathsf{Cross}}
\let\shlv\undefined\newcommand{\shlv}{\operatorname{lv}}
\let\shRest\undefined\newcommand{\shRest}{\mathsf{Rem}}
\let\shCopy\undefined\newcommand{\shCopy}{\mathsf{Copy}}
\let\shReal\undefined\newcommand{\shReal}{\mathsf{Real}}
\let\shDesc\undefined\newcommand{\shDesc}{\mathsf{Drop}}
\let\shr\undefined\newcommand{\shr}{\mathsf r}
\let\shpos\undefined\newcommand{\shpos}{\operatorname{cat}}
\let\shmono\undefined\newcommand{\shmono}{\operatorname{mono}}
\let\shSp\undefined\newcommand{\shSp}{\mathsf{Dat}}
\let\shPay\undefined\newcommand{\shPay}{\mathsf{Canc}}
\let\shmade\undefined\newcommand{\shmade}{\operatorname{made}}
\let\shcf\undefined\newcommand{\shcf}{\lncf}
\let\shspread\undefined\newcommand{\shspread}{\operatorname{spread}}
\let\shroot\undefined\newcommand{\shroot}{\operatorname{root}}
\let\shlane\undefined\newcommand{\shlane}{\operatorname{nfac}}
\let\shother\undefined\newcommand{\shother}{\operatorname{other}}
\let\shleg\undefined\newcommand{\shleg}{\operatorname{cof}}
\let\shwire\undefined\newcommand{\shwire}{\operatorname{wire}}
\let\shfac\undefined\newcommand{\shfac}{\operatorname{fac}}
\let\shCells\undefined\newcommand{\shCells}{\mathsf{Cells}}
\let\shbp\undefined\newcommand{\shbp}{\operatorname{ind}}
\let\shnext\undefined\newcommand{\shnext}{\operatorname{next}}
\let\shShift\undefined\newcommand{\shShift}{\mathsf{Shift}}
\let\shcand\undefined\newcommand{\shcand}{\operatorname{cand}}
\let\shcs\undefined\newcommand{\shcs}{\operatorname{cs}}
\let\shBirth\undefined\newcommand{\shBirth}{\mathsf{Ind}}
\let\shStart\undefined\newcommand{\shStart}{\mathsf{Init}}
\let\shRide\undefined\newcommand{\shRide}{\mathsf{Trf}}
\let\shfin\undefined\newcommand{\shfin}{\mathsf{fin}}
\let\shpub\undefined\newcommand{\shpub}{\mathsf{pub}}
\let\shhat\undefined\newcommand{\shhat}{\hat p}
\let\shgain\undefined\newcommand{\shgain}{\mathsf{inc}}
\let\shfo\undefined\newcommand{\shfo}{f^\circ}
\let\shknown\undefined\newcommand{\shknown}{\mathsf{known}}
\let\shK\undefined\newcommand{\shK}{\mathsf K}
\let\shO\undefined\newcommand{\shO}{\mathsf{Ans}}
\let\shcut\undefined\newcommand{\shcut}{\operatorname{filter}}
\let\idm\undefined\newcommand{\idm}{\operatorname{mult}}
\let\idK\undefined\newcommand{\idK}{\mathsf{Prod}}
\let\idX\undefined\newcommand{\idX}{\mathsf{Elim}}
\let\idRs\undefined\newcommand{\idRs}{\mathsf{RemSum}}
\let\idRd\undefined\newcommand{\idRd}{\mathsf{TrfSum}}
\let\idS\undefined\newcommand{\idS}{\mathsf{Links}}
\let\idU\undefined\newcommand{\idU}{\mathbf U}
\let\idF\undefined\newcommand{\idF}{\mathbf f}
\let\idVw\undefined\newcommand{\idVw}{\mathsf{View}}
\let\idD\undefined\newcommand{\idD}{\mathcal D}
\let\idk\undefined\newcommand{\idk}{\mathbf k}
\let\idfl\undefined\newcommand{\idfl}{\operatorname{bot}}
\let\idP\undefined\newcommand{\idP}{\mathbf X}
\let\idad\undefined\newcommand{\idad}{\operatorname{ad}}
\let\idSig\undefined\newcommand{\idSig}{\mathsf{Sig}}
\let\idVr\undefined\newcommand{\idVr}{V^\circ}
\let\syr\undefined\newcommand{\syr}{\mathsf{r}}
\let\syq\undefined\newcommand{\syq}{\mathsf{q}}
\let\syM\undefined\newcommand{\syM}{\mathfrak{M}}
\let\syW\undefined\newcommand{\syW}{\mathfrak{W}}
\let\undr\undefined\newcommand{\undr}{\mathsf{dr}}
\let\uny\undefined\newcommand{\uny}{\mathbf{y}}
\let\unE\undefined\newcommand{\unE}{\mathcal{E}}
\let\unG\undefined\newcommand{\unG}{\mathsf{Good}}
\let\quV\undefined\newcommand{\quV}{\mathcal{V}}
\let\quA\undefined\newcommand{\quA}{\mathsf{A}}
\let\quket\undefined\newcommand{\quket}[1]{|#1\rangle}
\let\quWin\undefined\newcommand{\quWin}{\mathsf{Win}}
\let\quC\undefined\newcommand{\quC}{\mathsf{C}}

\makeatother

\clearpage\part{Finite bounds and compression}\label{part:tools}
These appendices give the construction used in Section~\ref{sec:interface}. Parameters here are local. In particular $\lambda$ may denote a label length, and $n$ a number of coordinates. We start with the finite circuit model and the conversion from noise to a compressed encoding.

\section{Conventions and standard tools}\label{pke-from-three-xors:sec:prelim}

Every step of the proof is a finite statement, with explicit sizes and advantages, so that polynomial and subexponential security can share one proof. In this section the standard tools are restated in those terms and we specify the model for the finite construction.

The section is mainly for reference. Readers familiar with the area should look at four items before moving on: the notation $\ind s\eps$ and the word \emph{level} (Definition~\ref{pke-from-three-xors:prelim:def:ind}), the weak pseudorandom function (Definition~\ref{pke-from-three-xors:prelim:def:shallow}), the hint problem (Section~\ref{pke-from-three-xors:prelim:sec:hint}), and tables (Section~\ref{pke-from-three-xors:prelim:sec:tab}).

\subsection{Conventions}\label{pke-from-three-xors:prelim:sec:conv}

Bits are elements of the field $\F$. Unless real numbers are clearly meant, sums of bits and of strings are taken in characteristic two. Let $\N=\{0,1,2,\dots\}$ and $[n]=\{1,\dots,n\}$. We use $\sqcup$ for the disjoint union and $[E]$ for the bit that is $1$ if and only if the condition $E$ holds. Logarithms have base $2$. We set $\lg x=\lfloor\log x\rfloor$ for $x\ge1$, $\lg0=0$, and $0^0=1$. A fraction $a/bc$ means $a/(bc)$. Index sets are finite. Parameters that stand for sizes, lengths, depths, degrees, counts or their logarithms are natural numbers, while advantages and probabilities are real.

A statement holds \emph{for large $n$} if it holds above some bound depending only on the objects chosen before $n$. An \emph{absolute} constant does not depend on any parameter. Rings and algebras have a unit $1$, which subalgebras contain and homomorphisms preserve.

A \emph{string} is an element of $\F^I$ for a finite set $I$. Its length is $|I|$, written $|a|$ for a string $a$. Tuples of strings, families of strings, and maps from a finite set to strings of one length all count as strings. A \emph{space of strings} is a set $\F^I$ with its structure as a vector space. A map between sets of strings is
\begin{itemize}[nosep]
\item a \emph{projection} if every output bit is an input bit or a constant;
\item \emph{$1$-local} if every output bit is a function of at most one input bit; equivalently, every output bit is an input bit, the negation of an input bit, or a constant;
\item \emph{affine} if every output bit is a sum of input bits and a constant;
\item \emph{of degree at most $d$} if every output bit is a sum of products of at most $d$ input bits.
\end{itemize}
Projections do not contain negations and are also called monotone projections. In~\cite{App11,KMT19}, the word projection is used for $1$-local maps. The first three classes are each closed under composition and under forming tuples. Degrees add under products and multiply under composition. Every map on $\ell$ bits has degree at most $\ell$. If a map on $\ell$ bits is of degree at most $d$, then each of its output bits is a sum of at most $(\ell+1)^d$ monomials.

A random variable is a function of a uniform element of a finite nonempty set. We refer to this element as the \emph{coins} of the variable. Random variables introduced separately are independent. When $M$ is a finite nonempty set, the symbol $\Un(M)$ stands for a uniform element of $M$ that is independent of everything else. The \emph{statistical distance} of two random variables is the maximum, over all sets, of the difference of the probabilities that they lie in the set.

\subsection{Circuits, branching programs and descriptions}\label{pke-from-three-xors:prelim:sec:circ}

We measure adversaries and honest algorithms alike by the size of their circuits.

\begin{definition}[Circuits]\label{pke-from-three-xors:prelim:def:circ}
A \emph{circuit of size $s$} is a list of at most $s$ gates. A \emph{wire} is an input bit, a constant or a gate, and a gate applies an arbitrary function $\F^2\to\F$ to two wires that precede it. The \emph{output} is read from a given list of wires. A map on a set of strings of one length \emph{has size $s$} if on this set it is the output of a circuit of size $s$, and \emph{local size $s$} if each output bit has size $s$.

A \emph{probabilistic circuit} of size $s$ is a uniformly chosen member of a finite nonempty family of circuits of size $s$; probabilities include this choice, which is independent of the input.

An \emph{oracle} is a map between two spaces of strings. An \emph{oracle circuit} may also contain \emph{oracle gates}; such a gate takes a query from earlier wires, outputs one fixed bit of the answer, and counts as one gate.
\end{definition}

The \emph{majority} $\maj(x)$ of $x\in\F^N$ is $1$ if more than half of the $x_i$ are $1$, and $0$ otherwise. If $\maj(x)\ne b$, then at least $N/2$ of the $x_i$ differ from $b$.

\begin{lemma}\label{pke-from-three-xors:prelim:lem:circ}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Projections have size $0$, and sizes add under composition and under forming tuples. A map with local size $s$ and $\ell'$ output bits has size $\ell's$. If $f$ has one output bit and size $s$, and $h$ has local size $s_1$, then $f\circ h$ has size $s+(2s+1)s_1$.
\item Let $f,g$ have sizes $s,s'$ and $\ell'$ output bits, and let $b$ have size $s_1$ and one output bit. Then $f+g$, $bf$, $[f=g]$ and $bf+(1+b)g$ have sizes $s+s'+\ell'$, $s_1+s+\ell'$, $s+s'+2\ell'$ and $s_1+s+s'+3\ell'$. The sum and the bitwise product of $N$ maps of size $s$ with $\ell'$ output bits have size $N(s+\ell')$.
\item On strings of length $\ell$, the bit $[x=x_0]$ has size $\ell$ for each $x_0$, affine maps have local size $\ell+1$, and $1$-local maps have local size $1$.
\item Let $h$ have size $s_1$ and values in a set $\mathcal N$ of strings of length $\ell$, and let each $f_\nu$, $\nu\in\mathcal N$, have size $s$ and $\ell'$ output bits. Then $x\mapsto f_{h(x)}(x)$ has size $s_1+|\mathcal N|(s+\ell+2\ell')$. In particular the lookup $(T,a)\mapsto T(a)$, for $T\colon\F^\ell\to\F^{\ell'}$ and $a\in\F^\ell$, has size $2^\ell(\ell+2\ell')$. The map $(T,e)\mapsto\sum_{a\in A}e_aT(a)$, for $T\colon A\to\F^{\ell'}$ and $e\in\F^A$, has size $2|A|\ell'$.
\item Every map on $\ell$ bits has local size $3\cdot2^\ell$. A map of degree at most $d$ on $\ell$ bits has local size $(\ell+1)^d(d+1)$.
\item Let $x\in\F^N$. Every bit that depends only on the number of ones in $x$ has size $3(N+1)^2$. For $N<2^b$ the $b$ binary digits of this number have size $2bN$, so the majority of $2^b-1$ bits has size $2^b(b+2)^2$. The string $e\in\F^N$ with $e_i=1$ if and only if $i$ is the first index with $x_i=1$ has size $2N$. For numbers $y,y'$ of $\ell$ binary digits the bits $[y<y']$ and $[y\le y']$ have size $4\ell$.
\item Let $\mathsf A$ be an oracle circuit of size $s$, and let $(\gamma,q)\mapsto O_\gamma(q)$ have size $c$. Then the map that sends $(\gamma,x)$ to the output of $\mathsf A$ on $x$ with the oracle $O_\gamma$ has size $s(c+1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The gates and the output of a circuit for $f$ read at most $2s+1$ input bits. (b), (c) Compute bit by bit; $bf+(1+b)g=g+b(f+g)$. (d) Compute $\sum_\nu[h(x)=\nu]f_\nu(x)$. (e) Branching on the last input bit gives the recursion $s_\ell\le2s_{\ell-1}+3$, $s_0=0$. For bounded degree, sum the monomials.

(f) The bits $t_{i,j}=[\text{exactly $j$ of $x_1,\dots,x_i$ are $1$}]$ satisfy $t_{i,j}=x_it_{i-1,j-1}+(1+x_i)t_{i-1,j}$, and the required bit is a sum of some $t_{N,j}$; this takes $3N(N+1)+N+1$ gates. Adding one bit to a binary counter takes two gates per digit, and the majority of $2^b-1$ bits is the top digit of the count, or $0$ if $b=0$. Further $e_i=x_i\prod_{j<i}(1+x_j)$. The result of a comparison starts from $0$ for $<$ and from $1$ for $\le$, and it is updated from the least significant digit upwards: keep the previous result if the two digits agree, and take the digit of $y'$ otherwise.

(g) Replace each oracle gate by a circuit for the oracle.
\end{proof}

\begin{lemma}[Gaussian elimination]\label{pke-from-three-xors:prelim:lem:solve}
There is a map $\mathsf v\mapsto\mathsf M(\mathsf v)\in\F^{d\times M}$ on families $\mathsf v=(\mathsf v_j)_{j\in[M]}$ of row vectors in $\F^d$, of size $(M+d+1)^5$, such that $\mathsf b=\sum_j(\mathsf b\,\mathsf M(\mathsf v))_j\,\mathsf v_j$ for every $\mathsf b$ in the span of the $\mathsf v_j$.
\end{lemma}
\begin{proof}
Let $A$ be the $M\times d$ matrix with the rows $\mathsf v_j$. Maintain a $d\times M$ matrix $G$ and the matrix $R=1_d+GA$, where $1_d$ is the identity matrix, starting from $G=0$. For $j=1,\dots,M$ let $r=\mathsf v_jR$, let the column vector $e$ indicate the first nonzero entry of $r$ ($e=0$ if $r=0$), and add $(Re)(u_j+\mathsf v_jG)$ to $G$, where $u_j\in\F^M$ is the $j$-th unit row vector. As $(u_j+\mathsf v_jG)A=\mathsf v_jR=r$, this adds $(Re)r$ to $R$.

A vector $\mathsf b$ with $\mathsf bR=0$ keeps this property, and $\mathsf v_j$ acquires it, since $r+(re)r=0$. At the end $\mathsf bR=0$ on the span, that is, $\mathsf b=\mathsf bGA$; put $\mathsf M(\mathsf v)=G$. A step, with the updates of $G$ and $R$, takes at most $6(M+d+1)^2$ gates, and $6M\le(M+1)^3$.
\end{proof}

In a branching program, one factor of every product is an affine function of the input. The program is consequently easy to encode with low degree. For the same reason, it is easy to garble when the other factor is a whole table.

\begin{definition}[Branching programs]\label{pke-from-three-xors:prelim:def:abp}
For a matrix $A=(A_{uv})_{0\le u,v\le B}$ over a commutative ring put $p_0=1$ and $p_v=\sum_{u<v}p_uA_{uv}$ for $1\le v\le B$. The \emph{path sum} of $A$ is $p_B$, the sum over all increasing paths from $0$ to $B$ of the product of the entries along the path. An \emph{algebraic branching program} (ABP) \emph{of size $B$} is such a matrix whose entries, the \emph{edge labels}, are affine functions of the input with values in $\F$. It computes its path sum, and the functions $p_0,\dots,p_B$ are its \emph{nodes}. A map \emph{has ABPs of size $B$} if each output bit is computed by an ABP of size $B$.
\end{definition}

The definition lets us view an ABP as a list of functions $1=p_0,p_1,\dots,p_B$ in which each entry is a sum of earlier entries times affine functions. Every node $p_v$ has an ABP of size $v$, sizes can be increased by repeating a node, and affine functions have ABPs of size $1$. Another expression for the path sum is $\bar p_0$, where $\bar p_B=1$ and $\bar p_u=\sum_{v>u}A_{uv}\bar p_v$.

\begin{lemma}\label{pke-from-three-xors:prelim:lem:abp}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $f,g$ have ABPs of sizes $S,T$ and $h$ is affine, then $f+g$, $fg$, $f+1$ and $f\circ h$ have ABPs of sizes $S+T+1$, $S+T$, $S+1$ and $S$. If each $f_i$ has an ABP of size $S_i$, then $\sum_if_i$ and $\prod_if_i$ have ABPs of sizes $\sum_iS_i+1$ and $\sum_iS_i$.
\item If $f$ has an ABP of size $S$, and $h$ has $\ell'$ output bits and ABPs of size $T$, then $f\circ h$ has an ABP of size $S(\ell'T+1)$.
\item If $h$ has values in a set $\mathcal N$ of strings of length $\ell$ and ABPs of size $T$, and each $f_\nu$, $\nu\in\mathcal N$, has an ABP of size $S$, then $x\mapsto f_{h(x)}(x)$ has an ABP of size $|\mathcal N|(S+\ell(T+1))+1$.
\item A function on $\ell$ bits with an ABP of size $S$ has degree at most $S$ and size $(S+1)^2(\ell+3)$.
\item Every function on $\ell$ bits has an ABP of size $2^\ell$, and of size $(\ell+1)^d$ if its degree is at most $d$.
\end{enumerate}
\end{lemma}
\begin{proof}
Two operations extend a list of nodes. A sum of nodes can be appended as one node. If $p$ is a sum of nodes and $1,p'_1,\dots,p'_T$ are the nodes of a second ABP, then $pp'_1,\dots,pp'_T$ can be appended.

(a) Use these with $p=f$ for a product and $p=1$ for a sum; substitute $h$ in the edge labels. (b) A node $p_v$, $v\ge1$, of the ABP for $f$ has the form $p^*+\sum_jp^jy_j$ with sums $p^*,p^j$ of earlier nodes and the input bits $y_j$. Append $T$ nodes for each product $(p^j\circ h)h_j$ and one node for $p_v\circ h$. (c) Use $\sum_\nu f_\nu\prod_j(h_j+\nu_j+1)$ and (a). (d) The node $p_v$ has degree at most $v$, and each pair $u<v$ uses $\ell+3$ gates. (e) List the monomials by increasing degree and append the sum of those that occur.
\end{proof}

The noise of the scheme has a circuit garbled inside it and needs separate products for every layer of that circuit. This motivates a further measure, which counts layers of multiplications and leaves additions free.

\begin{definition}[Multiplicative depth]\label{pke-from-three-xors:prelim:def:tower}
A \emph{quadratic circuit} of depth $D$ and width $W$ consists of a set of at most $W$ indices $w$ and of functions $v_{e,w}$ of the input, $0\le e\le D$, such that each $v_{0,w}$ is affine and each $v_{e+1,w}$ is a polynomial of degree at most $2$ in the functions $v_{e,w'}$. The functions $v_{e,w}$ form the \emph{level} $e$. A function \emph{has multiplicative depth $D$ and width $W$} if it is $v_{D,w}$ for some such quadratic circuit and some index $w$. A map has this property if each output bit has it.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:prelim:lem:tower}
Write $(D,W)$ for multiplicative depth $D$ and width $W$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Both parameters can be increased. Affine functions have $(0,1)$, and $f\circ h$ has the parameters of $f$ if $h$ is affine. If $f_1,\dots,f_N$ have $(D,W)$, then all of them occur on the level $D$ of one quadratic circuit of width $NW$; for $N\ge1$ every polynomial of degree at most $2$ in the $f_i$ has $(D+1,NW)$.
\item If $g$ has $\ell'$ input bits and $(D',W')$, and $h$ has $(D,W)$, then $g\circ h$ has $(D+1+D',\ \ell'W+W')$.
\item A function with an ABP of size $B\le2^j$ has $(j,(B+1)^2)$.
\item A function with $(D,W)$ has an ABP of size $(2(W+1)^2+1)^D$, which is at most $2^{(2w+4)D}$ if $W\le2^w$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Repeat levels, and take disjoint unions of the index sets. (b) Append the quadratic circuit of $g$ to the joint quadratic circuit of the bits of $h$; the level $0$ of the former is affine in these bits and becomes level $D+1$. (c) Keep the edge labels above the diagonal, put $1$ at $(B,B)$ and $0$ elsewhere. A walk of $m\ge B$ steps from $0$ to $B$ is an increasing path followed by loops at $B$, so the entry $(0,B)$ of the $m$-th power is the path sum. Square the matrix $j$ times. (d) A function of level $e+1$ is a sum of at most $(W+1)^2$ products of two functions that are $1$ or of level $e$; use Lemma~\ref{pke-from-three-xors:prelim:lem:abp}(a) and induction.
\end{proof}

We prepare such a circuit to run on tables by putting it into a fixed format that makes sense over any commutative $\F$-algebra. Some of the input bits are public and act as coefficients.

\begin{definition}[Layered circuits]\label{pke-from-three-xors:prelim:def:layered}
A \emph{layered circuit} with \emph{public bits} $Q$, \emph{inputs} $I$ and \emph{wires} $\mathcal W$ (three finite sets) consists of a map $\iota\colon\mathcal W\to I$ and \emph{coefficients} $\kappa(e,w,a,b)\in Q\sqcup\F$ for $e\in\N$, $w\in\mathcal W$ and $a,b\in\mathcal W\sqcup\{1\}$. For families $\rho=(\rho_q)_{q\in Q}$ and $c=(c_i)_{i\in I}$ in a commutative $\F$-algebra, the \emph{value} of the wire $w$ on \emph{level} $e$ is given by
\[\val_0(w)=c_{\iota(w)},\qquad\val_{e+1}(w)=\sum_{a,b}\bar\kappa(e,w,a,b)\,\val_e(a)\val_e(b),\qquad\val_e(1)=1,\]
where $\bar\kappa=\rho_\kappa$ for $\kappa\in Q$ and $\bar\kappa=\kappa$ for $\kappa\in\F$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:prelim:lem:layered}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Values commute with homomorphisms of algebras, and they lie in every subalgebra that contains all $\rho_q$ and $c_i$.
\item Over $\F$, the map from $(\rho,c)$ to all values on the levels up to $e$ has size $3e(|\mathcal W|+1)^3$.
\item Let $I\ne\emptyset$, and let $\varphi\colon\F^Q\times\F^I\to\F^O$ have multiplicative depth $D$ and width $W$. Then there are a layered circuit with public bits $Q$, inputs $I$ and at most $|Q|+|I|+|O|W$ wires and a map $\prout$ from $O$ to the wires with $\val_{D+2}(\prout(o))=\varphi(\rho,c)_o$ for all $\rho,c,o$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Induction on the level. (b) A wire uses three gates for each pair $(a,b)$. (c) The wires are the elements of $Q$, of $I$, and the indices of a joint quadratic circuit for the bits of $\varphi$. Let $\iota$ be the identity on $I$ and arbitrary elsewhere. On level $1$ the wire $q$ has the value $\rho_q\cdot1\cdot1$ and the wire $i$ the value $c_i$. On level $e+2$ the values of the indices are the functions $v_{e,w}$, and the coefficients are constant.
\end{proof}

An obfuscator, or a solver of the hint problem, receives a circuit as a string. We use a format in which every string of the right length describes some circuit.

\begin{definition}[Descriptions]\label{pke-from-three-xors:prelim:def:desc}
Let $W=l+s+m$. A \emph{description} is an element $c$ of $\Desc(l,s,m)=\F^{4W^2}$, read as a family of functions $c_{i,j}\colon\F^2\to\F$, $0\le i,j<W$, given by their four values. For $x=(x_0,\dots,x_{l-1})\in\F^l$ put $v_i=x_i$ for $i<l$. For $l\le i<W$ put $v_{i,0}=0$, $v_{i,j+1}=c_{i,j}(v_{i,j},v_j)$ for $j<i$, and $v_i=v_{i,i}$. The map $[c]\colon\F^l\to\F^m$ outputs the last $m$ values $v_i$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:prelim:lem:hardwire}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item For $c\in\Desc(l,s,m)$ and $W=l+s+m$ the map $[c]$ has size $W^2$, and $(c,x)\mapsto[c](x)$ has size $9W^2$.
\item Let $l\ge1$, let $f\colon\F^Y\times\F^l\to\F^m$ have size $t$, and let $t+|Y|\le s$. Then there is a projection $\prcode\colon\F^Y\to\Desc(l,s,m)$ with $[\prcode(y)]=f(y,\cdot)$ for all $y$. In particular every map $\F^l\to\F^m$ of size $s$ has a description.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A step is one gate, or three selections among the four values of $c_{i,j}$. (b) Assign the indices $l,l+1,\dots$ to the bits of $y$ and then to the gates of $f$, and the last $m$ indices to the outputs. Let $c_{i,j}(a,b)=a$ unless stated otherwise. To make $v_i$ a constant or a bit of $y$, let all four values of $c_{i,i-1}$ be this bit. To make $v_i=\mathrm{op}(v_p,v_{p'})$ with $p<p'<i$, let $c_{i,p}(a,b)=b$ and $c_{i,p'}=\mathrm{op}$. To make $v_i=\mathrm{op}(v_p)$, let $c_{i,p}(a,b)=\mathrm{op}(b)$.
\end{proof}

\subsection{Probability}\label{pke-from-three-xors:prelim:sec:prob}

We appeal most often to part~(b) of the first lemma. It states that a uniform element of a space hides anything added to it from the same space.

\begin{lemma}[Uniform elements]\label{pke-from-three-xors:prelim:lem:unif}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item A homomorphism of finite groups maps a uniform element to a uniform element of its image.
\item Let $M,M'$ be subspaces of a space of strings. Then $\Un(M)+\Un(M')$ is uniform on $M+M'$. If $\xi$ is a random variable and $g(\xi)\in M$, then $(\xi,\Un(M)+g(\xi))$ has the distribution of $(\xi,\Un(M))$.
\item If $r$ vectors span a subspace $M$, then their combination with uniform coefficients is uniform on $M$, and it has local size $r+1$ in the coefficients.
\item A linear map from $M$ to $\F$ vanishes at $\Un(M)$ with probability $1/2$, or $1$ if it is zero.
\item Let $\rk\colon I\to\N$, let $k=(k_i)_{i\in I}$ range over a product of finite groups, written additively, and let $g_i(k)$ lie in the $i$-th group and depend only on the $k_{i'}$ with $\rk i'<\rk i$. Then $k\mapsto(k_i+g_i(k))_i$ is a permutation.
\item For a uniform affine map $h\colon\F^a\to\F^b$ and $x\ne x'$ the pair $(h(x),h(x'))$ is uniform. For a uniform linear map $H$ and $x\ne0$ the string $Hx$ is uniform.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) All nonempty fibers are cosets of the kernel. Parts (b)--(d) and (f) are cases of (a), or translations for fixed $\xi$. (e) Recover the $k_i$ by induction on $\rk i$.
\end{proof}

We describe the situation in the last sentence of (b) by saying that $\Un(M)$ \emph{absorbs} $g(\xi)$. If $\rk\colon I\to\N$ is a map and $(k_i)_{i\in I}$ is a family, we call $\rk i$ the \emph{rank} of $i$ and of $k_i$.

The following tail bounds and their proof are valid on every probability space.

\begin{lemma}[Tail bounds]\label{pke-from-three-xors:prelim:lem:tail}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Let $t>0$. If $\xi\ge0$, then $\Pr[\xi\ge t]\le\Ex[\xi]/t$. If $\bar\xi$ is the average of $N\ge1$ pairwise independent variables with values in $[-1,1]$, then $\Ex|\bar\xi-\Ex\bar\xi|\le N^{-1/2}$ and $\Pr[|\bar\xi-\Ex\bar\xi|\ge t]\le1/(Nt^2)$.
\item \textup{(Hoeffding~\cite{Hoe63}.)} If $\xi=\sum_{i=1}^N\xi_i$ with $N\ge1$ and independent $\xi_i\in[a_i,b_i]$, $a_i<b_i$, and $t\ge0$, then $\xi-\Ex\xi\ge t$ and $\Ex\xi-\xi\ge t$ each have probability at most $\exp(-2t^2/\sum_i(b_i-a_i)^2)$.
\item Let $0\le\eta\le1/2$, $x\in\F$, and let $B_1,\dots,B_M$ be independent bits with $\Pr[B_i=x]\ge1/2+\eta$. Then at least $M/2$ of them differ from $x$ with probability at most $(1-\eta^2)^M$.
\item Let $Q\ge1$ be real and $c,t\in\N$. Among $K\ge2Q(c+t)$ independent events of probability at least $1/Q$ each, at most $t$ occur with probability at most $2^{-c}$.
\item Among $N$ independent events of probability at most $p$ each, at least $j$ occur with probability at most $\binom Njp^j$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The variance of $\bar\xi$ is at most $1/N$. (b) For $X\in[a,b]$ let $\psi(u)=\log_e\mathbb E e^{u(X-\mathbb E X)}$. Then $\psi(0)=\psi'(0)=0$ and $\psi''(u)$ is the variance under the exponentially tilted probability law. Subtracting the midpoint shows this is at most $(b-a)^2/4$. Integration gives $\psi(u)\le u^2(b-a)^2/8$. Multiply the exponential moments, apply (a) and take $u=4t/\sum_i(b_i-a_i)^2$. Negate the variables for the other tail. (c) Let $M\ge1$. By (b) the probability is at most $\exp(-2\eta^2M)$, and $\exp(-2a)\le1-a$ for $0\le a\le1/2$. (d) The number $\xi$ of events that occur has $\Ex[2^{-\xi}]\le(1-1/(2Q))^K\le2^{-(c+t)}$; apply (a) to the event $2^{-\xi}\ge2^{-t}$. (e) is a union bound.
\end{proof}

A \emph{demand} on a set $\Omega$ is any object with an associated subset of $\Omega$, whose elements are said to \emph{satisfy} it.

\begin{lemma}[Covering]\label{pke-from-three-xors:prelim:lem:cover}
Let $\Omega$ be a finite nonempty set and $Q\ge1$ real, and let each of at most $2^c$ demands on $\Omega$ be satisfied by a fraction of at least $1/Q$ of the elements of $\Omega$. Let $a,t\in\N$ and $K\ge2Q(c+a+t)$. Except with probability $2^{-a}$, every one of these demands is satisfied by more than $t$ entries of a uniform list $(\omega_1,\dots,\omega_K)\in\Omega^K$. In particular, for $K\ge2Q(c+t+1)$ some list has this property.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{pke-from-three-xors:prelim:lem:tail}(d) with $c+a$ for $c$, and the union bound.
\end{proof}

\begin{lemma}[Counting subsets]\label{pke-from-three-xors:prelim:lem:binom}
Let $t,y,l,\theta,d\in\N$. \textup{(a)} $\binom{ty}t\le(4y)^t$. \textup{(b)} A set with at most $2^l\theta$ elements has at most $2^{\theta(l+2)}$ subsets of size at most $\theta$. \textup{(c)} A set with $N$ elements has at most $(N+1)^d$ subsets of size at most $d$.
\end{lemma}
\begin{proof}
For $0<x\le1$ we have $\sum_{j\le\theta}\binom Nj\le x^{-\theta}(1+x)^N\le x^{-\theta}\exp(xN)$. Take $x=1/y$, $\theta=t$ in (a), where $y=0$ is trivial, and $x=2^{-l}$ in (b). (c) Write a subset as a list of length $d$ with blanks.
\end{proof}

\begin{lemma}[Gilbert--Varshamov bound]\label{pke-from-three-xors:prelim:lem:check}
If $l,\theta\in\N$ and $|I|\le2^l\theta$, there is a linear map $H\colon\F^I\to\F^{\theta(l+2)+1}$ whose kernel contains no nonzero string with at most $\theta$ ones.
\end{lemma}
\begin{proof}
A uniform $H$ sends a fixed nonzero string to $0$ with probability $2^{-\theta(l+2)-1}$; use Lemma~\ref{pke-from-three-xors:prelim:lem:binom}(b) and the union bound.
\end{proof}

\begin{lemma}[Leftover hash lemma~\cite{HILL99}; see~{\cite[Lemma~2.1]{BDKPPSY11}}]\label{pke-from-three-xors:prelim:lem:lhl}
Let $H\colon\mathcal Z\times\mathcal X\to\mathcal Y$ be a map of finite nonempty sets with $\Pr_\zeta[H(\zeta,x)=H(\zeta,x')]\le1/|\mathcal Y|$ for all $x\ne x'$, and let $|\mathcal Y|\le4\eta^2|\mathcal X|$, $\eta\ge0$. Then for uniform $\zeta,x$ the pair $(\zeta,H(\zeta,x))$ has statistical distance at most $\eta$ from $\Un(\mathcal Z\times\mathcal Y)$.
\end{lemma}
\begin{proof}
Two independent samples agree with probability at most $(1/|\mathcal Y|+1/|\mathcal X|)/|\mathcal Z|\le(1+4\eta^2)/N$, where $N=|\mathcal Z||\mathcal Y|$. For a distribution $p$ on $N$ points the Cauchy--Schwarz inequality gives $(\sum|p_y-1/N|)^2\le N\sum p_y^2-1$, and the distance is half of the sum.
\end{proof}

\subsection{Indistinguishability}\label{pke-from-three-xors:prelim:sec:ind}

\begin{definition}\label{pke-from-three-xors:prelim:def:ind}
A \emph{distinguisher}, or \emph{test}, is a map $\mathsf A$ with one output bit. Its \emph{advantage} on random strings $D_0,D_1$ of one length is $|\Pr[\mathsf A(D_0)=1]-\Pr[\mathsf A(D_1)=1]|$. For $\eps\ge0$ we write $D_0\ind s\eps D_1$ if every distinguisher of size $s$ has advantage at most $\eps$. A map $G$ from a finite nonempty set of \emph{keys} to $\F^I$ is \emph{$(s,\eps)$-pseudorandom} if $G(k)\ind s\eps\Un(\F^I)$ for uniform $k$.

A notion parametrized by a size and an advantage holds \emph{at level $L$} if it holds with $(s,\eps)=(2^L,2^{-L})$; the number $L$ is the security level in bits. A \emph{notion of security} is one that continues to hold when $s$ is decreased or $\eps$ is increased.

Let $Z\ge2$. An implication between notions of security holds \emph{with polynomial loss in $Z$} if there is an absolute constant $c\in\N$ such that the hypotheses at $(s,\eps)$ give the conclusion at $(s',Z^c\eps)$ whenever $(s'+1)Z^c\le s$.
\end{definition}

Such an implication with $Z=2^n$, $n\ge1$, derives the conclusion at level $L$ from the hypotheses at level $L+cn+1$. The composition of a fixed number of such implications is an implication of the same form. 

\begin{lemma}\label{pke-from-three-xors:prelim:lem:ind}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The relation $\ind s\eps$ is symmetric and remains true when $s$ is decreased or $\eps$ is increased. If $D_0\ind s\eps D_1\ind s{\eps'}D_2$, then $D_0\ind s{\eps+\eps'}D_2$. Statistical distance at most $\eps$ implies $\ind s\eps$ for every $s$.
\item If $D_0\ind s\eps D_1$, then $f(D_0)\ind{s'}\eps f(D_1)$ if $f$ has size $s_1$ and $s'+s_1\le s$, and also if $f$ has local size $s_1$ and $s'+(2s'+1)s_1\le s$.
\item If $D_0\ind s\eps D_1$ and $f$ is $1$-local, then $f(D_0)\ind s\eps f(D_1)$.
\item Let $D_b$ be obtained by drawing $\xi$ and then a sample of $D_b^\xi$. If $D_0^\xi\ind s{\eps(\xi)}D_1^\xi$ for all values of $\xi$, then $D_0\ind s{\Ex\eps(\xi)}D_1$. In particular, if $D_0^\xi\ind s\eps D_1^\xi$ outside an event of probability $\delta$, then $D_0\ind s{\eps+\delta}D_1$.
\item If $D_0\ind s\eps D_1$, then probabilistic circuits of size $s$ with one output bit have advantage at most $\eps$ as well.
\item Let $G$ be $(s,\eps)$-pseudorandom. If the map $h$ and the $1$-local map $f$ send uniform elements to uniform elements, then $f\circ G\circ h$ is $(s,\eps)$-pseudorandom. This applies to the restriction of $G$ to some of its output bits and to the addition of a fixed string.
\item Let $X(\xi)\ind s\eps X'$, and let $Y^\xi\ind s\delta Y'$ for every value of $\xi$. Then $(X(\xi),Y^\xi)\ind s{\eps+\delta}(X',Y')$ with independent $X',Y'$.
\item If $G$ is $(s,\eps)$-pseudorandom with values in $\F^I$, $G'$ is $(s',\delta)$-pseudorandom on the set of keys $\F^I$, and $f=G'$ satisfies one of the two conditions in \textup{(b)}, then $G'\circ G$ is $(s',\eps+\delta)$-pseudorandom.
\end{enumerate}
\end{lemma}
\begin{proof}
(b) Compose the distinguisher with $f$ and use Lemma~\ref{pke-from-three-xors:prelim:lem:circ}(a). (c) The negation of an input bit can be merged into each gate that reads it. If the output of the composed distinguisher is itself a negated input bit, its negation has size $0$ and the same advantage. (d), (e) follow by averaging. (f) follows from (c). (g) Fix $\xi$ and replace $Y^\xi$; then fix $Y'$ and replace $X(\xi)$. In each step the pair is a projection of the replaced entry. (h) follows from (b) and (a).
\end{proof}

In an application of (d), we say that $\xi$ is \emph{fixed}. The distinguisher receives the fixed values as non-uniform advice. This removes the need for any distribution to be efficiently samplable in a nonuniform reduction. 

We give a quantitative form of the hybrid argument.

\begin{lemma}[Hybrid argument]\label{pke-from-three-xors:prelim:lem:replace}
Let $X_i,Y_i$, $i\in I$, be independent with $X_i\ind s{\eps_i}Y_i$, and put $\eps=\sum_i\eps_i$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $\Phi$ is $1$-local in its $i$-th argument, for each $i$ and all values of the other arguments, then $\Phi((X_i)_i)\ind s\eps\Phi((Y_i)_i)$. In particular $(X_i)_i\ind s\eps(Y_i)_i$ and $\sum_iX_i\ind s\eps\sum_iY_i$.
\item If $\Phi$ has size $s_1$ and $s'+s_1\le s$, or local size $s_1$ and $s'+(2s'+1)s_1\le s$, then $\Phi((X_i)_i)\ind{s'}\eps\Phi((Y_i)_i)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Replace one argument at a time, with the others fixed. (b) Apply Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(b) to the tuples.
\end{proof}

\begin{lemma}[Triangular replacement]\label{pke-from-three-xors:prelim:lem:tri}
Let $\rk\colon I\to\N$, let the keys $k_i$ and the random strings $Y_i$, $i\in I$, be independent, and let $P_i$ be a string that depends only on $k_i$ and on the $k_{i'}$ with $\rk i'<\rk i$. Suppose that $P_i\ind s{\eps_i}Y_i$ for each $i$ and all fixed values of the keys other than $k_i$. Then $(P_i)_i\ind s{\sum\eps_i}(Y_i)_i$.
\end{lemma}
\begin{proof}
Replace the entries in an order of non-increasing rank. When $i$ is reached, no other entry that has not yet been replaced depends on $k_i$. Fix everything but $k_i$ and $Y_i$; the tuple is a projection of its $i$-th entry.
\end{proof}

This lemma and the next two statements are also true with all comparisons of ranks reversed, because $I$ is finite and so the order of the ranks can be reversed.

\begin{corollary}[Masked messages]\label{pke-from-three-xors:prelim:cor:pad}
Let $\rk\colon I\to\N$, and let the keys $k=(k_i)_{i\in I}$ be uniform and independent.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Let $V_i$ be subspaces of spaces of strings, $P_i(k_i)\ind s{\eps_i}\Un(V_i)$, and let $g_i(k)\in V_i$ depend only on keys of rank below $\rk i$. Then $(P_i(k_i)+g_i(k))_i\ind s{\sum\eps_i}\Un(\prod_iV_i)$.
\item Let $F_i$ be $(s,\eps_i)$-pseudorandom with values in $\mathcal P^A$ for a space of strings $\mathcal P$, let $j\mapsto(\iota(j),\alpha(j))$ be an injective map $J\to I\times A$, and let $g_j(k)\in\mathcal P$ depend only on keys of rank below $\rk\iota(j)$. Then $k\mapsto(F_{\iota(j)}(k_{\iota(j)})_{\alpha(j)}+g_j(k))_{j\in J}$ is $(s,\sum\eps_i)$-pseudorandom.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Adding a fixed element of $V_i$ is a $1$-local map that preserves $\Un(V_i)$; apply Lemma~\ref{pke-from-three-xors:prelim:lem:tri}. (b) Group the $j$ by $\iota(j)$, restrict each $F_i$, and apply (a).
\end{proof}

\begin{lemma}[Triangular replacement in sums]\label{pke-from-three-xors:prelim:lem:fill}
Let $\rk\colon I\to\N$, let $M$ and $V_i$, $i\in I$, be subspaces of a space of strings $V$, and let the keys $k=(k_i)_{i\in I}$ be uniform and independent. Let $G_i(k_i)\ind s{\eps_i}\Un(V_i)$, and let $H_i(k)\in V$ depend only on keys of rank at most $\rk i$ and satisfy $H_i(k)+G_i(k_i)\in M+\sum_{\rk i'>\rk i}V_{i'}$ for all $k$. Then
\[\Un(M)+\sum_iH_i(k)\ \ind s{\sum\eps_i}\ \Un\Bigl(M+\sum_iV_i\Bigr).\]
\end{lemma}
\begin{proof}
Let $I=[r]$ with non-decreasing rank, $M_v=M+\sum_{i>v}V_i$ and $E_v=\Un(M_v)+\sum_{i\le v}H_i(k)$; the two sides are $E_r$ and $E_0$.

Let $v\ge1$. For $i\le v$ with $\rk i=\rk v$ the difference $H_i(k)+G_i(k_i)$ lies in $M_v\subseteq M_{v-1}$, so replacing $H_i(k)$ by $G_i(k_i)$ changes neither the distribution of $E_v$ nor that of $E_{v-1}$. Now the sum $\varrho$ of the summands with $i<v$ does not depend on $k_v$, and $E_v$, $E_{v-1}$ are distributed as $\Un(M_v)+\varrho+G_v(k_v)$ and $\Un(M_v)+\varrho+\Un(V_v)$. Fix the first two of these three summands.
\end{proof}

\begin{lemma}[Shared public part]\label{pke-from-three-xors:prelim:lem:shared}
Let $A$ be a random string, and for $i\in I$ let $(A,X_i(A,k_i))\ind s\eps(A,Y_i(A,k'_i))$, where $A$ and all coins $k_i,k'_i$ are independent. Suppose that for all values of the coins the maps $X_i(\cdot,k_i)$ and $Y_i(\cdot,k'_i)$ have size $t$ and $s'+|I|t\le s$, or local size $t$ and $s'+(2s'+1)t\le s$. Then $(A,(X_i(A,k_i))_i)\ind{s'}{|I|\eps}(A,(Y_i(A,k'_i))_i)$.
\end{lemma}
\begin{proof}
Replace one entry at a time. The coins of the other entries are fixed, and these entries are computed from $A$.
\end{proof}

\begin{lemma}[From distinguishing to predicting]\label{pke-from-three-xors:prelim:lem:predict}
Let $D_0,D_1$ be random bits and $\eta=|\Pr[D_1=1]-\Pr[D_0=1]|$. There is a bit $\varsigma$ such that the following holds for each $x\in\F$. If $B_0,B_1$ are random bits with $|\Pr[B_\beta=1]-\Pr[D_{x+\beta}=1]|\le\eps$ for both $\beta$, then for a uniform bit $\beta$ we have $\Pr[B_\beta+\beta+\varsigma=x]\ge\frac12+\frac\eta2-\eps$.
\end{lemma}
\begin{proof}
Let $\varsigma=0$ if $\Pr[D_1=1]\ge\Pr[D_0=1]$ and $\varsigma=1$ otherwise. For a uniform bit $\mu$ the event $D_\mu=\mu+\varsigma$ has probability $\frac12+\frac\eta2$. Put $\mu=x+\beta$; the event in the statement is $B_\beta=\mu+\varsigma$.
\end{proof}

\subsection{Generators}\label{pke-from-three-xors:prelim:sec:gen}

We give the quantitative stretching argument and define the shallow functions used for labels.

\begin{definition}\label{pke-from-three-xors:prelim:def:step}
A \emph{$(c,S,\eps)$-generator} (with one-bit stretch) is an $(S,\eps)$-pseudorandom map $G=(G_0,G_1)\colon\F^n\to\F^n\times\F$ of size $c$.
\end{definition}

The distinguisher $[y=G(0)]$ for such a generator accepts $G(k)$ with probability at least $2^{-n}$ and a uniform string with probability $2^{-n-1}$. Comparing these probabilities, we find that the generator satisfies $2^{-n}\le2\eps$ if $S\ge n+1$. Every map is $(S,1)$-pseudorandom, so the size bounds in the next lemma hold without any security assumption.

\begin{lemma}[Stretching~\cite{BM84}]\label{pke-from-three-xors:prelim:lem:bm}
Let $G$ be a $(c,S,\eps)$-generator. For $\Lambda=(\Lambda_0,\dots,\Lambda_{N-1})\in(\F^n)^N$ and $k\in\F^n$ put $k_0=k$, $k_{i+1}=G_0(k_i)+\Lambda_i$ and $\prstr_\Lambda(k)=(G_1(k_i))_{0\le i<N}$. The map $(\Lambda,k)\mapsto\prstr_\Lambda(k)$ has size $N(c+n)$, and for every fixed $\Lambda$ the map $\prstr_\Lambda$ is $(S',N\eps)$-pseudorandom if $S'+N(c+n)\le S$. The map $\prstr_0$ has size $Nc$ and is $(S',N\eps)$-pseudorandom if $S'+Nc\le S$.
\end{lemma}
\begin{proof}
Each step uses one copy of $G$ and, except in $\prstr_0$, $n$ additions. For security use induction on $N$. The string is computed from $G(k)$. Replace $G(k)$ by a uniform string; then the first bit is uniform, and $k_1$ is uniform and independent of it.
\end{proof}

\begin{definition}[Generalized weak PRFs]\label{pke-from-three-xors:prelim:def:shallow}
Let $A$ be a finite set of \emph{addresses}. A function $f\colon\F^\lambda\times\F^\pi\to\F$ of a \emph{key} and an \emph{evaluation point} is an \emph{$(A;s,\eps)$-generalized weak PRF} if there are a finite nonempty set $\Omega$ and $1$-local maps $H_\omega\colon\F^\lambda\to(\F^\pi)^A$, $\omega\in\Omega$, such that for uniform $\omega\in\Omega$ and $k\in\F^\lambda$, with $H=H_\omega(k)$,
\[\bigl(H,\ (f(k,H_a))_{a\in A}\bigr)\ \ind s\eps\ \bigl(H,\ \Un(\F^A)\bigr).\]
The string $H_a$ is the evaluation point of the address $a$, and the bits $f(k,H_a)$ are the \emph{one-time pads}. An \emph{$(n,w,D;s,\eps)$-shallow generalized weak PRF} is an $(\F^{4n+3};s,\eps)$-generalized weak PRF with $\lambda,\pi\le2^w$ that has multiplicative depth $D$ and width $2^w$ and an ABP of size $2^w$, as a function of key and evaluation point. At level $L$ we write $(n,w,D;L)$.
\end{definition}

In this definition and in Lemma~\ref{pke-from-three-xors:prelim:lem:planted}(d), $\lambda$ is a length, not the security parameter. The one-time pads should not be confused with the pads of Definition~\ref{pke-from-three-xors:pads:def:pad}. The number $2^{4n+3}$ of addresses is an upper bound for the number of one-time pads that Section~\ref{pke-from-three-xors:sec:hint} derives from one key when tables have $2^n$ entries. Here we use the permitted key dependence in Lemma~\ref{pke-from-worst-case-mcsp:lem:shallow}.

\begin{lemma}\label{pke-from-three-xors:prelim:lem:shallow}
Let $f$ be an $(A;s,\eps)$-generalized weak PRF.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item It is an $(A';s',\eps')$-generalized weak PRF if $|A'|\le|A|$, $s'\le s$ and $\eps'\ge\eps$.
\item Let the projection $h\colon\F^{\lambda'}\to\F^\lambda$ send uniform strings to uniform strings, let $\pi'\ge\pi$, and let $y^\circ$ consist of the first $\pi$ bits of $y\in\F^{\pi'}$. Then $(k,y)\mapsto f(h(k),y^\circ)$ is an $(A;s,\eps)$-generalized weak PRF with the multiplicative depth, width and ABP size of $f$.
\item In an $(n,w,D;s,\eps)$-shallow generalized weak PRF the number $n$ can be decreased and $w$ and $D$ can be increased. If such a function exists, then one with $\lambda=\pi=2^w$ exists.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Restrict along an injection $A'\to A$. (b) Use the evaluation points $H_\omega(h(k))_a$ padded with zeros. (c) follows from (a), (b) and Lemma~\ref{pke-from-three-xors:prelim:lem:tower}(a).
\end{proof}

\subsection{Encodings and garbling}\label{pke-from-three-xors:prelim:sec:enc}

The scheme simplifies a truth table by replacing each entry with a \emph{randomized encoding}, a simpler function that reveals the value but no other information~\cite{IK00,IK02,AIK04}. Our definition specifies a $1$-local simulator because a reduction should be able to use it without growing.

\begin{definition}\label{pke-from-three-xors:prelim:def:enc}
A \emph{perfect randomized encoding} of a map $f$ between spaces of strings is a map $\Psi(x;\rho)$ of the input and a string of \emph{coins}, with a \emph{decoder} $\Dec$ and a finite nonempty family of $1$-local maps $\Sim_\varrho$, the \emph{simulator}, such that $\Dec(\Psi(x;\rho))=f(x)$ for all $x,\rho$, and for every $x$ the string $\Psi(x;\rho)$ for uniform $\rho$ has the distribution of $\Sim_\varrho(f(x))$ for uniform $\varrho$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:prelim:lem:enc}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $f$ has one output bit, $\Dec(\Psi(x;\rho))=f(x)$ always, and the distribution of $\Psi(x;\rho)$ depends only on $f(x)$, then $\Psi$ is a perfect randomized encoding of $f$.
\item Perfect randomized encodings of the output bits of $f$, with independent coins, form a perfect randomized encoding of $f$.
\item If $\Psi$ is a perfect randomized encoding of $f$ and $\Psi'$ one of the map $(x,\rho)\mapsto\Psi(x;\rho)$, then $\Psi'((x,\rho);\rho')$ with the coins $(\rho,\rho')$ is a perfect randomized encoding of $f$.
\item If $\Psi$ is a perfect randomized encoding of $f$ and $X,X'$ are random variables with $f(X)\ind s\eps f(X')$, then $\Psi(X;\rho)\ind s\eps\Psi(X';\rho)$.
\end{enumerate}
In \textup{(b)} and \textup{(c)} the sizes of the decoders add.
\end{lemma}
\begin{proof}
(a) Choose $x_0,x_1$ with $f(x_b)=b$ if $b$ is a value of $f$, arbitrarily otherwise, and put $\Sim_\varrho(b)=\Psi(x_b;\varrho)$; a map on one bit is $1$-local. (b), (c) Form tuples and compositions of decoders and of simulators. (d) Fix $\varrho$ and use Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(c), (d).
\end{proof}

\begin{lemma}[{Ishai and Kushilevitz~\cite{IK02}; see~\cite[Section~4.2]{CFIK03}}]\label{pke-from-three-xors:prelim:lem:ik}
A function with an ABP of size $S$ has a perfect randomized encoding of degree at most $3$ in input and coins, with at most $(S+1)^2$ coins, at most $(S+1)^2$ output bits and a decoder of size $2(S+1)^2$.
\end{lemma}
\begin{proof}
For $S=0$ the function is the constant $1$ and the encoding is empty. Let $S\ge1$, and let $\mathcal G$ be the group of upper triangular matrices over $\F$ with rows and columns $0,\dots,S$ and ones on the diagonal. Let $e_0$ be the first unit row vector and $e_S$ the last unit column vector. For $N\in\mathcal G$ let $p=(p_0,\dots,p_S)$ be formed from $N$ as in Definition~\ref{pke-from-three-xors:prelim:def:abp}. In characteristic two the recursion reads $pN=e_0$, so the path sum of $N$ is $\sigma(N)=e_0N^{-1}e_S$.

Let $\mathcal G_1=\{L\in\mathcal G:Le_S=e_S\}$ and $\mathcal G_2=\{R\in\mathcal G:e_0R=e_0\}$. These are subgroups, their elements are given by $S(S-1)/2$ free entries, and $\sigma(LNR)=\sigma(N)$ for $L\in\mathcal G_1$, $R\in\mathcal G_2$. Let $N(x)\in\mathcal G$ have the edge labels above the diagonal. The encoding lists the entries of $LN(x)R$ above the diagonal, for uniform $L\in\mathcal G_1$ and $R\in\mathcal G_2$, whose free entries are the coins. It has degree at most $3$, and the decoder computes the path sum.

Let $N\in\mathcal G$ and $b=\sigma(N)$, and let $T_b\in\mathcal G$ have $b$ at $(0,S)$ and zeros at the other entries above the diagonal; $T_b$ is its own inverse. Let $L_0\in\mathcal G_1$ agree with $N^{-1}$ at the entries $(0,v)$, $v<S$, and with the identity matrix elsewhere. Then $T_bL_0$ and $N^{-1}$ have the same first row, so $N^{-1}\in\mathcal G_2T_bL_0$ and $N\in\mathcal G_1T_b\mathcal G_2$. Hence $LNR$ has the distribution of $LT_bR$, and Lemma~\ref{pke-from-three-xors:prelim:lem:enc}(a) applies.
\end{proof}

Let $\gamma(v)=v_1v_2v_3+v_4+v_5$, $v\in\F^5$, be the polynomial in the cell programs of Definition~\ref{pke-from-three-xors:block:def:cell}. A map is \emph{$\gamma$-local} if each output bit is $\gamma$ of five fixed input bits or constants, called the \emph{arguments} of that output bit. Such a map is $5$-local with the predicate $\gamma$, where constants are allowed as arguments. The class of $\gamma$-local maps contains the projections and is closed under composition with projections on either side.

\begin{lemma}[{cf.~\cite{AIK04}, \cite[Theorem~4.1]{App17}}]\label{pke-from-three-xors:prelim:lem:cubic}
Let $f$ have $\ell$ input bits, $\ell'$ output bits and ABPs of size $S$, and let $M\ge\ell+\ell'+S+2$. Then $f$ has a perfect randomized encoding that is $\gamma$-local in input and coins, in which coins and output together have at most $M^{11}$ bits and the decoder has size $M^{11}$.
\end{lemma}
\begin{proof}
Encode each output bit by Lemma~\ref{pke-from-three-xors:prelim:lem:ik}. This uses at most $M^3$ coins and gives at most $M^3$ bits, each of degree at most $3$ in fewer than $M^2$ variables, so each is a sum $\mu_1+\dots+\mu_q$ of $q\le M^6$ products of three variables or constants. With new coins $\varrho_1,\dots,\varrho_q$ and $\varrho_0=0$, encode such a sum by the bits $\mu_j+\varrho_{j-1}+\varrho_j$, $j\in[q]$, and $\varrho_q$. The first $q$ bits are uniform by Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(e), and all $q+1$ bits add up to $\sum_j\mu_j$. Apply Lemma~\ref{pke-from-three-xors:prelim:lem:enc}(a)--(c); both counts are at most $4M^9$.
\end{proof}

Branching programs can be encoded directly in this way. An arbitrary circuit is first put through Yao's garbling~\cite{Yao86,LP09}, with the select bits of~\cite{BMR90,Rog91}. This ordinary garbling is performed by the scheme itself and should not be confused with the garbling inside the noise. Any inputs to be kept hidden are written into the truth tables of gates.

\begin{definition}[Programmable circuits]\label{pke-from-three-xors:prelim:def:net}
Let $X,I,\Gamma,O$ be finite sets: \emph{hidden inputs}, \emph{public inputs}, \emph{gates} and \emph{outputs}. The elements of $I\sqcup\Gamma$ are \emph{nodes}. A \emph{programmable circuit} consists of maps $\prl,\prr\colon\Gamma\to I\sqcup\Gamma$, an injective map $\prout\colon O\to\Gamma$ and a map $\theta\colon\Gamma\times\F^2\to\F\sqcup X$, such that the two \emph{predecessors} $\prl(g),\prr(g)$ of each gate $g$ are different and there is a linear order of the nodes in which every gate comes after its predecessors. Recursions over the gates follow such an order, and their results do not depend on its choice. The triple $(\prl,\prr,\prout)$ is the \emph{topology} of the programmable circuit.

For $x\in\F^X$ let $\theta_x(g,a,b)$ be the constant $\theta(g,a,b)$ or the bit of $x$ that it indexes. For $y\in\F^I$ put $\nu_i=y_i$ for $i\in I$ and $\nu_g=\theta_x(g,\nu_{\prl(g)},\nu_{\prr(g)})$ for $g\in\Gamma$. The programmable circuit \emph{computes} the map $(x,y)\mapsto(\nu_{\prout(o)})_{o\in O}$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:prelim:lem:net}
\textup{(a)} Let $|I|\ge2$, let $f\colon\F^X\times\F^I\to\F^O$ have size $t$, and let $|\Gamma|\ge|X|+t+|O|$. Then a programmable circuit with the gates $\Gamma$ computes $f$. \textup{(b)} If a programmable circuit computes $f$ and $h\colon\F^{X'}\to\F^X$ is a projection, then a programmable circuit of the same topology computes $(x',y)\mapsto f(h(x'),y)$.
\end{lemma}
\begin{proof}
(a) Fix $i_0\ne i_1$ in $I$. After the public inputs list one gate for each $r\in X$, with the predecessors $i_0,i_1$ and $\theta=r$ at all four entries; then the gates of the circuit for $f$, one gate for each output, and the remaining gates, which compute $0$. Each of these is a function of at most two earlier nodes; complete the set of predecessors with $i_0$ or $i_1$. (b) Substitute $h$ in $\theta$.
\end{proof}

\begin{construction}[Garbling]\label{pke-from-three-xors:prelim:con:gb}
Fix a programmable circuit and a key length $n$. A \emph{label} is a pair of a \emph{select bit} and a key, in $\F\times\F^n$. A \emph{row} is a triple $\tau=(g,\alpha,\beta)\in\Gamma\times\F^2$. Let $\mathcal P$ be the space of the families $(p(\tau,\iota))$ of labels indexed by a row $\tau$ and a bit $\iota$; its elements have $8|\Gamma|(n+1)$ bits. Let maps $\pad_{g,\alpha}\colon\F^n\to\mathcal P$ be given for $g\in\Gamma$, $\alpha\in\F$; they may all be the same map $\pad$. Their values serve as one-time pads, and in a garbling we call them pads.

\emph{Garbling.} The coins $\omega$ consist of a \emph{permute bit} $\pi_g$ and keys $k_g^0,k_g^1$ for each gate $g$. Put $L_g^e=(\pi_g+e,k_g^e)$ and $p_g^e=\pad_{g,\pi_g+e}(k_g^e)$. Given $T\colon I\times\F\to\mathcal P$, put $\pi_i=0$ and $p_i^e=T(i,e)$ for $i\in I$. The string $\Gb(\omega;x,T)$ consists of the bits $\pi_{\prout(o)}$, $o\in O$, and for each row $\tau=(g,\alpha,\beta)$ of the label
\[L_g^{\theta_x(g,a,b)}+p^a_{\prl(g)}(\tau,0)+p^b_{\prr(g)}(\tau,1),\qquad a=\alpha+\pi_{\prl(g)},\quad b=\beta+\pi_{\prr(g)}.\]

\emph{Active rows.} Let $y\in\F^I$, $p\colon I\to\mathcal P$ and labels $A_g=(\alpha_g,k_g)$, $g\in\Gamma$, be given. Put $\alpha_i=y_i$, $p_i=p(i)$ for $i\in I$ and $p_g=\pad_{g,\alpha_g}(k_g)$. The \emph{active row} of $g$ is $\tau_g=(g,\alpha_{\prl(g)},\alpha_{\prr(g)})$, and $m_g=p_{\prl(g)}(\tau_g,0)+p_{\prr(g)}(\tau_g,1)$. Both depend only on the data at the two predecessors of $g$. A row is \emph{inactive} if it is not the active row of its gate.

\emph{Evaluation.} Given $y$, $p$, bits $(d_o)$ and labels $(\varrho_\tau)$, define $A_g=\varrho_{\tau_g}+m_g$ by recursion along the order, and let $\Ev(y,p,(d,\varrho))=(\alpha_{\prout(o)}+d_o)_{o\in O}$.

\emph{Simulation.} Given $y$, $p$, $z\in\F^O$ and, as coins, labels $(A_g)$ and $(\upsilon_\tau)$, let $\Sim(A,\upsilon;y,p,z)$ have the bits $\alpha_{\prout(o)}+z_o$, the label $A_g+m_g$ at the row $\tau_g$, and $\upsilon_\tau$ at the other rows.
\end{construction}

\begin{lemma}\label{pke-from-three-xors:prelim:lem:gb}
Let the programmable circuit compute $f$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\Ev(y,(T(i,y_i))_i,\Gb(\omega;x,T))=f(x,y)$ and $\Ev(y,p,\Sim(A,\upsilon;y,p,z))=z$ for all arguments.
\item Let all $\pad_{g,\alpha}$ be $(s,\eps)$-pseudorandom. Fix $x,y,p$, let $T(i,y_i)=p(i)$, and let $\omega$, the $T(i,y_i+1)$, $A$ and $\upsilon$ be uniform. Then $\Gb(\omega;x,T)\ind s{|\Gamma|\eps}\Sim(A,\upsilon;y,p,f(x,y))$.
\item The maps $\Ev$ and $\Sim$ depend on the topology of the programmable circuit and not on $\theta$, and $\Sim$ is $1$-local in $z$ when the other arguments are fixed. The labels in $\Ev$ can also be computed without using the order: start from arbitrary labels and update all gates in parallel $|\Gamma|$ times.
\item If all $\pad_{g,\alpha}$ have local size $t$, then $\Ev$ has size $|\Gamma|(n+1)(8t+17)+|O|$, and $\Gb$ has local size $4t+22$ in $(\omega,x,T)$. Now let $\omega,x,T$ be projections of a string $\xi$, on which the maps $\pad_{g,\alpha}$ may depend as well. If all $p_g^0,p_g^1$ have ABPs of size $t\ge1$ in $\xi$, then $\Gb$ has ABPs of size $4t+22$ in $\xi$.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix an order of the nodes as in Definition~\ref{pke-from-three-xors:prelim:def:net}.

(a) By induction along the order, evaluating a garbling gives $A_g=L_g^{\nu_g}$, so $\alpha_v=\pi_v+\nu_v$ and $p_v=p_v^{\nu_v}$ at all nodes $v$: in the row $\tau_g$ we have $a=\nu_{\prl(g)}$ and $b=\nu_{\prr(g)}$. Evaluating a simulation returns its labels $A_g$.

(b) The map from $\omega$ to the labels $A_g=L_g^{\nu_g}$ and the \emph{inactive keys} $\bar k_g=k_g^{\nu_g+1}$ is a bijection. Fix $A$. By (a) the two sides agree in the output bits and in the active rows, and these are now constant. Let the inactive key of $i\in I$ be $\bar k_i=T(i,y_i+1)$, and put $F_i(\bar k_i)=\bar k_i$ and $F_g=\pad_{g,\alpha_g+1}$, so that $p_v^{\nu_v+1}=F_v(\bar k_v)$ at all nodes.

Let $\tau=(g,\alpha,\beta)$ be an inactive row. Call $\prl(g)$ inactive in $\tau$ if $\alpha\ne\alpha_{\prl(g)}$ and $\prr(g)$ inactive if $\beta\ne\alpha_{\prr(g)}$, and let $v$ be the first inactive predecessor in the order, on the side $\iota$. The label in the row $\tau$ is $F_v(\bar k_v)(\tau,\iota)$ plus terms that depend only on $\bar k_g$ and, if the other predecessor is inactive too, on its inactive key; both nodes come after $v$. Apply Corollary~\ref{pke-from-three-xors:prelim:cor:pad}(b) to the space of labels and the injective map $\tau\mapsto(v,(\tau,\iota))$ on the inactive rows, with the reversed order of the nodes as rank, $\eps_g=\eps$ and $\eps_i=0$.

(c) follows from the definitions; after $j$ parallel updates the first $j$ gates have their final labels.

(d) For each gate $\Ev$ decrypts all four rows, the row $(g,\alpha,\beta)$ as if $\alpha,\beta$ were the select bits of the predecessors, at $2t+2$ gates per bit and row, and selects one with nine gates per bit. In $\Gb$ a bit of a row is the sum of a bit of a label and of two bits of pads. The circuit computes $a$, $b$ and $\theta_x(g,a,b)$ with $11$ gates; for the left predecessor $v$ the pad is $\pad_{v,\alpha}(k_v^a)$ or $T(v,a)$, selected by $a$ from two candidates, and the same holds on the right. The total is $11+3+2(2t+3)+2$.

For ABPs, the bit of the label is a coin plus four products of at most four affine functions, each pad is a sum of two products of an affine function and a bit of some $p_v^0$ or $p_v^1$, and Lemma~\ref{pke-from-three-xors:prelim:lem:abp}(a) gives $17+4(t+1)+1$.
\end{proof}

\subsection{The hint problem}\label{pke-from-three-xors:prelim:sec:hint}

We arrange labels $Y_{v,\beta}$ in two columns and call the selected entries active.

In the hint problem proper, an arbitrary circuit computes the labels. The reductions garble much simpler maps, so we first define the problem for any fixed map of the hidden bits and a public parameter.

\begin{definition}[Generalized hint problems]\label{pke-from-three-xors:prelim:def:planted}
Let $V$ be a finite set, $\mathcal P$ a space of strings, $c\in\F^V$ and $\ell\in\mathcal P^V$. A random matrix $Y\in\mathcal P^{V\times\F}$ is \emph{planted at $c$ with the labels $\ell$} if $Y_{v,c_v}=\ell_v$ for all $v$ and the entries $Y_{v,c_v+1}$ are uniform and independent. The entries at $(v,c_v)$ are \emph{active}, the others \emph{inactive}.

Let $\mathcal Q$ be a set of strings of one length, $\varphi\colon\mathcal Q\times\F^V\to\mathcal P^V$ and $v_0\in V$. The \emph{instance} at $(\rho,c)$ is the pair $(\rho,Y)$ with $Y$ planted at $c$ with the labels $\varphi(\rho,c)$; $\rho$ is its \emph{parameter} and the $c_v$ are its \emph{hidden bits}. The \emph{generalized hint problem of $(\varphi,v_0)$ is solved in size $s$ with advantage $\eta$}, or \emph{at $(s,\eta)$}, if a single probabilistic circuit of size $s$ outputs $c_{v_0}$ on the instance at $(\rho,c)$ with probability at least $\frac12+\eta$, for \emph{all} $\rho$ and $c$. Such a circuit is a \emph{solver}. The problem is \emph{hard at $(s,\eta)$} (in the worst case) if it is not solved at $(s,\eta)$.
\end{definition}

\begin{definition}[The hint problem]\label{pke-from-three-xors:prelim:def:hint}
For $n\ge1$, $\Hint(n,s)$ is the generalized hint problem with $V=[n]$, $v_0=1$, $\mathcal P=\F^n$, $\mathcal Q=\Desc(n,s,n^2)$ and $\varphi(g,x)=[g](x_1,\dots,x_n)$, split into $n$ consecutive labels of $n$ bits. It is \emph{solved in size $Z\ge1$} if it is solved at $(Z,1/Z)$. We say that $\Hint$ is \emph{$(y,L)$-hard} (in the worst case) if $\Hint(2^y,2^{3y})$ is not solved in size $2^L$.
\end{definition}

The definition expresses hardness in the worst case, in that a solver must succeed for all $\rho$ and $c$. The reduction uses only the quantifier over all pairs.

The problem is modeled on the hinting pseudorandom generators (hinting PRGs) of Koppula and Waters~\cite[Definition~3.1]{KW19}. Security for these generators requires that a matrix planted at a uniform seed and an extra output $\ell_0$ be jointly pseudorandom. A hinting PRG secure against circuits yields a hard generalized hint problem after we add a hidden bit $b$ with the label $\ell_0$. The new bit cannot be predicted, since it is independent of the matrix when all strings are uniform. By part~(d) of the next lemma, $\Hint(n,s)$ is not solved in size $Z$ if some generalized hint problem with at most $n$ hidden bits, labels of at least $n$ bits, the set of parameters $\F^q$ and a map $\varphi$ of size $s-q$ is not solved at $(Z,1/Z)$.

\begin{lemma}\label{pke-from-three-xors:prelim:lem:planted}
Let $(\varphi,v_0)$ and $(\varphi',v_0')$ be as in Definition~\ref{pke-from-three-xors:prelim:def:planted}, the second with the sets $V',\mathcal P',\mathcal Q'$. In \textup{(a)--(c)} let the generalized hint problem of $(\varphi',v'_0)$ be solved at $(s,\eta)$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item It is solved at $(s_1,\eta_1)$ for $s_1\ge s$ and $\eta_1\le\eta$. So hardness is a notion of security, and if $\Hint$ is $(y,L)$-hard, it is $(y,L')$-hard for $L'\le L$.
\item \textup{(Reduction.)} Let $\mathsf R$ be a probabilistic circuit of size $t$. Suppose that for all $\rho,c$ there is a random pair $(\rho',c')$ with $c'_{v'_0}=c_{v_0}$ such that the output of $\mathsf R$ on the instance of $\varphi$ at $(\rho,c)$ and the instance of $\varphi'$ at $(\rho',c')$ satisfy $\ind s\eps$. Then the generalized hint problem of $(\varphi,v_0)$ is solved at $(s+t,\eta-\eps)$.
\item \textup{(Renaming, truncation, padding.)} Let $\jmath\colon V\to V'$ be injective with $\jmath(v_0)=v'_0$, and let $\hat c\in\F^{V'}$ have the bit $c_v$ at $\jmath(v)$ and $0$ elsewhere. Let $r\colon\mathcal Q\to\mathcal Q'$ and $h\colon\mathcal P\to\mathcal P'$ be projections, let $h$ send uniform strings to uniform strings, and let $a_{v'}\in\mathcal P'$ be fixed for $v'\notin\jmath(V)$. Suppose that $\varphi'(r(\rho),\hat c)$ has the entry $h(\varphi(\rho,c)_v)$ at $\jmath(v)$ and $a_{v'}$ at $v'\notin\jmath(V)$, for all $\rho,c$. Then the generalized hint problem of $(\varphi,v_0)$ is solved at $(s,\eta)$.
\item \textup{($\Hint$ is complete.)} Let $\mathcal Q=\F^q$, $\mathcal P=\F^\lambda$, $|V|\le n\le\lambda$, and let $\varphi$ have size $t$ with $t+q\le s_0$. If $\Hint(n,s_0)$ is solved in size $Z$, then the generalized hint problem of $(\varphi,v_0)$ is solved at $(Z,1/Z)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(b) Run the solver on the output of $\mathsf R$, and use Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(e). (c) Apply (b) with $t=\eps=0$: $\mathsf R$ outputs $r(\rho)$, the entries $h(Y_{v,b})$ at $(\jmath(v),b)$, and for $v'\notin\jmath(V)$ the string $a_{v'}$ at $(v',0)$ and coins at $(v',1)$. (d) Take an injective $\jmath\colon V\to[n]$ with $\jmath(v_0)=1$, let $h$ keep the first $n$ bits, and let $f(\rho,x)$ have the entry $h(\varphi(\rho,x\circ\jmath)_v)$ at $\jmath(v)$ and $0$ elsewhere. It has size $t$. Apply (c) with the projection $r=\prcode$ of Lemma~\ref{pke-from-three-xors:prelim:lem:hardwire}(b).
\end{proof}

\subsection{Tables and public sets}\label{pke-from-three-xors:prelim:sec:tab}

For tables, $n$ denotes the number of coordinates.

\begin{definition}\label{pke-from-three-xors:prelim:def:tab}
Let $X$ be a finite set of \emph{coordinates}, $n=|X|$ and $Z=2^n$. A \emph{point} is an element of $\F^X$, and a \emph{table} is a function $\F^X\to\F$, read as the string of its $Z$ values (its truth table). Tables form a commutative $\F$-algebra $\Tab$ under pointwise sum and product, in which $f+f=0$ and $f^2=f$; bits are read as constant tables.

A \emph{window} is a subset $W\subseteq X$. A table $f$ is \emph{blind to $W$} if $f(x)=f(x')$ whenever $x$ and $x'$ agree outside $W$, that is, if $f$ does not depend on the coordinates in $W$. These tables form a subalgebra $\Bl(W)$, and a \emph{uniform table blind to $W$} is a uniform element of it.

A \emph{space} (of tables) is an $\F$-subspace of $\Tab$, that is, a linear code of length $Z$. The product $MM'$ of two spaces is the span of all $ff'$ with $f\in M$, $f'\in M'$, and $\chi M=\{\chi f:f\in M\}$ for a table $\chi$. For a family $\mathcal F$ of windows put $\Sp\mathcal F=\sum_{W\in\mathcal F}\Bl(W)$.

For $G\subseteq X$ and $b\in\F^G$ the point $x[G\leftarrow b]$ agrees with $b$ on $G$ and with $x$ elsewhere, and $f[G\leftarrow b]$ is the table $x\mapsto f(x[G\leftarrow b])$, the restriction of $f$ that fixes the coordinates in $G$ to $b$. A map $\phi\colon\Tab^J\to\Tab^{J'}$ is \emph{pointwise} if for each point $x$ the values of $\phi(f)$ at $x$ are determined by the values $f_j(x)$, $j\in J$. Equivalently, the entries of $\phi$ are polynomials in the $f_j$ with coefficients in $\Tab$.
\end{definition}

The size bounds will use $u\ll\ell\ll n$ (Definition~\ref{pke-from-three-xors:uniform:def:setting}). \emph{Few} means $2^{O(u)}$. A \emph{thin} space is a space $\Sp\mathcal F$ for at most $2^\ell$ windows of at least $10\ell$ coordinates each. These bounds ensure that its dimension is at most $2^{-9\ell}Z$.

\begin{lemma}\label{pke-from-three-xors:prelim:lem:tab}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\Bl(\emptyset)=\Tab$, $\Bl(X)=\F$, $\dim\Bl(W)=2^{n-|W|}$, and $\Bl(W')\subseteq\Bl(W)$ for $W\subseteq W'$. Further $\Bl(W)\Bl(W')=\Bl(W\cap W')$ and $\Bl(W)\cap\Bl(W')=\Bl(W\cup W')$.
\item \textup{(Substitution.)} The map $f\mapsto f[G\leftarrow b]$ is a homomorphism of algebras and a projection. It fixes the elements of $\Bl(G)$ and maps $\Bl(W)$ onto $\Bl(W\cup G)$, hence $\Un(\Bl(W))$ to $\Un(\Bl(W\cup G))$.
\item \textup{(Gluing.)} For tables $f_b$, $b\in\F^G$, let $\prgl_G((f_b)_b)$ be the table $x\mapsto f_{x|_G}(x)$. The map $\prgl_G\colon\Tab^{\F^G}\to\Tab$ is a homomorphism of algebras and a projection. It sends a constant family to its member and maps $\Bl(W)^{\F^G}$ onto $\Bl(W\setminus G)$.
\item A pointwise map is $1$-local in each argument when the others are fixed. If its entries are polynomials of degree at most $d$, it has local size $(|J|+1)^d(d+1)$. For every table $\chi$ it satisfies $\chi\,\phi(\chi f)=\chi\,\phi(f)$.
\item A uniform element of a space $M$ vanishes at a given point with probability at least $1/2$, and exactly $1/2$ if $1\in M$.
\item The sum of independent uniform tables $f_W\in\Bl(W)$, $W\in\mathcal F$, is uniform on $\Sp\mathcal F$. It is a linear map of $\sum_W2^{n-|W|}\ge\dim\Sp\mathcal F$ uniform bits, of local size $|\mathcal F|$.
\item The values of a layered circuit at tables are computed point by point, and they lie in $\Bl(W)$ if all public bits and inputs do.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The monomials $\prod_{i\in S}x_i$ with $S\subseteq X\setminus W$ are a basis of $\Bl(W)$. (b) Let $f\in\Bl(W)$. If $x,x'$ agree outside $W\cup G$, then $x[G\leftarrow b]$ and $x'[G\leftarrow b]$ agree outside $W$. An element of $\Bl(W\cup G)$ lies in $\Bl(W)$ and is fixed. (c) If $x,x'$ agree outside $W\setminus G$, they agree on $G$ and outside $W$. Conversely, $g\in\Bl(W\setminus G)$ is glued from the tables $g[G\leftarrow b]\in\Bl(W\cup G)\subseteq\Bl(W)$. (d) An output bit at $x$ depends only on one bit of each argument; use Lemma~\ref{pke-from-three-xors:prelim:lem:circ}(e). The identity is checked at points with $\chi(x)=0$ and with $\chi(x)=1$. (e), (f) Use Lemma~\ref{pke-from-three-xors:prelim:lem:unif}; a table blind to $W$ is a projection of its values at the points that vanish on $W$. (g) is Lemma~\ref{pke-from-three-xors:prelim:lem:layered}(a).
\end{proof}

The noise is secure only on a public random set of points. The adversary is told which points these are, and its view of a table is confined to them. In the scheme, the set will be the common zeros of $O(u)$ public tables, as in part~(f) of the lemma below.

\begin{definition}[Public sets]\label{pke-from-three-xors:prelim:def:seeded}
A \emph{public set} is a map $\mathsf a\colon\mathcal K\to\Tab$ on a nonempty set of strings of one length, the \emph{seeds}; $\mathsf a(\varkappa)$ is read as the indicator of a set of points. It has \emph{density $\varrho\ge0$} if $\Pr_\varkappa[\mathsf a(\varkappa)(x)=1]\ge\varrho$ at every point $x$; so the density is a lower bound on the probability that a given point lies in the set. The \emph{product} of public sets is $\mathsf a_0\mathsf a_1\colon(\varkappa_0,\varkappa_1)\mapsto\mathsf a_0(\varkappa_0)\mathsf a_1(\varkappa_1)$. For a random family $D=(D_j)_{j\in J}$ of tables put $D|_{\mathsf a}=(\varkappa,\mathsf a(\varkappa),(\mathsf a(\varkappa)D_j)_j)$ with a uniform seed $\varkappa$ that is independent of $D$. We say that $D\ind s\eps D'$ \emph{on $\mathsf a$} if $D|_{\mathsf a}\ind s\eps D'|_{\mathsf a}$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:prelim:lem:seeded}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Parts \textup{(a)} and \textup{(d)} of Lemma~\ref{pke-from-three-xors:prelim:lem:ind} hold on $\mathsf a$, with $\xi$ independent of the seed.
\item If $D\ind s\eps D'$, then this holds on every $\mathsf a$. If it holds on $\mathsf a_0$, it holds on $\mathsf a_0\mathsf a_1$. Densities multiply under products.
\item If $D\ind s\eps D'$ on $\mathsf a$ and $\phi\colon\Tab^J\to\Tab^{J'}$ is pointwise of size $s_1$, then $\phi(D)\ind{s'}\eps\phi(D')$ on $\mathsf a$ for $s'+s_1+|J'|Z\le s$. For $|J|=1$, and for the addition of fixed tables, the condition $s'+|J'|Z\le s$ suffices.
\item If $D^i,D'^i$, $i\in I$, are independent and $D^i\ind s{\eps_i}D'^i$ on $\mathsf a$, then $(D^i)_i\ind s{\sum\eps_i}(D'^i)_i$ on $\mathsf a$.
\item If $\mathsf a$ has size $t$ and $(\varkappa,\mathsf a(\varkappa)D)\ind{s+t}\eps(\varkappa,\mathsf a(\varkappa)D')$, then $D\ind s\eps D'$ on $\mathsf a$.
\item Let $V_1,\dots,V_p$ be spaces, $\mathcal K=\prod_iV_i$ and $\mathsf a(\varkappa)=\prod_i(1+\varkappa_i)$, the indicator of the common zeros of the $\varkappa_i$. Then $\mathsf a$ has density $2^{-p}$ and size $pZ$.
\end{enumerate}
\end{lemma}
\begin{proof}
Multiplication by a fixed table is a projection. (b) Fix the seed, or $\varkappa_1$. (c) Use Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(d) with $\chi=\mathsf a(\varkappa)$. In the two special cases each output bit is a function of one bit of $\chi$ and one bit of $\chi D$. (d) Replace one family at a time and fix the others; for a fixed table $R$ the product $\mathsf a(\varkappa)R$ is a projection of $\mathsf a(\varkappa)$. (e) Compute $\mathsf a(\varkappa)$. (f) Use Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(e).
\end{proof}

\subsection{Obfuscation and running time}\label{pke-from-three-xors:prelim:sec:schemes}

We recall the usual definitions, stating them at one value of the security parameter.

\begin{definition}[Indistinguishability obfuscation~\cite{BGIRSVY12}]\label{pke-from-three-xors:prelim:def:obf}
An \emph{obfuscator for $(l,s)$} is a pair of maps $\Obf(c;\rho)$ and $\Eval(T,x)\in\F^s$, where $c\in\Desc(l,s,s)$, $x\in\F^l$, and $\rho$, $T$ range over spaces of strings. It has \emph{error $\nu$} if $\Pr_\rho[\Eval(\Obf(c;\rho),x)_j\ne[c](x)_j]\le\nu$ for all $c,x,j$. A string $\rho$ is \emph{correct} if $\Eval(\Obf(c;\rho),\cdot)=[c]$ for all $c$, and the obfuscator is \emph{perfectly correct} if all $\rho$ are correct, that is, if it has error $0$.

The obfuscator is \emph{$(S,\eps)$-secure} if $\Obf(c;\rho)\ind S\eps\Obf(c';\rho)$ for uniform $\rho$ whenever $[c]=[c']$. It has \emph{sizes $(M,R)$} if the size of $\Obf$ plus the lengths of $c$, $\rho$ and $T$ is at most $M$ and $\Eval$ has size $R$. An \emph{obfuscator with a common random string} (CRS) is a family $(\Obf_w,\Eval_w)$ of obfuscators with common lengths, indexed by the strings $w$ of one length.
\end{definition}

By Lemma~\ref{pke-from-three-xors:prelim:lem:hardwire}, an obfuscator for $(l,s)$ applies to all circuits with $l\ge1$ inputs, at most $s$ gates and at most $s$ outputs. The obfuscated circuit is $\Eval(T,\cdot)$.

\subsection{Two identities for products}
For tables over $\F$ with pointwise operations, let $a,b$ be bits and $P,Q,R,R'$ be tables. Expansion gives
\begin{equation}\label{eq:gate}
 abPQ=(R+aP)(R'+bQ)+RR'+aPR'+bRQ .
\end{equation}
Conditional on $a,b,P,Q$, sample $R,R'$ independently and uniformly in spaces containing $P,Q$, respectively. Translation in the two spaces preserves the product law, so $(R+aP,R'+bQ)$ has the same conditional distribution as $(R,R')$. In this way an unknown coefficient at a gate with output $ab$ is replaced by terms linear in its two inputs and a product with uniform factors.

Let $P_i$ depend only on coordinates in $C_i$, and $Q_i$ only on coordinates outside $C_i$. Then
\begin{equation}\label{eq:merge}
  \Big(\sum_iP_i\Big)\Big(\sum_iQ_i\Big)
       =\sum_iP_iQ_i+\sum_{i\ne j}P_iQ_j .
\end{equation}
Each cross term ignores $C_j\setminus C_i$. When all these differences are large and there are few pairs, the cross terms belong to a thin space. We will also use this merging identity with any pair of factors sharing a prescribed set of ignored coordinates.

\begin{definition}[Running time]\label{pke-from-three-xors:prelim:def:ptime}
A family of maps $f_\lambda\colon\F^{a(\lambda)}\to\F^{b(\lambda)}$, $\lambda\in\N$, \emph{runs in polynomial time} if a single deterministic multitape Turing machine computes $1^{a(\lambda)}$, $1^{b(\lambda)}$ from $1^\lambda$ and $f_\lambda(x)$ from $(1^\lambda,x)$ in time polynomial in $\lambda$. Coins are part of the input, the entries of a pair are separated by one symbol, and the output is written on a separate output tape. A family of schemes or obfuscators runs in polynomial time if each of its maps does; a common random string is an input of both maps.

A circuit is \emph{written} as the list of its gates and output wires, an ABP or a quadratic circuit as the list of the coefficients of its affine and quadratic functions, and a layered circuit (up to the level that is used), a programmable circuit or a projection as the list of the values of its defining maps.
\end{definition}

\begin{lemma}[{Machines and circuits; see~\cite{PF79}}]\label{pke-from-three-xors:prelim:lem:compile}
\textup{(a)} A written circuit is evaluated in time polynomial in the length of its list and of the input. \textup{(b)} For each machine there are $c$ and an algorithm with the following property. If on all inputs $(\sigma,x)$ with a fixed string $\sigma$ and $x\in\F^a$ the machine halts within $T\ge|\sigma|+a+1$ steps with an output $f(x)\in\F^b$, then the algorithm writes a circuit of size $cT^2$ for $f$ from $\sigma,a,b,T$ in time polynomial in $T$.
\end{lemma}
\begin{proof}
(a) Evaluate gate by gate. (b) At the cost of a constant factor in $T$ we may assume that the head of the output tape returns to the first cell of the output. For each tape, store the scanned cell and two arrays of $T$ cells, one on each side of the head; a cell that is further away has not been written and will not be scanned. A step computes the new state, the written symbols and the moves from the state and the scanned cells with a constant number of gates, and shifts the arrays by one cell or leaves them unchanged, at a constant number of gates per cell. A halted machine keeps its configuration.
\end{proof}

\begin{remark}[Polynomial-time constructions]\label{pke-from-three-xors:prelim:rem:eff}
Whenever Lemmas~\ref{pke-from-three-xors:prelim:lem:circ}--\ref{pke-from-three-xors:prelim:lem:hardwire}, \ref{pke-from-three-xors:prelim:lem:bm} and \ref{pke-from-three-xors:prelim:lem:ik}--\ref{pke-from-three-xors:prelim:lem:gb} state the existence of circuits, branching programs, quadratic circuits, layered circuits, projections, wires, arguments of $\gamma$-local maps or programmable circuits, these are constructed in the proofs. Their written forms can be computed from the written forms of the given objects in time polynomial in the lengths of these forms, the stated bounds and the numbers of input and output bits. For this purpose, an arbitrary map is given by its table of values, a map of bounded degree by its monomials, and a function of the number of ones by its $N+1$ values. Simulators of encodings, which appear only in proofs, are outside the scope of this remark. By padding circuits and branching programs, we can make the numbers of gates and the sizes of the programs equal to the stated bounds.
\end{remark}

\section{Noise gives compression}\label{pke-from-three-xors:sec:block}

We construct a \emph{compression scheme}. The scheme publishes a table of a certain simple form with far fewer gates than the table has entries, without revealing how the table was computed.

The first half builds the scheme from a \emph{noise system}, a list of the properties we need the codes and the noise to have. Only one step involves a real argument, namely showing that noise with these properties hides the input of an encoding (Theorem~\ref{pke-from-three-xors:block:thm:walk}). The rest is decoding and counting gates (Theorem~\ref{pke-from-three-xors:block:thm:texts}).

The second half gives the noise explicitly as a polynomial and deduces both of its hiding properties from a single one called \emph{invariance under shifts}. At the end we state the conditions for this polynomial and a quadratic generator to form a noise system (Proposition~\ref{pke-from-three-xors:block:prop:layout}). The choice of codes is postponed to Parts~\ref{part:generator} and~\ref{part:shift}, and the conditions are checked in Section~\ref{pke-from-three-xors:sec:system}. We repeat the definition of a quadratic generator below so that the reduction can be read independently of those parts.

\paragraph{Conventions.} We keep the notation of Section~\ref{pke-from-three-xors:sec:prelim} and take the letters $u$, $\omega$ and $W$ to be local to this section. Throughout, $X$ is a set of $n$ coordinates, $Z=2^n$, and a \emph{point} is an element of $\F^X$. Bits are identified with constant tables. If $\chi$ is a table and $M$ is a space, we write $\chi M=\{\chi f:f\in M\}$. We will use the identity $\Bl(T)\Bl(T')=\Bl(T\cap T')$ from Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(a). In a product $mf$ of tables we call $f$ the \emph{cofactor} of $m$. The length of a string $a$ is $|a|$, index sets are finite, and all parameters other than advantages and probabilities are natural numbers.

We say that we \emph{fix} a random variable in a hybrid step if we prove the step for each value of the variable and then average (Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(d)). Sizes of standard circuits are taken from Lemma~\ref{pke-from-three-xors:prelim:lem:circ}. Circuits and ABPs are \emph{written from} certain objects in a stated time if there is one fixed algorithm that, given these objects, runs in this time and outputs the lists that represent them (Definition~\ref{pke-from-three-xors:prelim:def:ptime}) and the lengths of their arguments.

\subsection{What is to be compressed}\label{pke-from-three-xors:block:sec:text}

The tables needed by the obfuscator of Section~\ref{pke-from-three-xors:sec:obf} are all of one kind. Each lists, for many inputs, one bit of a randomized encoding computed with pseudorandom coins. The bit is a fixed polynomial in five arguments.
For $v\in\F^5$ let $\gamma(v)=v_1v_2v_3+v_4+v_5$.

\begin{definition}[Cell program]\label{pke-from-three-xors:block:def:cell}
Let $W=\F^{n_1}$ (the \emph{rows}), $I=\F^{n_2}$ (the \emph{columns}), let $\Omega$ be the set of all strings $\omega$ of a fixed length, and let $\coin\colon\Omega\to\F^I$ be a map. A \emph{cell program} $P$ consists of maps $\omega_\varsigma\colon W\to\Omega$, $d_\varsigma\colon W\to\F$, $e_\varsigma\colon I\to\F$ for $\varsigma\in[5]$, and of maps $\delta\colon W\to\F$ and $\tau\colon I\to\F$. It is represented by the list of the values of these maps, so $|P|=5|W||\omega|+6|W|+6|I|$. Its \emph{table} is the function on $W\times I$ with
\[
\tab(P)(w,i)=\begin{cases}\tau(i)&\text{if }\delta(w)=1,\\[2pt] \gamma\bigl((\coin(\omega_\varsigma(w))(i)+d_\varsigma(w)+e_\varsigma(i))_{\varsigma\in[5]}\bigr)&\text{if }\delta(w)=0.\end{cases}
\]
\end{definition}

To get each argument, then, we add together a bit that depends on the row, a bit that depends on the column, and a coin expanded from a short string for that row. As in the Trojan method~\cite{ABSV15}, the maps $\delta$ and $\tau$ are included only for the proof of security. The proof uses them to write out one row in full and then forget the strings that this row's coins came from.

A compression scheme is a succinct randomized encoding~\cite{BGLPT15,LPST15} of the map from cell programs to their tables. It is a weak one, since it has a public seed and can be decoded only at a fraction of the points.

\begin{definition}[Compression scheme]\label{pke-from-three-xors:block:def:text}
A \emph{compression scheme} on $W\times I$ consists of a map $\coin\colon\Omega\to\F^I$ with $\coin(0)=0$ and of maps $\aux(\varkappa)$, $\make(\alpha,P;\rho)$, $\good(\varkappa,x)\in\F$ and $\rd(\varkappa,T,x)\in\F$, where $x\in W\times I$, $P$ is a cell program, and $\varkappa,\alpha,\rho,T$ range over all strings of fixed lengths. The string $\varkappa$ is the (public) \emph{seed}, and the strings $T(\varkappa,P;\rho)=\make(\aux(\varkappa),P;\rho)$ are the \emph{compressed encodings}. Let $\varkappa,\rho,\omega$ be uniform.
\begin{itemize}
\item The scheme is \emph{$(\Delta,\nu)$-correct} if $\good(\varkappa,x)=1$ with probability at least $1/\Delta$ over $\varkappa$ and a uniform $x$, and if $\Pr_\rho[\rd(\varkappa,T(\varkappa,P;\rho),x)\ne\tab(P)(x)]\le\nu$ for all $P$ and all values of $\varkappa,x$ with $\good(\varkappa,x)=1$.
\item It is \emph{$(S,\eps)$-secure} if
\begin{align}
\coin(\omega)&\ind{S}{\eps}\Un(\F^I),\label{pke-from-three-xors:block:eq:coin}\\
(\varkappa,T(\varkappa,P;\rho))&\ind{S}{\eps}(\varkappa,T(\varkappa,P';\rho))\qquad\text{whenever }\tab(P)=\tab(P').\label{pke-from-three-xors:block:eq:text}
\end{align}
\item It has \emph{sizes $(Z_0,Z_1,Z_2)$} if the size of $\aux$ plus $|\varkappa|+|\alpha|$ is at most $Z_0$, the size of $\make$ plus $|P|+|\rho|+|T|$ is at most $Z_1$, and $\good$ and $\rd$ have size $Z_2$.
\end{itemize}
\end{definition}

A list of the entries at the good points would already save a factor $\Delta$, so saving that much is trivial. Our $Z_1$ will be smaller than the table by more than a large fixed power of $\Delta$. For the precomputation $\aux$ and the decoding, we allow any time polynomial in the length of the table.

\subsection{Noise systems}\label{pke-from-three-xors:block:sec:system}

Every fact that the construction uses about the codes and the noise is part of the next definition. We have a space $V$ for the inputs of a computation, a space $\Gamma$ for the guesses and multipliers, and a space $U$ for the whole encoding. The noise $E_j$ takes its argument from $\Sigma$ and absorbs multiples of it with cofactors in $\Pi_j$. We do not require these spaces to be thin, but list those consequences of thinness that we need.

Let $X=C_1\sqcup C_2$ be a cut, and write a point as $x=(x^1,x^2)$ with $x^j\in\F^{C_j}$. Let $D_1=\Bl(C_2)$ and $D_2=\Bl(C_1)$. Then $D_j$ is the ring of the tables that depend only on $x^j$. For a point $y$ and a table $f$ let $f^y(x)=f(y^1,x^2)$. By Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(b), the map $f\mapsto f^y$ is a ring homomorphism that takes values in $D_2$ and sends each space $\Bl(\cdot)$ into itself.

Indistinguishability is required only on a public set $\bla$ (Definition~\ref{pke-from-three-xors:prelim:def:seeded}). The distinguisher's view of a random table $Y$ is thus $Y|_\bla=(\varkappa,\bla(\varkappa),\bla(\varkappa)Y)$, whose components are a uniform seed, the indicator of the set and the entries on this set.

\begin{definition}[Noise system, with coins and sizes]\label{pke-from-three-xors:block:def:system}
A \emph{noise system} on $X$ with parameters $(p,d,s_0,Z_0)$, where $d,s_0\ge1$, consists of the following data.
\begin{enumerate}[label=(\roman*)]
\item A partition $X=C_1\sqcup C_2$, spaces $\Sigma,\Gamma,V,\Pi_1,\Pi_2,U$ of tables, and linear surjections $\mathsf s\colon\F^d\to\Sigma$ and $\mathsf g\colon\F^d\to\Gamma$.
\item For $j=1,2$ a function $\mathsf{noise}_j(x;\xi,b)\in\F$ of a point $x$, a string $\xi\in\F^d$ and a bit $b$. For a table $m$ let $E_j(m;\xi)$ be the table $x\mapsto\mathsf{noise}_j(x;\xi,m(x))$. The \emph{noise} (or \emph{noise table}) $E_j(m)$ is the random table $E_j(m;\xi)$ with uniform coins $\xi$.
\item A public set $\bla$ whose seeds $\varkappa$ range over all strings of a fixed length.
\item A set $H\subseteq X$, a number $h\le p$, a set $\Omega$ as in Definition~\ref{pke-from-three-xors:block:def:cell}, and maps $\psi_0,\psi_{\pi,0},\psi_{\pi,1}\colon\Omega\to\Bl(H)$, $\pi\in[h]$, that vanish at $0$, the \emph{coin maps}. Put $\coin=\psi_0+\sum_\pi\psi_{\pi,0}\psi_{\pi,1}$.
\end{enumerate}
We require the following for $j=1,2$.
\begin{description}
\item[(Closure)] $1\in\Sigma\cap\Gamma\cap V$, $\Sigma\Sigma\subseteq\Gamma$, and $\Gamma$ and $V$ are closed under all maps $f\mapsto f^y$.
\item[(Cofactors)] $\Sigma\,\Gamma\,(V+\Gamma)\,D_j\subseteq\Pi_j$.
\item[(Inputs)] $\Bl(H)+\Bl(X\setminus H)\subseteq V$, and $\psi(\omega)\Bl(X\setminus H)\subseteq V$ for every coin map $\psi$ and $\omega\in\Omega$.
\item[(Range)] $\Gamma\,(V+\Gamma\Gamma)\subseteq U$, and $E_j(m;\xi)\in U$ for all $m\in\Sigma$ and $\xi$.
\item[(Bias)] At every point $x$, $\Ex\,(-1)^{E_j(\sigma)(x)}\ge2^{-p}$ for uniform $\sigma\in\Sigma$.
\item[(Density)] The public set $\bla$ has density $2^{-p}$.
\item[(Sizes)] $\dim U$, $2^{|H|}(|\omega|+1)$ and $2^{|X\setminus H|}$ are at most $d$; the maps $\mathsf s$, $\mathsf g$ and the coin maps have local size $s_0$, and each function $\mathsf{noise}_j(x;\cdot,\cdot)$ has size $s_0$; the size of $\bla$ plus $|\varkappa|$ is at most $Z_0$.
\end{description}
The system has \emph{compression exponent $\ell'$} if $s_0 d\,2^{\ell'}\le Z$. For random tables $Y,Y'$ we write $Y\blsim{s}{\eps}Y'$ if $Y\ind{s}{\eps}Y'$ on $\bla$. The system is \emph{$(S,\eps)$-secure} if the following hold for $j=1,2$.
\begin{description}
\item[(Absorption)] $E_j(m)\blsim{S}{\eps}E_j(m)+mf$ for all $m\in\Sigma+D_j$ and $f\in\Pi_j$.
\item[(Translation)] $E_j(\sigma+\alpha)\blsim{S}{\eps}E_j(\sigma)$ for all $\alpha\in D_j$, where $\sigma\in\Sigma$ is uniform.
\item[(Coins)] $\coin(\omega)\ind{S}{\eps}\Un(\Bl(H))$ for uniform $\omega$.
\end{description}
\end{definition}

In informal discussions we say that a random table $Y$ \emph{absorbs} a table $f$ if $Y$ and $Y+f$ are indistinguishable on the public set, and that the noise \emph{hides} a summand $\alpha$ of its argument if (Translation) holds for $\alpha$.

The shift argument gives (Absorption) and (Translation). The quadratic generator gives (Coins). Of the two cuts in the system, $H$ defines the rows and columns of the cell programs. The other cut, $C_1\sqcup C_2$, defines the rows $x^1$ and the columns $x^2$ of the hybrid argument. The two words have the latter meaning only in Sections~\ref{pke-from-three-xors:block:sec:walk} and~\ref{pke-from-three-xors:block:sec:hide}.

\subsection{The encoding}\label{pke-from-three-xors:block:sec:walk}

Fix a noise system. We now encode a computation with several steps.

The computations are straight-line programs of degree two. Fix an integer $r\ge1$ and quadratic forms $q_1,\dots,q_r$ over $\F$. An \emph{input} is a tuple $v=(v_1,\dots,v_r)$ of tables from $V$. Its \emph{solution} $t$ is defined by
\[
t_i=v_i+q_i(t_1,\dots,t_{i-1}),\qquad i=1,\dots,r,
\]
and its \emph{output} is $t_r$, which may or may not be thin. Encoding $v$ is a matter of guessing the solution and checking the guess. Draw \emph{guesses} $\mu_i$ and \emph{multipliers} $\varphi_i$ uniformly from $\Gamma$. The table for these values is
\[
T(v;\mu,\varphi)=\mu_r+\sum_i\varphi_i\,e_i(v,\mu),\qquad\text{where}\quad e_i(v,\mu)=\mu_i+v_i+q_i(\mu).
\]
It can be thin because it never multiplies two inputs. The \emph{encoding} of $v$ is
\[
\widetilde T(v)=T(v;\mu,\varphi)+E_1(\sigma_1)+E_2(\sigma_2).
\]
 (The table $T(v;\mu,\varphi)$ is not the compressed encoding $T$ of Definition~\ref{pke-from-three-xors:block:def:text}.) The guesses $\mu\in\Gamma^r$, the multipliers $\varphi\in\Gamma^r$, the tables $\sigma_1,\sigma_2\in\Sigma$ and the coins of the two noise tables are uniform and independent. The quadratic form of a step is a sum of products of two variables; squares are allowed, and on tables they act as linear summands because $f^2=f$.

\begin{lemma}\label{lem:bias}\label{pke-from-three-xors:block:lem:bias}
The encoding lies in $U$, and $\Pr[\widetilde T(v)(x)=t_r(x)]\ge\frac12+2^{-r-2p-1}$ at every point $x$.
\end{lemma}
\begin{proof}
The space $\Gamma$ contains the constants by (Closure), so (Range) gives the first claim, and the $2r$ bits $\mu_i(x),\varphi_i(x)$ are uniform and independent. With probability $2^{-r}$ we have $\mu(x)=t(x)$, and then $T(x)=t_r(x)$. Otherwise the first wrong guess has $e_i(x)=1$, and $\varphi_i(x)$ makes $T(x)$ uniform. The three summands of $\widetilde T(v)$ are independent, so their biases multiply.
\end{proof}

\subsection{The encoding hides its input}\label{pke-from-three-xors:block:sec:hide}

\begin{theorem}\label{thm:hide}\label{pke-from-three-xors:block:thm:walk}
Let the noise system be $(S,\eps)$-secure, and let $v,v'$ be inputs with the same output. Then circuits of size $S-Z$ have advantage at most $7Z\eps$ in distinguishing $\widetilde T(v)$ from $\widetilde T(v')$ on the public set.
\end{theorem}

In symbols, $\widetilde T(v)\blsim{S'}{7Z\eps}\widetilde T(v')$ if $S'+Z\le S$.

The switch from $v$ to $v'$ is made at one point $y$ at a time. Let $\chi_j=[x^j=y^j]\in D_j$ be the indicators of the row and the column through this point. By (Translation), we may give the two noises the arguments $m_j=\sigma_j+\chi_j$. Once they have these arguments, (Absorption) allows us to compute modulo $m_1$ and $m_2$, as if $\sigma_j$ were $\chi_j$. The table $\sigma_1\sigma_2\in\Gamma$ thus behaves like the indicator $\chi_1\chi_2$ of $y$, and we use it to change the guesses and multipliers there.

This plan is complicated by one restriction: a multiple $m_1f$ is absorbed only if $f\in\Pi_1$. Since $\chi_2$ might not lie in $\Pi_1$, we can get from $\sigma_1\sigma_2$ as far as $\sigma_1\chi_2$, but not all the way to $\chi_1\chi_2$. We therefore leave $\sigma_1$ in place until we have finished the row. By then the indicators of the columns have added up to $1$, and $\sigma_1$ can be exchanged for $\chi_1$, as shown in Figure~\ref{fig:sweep}.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\foreach \ox in {1,6.5,12} \fill[black!35] (\ox,0) rectangle ({\ox+2.88},-0.72);
\fill[black!14] (6.5,-0.72) rectangle (7.94,-1.08);
\fill[black!14] (12,-0.72) rectangle (14.88,-1.08);
\foreach \ox in {1,6.5,12} {
  \foreach \k in {0,...,8} \draw[black!60,thin] ({\ox+0.36*\k},0) -- ({\ox+0.36*\k},-1.8);
  \foreach \k in {0,...,5} \draw[black!60,thin] (\ox,{-0.36*\k}) -- ({\ox+2.88},{-0.36*\k});
}
\draw[very thick] (7.94,-0.72) rectangle (8.3,-1.08);
\node[note,anchor=east] at (0.95,-0.3) {$A_1$};
\node[note,anchor=east] at (0.95,-0.92) {$y^1$};
\node[note] at (7.15,0.26) {$A_2$};
\node[note] at (8.15,0.28) {$y^2$};
\draw[arr] (4.3,-0.9) -- (6.1,-0.9);
\draw[arr] (9.8,-0.9) -- (11.6,-0.9);
\node[note] at (2.44,-2.2) {$g=[A_1]$};
\node[note] at (7.94,-2.2) {$g=[A_1]+\sigma_1[A_2]$};
\node[note] at (13.44,-2.2) {$g=[A_1]+\sigma_1$};
\end{tikzpicture}
\caption{The hybrids use the input $v'$ where $g=1$ (shaded) and $v$ elsewhere. The thin table $\sigma_1$ is drawn as the indicator of the current row $y^1$ (light), which it equals modulo $m_1$.}\label{fig:sweep}
\end{figure}

Let $t,t'$ be the solutions of $v,v'$, let $\bar v=v+v'$, and write $T_g(\mu,\varphi)=T(v+g\bar v;\mu,\varphi)$ for any table $g$. Since $T$ is affine in the input,
\begin{equation}\label{eq:hide-linear}
T_{g+g'}=T_g+g'\textstyle\sum_i\varphi_i\bar v_i,\qquad\text{where}\quad\sum_i\varphi_i\bar v_i\in\Gamma V .
\end{equation}

In the following lemma, the set on which the input has been switched is enlarged by one point.

\begin{lemma}\label{lem:point}\label{pke-from-three-xors:block:lem:point}
Fix a point $y$ and $\sigma_1,\sigma_2\in\Sigma$, and let $m_j=\sigma_j+\chi_j$. Let $g_j\in D_j$ vanish where $x^j=y^j$, and put $g=g_1+\sigma_1g_2$ and $g'=g+\sigma_1\chi_2$. There are permutations $\Phi,\Phi'$ of $\Gamma^r\times\Gamma^r$ such that $T_g(\Phi(\mu,\varphi))+T_{g'}(\Phi'(\mu,\varphi))\in m_1\Pi_1+m_2\Pi_2$ for all $\mu,\varphi$.
\end{lemma}
\begin{proof}
Write $\equiv$ for congruence modulo $m_1\Pi_1+m_2\Pi_2$, and let $\theta=\sigma_1\sigma_2\in\Gamma$. All coefficients of $m_j$ below lie in $\Pi_j$ by (Closure) and (Cofactors). If a table $f$ vanishes where $x^j=y^j$, then $\chi_jf=0$, and so $\sigma_jf=m_jf$.

\step{Step 1: $\theta G\equiv G(y)\,\theta$ for all $G\in\Gamma(V+\Gamma)$.} Let $G^y(x)=G(y^1,x^2)$. This table also lies in $\Gamma(V+\Gamma)$, by (Closure) and because $f\mapsto f^y$ is a ring homomorphism. The table $G+G^y$ vanishes on the row of $y$, and $G^y+G(y)\in D_2$ vanishes on its column. Hence
\[
\theta\,\bigl(G+G(y)\bigr)=m_1\cdot\sigma_2\,(G+G^y)\;+\;m_2\cdot\sigma_1\bigl(G^y+G(y)\bigr)\equiv0 .
\]

\step{Step 2: $T_{g'}\equiv T_{g+\theta}$.} This follows from $\sigma_1\chi_2=\theta+m_2\sigma_1$ and~\eqref{eq:hide-linear}.

\step{Step 3: shift the guesses.} Let $\delta=t(y)+t'(y)\in\F^r$. The outputs agree, so $\delta_r=0$. Comparing both sides at the points with $\theta=0$ and at those with $\theta=1$ gives
\[
T_{g+\theta}(\mu+\theta\delta,\varphi)+T_g(\mu,\varphi)=\theta\sum_i\varphi_ib_i,\qquad b_i=\delta_i+\bar v_i+q_i(\mu+\delta)+q_i(\mu).
\]
As $q_i$ is quadratic, $b_i$ is affine in $\mu$ and lies in $V+\Gamma$. By Step~1 the right side is congruent to $\beta\theta$, for the single bit $\beta=\sum_i\varphi_i(y)b_i(y)$.

\step{Step 4: shift one multiplier.} If the first $i-1$ guesses agree with $t$ at $y$, then
\[
b_i(y)=\delta_i+\bar v_i(y)+q_i(t')(y)+q_i(t)(y)=0\qquad\text{and}\qquad e_i(v,\mu)(y)=\mu_i(y)+t_i(y).
\]
So if $\mu(y)=t(y)$, then $\beta=0$, and we put $\tilde\varphi=\varphi$. Otherwise let $k$ be the index of the first wrong guess at $y$, so that $b_k(y)=0$ and $e_k(v,\mu)(y)=1$. Obtain $\tilde\varphi$ from $\varphi$ by adding $\beta\theta$ to $\varphi_k$. Then
\[
T_g(\mu,\tilde\varphi)+T_g(\mu,\varphi)=\beta\theta\,e_k(v,\mu)+\beta\theta g\,\bar v_k\equiv\beta\theta ,
\]
by Step~1 for the first summand and by $\theta g=m_1\sigma_2g_1+m_2\sigma_1g_2$ for the second. Since $b_k(y)=0$, the bit $\beta$ does not depend on $\varphi_k$. So $\varphi\mapsto\tilde\varphi$ is an involution for each $\mu$.

\smallskip
Together, $T_{g'}(\mu+\theta\delta,\varphi)\equiv T_g(\mu,\varphi)+\beta\theta\equiv T_g(\mu,\tilde\varphi)$. Take $\Phi(\mu,\varphi)=(\mu,\tilde\varphi)$ and $\Phi'(\mu,\varphi)=(\mu+\theta\delta,\varphi)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hide}]
For a table $g$, which may depend on $\sigma_1$, and for $\alpha_j\in D_j$, let
\[
H(g;\alpha_1,\alpha_2)=T_g(\mu,\varphi)+E_1(\sigma_1+\alpha_1)+E_2(\sigma_2+\alpha_2).
\]
Then $H(0;0,0)=\widetilde T(v)$ and $H(1;0,0)=\widetilde T(v')$. Write $\simeq_\eta$ if the advantage on the public set is at most $\eta$. In each step we fix two of the three summands, and adding them costs $Z$ gates (Lemma~\ref{pke-from-three-xors:prelim:lem:seeded}(a),(c)). (Translation) applies to $E_j$ whenever $g$ does not depend on $\sigma_j$. Let $A_1\not\ni y^1$ be a set of rows and $A_2\not\ni y^2$ a set of columns, with indicators $[A_j]\in D_j$.

\step{One point.} For $g=[A_1]+\sigma_1[A_2]$ and $g'=g+\sigma_1\chi_2$ we have
\[
H(g;\chi_1,0)\simeq_\eps H(g;\chi_1,\chi_2)\simeq_{2\eps}H(g';\chi_1,\chi_2)\simeq_\eps H(g';\chi_1,0).
\]
The outer steps are (Translation) for $E_2$. In the middle step, fix $\sigma_1,\sigma_2$ and apply $\Phi$ on the left and $\Phi'$ on the right (Lemma~\ref{pke-from-three-xors:block:lem:point}), which changes neither distribution. For fixed $\mu,\varphi$ the two sides now differ by $m_1f_1+m_2f_2$ with $f_j\in\Pi_j$, and (Absorption) applies twice.

\step{One row.} Let $Z_2$ be the number of columns. Adding all of them to $A_2$ in turn gives the second step of
\[
H([A_1];0,0)\simeq_\eps H([A_1];\chi_1,0)\simeq_{4Z_2\eps}H([A_1]+\sigma_1;\chi_1,0)\simeq_{2\eps}H([A_1]+\chi_1;0,0).
\]
The first step is (Translation) for $E_1$. The last is (Absorption), by $\sigma_1=\chi_1+m_1$ and~\eqref{eq:hide-linear}, followed by (Translation). There are $Z/Z_2$ rows, and each costs $(4Z_2+3)\eps\le7Z_2\eps$.
\end{proof}

\subsection{From a noise system to a compression scheme}\label{pke-from-three-xors:block:sec:short}

Let us decide which entries of an encoding to publish. Because the encoding lies in $U$, its values at somewhat more than $\dim U$ random points determine nearly all of its other values. However, we are allowed to reveal only values on the public set, and selecting points of that set would require a large circuit. For this reason we fix one list of points beforehand and blank out those excluded by the seed. By the following lemma, we can compensate for this with a slightly longer list.

\begin{lemma}\label{pke-from-three-xors:block:lem:span}
Let $\varkappa$ be a random variable, $\mathcal X$ a finite nonempty set, $f_\varkappa\colon\mathcal X\to\F^d$, $\Delta,J\ge1$ and $M=2J\Delta d$. For all but a fraction $2^{-J}$ of the lists $\mathbf x=(x_1,\dots,x_M)\in\mathcal X^M$, the probability over $\varkappa$ and a uniform $x\in\mathcal X$ that $f_\varkappa(x)$ is not in the span of $f_\varkappa(x_1),\dots,f_\varkappa(x_M)$ is at most $1/\Delta$.
\end{lemma}
\begin{proof}
Let $M'=2\Delta d$, let $x_1,\dots,x_{M'+1}\in\mathcal X$ be uniform, and let $\varrho_k$ be the probability that $f_\varkappa(x_k)$ is not in the span of $f_\varkappa(x_1),\dots,f_\varkappa(x_{k-1})$. At most $d$ of these events occur, so $\sum_k\varrho_k\le d$. Omitting $x_1$ from the span shows $\varrho_{k+1}\le\varrho_k$. Hence $\varrho_{M'+1}\le d/(M'+1)\le1/(2\Delta)$. By Markov's inequality at least half of the lists of length $M'$ have the property in the statement, and a list that contains such a list has it too. Split $\mathbf x$ into $J$ lists of length $M'$.
\end{proof}

After writing the table of a cell program as the output of a straight-line program, the scheme publishes the listed entries of $2^{O(p)}$ independent encodings, enough for a majority. The combined cost of the bias and the public set is a factor $2^{33(p+1)}$. The compression exponent must overcome this factor.

\begin{theorem}[Compression scheme from a noise system]\label{pke-from-three-xors:block:thm:texts}
Let a noise system on $X$ with parameters $(p,d,s_0,Z_0)$ and numbers $J,J'\ge1$ be given. Put
\[
\Delta=2^{p+1},\qquad M=2J\Delta d,\qquad Z_1=JJ'\,2^{33(p+1)}\,s_0 d,\qquad Z_2=(Z_0+Z+Z_1)^6 .
\]
For each list $\mathbf x$ of $M$ points there is a compression scheme on the rows $W=\F^H$ and the columns $I=\F^{X\setminus H}$ with sizes $(Z_0+M,Z_1,Z_2)$. Its seeds, its set $\Omega$ and its map $\coin$ are those of the noise system, the lengths of its strings do not depend on $\mathbf x$, and the following hold.
\begin{enumerate}[label=(\alph*)]
\item For all but a fraction $2^{-J}$ of the lists $\mathbf x$ the compression scheme is $(\Delta,2^{-J'})$-correct.
\item If the noise system is $(S,\eps)$-secure and $S'+Z\le S$, then the compression scheme is $(S',Z_1Z\eps)$-secure, for every list $\mathbf x$.
\item Circuits of the stated sizes for $\aux,\make,\good,\rd$ are written in time polynomial in $Z_2$ from the numbers, $H$, $\mathbf x$, a basis of $U$, and circuits as in \textup{(Sizes)}.
\end{enumerate}
If the noise system has compression exponent $\ell'$, then $Z_1\le JJ'\,2^{n-\ell'+33(p+1)}$.
\end{theorem}
\begin{proof}
Identify a point $x$ with the pair $(w,i)=(x|_H,x|_{X\setminus H})\in W\times I$. Tables in $\Bl(H)$ are functions of $i$, and tables in $\Bl(X\setminus H)$ are functions of $w$. So the values of $\coin$ are viewed as elements of $\F^I$, and $\coin(0)=0$.

\emph{The straight-line program.} Let $P=(\omega_\varsigma,d_\varsigma,e_\varsigma,\delta,\tau)$ be a cell program. For a coin map $\psi$ let $\psi^\varsigma$ be the table $(w,i)\mapsto\psi(\omega_\varsigma(w))(i)$. It equals $\sum_{w'\in W}[w=w']\,\psi(\omega_\varsigma(w'))$, so it lies in $V$ by (Inputs), and so do $d_\varsigma,e_\varsigma,\delta,\tau$. Consider the following straight-line program with $r=10h+10$ steps, and the input $v(P)$. The indices $\nu$ are only names, and $z_\nu$ is the variable for the step $\nu$. The steps are taken in the order in which they are listed, so that each form contains only earlier variables and $o$ is the last step.
\begin{center}
\begin{tabular}{lll}\toprule
index $\nu$&input $v_\nu$&form $q_\nu$\\\midrule
$(\varsigma,\pi,a)\in[5]\times[h]\times\F$&$\psi^\varsigma_{\pi,a}$&$0$\\
$8$, $9$&$\delta$, $\tau$&$0$\\
$\varsigma\in[5]$&$\psi^\varsigma_0+d_\varsigma+e_\varsigma$&$\sum_\pi z_{\varsigma,\pi,0}\,z_{\varsigma,\pi,1}$\\
$6$&$0$&$z_1z_2$\\
$7$&$0$&$z_6z_3+z_4^2+z_5^2$\\
$o$&$0$&$z_8z_9+z_7^2+z_8z_7$\\\bottomrule
\end{tabular}
\end{center}
The forms do not depend on $P$. The solution has $t_7=\gamma(t_1,\dots,t_5)$ and $t_o=\delta\tau+(1+\delta)t_7=\tab(P)$.

\emph{The maps.} Let $\eta=2^{-12p-11}$, and let $K$ be the least number of the form $2^b-1$ with $K\ge J'/\eta^2$; then $K<2J'/\eta^2$. Let $u_1,\dots,u_d$ be a basis of $U$ followed by zeros, $\mathbf u(x)=(u_1(x),\dots,u_d(x))$ and $f_\varkappa(x)=\bla(\varkappa)(x)\,\mathbf u(x)$.
\begin{itemize}
\item Put $\aux(\varkappa)=(\bla(\varkappa)(x_k))_{k\in[M]}$.
\item The map $\make(\alpha,P;\rho)$ outputs the bits $T_{\iota,k}=\alpha_k\widetilde T_\iota(x_k)$, $\iota\in[K]$, $k\in[M]$, where $\widetilde T_1,\dots,\widetilde T_K$ are encodings of $v(P)$ whose tables $\mu_\nu,\varphi_\nu,\sigma_1,\sigma_2$ are the images under $\mathsf g$ and $\mathsf s$ of disjoint parts of $\rho$, and whose noise tables use further parts of $\rho$ as coins. By Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(a) they are independent and have the distribution of $\widetilde T(v(P))$.
\item Let $c=\mathbf u(x)\,\mathsf M((f_\varkappa(x_k))_k)\in\F^M$ with the map $\mathsf M$ of Lemma~\ref{pke-from-three-xors:prelim:lem:solve}; it satisfies $\mathbf u(x)=\sum_kc_kf_\varkappa(x_k)$ whenever $\mathbf u(x)$ lies in the span of the $f_\varkappa(x_k)$. Let $\good(\varkappa,x)=1$ if and only if this equation holds, and let $\rd(\varkappa,T,x)$ be the majority of the bits $\sum_kc_kT_{\iota,k}$, $\iota\in[K]$.
\end{itemize}

(a) Let $\mathbf x$ have the property of Lemma~\ref{pke-from-three-xors:block:lem:span}. If $\bla(\varkappa)(x)=1$ and $f_\varkappa(x)$ lies in the span of the $f_\varkappa(x_k)$, then $\good(\varkappa,x)=1$. By (Density) this has probability at least $2/\Delta-1/\Delta$.

Let $\good(\varkappa,x)=1$. Then $u(x)=\sum_kc_k\,\bla(\varkappa)(x_k)\,u(x_k)$ holds for $u=u_1,\dots,u_d$, hence for all $u\in U$, among them the $\widetilde T_\iota$. So $\rd$ takes the majority of the bits $\widetilde T_\iota(x)$. As $r+2p+1\le12p+11$, Lemmas~\ref{pke-from-three-xors:block:lem:bias} and~\ref{pke-from-three-xors:prelim:lem:tail}(c) bound the error by $(1-\eta^2)^K\le\exp(-J')\le2^{-J'}$.

(b) The restriction to the row $0$ is a projection that maps $\Un(\Bl(H))$ to $\Un(\F^I)$, so (Coins) gives~\eqref{pke-from-three-xors:block:eq:coin}. If $\tab(P)=\tab(P')$, apply Theorem~\ref{pke-from-three-xors:block:thm:walk} to $v(P),v(P')$ and replace the $K$ encodings one by one (Lemma~\ref{pke-from-three-xors:prelim:lem:seeded}(d)). The pair of seed and compressed encoding is a projection of $(\varkappa,(\bla(\varkappa)\widetilde T_\iota)_\iota)$. The advantage is $7KZ\eps$, and $7K\le Z_1$.

\emph{Sizes.} The string $\aux(\varkappa)$ is a projection of $\bla(\varkappa)$ and has $M$ bits. Fix a point $x_k=(w,i)$. The bit $T_{\iota,k}$ is computed from $(\alpha,P,\rho)$ as follows:
\begin{itemize}[nosep]
\item $2r+2$ sampled values, of size $s_0$ each;
\item $r$ inputs, of size $s_0+2$ each, since $\omega_\varsigma(w)$ is a fixed part of $P$;
\item the value of the first summand $\mu_o+\sum_\nu\varphi_\nu(\mu_\nu+v_\nu+q_\nu(\mu))$ of the encoding, of size $6r$, since the forms have at most $r$ monomials in total;
\item the values of the two noise tables, two sums and one product, of size $2s_0+3$.
\end{itemize}
The total is at most $12rs_0$, as $r\ge10$. Moreover, $|\rho|=K(2r+4)d$, $|T|=KM$, $|P|\le12d$ by (Sizes), and $d\le M$. So the size of $\make$ plus $|P|+|\rho|+|T|$ is at most $(14r+17)Ks_0 M\le16Krs_0 M$, and
\[
16Krs_0 M\le2^4\cdot J'2^{24p+23}\cdot2^{p+4}\cdot s_0\cdot J2^{p+2}d\le Z_1 .
\]
For $\good$ and $\rd$ compute $\bla(\varkappa)$ (size $Z_0$), of which the $f_\varkappa(x_k)$ are projections; the vector $\mathbf u(x)$ (size $3dZ$); the vector $c$ (size $(M+d+1)^5+2dM$); and the comparison (size $2dM+2d$) or the sums and the majority (size $2KM+2^b(b+2)^2$). Each of these five numbers is at most $2(Z_0+Z+Z_1)^5$, and $Z_1\ge10$. All circuits are explicit, which proves~(c).
\end{proof}

\subsection{The noise}\label{pke-from-three-xors:block:sec:chart}\label{pke-from-three-xors:ov:blocks}

If compression is not required, it is easy to find noise that absorbs and translates.

\begin{remark}\label{pke-from-three-xors:block:rem:naive}
The noise $E_j(m)=mf$, with $f$ uniform on $\Pi_j$ and $D_j\subseteq\Sigma$ for both $j$, is of no use, since it forces $U\supseteq\Gamma\supseteq D_1D_2=\Tab$ and therefore $d\ge Z$. On the public set $\{x:x|_T=\varkappa\}$ with $T\subseteq X$ and $\varkappa\in\F^T$, the noise $mf$ with $f$ uniform on $\Sigma=\Bl(T)$ satisfies (Absorption) and (Translation) with $\eps=0$. Unfortunately, this example has $p\ge|T|$ and $d\ge2^{n-|T|}$, so its compression exponent is at most $p$. The hard part is hiding a summand from $D_j$ using a mask from a space $\Sigma$ whose low powers have small dimension, on a public set of density $2^{-p}$ with $p$ much smaller than the compression exponent.
\end{remark}

Our noise hides the summand $\alpha\in D_j$ computationally. The steps below show how one arrives at this noise, though the proofs use only the definition that follows them. Fix $j$ and let $m_*$ denote the argument. We start from the product $m_*f_*$ with $f_*$ uniform on $\Pi_j$. This product has (Absorption).
\begin{enumerate}
\item \emph{Hide $\alpha$.} Add products of pairs of tables $z'=t'+f_*p'$, where $t'$ and $p'$ are fresh thin tables. Since $f_*^2=f_*$, the cofactor of $f_*$ is now $m_*$ plus a sum of products. This expression has the shape of a quadratic generator, except that these products are thin. We can hope that it looks uniform on a thin space large enough to contain $\alpha$.
\item \emph{Restore absorption.} As $f_*$ now occurs in many summands and cannot be shifted freely, we draw it from another thin space rather than from $\Pi_j$. We recover (Absorption) by repeating the previous step with the roles exchanged, adding products of pairs of tables $z=t+m_*p$. The cofactor of $m_*$ becomes $f_*$ plus a sum of products.
\item \emph{Hide the new effect of $\alpha$.} When $\alpha$ is added to $m_*$, the table $z$ now changes by $\alpha p$. To hide this change, give $z$ itself the shape of a quadratic generator by adding two products $m_hq$ of new thin tables. Each new $m_h$ gets a partner $f_h$ and is treated like $m_*$. In the same way, add two products $f_hq'$ to the factors $z'$.
\end{enumerate}
The process ends with a constant number of pairs $(m_g,f_g)$. The result is symmetric, in the sense that exchanging the tables $m$ with the tables $f$ exchanges the unprimed and primed products. Accordingly, we describe it by two lists of spaces of the same kind, one for each sort of product. In the definition, $\mathsf S'$ will be $\Sigma$ and $\mathsf P$ will be $\Pi_j$.

\begin{definition}[Noise specification]\label{pke-from-three-xors:block:def:chart}
Let $\mathcal G$ be a finite set, whose elements are called \emph{frames}, and $g_*\in\mathcal G$. A \emph{noise specification} $\blA$ over $(\mathcal G,g_*)$ consists of
\begin{itemize}[nosep]
\item a finite set of indices $\blp$, called \emph{noise products};
\item for each \emph{noise factor} $l=(\blp,a)$, $a\in\{0,1\}$, a frame $g(l)$, two \emph{helper frames} $h(l,e)$, $e\in\{0,1\}$, and spaces $\mathsf L(l),\mathsf C(l),\mathsf B(l),\mathsf Q(l,e)$;
\item spaces $\mathsf H(g)$, $g\in\mathcal G$, and two spaces $\mathsf S,\mathsf P$.
\end{itemize}
Put $\mathsf R(l)=\mathsf B(l)+\mathsf C(l)$. The specification is \emph{pointed} if $1\in\mathsf S$, $1\in\mathsf B(l)$ and $h(l,e)\ne g_*$ for all $l,e$, and $\mathsf H(g_*)=0$.

Let $\blA,\blB$ be specifications over the same $(\mathcal G,g_*)$, where the data of $\blB$ are marked with a prime, and put $\mathsf M(g)=\mathsf S'+\mathsf H(g)$ and $\mathsf M'(g)=\mathsf S+\mathsf H'(g)$. For a space $U$, the specification $\blA$ is \emph{thin in $U$ relative to $\blB$} if for all $\blp,g,l,e$
\[
\mathsf R(\blp,0)\mathsf R(\blp,1)\subseteq U,\qquad\mathsf M(g)\,\mathsf S\subseteq U,\qquad\mathsf M(g(l))\,\mathsf L(l)\subseteq\mathsf C(l),\qquad\mathsf M(h(l,e))\,\mathsf Q(l,e)\subseteq\mathsf R(l).
\]
The pair is \emph{separated} if for every frame $g$ one of the spaces $\mathsf H(g)$, $\mathsf H'(g)$ is zero.

Let $m_*$ be a table. Put $m_{g_*}=m_*$, and sample independent uniform tables
\[
\begin{array}{lllll}
\text{\emph{given tables}:}&m_g\in\mathsf M(g)\ (g\ne g_*),&t_l\in\mathsf B(l),&q_{l,e}\in\mathsf Q(l,e),&p'_{l'}\in\mathsf L'(l'),\\[2pt]
\text{\emph{hidden tables}:}&f_g\in\mathsf M'(g),&t'_{l'}\in\mathsf B'(l'),&q'_{l',e}\in\mathsf Q'(l',e),&p_l\in\mathsf L(l),
\end{array}
\]
for all noise factors $l$ of $\blA$ and $l'$ of $\blB$. The family of the given tables is denoted by $\varpi$. Let
\begin{gather*}
z_l=t_l+\sum_em_{h(l,e)}q_{l,e}+m_{g(l)}p_l,\qquad z'_{l'}=t'_{l'}+\sum_ef_{h'(l',e)}q'_{l',e}+f_{g'(l')}p'_{l'},\\
z_*=\sum_gm_gf_g+\sum_\blp z_{(\blp,0)}z_{(\blp,1)}.
\end{gather*}
The \emph{noise vector} of $(\blA,\blB)$ is $\mathsf N(m_*)=(z_*,(z'_{l'})_{l'})$, the \emph{space of shifts} is $\mathsf M^*(m_*)=m_*\mathsf P\times\prod_{l'}\mathsf C'(l')$, and the \emph{noise} is
\begin{equation}\label{pke-from-three-xors:block:eq:block}
\mathsf E(m_*)=\sum_gm_gf_g+\sum_\blp z_{(\blp,0)}z_{(\blp,1)}+\sum_{\blp'}z'_{(\blp',0)}z'_{(\blp',1)} .
\end{equation}
\end{definition}

Thus $\mathsf B(l)$ contains the mask $t_l$ of a noise factor, $\mathsf L(l)$ contains its \emph{main cofactor} $p_l$ (the cofactor of the table of its frame), and $\mathsf Q(l,e)$ contains the cofactors of the tables of its helper frames. The space $\mathsf C(l)$ contains the shifts that $z_l$ absorbs, and $\mathsf P$ contains the cofactors of the multiples of $m_*$ that the noise absorbs. A table $m_g$ has one summand from the space $\mathsf S'$ of the other specification and one from $\mathsf H(g)$, a space that will be zero unless $g$ is a helper frame of $\blA$. 
 A table such as $z_l$, which is obtained from another table by adding a random table $t_l$ (its \emph{mask}), is called a \emph{masked table}.

This noise is thin, and each of its products halves the bias.

\begin{lemma}\label{pke-from-three-xors:block:lem:range}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let each of $\blA,\blB$ be thin in $U$ relative to the other, and let the pair be separated. If $m_*\in\mathsf S'$, then all values of $\mathsf E(m_*)$ lie in $U$.
\item Let $\blA,\blB$ be pointed, and let $h_0$ be the number of frames plus the numbers of noise products of $\blA$ and of $\blB$. For uniform $\sigma\in\mathsf S'$ we have $\Ex(-1)^{\mathsf E(\sigma)(x)}=2^{-h_0}$ at every point $x$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We have $m_g\in\mathsf M(g)$ for all $g$, so $z_l\in\mathsf R(l)$ and $z'_{l'}\in\mathsf R'(l')$ by the last two of the four inclusions in Definition~\ref{pke-from-three-xors:block:def:chart}, and the products of the two factors of each noise product lie in $U$. If $\mathsf H'(g)=0$, then $m_gf_g\in\mathsf M(g)\mathsf S\subseteq U$, and if $\mathsf H(g)=0$, then $f_gm_g\in\mathsf M'(g)\mathsf S'\subseteq U$.

(b) The spaces of the tables $t_l,t'_{l'},m_g,f_g$ contain $1$, so the values of these tables at $x$ are independent uniform bits (with $m_{g_*}=\sigma$). Given all tables other than the $t_l,t'_{l'}$, the bits $z_l(x),z'_{l'}(x)$ are independent and uniform. So the bits $m_g(x),f_g(x),z_l(x),z'_{l'}(x)$ are independent and uniform, and each of the $h_0$ products in~\eqref{pke-from-three-xors:block:eq:block} contributes a factor $\frac12$.
\end{proof}

\subsection{Invariance under shifts}\label{pke-from-three-xors:block:sec:shift}

(Absorption) and (Translation) both state that a certain change cannot be detected. The two are captured by one property of the noise vector, in which the primed factors have not yet been multiplied. The property is that this vector hides a multiple of $m_*$ in its first component and a shift of every primed factor, even from someone who knows the given tables.

\begin{definition}[Invariance under shifts]\label{pke-from-three-xors:block:def:shift}
Let $\mathsf V=(\mathsf V_i)_{i\in\mathcal L}$ be a finite family of spaces, let $\varkappa=(\varkappa_i)_i$ consist of independent uniform tables $\varkappa_i\in\mathsf V_i$, the \emph{aggregates}, and let $\bla=\prod_i(1+\varkappa_i)$ be the indicator of their common zeros; this is the public set of Lemma~\ref{pke-from-three-xors:prelim:lem:seeded}(f). The pair $(\blA,\blB)$ is \emph{$(s,\eps)$-invariant under shifts on $\mathsf V$} if for every table $m_*$ and uniform $\zeta\in\mathsf M^*(m_*)$
\[
(\varkappa,\ \varpi,\ \bla\,\mathsf N(m_*))\ \ind{s}{\eps}\ (\varkappa,\ \varpi,\ \bla\,(\mathsf N(m_*)+\zeta)),
\]
where $\bla$ multiplies each component.
\end{definition}

Since adding $m_*f$ to the noise is such a shift, we obtain (Absorption). Similarly, (Translation) follows because adding $\alpha$ to $m_*$ is a shift for the exchanged pair $(\blB,\blA)$. Although neither shift is uniform, both can be read off from the given tables, and a vector that hides a uniform shift hides every shift of that kind.

\begin{proposition}\label{pke-from-three-xors:block:prop:use}
Let $N$ bound $|\mathcal L|$ and the numbers of noise products of $\blA$ and of $\blB$, and let $s'+(8N+2)Z\le s$.
\begin{enumerate}[label=(\alph*)]
\item If $(\blA,\blB)$ is $(s,\eps)$-invariant under shifts on $\mathsf V$, then $\mathsf E(m_*)\ind{s'}{2\eps}\mathsf E(m_*)+m_*f$ on $\bla$, for all tables $m_*$ and all $f\in\mathsf P$.
\item Let $\blA$ be pointed, $\alpha\in\mathsf P'$, and $\alpha\mathsf L(l)\subseteq\mathsf C(l)$ for all noise factors $l$ of $\blA$ with $g(l)=g_*$. If $(\blB,\blA)$ is $(s,\eps)$-invariant under shifts on $\mathsf V$, then $\mathsf E(\sigma+\alpha)\ind{s'}{2\eps}\mathsf E(\sigma)$ on $\bla$, for uniform $\sigma\in\mathsf S'$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $\mathsf{fold}(y_*,(y_{l'})_{l'})=y_*+\sum_{\blp'}y_{(\blp',0)}y_{(\blp',1)}$. This map has size $2NZ$, it satisfies $\mathsf{fold}(\bla y)=\bla\,\mathsf{fold}(y)$ because $\bla^2=\bla$, and $\mathsf E(m_*)=\mathsf{fold}(\mathsf N(m_*))$.

\emph{Claim.} Let $(\blA,\blB)$ be invariant, $\mathsf N=\mathsf N(m_*)$, and let $\zeta^\circ$ be a projection with $\zeta^\circ(\varpi)\in\mathsf M^*(m_*)$ for all values of $\varpi$. Then $\mathsf{fold}(\mathsf N)\ind{s'}{2\eps}\mathsf{fold}(\mathsf N+\zeta^\circ(\varpi))$ on $\bla$.

Indeed, the map $(\varkappa,\varpi,y)\mapsto(\varkappa,\varpi,y+\bla\zeta^\circ(\varpi))$ has size $NZ+2(2N+1)Z$. It sends the left side of Definition~\ref{pke-from-three-xors:block:def:shift} to $(\varkappa,\varpi,\bla(\mathsf N+\zeta^\circ))$. It preserves the distribution of the right side, because $\zeta+\zeta^\circ$ is uniform on $\mathsf M^*(m_*)$ for fixed values of all other tables. So both $(\varkappa,\varpi,\bla\mathsf N)$ and $(\varkappa,\varpi,\bla(\mathsf N+\zeta^\circ))$ are within $\eps$ of the right side for distinguishers of size $s'+3NZ$. Apply the map $(\varkappa,\varpi,y)\mapsto(\varkappa,\bla,\mathsf{fold}(y))$, which has size $3NZ$. This proves the claim.

(a) Take the constant map $\zeta^\circ=(m_*f,0)$.

(b) Formula~\eqref{pke-from-three-xors:block:eq:block} is symmetric in the two specifications. Let $m_*=\sigma$ and fix the value $f_*$ of $f_{g_*}$. As $\mathsf M(g_*)=\mathsf S'$, the tables $m_g$ ($g\in\mathcal G$), $t_l$, $q_{l,e}$, $p'_{l'}$ are distributed as the hidden tables of the pair $(\blB,\blA)$, and the tables $f_g$ ($g\ne g_*$), $t'_{l'}$, $q'_{l',e}$, $p_l$ as its given tables $\varpi'$. Its noise vector at $f_*$ is
\[
\mathsf N'=\Bigl(\sum_gf_gm_g+\sum_{\blp'}z'_{(\blp',0)}z'_{(\blp',1)},\ (z_l)_l\Bigr),
\]
and $\mathsf E(\sigma)=\mathsf{fold}'(\mathsf N')$, where $\mathsf{fold}'$ is formed with the noise products of $\blA$. Since $g_*$ is not a helper frame of $\blA$, replacing $\sigma$ by $\sigma+\alpha$ adds to $\mathsf N'$ the vector $\zeta^\circ$ with the components $f_*\alpha$ and $[g(l)=g_*]\,\alpha p_l$. As $f_*$ and $\alpha$ are fixed, this is a projection of $\varpi'$, with values in $f_*\mathsf P'\times\prod_l\mathsf C(l)$. Apply the claim to $(\blB,\blA)$ and average over $f_*$.
\end{proof}

\subsection{Samplers, coins and a pseudorandom generator}\label{pke-from-three-xors:block:sec:coins}

Our remaining tasks are to draw all these tables cheaply and to provide the coins of the cell programs.
An \emph{$(a,b)$-spanned} space of tables is a sum of at most $2^a$ spaces $\Bl(T)$ with $|T|\ge b$. 
The scheme's thin codes will be $(\ell,10\ell)$-spanned. For each fixed setting, $\ell/n=\omega^2/U$ as in Appendix~\ref{pke-from-three-xors:sec:uniform}.

\begin{lemma}[Sampling]\label{pke-from-three-xors:block:lem:sample}
Let $(T_\blc)_{\blc\in\mathcal F}$ be a family of subsets of $X$, let $\mathcal N$ be the set of the pairs $(\blc,y)$ with $\blc\in\mathcal F$ and $y\in\F^{X\setminus T_\blc}$, and for $\beta\in\F^{\mathcal N}$ let $Y_\blc(\beta)$ be the table whose value at $x$ is the bit of $\beta$ at $(\blc,x|_{X\setminus T_\blc})$. The map $\beta\mapsto(Y_\blc(\beta))_\blc$ is a projection and a linear bijection onto $\prod_\blc\Bl(T_\blc)$. If $|\mathcal F|\le2^a$ and $|T_\blc|\ge b$ for all $\blc$, then $|\mathcal N|\le2^{n+a-b}$. In particular, an $(a,b)$-spanned space is the image of a linear map of local size $2^a$ on at most $2^{n+a-b}$ bits.
\end{lemma}
\begin{proof}
A table in $\Bl(T)$ is a function of $x|_{X\setminus T}$. For the last claim take $\beta\mapsto\sum_\blc Y_\blc(\beta)$.
\end{proof}

A \emph{quadratic generator} with $h$ \emph{types} (Definition~\ref{pke-from-three-xors:quad:def:law}) consists of finitely many \emph{components} $\blc$, each with a window $w(\blc)$ and a \emph{role}, which is $0$ (written $\circ$ in that definition) or a pair $(\pi,a)\in[h]\times\{0,1\}$. It is \emph{secure at $(s,\eps)$} if
\[
Y_0+\sum_{\pi\in[h]}Y_{\pi,0}Y_{\pi,1}\ \ind s\eps\ \Un(\Tab),
\]
where $Y_\varrho$ is the sum of independent uniform tables in $\Bl(w(\blc))$ over the components of the role $\varrho$. The displayed condition expresses pseudorandomness of the quadratic generator.

We use such a generator twice. The coins of one row are obtained by restricting it to a subcube. In addition, some of its output bits form the ordinary pseudorandom generator needed in Section~\ref{pke-from-three-xors:sec:obf}.

\begin{lemma}[Coins and a pseudorandom generator]\label{pke-from-three-xors:block:lem:gen}
Let a quadratic generator with $h$ types and at most $2^a$ components be given.
\begin{enumerate}[label=(\alph*)]
\item Let $D\subseteq X$ and $|w(\blc)\setminus D|\ge b$ for all $\blc$. There are $N\le2^{n-|D|+a-b}$ and linear maps $\psi_\varrho\colon\F^N\to\sum_\blc\Bl(D\cup w(\blc))$ of local size $2^a$, one for each role $\varrho$, such that $\psi_0(\omega)+\sum_\pi\psi_{\pi,0}(\omega)\psi_{\pi,1}(\omega)\ind{s}{\eps}\Un(\Bl(D))$ for uniform $\omega$ whenever the quadratic generator is secure at $(s,\eps)$.
\item Let $n\ge1$ and $|w(\blc)|>a$ for all $\blc$. There are $N\le2^{n-1}$ and a map $G\colon\F^N\to\F^{N+1}$ of degree at most $2$ with ABPs of size $2h+2$ that is $(s,\eps)$-pseudorandom whenever the quadratic generator is secure at $(s,\eps)$.
\end{enumerate}
Circuits for the $\psi_\varrho$ and ABPs for $G$ are written from $D$, the roles and the windows in time polynomial in $Z+2^a+h$.
\end{lemma}
\begin{proof}
(a) Apply Lemma~\ref{pke-from-three-xors:block:lem:sample} to the sets $T_\blc=D\cup w(\blc)$, which have at least $|D|+b$ elements, and let $\psi_\varrho(\omega)$ be the sum of the $Y_\blc(\omega)$ over the components of the role $\varrho$. Apply the projection $f\mapsto f[D\leftarrow0]$ to both distributions in the security statement for the quadratic generator. By Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(b), it commutes with sums and products and sends the independent uniform component tables to independent uniform tables in the respective spaces $\Bl(T_\blc)$. These have the joint law of the $Y_\blc(\omega)$. The same projection sends a uniform table to $\Un(\Bl(D))$. Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(c) preserves both $s$ and $\eps$.

(b) Take $D=\emptyset$ and $b=a+1$ in (a), and let $G(\omega)$ consist of the values of the table in (a) at any $N+1\le Z$ different points (Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(f)). Each bit of each $\psi_\varrho$ is a linear function, so it has an ABP of size $1$; use Lemma~\ref{pke-from-three-xors:prelim:lem:abp}(a).
\end{proof}

\subsection{From noise specifications to a noise system}\label{pke-from-three-xors:block:sec:layout}

We are ready to list what the remainder of the proof must provide. Each of the two noises has a pair of specifications, and this pair must be invariant under shifts in both orders. Apart from this invariance and the security of the quadratic generator, all the conditions are inclusions of spaces and counts.

\begin{proposition}\label{pke-from-three-xors:block:prop:layout}
Let $\ell,p\ge1$ satisfy $16p\le2^\ell$. Let a partition $X=C_1\sqcup C_2$, a set $H\subseteq X$, spaces $\Sigma,\Gamma,V,U$, a quadratic generator, and for $j=1,2$ noise specifications $\blA_j,\blB_j$ over the same pair $(\mathcal G,g_*)$ and families of spaces $\mathsf V^+_j,\mathsf V^-_j$ be given. The data of $\blA_j$ are marked with the index $j$, and those of $\blB_j$ with the index $j$ and a prime. Assume the following for $j=1,2$.
\begin{description}
\item[\textup{(Spaces)}] \textup{(Closure)} holds, \textup{(Cofactors)} holds with $\Pi_j=\mathsf P_j$, $\Gamma(V+\Gamma\Gamma)\subseteq U$, and $\dim U\le2^{n-9\ell}$.
\item[\textup{(Thin pair)}] $\blA_j$ and $\blB_j$ are pointed, each is thin in $U$ relative to the other, and the pair is separated.
\item[\textup{(Shiftable)}] $\mathsf S'_j=\Sigma$, $D_j\subseteq\mathsf P'_j$, and $D_j\mathsf L_j(l)\subseteq\mathsf C_j(l)$ for all noise factors $l$ of $\blA_j$ with $g_j(l)=g_*$.
\item[\textup{(Spanned)}] $\Gamma$, $\Sigma$ and the spaces of all given and hidden tables of $(\blA_j,\blB_j)$ are $(\ell,10\ell)$-spanned.
\item[\textup{(Large windows)}] The quadratic generator has at most $2^\ell$ components. Each of the sets $H$, $X\setminus H$ and $w(\blc)\setminus H$ is a set $T$ with $|T|\ge10\ell$ and $\Bl(T)\subseteq V$.
\item[\textup{(Counts)}] The number $p$ bounds the number of frames plus the numbers of noise products of $\blA_j$ and of $\blB_j$; the total number of members of the four families $\mathsf V^\pm_1,\mathsf V^\pm_2$; and the number of types of the quadratic generator.
\end{description}
Then there is a noise system with the given $C_1,C_2,H,\Sigma,\Gamma,V,U$, with $\Pi_j=\mathsf P_j$ and with parameters $(p,2^{n-8\ell},2^{2\ell},Z^3)$, hence with compression exponent $6\ell$.

The noise system is $(s',2\eps)$-secure whenever $s'+(8p+2)Z\le s$, the quadratic generator is secure at $(s,\eps)$, and for $j=1,2$ the pair $(\blA_j,\blB_j)$ is $(s,\eps)$-invariant under shifts on $\mathsf V^+_j$ and the pair $(\blB_j,\blA_j)$ on $\mathsf V^-_j$.

The circuits in \textup{(Sizes)} are written in time polynomial in $Z$ from $\ell$, $H$, $(\mathcal G,g_*)$, the noise products and the maps $g(\cdot),h(\cdot,\cdot)$ of the specifications, lists of windows that witness \textup{(Spanned)}, the roles and windows of the quadratic generator, and bases of the members of the $\mathsf V^\pm_j$.
\end{proposition}
\begin{proof}
Let $d=2^{n-8\ell}$ and $s_0=2^{2\ell}$; by (Large windows), $20\ell\le n$. The conditions (Closure), (Cofactors) and $\dim U\le d$ hold by (Spaces). By Lemma~\ref{pke-from-three-xors:block:lem:sample}, each space in (Spanned) is the image of a linear map of local size $2^\ell$ on $2^{n-9\ell}$ bits, some of which may be ignored. This gives $\mathsf s$ and $\mathsf g$, which ignore their remaining input bits.

\emph{Noise.} Let $E_j(m;\xi)$ be the value of the noise $\mathsf E(m)$ of $(\blA_j,\blB_j)$ when the given and hidden tables are the images of disjoint parts of $\xi$ under these maps. There are at most two tables for each frame and eight for each noise product, so $8p\,2^{n-9\ell}\le d$ bits suffice. The value at a point $x$ is a function of $\xi$ and $m(x)$ of size $8p\,2^\ell+14p\le s_0$, with two further gates for each frame and fourteen for each noise product. By Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(a), $E_j(m)$ has the distribution of $\mathsf E(m)$. Lemma~\ref{pke-from-three-xors:block:lem:range} with (Spaces), (Thin pair), (Shiftable) and (Counts) gives (Range) and (Bias).

\emph{Coins.} Take the maps of Lemma~\ref{pke-from-three-xors:block:lem:gen}(a) for $D=H$, $a=\ell$, $b=10\ell$. They are linear, so they vanish at $0$, and $h\le p$ by (Counts). The condition (Inputs) follows from (Large windows) and $\Bl(H\cup w(\blc))\Bl(X\setminus H)=\Bl(w(\blc)\setminus H)$. Moreover, $2^{|H|}(|\omega|+1)\le2^{n-9\ell}+2^{n-10\ell}\le d$ and $2^{|X\setminus H|}\le2^{n-10\ell}$.

\emph{Seed.} Let $\bla^\pm_j$ be the public set of the family $\mathsf V^\pm_j$ (Definition~\ref{pke-from-three-xors:block:def:shift}), and let $\bla^\circ$ be the product of these four public sets, that is, the public set of the family $\mathsf V_1,\dots,\mathsf V_N$, $N\le p$, of all members of the four families. Its seeds are families of tables $\varkappa_i\in\mathsf V_i$, and it has density $2^{-p}$ and size $pZ$ by Lemma~\ref{pke-from-three-xors:prelim:lem:seeded}(f).

Bring the basis of each $\mathsf V_i$ into reduced echelon form; then the coordinates of an element of $\mathsf V_i$ are its values at certain fixed points. Let $\bla$ be the public set $\bla^\circ$ with each $\varkappa_i$ written as the string of its coordinates; it has the same density. The value of $\varkappa_i$ at a point is a sum of at most $Z$ coordinates, so the size of $\bla$ plus the length of its seeds is at most $pZ^2+2pZ\le Z^3$, as $3p\le2^\ell\le Z$.

\emph{Security.} A relation $Y\ind{s'}{2\eps}Y'$ that holds on one of the $\bla^\pm_j$ holds on $\bla^\circ$ by Lemma~\ref{pke-from-three-xors:prelim:lem:seeded}(b), and then on $\bla$, because $Y|_\bla$ is a projection of $Y|_{\bla^\circ}$. So Proposition~\ref{pke-from-three-xors:block:prop:use} with $p$ for $N$ gives (Absorption) by part~(a), and (Translation) by part~(b), (Thin pair) and (Shiftable). Lemma~\ref{pke-from-three-xors:block:lem:gen}(a) gives (Coins).

All circuits are explicit, apart from the echelon forms, which are computed by Gaussian elimination.
\end{proof}


\Needspace{22\baselineskip}\part{From compression to circuit obfuscation}\label{part:scheme}
This part proves the path-hiding theorem and applies it to a compressing obfuscator. The tree in this part is entirely in the plain model. It uses no handles or oracle calls.

\begingroup\makeatletter
\let\poly\undefined\newcommand{\poly}{\operatorname{poly}}
\let\F\undefined\newcommand{\F}{\mathbb{F}_2}
\let\obfe\undefined\newcommand{\obfe}[1]{\mathsf{e}_{#1}}
\let\eps\undefined\newcommand{\eps}{\varepsilon}
\let\Obf\undefined\newcommand{\Obf}{\mathcal{O}}
\let\Eval\undefined\newcommand{\Eval}{\mathsf{Eval}}
\let\Desc\undefined\newcommand{\Desc}{\mathsf{Desc}}
\let\ind\undefined\newcommand{\ind}[2]{\mathrel{\approx^{#1}_{#2}}}
\let\rk\undefined\newcommand{\rk}{\operatorname{rk}}
\let\N\undefined\newcommand{\N}{\mathbb{N}}
\let\step\undefined\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}}
\let\Setup\undefined\newcommand{\Setup}{\mathsf{Setup}}
\let\bits\undefined\newcommand{\bits}[1]{\{0,1\}^{#1}}
\providecommand{\Blk}{\mathsf{block}}
\providecommand{\Tag}{\mathsf{tag}}
\let\Un\undefined\newcommand{\Un}{\mathsf{U}}
\let\prcode\undefined\newcommand{\prcode}{\mathsf{code}}
\let\Ex\undefined\newcommand{\Ex}{\mathbb{E}}
\let\Gen\undefined\newcommand{\Gen}{\mathsf{Gen}}
\let\Next\undefined\newcommand{\Next}{\mathsf{Next}}
\let\Out\undefined\newcommand{\Out}{\mathsf{Out}}
\let\val\undefined\newcommand{\val}{\operatorname{val}}
\let\obfsib\undefined\newcommand{\obfsib}[2]{#1\langle#2\rangle}
\let\Co\undefined\newcommand{\Co}{\mathsf{Co}}
\let\Enc\undefined\newcommand{\Enc}{\mathsf{Enc}}
\let\Read\undefined\newcommand{\Read}{\mathsf{Read}}
\let\obfw\undefined\newcommand{\obfw}[1]{\langle#1\rangle}
\let\Sim\undefined\newcommand{\Sim}{\mathsf{Sim}}
\let\obfK\undefined\newcommand{\obfK}{\mathcal{K}}
\let\obflnk\undefined\newcommand{\obflnk}{\mathsf{lnk}}
\let\obfpay\undefined\newcommand{\obfpay}{\mathsf{first}}
\let\obfpk\undefined\newcommand{\obfpk}{\mathsf{pk}}
\let\obfEncap\undefined\newcommand{\obfEncap}{\mathsf{Encap}}
\let\obfDecap\undefined\newcommand{\obfDecap}{\mathsf{Decap}}
\let\obfV\undefined\newcommand{\obfV}{\mathsf{V}}
\let\prl\undefined\newcommand{\prl}{\mathsf{l}}
\let\prr\undefined\newcommand{\prr}{\mathsf{r}}
\let\prout\undefined\newcommand{\prout}{\mathsf{out}}
\let\pad\undefined\newcommand{\pad}{\mathsf{pad}}
\let\Gb\undefined\newcommand{\Gb}{\mathsf{Gb}}
\let\Ev\undefined\newcommand{\Ev}{\mathsf{Ev}}
\let\obfA\undefined\newcommand{\obfA}{\mathcal{A}}
\let\obfKh\undefined\newcommand{\obfKh}{\widehat{\mathcal{K}}}
\let\obfp\undefined\newcommand{\obfp}[2]{#1\{#2\}}
\let\obfD\undefined\newcommand{\obfD}{\mathsf{D}}
\let\obfrec\undefined\newcommand{\obfrec}{\mathsf{rec}}
\let\obfExp\undefined\newcommand{\obfExp}{\mathsf{Exp}}
\let\obfwi\undefined\newcommand{\obfwi}{\mathsf{wi}}
\let\obfP\undefined\newcommand{\obfP}{\mathcal{P}}
\let\obfMsk\undefined\newcommand{\obfMsk}{\mathsf{Msk}}
\let\obfRnd\undefined\newcommand{\obfRnd}{\mathsf{Rnd}}
\let\obfh\undefined\newcommand{\obfh}{\mathsf{h}}
\let\obfN\undefined\newcommand{\obfN}{\mathcal{N}}
\let\obfCoin\undefined\newcommand{\obfCoin}{\mathsf{Coin}}
\let\obfLab\undefined\newcommand{\obfLab}{\mathsf{Lab}}
\let\obfPad\undefined\newcommand{\obfPad}{\mathsf{Pad}}
\let\obfY\undefined\newcommand{\obfY}{\mathcal{Y}}
\let\obfEnt\undefined\newcommand{\obfEnt}{\mathsf{Ent}}
\let\obfov\undefined\newcommand{\obfov}{\mathsf{o}}
\let\obfd\undefined\newcommand{\obfd}{\mathsf{d}}
\let\obfpl\undefined\newcommand{\obfpl}[3]{[#1\,|\,#2]_{#3}}
\providecommand{\ProgStart}{\mathsf{Start}}\providecommand{\ProgStep}{\mathsf{Step}}
\makeatother

\section{Tree programs and path hiding}\label{pke-from-small-obfuscator:obf:sec:tree}

We use the circuit conventions, obfuscator and one-bit stretch of Appendix~\ref{pke-from-three-xors:sec:prelim}. The following bound concerns the whole tree.

\begin{lemma}[GGM tree~\cite{ggm}]\label{pke-from-small-obfuscator:prelim:lem:ggm}
Let $G=(G^0,G^1)\colon\F^N\to\F^N\times\F^N$ be $(S,\eps)$-pseudorandom and $E\colon\F^N\to\F^m$ be $(S,\eps')$-pseudorandom, both of size $c$. For a bit string $\alpha$ define $k[\alpha]$ by $k[\emptyset]=k$ and $k[\alpha b]=G^b(k[\alpha])$. On strings $\alpha$ of length $r$ the map $(k,\alpha)\mapsto k[\alpha]$ has size $r(c+3N)$. If $S'+(2S'+1)rc\le S$, then $k\mapsto(E(k[\alpha]))_{\alpha\in\F^r}$ is $(S',\ (2^r-1)\eps+2^r\eps')$-pseudorandom.
\end{lemma}
\begin{proof}
Each bit of $\alpha$ uses one copy of $G$ and a selection with $3N$ gates. For security use induction on $r$. For $r\ge1$ the string has local size $rc$ in $G(k)$. Replace $G(k)$ by two uniform keys, and apply the claim for $r-1$ to both subtrees.
\end{proof}

\begin{definition}\label{pke-from-small-obfuscator:obf:def:tree}
A \emph{tree program} of depth $d$ consists of maps $\Next\colon\F^{\sigma}\times\F\to\F^{\sigma}$ and $\Out\colon\F^{\sigma}\to\F^{\sigma'}$. The elements of $\F^{\sigma}$ are its \emph{states}. It has \emph{size $T$} if $d,\sigma,\sigma'\le T$ and both maps have size $T$. For a state $a$ and a word $p$ define the state $a[p]$ by $a[\emptyset]=a$ and $a[pb]=\Next(a[p],b)$. For a \emph{leaf} $z=z_0\cdots z_{d-1}\in\F^d$ put
\[\val(a,z)=\Out(a[z]),\qquad\obfsib zi=z_0\cdots z_{i-1}\bar z_i\quad(i<d),\qquad\Co(a,z)=(a[\obfsib zi])_{i<d}.\]
The words $\obfsib zi$ are the siblings of the nodes on the path from the root to $z$, and the \emph{co-path} $\Co(a,z)$ lists the states at these siblings. A word that begins with some $\obfsib zi$ is said to \emph{branch off} $z$. Two states $a,a'$ \emph{agree off the path to $z$} if $\val(a,z)=\val(a',z)$ and $\Co(a,z)=\Co(a',z)$.
\end{definition}

Every leaf other than $z$ branches off $z$. If $p=\obfsib zi\,p'$, then $a[p]=\Co(a,z)_i[p']$. These facts show that states which agree off the path to some leaf have the same values at all leaves.

\begin{definition}\label{pke-from-small-obfuscator:obf:def:enc}
An \emph{encoding} of a tree program is a pair of maps $\Enc(a;\varrho)$ and $\Read(E,z)\in\F^{\sigma'}$, where $a$ is a state, $z$ is a leaf, and the coins $\varrho$ and the strings $E$, which we also call encodings, range over spaces of strings. It is \emph{perfectly correct} if $\Read(\Enc(a;\varrho),z)=\val(a,z)$ for all $a,\varrho,z$, and \emph{$(S,\eps)$-path-hiding} if $\Enc(a)\ind S\eps\Enc(a')$ whenever $a,a'$ agree off the path to some leaf. It has \emph{size $B$} if both maps have size $B$ and $|\varrho|,|E|\le B$.
\end{definition}

To obtain a simulator, we enlarge the states so that one of them can store a co-path.

\begin{definition}\label{pke-from-small-obfuscator:obf:def:cut}
The \emph{punctured form} $\widehat P$ of a tree program $P$ of depth $d$ has depth $d$ and the states $(\phi,a,z,L,o)\in\F\times\F^{\sigma}\times\F^d\times(\F^{\sigma})^d\times\F^{\sigma'}$. Write $\obfw a=(0,a,0,0,0)$ and $\obfw{z,L,o}=(1,0,z,L,o)$. If $\phi=0$, then $\Next$ on the bit $b$ gives $\obfw{\Next(a,b)}$ and $\Out$ gives $\Out(a)$. If $\phi=1$, then $\Out$ gives $o$, and $\Next$ gives $\obfw{L_0}$ for $b\ne z_0$ and $\obfw{z',L',o}$ for $b=z_0$, where $z',L'$ arise from $z,L$ by deleting the first entry and appending a zero entry. (For $d=0$ and $\phi=1$ let $\Next$ give $0$; this value is never used.)
\end{definition}

If $P$ has size $T$, then $\widehat P$ has size $20(T+1)^2$, because its states are at most $2(T+1)^2$ bits long and $\Next$ performs one step of $P$ and two selections. Its circuits are written from $d$ and circuits of size $T$ for $P$ in time polynomial in $T$.

\begin{lemma}\label{pke-from-small-obfuscator:obf:lem:cut}\leavevmode
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=3pt]
\item We have $\obfw a[p]=\obfw{a[p]}$ and $\val(\obfw a,z)=\val(a,z)$. For $\hat a=\obfw{z,L,o}$ we have $\val(\hat a,z)=o$ and $\hat a[\obfsib zi]=\obfw{L_i}$.
\item Let $(\widehat\Enc,\Read)$ be an encoding of $\widehat P$, and put $\Enc(a)=\widehat\Enc(\obfw a)$ and $\Sim(z,L,o)=\widehat\Enc(\obfw{z,L,o})$; both maps have the size of $\widehat\Enc$. If the encoding is perfectly correct, then $(\Enc,\Read)$ is a perfectly correct encoding of $P$. If it is $(S,\eps)$-path-hiding, then
\begin{equation}\label{pke-from-small-obfuscator:obf:eq:sim}\Enc(a)\ \ind S\eps\ \Sim\bigl(z,\Co(a,z),\val(a,z)\bigr)\qquad\text{for all }a,z .\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Induction on the length of $p$, and on the length of the prefix of $z$ that has been read. (b) By (a), the states $\obfw a$ and $\obfw{z,\Co(a,z),\val(a,z)}$ agree off the path to $z$.
\end{proof}

For GGM trees~\cite{ggm}, the co-path is the punctured key of Section~\ref{sec:joint}.

\begin{lemma}\label{pke-from-small-obfuscator:obf:lem:punct}
Suppose that in a tree program of depth $d$ the maps $a\mapsto(a[0],a[1])$ and $\Out$ have size $C$, that the first is $(S,\eps)$-pseudorandom and the second $(S,\eps')$-pseudorandom, and that $S'+dC\le S$. Then $a\mapsto(\Co(a,z),\val(a,z))$ is $(S',d\eps+\eps')$-pseudorandom for every leaf $z$.
\end{lemma}
\begin{proof}
We use induction on $d$; the case $d=0$ is the hypothesis on $\Out$. For $z=bz'$ the string is $(a[\bar b],\Co(a[b],z'),\val(a[b],z'))$, which is computed with $dC$ gates from $(a[0],a[1])$. Replace this pair by a uniform pair, fix the entry at $\bar b$, and use the induction hypothesis for the entry at $b$.
\end{proof}

\paragraph{Keys.} Let $G\colon\F^N\to\F^{N+1}$, $N\ge1$, have size $c_1$. The elements of $\obfK=\F^N$ are called \emph{keys}. The \emph{Blum--Micali generator} of output length $q$ is the map $\obfK\to\F^q$ of Lemma~\ref{pke-from-three-xors:prelim:lem:bm}. It is computed by $q$ applications of $G$, has size $qc_1$, and is $(S-qc_1,q\eps)$-pseudorandom if $G$ is $(S,\eps)$-pseudorandom and $qc_1\le S$.

A \emph{GGM tree} is a tree program with the set of states $\obfK$ in which $k\mapsto(k[0],k[1])$ is the Blum--Micali generator of output length $2N$ and $\Out$ is a Blum--Micali generator or the identity. For keys, $k[p]$ always refers to this map $\Next$. If two Blum--Micali generators are evaluated at the same key, the shorter value is a prefix of the longer. The overlap does not affect the proofs, because we replace the value of a Blum--Micali generator by a uniform string only when its key appears nowhere else.

\paragraph{Obfuscation for all circuits.} The construction switches between two circuits one input at a time, as in~\cite{CLTV15} and~\cite[Lemma~3.15]{LZ17}. A state records both circuits and a threshold until all the leaves below it lie on the same side, at which point it discards one circuit and the threshold.

\begin{proposition}\label{pke-from-small-obfuscator:obf:prop:thr}
There is $\obfe5$ with the following property. For all $t,s$ there are a tree program of depth $t$, output length $s$ and size $(t+s+2)^{\obfe5}$ and a projection $c\mapsto a(c)$ from $\Desc(t,s,s)$ to its states, both written from $t,s$ in time polynomial in $t+s$, such that for every encoding $(\Enc,\Read)$ the obfuscator $\Obf(c;\varrho)=\Enc(a(c);\varrho)$, $\Eval=\Read$ is perfectly correct if the encoding is, and $(S,2^t\eps)$-secure if the encoding is $(S,\eps)$-path-hiding.
\end{proposition}
\begin{proof}
\emph{The program and correctness.} For a word $p$ of length at most $t$ let $p^-=p0\cdots0$ and $p^+=p1\cdots1$ be the least and the largest leaf below $p$. The word is stored as the pair $(p^-,p^+)$; to append a bit $b$, replace by $b$, in both strings, the bit at the first position at which they differ, if there is one. The states are the tuples $(c,c',j,p)$ of two descriptions, a number $j\in\F^t$ and such a pair. Put $\Out(c,c',j,p)=[c](p^-)$ and
\[\Next\bigl((c,c',j,p),b\bigr)=\begin{cases}(c',0,0,pb)&\text{if }(pb)^+<j,\\(c,0,0,pb)&\text{if }(pb)^+\ge j\text{ and }(pb)^-\ge j,\\(c,c',j,pb)&\text{otherwise.}\end{cases}\]
These rules are defined for all pairs of strings, and the maps have polynomial size by Lemmas~\ref{pke-from-three-xors:prelim:lem:circ} and~\ref{pke-from-three-xors:prelim:lem:hardwire}. Let $a(c)=(c,0,0,\emptyset)$; the claim on the time needed to write the circuits follows from Remark~\ref{pke-from-three-xors:prelim:rem:eff}. A state with $j=0$ is always in the second case, so $a(c)[p]=(c,0,0,p)$ and $\val(a(c),z)=[c](z)$. This gives correctness.

\emph{Security.} Let $[c]=[c']$. Put $a_0=a(c)$, $a_{2^t}=a(c')$ and $a_j=(c,c',j,\emptyset)$ for $0<j<2^t$. By induction on the length of $p$, the state $a_j[p]$ is $(c',0,0,p)$ if $p^+<j$, it is $(c,0,0,p)$ if $p^-\ge j$, and it is $(c,c',j,p)$ otherwise. The leaves below a sibling of the path to the leaf $j$ are all less than $j$ or all greater than $j$, so $a_j$ and $a_{j+1}$ lead to the same state there. At the leaf $j$ they give the outputs $[c](j)=[c'](j)$. So the states $a_j$ and $a_{j+1}$ agree off the path to the leaf numbered $j$, for all $j<2^t$. Hence $2^t$ steps lead from $\Enc(a_0)$ to $\Enc(a_{2^t})$.
\end{proof}

\section{Garbled circuits}\label{sec:ph-garbling}

The encoding needs a garbling scheme that lets each garbled gate be computed individually and that accepts the pads on the public inputs from outside. We fix one and prove it secure using the following hybrid argument. In this argument, a map $\rk\colon I\to\N$ assigns a \emph{rank} to each index and to its key.

\begin{lemma}[Triangular replacement]\label{pke-from-small-obfuscator:prelim:lem:tri}
Let $\rk\colon I\to\N$, let the keys $k_i$ and the random strings $Y_i$, $i\in I$, be independent, and let $P_i$ be a string that depends only on $k_i$ and on the $k_{i'}$ with $\rk i'<\rk i$. Suppose that $P_i\ind s{\eps_i}Y_i$ for each $i$ and all fixed values of the keys other than $k_i$. Then $(P_i)_i\ind s{\sum\eps_i}(Y_i)_i$.
\end{lemma}
\begin{proof}
Replace the entries in an order of non-increasing rank. When $i$ is reached, no other entry that has not yet been replaced depends on $k_i$. Fix everything but $k_i$ and $Y_i$; the tuple is a projection of its $i$-th entry.
\end{proof}

\begin{corollary}[Masked messages]\label{pke-from-small-obfuscator:prelim:cor:pad}
Let $\rk\colon I\to\N$, and let the keys $k=(k_i)_{i\in I}$ be uniform and independent.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Let $V_i$ be subspaces of spaces of strings, $P_i(k_i)\ind s{\eps_i}\Un(V_i)$, and let $g_i(k)\in V_i$ depend only on keys of rank below $\rk i$. Then $(P_i(k_i)+g_i(k))_i\ind s{\sum\eps_i}\Un(\prod_iV_i)$.
\item Let $F_i$ be $(s,\eps_i)$-pseudorandom with values in $\mathcal P^A$ for a space of strings $\mathcal P$, let $j\mapsto(\iota(j),\alpha(j))$ be an injective map $J\to I\times A$, and let $g_j(k)\in\mathcal P$ depend only on keys of rank below $\rk\iota(j)$. Then $k\mapsto(F_{\iota(j)}(k_{\iota(j)})_{\alpha(j)}+g_j(k))_{j\in J}$ is $(s,\sum\eps_i)$-pseudorandom.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Adding a fixed element of $V_i$ is a $1$-local map that preserves $\Un(V_i)$; apply Lemma~\ref{pke-from-small-obfuscator:prelim:lem:tri}. (b) Group the $j$ by $\iota(j)$, restrict each $F_i$, and apply (a).
\end{proof}

Garbled circuits were introduced by Yao~\cite{Yao86}, and select bits (point-and-permute) are from~\cite{BMR90,Rog91}. Proofs of security are available in~\cite{LP09,BHR12}. The circuits we garble have some of their inputs hidden in the truth tables of gates.

\begin{definition}[Programmable circuits]\label{pke-from-small-obfuscator:prelim:def:net}
Let $X,I,\Gamma,O$ be finite sets: \emph{hidden inputs}, \emph{public inputs}, \emph{gates} and \emph{outputs}. The elements of $I\sqcup\Gamma$ are \emph{nodes}. A \emph{programmable circuit} consists of maps $\prl,\prr\colon\Gamma\to I\sqcup\Gamma$, an injective map $\prout\colon O\to\Gamma$ and a map $\theta\colon\Gamma\times\F^2\to\F\sqcup X$, such that the two \emph{predecessors} $\prl(g),\prr(g)$ of each gate $g$ are different and there is a linear order of the nodes in which every gate comes after its predecessors. Recursions over the gates follow such an order, and their results do not depend on its choice. The triple $(\prl,\prr,\prout)$ is the \emph{topology} of the programmable circuit.

For $x\in\F^X$ let $\theta_x(g,a,b)$ be the constant $\theta(g,a,b)$ or the bit of $x$ that it indexes. For $y\in\F^I$ put $\nu_i=y_i$ for $i\in I$ and $\nu_g=\theta_x(g,\nu_{\prl(g)},\nu_{\prr(g)})$ for $g\in\Gamma$. The programmable circuit \emph{computes} the map $(x,y)\mapsto(\nu_{\prout(o)})_{o\in O}$.
\end{definition}

\begin{lemma}\label{pke-from-small-obfuscator:prelim:lem:net}
\textup{(a)} Let $|I|\ge2$, let $f\colon\F^X\times\F^I\to\F^O$ have size $t$, and let $|\Gamma|\ge|X|+t+|O|$. Then a programmable circuit with the gates $\Gamma$ computes $f$. \textup{(b)} If a programmable circuit computes $f$ and $h\colon\F^{X'}\to\F^X$ is a projection, then a programmable circuit of the same topology computes $(x',y)\mapsto f(h(x'),y)$.
\end{lemma}
\begin{proof}
(a) Fix $i_0\ne i_1$ in $I$. After the public inputs list one gate for each $r\in X$, with the predecessors $i_0,i_1$ and $\theta=r$ at all four entries; then the gates of the circuit for $f$, one gate for each output, and the remaining gates, which compute $0$. Each of these is a function of at most two earlier nodes; complete the set of predecessors with $i_0$ or $i_1$. (b) Substitute $h$ in $\theta$.
\end{proof}

\begin{construction}[Garbling]\label{pke-from-small-obfuscator:prelim:con:gb}
Fix a programmable circuit and a key length $N$. A \emph{label} is a pair of a \emph{select bit} and a key, in $\F\times\F^N$. A \emph{row} is a triple $\tau=(g,\alpha,\beta)\in\Gamma\times\F^2$. Let $\mathcal P$ be the space of the families $(p(\tau,\iota))$ of labels indexed by a row $\tau$ and a bit $\iota$; its elements have $8|\Gamma|(N+1)$ bits. Let maps $\pad_{g,\alpha}\colon\F^N\to\mathcal P$ be given for $g\in\Gamma$, $\alpha\in\F$; they may all be the same map $\pad$. The elements of $\mathcal P$ serve as one-time pads and are called \emph{pads}.

\emph{Garbling.} The coins $\omega$ consist of a \emph{permute bit} $\pi_g$ and keys $k_g^0,k_g^1$ for each gate $g$. Put $L_g^e=(\pi_g+e,k_g^e)$ and $p_g^e=\pad_{g,\pi_g+e}(k_g^e)$. Given $T\colon I\times\F\to\mathcal P$, put $\pi_i=0$ and $p_i^e=T(i,e)$ for $i\in I$. The string $\Gb(\omega;x,T)$ consists of the bits $\pi_{\prout(o)}$, $o\in O$, and for each row $\tau=(g,\alpha,\beta)$ of the label
\[L_g^{\theta_x(g,a,b)}+p^a_{\prl(g)}(\tau,0)+p^b_{\prr(g)}(\tau,1),\qquad a=\alpha+\pi_{\prl(g)},\quad b=\beta+\pi_{\prr(g)}.\]

\emph{Active rows.} Let $y\in\F^I$, $p\colon I\to\mathcal P$ and labels $A_g=(\alpha_g,k_g)$, $g\in\Gamma$, be given. Put $\alpha_i=y_i$, $p_i=p(i)$ for $i\in I$ and $p_g=\pad_{g,\alpha_g}(k_g)$. The \emph{active row} of $g$ is $\tau_g=(g,\alpha_{\prl(g)},\alpha_{\prr(g)})$, and $m_g=p_{\prl(g)}(\tau_g,0)+p_{\prr(g)}(\tau_g,1)$. Both depend only on the data at the two predecessors of $g$. A row is \emph{inactive} if it is not the active row of its gate.

\emph{Evaluation.} Given $y$, $p$, bits $(d_o)$ and labels $(\varrho_\tau)$, define $A_g=\varrho_{\tau_g}+m_g$ by recursion along the order, and let $\Ev(y,p,(d,\varrho))=(\alpha_{\prout(o)}+d_o)_{o\in O}$.

\emph{Simulation.} Given $y$, $p$, $z\in\F^O$ and, as coins, labels $(A_g)$ and $(\upsilon_\tau)$, let $\Sim(A,\upsilon;y,p,z)$ have the bits $\alpha_{\prout(o)}+z_o$, the label $A_g+m_g$ at the row $\tau_g$, and $\upsilon_\tau$ at the other rows.
\end{construction}

\begin{lemma}\label{pke-from-small-obfuscator:prelim:lem:gb}
Let the programmable circuit compute $f$.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\Ev(y,(T(i,y_i))_i,\Gb(\omega;x,T))=f(x,y)$ and $\Ev(y,p,\Sim(A,\upsilon;y,p,z))=z$ for all arguments.
\item Let all $\pad_{g,\alpha}$ be $(s,\eps)$-pseudorandom. Fix $x,y,p$, let $T(i,y_i)=p(i)$, and let $\omega$, the $T(i,y_i+1)$, $A$ and $\upsilon$ be uniform. Then $\Gb(\omega;x,T)\ind s{|\Gamma|\eps}\Sim(A,\upsilon;y,p,f(x,y))$.
\item The maps $\Ev$ and $\Sim$ depend on the topology of the programmable circuit and not on $\theta$, and $\Sim$ is $1$-local in $z$ when the other arguments are fixed. 
\item If all $\pad_{g,\alpha}$ have local size $t$, then $\Ev$ has size $|\Gamma|(N+1)(8t+17)+|O|$, and $\Gb$ has local size $4t+22$ in $(\omega,x,T)$. 
\end{enumerate}
\end{lemma}
\begin{proof}
Fix an order of the nodes as in Definition~\ref{pke-from-small-obfuscator:prelim:def:net}.

(a) By induction along the order, evaluating a garbling gives $A_g=L_g^{\nu_g}$, so $\alpha_v=\pi_v+\nu_v$ and $p_v=p_v^{\nu_v}$ at all nodes $v$: in the row $\tau_g$ we have $a=\nu_{\prl(g)}$ and $b=\nu_{\prr(g)}$. Evaluating a simulation returns its labels $A_g$.

(b) The map from $\omega$ to the labels $A_g=L_g^{\nu_g}$ and the \emph{inactive keys} $\bar k_g=k_g^{\nu_g+1}$ is a bijection. Fix $A$. By (a) the two sides agree in the output bits and in the active rows, and these are now constant. Let the inactive key of $i\in I$ be $\bar k_i=T(i,y_i+1)$, and put $F_i(\bar k_i)=\bar k_i$ and $F_g=\pad_{g,\alpha_g+1}$, so that $p_v^{\nu_v+1}=F_v(\bar k_v)$ at all nodes.

Let $\tau=(g,\alpha,\beta)$ be an inactive row. Call $\prl(g)$ inactive in $\tau$ if $\alpha\ne\alpha_{\prl(g)}$ and $\prr(g)$ inactive if $\beta\ne\alpha_{\prr(g)}$, and let $v$ be the first inactive predecessor in the order, on the side $\iota$. The label in the row $\tau$ is $F_v(\bar k_v)(\tau,\iota)$ plus terms that depend only on $\bar k_g$ and, if the other predecessor is inactive too, on its inactive key; both nodes come after $v$. Apply Corollary~\ref{pke-from-small-obfuscator:prelim:cor:pad}(b) to the space of labels and the injective map $\tau\mapsto(v,(\tau,\iota))$ on the inactive rows, with the reversed order of the nodes as rank, $\eps_g=\eps$ and $\eps_i=0$.

(c) follows from the definitions.

(d) For each gate $\Ev$ decrypts all four rows, the row $(g,\alpha,\beta)$ as if $\alpha,\beta$ were the select bits of the predecessors, at $2t+2$ gates per bit and row, and selects one with nine gates per bit. In $\Gb$ a bit of a row is the sum of a bit of a label and of two bits of pads. The circuit computes $a$, $b$ and $\theta_x(g,a,b)$ with $11$ gates; for the left predecessor $v$ the pad is $\pad_{v,\alpha}(k_v^a)$ or $T(v,a)$, selected by $a$ from two candidates, and the same holds on the right. The total is $11+3+2(2t+3)+2$.
\end{proof}

\section{Path hiding from a compressing obfuscator}\label{pke-from-small-obfuscator:obf:sec:path}

\begin{theorem}\label{pke-from-small-obfuscator:obf:thm:path}
There is $\obfe3$ with the following property. Let a tree program of size $T$, a map $G\colon\F^N\to\F^{N+1}$ of size $c_1$, $N\ge1$, and an obfuscator $\Obf$ for $(l,s)$ with sizes $(M,R)$ be given. Suppose that
\[(T+l+N+c_1+2)^{\obfe3}\le s\qquad\text{and}\qquad4(T+1)M\le2^l,\]
and put $B=(2^l+R)^{\obfe3}$. Then the program has an encoding of size $B$ such that:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=3pt]
\item if $\Obf$ is perfectly correct, the encoding is perfectly correct;
\item if $G$ is $(S,\eps)$-pseudorandom, $\Obf$ is $(S,\eps)$-secure and $(S'+1)B\le S$, the encoding is $(S',B\eps)$-path-hiding;
\item circuits of size $B$ for the encoding are written in time polynomial in $B$ from the depth, $l$, $s$ and circuits of the stated sizes for the program, $G$, $\Obf$ and $\Eval$; the lengths of coins and encodings depend on $\Obf$ only through its output length.
\end{enumerate}
\end{theorem}

The \emph{large garbling} $W$ is the garbled obfuscator, whose value is the obfuscation at a child. A \emph{small garbling} reads one slot of the public string and yields one gate of $W$. Much of the notation is relevant only when we prove security. A node program reserves space for a punctured key, a threshold and a hardwired entry, which all go unused in the real encoding.

\subsection{The construction}\label{pke-from-small-obfuscator:obf:sec:pathcon}

Let $d,\sigma,\sigma'$ be as in Definition~\ref{pke-from-small-obfuscator:obf:def:tree}. Set $w=l-1-u$, where $u$ is least with $d<2^u$. Then $2^u\le2(T+1)$, hence $M\le2^w$. We have $2\le s\le M$ because $M$ counts the bits of a description. Therefore $w\ge1$ and $s\le2^l$.

A number is \emph{small} if it is at most a power of $T+l+N+c_1+2$ with an absolute exponent that is fixed before $\obfe3$. For a map, being small means that a circuit for it is written in small time from $d$, $l$ and the circuits for the program and for $G$. There is no dependence on $\Obf$ or $s$ until the paragraph on the programmable circuit of the obfuscator.

\paragraph{Addresses and punctured keys.} An \emph{address} is a pair $g=(h,j)\in\obfA=\F^u\times\F^w$ of a \emph{layer} $h$ and a gate $j$. The slots of layer $h$ are used by the nodes of depth $h$. Let $\obfKh$ be the set of states of the punctured form of the GGM tree of depth $u+w$ with the identity as output map. For $\hat k\in\obfKh$ write $\hat k(g)=\val(\hat k,g)\in\obfK$. The map so defined is small. For $k\in\obfK$ set $\obfp k{g^*}=\obfw{g^*,\Co(k,g^*),0}$. By Lemma~\ref{pke-from-small-obfuscator:obf:lem:cut},
\begin{equation}\label{pke-from-small-obfuscator:obf:eq:keys}\obfw k(g)=k[g]\quad\text{for all }g,\qquad\obfp k{g^*}(g)=k[g]\quad\text{for }g\ne g^* .\end{equation}
A \emph{GGM generator} is a map $k\mapsto(E(k[\alpha]))_\alpha$, where $\alpha$ runs through the words of a fixed length at most $w+5$ and $E$ is a Blum--Micali generator of small output length, or a restriction of such a map to some of its output bits. Hence its value is all or part of the list of the values at the leaves of a GGM tree. One entry $E(k[\alpha])$ is a small function of $(k,\alpha)$.

\paragraph{Data of a node.} The program of a node contains a \emph{core}. For each child, a core has one \emph{record}, containing the \emph{seed} from which the core of that child is computed.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
core $\obfD=(i,y,\hat k,\chi_0,\chi_1)$ & $i\in\F^u$, $y\in\F^{\sigma'}$ & depth of the node; output, used at leaves\\
 & $\hat k\in\obfKh$ & key for the labels of the node\\
record $\chi=(\zeta,\hat q,\mu,\vartheta)$ & $\hat q\in\obfKh$ & key for the coins of the small garblings\\
 & $\mu\in\obfK$, $\vartheta\in\F^{w+1}$ & mask key and threshold; $0$ in real records\\
seed $\zeta=(i,a,\hat k,\varsigma)$ & $i\in\F^u$, $a\in\F^{\sigma}$ & depth and state of the child\\
 & $\hat k\in\obfKh$, $\varsigma\in\obfK$ & label key of the child; its remaining randomness\\
\bottomrule
\end{tabular}
\end{center}
The \emph{real} records and cores are those used by the construction itself. For keys $k,\varsigma,q$ and for $\tau=(k_b,\varsigma_b,q_b)_{b\in\F}\in\obfK^6$, they are
\begin{align*}
\obfrec(i,a,k,\varsigma,q)&=\bigl((i,a,\obfw k,\varsigma),\obfw q,0,0\bigr),\\
\obfD(i,a,\hat k,\tau)&=\bigl(i,\Out(a),\hat k,\chi_0,\chi_1\bigr),\qquad\chi_b=\obfrec(i+1,\Next(a,b),k_b,\varsigma_b,q_b),
\end{align*}
with $i+1$ taken modulo $2^u$. Let $\obfExp\colon\obfK\to\obfK^6\times\obfK$ be the Blum--Micali generator of output length $7N$. The core computed from a seed $\zeta=(i,a,\hat k,\varsigma)$ with $\obfExp(\varsigma)=(\tau,\varsigma')$ is $\obfD(\zeta)=\obfD(i,a,\hat k,\tau)$. The length $|\obfD|$ of a core and the map $\zeta\mapsto\obfD(\zeta)$ are small.

\paragraph{The large garbling, gate by gate.} We consider programmable circuits (Definition~\ref{pke-from-small-obfuscator:prelim:def:net}) with the gates $\Gamma_0=\F^w$, the public inputs $I_0=\{0,1\}$ and the hidden inputs $X_0=\F\times\F^w$. A gate $j$ has a \emph{wiring word} $\obfwi_j$ of $6w+11$ bits that lists the two predecessors of the gate ($w+1$ bits each), the four entries of its truth table, each a constant or the index of a hidden input ($w+2$ bits each), and a bit to indicate whether $j$ is an output.

A garbling, real or simulated, is divided into \emph{garbled gates} of $m_1=4N+5$ bits and is identified with the family of these garbled gates. The garbled gate $j$ consists of the entries in the four rows of $j$, of $N+1$ bits each, and one further bit: the bit that the garbling lists for the output $o$ if $j=\prout(o)$, and $0$ if $j$ is not an output. At gates that are not outputs, evaluation ignores the further bit.

A pad for $\Gamma_0$ has one entry of $N+1$ bits for each word of length $w+3$. Let $\obfP_0$ be the set of these pads. We fix three GGM generators:
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item $\pad_0\colon\obfK\to\obfP_0$, the pad map for all gates, with words of length $w+3$;
\item $\obfMsk\colon\obfK\to(\F^{m_1})^{\Gamma_0}$, with words of length $w$;
\item a map $\obfRnd$ whose values are triples $(\rho,\omega,\mathsf z)$ of a string $\rho\in\F^{\Gamma_0}$, coins $\omega$ for garbling the gates $\Gamma_0$, and $\mathsf z\in\obfP_0^{I_0}$. The map $\obfRnd$ uses the Blum--Micali generator of output length $2N+1$ and words of length $w+5$, whose first two bits select one of $\rho$, $\omega$, $\mathsf z_0$ and $\mathsf z_1$.
\end{itemize}
For a core $\obfD$ and $\rho\in\F^{\Gamma_0}$, let $x(\obfD,\rho)\in\F^{X_0}$ have bit $r$ of $\obfD$ at $(0,r)$, or $0$ if $r\ge|\obfD|$, and $\rho_r$ at $(1,r)$. Let $\Gb_0$ garble a given programmable circuit with the pad map $\pad_0$. For a seed $\zeta$ with $\obfExp(\varsigma)=(\tau,\varsigma')$ and $\obfRnd(\varsigma')=(\rho,\omega,\mathsf z)$, put $\rho(\zeta)=\rho$ and
\[W(\zeta)=\Gb_0\bigl(\omega;\,x(\obfD(\zeta),\rho),\,\mathsf z^\circ\bigr),\qquad\mathsf z^\circ(\iota,0)=0,\quad\mathsf z^\circ(\iota,1)=\mathsf z_\iota\quad(\iota\in I_0).\]
There is a small map $U$, the same for all programmable circuits and defined for all strings of $6w+11$ bits in its last argument, with
\begin{equation}\label{pke-from-small-obfuscator:obf:eq:U}W(\zeta)_j=U(\zeta,j;\obfwi_j)\qquad\text{for all }\zeta,j .\end{equation}
Indeed, the garbled gate $j$ is determined by the coins of $j$ and of its two predecessors, by the four bits of $x(\obfD(\zeta),\rho)$ or constants that are specified in $\obfwi_j$, and by eight entries of pads. Each of these is a constant, a bit of $\obfD(\zeta)$ or a part of an entry of a value of a GGM generator.

\paragraph{The small garbling.} Let $C$ be a set of $6w+11+m_1$ \emph{cells}. A \emph{slot} $\beta\in\F^C$ is read as a pair $(\obfwi,e)$ of a wiring word and $e\in\F^{m_1}$. The following function takes as arguments a slot and a tuple $\obfh=(\psi,\mu',\zeta,j)$ with $\psi\in\F$, $\mu'\in\F^{m_1}$, a seed $\zeta$ and $j\in\Gamma_0$:
\[V(\obfh;\obfwi,e)=e+\mu'\quad\text{if }\psi=1,\qquad V(\obfh;\obfwi,e)=U(\zeta,j;\obfwi)\quad\text{if }\psi=0 .\]
By Lemma~\ref{pke-from-small-obfuscator:prelim:lem:net}, $V$ is computed by a programmable circuit $\obfN_1$ with the hidden input $\obfh$, the public inputs $C$ and a small set $\Gamma_1$ of gates. Let $\obfP_1$ be its set of pads. Fix the Blum--Micali generators $\pad_1\colon\obfK\to\obfP_1$, $\obfCoin$ from $\obfK$ to the coins for $\Gamma_1$, $\obfLab\colon\obfK\to\obfK^{C\times\F}$ and $\obfPad\colon\obfK\to\obfP_1\times\obfP_1$, with components $\obfPad_0,\obfPad_1$. The symbols $\Gb_1,\Ev_1$ refer to the garbling of $\obfN_1$ with the pad map $\pad_1$. Through the generators above, the key of an address determines two keys for each cell. These keys, which have no select bit, are the \emph{labels}. A label in turn determines one pad for each child. For $p\in\obfP_1$ let $p^\flat\in\obfK$ consist of the first $N$ bits of $p$. The maps $\obfPad_b$ and $p\mapsto p^\flat$ act entrywise on families.

\paragraph{The node program.} At an inner node of depth $i$, the entry for the child $b$ and the address $(h,j)$ is a small garbling for the garbled gate $j$ of this child if $h=i$, and otherwise the family of the labels of the child, masked by pads derived from the labels of the node.

Formally, let $\obfY$ be the set of strings of a small length that bounds the lengths of families in $\obfK^{C\times\F}$, of values of $\Gb_1$ and of outputs of the tree program. A string of any of these three kinds is padded with zeros and read as an element of $\obfY$. For a record $\chi=(\zeta,\hat q,\mu,\vartheta)$ with $\zeta=(i',a,\hat k',\varsigma)$, a layer $i$, an address $g=(h,j)$ and $p\colon C\times\F\to\obfP_1$ put
\begin{align*}
\obfh(\chi,j)&=\begin{cases}(1,\obfMsk(\mu)_j,0,0)&\text{if }j<\vartheta,\\(0,0,\zeta,j)&\text{otherwise,}\end{cases}\\
\obfEnt(i,\chi,g,p)&=\begin{cases}\Gb_1\bigl(\obfCoin(\hat q(g));\,\obfh(\chi,j),\,p\bigr)&\text{if }h=i,\\ \obfLab(\hat k'(g))+p^\flat&\text{if }h\ne i.\end{cases}
\end{align*}
An \emph{override} is a tuple $(\phi,g^*,\obfov_0,\obfov_1)\in\F\times\obfA\times\obfY^2$. A \emph{datum} $\obfd$ is a pair of a core and an override. The datum with the core $\obfD$ and the override $0$ is also denoted by $\obfD$. A datum with $\phi=1$ is written as $(\obfD,g^*,\obfov)$. The \emph{node program} $\Pi$ maps a datum $((i,y,\hat k,\chi_0,\chi_1),(\phi,g^*,\obfov_0,\obfov_1))$ and an input $(b,g)\in\F\times\obfA=\F^l$ to
\[\begin{cases}y&\text{if }i=d,\\ \obfov_b&\text{if }i\ne d,\ \phi=1\text{ and }g=g^*,\\ \obfEnt\bigl(i,\chi_b,g,\obfPad_b(\obfLab(\hat k(g)))\bigr)&\text{otherwise.}\end{cases}\]
The map $\Pi(\obfd,\cdot)$ is the \emph{truth table} of $\obfd$. The only use of thresholds, mask keys, punctured keys and overrides is in the proof of security.

\paragraph{The programmable circuit of the obfuscator.} The map $\Pi$ and the lengths of data and of elements of $\obfY$ are small. Consequently, for large $\obfe3$, we can apply Lemma~\ref{pke-from-three-xors:prelim:lem:hardwire} to obtain a projection $\prcode$ to $\Desc(l,s,s)$ such that $[\prcode(\obfd)]$ is the truth table of $\obfd$, padded with zeros. Given $\rho\in\F^{\Gamma_0}$, we write $\Obf(\obfd;\rho)$ for the value of $\Obf$ at $\prcode(\obfd)$ and a prefix of $\rho$.

Because the given circuit for $\Obf$ has at most $M\le|\Gamma_0|$ inputs, gates and outputs in total, Lemma~\ref{pke-from-small-obfuscator:prelim:lem:net} shows that it is computed by a programmable circuit with the gates $\Gamma_0$ that has the description and the coins as hidden inputs and ignores its public inputs $I_0$. The inequalities $|\obfD|\le s\le2^w$ imply that the description $\prcode(\obfD)$ and the coins are a projection of $x(\obfD,\rho)$. Substituting this projection, we get a programmable circuit $\obfN_0$ with the hidden inputs $X_0$ that maps $x(\obfD,\rho)$ to $\Obf(\obfD;\rho)$. In what follows, $\obfwi_j$, $W(\zeta)$, $\Gb_0,\Ev_0,\Sim_0$ refer to $\obfN_0$. No circularity arises, since the only dependence on the description of $\Pi$ is through the entries of truth tables in the wiring words, and these words are inputs of $V$. By Lemma~\ref{pke-from-small-obfuscator:prelim:lem:gb}(a),
\begin{equation}\label{pke-from-small-obfuscator:obf:eq:W}\Ev_0\bigl(0,0,W(\zeta)\bigr)=\Obf\bigl(\obfD(\zeta);\rho(\zeta)\bigr).\end{equation}
For $e\in(\F^{m_1})^\obfA$ and $g=(h,j)$, let $\beta(g;e)=(\obfwi_j,e_g)$ be the slot at $g$. The wiring words are hardwired into the two maps below, while $e$ is a part of the encoding. For a key $k$ and a slot $\beta$, let $\ell(k,g,\beta)\in\obfK^C$ have the entry $\obfLab(k[g])(\xi,\beta_\xi)$ at the cell $\xi$.

\begin{construction}\label{pke-from-small-obfuscator:obf:con:path}
The map $\Enc(a)$ draws $e\in(\F^{m_1})^\obfA$, $k\in\obfK$, $\tau\in\obfK^6$, $\rho\in\F^{\Gamma_0}$ and outputs
\[e,\qquad\ell_0=\bigl(\ell(k,g,\beta(g;e))\bigr)_{g\in\obfA},\qquad\Theta_0=\Obf\bigl(\obfD(0,a,\obfw k,\tau);\rho\bigr).\]
The map $\Read((e,\ell_0,\Theta_0),z)$ computes pairs $(\ell_{i+1},\Theta_{i+1})$ for $i=0,\dots,d-1$. Let $b=z_i$, $y_g=\Eval(\Theta_i,(b,g))$ and $p_g=\obfPad_b(\ell_i(g))\in\obfP_1^C$. Read a prefix of $y_g$ as a family $\lambda_g\in\obfK^{C\times\F}$, and also a prefix as a value $\Upsilon_g$ of $\Gb_1$. Put
\[\ell_{i+1}(g)_\xi=\lambda_g(\xi,\beta(g;e)_\xi)+p_g(\xi)^\flat,\quad W_j=\Ev_1\bigl(\beta((i,j);e),\,p_{(i,j)},\,\Upsilon_{(i,j)}\bigr),\quad\Theta_{i+1}=\Ev_0(0,0,W).\]
The output consists of the first $\sigma'$ bits of $\Eval(\Theta_d,0)$. (The strings $\ell_{i+1}(g)$ for layers up to $i$ do not affect the output.)
\end{construction}

\begin{proof}[Proof of Theorem~\ref{pke-from-small-obfuscator:obf:thm:path}(a),(c)]
(c) Small numbers are bounded by fixed powers of $s\le2^l$. The programmable circuits and the projection $\prcode$ are written from the circuits in polynomial time. The map $\Enc$ performs one small computation for each address and uses the circuit for $\Obf$ once. The map $\Read$ makes, at each depth, $2^{l-1}$ calls of $\Eval$, a small computation for each address, and one call of $\Ev_0$; a final call to $\Eval$ gives the output. As $\pad_0$ has small local size, $\Ev_0$ uses a small number of gates for each gate of $\obfN_0$, by Lemma~\ref{pke-from-small-obfuscator:prelim:lem:gb}(d). There are $2^{l-1}m_1+7N+2^w$ coins, and an encoding has $2^{l-1}(m_1+|C|N)$ bits besides $\Theta_0$, which has at most $M$ bits.

(a) Fix the coins and $z$. Let $a_i=a[z_0\cdots z_{i-1}]$ and $(k^0,\tau^0,\rho^0)=(k,\tau,\rho)$. For $i<d$ let $k^{i+1},\varsigma^{i+1}$ be the entries $k_b,\varsigma_b$ of $\tau^i$ for $b=z_i$, let $\zeta^{i+1}=(i+1,a_{i+1},\obfw{k^{i+1}},\varsigma^{i+1})$, let $\tau^{i+1}$ be the first part of $\obfExp(\varsigma^{i+1})$, and let $\rho^{i+1}=\rho(\zeta^{i+1})$. Put $\obfD^i=\obfD(i,a_i,\obfw{k^i},\tau^i)$, so $\obfD^{i+1}=\obfD(\zeta^{i+1})$.

We show by induction that $\Theta_i=\Obf(\obfD^i;\rho^i)$, and that $\ell_i(g)=\ell(k^i,g,\beta(g;e))$ for all $g$ of layer at least $i$. Let this hold for some $i<d$. Then $y_g$ is the entry of the truth table of $\obfD^i$ at $(b,g)$, and for $g$ of layer at least $i$ the family $p_g$ consists of the entries of $p=\obfPad_b(\obfLab(k^i[g]))$ at the pairs $(\xi,\beta(g;e)_\xi)$. If the layer exceeds $i$, then $\lambda_g=\obfLab(k^{i+1}[g])+p^\flat$, which gives the claim on $\ell_{i+1}(g)$. For $g=(i,j)$ the threshold is $0$, so Lemma~\ref{pke-from-small-obfuscator:prelim:lem:gb}(a) and~\eqref{pke-from-small-obfuscator:obf:eq:U} give $W_j=V((0,0,\zeta^{i+1},j);\obfwi_j,e_g)=W(\zeta^{i+1})_j$. Apply~\eqref{pke-from-small-obfuscator:obf:eq:W}.

Finally, the truth table of $\obfD^d$ is the constant $\Out(a_d)$.
\end{proof}

\subsection{Security}\label{pke-from-small-obfuscator:obf:sec:pathsec}

During the switch of one small garbling, half of its input labels must be unavailable to the evaluator. But the key to those labels is in the parent's program, and its truth table lists them, encrypted under the parent's own labels. This continues all the way to the root, so the first thing each switch does is puncture the label keys at one address in all the ancestors. Definition~\ref{pke-from-small-obfuscator:obf:def:ctx} and Lemmas~\ref{pke-from-small-obfuscator:obf:lem:iso} and~\ref{pke-from-small-obfuscator:obf:lem:ext} organize this so that the loss of one switch is only linear in the depth. They are followed by Lemma~\ref{pke-from-small-obfuscator:obf:lem:switch}, which switches one small garbling, and Lemma~\ref{pke-from-small-obfuscator:obf:lem:level}, which descends one level.

Assume the hypotheses of Theorem~\ref{pke-from-small-obfuscator:obf:thm:path}(b), and let $n_0$ be a small number that bounds $|\Gamma_1|$ and the output lengths of all Blum--Micali generators in the construction. Let $L=2^ls_0$, where $s_0\ge64(l+5)(c_1+1)n_0$ is a small number, chosen large enough that the finitely many circuit sizes claimed below to be at most $L$ satisfy this bound. Each of these circuits uses the circuit for $\Obf$ at most once and performs a small computation for each address. We set
\[S_1=S'+(d+2)L,\qquad\eps_1=L^2\eps,\qquad\eps_2=(|C|+3)\,\eps_1 .\]
Given a slot $\beta$ and families $p,\bar p$ on $C$, we denote by $\obfpl p{\bar p}\beta$ the family on $C\times\F$ with $p(\xi)$ at $(\xi,\beta_\xi)$ and $\bar p(\xi)$ at $(\xi,\bar\beta_\xi)$. If $\Theta$ is a string of the output length of $\Obf$, let $\widetilde W(\Theta;\varrho)=\Sim_0(\varrho;0,0,\Theta)$, where $\varrho$ are the coins of the simulation. Once $\varrho$ is fixed, this expression is a $1$-local function of $\Theta$.

\begin{lemma}[Security of the components]\label{pke-from-small-obfuscator:obf:lem:parts}
For large $\obfe3$ the maps $\obfLab,\obfPad,\obfCoin,\obfMsk$ are $(S_1,\eps_1)$-pseudorandom, and the following hold with uniform $k,k',\omega,\bar p,\varsigma,\tau,\rho,\varrho$:
\begin{align}
\Obf(\obfd;\rho)&\ind{S_1}{\eps_1}\Obf(\obfd';\rho)&&\text{if $\obfd,\obfd'$ have the same truth table,}\label{pke-from-small-obfuscator:obf:eq:io}\\
(\obfp kg,\,k[g])&\ind{S_1}{\eps_1}(\obfp kg,\,k')&&\text{for all }g,\label{pke-from-small-obfuscator:obf:eq:punc}\\
\Gb_1(\omega;\obfh,\obfpl p{\bar p}\beta)&\ind{S_1}{\eps_1}\Gb_1(\omega;\obfh',\obfpl p{\bar p}\beta)&&\text{for all $p$, if }V(\obfh;\beta)=V(\obfh';\beta),\label{pke-from-small-obfuscator:obf:eq:in}\\
W\bigl((i,a,\hat k,\varsigma)\bigr)&\ind{S_1}{\eps_1}\widetilde W\bigl(\Obf(\obfD(i,a,\hat k,\tau);\rho);\varrho\bigr)&&\text{for all }i,a,\hat k.\label{pke-from-small-obfuscator:obf:eq:out}
\end{align}
\end{lemma}
\begin{proof}
For large $\obfe3$ the hypothesis $(S'+1)B\le S$ gives $(S_1+2L)s_0\le S$. All Blum--Micali generators in the construction have size $c'=n_0c_1$ and are $(S-c',n_0\eps)$-pseudorandom. The words of the GGM generators have length $r\le l+4$, and $S''=S_1+L$ satisfies $S''+(2S''+1)rc'+c'\le(S''+1)s_0\le S$. So by Lemma~\ref{pke-from-small-obfuscator:prelim:lem:ggm} the GGM generators are $(S'',2^{l+5}n_0\eps)$-pseudorandom, and $2^{l+5}n_0\le L$.

Relation~\eqref{pke-from-small-obfuscator:obf:eq:io} is the security of $\Obf$. For~\eqref{pke-from-small-obfuscator:obf:eq:punc}, apply Lemma~\ref{pke-from-small-obfuscator:obf:lem:punct} to $(\Co(k,g),k[g])$ and append an independent $k'$. Project onto the punctured state and either the leaf key or $k'$. In the uniform experiment the two projections have the same law, since the punctured state is determined by the address and the co-path. Each comparison costs at most $ln_0\eps$. In~\eqref{pke-from-small-obfuscator:obf:eq:in} each side is within $n_0^2\eps$ of the same simulation, by Lemma~\ref{pke-from-small-obfuscator:prelim:lem:gb}(b).

For~\eqref{pke-from-small-obfuscator:obf:eq:out} replace $\obfExp(\varsigma)$ by a uniform pair $(\tau,\varsigma')$ and then $\obfRnd(\varsigma')$ by a uniform triple $(\rho,\omega,\mathsf z)$; each time $W$ is computed by $L$ gates. Fix $\tau,\rho$ and apply Lemma~\ref{pke-from-small-obfuscator:prelim:lem:gb}(b) to $\obfN_0$. The advantage is at most $(2+2^w)L\eps\le\eps_1$.
\end{proof}

A \emph{view} is a string of the length of $\Enc(a)$. When comparing random views, we abbreviate $\ind{S'}\eta$ to $\approx_\eta$. After the garblings at depths less than $i$ on the path have been simulated, the view is computed from three objects: the obfuscation $\Theta$ at the node of depth $i$, the string $e$, and the key $k$ for the labels of this node. In the definition below we formalize both this computation and the induction invariant, according to which, at any single address not yet used, the computation requires only the labels of the actual bits.

\begin{definition}\label{pke-from-small-obfuscator:obf:def:ctx}
A \emph{context of depth $i$, size $A$ and loss $\eta$} is a family $\Phi=(\Phi^k)_{k\in\obfK}$ of probabilistic circuits $\Phi^k(\Theta,e)$ of size $A$ that output views and draw their coins from a common set, such that the following holds. For every address $g^*$ of layer at least $i$ and every slot $\beta^*$ there is a probabilistic circuit $\Psi(\hat k,\ell,\Theta,e)$ of size $A$ with
\[\Phi^k(\Theta,e)\ \approx_\eta\ \Psi\bigl(\obfp k{g^*},\,\ell(k,g^*,\beta^*),\,\Theta,\,e\bigr)\qquad\text{for all $k,\Theta$ and all $e$ with }\beta(g^*;e)=\beta^* .\]
\end{definition}

A context of depth $i$ can be thought of as simulating the garblings at the depths less than $i$ on the path. While the circuit $\Psi$ reads the punctured key and the labels as inputs, the key $k$ is hardwired into $\Phi^k$ and is fixed whenever a reduction runs $\Phi^k$. Because distinguishers act directly on views, all losses in advantage are measured against the same size $S'$. As a result, size and loss grow additively with the depth.

The family $\Phi_0^k(\Theta,e)=(e,(\ell(k,g,\beta(g;e)))_g,\Theta)$ is a context of depth $0$, size $L$ and loss $0$. Indeed, by~\eqref{pke-from-small-obfuscator:obf:eq:keys}, the circuit $\Psi$ can take $\ell$ at $g^*$ and use $\hat k(g)$ for $k[g]$ at the other addresses.

In the next four lemmas and in Definition~\ref{pke-from-small-obfuscator:obf:def:ext}, $\Phi$ is a context of depth $i<d$, size $A\le dL$ and loss $\eta$. We can apply Lemma~\ref{pke-from-small-obfuscator:obf:lem:parts} because in every reduction the view is computed by at most $2L$ gates followed by $\Phi^k$ or $\Psi$. A \emph{body} is a pair $\Lambda=(\chi_0,\chi_1)$ of records, and $\Lambda[\hat k]$ denotes the core $(i,0,\hat k,\chi_0,\chi_1)$. Two bodies $\Lambda,\Lambda^\circ$ \emph{coincide off $g^*$} if $\obfEnt(i,\chi_b,g,p)=\obfEnt(i,\chi^\circ_b,g,p)$ for all $b,p$ and all $g\ne g^*$.

\begin{lemma}[Isolating one address]\label{pke-from-small-obfuscator:obf:lem:iso}
Let $g^*$ have layer at least $i$, let $\beta^*$ be a slot and $\Psi$ the circuit of Definition~\ref{pke-from-small-obfuscator:obf:def:ctx}. For $k\in\obfK$ and $\ell\in\obfK^C$ put
\[\Xi^{k,\ell}(\Lambda^\circ,\obfov,e)=\Psi\bigl(\obfp k{g^*},\ \ell,\ \Obf\bigl((\Lambda^\circ[\obfp k{g^*}],g^*,\obfov)\bigr),\ e\bigr),\]
a probabilistic circuit of size $A+M$ in $(\Lambda^\circ,\obfov,e)$. Fix bodies $\Lambda=(\chi_0,\chi_1)$ and $\Lambda^\circ$ that coincide off $g^*$, and fix $e$ with $\beta(g^*;e)=\beta^*$. Then for uniform $k$, $\ell$ and $\bar p_0,\bar p_1\in\obfP_1^C$
\[\Phi^k\bigl(\Obf(\Lambda[\obfw k]),e\bigr)\ \approx_{\eta+\eps_2}\ \Xi^{k,\ell}(\Lambda^\circ,\obfov,e),\qquad\obfov_b=\obfEnt\bigl(i,\chi_b,g^*,\obfpl{\obfPad_b(\ell)}{\bar p_b}{\beta^*}\bigr).\]
\end{lemma}
\begin{proof}
Fix $k$ and the coins of $\Obf$, and pass from $\Phi^k$ to $\Psi(\obfp k{g^*},\ell(k,g^*,\beta^*),\cdot,e)$, with loss $\eta$. Put $\lambda=\obfLab(k[g^*])$ and $\obfov_b=\obfEnt(i,\chi_b,g^*,\obfPad_b(\lambda))$, the entry of the truth table of $\Lambda[\obfw k]$ at $(b,g^*)$. By~\eqref{pke-from-small-obfuscator:obf:eq:keys} the datum $(\Lambda^\circ[\obfp k{g^*}],g^*,\obfov)$ has the same truth table as $\Lambda[\obfw k]$. Average the first comparison over the coins of $\Obf$. With $k$ still fixed, use~\eqref{pke-from-small-obfuscator:obf:eq:io} to replace the obfuscation of the original datum by that of the modified datum. Then average over $k$.

The view is now computed from $\obfp k{g^*}$ and $k[g^*]$, and it depends on the second string only through $\lambda$. Replace it by a uniform key, using~\eqref{pke-from-small-obfuscator:obf:eq:punc}, and then replace $\lambda$ by a uniform family $\obfpl\ell{\bar\ell}{\beta^*}$. The key $\bar\ell(\xi)$ occurs only in $\obfPad(\bar\ell(\xi))$. Replace these $|C|$ strings by uniform pairs $(\bar p_0(\xi),\bar p_1(\xi))$, one at a time.
\end{proof}

For $\mathsf v\in(\F^{m_1})^{\Gamma_0}$, let $e[\mathsf v]$ be $e$ with $\mathsf v_j$ at the address $(i,j)$, $j\in\Gamma_0$. We define $\chi^*(\hat k',q,\mu)=((0,0,\hat k',0),\obfw q,\mu,2^w)$ for $\hat k'\in\obfKh$ and keys $q,\mu$. This record does not contain the state or the remaining randomness of the child; all garbled gates are obtained by decrypting the slots.

\begin{definition}\label{pke-from-small-obfuscator:obf:def:ext}
Let $b\in\F$, and let $a^\circ$ be a state. The \emph{extension} $\Phi'$ of $\Phi$ by $(b,a^\circ)$ draws keys $k,q,\mu,k^\circ,\varsigma^\circ,q^\circ$, coins $\rho,\varrho$ and the coins of $\Phi$, and outputs
\[\Phi'^{\,k'}(\Theta',e)=\Phi^k\Bigl(\Obf(\Lambda[\obfw k];\rho),\ e\bigl[\widetilde W(\Theta';\varrho)+\obfMsk(\mu)\bigr]\Bigr),\]
where $\Lambda$ has the records $\chi_b=\chi^*(\obfw{k'},q,\mu)$ and $\chi_{\bar b}=\obfrec(i+1,a^\circ,k^\circ,\varsigma^\circ,q^\circ)$.
\end{definition}

\begin{lemma}\label{pke-from-small-obfuscator:obf:lem:ext}
The extension is a context of depth $i+1$, size $A+L$ and loss $\eta+\eps_2$.
\end{lemma}
\begin{proof}
For fixed coins and fixed $k'$ the first argument of $\Phi^k$ is constant, and the second, $e'$, is a $1$-local function of $(\Theta',e)$.

Let $g^*$ have layer at least $i+1$, and let $\beta(g^*;e)=\beta^*$; then also $\beta(g^*;e')=\beta^*$. Fix $k',\Theta',e$ and all coins but $k,\rho$ and those of $\Phi$. Let $\Lambda^\circ$ be $\Lambda$ with $\hat k'=\obfp{k'}{g^*}$ in place of $\obfw{k'}$. The threshold of $\chi_b$ is $2^w$, so its seed enters $\obfEnt(i,\chi_b,g,\cdot)$ only through the value of its key at $g$. Hence $\Lambda$ and $\Lambda^\circ$ coincide off $g^*$, and Lemma~\ref{pke-from-small-obfuscator:obf:lem:iso} applies. The layer of $g^*$ is not $i$, so
\[\obfov_b=\obfLab(k'[g^*])+\obfpl{\obfPad_b(\ell)^\flat}{\bar p_b^\flat}{\beta^*}.\]
The entries at the pairs $(\xi,\beta^*_\xi)$ form the family $\ell^++\obfPad_b(\ell)^\flat$ with $\ell^+=\ell(k',g^*,\beta^*)$. The other entries are uniform and independent of everything else, as $\bar p_b$ occurs nowhere else. So $\obfov_b$ may be replaced by $\obfpl{\ell^++\obfPad_b(\ell)^\flat}{\bar p_b^\flat}{\beta^*}$ without changing the distribution, and $\obfov_{\bar b}$ does not depend on $k'$.

Let $\Psi'(\hat k',\ell^+,\Theta',e)$ draw all coins and output $\Xi^{k,\ell}(\Lambda^\circ,\obfov,e')$. For fixed coins, $(\Lambda^\circ,\obfov,e')$ is a $1$-local function of the input of $\Psi'$. In both $\Phi'$ and $\Psi'$, any input negation can be incorporated into the gates reading that bit. A negated bit read directly as an output costs at most one extra gate. The view has length at most $2^{l-1}(m_1+|C|N)+M$, so our choice of $s_0$ covers these gates together with the $M$ gates of $\Obf$ within $L$. Thus both circuits have size at most $A+L$.
\end{proof}

\begin{lemma}[Switching one gate]\label{pke-from-small-obfuscator:obf:lem:switch}
Fix $b$, a record $\chi_{\bar b}$, a seed $\zeta$, a key $\mu$, and $e$ with $e_{(i,j)}=W(\zeta)_j+\obfMsk(\mu)_j$ for all $j$. For $\vartheta\le2^w$ and $\hat q\in\obfKh$ let $\Lambda_\vartheta(\hat q)$ be the body with the records $\chi_b=(\zeta,\hat q,\mu,\vartheta)$ and $\chi_{\bar b}$. Then for $j<2^w$ and uniform $k,q$
\[\Phi^k\bigl(\Obf(\Lambda_j(\obfw q)[\obfw k]),e\bigr)\ \approx_{\eta'}\ \Phi^k\bigl(\Obf(\Lambda_{j+1}(\obfw q)[\obfw k]),e\bigr),\qquad\eta'=2(\eta+\eps_2)+5\eps_1 .\]
\end{lemma}
\begin{proof}
Let $g^*=(i,j)$, $\beta^*=\beta(g^*;e)$ and $\Lambda^\circ=\Lambda_j(\obfp q{g^*})$. For fixed $q$ both bodies in the statement coincide with $\Lambda^\circ$ off $g^*$, by~\eqref{pke-from-small-obfuscator:obf:eq:keys} and because $j'<j$ and $j'<j+1$ are equivalent for $j'\ne j$. By Lemma~\ref{pke-from-small-obfuscator:obf:lem:iso} each side can be replaced by $\Xi^{k,\ell}(\Lambda^\circ,\obfov,e)$ with loss $\eta+\eps_2$. The two sides have the same entry $\obfov_{\bar b}$, which depends neither on $q$ nor on $\bar p_b$, and
\[\obfov_b=\Gb_1\bigl(\obfCoin(q[g^*]);\,\obfh,\,\obfpl{\obfPad_b(\ell)}{\bar p_b}{\beta^*}\bigr)\]
with $\obfh=(0,0,\zeta,j)$ on the left and $\obfh=(1,\obfMsk(\mu)_j,0,0)$ on the right. On each side replace $q[g^*]$ by a uniform key, using~\eqref{pke-from-small-obfuscator:obf:eq:punc}, and then the value of $\obfCoin$ by uniform coins $\omega$. Now $\omega$ and $\bar p_b$ occur in $\obfov_b$ only. By~\eqref{pke-from-small-obfuscator:obf:eq:U} and the hypothesis on $e$, the value $V(\obfh;\beta^*)$ is $W(\zeta)_j$ on both sides. Apply~\eqref{pke-from-small-obfuscator:obf:eq:in}.
\end{proof}

For any context $\Phi$, any $i\le d$ and a state $a$ let $H(\Phi,i,a)=\Phi^k(\Obf(\obfD(i,a,\obfw k,\tau)),e)$ with uniform $k,\tau,e$.

\begin{lemma}[Induction step]\label{pke-from-small-obfuscator:obf:lem:level}
Let $a$ be a state, $b\in\F$, and let $\Phi'$ be the extension of $\Phi$ by $(b,a[\bar b])$. With $\eta'$ as in Lemma~\ref{pke-from-small-obfuscator:obf:lem:switch},
\[H(\Phi,i,a)\ \approx_{2^w\eta'+4\eps_1}\ H(\Phi',i+1,a[b]).\]
\end{lemma}
\begin{proof}
With the entries $k_b,\varsigma_b,q_b$ of $\tau$ put $k'=k_b$, $q=q_b$ and $\zeta=(i+1,a[b],\obfw{k'},\varsigma_b)$, and let $\chi_{\bar b}$ be the record of $\obfD(i,a,\obfw k,\tau)$ for $\bar b$.
\begin{enumerate}[label=(\arabic*),itemsep=1pt,topsep=3pt]
\item Replacing $e$ by $e[W(\zeta)+\mathsf v]$ with a uniform $\mathsf v$ does not change the distribution. Replace $\mathsf v$ by $\obfMsk(\mu)$ for a new uniform key $\mu$.
\item As $i\ne d$, the truth table of the core does not depend on its entry $y$, and at the threshold $0$ it does not depend on the mask key. So it is the truth table of $\Lambda_0(\obfw q)[\obfw k]$, with the bodies of Lemma~\ref{pke-from-small-obfuscator:obf:lem:switch}. Apply~\eqref{pke-from-small-obfuscator:obf:eq:io}.
\item The strings $\zeta,\mu,\chi_{\bar b}$ and the second argument of $\Phi^k$ do not depend on $k$ and $q$. Fix them and apply Lemma~\ref{pke-from-small-obfuscator:obf:lem:switch} for $j=0,\dots,2^w-1$.
\item At the threshold $2^w$ the truth table does not change if $\chi_b$ is replaced by $\chi^*(\obfw{k'},q,\mu)$. Apply~\eqref{pke-from-small-obfuscator:obf:eq:io}.
\item Now $\varsigma_b$ occurs in $W(\zeta)$ only. By~\eqref{pke-from-small-obfuscator:obf:eq:out} replace $W(\zeta)$ by $\widetilde W(\Theta';\varrho)$, where $\Theta'$ is an obfuscation of $\obfD(i+1,a[b],\obfw{k'},\tau')$ with uniform $\tau'$ and uniform coins.
\end{enumerate}
The result is $H(\Phi',i+1,a[b])$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pke-from-small-obfuscator:obf:thm:path}(b)]
Let $a,a'$ agree off the path to $z$, and put $a_i=a[z_0\cdots z_{i-1}]$, $a'_i=a'[z_0\cdots z_{i-1}]$. For $i<d$ let $\Phi_{i+1}$ be the extension of $\Phi_i$ by $(z_i,a[\obfsib zi])$. Since $a[\obfsib zi]=a'[\obfsib zi]$, these contexts are the same for $a$ and $a'$. By Lemma~\ref{pke-from-small-obfuscator:obf:lem:ext}, $\Phi_i$ has depth $i$, size $(i+1)L$ and loss $i\eps_2$.

We have $\Enc(a)=H(\Phi_0,0,a)$, and $d$ applications of Lemma~\ref{pke-from-small-obfuscator:obf:lem:level} lead to $H(\Phi_d,d,a_d)$; the same holds for $a'$. The cores of depth $d$ have the constant truth table $\Out(a_d)=\Out(a'_d)$, so $H(\Phi_d,d,a_d)\approx_{\eps_1}H(\Phi_d,d,a'_d)$ by~\eqref{pke-from-small-obfuscator:obf:eq:io}, as $S'+(d+1)L\le S_1$. The total advantage is at most $2d\,(2^w(2d\eps_2+5\eps_1)+4\eps_1)+\eps_1$, which is at most $B\eps$ for large $\obfe3$.
\end{proof}

\clearpage\endgroup

\section{Construction of the obfuscator from compression}\label{pke-from-three-xors:sec:obf}

We encode the truth table by tables of cell programs. A common random string makes the compressing obfuscator perfectly correct for every choice of its coins, except on a small set of common strings. The path construction then extends the input length.

For circuits with $t$ input bits, the final reduction compares adjacent thresholds for all $2^t$ possible inputs. We keep this factor $2^t$ explicit in the advantage bound, separately from the polynomial overhead of the preceding steps.

\subsection{Statements}\label{pke-from-three-xors:obf:sec:state}

The hypothesis is that the compression more than offsets every overhead of the two steps. The combined overhead is a fixed power $Y$ of the small parameters.

\begin{definition}\label{pke-from-three-xors:obf:def:data}
\emph{Compression data} consist of a compression scheme with rows $W=\F^{n_1}$, columns $I=\F^{n_2}$ and sizes $(Z_0,Z_1,Z_2)$, a map $G\colon\F^N\to\F^{N+1}$, $N\ge1$, with ABPs of size $c_G$, natural numbers $m,T,J$ and $\Delta\ge1$, and a real number $\nu\ge0$. Put $l=m+n_1+n_2$, and for a number $k$ put
\[Y=(l+N+c_G+\Delta+T+J+2)^k,\qquad Q=(2^l+Z_2)^k .\]
The data \emph{have margin $k$} if
\begin{equation}\label{pke-from-three-xors:obf:eq:room}Y\nu\le1\qquad\text{and}\qquad Y\,(Z_0+2^mZ_1+1)\le2^l .\end{equation}
They are \emph{correct} if the compression scheme is $(\Delta,\nu)$-correct, and \emph{$(S,\eps)$-secure} if the compression scheme is $(S,\eps)$-secure and $G$ is $(S,\eps)$-pseudorandom.

Together with the data we fix a \emph{written form}. It consists of circuits of the stated sizes for $\aux,\make,\good,\rd$, ABPs of size $c_G$ for the bits of $G$, the lengths of all strings, and the numbers $n_1,n_2,Z_0,Z_1,Z_2,N,c_G,\Delta,m,T,J$.
\end{definition}

The second condition in~\eqref{pke-from-three-xors:obf:eq:room} says that a compressed encoding is computed with fewer gates than its table has entries, $YZ_1\le2^{n_1+n_2}$, and that the cost $Z_0$ of processing the seed is amortized over $2^m$ tables that share this seed. The number $T$ is a bound on the size parameters of the circuits to be obfuscated. The schemes below read a common random string $\varpi$. For correct data, this string fails to be good, in the sense of the theorems below, with probability at most $2^{-J}$. The map $\coin$ is not evaluated by these schemes and is not part of the written form.

In the terminology of Section~\ref{pke-from-three-xors:sec:block}, circuits are \emph{written from} certain objects in a stated time if one fixed algorithm, the same for all values of the parameters, outputs their lists (Definition~\ref{pke-from-three-xors:prelim:def:ptime}) from these objects in this time. The lengths of the arguments and values of a circuit are recorded here as part of its list.

\begin{theorem}[Obfuscation]\label{pke-from-three-xors:obf:thm:io}
There is a number $k$ with the following property. Let compression data have margin $k$, and let $t,s\le T$. There are $q\le Q$, obfuscators $\Obf_\varpi$ for $(t,s)$ with sizes $(Q,Q)$, $\varpi\in\F^q$, whose lengths do not depend on $\varpi$, and a set of good strings $\varpi$ such that:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=3pt]
\item if the data are correct, all $\varpi$ but a fraction $2^{-J}$ are good;
\item for good $\varpi$ the obfuscator $\Obf_\varpi$ is perfectly correct;
\item if the data are $(S,\eps)$-secure and $(S'+1)Q\le S$, then every $\Obf_\varpi$ is $(S',2^tQ\eps)$-secure;
\item in time polynomial in $Q$, the number $q$ and the lengths are computed from the written form of the data, $t$ and $s$, and circuits of size $Q$ for the two maps of $\Obf_\varpi$ are written from these and $\varpi$.
\end{enumerate}
\end{theorem}

In this theorem, $q$ and the set of good strings are functions of the written form of the data. The obfuscator depends on the written form, on $\varpi$ and on $t,s$. The values of $\nu,S,S',\eps$ have no effect on any of these objects.

Only the loss in security, not the size $Q$ of the obfuscator, grows with $2^t$.

\paragraph{Conventions.}
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item The exponents $\obfe0,\dots,\obfe6$ are absolute constants, and each statement is also true for all larger values of its exponent.
\item Maps that are given with sizes are accompanied by a fixed choice of circuits or ABPs of these sizes. The objects we construct may depend on this choice, and statements about the time needed to write circuits refer to it.
\item The key length is $N$ in all garblings (Construction~\ref{pke-from-three-xors:prelim:con:gb}). The elements of the space $\mathcal P$ of that construction are one-time pads and are called \emph{pads} in this section. The pads of Definition~\ref{pke-from-three-xors:pads:def:pad} are not used here.
\item The complement of a bit $b$ is $\bar b=1+b$. Words are strings indexed by $0,1,2,\dots$, and $pp'$ is the concatenation of words. Words of a fixed length are also read as numbers, with the most significant bit first.
\item In every hybrid step below, all coins are fixed except those of one string, the string is replaced by an indistinguishable one, and a circuit computes the view of the distinguisher from it (Lemma~\ref{pke-from-three-xors:prelim:lem:ind}). We specify the string each time and bound the size of the circuit unless the bound is evident. Coins not shown in the notation are uniform.
\item We refer to compression data only in Sections~\ref{pke-from-three-xors:obf:sec:compress} and~\ref{pke-from-three-xors:obf:sec:proofs}, and reuse their symbols in the other subsections.
\end{itemize}

\subsection{Local encodings of circuits}\label{pke-from-three-xors:obf:sec:loc}

To suit cell programs, which can apply only the polynomial $\gamma$, we need a $\gamma$-local randomized encoding (Section~\ref{pke-from-three-xors:prelim:sec:enc}) of an arbitrary circuit. We adopt the encoding of Applebaum, Ishai and Kushilevitz~\cite{AIK06}, who garble the circuit and then encode the garbling perfectly. Our generator stretches by only one bit. We accommodate this by encrypting under chains of independent keys, which keeps each bit of the garbling simple.

\begin{lemma}\label{pke-from-three-xors:obf:lem:loc}
There is $\obfe0$ with the following property. Let $g\colon\F^b\to\F^{b'}$ have size $s$, let $G\colon\F^N\to\F^{N+1}$ have ABPs of size $c_G$, and let $Y_0=(b+b'+s+N+c_G+2)^{\obfe0}$. There are $r_0,\ell_0$ with $r_0+\ell_0\le Y_0$, a $\gamma$-local map $\Enc_0\colon\F^b\times\F^{r_0}\to\F^{\ell_0}$ and a map $\Dec_0$ of size $Y_0$ with $\Dec_0(\Enc_0(x;\varrho))=g(x)$ for all $x,\varrho$. If $G$ is $(S,\eps)$-pseudorandom, $S'+Y_0\le S$ and $g(x)=g(x')$, then $\Enc_0(x)\ind{S'}{Y_0\eps}\Enc_0(x')$. The arguments of the output bits of $\Enc_0$ and a circuit for $\Dec_0$ are written in time polynomial in $Y_0$ from a circuit for $g$ and ABPs for $G$.
\end{lemma}
\begin{proof}
Write $G=(G_0,G_1)$; it has size $c_1=(N+1)(c_G+1)^2(N+3)$ by Lemma~\ref{pke-from-three-xors:prelim:lem:abp}(d). Decreasing $s$ if necessary, we may assume that the circuit for $g$ has exactly $s$ gates.

\emph{Step 1: garbling.} By Lemma~\ref{pke-from-three-xors:prelim:lem:net} take a programmable circuit with $b+s+b'$ gates $\Gamma$ that computes $g$ from its hidden inputs and ignores its two public inputs. Pads have $L=8|\Gamma|(N+1)$ bits. Let $\Lambda=(\Lambda_{j,\alpha})$, $j\in\Gamma$, $\alpha\in\F$, be a family of elements of $(\F^N)^L$, and garble with the pad maps $\pad_{j,\alpha}=\prstr_{\Lambda_{j,\alpha}}$ of Lemma~\ref{pke-from-three-xors:prelim:lem:bm}. Put $E(x)=(\Lambda,\Gb(\omega;x,\mathsf z^\circ))$ with uniform $\Lambda,\omega$, where $\mathsf z^\circ(i,0)=0$ and the pads $\mathsf z^\circ(i,1)=\mathsf z_i$ are uniform. The map $\Ev(0,0,\cdot)$ recovers $g(x)$ from $E(x)$. It has polynomial size also with $\Lambda$ as an input, since $(\Lambda_{j,\alpha},k)\mapsto\pad_{j,\alpha}(k)$ has size $L(c_1+N)$. For fixed $\Lambda$ the pad maps are $(S-L(c_1+N),L\eps)$-pseudorandom, so by Lemma~\ref{pke-from-three-xors:prelim:lem:gb}(b) both $E(x)$ and $E(x')$ are within $|\Gamma|L\eps$ of the same simulation.

\emph{Step 2: reparametrization of the coins.} For a gate $j$ and a bit $e$ let $k_{j,0}^e,\dots,k_{j,L}^e$ be the chain that starts at the key $k_j^e$ of the garbling and satisfies $k^e_{j,\iota+1}=G_0(k^e_{j,\iota})+(\Lambda_{j,\pi_j+e})_\iota$. The map from $(\omega,\Lambda)$ to the bits $\pi_j$ and all chains is a bijection onto a space of strings, so we may take $\xi=(\pi,\text{chains},\mathsf z)$ as the coins of $E$. A bit of a pad $p_j^e$ is the value of $G_1$ at one key of a chain, and a bit of $\Lambda_{j,\alpha}$ is selected by $\pi_j$ from two bits of the form $G_0(k)+k'$. By Lemmas~\ref{pke-from-three-xors:prelim:lem:gb}(d) and~\ref{pke-from-three-xors:prelim:lem:abp}(a), $E$ has ABPs of size $4c_G+26$ in $(x,\xi)$.

\emph{Step 3: encoding.} Let $\Enc_0$ be the perfect randomized encoding of the map $(x,\xi)\mapsto E(x;\xi)$ by Lemma~\ref{pke-from-three-xors:prelim:lem:cubic}, with $\xi$ as a part of the coins, and let $\Dec_0$ apply its decoder and then $\Ev$. Lemma~\ref{pke-from-three-xors:prelim:lem:enc}(d) gives security with the advantage $2|\Gamma|L\eps$, and Remark~\ref{pke-from-three-xors:prelim:rem:eff} gives the last claim.
\end{proof}

\subsection{A compressing obfuscator}\label{pke-from-three-xors:obf:sec:compress}

Fix compression data and a number $s\ge1$. Our shorthand for compressed encodings is $\obfT(\varkappa,P;\rho)=\make(\aux(\varkappa),P;\rho)$. An input of a description $c\in\Desc(l,s,s)$ is read as a pair $(z,x)$ with $z\in\F^m$ and $x=(w,i)\in W\times I$. The truth table of $[c]$ splits correspondingly into $2^m$ \emph{slices}, each with entries indexed by $W\times I$.

At each point of a slice we place a randomized encoding of the value of $[c]$. Any one bit of these encodings, taken over the slice, is the table of a cell program and is published in compressed form. In sharing one seed, all the slices share the cost of its precomputation. For an independent uniform seed and uniform point, the probability of readability is at least $1/\Delta$. A uniform translation $u$ gives this guarantee for each fixed point. We repeat with fresh seeds and translations.

Apply Lemma~\ref{pke-from-three-xors:obf:lem:loc} to $G$ and the map
\[g\bigl((c,u,z,w),\,i\bigr)=[c]\bigl(z,(w,i)+u\bigr),\qquad u\in W\times I,\]
whose size is polynomial in $l+s$ by Lemma~\ref{pke-from-three-xors:prelim:lem:hardwire}. Let $\Enc_0,\Dec_0$ be the resulting maps, with $r_0$ coins and $\ell_0$ output bits. The bound $Y_0\ge r_0+\ell_0$ that the lemma states for these maps is at most a fixed power of $l+s+N+c_G+2$. If $\obfe0\ge2$, then $|c|+2l+3s+5\le Y_0$.

A family $\mathbf c=(c_{z,w})$ of descriptions, a point $u$ and maps $\omega_{z,h}\colon W\to\Omega$, $h\in[r_0]$, determine for each $z\in\F^m$ and $j\in[\ell_0]$ a cell program $P_{z,j}$ with $\delta=0$ and $\tau=0$. Its components with index $\varsigma\in[5]$ are defined by cases, depending on argument $\varsigma$ of bit $j$ of $\Enc_0$.
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item If the argument is a constant or a bit of $(c,u,z,w)$, then $d_\varsigma(w)$ is this bit for $c=c_{z,w}$.
\item If it is a bit of $i$, then $e_\varsigma(i)$ is this bit.
\item If it is the coin with index $h$, then $\omega_\varsigma=\omega_{z,h}$.
\end{itemize}
In each case the other two components with index $\varsigma$ are $0$. Since $\coin(0)=0$,
\begin{equation}\label{pke-from-three-xors:obf:eq:tab}
\tab(P_{z,j})(w,i)=\Enc_0\Bigl((c_{z,w},u,z,w),i;\ \bigl(\coin(\omega_{z,h}(w))(i)\bigr)_{h}\Bigr)_j .
\end{equation}
The programs are projections of $(\mathbf c,u,\omega)$. A \emph{sample} for $\mathbf c$ is the random string
\[V(\mathbf c)=\bigl(\varkappa,\ u,\ (\obfT(\varkappa,P_{z,j};\rho_{z,j}))_{z,j}\bigr)\qquad\text{with uniform }\varkappa,u,\omega,\rho .\]

\begin{construction}\label{pke-from-three-xors:obf:con:weak}
The string $\Obf(c)$ consists of $3\Delta$ independent samples for the constant family $c_{z,w}=c$. A sample is \emph{usable} at $(z,x)$ if $\good(\varkappa,x+u)=1$. The map $\Eval$ takes the first usable sample, applies $\rd(\varkappa,\cdot,x+u)$ to its $\ell_0$ compressed encodings with index $z$, and applies $\Dec_0$ to the resulting bits. It outputs $0$ if no sample is usable.
\end{construction}

The security proof changes the description one row at a time. A single row is short enough to be written into the programs in full. With the row written in, we can make its coins uniform.

\begin{proposition}\label{pke-from-three-xors:obf:prop:weak}
There is $\obfe1$ such that, with $Y_1=(l+s+N+c_G+\Delta+2)^{\obfe1}$ and $M_1=Y_1(Z_0+2^mZ_1+1)$:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=3pt]
\item the obfuscator of Construction~\ref{pke-from-three-xors:obf:con:weak} has sizes $(M_1,M_1+Y_1Z_2)$, and such circuits are written from the written form of the data and $s$ in time polynomial in $M_1+Z_2$;
\item if the data are correct and $Y_1\nu\le1$, it has error $1/4$;
\item if the data are $(S,\eps)$-secure and $S'+M_1\le S$, it is $(S',2^lY_1\eps)$-secure.
\end{enumerate}
\end{proposition}
\begin{proof}
Take $\obfe1$ with $Y_1\ge 20\Delta Y_0$. Note that $|I|$ and $|W||\omega|$ are at most $|P|\le Z_1$, and $Z_1\ge1$.

(a) A sample is computed by one copy of the circuit for $\aux$ and $2^m\ell_0$ copies of the circuit for $\make$, connected by projections. The total number of its gates, coins and output bits is at most $2Z_0+2l+2^m(r_0+\ell_0)Z_1$. We multiply by $3\Delta$ and add $|c|$. For each sample, $\Eval$ computes $x+u$, selects the compressed encodings with index $z$ using $2^m(m+2\ell_0Z_1)$ gates (Lemma~\ref{pke-from-three-xors:prelim:lem:circ}(d)), runs $\good$, $\ell_0$ copies of $\rd$ and $\Dec_0$, and uses $3s+2$ gates to keep the first usable result.

(b) Fix $c,z,x$. The pair $(\varkappa,x+u)$ of a sample is uniform, so a sample is usable with probability at least $1/\Delta$, and the probability that no sample is usable is at most $(1-1/\Delta)^{3\Delta}\le\exp(-3)<1/8$. Fix the strings $\varkappa,u,\omega$ of all samples; they determine the first usable sample, if there is one. One of its $\ell_0$ decoded bits is wrong with probability at most $\ell_0\nu\le1/8$ over $\rho$. If none is wrong, then by~\eqref{pke-from-three-xors:obf:eq:tab} at the point $x+u$ the map $\Dec_0$ returns $[c](z,x+u+u)$.

(c) Let $[c]=[c']$. We show $V(\mathbf c)\ind{S'}{3|I|Y_0\eps}V(\mathbf c')$ for families with values in $\{c,c'\}$ that differ at a single index $(z^*,w^*)$. This suffices: there are $2^{m+n_1}$ indices and $3\Delta$ independent samples, and $9\Delta Y_0\le Y_1$.

Put $\omega^*_h=\omega_{z^*,h}(w^*)$, and fix $u$ and all other values of the maps $\omega_{z,h}$. For $\tau\in\F^I$ let $P_j[\tau]$ be the program that arises from $P_{z^*,j}$ by putting $\delta=[w=w^*]$, taking $\tau$ as the last component, and setting all $\omega_\varsigma(w^*)$ and $d_\varsigma(w^*)$ to $0$. It does not depend on $\omega^*$, and it is the same for $\mathbf c$ and $\mathbf c'$. The following steps are carried out on both sides; $c^*$ is the description at $(z^*,w^*)$.

\emph{Step 1: hardwire the row into the programs.} Let $\tau_j$ be the row $w^*$ of $\tab(P_{z^*,j})$. The programs $P_{z^*,j}$ and $P_j[\tau_j]$ have the same table and do not depend on $\varkappa$. For $j=1,\dots,\ell_0$, fix $\omega^*$ and the coins of the other compressed encodings, and replace the first program by the second, using~\eqref{pke-from-three-xors:block:eq:text}. The other compressed encodings are computed from $\varkappa$ by $Z_0+2^m\ell_0Z_1$ gates.

\emph{Step 2: make the coins of the row uniform.} Now the sample depends on $\omega^*_h$ only through $\coin(\omega^*_h)$, on which the strings $\tau_j$ depend by~\eqref{pke-from-three-xors:obf:eq:tab}. For $h=1,\dots,r_0$ replace $\coin(\omega^*_h)$ by a uniform string, using~\eqref{pke-from-three-xors:block:eq:coin}. The sample is computed from it by $4\ell_0|I|+\ell_0Z_1$ gates.

\emph{Step 3: switch the description.} Now $(\tau_j(i))_j=\Enc_0((c^*,u,z^*,w^*),i;\varrho_i)$ with independent uniform $\varrho_i$, $i\in I$. The map $g$ has the same value at the inputs of the two sides. Apply Lemma~\ref{pke-from-three-xors:obf:lem:loc} to one column at a time; the sample is computed from the encoding by $\ell_0Z_1$ gates.

The advantages add up to $2\ell_0\eps+2r_0\eps+|I|Y_0\eps$, and each step adds at most $M_1$ gates to the distinguisher.
\end{proof}

This obfuscator has error probability $1/4$. Reverse randomization~\cite{Lau83,Nao91,DNR04,BV17} makes it perfect. The method is to take the majority of many copies and to draw their coins from a short seed, shifted by a common random string. The possible coins are now so few that, for most common strings, none of them causes a wrong answer.

\begin{lemma}\label{pke-from-three-xors:obf:lem:exact}
There is $\obfe2$ with the following property. Let $G\colon\F^N\to\F^{N+1}$ have size $c_1$, let $\Obf$ be an obfuscator for $(l,s)$, $s\ge1$, with sizes $(M,R)$, and let $J\in\N$ and $Y_2=(l+s+N+c_1+J+2)^{\obfe2}$. There are $q\le Y_2M$ and obfuscators $\Obf_\varpi$ for $(l,s)$ with common lengths, $\varpi\in\F^q$, such that:
\begin{enumerate}[label=(\alph*),itemsep=1pt,topsep=3pt]
\item they have sizes $(Y_2M,Y_2(R+1))$; in time polynomial in $Y_2(M+R)$, the number $q$ and the lengths are computed from $l,s,N,J$ and the lengths of $\Obf$, and such circuits are written from these, $\varpi$ and circuits for $G,\Obf,\Eval$;
\item if $\Obf$ has error $1/4$, then $\Obf_\varpi$ is perfectly correct for all $\varpi$ but a fraction $2^{-J}$;
\item if $G$ is $(S,\eps)$-pseudorandom, $\Obf$ is $(S,\eps)$-secure and $S'+Y_2M\le S$, then every $\Obf_\varpi$ is $(S',Y_2M\eps)$-secure.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\mu$ be the least number of the form $2^b-1$ with $\mu\ge16(|c|+N+l+s+J+1)$, and let $q=\mu|\rho|\le\mu M$. Split the $q$ bits $\prstr_0(y)$ of Lemma~\ref{pke-from-three-xors:prelim:lem:bm}, $y\in\F^N$, into $\mu$ strings of coins $G^{(1)}(y),\dots,G^{(\mu)}(y)$, and split $\varpi$ in the same way. Put
\[\Obf_\varpi(c;y)=\bigl(\Obf(c;\,G^{(j)}(y)+\varpi_j)\bigr)_{j\in[\mu]},\]
and evaluate by taking, bit by bit, the majority of the $\mu$ results.

(a) The circuit has $qc_1+q$ gates for the coins and $\mu$ copies of the circuit for $\Obf$. The majorities are computed by $s2^b(b+2)^2$ gates.

(b) Fix $c$, $y$, an input and an output bit. For uniform $\varpi$ the $\mu$ strings of coins are uniform and independent, so the majority is wrong with probability at most $(1-1/16)^\mu\le2^{-\mu/16}$ (Lemma~\ref{pke-from-three-xors:prelim:lem:tail}(c) with $\eta=1/4$). Take the union bound over at most $2^{|c|+N+l+s}$ cases.

(c) Fix $\varpi$. Replace $\prstr_0(y)$ by a uniform string, change $c$ to $c'$ in one copy at a time, and undo the first replacement. The advantage is at most $(2q+\mu)\eps$, and the loss in circuit size is at most $q(c_1+1)+\mu M$ gates.
\end{proof}

\subsection{Combining compression and path hiding}\label{pke-from-three-xors:obf:sec:proofs}

We conclude with a check that the margin makes our obfuscator small enough for Theorem~\ref{pke-from-small-obfuscator:obf:thm:path}.

\begin{theorem}\label{pke-from-three-xors:obf:thm:enc}
There is $\obfe6$ with the following property. Let compression data have margin $\obfe6$, and let $Q$ be formed with $\obfe6$. There are $q\le Q$ and a set of good strings $\varpi\in\F^q$, which contains all strings but a fraction $2^{-J}$ if the data are correct, such that every tree program of size $T$ has encodings of size $Q$, indexed by $\varpi\in\F^q$, with lengths that do not depend on $\varpi$. They are perfectly correct for good $\varpi$, and all of them are $(S',Q\eps)$-path-hiding if the data are $(S,\eps)$-secure and $(S'+1)Q\le S$. In time polynomial in $Q$, the number $q$ is computed from the written form of the data, and circuits of size $Q$ for the encodings are written from it, $\varpi$, the depth and circuits of size $T$ for the program.
\end{theorem}
\begin{proof}
\emph{The encodings.} The map $G$ has size $c_1=(N+1)(c_G+1)^2(N+3)$. Put $s=(T+l+N+c_1+2)^{\obfe3}$. Take the obfuscator of Proposition~\ref{pke-from-three-xors:obf:prop:weak} for $(l,s)$ and the obfuscators $\Obf_\varpi$ that Lemma~\ref{pke-from-three-xors:obf:lem:exact} derives from it, and call $\varpi$ good if $\Obf_\varpi$ is perfectly correct. They have sizes $(M,R)$ with $M=Y_2M_1$ and $R=Y_2(M_1+Y_1Z_2+1)$. The numbers $s,Y_1,Y_2$ are bounded by fixed powers of $l+N+c_G+\Delta+T+J+2$, so $4(T+1)Y_1Y_2\le Y$ for large $\obfe6$. Then~\eqref{pke-from-three-xors:obf:eq:room} gives $Y_1\nu\le1$ and $4(T+1)M\le2^l$. So Theorem~\ref{pke-from-small-obfuscator:obf:thm:path} applies to each $\Obf_\varpi$, and the fraction of good strings is as claimed.

\emph{Size and security.} The numbers $q,M,M_1,Y_1,Y_2$ are at most $2^l$, so $B=(2^l+R)^{\obfe3}$ is at most a fixed power of $2^l+Z_2$. Take $\obfe6$ large enough that $8^lB\le Q$. For the security claim assume that the data are $(S,\eps)$-secure and $(S'+1)Q\le S$. Since $2\le Y\le2^l$, we have $l\ge1$ and hence
\[
(S'+1)B+2^{l+1}\le(S'+1)8^lB\le(S'+1)Q\le S.
\]
The first obfuscator is $(S-2^l,4^l\eps)$-secure and each $\Obf_\varpi$ is $(S-2^{l+1},8^l\eps)$-secure. The remaining budget suffices for Theorem~\ref{pke-from-small-obfuscator:obf:thm:path}(b), giving $(S',8^lB\eps)$-path hiding and hence the asserted bound.

The claims on lengths and on time follow from Proposition~\ref{pke-from-three-xors:obf:prop:weak}(a), Lemma~\ref{pke-from-three-xors:obf:lem:exact}(a), Theorem~\ref{pke-from-small-obfuscator:obf:thm:path}(c) and Remark~\ref{pke-from-three-xors:prelim:rem:eff}.
\end{proof}

With $\obfe5$ as in Proposition~\ref{pke-from-small-obfuscator:obf:prop:thr}, the final proof involves a fixed power $T'$ of $T+N+c_G+2$. If the data have margin $k$ for a large $k$, then replacing $T$ with $T'$ produces data that have margin $\obfe6$, and $T'\le Y\le2^l$. Let $Q_6=(2^l+Z_2)^{\obfe6}$, apply Theorem~\ref{pke-from-three-xors:obf:thm:enc} to these data, and take the resulting $q$ and good strings. Lengths that do not depend on $\varpi$ are determined from the circuits written for $\varpi=0$.

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:obf:thm:io}]
Let $T'$ bound $(2T+2)^{\obfe5}$ and the length $4(t+2s)^2\le36T^2$ of descriptions. Apply Proposition~\ref{pke-from-small-obfuscator:obf:prop:thr} to the encodings with the index $\varpi$. As $T'\le Q_6$, the obfuscators have sizes $(4Q_6,Q_6)$; take $k$ with $4Q_6\le Q$. Parts (a), (b), (d) follow, and in (c) the encodings are $(S',Q_6\eps)$-path-hiding.
\end{proof}


\clearpage\part{Labels, modular lookups and pads}\label{part:function}

\section{Labels and the circuits that use them}\label{pke-from-three-xors:sec:hint}

The hint problem and a shallow generalized weak PRF supply the circuit garbled inside the proof. Its labels serve as keys when the reduction encrypts a table. We turn the circuit into layers of quadratics and into a branching program on tables.

All these circuits occur only in the proof. The schemes depend on them only through their sizes and depth.

\paragraph{Conventions.} The labels $L_{v,\beta}$ are the entries $Y_{v,\beta}$ of a planted matrix (Definition~\ref{pke-from-three-xors:prelim:def:planted}). We say that a label is active if it is selected. In this section $\lambda$ stands for the length of a label, or of a key of the generalized weak PRF. A generalized hint problem is \emph{hard at level $L$} if it is not solved at $(2^L,2^{-L})$. The definition expresses hardness in the worst case over the parameter and the hidden bits.

\subsection{One-time pads under many keys}\label{pke-from-three-xors:hint:sec:keys}

A label is much shorter than the tables to be encrypted under it, so from now on labels are keys.

 Let $f\colon\F^{\lambda}\times\F^{\pi}\to\F$ be an $(A;s,\eps)$-generalized weak PRF with the $1$-local maps $H_\omega$, $\omega\in\Omega$ (Definition~\ref{pke-from-three-xors:prelim:def:shallow}).  An \emph{extended key} is a pair $\kappa=(\omega,k)\in\Omega\times\F^{\lambda}$, with associated evaluation points $H(\kappa)=H_\omega(k)$ and one-time pads $f[\kappa]_a=f(k,H(\kappa)_a)$, $a\in A$. A uniform $\kappa$ has the property that
\begin{equation}\label{pke-from-three-xors:hint:eq:pad}
(H(\kappa),f[\kappa])\ind s\eps(H(\kappa),\Un(\F^A)).
\end{equation}
If $f$ has an ABP of size $B$ and $\omega$ is fixed, then the $1$-local map $k\mapsto H(\kappa)$ has local size $1$, and $k\mapsto f[\kappa]$ has local size $t_f=(B+1)^2(\lambda+\pi+3)+\pi$ by Lemma~\ref{pke-from-three-xors:prelim:lem:abp}(d). We need two forms of~\eqref{pke-from-three-xors:hint:eq:pad} for many keys.
The first lets keys encrypt other keys, provided this creates no cycle.

\begin{lemma}\label{pke-from-three-xors:hint:lem:posts}
Let $\rk\colon I\to\N$, let $\kappa_i$, $i\in I$, be independent uniform extended keys, let $q\mapsto(i(q),a(q))$ be an injective map $Q\to I\times A$, and let the bit $g_q$ depend only on the $\kappa_i$ with $\rk i>\rk i(q)$. Then
\[\bigl((H(\kappa_i))_i,\ (g_q+f[\kappa_{i(q)}]_{a(q)})_q\bigr)\ind s{|I|\eps}\bigl((H(\kappa_i))_i,\ \Un(\F^Q)\bigr).\]
\end{lemma}
\begin{proof}
Let $P_i$ consist of $H(\kappa_i)$ and the bits with $i(q)=i$. For fixed values of the other keys, $P_i$ is the image of the left side of~\eqref{pke-from-three-xors:hint:eq:pad} under a $1$-local map, and this map sends the right side to $H(\kappa_i)$ and independent uniform bits, since the addresses $a(q)$ with $i(q)=i$ are distinct. Apply Lemma~\ref{pke-from-three-xors:prelim:lem:tri} with the reversed rank and with fresh copies of the keys on the right side.
\end{proof}

The second form arranges the one-time pads in tables on a set $X$ of $n$ coordinates (Section~\ref{pke-from-three-xors:prelim:sec:tab}). Each of the tables is the sum of one-time pads under several labels and can be computed from these labels. If at least one of the labels is inactive, the table is indistinguishable from a uniform table blind to its window.

\begin{lemma}\label{pke-from-three-xors:hint:lem:idle}
Let $R\ge1$, $c\in\F^V$, and let $Y$ be a matrix with entries $Y_{v,b}=(Y_{v,b,j})_{j\in[R]}\in(\F^{\lambda})^R$ that is planted at $c$ and has fixed active entries. Let $\omega_{v,b,j}\in\Omega$ be uniform, $\kappa_{v,b,j}=(\omega_{v,b,j},Y_{v,b,j})$, and let $\mathsf H$ be the family of all $H(\kappa_{v,b,j})$. Let $Q$ be a finite set with windows $w(q)\subseteq X$, numbers $j(q)\in[R]$, sets $S(q)\subseteq V\times\F$ and an injective map $\alpha\colon Q\times\F^X\to A$. Put
\[E_q(x)=\sum_{(v,b)\in S(q)}f[\kappa_{v,b,j(q)}]_{\alpha(q,x[w(q)\leftarrow0])},\]
a table in $\Bl(w(q))$. Call $q$ \emph{active} if $b=c_v$ for all $(v,b)\in S(q)$, and \emph{inactive} otherwise. Let $E'_q=E_q$ for active $q$, and let the other $E'_q$ be uniform on $\Bl(w(q))$ and independent of each other and of all other variables. Then $(\mathsf H,E)\ind s{R|V|\eps}(\mathsf H,E')$.
\end{lemma}
\begin{proof}
Fix the coins of the active keys. The $R|V|$ inactive keys $\kappa=\kappa_{v,1+c_v,j}$ are uniform and independent. Each bit of $(\mathsf H,E)$ is a sum that contains at most one bit of the string $(H(\kappa),f[\kappa])$, for each inactive $\kappa$. By Lemma~\ref{pke-from-three-xors:prelim:lem:replace}(a) we may replace all $f[\kappa]$ by independent uniform strings $U^\kappa\in\F^A$. The tables $E_q$ with active $q$ do not change.

For each inactive $q$ choose an inactive key $\kappa(q)$ that occurs in $E_q$, and fix all variables except the bits $U^{\kappa(q)}_{\alpha(q,x')}$, $x'\in\F^X$. These bits are distinct variables and occur in $E_q$ only, as $\alpha$ is injective. So $E_q$ is now the sum of a fixed table in $\Bl(w(q))$ and the table $x\mapsto U^{\kappa(q)}_{\alpha(q,x[w(q)\leftarrow0])}$, which is uniform on $\Bl(w(q))$ by Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(b).
\end{proof}

\subsection{Labels of small depth}\label{pke-from-three-xors:hint:sec:labels}

The reductions evaluate the map from hidden bits to labels gate by gate, at a cost that grows with its depth. The circuit $g$ in the hint problem might be very deep, and we must somehow make it shallow.

We garble $g$ once, in Yao's way~\cite{Yao86}. The new string of hidden bits is everything the evaluator learns: the value of each gate and the key for that value. At a gate, the evaluator opens a row that encrypts the selected labels of these new bits. A party that is given all the hidden bits has the keys of every gate from the start and can open all these rows in parallel. This cuts the work for each selected label to one decryption. Garbling is used in a similar way to amplify security for key-dependent messages~\cite{BHHI10,App11,WW23}.

\begin{lemma}\label{pke-from-three-xors:hint:lem:garble}
Let $|I|\ge2$, $i_0\in I$, let $g\colon\F^{r_0}\times\F^I\to(\F^{\lambda})^I$ have size $T$, and let $f\colon\F^{\lambda}\times\F^{\pi}\to\F$ be an $(A;s,\eps)$-generalized weak PRF with an ABP of size $B$. With $t_f$ as in Section~\ref{pke-from-three-xors:hint:sec:keys} let
\[m=\bigl(r_0+T+|I|(\lambda+1)\bigr)(\lambda+1),\qquad r=4m\lambda(2\pi+1),\qquad T'=4m\lambda(2\pi+2t_f+3),\]
and $|A|\ge8m\lambda$. There are a set $V$ of $m$ elements, $v_0\in V$ and $\varphi\colon\F^r\times\F^V\to(\F^{\lambda})^V$ such that:
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\varphi$ has ABPs of size $8B+29$, and it has multiplicative depth $D+2$ and width $14S$ if $f$ has multiplicative depth $D$ and width $S\ge1$;
\item if $Z\le s$ and the generalized hint problem of $(\varphi,v_0)$ is solved at $(Z,\eta)$, then that of $(g,i_0)$ is solved at $(Z+T',\eta-2m\eps)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\Lambda=\{0,\dots,\lambda\}$, and for $e\in\F$, $k\in\F^{\lambda}$ read $(e,k)$ as an element of $\F^{\Lambda}$. The map $(\rho,x)\mapsto((x_i,g(\rho,x)_i))_{i\in I}$ has size $T$ and outputs $I\times\Lambda$. By Lemma~\ref{pke-from-three-xors:prelim:lem:net}(a) it is computed by a programmable circuit with a set $\Gamma$ of $m/(\lambda+1)$ gates in which $\rho$ is written into the truth tables and the elements of $I$ are the input nodes. (In the terminology of Definition~\ref{pke-from-three-xors:prelim:def:net}, $\rho$ is the hidden and $x$ the public input; here, however, it is $x$ that the reduction does not know.)

Let $\mathcal T=\Gamma\times\F\times\F$ be the set of \emph{rows} (of the garbled gates) and $V=\Gamma\times\Lambda$. Each node $p\in I\sqcup\Gamma$ of this circuit has positions $\langle p,o\rangle\in V$, $o\in\Lambda$, namely $\langle w,o\rangle=(w,o)$ for a gate and $\langle i,o\rangle=(\prout(i,o),0)$ for an input. Let $v_0=\langle i_0,0\rangle$. Identify $\mathcal T\times\{0,1\}\times\Lambda\times[\lambda]$, a set of $8m\lambda$ elements, with a subset of $A$.

\emph{The map.} A parameter $\hat\rho$ consists of evaluation points $\mathsf h_{\tau\iota oj}\in\F^{\pi}$ and bits $\xi_{\tau oj}$ for $\tau\in\mathcal T$, $\iota\in\{0,1\}$, $o\in\Lambda$, $j\in[\lambda]$. For $\hat c\in\F^V$ and a node $p$ let $(\hat\nu_p,\hat k_p)=(\hat c_{\langle p,o\rangle})_{o\in\Lambda}$. The bit $j$ of $\varphi(\hat\rho,\hat c)_{(w,o)}$ is
\[\sum_{\tau=(w,a,b)}[\hat\nu_{\prl(w)}=a]\,[\hat\nu_{\prr(w)}=b]\,\bigl(\xi_{\tau oj}+f(\hat k_{\prl(w)},\mathsf h_{\tau0oj})+f(\hat k_{\prr(w)},\mathsf h_{\tau1oj})\bigr).\]
The indicators are affine, so Lemma~\ref{pke-from-three-xors:prelim:lem:abp}(a) gives an ABP of size $4(2B+4)+1\le8B+29$. The eight values of $f$, the four bits $\xi$ and the two bits $\hat\nu$ occur on the level $D$ of one quadratic circuit of width $14S$ (Lemma~\ref{pke-from-three-xors:prelim:lem:tower}(a)). The next level computes the four products of indicators and the four sums in parentheses, and one more level computes the total sum. This proves (a).

\emph{The reduction.} It draws a uniform matrix $\hat Y=(\hat Y_{v,b})_{v\in V,b\in\F}$ with entries in $\F^{\lambda}$, keys $k_{w,b}$ for the gates and coins $\omega_{p,b}$ for all nodes. On input $(\rho,Y)$ it puts $k_{i,b}=Y_{i,b}$ and $\kappa_{p,b}=(\omega_{p,b},k_{p,b})$. For a row $\tau=(w,a,b)$ let $e=\theta_\rho(w,a,b)$, $\kappa=\kappa_{\prl(w),a}$, $\kappa'=\kappa_{\prr(w),b}$, $\mathsf h_{\tau0oj}=H(\kappa)_{\tau0oj}$, $\mathsf h_{\tau1oj}=H(\kappa')_{\tau1oj}$ and
\[\xi_{\tau oj}=\bigl(\hat Y_{(w,o),\,(e,k_{w,e})_o}\bigr)_j+f[\kappa]_{\tau0oj}+f[\kappa']_{\tau1oj}.\]
So the row encrypts the labels for the value $e$ of the gate and for the bits of the key of this value. The output is $(\hat\rho,\hat Y)$. For fixed coins the first summand is a function of the single input bit or constant $e$, so the size is $T'$.

\emph{Analysis: the active entries.} Fix $(\rho,x)$, let $(\rho,Y)$ be the instance of $g$ at $(\rho,x)$, and let $\nu_p$ be the values of the nodes. The keys $\kappa_{p,\nu_p}$ and the rows $(w,\nu_{\prl(w)},\nu_{\prr(w)})$ are \emph{active}, the other keys and rows \emph{inactive}. Let $\hat c_{(w,o)}=(\nu_w,k_{w,\nu_w})_o$. Then $(\hat\nu_p,\hat k_p)=(\nu_p,k_{p,\nu_p})$ for every node: for gates by definition, and for an input $i$ because the gates $\prout(i,o)$ have the values $(x_i,g(\rho,x)_i)=(x_i,Y_{i,x_i})$. In particular $\hat c_{v_0}=x_{i_0}$. The active row of $w$ has $e=\nu_w$, so it encrypts the labels $\hat Y_{(w,o),\hat c_{(w,o)}}$ under active keys, and $\varphi(\hat\rho,\hat c)_v=\hat Y_{v,\hat c_v}$ for all $v$ and all values of the bits $\xi$ of inactive rows.

\emph{Analysis: the inactive rows.} Fix $\hat Y$ and the active keys. The inactive keys are uniform and independent, one for each node. An inactive row $\tau=(w,a,b)$ uses an inactive key of at least one of the two distinct predecessors of $w$; call the earlier such predecessor, in a fixed order of the nodes as in Definition~\ref{pke-from-three-xors:prelim:def:net}, the \emph{owner} of the bits $\xi_{\tau oj}$. The other two summands of such a bit depend only on fixed data, on the inactive key of $w$, which comes after its predecessors, and on the inactive key of the other predecessor if the row uses it, in which case that predecessor comes after the owner. By Lemma~\ref{pke-from-three-xors:hint:lem:posts}, with the position in the order as rank, and a projection, we may replace the bits $\xi$ of all inactive rows by uniform bits, for distinguishers of size $s$ and with a loss of $(|I|+|\Gamma|)\eps\le2m\eps$ in the advantage.

Now let all coins be random again. The new $\hat\rho$ depends on $\hat Y$ only through the entries $\hat Y_{v,\hat c_v}$, and $\hat c$ is a function of the keys, which are independent of $\hat Y$. Hence the entries $\hat Y_{v,1+\hat c_v}$ are uniform and independent of $(\hat\rho,\hat c)$. So the output is now the instance of $\varphi$ at a random pair $(\hat\rho,\hat c)$ with $\hat c_{v_0}=x_{i_0}$, and Lemma~\ref{pke-from-three-xors:prelim:lem:planted}(b) gives (b).
\end{proof}

We apply this to the universal circuit of the hint problem.

\begin{proposition}[Shallow labels]\label{pke-from-three-xors:hint:prop:labels}
There are absolute constants $k_0,y_0\ge1$ with the following property. Let $y\ge y_0$, $\lambda,\pi,B\le2^y$, $|A|\ge2^{k_0y}$ and $L+k_0y+2\le L'$. Let $f$ be an $(A;2^{L'},2^{-L'})$-generalized weak PRF with keys of $\lambda$ bits, evaluation points of $\pi$ bits and an ABP of size $B$, and let $\Hint$ be $(y,L')$-hard. Then for all $r\ge2^{k_0y}$, all sets $V$ with $|V|\ge2^{k_0y}$ and all $v_0\in V$ there is a map $\varphi\colon\F^r\times\F^V\to(\F^{\lambda})^V$ such that part \textup{(a)} of Lemma~\ref{pke-from-three-xors:hint:lem:garble} holds, $\varphi(\cdot)_v=0$ for all but at most $2^{k_0y}$ indices $v$, and the generalized hint problem of $(\varphi,v_0)$ is hard at level $L$.
\end{proposition}
\begin{proof}
Let $N=2^y$. The hint problem is the generalized hint problem of the first bit for the map $(\rho,x)\mapsto[\rho](x)\in(\F^N)^N$ on $\Desc(N,N^3,N^2)\times\F^N$. Let $g$ keep the first $\lambda$ bits of each label. Its parameters have $O(N^6)$ bits and its size is $O(N^6)$ by Lemma~\ref{pke-from-three-xors:prelim:lem:hardwire}(a). So in Lemma~\ref{pke-from-three-xors:hint:lem:garble} we have $m=O(N^7)$ and $t_f=O(N^3)$, and for large $N$ the numbers $2m$, $8m\lambda$, $T'$ and the length of the parameters are at most $N^{k_0}$ with $k_0=12$.

If the generalized hint problem of the map of that lemma were solved in size $2^L$ with advantage $2^{-L}$, then the problem of $g$, and by Lemma~\ref{pke-from-three-xors:prelim:lem:planted}(c) also the problem with the full labels, would be solved in size $2^L+2^{k_0y}\le2^{L'}$ with advantage $2^{-L}-2^{k_0y-L'}\ge2^{-L'}$.

Finally embed the index set into $V$ so that the distinguished index is mapped to $v_0$, give the label $0$ to the new indices, and ignore the new hidden bits and the new bits of the parameter. By Lemma~\ref{pke-from-three-xors:prelim:lem:planted}(c) the problem remains hard at level $L$, and (a) remains true.
\end{proof}

For use in Part~\ref{part:shift}, this map and the weak PRF need to be in the form of layered circuits (Definition~\ref{pke-from-three-xors:prelim:def:layered}). The schemes will depend on the index sets of these circuits but must not depend on the coefficients, which are advice. To that end, we fix the index sets and the depth by four numbers.

\begin{definition}\label{pke-from-three-xors:hint:def:circuits}
Let $R\ge1$. Index sets with $a$ elements are $\{0,\dots,a-1\}$ here, and we write $a$ for this set. A \emph{circuit pair of shape $(R,w,g,D')$} consists of two layered circuits. In both, the wire $a$ of level $0$ reads the input $a$ modulo the number of inputs.
\begin{itemize}[nosep]
\item The \emph{label circuit} has $2^g$ public bits, $2^g$ inputs and $2^g(R2^w+1)$ wires. It computes the map $\varphi\colon\F^{2^g}\times\F^{2^g}\to((\F^{2^w})^R)^{2^g}$ whose bit with the index $(v,j,o)\in2^g\times R\times2^w$ is the value of the wire $o+2^wj+R2^wv$ on the level $D'$. So a label consists of $R$ keys of $2^w$ bits.
\item The \emph{pad circuit} has $2^w$ public bits (the evaluation point), $2^w$ inputs (the key) and $3\cdot2^w$ wires. It computes the function $f$ that is the value of the wire $0$ on the level $D'$.
\end{itemize}
The pair is \emph{$(q;s,\eps)$-hard} if $f$ is a $([q];s,\eps)$-generalized weak PRF and the generalized hint problem of $(\varphi,0)$ is not solved at $(s,\eps)$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:hint:lem:format}
Let $\psi\colon\F^Q\times\F^I\to\F^O$ have multiplicative depth $D$ and width $S$, and let all but at most $N_0$ of its output bits be the constant $0$. Let $|\mathcal W|\ge\max(|Q|+|I|,N_0S)$, let $\iota\colon\mathcal W\to I$ be onto, $\prout\colon O\to\mathcal W$ injective and $D'\ge D+3$. Then there are coefficients for a layered circuit on $Q,I,\mathcal W,\iota$ with $\val_{D'}(\prout(o))=\psi(\rho,c)_o$ for all $\rho,c,o$.
\end{lemma}
\begin{proof}
A wire can take the value $0$, the value $\rho_q\cdot1\cdot1$, or any polynomial of degree at most $2$ in the values of the level below. Let the level $1$ contain all $\rho_q$ and all $c_i$, the levels $2,\dots,D+2$ a joint quadratic circuit of width $N_0S$ for the nonzero bits (Lemma~\ref{pke-from-three-xors:prelim:lem:tower}(a)), and the level $D+3$ the bits of $\psi$ on the wires $\prout(o)$. The higher levels copy the level below.
\end{proof}

\begin{proposition}[Hard circuit pairs]\label{pke-from-three-xors:hint:prop:circuits}
There are absolute constants $k_1,y_0\ge1$ with the following property. Let $R\ge1$, $y\ge y_0$, $w+R\le y$, $k_1y\le\min(g,n,L)$ and $D'\ge D+5$. If an $(n,w,D;2L)$-shallow generalized weak PRF exists and $\Hint$ is $(y,2L)$-hard, then there is a $(4^n;2^L,2^{-L})$-hard circuit pair of shape $(R,w,g,D')$. If $2D'+2\le2^g$, then in every pair of this shape the total number of public bits, inputs and wires of the two circuits is at most $4^g-2D'-2$.
\end{proposition}
\begin{proof}
Let $k_0,y_0$ be as in Proposition~\ref{pke-from-three-xors:hint:prop:labels} and $k_1=k_0+5$. By Lemma~\ref{pke-from-three-xors:prelim:lem:shallow} we may take a shallow generalized weak PRF $f$ with $\lambda=\pi=2^w$, and it is a $([4^n];2^L,2^{-L})$-generalized weak PRF. In both circuits of this shape there are at least as many wires as public bits and inputs together, so every input is read on level $0$. Lemma~\ref{pke-from-three-xors:hint:lem:format} with $N_0=1$ gives the pad circuit.

Let $f'$ apply $f$ to the first $2^w$ bits of a key of $R2^w\le2^y$ bits. By Lemma~\ref{pke-from-three-xors:prelim:lem:shallow}(b), Proposition~\ref{pke-from-three-xors:hint:prop:labels} applies to $f'$ with $A=\F^{4n+3}$, $L'=2L\ge L+k_0y+2$, $r=|V|=2^g$ and $v_0=0$. It gives a map $\varphi$ of multiplicative depth $D+2$ and width $S=2^{w+4}$ with at most $N_0=2^{k_0y}R2^w$ nonzero bits. Since $k_0y+w+4\le g$, we have $N_0S\le2^gR2^w$, and Lemma~\ref{pke-from-three-xors:hint:lem:format} gives the label circuit, as $D'\ge(D+2)+3$.

The six sets have $5\cdot2^w+2^g(R2^w+3)\le2^g(2^y+8)$ elements in total, and $2^y+9\le2^g$.
\end{proof}

\subsection{Tables selected by hidden bits}\label{pke-from-three-xors:hint:sec:carry}

The circuit needed in Part~\ref{part:generator} should output whichever of several known tables the hidden bits select, and its description should hide the others. A circuit on bits would need gates for every point, and these would far outnumber the cuts. But decryption performs the same computation at all points, so a few gates can carry it out if each acts on a whole table. One factor of such a gate is a table, while the other has to remain a bit that depends only on the inputs. A branching program fits this form exactly.

Fix a set $X$ of $n$ coordinates and a finite set $V$, and let $c$ denote an element of $\F^V$. A reduction does not know $c$, but it can write expressions that are affine in unknown quantities, called wires, with known tables as coefficients. The first wires are the products of two hidden bits. Subsequent wires arise as products of such expressions.

\begin{definition}\label{pke-from-three-xors:hint:def:form}
Let $\hiW$ be a finite set of \emph{wires}. An \emph{affine form over $\hiW$} (\emph{form} for short) is a family $\mathsf f=(\mathsf f_u)_{u\in\hiW\sqcup\{1\}}$ of tables, its \emph{coefficients}. Given \emph{values} $\hiv\in\Tab^\hiW$, its value is $\ev\mathsf f=\mathsf f_1+\sum_{u\in\hiW}\mathsf f_u\hiv_u$. The forms make up a module over $\Tab$, and $\ev$ is linear. For $u\in\hiW\sqcup\{1\}$ the form $[u]$ has the coefficient $1$ at $u$ and $0$ elsewhere; brackets around a statement still denote its indicator. A form \emph{reads} the wires at which its coefficient is not $0$.

We always assume $V^2\subseteq\hiW$; the elements $\hib v=(v_1,v_2)$ of $V^2$ are the \emph{input wires}, with the constant values $\hiv_{\hib v}=c_{v_1}c_{v_2}$. Put $c_{\hib v}=(c_{v_1},c_{v_2})$, $\bar c_{\hib v}=c_{\hib v}+(1,1)$, and for $b\in\F^2$
\[\chi_{\hib v,b}=[(v_1,v_2)]+(b_2+1)[(v_1,v_1)]+(b_1+1)[(v_2,v_2)]+(b_1+1)(b_2+1)[1].\]
The pair $(\hib v,b)$ is \emph{active} if $b=c_{\hib v}$, \emph{inactive} otherwise, and \emph{opposite} if $b=\bar c_{\hib v}$.

For a vector space $\mathcal M$ over $\F$ the \emph{change of origin} $\hiC=\hiC_c$ acts on $\zeta\in\mathcal M^{V^2}$ by
\[(\hiC\zeta)_{(v,v')}=\zeta_{(v,v')}\quad(v\ne v'),\qquad(\hiC\zeta)_{(v,v)}=\zeta_{(v,v)}+\sum_{v'\in V}c_{v'}\bigl(\zeta_{(v,v')}+\zeta_{(v',v)}\bigr).\]
\end{definition}

A pair of hidden bits selects one of four, and $\chi_{\hib v,b}$ is the indicator of the choice $b$. The opposite choice takes over the role of the label that is not selected: what a reduction puts there will mask the coefficients at the input wires. Its indicator reads up to three wires, yet by the next lemma these masks still reach the wires through a bijection.

\begin{lemma}\label{pke-from-three-xors:hint:lem:origin}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The form $\chi_{\hib v,b}$ has constant coefficients and reads input wires only, and $\ev\chi_{\hib v,b}=[b=c_{\hib v}]$.
\item The map $\hiC$ is a linear involution, and it maps $\mathcal N^{V^2}$ onto itself for every subspace $\mathcal N\subseteq\mathcal M$.
\item For all $\zeta\in\mathcal M^{V^2}$ and $u\in V^2$ we have $\sum_{\hib v}(\chi_{\hib v,\bar c_{\hib v}})_u\,\zeta_{\hib v}=(\hiC\zeta)_u$. So for tables $\zeta_{\hib v}$, or tuples of tables, the family of the coefficients of $\sum_{\hib v}\zeta_{\hib v}\chi_{\hib v,\bar c_{\hib v}}$ at the input wires is $\hiC\zeta$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) As $c_v^2=c_v$, the value is $(c_{v_1}+b_1+1)(c_{v_2}+b_2+1)$.

(b) The summand with $v'=v$ is $0$. So $\hiC$ adds to the diagonal entries combinations of the other entries, which it does not change.

(c) We have $\chi_{\hib v,\bar c_{\hib v}}=[(v_1,v_2)]+c_{v_2}[(v_1,v_1)]+c_{v_1}[(v_2,v_2)]+c_{v_1}c_{v_2}[1]$. Compare the coefficients at $u$.
\end{proof}

The tables to be selected are items, and each item gets its own gates.

\begin{definition}\label{pke-from-three-xors:hint:def:gates}
Let $\hiI$ be a finite set of \emph{items}, each with a window $w(i)\subseteq X$ and a pair $\hib v(i)\in V^2$. A \emph{gate system} is a finite set $\hiJ$ with a map $\rk\colon\hiJ\to\N$. The \emph{gates of the item $i$} are the pairs $g=(i,j)$, $j\in\hiJ$; put $i(g)=i$ and $\rk g=\rk j$. The wires are $\hiW=V^2\sqcup(\hiI\times\hiJ)$, and the \emph{window} $w_u$ of a wire $u$ is $X$ for an input wire and $w(i)$ for a gate of $i$.

A \emph{program} $\hip$ consists of forms $\hil_g,\hir_g$ for each gate $g$ and $\hio_i$ for each item $i$. It is \emph{well formed} if for every item $i$ and every gate $g$ of $i$
\begin{itemize}[nosep]
\item $\hil_g$ has coefficients in $\Bl(w(i))$ and reads only gates of $i$ of rank below $\rk g$;
\item $\hir_g$ has constant coefficients and reads only input wires;
\item $\hio_i$ has coefficients in $\Bl(w(i))$ and reads only gates of $i$.
\end{itemize}
For a well-formed program the \emph{values} $\hiv=\hiv(\hip,c)$ are defined on gates by $\hiv_g=\ev\hil_g\cdot\ev\hir_g$, by recursion on the rank, and the \emph{outputs} are $\hiout_i=\hiout_i(\hip,c)=\ev\hio_i$.
\end{definition}

That is, a gate takes a table from earlier gates of the same item and multiplies it by a bit that comes from the input wires. The hidden bit $c_v$ itself is the value of the input wire $(v,v)$.

\begin{lemma}\label{pke-from-three-xors:hint:lem:gates}
For a well-formed program, $\ev\hir_g$ is a constant, $\ev\hil_g\in\Bl(w_g)$, $\hiv_u\in\Bl(w_u)$ and $\hiout_i\in\Bl(w(i))$.
\end{lemma}
\begin{proof}
The set $\Bl(X)$ consists of the constants, and each $\Bl(w(i))$ is a ring that contains them. Use induction on the rank.
\end{proof}

The output of the program is not the selected table but the one-time pad that decrypts it. Each item $i$ has four such tables $E_{i,b}$, one for each value $b$ of its two hidden bits, and the reduction knows all four. The program outputs the one for the true value, while the other three look uniform in $\Bl(w(i))$. Any four tables $T_b\in\Bl(w(i))$ then define a form $\hio_i+\sum_b(T_b+E_{i,b})\chi_{\hib v(i),b}$ whose value is $T_{c_{\hib v(i)}}$ and whose coefficients hide the other three.

\begin{definition}\label{pke-from-three-xors:hint:def:carry}
Let $\varphi(\rho,c)$ be a map with hidden bits $V$ as in Definition~\ref{pke-from-three-xors:prelim:def:planted}. A gate system \emph{implements $(w,\hib v)$ for $\varphi$ with size $t$ and security $(s,\eps)$} if there is a probabilistic circuit of size $t$ that maps $(\rho,Y)$ to a program $\hip$ and tables $E=(E_{i,b})_{i\in\hiI,\,b\in\F^2}$ such that the following holds for all $\rho,c$ when the input is the instance of $\varphi$ at $(\rho,c)$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item With probability one, $\hip$ is well formed, $E_{i,b}\in\Bl(w(i))$, and $E_{i,b}=\hiout_i(\hip,c)$ for $b=c_{\hib v(i)}$.
\item $(\hiv(\hip,c),\hip,E)\ind s\eps(\hiv(\hip,c),\hip,E')$, where the family $E'=E^{\hip,c}$ has $E'_{i,b}=\hiout_i(\hip,c)$ for $b=c_{\hib v(i)}$, and the other $E'_{i,b}$ are uniform on $\Bl(w(i))$ and independent of each other and of $\hip$.
\end{enumerate}
The tables $E_{i,b}$ are called \emph{selection tables}.
\end{definition}

Condition (i) is the correctness requirement, and (ii) is the security requirement. Whenever the property of implementing holds, it also holds for larger size and weaker security.

\begin{proposition}[Selecting tables by hidden bits]\label{pke-from-three-xors:hint:prop:carry}
There is an absolute constant $K_0$ with the following property. Let $\varphi\colon\F^r\times\F^V\to(\F^{\lambda})^V$ have ABPs of size $B'\ge1$, and let $f$ be an $(A;s,\eps)$-generalized weak PRF with keys of $\lambda$ bits, evaluation points of $\pi$ bits and an ABP of size $B$. Let $\hiI,\hiJ$ be finite sets, $N\ge\lambda+\pi+B+B'+8$, $|\hiJ|\ge N^{10}$, $|A|\ge4|\hiI|2^n$, $Z_0\ge2^n+|\hiI|+r+N$ and $s'+Z_0^{K_0}\le s$. There is a rank on $\hiJ$ that depends on $N$ and $\hiJ$ only, such that $\hiJ$ implements $(w,\hib v)$ for $\varphi$ with size $Z_0^{K_0}$ and security $(s',|V|\eps)$, for all windows $w$ and pairs $\hib v$.
\end{proposition}
\begin{proof}
\emph{The tables.} Use Lemma~\ref{pke-from-three-xors:hint:lem:idle} with $R=1$, $Q=\hiI\times\F^2$, $w(i,b)=w(i)$ and $S(i,b)=\{(v_1,b_1),(v_2,b_2)\}$ for $\hib v(i)=(v_1,v_2)$, a set of one or two elements. An injective map $\alpha$ exists since $|A|\ge4|\hiI|2^n$. The circuit draws the coins $\omega_{v,b}$ and computes the tables $E_{i,b}$ of that lemma. The pair $(i,b)$ is active in the sense of the lemma if and only if $b=c_{\hib v(i)}$.

Let $\mathsf h_i(x)$ list the at most eight points $\mathsf h_{b,v,\beta}=H(\kappa_{v,\beta})_{\alpha((i,b),x[w(i)\leftarrow0])}$, $b\in\F^2$, $(v,\beta)\in S(i,b)$. Consider the function
\[F_i(\rho,\mathsf h,c)=\sum_{b\in\F^2}[c_{v_1}=b_1]\,[c_{v_2}=b_2]\sum_{(v,\beta)\in S(i,b)}f\bigl(\varphi(\rho,c)_v,\mathsf h_{b,v,\beta}\bigr).\]
Active labels are values of $\varphi$, so $F_i(\rho,\mathsf h_i(x),c)=E_{i,c_{\hib v(i)}}(x)$. By Lemma~\ref{pke-from-three-xors:prelim:lem:abp}(b) each value of $f$ has an ABP of size $B((\lambda+\pi)B'+1)\le N^3$. By part (a) of that lemma, $F_i$ has an ABP of size $4(2N^3+3)+1$, hence one of size $B_1=N^5-2$. Write its edge labels as $\psi^i_{ee'}(\rho,\mathsf h)+\sum_va^i_{ee'v}c_v$, $0\le e,e'\le B_1$, with affine functions $\psi^i_{ee'}$ and bits $a^i_{ee'v}$.

\emph{The program.} Identify the numbers $e\in\{0,\dots,B_1\}$ and the pairs $(e,e')$ of such numbers with distinct elements of $\hiJ$; these are fewer than $(B_1+2)^2=N^{10}$ elements. Let $\rk e=2e$, $\rk(e,e')=2e+1$, and let the other elements have rank $0$ and their gates the forms $0$. The tables $\tilde\psi^i_{ee'}(x)=\psi^i_{ee'}(\rho,\mathsf h_i(x))$ lie in $\Bl(w(i))$. Put $\hil_{(i,0)}=\hir_{(i,0)}=[1]$, $\hio_i=[(i,B_1)]$ and
\begin{align*}
\hil_{(i,e')}&=\textstyle\sum_{e<e'}\bigl(\tilde\psi^i_{ee'}\,[(i,e)]+[(i,(e,e'))]\bigr)\quad(e'\ge1),&\hir_{(i,e')}&=[1],\\
\hil_{(i,(e,e'))}&=[(i,e)],&\hir_{(i,(e,e'))}&=\textstyle\sum_va^i_{ee'v}\,[(v,v)].
\end{align*}
This program is well formed. By induction on $e$, the bit $\hiv_{(i,e)}(x)$ is the node $p_e$ of the ABP at $(\rho,\mathsf h_i(x),c)$, and $\hiv_{(i,(e,e'))}(x)=p_e\sum_va^i_{ee'v}c_v$. Hence $\hiout_i(x)=F_i(\rho,\mathsf h_i(x),c)$, which proves (i).

\emph{Size and security.} All coefficients other than the $\tilde\psi^i_{ee'}$ are fixed constants. The $\tilde\psi^i_{ee'}$ have at most $|\hiI|N^{10}2^n$ bits, each affine in at most $r+8\pi$ bits of $\rho$ and the evaluation points, and the $4|\hiI|2^n$ bits of $E$ have size $2t_f+1=O(N^3)$ each. So the circuit has size $Z_0^{O(1)}$. For fixed $(\rho,c)$ the values take at most $3N^{10}$ further gates for each $(i,x)$, so $(\hiv,\hip)$ is a map of size $Z_0^{O(1)}$ of the family $\mathsf H$ of evaluation points. Lemma~\ref{pke-from-three-xors:hint:lem:idle} and Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(b) give (ii).
\end{proof}

We next specialize Proposition~\ref{pke-from-three-xors:hint:prop:carry} to a shallow weak PRF and the labels of Proposition~\ref{pke-from-three-xors:hint:prop:labels}.

\begin{corollary}\label{pke-from-three-xors:hint:cor:carry}
There is an absolute constant $K$ with the following property. Let $f$ be an $(n,w,D;s,\eps)$-shallow generalized weak PRF with keys of $\lambda$ bits, and let $\varphi\colon\F^r\times\F^V\to(\F^{\lambda})^V$ have ABPs of size $8\cdot2^w+29$. Let $10(w+6)\le\min(u,n)$, $|\hiJ|\ge2^u$, $r,|V|,|\hiI|\le2^n$ and $s'+2^{Kn}\le s$. Then there is a rank on $\hiJ$, depending on $\hiJ$ and the number $w$ only, with which $\hiJ$ implements all windows and pairs for $\varphi$ with size $2^{Kn}$ and security $(s',2^n\eps)$.
\end{corollary}
\begin{proof}
Take $N=2^{w+6}$, $Z_0=2^{2n}$ and $K=2K_0$.
\end{proof}

\subsection{Random combinations of uniform columns}\label{pke-from-three-xors:hint:sec:columns}

We prove a masking property for use in Section~\ref{pke-from-three-xors:sec:rows}. Suppose a reduction has written a random variable $\mathsf Y$ as the value of a tuple of forms. The coefficients at one wire make up a \emph{column}. Suppose further that the columns look uniform and independent of $\mathsf Y$. The reduction cannot evaluate the forms. It can still publish the columns as a tuple $T$ and have a uniform combination of them absorb the unknown values of the wires. We show that the sum of $\mathsf Y$ and this combination looks uniform, even given $T$.

The proof tests a guess for a hidden bit as in the reduction from search to decision for LPN~\cite{BFKL93}: it adds a random vector to the column at the wire of that bit. A right guess compensates for this change. With a wrong one, the result is uniform.

\begin{proposition}\label{pke-from-three-xors:hint:prop:columns}
There is an absolute constant $C$ with the following property. Let a gate system $\hiJ$ implement $(w,\hib v)$ for $\varphi$ with size $Z_0$ and security $(s,\eps)$, and let the generalized hint problem of $(\varphi,v_0)$ not be solved at $(s,\eps)$. Let $I$ be a finite set, let $D\subseteq w_u$ for all wires $u$, let $M=\Bl(D)^I$, and let $\mathsf Y$ be a random variable with values in $M$. For $\theta$ in a finite nonempty set let $\Theta=\Theta^\theta(\hip,E)$ be an $I$-tuple of forms over $\hiW$ that is an affine function of the string $(\hip,E)$, the same for all $c$, and let $\Theta_u\in\Tab^I$ be the tuple of its coefficients at $u\in\hiW\sqcup\{1\}$. Suppose that for all $c$ and all well-formed $\hip$, with $E=E^{\hip,c}$, uniform $\theta$ and the values $\hiv(\hip,c)$,
\begin{equation}\label{pke-from-three-xors:hint:eq:embed}
\bigl((\Theta_u)_{u\in\hiW},\ \ev\Theta\bigr)\ind{s_1}\delta\bigl(\Un(M^\hiW),\ \mathsf Y\bigr).
\end{equation}
Suppose that $Z_0$ also bounds $2$, $2^n$, $|I|$, $|\hiW|+1$ and $|\hiI|$, and that $s'+Z_0^C\le\min(s,s_1)$. Then for uniform $T\in M^\hiW$ and $\gamma_u\in\Bl(w_u)$
\[\Bigl(T,\ \mathsf Y+\sum_{u\in\hiW}\gamma_uT_u\Bigr)\ind{s'}{4\eps+2\delta}\bigl(T,\ \Un(M)\bigr).\]
\end{proposition}
\begin{proof}
Write $\langle\gamma,T\rangle=\sum_u\gamma_uT_u$ for $\gamma\in\Tab^\hiW$, $T\in(\Tab^I)^\hiW$, and let $\Gamma=\prod_u\Bl(w_u)$. As $\Bl(w_u)\subseteq\Bl(D)$, we have $\langle\gamma,T\rangle\in M$ for $\gamma\in\Gamma$, $T\in M^\hiW$. Let $\mathsf D_0,\mathsf D_1$ be the two sides of the claim, and suppose that a distinguisher $\mathsf A$ of size $s'$ has advantage $\eta>4\eps+2\delta$. Let $\varsigma$ be the bit of Lemma~\ref{pke-from-three-xors:prelim:lem:predict} for $\mathsf A(\mathsf D_0),\mathsf A(\mathsf D_1)$. Let $u_0=(v_0,v_0)$, so $\hiv_{u_0}=c_{v_0}$, and for $m\in M$ let $\hat m\in M^\hiW$ have the entry $m$ at $u_0$ and $0$ elsewhere.

\emph{The solver.} It draws $\beta\in\F$, $\theta$, $m\in M$ and $\gamma'\in\Gamma$. On input $(\rho,Y)$ it computes $(\hip,E)$ by the circuit of Definition~\ref{pke-from-three-xors:hint:def:carry}, $\Theta=\Theta^\theta(\hip,E)$,
\[T'=(\Theta_u)_{u\in\hiW}+\hat m,\qquad z'=\Theta_1+\beta m+\langle\gamma',T'\rangle,\qquad B_\beta=\mathsf A(T',z'),\]
and outputs $B_\beta+\beta+\varsigma$. The strings $\hiv,\hip,E,\Theta$ have $O(Z_0^3)$ bits, so by Lemma~\ref{pke-from-three-xors:prelim:lem:circ} the size is $s'+Z_0^{O(1)}$.

\emph{Analysis.} Fix $\rho,c,\beta$, and put $\mu=c_{v_0}+\beta$. We have $\ev\Theta=\Theta_1+\langle\hiv,T'\rangle+c_{v_0}m$, hence
\[z'=\ev\Theta+\langle\gamma,T'\rangle+\mu m,\qquad\gamma=\gamma'+\hiv .\]
By Lemma~\ref{pke-from-three-xors:hint:lem:gates}, $\hiv\in\Gamma$, so $\gamma$ is uniform on $\Gamma$ and independent of $(\hip,E,\theta,m)$. Thus $(T',z')=\Psi_{m,\gamma}((\Theta_u)_{u\in\hiW},\ev\Theta)$ with $\Psi_{m,\gamma}(T,d)=(T+\hat m,\ d+\langle\gamma,T+\hat m\rangle+\mu m)$, where $m$ and $\gamma$ are uniform and independent of the argument.

For fixed $\theta,m,\gamma$ this is a map of size $Z_0^{O(1)}$ of $(\hiv,\hip,E)$, so $E$ can be replaced by $E^{\hip,c}$ with a loss of $\eps$. Then fix $\hip,m,\gamma$ only; by~\eqref{pke-from-three-xors:hint:eq:embed} the argument of $\Psi_{m,\gamma}$ can be replaced by $(T,\mathsf Y)$ with uniform $T$, with a loss of $\delta$.

The pair $(T+\hat m,m)$ is uniform on $M^\hiW\times M$, so $\Psi_{m,\gamma}(T,\mathsf Y)$ has the distribution of $(T,\mathsf Y+\langle\gamma,T\rangle+\mu m)$. This is $\mathsf D_0$ for $\mu=0$, and it is $\mathsf D_1$ for $\mu=1$ because $\mathsf Y+\langle\gamma,T\rangle\in M$. By Lemma~\ref{pke-from-three-xors:prelim:lem:predict} the solver outputs $c_{v_0}$ with probability at least $\frac12+\frac\eta2-\eps-\delta\ge\frac12+\eps$ for all $\rho,c$, a contradiction.
\end{proof}

\section{Binary identities for modular lookups and pads}\label{pke-from-three-xors:sec:table}

A pointer selects an entry of a table whose row consists of blocks.
The referee sees all blocks and a short digest. Each player sees the
pointers and all blocks except one. A function determined by a player's
view is blind to the missing block. This is the number-on-the-forehead
model~\cite{CFL83,BNS92} with additional information available to
the referee, related to communication with help~\cite{BHK01} and
protocols for addressing functions~\cite{PRS97,BGKL03}.

We prove three binary identities. The first exposes a product of an
individual pointer bit and a monomial in the row bits up to terms of
lower degree. The second uses a code to make the degree decrease by
a fixed fraction for each choice of map. Together they give the
binary step in the modular lookup argument. The third identity
halves the degree of the mixed terms that arise when splitting a
table in Appendix~\ref{pke-from-three-xors:sec:pads}.

\subsection{Exposing bilinear maps}\label{pke-from-three-xors:table:sec:mask}

For a vector $x$ indexed by $I$ and $A\subseteq I$ write
$x^A=\prod_{i\in A}x_i$. All polynomials on bits are multilinearized
using $x_i^2=x_i$.

\begin{definition}\label{pke-from-three-xors:table:def:mask}
Let $\tbB\colon\F^I\times\F^J\to\F^O$ be bilinear. On triples
$(x,y,w)\in\F^I\times\F^J\times\F^O$ a function is
\emph{visible} if determined by $y$ and $w+\tbB(x,y)$.
Degree in $y$ allows arbitrary coefficients depending on $(x,w)$.
For positive integers $\gamma,g$ we use two properties.
\begin{enumerate}[label=(\alph*),nosep]
\item The map is \emph{$\gamma$-exposing} if for every $i\in I$
and every $S\subseteq J$ with $|S|=\gamma$, the product $x_i y^S$
is a visible function plus a function of degree at most $\gamma-1$ in $y$.
\item The map is \emph{$(g,0)$-exposing} if for every $A\subseteq I$
and $S\subseteq J$ with $|S|\ge g|A|$, the product $x^Ay^S$ is a
visible function plus a function of degree at most $(1-1/g)|S|$
in $y$. The zero denotes the degree allowed in $x$ for an
additional coefficient of the visible function.
\end{enumerate}
\end{definition}

In (a) we can replace $x_i$ by any linear form in $x$ by adding
the identities. We can also increase $\gamma$ by multiplying both
sides by the extra factors of $y$. Both properties survive
restricting input coordinates to zero and appending zeros to the
output, since the functions witnessing the identities can ignore
any extra mask bits.

For the proof below, let $X$ count the successes of independent
Bernoulli variables with probabilities $p_i$ summing to at least
$\nu\ge 0$. Markov's inequality and
$\Ex\,2^{-X}=\prod_i(1-p_i/2)\le\exp(-\nu/2)\le2^{-\nu/2}$
give
\begin{equation}\label{pke-from-three-xors:table:eq:tail}
   \Pr[X\le\nu/4]\le2^{-\nu/4}.
\end{equation}

\begin{lemma}[Rectangular exposing maps]\label{pke-from-three-xors:table:lem:mask}
Let $p,b,b'$ be positive integers, $p_1=\lceil\log p\rceil$
and $b'\ge b+p_1$. Put
\[
 N_0=2^b,\qquad N=2^{b'},\qquad
 \Gamma=2^{130\,b(b'+1)(p_1+1)}.
\]
For inputs of lengths at most $N^p$ and $N_0^p$ in either order,
there is a $\Gamma$-exposing bilinear map with at most $\Gamma N^p$
outputs. The same map is $\gamma$-exposing for every $\gamma\ge\Gamma$.
\end{lemma}

The intuition comes from viewing $x$ and $y$ as polynomials in several variables. If one of them has much lower degrees than the other, then their product has only slightly more coefficients than the longer one. Each of these coefficients, however, is a sum of many products of bits. Step~3 of the proof pulls the sums apart, one binary digit of the exponents at a time. It needs the products of $y$ with all derivatives of $x$, but the map can list only those of low order if it is to be short. Steps~1 and~2 raise the order by a constant factor, at the cost of a higher degree.

\begin{proof}
Set $h_0=64(b'+1)$. Since $N\ge pN_0$, the output count
below applies to either orientation. By restriction it suffices to
use the full input lengths. Let one of $I,J$ be
$\{0,\dots,N_0-1\}^p$ and the other $\{0,\dots,N-1\}^p$.
Regard $x$ and $y$ as the polynomials
$\sum_{\mathsf a}x_{\mathsf a}\tbY^{\mathsf a}$ and
$\sum_{\mathsf a}y_{\mathsf a}\tbY^{\mathsf a}$ in the ring
$R=\F[\tbY_1,\dots,\tbY_p]$.

\emph{Derivatives.} Let $\partial_i$ be the partial derivative in $\tbY_i$ and $\partial^T=\prod_{i\in T}\partial_i$ for $T\subseteq[p]$. The $\partial_i$ commute, $\partial_i^2=0$, and $(\partial_iu)v=\partial_i(uv)+u\,\partial_iv$. Applying the last identity, the Leibniz rule, to the elements of a set $c\subseteq[p]$ one after the other gives
\begin{equation}\label{pke-from-three-xors:table:eq:leib}(\partial^cu)\,v=\sum_{A\subseteq c}\partial^A\bigl(u\,\partial^{c\setminus A}v\bigr).\end{equation}

\emph{Sections of polynomials.} For $j\ge0$, every $v\in R$ can be written uniquely as $\sum_{\mathsf a}\tbY^{\mathsf a}v_{\mathsf a}(\tbY^{2^j})$ with $\mathsf a\in\{0,\dots,2^j-1\}^p$, where $\tbY^{2^j}=(\tbY_1^{2^j},\dots,\tbY_p^{2^j})$. The $v_{\mathsf a}\in R$ are the \emph{$j$-sections} of $v$, its images under the section (or Cartier) operators. The $(j+1)$-sections of $v$ are the $1$-sections of its $j$-sections, the only $0$-section of $v$ is $v$, and every coefficient of $v$ is a coefficient of one of its $j$-sections. The $b$-sections of the input indexed by $\{0,\dots,N_0-1\}^p$ are its bits. In one variable, $v=v_0(\tbY^2)+\tbY v_1(\tbY^2)$ gives $v_1(\tbY^2)=\partial v$ and $v_0(\tbY^2)=v+\tbY\partial v$. Hence for every $1$-section $v_{\mathsf a}$ of $v\in R$, the polynomial $v_{\mathsf a}(\tbY^2)$ is a combination of the $\partial^Tv$ with coefficients in $R$ that do not depend on $v$. Let $E_{j,T}\colon R\to R$ be the linear map that applies $\partial^T$ to each $j$-section. It does not increase the degree in any variable.

\emph{The map.} Let $\tbB(x,y)$ list the coefficients of the polynomials $y\cdot E_{0,T_0}E_{1,T_1}\cdots E_{b-1,T_{b-1}}x$ for all $T_0,\dots,T_{b-1}\subseteq[p]$ with at most $h_0$ elements each. These polynomials have degree below $N+N_0$ in each variable, so there are at most $(p+1)^{bh_0}(N+N_0)^p\le3\cdot2^{(p_1+1)bh_0}N^p\le N^p\Gamma$ outputs, as $(1+1/p)^p<3$.

\emph{Good functions.} A function of $(x,y,w)$ with values in a polynomial ring over $\F$ is called visible, or of degree at most $d$ in $y$, if all its coefficients are. Visible functions form a ring, and the degree of a product is at most the sum of the degrees. A function $\mu(x,y)\in R$ is \emph{$d$-good} if $\mu\,y^S$ is the sum of a visible function and a function of degree at most $d$ in $y$ for every $S\subseteq J$ with $|S|=d$. Here $y^S\in\F$ is a product of bits, as before. (The functions $\mu$ that we consider are linear in $y$, so this bound is one less than the trivial one.) The property is preserved under increasing $d$, under sums, and under fixed $\F$-linear maps $R\to R$, such as the $\partial^A$, the multiplication by a fixed polynomial, and the extraction of a coefficient. The polynomials listed by $\tbB$ are $0$-good, since $\tbB(x,y)=(w+\tbB(x,y))+w$. If all products $x_{\mathsf a}y_{\mathsf a'}$ are $d$-good, then $\tbB$ is $(d+1)$-exposing, since we can write $y^S=y_{\mathsf a'}y^{S'}$ with $|S'|=d$.

\emph{Step 1. Extracting a coefficient from a determinant.} Fix $j<b$. Let $u_1,\dots,u_{2N-1}$ be $\F$-linear functions of $y$ and $v_1,\dots,v_{2N-1},\mu$ functions of $(x,y)$, all with values in $R$. \emph{We claim that if $u_av_{a'}+[a=a']\mu$ and $u_0v_{a'}$ are $d$-good for all $a,a'\in[2N-1]$ and all $j$-sections $u_0$ of $y$, then $\mu$ is $(2Nd+1)$-good.}

The idea is that column operations with an additional visible column eliminate the products $u_av_{a'}$ from a determinant, and that one coefficient of the determinant contains $\mu^N$ and no other positive power of $\mu$.

Let $|S|=2Nd+1$. Partition $S$ into one position and sets $S_0,\dots,S_{2N-1}$ of $d$ positions, so that $y^S=\xi\,\mathsf m$ with a bit $\xi$ of $y$, $\mathsf m_a=y^{S_a}$ and $\mathsf m=\mathsf m_0\cdots\mathsf m_{2N-1}$. The bit $\xi$ is the coefficient of some $\tbY^{\mathsf a_0}$ in some $j$-section $u_0$ of $y$. For $0\le a<2N$ and $1\le a'<2N$ choose $\epsilon_{aa'}$ of degree at most $d$ in $y$ such that $\mathsf m_a(u_av_{a'}+[a=a']\mu)+\epsilon_{aa'}$ is visible. Let $\tbZ$ be a further indeterminate, and at each point $(x,y,w)$ consider the $2N\times2N$ matrix over $R[\tbZ]$ whose column $0$ has the entries $\mathsf m_au_a$ and whose column $a'\ge1$ has the entries
\[\mathsf m_au_av_{a'}+\epsilon_{aa'}+[a=a']\,\mathsf m_a(\tbZ+\mu).\]
All entries are visible, so the determinant is visible. Adding $v_{a'}$ times column $0$ to column $a'$ shows that the determinant is $P(\tbZ+\mu)$, where $P(\tbZ)=\sum_{e<2N}P_e\tbZ^e$ is the determinant of the matrix with the same column $0$ and the entries $\epsilon_{aa'}+[a=a']\mathsf m_a\tbZ$. A product in this determinant has one entry from each column, so each $P_e$ has degree at most $(d+1)+(2N-1)d=|S|$ in $y$. Also $P_{2N-1}=\mathsf m\,u_0$.

Since $(1+\tbZ)^e=(1+\tbZ^N)(1+\tbZ)^{e-N}$ for $e\ge N$, for $e<2N$ the binomial coefficient $\binom e{N-1}$ is odd only at $e=N-1$ and $e=2N-1$. So the coefficient of $\tbZ^{N-1}$ in the determinant is $P_{N-1}+\mu^Nu_0\mathsf m$. Now $\mu^N=\mu(\tbY^N)$, because $N$ is a power of $2$ and the coefficients of $\mu$ lie in $\F$, and $u_0$ has degree below $N$ in each variable. Hence the linear map that sends $\tbY^{N\mathsf a+\mathsf a_0}$ to $\tbY^{\mathsf a}$ for all $\mathsf a\in\N^p$, and all other monomials to $0$, sends $\mu^Nu_0\mathsf m$ to $\mu\,\xi\,\mathsf m=\mu\,y^S$. It preserves visibility and degrees, so $\mu\,y^S$ is a visible function plus the image of $P_{N-1}$.

\emph{Step 2. Increasing the derivative order.} Fix $j<b$, a function $v(x)\in R$ and $h\ge h_0$, put $\kappa=\lfloor h/64\rfloor\ge b'+1$, and let $u$ range over the $j$-sections of $y$. \emph{We claim that if all $u\,\partial^Tv$ with $|T|\le h$ are $d$-good, then all $u\,\partial^Tv$ with $|T|\le h+\kappa$ are $(2Nd+1)$-good.}

Fix $u$ and $T$ with $h<|T|\le h+\kappa$. The case of smaller $T$ is clear. For every $j$-section $u_0$ of $y$, the product $u_0\,\partial^{T'}v$ is $d$-good if $T'\subseteq T$ misses at least $\kappa$ elements of $T$. Draw independent uniform linear maps $\mathsf L_a\colon\F^{\kappa}\to\F^T$, $a\in[2N-1]$, and for $\chi\ne0$ let $c(a,\chi)\subseteq T$ be the support of $\mathsf L_a\chi$. For $(a,\chi)\ne(a',\chi')$ the pairs $((\mathsf L_a\chi)_t,(\mathsf L_{a'}\chi')_t)$, $t\in T$, are uniform in $\F^2$ and independent. Indeed, for $a=a^\prime$, the two distinct nonzero input vectors are linearly independent over $\F$. For distinct indices $a,a^\prime$ we use independence of the maps. Hence $|c(a',\chi')\setminus c(a,\chi)|$ has mean $|T|/4\ge16\kappa$, and by~\eqref{pke-from-three-xors:table:eq:tail} it is at most $4\kappa$ with probability at most $2^{-4\kappa}$. As $2N\le2^\kappa$, there are fewer than $2^{4\kappa}$ ordered pairs of indices. Fix maps for which all these differences have more than $4\kappa$ elements, and let $\mathcal F_a=\{c(a,\chi):\chi\ne0\}$. Then the sets $c(a,\chi)$ are pairwise different, and
\begin{enumerate}[label=(\roman*),nosep]
\item $|c'|\ge|c'\setminus c|\ge\kappa$ for all $c\ne c'$ in $\bigcup_a\mathcal F_a$.
\item $|\mathcal F_a|=2^\kappa-1$ is odd, and every set $A\subseteq T$ with $0<|A|<\kappa$ lies in an even number of members of $\mathcal F_a$ (the $\chi$ with $(\mathsf L_a\chi)_t=1$ for all $t\in A$ are the solutions of fewer than $\kappa$ linear equations in $\kappa$ unknowns, and $0$ is not a solution).
\end{enumerate}
Put $u_a=\sum_{c\in\mathcal F_a}\partial^cu$, $v_a=\sum_{c\in\mathcal F_a}\partial^{T\setminus c}v$ and $\mu=u\,\partial^Tv$. By (i) all $u_0v_{a'}$ are $d$-good. By~\eqref{pke-from-three-xors:table:eq:leib}, $\partial^cu\cdot\partial^{T\setminus c'}v$ is the sum of the $\partial^A(u\,\partial^{c\setminus A}\partial^{T\setminus c'}v)$, $A\subseteq c$, and $\partial^{c\setminus A}\partial^{T\setminus c'}$ is $0$ or $\partial^{T'}$ with $T'\subseteq T\setminus(c'\setminus c)$. So this product is $d$-good for $c\ne c'$, by (i). The case $c=c'$ occurs in $u_av_{a'}$ only for $a=a'$, and then the product is $\sum_{A\subseteq c}\mu_A$ with $\mu_A=\partial^A(u\,\partial^{T\setminus A}v)$, where $\mu_\emptyset=\mu$ and $\mu_A$ is $d$-good for $|A|\ge\kappa$. By (ii), the sum over $c\in\mathcal F_a$ is $\mu$ plus terms $\mu_A$ with $|A|\ge\kappa$. So Step~1 applies.

\emph{Step 3. Passing to the next binary digit.} For a function $v(x)\in R$ let $\mathrm G(j,v,d)$ say that all products of a $j$-section of $y$ and a $j$-section of $v$ are $d$-good. \emph{We claim that for $j<b$, if $\mathrm G(j,E_{j,T}v,d)$ holds for all $|T|\le h_0$, then $\mathrm G(j+1,v,d')$ holds with $d'+1=(2N)^{128p_1}(d+1)$.}

Let $u,v'$ be $j$-sections of $y$ and $v$. The $j$-sections of $E_{j,T}v$ are the $\partial^Tv'$, so the hypothesis is that of Step~2 for $v'$ and $h=h_0$. Each application of Step~2 multiplies $d+1$ by at most $2N$ and $h$ by at least $1+1/128$. Thus $128$ applications at least double $h$. After $128p_1$ applications we have $h\ge p$, and all $u\,\partial^Tv'$ are $d'$-good. By~\eqref{pke-from-three-xors:table:eq:leib} so are all $\partial^{T'}u\cdot\partial^Tv'$, hence all $u_{\mathsf a}(\tbY^2)\,v'_{\mathsf a'}(\tbY^2)$ for $1$-sections $u_{\mathsf a},v'_{\mathsf a'}$ of $u,v'$, hence all $u_{\mathsf a}v'_{\mathsf a'}$, by a linear map that sends each $\tbY^{2\mathsf a}$ to $\tbY^{\mathsf a}$.

\emph{Conclusion.} By induction on $j\le b$, $\mathrm G(j,E_{j,T_j}\cdots E_{b-1,T_{b-1}}x,d_j)$ holds for all sets $T_j,\dots,T_{b-1}$ of at most $h_0$ elements, with $d_j+1=(2N)^{128jp_1}$. Let $j=b$. Every product $x_{\mathsf a}y_{\mathsf a'}$ is a coefficient of the product of a $b$-section of $y$ and a $b$-section of $x$, one of which is a bit. So it is $d_b$-good, and $d_b+1=2^{128\,b(b'+1)p_1}\le\Gamma$.
\end{proof}

\subsection{Decoding and halving}

We will use several linear forms in the pointer as the coordinates
of a codeword. Each coordinate is multiplied by a separate monomial
$\alpha_\kappa$ and perturbed by an error $\epsilon_\kappa$ of lower
degree. The following identity cancels every term involving between
one and $e$ errors.

\begin{lemma}[Decoder identity]\label{pke-from-three-xors:table:lem:dec}
Let $e,\mu\in\N$, let $\mathcal X$ be a set, $\phi\colon\mathcal X\to\F$, and $\ell\colon\mathcal X\to\F^{\mu}$ a map such that $\ell(x),\ell(x')$ differ in more than $2e$ places for $x\ne x'$. There are functions $\Theta$ on $\F^{\mu}\times\F^{\mu}$ and $\psi_A$ on $\mathcal X$, $A\subseteq[\mu]$, such that for all $x\in\mathcal X$ and $\alpha,\epsilon\in\F^{\mu}$
\[\Theta\bigl(\alpha,(\alpha_\kappa\ell_\kappa(x)+\epsilon_\kappa)_\kappa\bigr)=\phi(x)\,\alpha^{[\mu]}+\sum_{|A|>e}\psi_A(x)\,\epsilon^A\alpha^{[\mu]\setminus A}.\]
\end{lemma}
\begin{proof}
For $\xi\in\F^{\mu}$ let $\hat\phi(\xi)=\phi(x)$ if $\xi$ differs from $\ell(x)$ in at most $e$ places, which holds for at most one $x$, and $\hat\phi(\xi)=0$ if there is no such $x$. Let $\Theta(\alpha,v)=\sum_\xi\hat\phi(\xi)\prod_\kappa(v_\kappa+\alpha_\kappa(\xi_\kappa+1))$. At $v_\kappa=\alpha_\kappa\ell_\kappa(x)+\epsilon_\kappa$ the factor is $\epsilon_\kappa+\alpha_\kappa[\xi_\kappa=\ell_\kappa(x)]$. Expanding gives the sum over all $A$ of $\psi_A(x)\epsilon^A\alpha^{[\mu]\setminus A}$, where $\psi_A(x)$ is the sum of $\hat\phi(\xi)$ over the $2^{|A|}$ strings $\xi$ that agree with $\ell(x)$ outside $A$. For $|A|\le e$ this is $2^{|A|}\phi(x)$, which is $0$ unless $A=\emptyset$.
\end{proof}

The next identity is used for the products of functions in
Lemma~\ref{pke-from-three-xors:pads:lem:rounds}. The idea from
communication complexity~\cite{BGKL03} is to divide the monomials
in two groups according to which of two strings has lower degree.
Here the bit $\sigma$ may multiply the terms of low degree in
$\eta$, while the remaining polynomial $F$ uses only
$\beta+\eta$ and $\beta$.

\begin{lemma}[Halving]\label{pke-from-three-xors:table:lem:halve}
Let $M$ be a set with $|M|\le2d+1$. There are polynomials $a_{M'}(\sigma,z)$ for $M'\subseteq M$, $|M'|\le d$, each of degree at most $1$ in $\sigma$ and at most $|M|$ in $z$, and a sum $F(u,u')$ of at most $2^{|M|}$ monomials of degree at most $|M|$, such that for all $\sigma\in\F$ and $\eta,z\in\F^M$, with $\beta=z+\sigma\eta$,
\[\sigma\,\eta^M=\sum_{M'}a_{M'}(\sigma,z)\,\eta^{M'}+F(\beta+\eta,\beta).\]
\end{lemma}
\begin{proof}
Split $(u+u')^M=\sum_{J\subseteq M}u^{M\setminus J}u'^J$ into the sum $F_1(u,u')$ over $|J|\le d$ and the sum $F(u,u')$ over $|J|>d$. Then $F_1$ has degree at most $d$ in $u'$, and $F$ has degree at most $d$ in $u$. We have
\[\sigma\,\eta^M=\sigma\,F_1(z,z+\eta)+(1+\sigma)\,F(z+\eta,z)+F(\beta+\eta,\beta).\]
Indeed, for $\sigma=1$ we have $\beta=z+\eta$, and the right side is $F_1(z,z+\eta)+F(z,z+\eta)=\eta^M$. For $\sigma=0$ we have $\beta=z$, and the last two terms cancel. Expand the first two terms in $\eta$.
\end{proof}


\section{The public windows and their pads}\label{pke-from-three-xors:sec:pads}

All the thin codes are made from windows. This section builds those windows and the accompanying pads.

Its first result, Theorem~\ref{pke-from-three-xors:pads:thm:meets}, holds unconditionally. Let there be $n$ coordinates. For a constant $\kappa$ and numbers $u\ll\ell\ll n$, the theorem gives a family of $2^{O(u)}$ sets of coordinates. Some pairs of sets are deliberately disjoint, but any $\kappa$ sets that include none of those pairs have $10\ell$ coordinates in common. We want the disjoint pairs for the cuts, and we want the overlaps because they keep products thin.

Its second result, Proposition~\ref{pke-from-three-xors:pads:prop:forms}, equips this family with pads given pseudorandom arrays of two-part forms. The two cannot be built separately, because the leftovers of a pad dictate the windows (Section~\ref{pke-from-three-xors:pads:sec:tree}). We organize them in a tree. In the application to two-part forms, each inner node uses at most $\omega$ products per table entry. After restriction to the node's path, the remainder is a sum of terms each blind to a path at the next depth. The pseudorandom tables at that depth, or the uniform mask at the leaves, hide these terms.

All later parts use the definitions in Sections~\ref{pke-from-three-xors:pads:sec:sys} and~\ref{pke-from-three-xors:pads:sec:pad}. After Section~\ref{pke-from-three-xors:pads:sec:tree} has built the tree, the last three subsections prove and apply the identities. Only their conclusion is needed in the later parts.

\paragraph{Conventions.} We fix the set $X$ of coordinates, with $n=|X|$. The letter $x$ stands for a coordinate in Sections~\ref{pke-from-three-xors:pads:sec:sys} and~\ref{pke-from-three-xors:pads:sec:tree} and for a point elsewhere. Apart from the notation of definitions, of Construction~\ref{pke-from-three-xors:pads:con:tree} and of partitioned sets (start of Section~\ref{pke-from-three-xors:pads:sec:node}), all notation is local to its subsection. The results of Sections~\ref{pke-from-three-xors:pads:sec:node} and~\ref{pke-from-three-xors:pads:sec:players} do not refer to set systems or to the tree, whose symbols are reused there. Within this section, \emph{nodes} are nodes of this tree, and \emph{labels}, written $\lambda$, are unrelated to the labels in garbling and in the hint problem. A \emph{pad} is a structured table in the sense of Definition~\ref{pke-from-three-xors:pads:def:pad}, as opposed to a one-time pad in the sense of Definition~\ref{pke-from-three-xors:prelim:def:shallow}.

\subsection{Set systems}\label{pke-from-three-xors:pads:sec:sys}

The later reductions are constantly intersecting windows and must know each time that the result is large. We would rather not find this out by counting coordinates, so we give each coordinate a \emph{label}. A \emph{literal} is a simple condition on labels, and we describe windows by literals. A window is sure to be large if it contains all the coordinates that satisfy some $\kappa$ literals, no two of which conflict. This criterion can be checked just by looking at the symbols.

The conditions are of three kinds. A \emph{bipartition} divides the coordinates into two sides. A \emph{partition} marks off several disjoint sets. A \emph{region code} gives a large collection of cuts. It divides the coordinates into \emph{regions}, each \emph{chunk} divides each region into two sides, and a \emph{name} picks one chunk for every region. The literals also include the nodes of the tree, which are not in conflict with anything.

\begin{definition}[Signature, label, literal]\label{pke-from-three-xors:pads:def:sig}
A \emph{signature} consists of finite sets $\mathcal C$ (\emph{region codes}), $\mathcal A\ne\emptyset$ (\emph{regions}), $\mathcal H$ (\emph{chunks}), $\mathcal P$ (\emph{bipartitions}), $\mathcal Q$ (\emph{partitions}) and $\mathcal I$ (\emph{parts}). It is \emph{$(m,u)$-small} if $|\mathcal A|\le m$, $|\mathcal I|<m$ and $|\mathcal C|,|\mathcal H|,|\mathcal P|,|\mathcal Q|\le2^u$. A \emph{sign} is an element of $\{+,-\}$. A \emph{label} $\lambda$ is a tuple of four maps
\[\lambda^1\colon\mathcal C\to\mathcal A,\qquad\lambda^2\colon\mathcal C\times\mathcal A\times\mathcal H\to\{+,-\},\qquad\lambda^3\colon\mathcal P\to\{+,-\},\qquad\lambda^4\colon\mathcal Q\to\mathcal I\sqcup\{*\}.\]
Let $\mathcal N$ be a further finite set, whose elements are called \emph{nodes}; all these sets are taken to be disjoint. The \emph{literals} are the objects in the following table, where $s$ is a sign.
\begin{center}
\begin{tabular}{lll}\toprule
literal & \emph{satisfied} by $\lambda$ if & \emph{source}\\\midrule
$\nu\in\mathcal N$ & always & none\\
$(s,c,j,a)$, $c\in\mathcal C$, $j\in\mathcal A$, $a\in\mathcal H$ & $\lambda^1(c)=j$ and $\lambda^2(c,j,a)=s$ & $c$\\
$(s,p)$, $p\in\mathcal P$ & $\lambda^3(p)=s$ & $p$\\
$(s,q,i)$, $q\in\mathcal Q$, $i\in\mathcal I$ & $\lambda^4(q)=i$ for $s={+}$, $\ \lambda^4(q)\ne i$ for $s={-}$ & $q$\\\bottomrule
\end{tabular}
\end{center}
Two literals \emph{conflict} if they differ in the sign only, or have the form $(s,c,j,a)$, $(s',c,j',a')$ with $j\ne j'$, or the form $(+,q,i)$, $(+,q,i')$ with $i\ne i'$. A \emph{term} is a set of literals, and it is \emph{consistent} if no two of its literals conflict. A \emph{name} is an element of $\mathcal H^{\mathcal A}$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:pads:lem:label}
Conflicting literals have the same source, and a node conflicts with no literal. A term is consistent if and only if some label satisfies all its literals.
\end{lemma}
\begin{proof}
The first sentence follows from the definition, and no label satisfies two conflicting literals. Let $L$ be consistent. For each $c$ at most one region $j$ occurs in literals $(s,c,j,a)\in L$; let $\lambda^1(c)$ be this region, or any region if there is none. Let $\lambda^2(c,j,a)$ and $\lambda^3(p)$ be $+$ if and only if $(+,c,j,a)\in L$ and $(+,p)\in L$, respectively. For each $q$ at most one $i$ has $(+,q,i)\in L$; let $\lambda^4(q)$ be this $i$, or $*$ if there is none. A literal of $L$ with sign $-$ is satisfied because the literal with the other sign is not in $L$.
\end{proof}

\begin{definition}[Set system]\label{pke-from-three-xors:pads:def:system}
A \emph{set system} on $X$, for a signature and a set $\mathcal N$ of nodes, consists of a label $\lambda_x$ for each $x\in X$, a set $X_0\subseteq X$, sets $\pi(\nu),\bel(\nu)\subseteq X$ (the \emph{path} of $\nu$ and the coordinates \emph{below} $\nu$) and a \emph{depth} $\dep(\nu)\in\N$ for each node, a node $\nu_0$ (the \emph{root}) and numbers $d_1\le d_2$ such that
\begin{enumerate}[label=(\roman*),nosep]
\item $\pi(\nu_0)=\emptyset$ and $\dep(\nu_0)=0$;
\item $X_0\subseteq\bel(\nu)$ if $\dep(\nu)<d_1$, $\ \bel(\nu)\subseteq X_0$ if $\dep(\nu)\ge d_1$, and $\bel(\nu)=\emptyset$ if $\dep(\nu)=d_2$;
\item $\pi(\nu)\cap X_0=\emptyset$ if $\dep(\nu)\le d_1$.
\end{enumerate}
The \emph{zones} are $X_0$ (the lower zone), $X_1=X\setminus X_0$ (the upper zone) and $X$. The \emph{set of a node} is $\set\nu=\pi(\nu)\cup\bel(\nu)$; the set $\set l$ of another literal $l$ consists of the $x$ such that $\lambda_x$ satisfies $l$; the set of a term is $\set L=\bigcap_{l\in L}\set l$, with $\set\emptyset=X$. The \emph{set of sign $s$ of the name $y$ in the region code $c$} is
\[S^s_c(y)=\bigcup_{j\in\mathcal A}\set{(s,c,j,y_j)}.\]
A \emph{$\kappa$-basic set} is the intersection of a zone with $\set L$ for a consistent term $L$ of at most $\kappa$ literals, and $U_\kappa$ is the sum of the spaces $\Bl(W)$ over all $\kappa$-basic sets $W$. The system is \emph{$\kappa$-wise $w$-intersecting} if every $\kappa$-basic set has at least $w$ elements.
\end{definition}

For the time being, the path of a node and the coordinates below it are just sets that satisfy (i)--(iii). The choice of these two words will become clear in Section~\ref{pke-from-three-xors:pads:sec:tree}.

Using $2|\mathcal A||\mathcal H|$ literals, a region code specifies a family of cuts $S^+_c(y)$ indexed by $|\mathcal H|^{|\mathcal A|}$ names. By part~(c) of the next lemma, for two different names each of the four intersections of sides contains a $2$-basic set. In particular, different names yield distinct cuts in a $2$-wise $1$-intersecting system. We need exactly this to merge products, as in~\eqref{eq:merge}.

\begin{lemma}\label{pke-from-three-xors:pads:lem:system}\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item Conflicting literals have disjoint sets. The sets $\set{(+,p)}$ and $\set{(-,p)}$ are complementary, and so are $\set{(+,q,i)}$, $\set{(-,q,i)}$ and $S^+_c(y)$, $S^-_c(y)$.
\item We have $\set\nu=\pi(\nu)$ if $\dep(\nu)=d_2$, $\ \set\nu\cap X_1=\pi(\nu)$ if $\dep(\nu)=d_1$, and $X_0\subseteq\set\nu$ if $\dep(\nu)<d_1$.
\item $S^s_c(y)\supseteq\set{(s,c,j,y_j)}$ for every region $j$. If $y_j\ne y'_j$, then for all signs $s,s'$ the term $L=\{(s,c,j,y_j),(s',c,j,y'_j)\}$ is consistent and $\set L\subseteq S^s_c(y)\cap S^{s'}_c(y')$.
\item Let $N$ be the number of literals. If the system is $\kappa$-wise $w$-intersecting, then $\dim U_\kappa\le3(N+1)^\kappa2^{n-w}$. If the signature is $(m,u)$-small, $m,|\mathcal N|\le2^u$ and $u\ge3$, then $N+1\le2^{4u}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For the last pair, $x\in S^s_c(y)$ holds if and only if $\lambda^2_x(c,j,y_j)=s$ for $j=\lambda^1_x(c)$. The remaining claims of (a), as well as (b) and (c), follow from the definitions. (d) There are three zones and at most $(N+1)^\kappa$ terms of at most $\kappa$ literals (Lemma~\ref{pke-from-three-xors:prelim:lem:binom}(c)), and $\dim\Bl(W)=2^{n-|W|}$. Finally $N+1\le2^u+2\cdot2^{3u}+2\cdot2^u+2\cdot2^{2u}+1\le8\cdot2^{3u}$.
\end{proof}

\begin{lemma}[Names]\label{pke-from-three-xors:pads:lem:naming}
A set of at most $|\mathcal H|^{r}$ objects, $r\le|\mathcal A|$, $\mathcal H\ne\emptyset$, has an injective map to the set of names.\qed
\end{lemma}

Section~\ref{pke-from-three-xors:sec:rows} will go down a chain of smaller and smaller sets of coordinates. The chain has to fit the depths of the nodes.

\begin{definition}[Filtration]\label{pke-from-three-xors:pads:def:levels}
A \emph{filtration} of a set system consists of a number $B$ (its \emph{length}), subsets $\emptyset=\low(0)\subseteq\low(1)\subseteq\cdots$ of $X$ with $\low(B)=X$, and numbers $\dep(b)\le d_2$, $b\in\N$, with $\dep(B)=0$, such that for all $b$ and all nodes $\nu$:
\begin{description}[nosep]
\item[(Inner)] $\low(b)\subseteq\bel(\nu)$ if $\dep(\nu)<\dep(b)$;
\item[(Leaf)] $\bel(\nu)\subseteq\low(b)$ if $\dep(\nu)=\dep(b)$;
\item[(Start)] $\set\nu\cap\low(b+1)\subseteq\low(b)$ if $\dep(\nu)=\dep(b+1)$.
\end{description}
The argument of $\dep$, a node or a number, indicates which of the two functions is meant.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:pads:lem:levels}
We have $\low(b)\subseteq\set\nu$ if $\dep(\nu)<\dep(b)$, and $\set\nu\subseteq\pi(\nu)\cup\low(b)$ if $\dep(\nu)=\dep(b)$. If $B\ge1$, then $\set{\nu_0}\subseteq\low(B-1)$.
\end{lemma}
\begin{proof}
Use (Inner), (Leaf), and (Start) with $b=B-1$.
\end{proof}

We can show that an intersection of windows is large without exact knowledge of their literals, so long as we know how many there are and that they come from supplies that cannot conflict.

\begin{definition}[Pool, pool term, large set]\label{pke-from-three-xors:pads:def:fresh}
A \emph{pool} is a set of literals. Two pools are \emph{non-conflicting} if no literal of one conflicts with a literal of the other. For a pool $\Own$ and a label $\lambda$ let $\Own|\lambda$ be the set of the literals of $\Own$ that $\lambda$ satisfies. For $c\in\N$, a term is an \emph{$(\Own,c)$-term} if it is consistent and has at most $c$ literals, each of which is a node or lies in $\Own$; we say \emph{pool term} when the pool and the bound are clear from the context. For $U,W\subseteq X$, the set $W$ is \emph{$(\Own,c)$-large in $U$} if $U\cap\set L\subseteq W$ for some $(\Own,c)$-term $L$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:pads:lem:fresh}\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item The properties ``$L$ is an $(\Own,c)$-term'' and ``$W$ is $(\Own,c)$-large in $U$'' are preserved when $\Own$, $c$, $W$ increase and $U$ decreases. Subsets of non-conflicting pools are non-conflicting.
\item Pools without a common source are non-conflicting. For all $\Own,\Own',\lambda$ the pools $\Own|\lambda$ and $\Own'|\lambda$ are non-conflicting. The empty pool and any pool are non-conflicting.
\item If $L$ is an $(\Own,c)$-term, $L'$ is an $(\Own',c')$-term and $\Own,\Own'$ are non-conflicting, then $L\cup L'$ is an $(\Own\cup\Own',c+c')$-term. A term that consists of one node is an $(\emptyset,1)$-term.
\item Let $\Own,\Own'$ be non-conflicting, let $W$ be $(\Own,c)$-large in $U$ and $W'$ be $(\Own',c')$-large in $U'$. Then $W\cap W'$ is $(\Own\cup\Own',c+c')$-large in $U\cap U'$. If $W\subseteq U'$, then $W'$ is $(\Own\cup\Own',c+c')$-large in $U$. For every node $\nu$ the set $W\cap\set\nu$ is $(\Own,c+1)$-large in $U$.
\item If $W$ is $(\Own,c)$-large in a zone and $c\le\kappa$, then $\Bl(W)\subseteq U_\kappa$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) is clear, and (b), (c) follow from Lemma~\ref{pke-from-three-xors:pads:lem:label}. (d) Let $L,L'$ be the two terms. Then $\set{L\cup L'}=\set L\cap\set{L'}$, so $U\cap U'\cap\set{L\cup L'}\subseteq W\cap W'$, and $U\cap\set{L\cup L'}\subseteq U'\cap\set{L'}\subseteq W'$ if $W\subseteq U'$. The set $\set\nu$ is $(\emptyset,1)$-large in $X$. (e) $W$ contains a $\kappa$-basic set.
\end{proof}

\subsection{Pads}\label{pke-from-three-xors:pads:sec:pad}

A single pad is too limited for the reductions, which need whole arrays of pads that share their factors and are jointly pseudorandom. The reductions also need pads that are blind to a given set $D$, and it must be possible for them to cut the tree off at any depth.

\begin{definition}[Mask system, pad]\label{pke-from-three-xors:pads:def:pad}
A \emph{mask system} on $X$ consists of finite sets $\mathcal Y$, $\mathcal E$ and sets $\Omega(\eta),\Pi(\vartheta)\subseteq X$ for $\eta\in\mathcal Y$, $\vartheta\in\mathcal E$. The space of \emph{masks} over $D\subseteq X$ is $\Mk(D)=\sum_{\vartheta\in\mathcal E}\Bl(D\cup\Pi(\vartheta))$. Let $A,B$ be finite sets and $D,S(\eta)\subseteq X$, $\eta\in\mathcal Y$. An \emph{$(s,\eps)$-pad for $(A,B,D,S)$} consists of a finite nonempty set of \emph{keys} $\mathsf k$ and tables
\[P_{\eta,\alpha}(\mathsf k)\in\Bl\bigl(D\cup(\Omega(\eta)\setminus S(\eta))\bigr),\qquad Q_{\eta,\beta}(\mathsf k)\in\Bl\bigl(D\cup(\Omega(\eta)\cap S(\eta))\bigr)\qquad(\eta\in\mathcal Y,\ \alpha\in A,\ \beta\in B)\]
such that, for a uniform key $\mathsf k$ and a uniform $\zeta\in\Mk(D)^{A\times B}$,
\[\Bigl(\zeta_{\alpha\beta}+\sum_{\eta\in\mathcal Y}P_{\eta,\alpha}(\mathsf k)\,Q_{\eta,\beta}(\mathsf k)\Bigr)_{\alpha,\beta}\ \ind{s}{\eps}\ \Un\bigl(\Bl(D)^{A\times B}\bigr).\]
The mask system \emph{has $(s,\eps)$-pads of width $v$} if such a pad exists for all $D$, $S$ and all $A,B$ with $|A|,|B|\le2^v$. For a set system, a depth $e\le d_2$ and a finite set $J$, the \emph{tree truncated at depth $e$} (\emph{truncated tree}) is the mask system $\Tr_e(J)$ with
\[\mathcal Y=\{\nu:\dep(\nu)<e\}\times J,\qquad\Omega(\nu,j)=\set\nu,\qquad\mathcal E=\{\nu:\dep(\nu)=e\},\qquad\Pi(\nu)=\pi(\nu).\]
\end{definition}

The sets $S(\eta)$ are the \emph{cuts} of the pad, and $\zeta$ is its \emph{mask}. The factors, which are determined by the key, respect the cut $S(\eta)$ only inside $\Omega(\eta)$. Entries share their factors $P$ if they have the same $\alpha$, and their factors $Q$ if they have the same $\beta$.

We work with pads only inside reductions, where their keys are fixed as advice. The mask system $\Tr_e(J)$ does not depend on the labels. Because a pad for $(A,B,D,S)$ restricts to a pad for subsets of $A$ and $B$, it suffices to consider $A=B=\F^v$.

An \emph{array} is a family of tables $f_{\alpha\beta}$, $\alpha\in A$, $\beta\in B$. The following notion corresponds to the algebraic part of the definition of a pad.

\begin{definition}[Splitting]\label{pke-from-three-xors:pads:def:split}
Let $Y\subseteq X$, let $J$ be a finite set and $\Theta$ a space of tables. An array $f$ \emph{splits over $Y$ modulo $\Theta$ with index set $J$} if for all sets $S_j\subseteq X$, $j\in J$, there are tables $P_{j,\alpha}\in\Bl(Y\setminus S_j)$ and $Q_{j,\beta}\in\Bl(Y\cap S_j)$ with $f_{\alpha\beta}+\sum_{j\in J}P_{j,\alpha}Q_{j,\beta}\in\Theta$ for all $\alpha,\beta$.
\end{definition}

If $f$ and $f'$ split with index sets $J$ and $J'$, then $f+f'$ splits with index set $J\sqcup J'$. The index set can be replaced by any set of at least the same size (by taking zero tables), $\Theta$ can be enlarged, and elements of $\Theta$ can be added to the entries.

Informally, $\Theta$ is the space of leftovers. After restriction, each summand must be blind to the path of some node one level deeper. The node may differ across summands. A hybrid argument that climbs the tree then gives pads. The mask absorbs the leftovers of the deepest inner nodes. When that is done, the products of those nodes can be replaced by their pseudorandom tables. These can in turn be replaced by uniform ones, which absorb the leftovers one level up. At the root, the table is uniform on all of $\Bl(D)$.

\begin{lemma}\label{pke-from-three-xors:pads:lem:split}
Consider a set system and a finite set $J$. For every node $\nu$ with $\dep(\nu)<d_2$ let $\Theta_\nu$ be the sum of the spaces $\Bl(W)$ over all $W\subseteq X$ such that $\pi(\nu')\subseteq\pi(\nu)\cup W$ for some node $\nu'$ of depth $\dep(\nu)+1$, and let $\mathsf k\mapsto(f^\nu_{\alpha\beta}(\mathsf k))_{\alpha,\beta\in\F^v}$ be an $(s,\eps)$-pseudorandom map to arrays all of whose values split over $\bel(\nu)$ modulo $\Theta_\nu$ with index set $J$. Then $\Tr_e(J)$ has $(s,|\mathcal N|\eps)$-pads of width $v$ for every $e\le d_2$.
\end{lemma}
\begin{proof}
Fix $D$, $S$ and $A=B=\F^v$. Let $\nu$ have depth below $e$, put $D_\nu=D\cup\pi(\nu)$, and write $\varphi^\circ$ for the table $x\mapsto\varphi(x[D_\nu\leftarrow0])$. The map $\varphi\mapsto\varphi^\circ$ is a projection and a ring homomorphism with image $\Bl(D_\nu)$, and it maps $\Bl(W)$ into $\Bl(D_\nu\cup W)$ (Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(b)). For each key $\mathsf k_\nu$ of $f^\nu$ take tables $P_{j,\alpha},Q_{j,\beta}$ for the sets $S_j=S(\nu,j)$, and let $P_{(\nu,j),\alpha}=P_{j,\alpha}^\circ$ and $Q_{(\nu,j),\beta}=Q_{j,\beta}^\circ$. A key of the pad is a tuple $(\mathsf k_\nu)_\nu$. The tables lie in the required spaces, since $\set\nu\setminus S_j\subseteq\pi(\nu)\cup(\bel(\nu)\setminus S_j)$ and $\set\nu\cap S_j\subseteq\pi(\nu)\cup(\bel(\nu)\cap S_j)$.

Apply Lemma~\ref{pke-from-three-xors:prelim:lem:fill} with the nodes of depth below $e$ as indices, the depth as rank, $M=\Mk(D)^{A\times B}$, $V_\nu=\Bl(D_\nu)^{A\times B}$, $G_\nu(\mathsf k_\nu)=(f^\nu_{\alpha\beta}(\mathsf k_\nu)^\circ)_{\alpha,\beta}$ and $H_\nu(\mathsf k_\nu)=(\sum_jP_{(\nu,j),\alpha}Q_{(\nu,j),\beta})_{\alpha,\beta}$. We have $G_\nu(\mathsf k_\nu)\ind s\eps\Un(V_\nu)$ by Lemmas~\ref{pke-from-three-xors:prelim:lem:tab}(b) and~\ref{pke-from-three-xors:prelim:lem:ind}(c). Each entry of $G_\nu(\mathsf k_\nu)+H_\nu(\mathsf k_\nu)$ lies in $\Theta_\nu^\circ$, hence in the sum of the spaces $\Bl(D\cup\pi(\nu'))$ with $\dep(\nu')=\dep(\nu)+1\le e$; such a space is a summand of $\Mk(D)$ or equals $\Bl(D_{\nu'})$ for an index $\nu'$ of larger rank. Finally $M+\sum_\nu V_\nu=\Bl(D)^{A\times B}$, because all summands lie in this space and the root, which is an index if $e>0$ and lies in $\mathcal E$ if $e=0$, contributes $\Bl(D\cup\pi(\nu_0))=\Bl(D)$.
\end{proof}

\subsection{The tree}\label{pke-from-three-xors:pads:sec:tree}

We divide the coordinates into \emph{segments} that grow rapidly in size, then group the segments into \emph{tiers}. A \emph{step} divides one segment at random into \emph{columns} and picks $z$ of them. A node is a sequence of steps that descends through the tiers. Its path is the union of the columns it has picked. Its set consists of its path and the tiers it has not yet reached.

Two constraints decide the numbers. First, the identities at a node require six segments that the node has not used, each with many more columns than there are coordinates in lower segments (Section~\ref{pke-from-three-xors:pads:sec:forms}). A node provides for this by leaving five segments of each tier unused when it moves on to the next.

Second, the sets of any $\kappa$ nodes must overlap. If we allow enough tiers, and enough segments in each, there is a segment that each of these nodes either has used or has not reached, and on which no two of them part ways. It has many more coordinates than columns, so their random columns overlap there. How many segments we need for this depends only on $\kappa$.

Fix $\kappa\ge1$ and define
\[B=2(\kappa+1),\quad p=\kappa(\kappa+5)+1,\quad R=B(p+5),\quad e_0=6,\quad e_{r+1}=\kappa(e_r+2)+8,\quad E=e_R .\]

\begin{construction}\label{pke-from-three-xors:pads:con:tree}
Let $\omega=2^j\ge2$, $z\ge1$, $n\ge\omega^Ez$ and $X=[n]$. A \emph{segment} is a pair $\phi=(b,i)$ with $0\le b<B$ and $0\le i<p+5$; its \emph{tier} is $b$ and its \emph{rank} is $\rk\phi=b(p+5)+i\in\{0,\dots,R-1\}$. Let
\[\mathsf s_0=0,\qquad\mathsf y_r=\omega\,(10\,\omega^2+\mathsf s_r),\qquad\mathsf s_{r+1}=\mathsf s_r+24\,\omega^2\mathsf y_r^\kappa .\]
The segment $\phi$ of rank $r$ has $K_\phi=z\mathsf y_r$ \emph{columns}, and its set $X_\phi$ of coordinates consists of the $x$ with $z\mathsf s_r<x\le z\mathsf s_{r+1}$, and for $r=R-1$ also of all $x>z\mathsf s_R$. We show below that $z\mathsf s_R\le n$. Let $\fl(x)$ be the segment of $x$.

A \emph{step} is a pair $(\phi,T)$ of a segment and a set $T\subseteq[K_\phi]$ with $|T|=z$. A \emph{node} is a sequence $\nu=(\tau_0,\dots,\tau_{d-1})$ of steps on different segments such that the segment of $\tau_m$ has the tier $B-1-\lfloor m/p\rfloor$. Its depth is $\dep(\nu)=d\le Bp$ and its \emph{tier} is $b(\nu)=B-1-\lfloor d/p\rfloor\ge-1$. The node $\nu$ \emph{takes the step $\tau_m$ at the node} $(\tau_0,\dots,\tau_{m-1})$, and it \emph{uses} the segments of its steps.

The free parameters of the construction are a signature, a label $\lambda_x$ for each $x\in X$, and a column $\col_\mu(x)\in[K_{\fl(x)}]$ for each $x\in X$ and each node $\mu$. Let $\low(b)$ be the set of the coordinates in segments of tier below $b$, for $b\ge-1$, and put $X_0=\low(\kappa+1)$, $\bel(\nu)=\low(b(\nu))$,
\[\pi(\nu)=\{x:\ \nu\text{ takes a step }(\fl(x),T)\text{ at a node }\mu\text{ with }\col_\mu(x)\in T\},\]
$\nu_0$ the empty sequence, $d_1=(\kappa+1)p$, $d_2=Bp$ and $\dep(b)=\max(B-b,0)\,p$.
\end{construction}

\begin{theorem}\label{pke-from-three-xors:pads:thm:meets}
Let $\omega=2^j\ge R(R+Ej+2)$, $z\ge1$, $n\ge\omega^Ez$, $u=\omega z$ and $\ell=\omega u$.
\begin{enumerate}[label=(\alph*),nosep]
\item There are at most $2^u$ nodes, and $24\ell\le n$.
\item For every signature and all labels and columns, Construction~\ref{pke-from-three-xors:pads:con:tree} gives a set system with the filtration $(B,\low,\dep)$ and $d_1>0$.
\item For every $(\omega,u)$-small signature, if all values of all labels and all columns are drawn uniformly and independently, the system is $\kappa$-wise $10\ell$-intersecting with probability at least $1/2$.
\item For every $(\omega,u)$-small signature the number $N$ of literals satisfies $2^u(N+1)^\kappa\le2^\ell$, and $\dim U_\kappa\le2^{n-9\ell}$ if the system is $\kappa$-wise $10\ell$-intersecting.
\item For every segment, $K_\phi=\omega\,(10\ell+n_{<\phi})\le n$, where $n_{<\phi}$ is the number of coordinates in segments of smaller rank.
\end{enumerate}
\end{theorem}

The hypothesis on $j$ holds for all $j$ above a bound depending only on $\kappa$.

A segment $\phi$ of tier $b$ is \emph{compatible} with a set $\mathcal M$ of nodes if every $\nu\in\mathcal M$ satisfies $b<b(\nu)$ or uses $\phi$, and any two nodes of $\mathcal M$ that take a step on $\phi$ at the same node take the same step there.

\begin{lemma}\label{pke-from-three-xors:pads:lem:floors}\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item If $\dep(\nu)<d_2$, then at least six segments of the tier $b(\nu)$ are not used by $\nu$. For such a segment $\phi$ and every step $(\phi,T)$, appending the step to $\nu$ gives a node $\nu'$ with $\pi(\nu')=\pi(\nu)\cup\{x\in X_\phi:\col_\nu(x)\in T\}$.
\item For every set $\mathcal M$ of at most $\kappa$ nodes, each zone contains $X_\phi$ for a segment $\phi$ that is compatible with $\mathcal M$.
\end{enumerate}
\end{lemma}
\begin{proof}
A node $\nu$ uses one segment of the tier $b$ for each $m<\dep(\nu)$ with $\lfloor m/p\rfloor=B-1-b$. There are at most $p-1$ such $m$ if $b=b(\nu)$, and exactly $p$ if $b(\nu)<b<B$. This gives (a).

(b) It suffices to treat $X_0$ and $X_1$. Each of these zones consists of $\kappa+1$ tiers, so it has a tier $b$ that differs from all $b(\nu)$, $\nu\in\mathcal M$. Each $\nu\in\mathcal M$ with $b(\nu)<b$ leaves five segments of this tier unused. Two nodes take different steps at a common node $\mu$ only if $\mu$ is their longest common prefix, so each pair of nodes violates the second condition for at most one segment. At most $5\kappa+\kappa^2<p+5$ segments of the tier $b$ are excluded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:pads:thm:meets}]
We show $\mathsf s_r\le\omega^{e_r}$ by induction. As $10\omega^2\le\omega^6\le\omega^{e_r}$, we get $\mathsf y_r\le2\omega^{e_r+1}\le\omega^{e_r+2}$, and with $24\le\omega^5$ also $\mathsf s_{r+1}\le2\omega^{7+\kappa(e_r+2)}\le\omega^{e_{r+1}}$. So $z\mathsf s_R\le n$, the segment of rank $r$ has at least $24\ell\mathsf y_r^\kappa$ coordinates (note $\ell=\omega^2z$), $n_{<\phi}=z\mathsf s_r$, and $\mathsf y_r\le\mathsf s_{r+1}\le\omega^E$. This gives (e) and $24\ell\le n$.

(a) By Lemma~\ref{pke-from-three-xors:prelim:lem:binom}(a) there are at most $R(4\omega^E)^z=R\,2^{(Ej+2)z}$ steps. A node is a list of at most $Bp\le R$ steps, and $R+1\le2^R$. So there are at most $2^{R(R+(Ej+2)z)}\le2^{\omega z}$ nodes.

(b) Only (ii), (iii), (Inner), (Leaf) and (Start) need a proof. Let $d=\dep(\nu)$ and $0\le b\le B$. If $d<(B-b)p$, then $b(\nu)\ge b$, so $\low(b)\subseteq\bel(\nu)$. If $d\ge(B-b)p$, then $b(\nu)<b$, so $\bel(\nu)\subseteq\low(b)$. If $d\le(B-b)p$, then all steps of $\nu$ lie on tiers $\ge b$, so $\pi(\nu)\cap\low(b)=\emptyset$. For $b=\kappa+1$ and $b=0$ these facts give (ii) and (iii) of Definition~\ref{pke-from-three-xors:pads:def:system}, and they give (Inner) and (Leaf) for $b\le B$. If $b<B$ and $d=\dep(b+1)$, then $b(\nu)=b$, so $\bel(\nu)=\low(b)$, and $\pi(\nu)\cap\low(b+1)=\emptyset$; this is (Start). In the remaining cases $\low(b)=X$ and $\dep(b)=0$, and there is nothing to show.

(d) We have $u\ge\omega\ge R\ge4\kappa+1$. By (a) and Lemma~\ref{pke-from-three-xors:pads:lem:system}(d), $2^u(N+1)^\kappa\le2^{(4\kappa+1)u}\le2^\ell$ and $\dim U_\kappa\le2^\ell2^{n-10\ell}$.

(c) Let $L$ be a consistent term of at most $\kappa$ literals, and let $\phi$, of rank $r$, be compatible with the set $\mathcal M$ of the nodes in $L$. Fix a label $\bar\lambda$ that satisfies $L$ (Lemma~\ref{pke-from-three-xors:pads:lem:label}). Call $x\in X_\phi$ \emph{good} if $\col_\mu(x)\in T$ whenever a node of $\mathcal M$ takes a step $(\phi,T)$ at $\mu$, and $\lambda_x$ agrees with $\bar\lambda$ at all arguments on which the literals of $L$ depend. A good $x$ lies in $\set L$: the label $\lambda_x$ satisfies $L$, and a node $\nu\in\mathcal M$ has $X_\phi\subseteq\bel(\nu)$ or uses $\phi$, in which case $x\in\pi(\nu)$.

By compatibility there is at most one condition on each column $\col_\mu(x)$, there is at most one on each value of $\lambda_x$, and these variables are independent. A node contributes at most one condition, of probability $z/K_\phi=1/\mathsf y_r$, and the conditions contributed by another literal have joint probability at least $1/(2\omega)\ge1/\mathsf y_r$. So each $x\in X_\phi$ is good with probability at least $\mathsf y_r^{-\kappa}$, independently of the others.

Since $|X_\phi|\ge24\ell\mathsf y_r^\kappa\ge2\mathsf y_r^\kappa(\ell+10\ell+1)$, fewer than $10\ell$ elements are good with probability at most $2^{-\ell-1}$ (Lemma~\ref{pke-from-three-xors:prelim:lem:tail}(d)). By (d) there are at most $R(N+1)^\kappa\le2^\ell$ such pairs $(\phi,L)$. So with probability at least $1/2$ we have $|X_\phi\cap\set L|\ge10\ell$ for all of them, and Lemma~\ref{pke-from-three-xors:pads:lem:floors}(b) completes the proof.
\end{proof}

\subsection{Products of few blind tables}\label{pke-from-three-xors:pads:sec:node}

The identities used at one node are proved in this subsection and the next. Although they do not mention the tree, the reader can view a partitioned set $G$ as a segment the node has not used, $G(T)$ as the coordinates added to the path by a step, and $\Thin(G)$ as a space of leftovers. Despite its name, this space is not one of the public thin codes.

Fix a number $t$. A \emph{partitioned set} is a set $G\subseteq X$ with a map $\col\colon G\to[K]$. Its \emph{columns} are the $K$ elements $\gamma\in[K]$, which also stand for the sets $\col^{-1}(\gamma)$. Put $G(T)=\col^{-1}(T)$ for $T\subseteq[K]$, and
\[\Thin(G)=\sum_{T\subseteq[K],\,|T|=t}\Bl(G(T)).\]
The space $\Thin(G)$ is closed under multiplication by elements of $\Bl(G)$. For $R'\subseteq X$ and tables $\varphi^w$, $w\in\F^{R'}$, the \emph{glued} table is $x\mapsto\varphi^{x|_{R'}}(x)$, as in Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(c). It equals $\sum_w[x|_{R'}=w]\,\varphi^w$. So if $R'\cap G=\emptyset$ and all $\varphi^w$ lie in $\Thin(G)$, the glued table lies in $\Thin(G)$.

\begin{definition}[Rule]\label{pke-from-three-xors:pads:def:rule}
Let $R',G\subseteq X$ be disjoint and $L$ a finite set. A \emph{rule on $(R',G)$} assigns to each $w\in\F^{R'}$ pairwise disjoint sets $D_l(w)\subseteq G$, $l\in L$. We write $D_l(x)=D_l(x|_{R'})$ for points $x$. A table $\varphi$ is \emph{blind to $D_l$} if $\varphi(x)=\varphi(x')$ whenever $x'$ agrees with $x$ outside $D_l(x)$.
\end{definition}

A rule is thus a family of disjoint windows that move with the point. A table is blind to $D_l$ if and only if $x\mapsto\varphi(x[R'\leftarrow w])$ lies in $\Bl(D_l(w))$ for every $w$; and a table glued from tables $\varphi^w\in\Bl(D_l(w))$ is blind to $D_l$. On the points $x$ with $x|_{R'}=w$, for fixed $w$, a product $\prod_l\varphi_l$ with $\varphi_l$ blind to $D_l$ is the indicator of a cylinder intersection~\cite{BNS92} in the number-on-the-forehead model~\cite{CFL83}, in which the player $l$ does not see the coordinates in $D_l(w)$ and sees all other coordinates.

The next theorem replaces a sum of products with common windows by a remainder and at most $h|J_g|$ products per entry, at arbitrary cuts of $Y$.
For $g\ge1$ let $\Z_g=\Z/g\Z$, and let $J_g$ be the set of the subsets of $\Z_g$ with at most $g-2$ elements.

\begin{theorem}\label{pke-from-three-xors:pads:thm:node}
Let $g\ge1$ and $h,\Lambda,a\ge0$, let $Y,G_0,\dots,G_h\subseteq X$ be pairwise disjoint, and let $G_i$ be a partitioned set with $K_i$ columns. Put $m_i=g\sum_{i'<i}|G_{i'}|$ and suppose
\[K_i\ge4g^2(\Lambda+a+|Y|+m_i+g+t+1)\quad(i<h),\qquad K_h\ge2g^{gh}(m_h+t+1).\]
Then there is a rule $(D_l)_{l\in\Z_g^h}$ on $(G_0\cup\dots\cup G_{h-1},G_h)$ with the following property. Every array with at most $2^a$ entries, each a sum of at most $2^\Lambda$ products $\prod_l\varphi_l$ with $\varphi_l$ blind to $D_l$, splits over $Y$ modulo $\sum_i\Thin(G_i)$ with index set $\{0,\dots,h-1\}\times J_g$.
\end{theorem}

The case of two factors ($g=2$ and $h=1$) illustrates the idea. Since we want to merge the products, each product $\varphi_0\varphi_1$ must have a separate cut. We give it its own partition of $G_0$ into two sets. Then we replace $\varphi_v$ by the sum of its values at all those \emph{copies} $b_v$ of the coordinates in $G_0$ that agree with $x$ on the $v$-th set. This sum has the desired property of being blind to the other set.

Consider what happens when the two sums are multiplied. In the terms with $b_0=b_1$, both copies agree with $x$ everywhere, so from these terms we recover $\varphi_0\varphi_1$. In a term with $b_0\ne b_1$, the two factors have the windows $D_0(b_0)$ and $D_1(b_1)$. We choose the rule so that these overlap, making the term a leftover. For this to work, the windows must move with the point.

The cut of $Y$ involves almost no extra effort. If we split each product according to the value $\eta$ of $x|_Y$, its factors become blind to $Y$. We then use one factor to check that $x$ agrees with $\eta$ inside the cut, and the other to check the same outside.

When there are $g$ factors, we have $g$ copies, but still only two tables $P$ and $Q$ to share them. For this reason, in the lemma below we write the indicator of equal copies as a sum of products of two functions, on complementary sets of copies, plus a function supported on pairwise different copies. On those the windows overlap again. The case of $g^h$ factors is handled by doing this $h$ times.

\begin{lemma}\label{pke-from-three-xors:pads:lem:equal}
Let $\mathsf W$ be a finite set. There are functions $\delta,\sigma_F,\sigma'_F\colon\mathsf W^{\Z_g}\to\F$ and sets $\emptyset\ne U_F\subsetneq\Z_g$, $F\in J_g$, such that $\delta(b)=0$ unless $b$ is injective, $\sigma_F(b)$ depends only on the $b_v$ with $v\in U_F$, $\ \sigma'_F(b)$ depends only on the $b_v$ with $v\notin U_F$, and
\[[b\text{ is constant}]=\delta(b)+\sum_{F\in J_g}\sigma_F(b)\,\sigma'_F(b).\]
\end{lemma}
\begin{proof}
Order $\mathsf W$ linearly and put $\rho_F(b)=\prod_{v\in F}[b_v<b_{v+1}]$ for $F\subseteq\Z_g$. A tuple is constant if and only if it has no ascent around the cycle, so $[b\text{ is constant}]=\prod_v(1+[b_v<b_{v+1}])=\sum_F\rho_F(b)$. Let $\delta$ be the sum of the $\rho_F$ with $|F|\ge g-1$. If $F$ contains all $v\ne v_0$ and $\rho_F(b)=1$, then $b_{v_0+1}<b_{v_0+2}<\dots<b_{v_0+g}$, so $b$ is injective. For $F\in J_g$ choose $0\le v_1<v_2<g$ outside $F$ and put $U_F=\{v_1+1,\dots,v_2\}\not\ni0$. For $v\in F$ the elements $v$ and $v+1$ lie both in $U_F$ or both outside it. Put $\sigma_F=\rho_{F\cap U_F}$ and $\sigma'_F=\rho_{F\setminus U_F}$.
\end{proof}

Call a family of tables $(\varphi_l)_{l\in\Z_g^h}$, $l=(l_0,\dots,l_{h-1})$, \emph{jointly blind} for $G_0,\dots,G_h$ if for all injective maps $b^i\colon\Z_g\to\F^{G_i}$, $i<h$, there is a set $T$ of $t$ columns of $G_h$ such that all tables
\[x\mapsto\varphi_l\bigl(x[G_0\leftarrow b^0_{l_0}]\cdots[G_{h-1}\leftarrow b^{h-1}_{l_{h-1}}]\bigr),\qquad l\in\Z_g^h,\]
lie in $\Bl(G_h(T))$.

\begin{lemma}\label{pke-from-three-xors:pads:lem:collapse}
Let $g,h,Y$, the partitioned sets $G_i$ and the numbers $m_i$ be as in Theorem~\ref{pke-from-three-xors:pads:thm:node}, without its inequalities. Let $A,B,I$ be finite sets with $|I|\le2^c$, let $\xi\mapsto(\alpha_\xi,\beta_\xi,\eta_\xi)$ be a map from $I$ to $A\times B\times\F^Y$, and for $\xi\in I$ let $(\varphi_{\xi,l})_l$ be a family of tables in $\Bl(Y)$ that is jointly blind for $G_0,\dots,G_h$. If $K_i\ge4g^2(c+m_i+g+t+1)$ for $i<h$, then the array
\[f_{\alpha\beta}=\sum_{\xi:\ (\alpha_\xi,\beta_\xi)=(\alpha,\beta)}[x|_Y=\eta_\xi]\,\prod_l\varphi_{\xi,l}\]
splits over $Y$ modulo $\sum_i\Thin(G_i)$ with index set $\{0,\dots,h-1\}\times J_g$.
\end{lemma}
\begin{proof}
The proof is by induction on $h$. For $h=0$ each family consists of one table, which lies in some $\Bl(G_0(T))$, and $[x|_Y=\eta_\xi]\in\Bl(G_0)$; so $f_{\alpha\beta}\in\Thin(G_0)$. Let $h\ge1$, $G=G_0$ and $\mathsf W=\F^G$.

\emph{Partitions of $G$.} Apply Lemma~\ref{pke-from-three-xors:prelim:lem:cover} to the set of all maps $I\to\Z_g$. A demand is a tuple $(\xi,\xi',v,v')$ with $\xi\ne\xi'$, satisfied by the maps that send $\xi$ to $v$ and $\xi'$ to $v'$. There are at most $2^{2c+2g}$ demands, each satisfied by a fraction $g^{-2}$ of the maps. So the columns $\gamma\in[K_0]$ can be assigned maps $\mathsf e_\gamma$ such that every demand is satisfied by the maps of $t$ columns. For each $\xi$ the sets $G^\xi_v=\{y\in G:\mathsf e_{\col(y)}(\xi)=v\}$, $v\in\Z_g$, form a partition of $G$, and $G^\xi_v\cap G^{\xi'}_{v'}$ contains a set $G(T)$, $|T|=t$, whenever $\xi\ne\xi'$.

\emph{Copies.} For $U\subseteq\Z_g$ and $b\in\mathsf W^U$ let $\chi_\xi(b;x)$ be $1$ if $x$ agrees with $b_v$ on $G^\xi_v$ for all $v\in U$, and $0$ otherwise. For $\mu\colon\mathsf W^U\to\F$ put
\[\mathcal X_\xi(U,\mu)(x)=\sum_{b\in\mathsf W^U}\mu(b)\,\chi_\xi(b;x)\prod_{l:\ l_0\in U}\varphi_{\xi,l}(x[G\leftarrow b_{l_0}]).\]
This table lies in $\Bl(Y)$, and in $\Bl(G^\xi_v)$ for $v\notin U$. It is additive in $\mu$, and $\mathcal X_\xi(U,\mu)\,\mathcal X_\xi(U^c,\mu')=\mathcal X_\xi(\Z_g,\mu\mu')$ for the complement $U^c$, because a tuple in $\mathsf W^{\Z_g}$ is a pair of tuples in $\mathsf W^U$ and $\mathsf W^{U^c}$. For $U=\Z_g$ and $\mu=[b\text{ is constant}]$ only the tuple with all entries $x|_G$ contributes, and the value is $\prod_l\varphi_{\xi,l}(x)$. By Lemma~\ref{pke-from-three-xors:pads:lem:equal}, with $\sigma_F$ and $\sigma'_F$ regarded as functions on $\mathsf W^{U_F}$ and $\mathsf W^{U_F^c}$,
\begin{equation}\label{pke-from-three-xors:pads:eq:copies}
\prod_l\varphi_{\xi,l}=\mathcal X_\xi(\Z_g,\delta)+\sum_{F\in J_g}\mathcal X_\xi(U_F,\sigma_F)\,\mathcal X_\xi(U_F^c,\sigma'_F).
\end{equation}
So $f=f'+f''$, where $f'$ and $f''$ arise from $f$ by substituting the first and the second summand of~\eqref{pke-from-three-xors:pads:eq:copies} for the products.

\emph{The array $f''$} splits modulo $\Thin(G)$ with index set $J_g$. Given sets $S_F$, put
\[P_{F,\alpha}=\sum_{\xi:\,\alpha_\xi=\alpha}[x=\eta_\xi\text{ on }Y\cap S_F]\,\mathcal X_\xi(U_F,\sigma_F),\qquad Q_{F,\beta}=\sum_{\xi':\,\beta_{\xi'}=\beta}[x=\eta_{\xi'}\text{ on }Y\setminus S_F]\,\mathcal X_{\xi'}(U_F^c,\sigma'_F).\]
Then $P_{F,\alpha}\in\Bl(Y\setminus S_F)$ and $Q_{F,\beta}\in\Bl(Y\cap S_F)$. Expand $\sum_FP_{F,\alpha}Q_{F,\beta}$ over the pairs $(\xi,\xi')$. The summands with $\xi=\xi'$ add up to $f''_{\alpha\beta}$. For $\xi\ne\xi'$ take $v\notin U_F$ and $v'\in U_F$; the summand lies in $\Bl(G^\xi_v\cap G^{\xi'}_{v'})\subseteq\Thin(G)$.

\emph{The array $f'$} has the form of the lemma for $G_1,\dots,G_h$. Let $I'$ be the set of the pairs $(\xi,b)$ with $b\in\mathsf W^{\Z_g}$, $\delta(b)=1$, mapped to $(\alpha_\xi,\beta_\xi,\eta_\xi)$; then $|I'|\le2^{c+g|G|}$. For $l'\in\Z_g^{h-1}$ let $\varphi'_{(\xi,b),l'}(x)=\prod_{v\in\Z_g}\varphi_{\xi,(v,l')}(x[G\leftarrow b_v])$, multiplied by $\chi_\xi(b;x)$ if $l'=0$. These tables lie in $\Bl(Y)$, and $\mathcal X_\xi(\Z_g,\delta)$ is the sum of the products $\prod_{l'}\varphi'_{(\xi,b),l'}$ over $b$. The family is jointly blind for $G_1,\dots,G_h$, because $b$ is injective, the sets $G_i$ are disjoint, and $\chi_\xi(b;x)$ depends on $x|_G$ only. The hypothesis on $K_1,\dots,K_{h-1}$ is the one needed for $c+g|G|$ in place of $c$. So $f'$ splits modulo $\sum_{i\ge1}\Thin(G_i)$ with index set $\{1,\dots,h-1\}\times J_g$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:pads:thm:node}]
Apply Lemma~\ref{pke-from-three-xors:prelim:lem:cover} to the set of all tuples $\mathsf e=(\mathsf e^i)_{i<h}$ of maps $\mathsf e^i\colon\F^{G_i}\to\Z_g$. A demand is a tuple of injective maps $b^i\colon\Z_g\to\F^{G_i}$, satisfied by $\mathsf e$ if $\mathsf e^i(b^i_v)=v$ for all $i,v$. There are at most $2^{m_h}$ demands, each satisfied by a fraction $g^{-gh}$ of the tuples. So the columns $\gamma$ of $G_h$ can be assigned tuples $\mathsf e_\gamma$ such that each demand is satisfied by the tuples of $t$ columns. Let $D_l(x)$ be the union of the columns $\gamma$ with $\mathsf e^i_\gamma(x|_{G_i})=l_i$ for all $i<h$. This is a rule. A family $(\varphi_l)_l$ with $\varphi_l$ blind to $D_l$ is jointly blind: if the tuples of the columns in $T$ satisfy the demand $(b^i)_i$, then $G_h(T)\subseteq D_l(x)$ at every point $x$ with $x|_{G_i}=b^i_{l_i}$ for all $i$.

Let $f_{\alpha\beta}=\sum_\iota\prod_l\varphi^{\alpha\beta}_{\iota,l}$. Let $I$ be the set of the tuples $\xi=(\alpha,\beta,\eta,\iota)$ with $\eta\in\F^Y$, and $\varphi_{\xi,l}(x)=\varphi^{\alpha\beta}_{\iota,l}(x[Y\leftarrow\eta])$. This table lies in $\Bl(Y)$, and it is blind to $D_l$ because the rule does not depend on the coordinates in $Y$. The array of Lemma~\ref{pke-from-three-xors:pads:lem:collapse} is $f$, and $|I|\le2^{\Lambda+a+|Y|}$.
\end{proof}

The theorem also provides a rule with any smaller number of sets: discard some sets and take the constant $1$ for their factors.

\subsection{From many blind tables to few}\label{pke-from-three-xors:pads:sec:players}

When applied to $g^h$ factors, Theorem~\ref{pke-from-three-xors:pads:thm:node} requires a factor $g^{gh}$ in the number of columns, and $h$ is limited by the number of unused segments. This requirement is exponential in a power of the number $k$ of factors. Since Section~\ref{pke-from-three-xors:sec:uniform} allows no more than a quasi-polynomial, we first reduce $k$ factors to $O(\log^3k)$.

\begin{proposition}\label{pke-from-three-xors:pads:prop:players}
Let $k\ge1$ and let $P=(\lg k+2)^3$ be the \emph{overhead exponent} for $k$. Let $R',G,G'\subseteq X$ be pairwise disjoint, let $(H_j)_j$ be a rule on $(R',G)$ with $16P$ sets, and let $G'$ be a partitioned set with at least $2^{17P+2}(|G|+k+t+1)$ columns. Then there is a rule $(D_l)_{l\in[k]}$ on $(R'\cup G,G')$ such that every product $\prod_l\varphi_l$ with $\varphi_l$ blind to $D_l$ is the sum of an element of $\Thin(G')$ and of at most $2^{10k^2}$ products $\prod_j\gamma_j$ with $\gamma_j$ blind to $H_j$.
\end{proposition}

We use the halving identity of Lemma~\ref{pke-from-three-xors:table:lem:halve}. Up to tables that are blind to some $H_j$, the value of $\varphi_l$ at $x$ is a sum of its values at points that differ from $x$, inside $G$, in a pattern identifying $l$ (see Lemma~\ref{pke-from-three-xors:pads:lem:move}). We choose the rule $D$ so that any few of these translated tables are blind to common columns of $G'$. As a result, their product is a leftover, as Lemma~\ref{pke-from-three-xors:pads:lem:deal} shows. We have yet to treat the mixed products, which have factors of both kinds. By Lemma~\ref{pke-from-three-xors:pads:lem:rounds}, each further round halves the number of their factors that are blind to some $H_j$.

Fix $k$ and put $Q=\lg k+1$, $\delta=(k+1)^{Q+1}$, $v=(Q+1)^2$, $A=[8v]\times\F$ and $L=\{0,\dots,Q\}\times A$. Then $Q\le k<2^Q$, so $2k\delta\le2^{1+Q+Q(Q+1)}=2^v$, and $|L|=16P$, $v\le P$. We first treat the case $R'=\emptyset$. So let $G,G'\subseteq X$ be disjoint and let $H_{q,a}\subseteq G$, $(q,a)\in L$, be pairwise disjoint sets; $q$ is the \emph{round}.

A \emph{blind sum} (of round $q$) is a table $\sum_{a\in A}\gamma_a$ with $\gamma_a\in\Bl(H_{q,a})$. We identify a cylinder intersection with its indicator; so in this subsection a \emph{cylinder intersection} is a table $\prod_{j\in L}\gamma_j$ with $\gamma_j\in\Bl(H_j)$. A product of cylinder intersections is a cylinder intersection, and a blind sum is a sum of $|A|$ cylinder intersections. For $d\in\F^X$ and a table $\varphi$ let $\varphi^{+d}(x)=\varphi(x+d)$; the map $\varphi\mapsto\varphi^{+d}$ is a ring automorphism of $\Tab$.

Choose words $c_1,\dots,c_k\in\F^{8v}$ at pairwise Hamming distance at least $v$. This can be done greedily, since a ball of radius $v$ has at most $2^{5v}$ elements (Lemma~\ref{pke-from-three-xors:prelim:lem:binom}(b)) and $k\le2^v$. The sets $R_l=\{(i,c_{l,i}):i\in[8v]\}\subseteq A$ satisfy
\begin{equation}\label{pke-from-three-xors:pads:eq:code}
|R_l|\ge v,\qquad|R_l\setminus R_{l'}|\ge v\quad(l\ne l').
\end{equation}
For a round $q$ and $l\in[k]$ let $\Delta^q_l\varphi=\sum_d\varphi^{+d}$, where $d$ ranges over the \emph{exact $(q,l)$-translation vectors}: the vectors that satisfy $d|_{H_{q,a}}\ne0$ for each $a\in R_l$ and vanish outside the union of these sets $H_{q,a}$.

\begin{lemma}\label{pke-from-three-xors:pads:lem:move}
For every table $\varphi$ the table $\varphi+\Delta^q_l\varphi$ is a blind sum of round $q$.
\end{lemma}
\begin{proof}
Let $\Sigma_a\varphi$ be the sum of the $\varphi^{+d}$ over all $d$ that vanish outside $H_{q,a}$. The linear maps $\Sigma_a$ commute, and $\Sigma_a$ has values in $\Bl(H_{q,a})$. Since the sets are disjoint, $\Delta^q_l$ is the composition of the maps $\mathrm{id}+\Sigma_a$, $a\in R_l$. In its expansion, every summand other than $\mathrm{id}$ contains some $\Sigma_a$, which can be applied last.
\end{proof}

A \emph{$(q,l)$-translation vector} is a vector $d\in\F^X$ that vanishes outside $G$ and on all $H_{q',a}$ with $q'<q$, and satisfies $d|_{H_{q,a}}\ne0$ if and only if $a\in R_l$. Exact $(q,l)$-translation vectors are $(q,l)$-translation vectors, and the sum of a $(q,l)$-translation vector and a $(q',l')$-translation vector with $q<q'$ is a $(q,l)$-translation vector.

For tables $\varphi_1,\dots,\varphi_k$ and $0\le q\le Q+1$ let $\mathcal M_q$ be the span of $1$ and of the tables $\varphi_l^{+d}$, where $l\in[k]$ and $d$ is a $(q',l)$-translation vector with $q'<q$. Let $\mathcal M_q^e$ be the span of the products of $e$ elements of $\mathcal M_q$. It increases with $q$ and $e$, and exponents add in products. If $d$ is an exact $(q,l)$-translation vector, then $\varphi\mapsto\varphi^{+d}$ maps $\mathcal M_q^e$ into itself and $\varphi_l^{+d}\in\mathcal M_{q+1}$. Hence
\begin{equation}\label{pke-from-three-xors:pads:eq:call}
\Delta^q_l\bigl(\sigma\,(\mu+\varphi_l)\bigr)\in\mathcal M_{q+1}^{e+1}\qquad\text{for }q\le Q,\ \sigma\in\mathcal M_q^e,\ \mu\in\mathcal M_q .
\end{equation}

\begin{lemma}\label{pke-from-three-xors:pads:lem:rounds}
For all tables $\varphi_1,\dots,\varphi_k$ the product $\prod_l\varphi_l$ is the sum of an element of $\mathcal M_{Q+1}^\delta$ and of at most $2^{10k^2}$ cylinder intersections.
\end{lemma}
\begin{proof}
Let $\mu_l=\Delta^0_l\varphi_l\in\mathcal M_1$ and $\eta_l=\mu_l+\varphi_l$, a blind sum, and write $\eta^M=\prod_{l\in M}\eta_l$ for $M\subseteq[k]$. Put $d_0=k$, $d_q=\lfloor d_{q-1}/2\rfloor$, $e_q=(k+1)^{q+1}-1$ and $N=(8|A|)^k$. We show by induction on $q\le Q$ that
\[\prod_l\varphi_l=\sum_{|M|\le d_q}\sigma_M\,\eta^M+(\text{at most $qN$ cylinder intersections})\qquad\text{with }\sigma_M\in\mathcal M_{q+1}^{e_q}.\]
For $q=0$ expand $\prod_l(\mu_l+\eta_l)$. Let $q\ge1$, and consider one summand $\sigma\eta^M$ of the sum for $q-1$, so $\sigma\in\mathcal M_q^{e_{q-1}}$ and $|M|\le d_{q-1}\le2d_q+1$. For $l\in M$ put $z_l=\Delta^q_l(\sigma\eta_l)$ and $\beta_l=z_l+\sigma\eta_l$. Then $z_l\in\mathcal M_{q+1}^{e_{q-1}+1}$ by~\eqref{pke-from-three-xors:pads:eq:call} with $\mu=\mu_l$, and $\beta_l$ is a blind sum by Lemma~\ref{pke-from-three-xors:pads:lem:move}. Apply Lemma~\ref{pke-from-three-xors:table:lem:halve} at each point, with the number $d_q$ for $d$. It writes $\sigma\eta^M$ as the sum of two parts.
\begin{itemize}[nosep]
\item The first is a polynomial of degree at most $d_q$ in $\eta$ whose coefficients have degree at most $1$ in $\sigma$ and at most $k$ in $z$; they lie in $\mathcal M_{q+1}^{e}$ for $e=e_{q-1}+k(e_{q-1}+1)=e_q$.
\item The second is a sum of at most $2^k$ products of at most $k$ tables $\beta_l+\eta_l$ or $\beta_l$, each of which is a sum of at most $2|A|$ cylinder intersections; this gives at most $(4|A|)^k$ cylinder intersections.
\end{itemize}
Sum over the at most $2^k$ sets $M$.

Since $k<2^Q$ we have $d_Q=0$, and $e_Q\le\delta$. Finally $\log(QN)=\log Q+k(7+2\log(Q+1))\le10k^2$.
\end{proof}

\begin{lemma}\label{pke-from-three-xors:pads:lem:deal}
Let $G'$ be a partitioned set with at least $2^{|L|+v+2}(|G|+k+t+1)$ columns. There is a rule $(D_l)_{l\in[k]}$ on $(G,G')$ such that $\mathcal M_{Q+1}^\delta\subseteq\Thin(G')$ for all tables $\varphi_1,\dots,\varphi_k$ with $\varphi_l$ blind to $D_l$.
\end{lemma}
\begin{proof}
\emph{Probes.} A \emph{probe} is a pair $(\mathsf h,\mathsf m)$ of functions $\mathsf h_j\colon\F^{H_j}\to\F$ and bits $\mathsf m_j$, $j\in L$. Its \emph{mismatch set} in round $q$ at $w\in\F^G$ is the set of the $a\in A$ with $\mathsf h_{q,a}(w|_{H_{q,a}})\ne\mathsf m_{q,a}$. The probe \emph{points to $l$} at $w$ if some mismatch set is nonempty and the first nonempty one is contained in $R_l$ and in no $R_{l'}$ with $l'\ne l$. At each $w$ a probe points to at most one $l$.

\emph{Demands.} A demand consists of $w\in\F^G$ and a list of $\delta$ entries, each empty or a pair $(l,d)$ such that $d$ is a $(q,l)$-translation vector for some round $q$. It is satisfied by a probe that points to $l$ at $w+d|_G$ for every entry $(l,d)$. There are at most $2^{|G|}(k2^{|G|}+1)^\delta\le2^{(\delta+1)(|G|+k)}$ demands.

Fix a demand and draw a uniform probe. With probability $2^{-|L|}$, independently of $\mathsf h$, we have $\mathsf m_j=\mathsf h_j(w|_{H_j})$ for all $j$; condition on this event. Let $(l,d)$ be an entry, $d$ a $(q,l)$-translation vector. The mismatch sets at $w+d|_G$ are empty in the rounds below $q$, and the mismatch set of round $q$ is a uniform subset of $R_l$, because a uniform function differs at two different arguments with probability $1/2$, independently for different $a$. By~\eqref{pke-from-three-xors:pads:eq:code} it is empty, or contained in some other $R_{l'}$, with probability at most $k2^{-v}$. As $\delta k2^{-v}\le1/2$, a fraction of at least $2^{-|L|-1}$ of the probes satisfies the demand.

\emph{The rule.} Since $\delta+1\le2^v$, there are at least $2\cdot2^{|L|+1}((\delta+1)(|G|+k)+t+1)$ columns, and Lemma~\ref{pke-from-three-xors:prelim:lem:cover} assigns probes to the columns of $G'$ such that every demand is satisfied by the probes of $t$ columns. Let $D_l(w)$ be the union of the columns whose probe points to $l$ at $w$.

Let $\varphi_l$ be blind to $D_l$. The space $\mathcal M_{Q+1}^\delta$ is spanned by the products $\varphi=\prod\varphi_l^{+d}$ over the entries $(l,d)$ of lists as above. Fix a list and $w\in\F^G$, and let $T$ be a set of $t$ columns whose probes satisfy the demand. For points $x$ with $x|_G=w$ we have $G'(T)\subseteq D_l(x+d)$ for each entry, so $\varphi[G\leftarrow w]\in\Bl(G'(T))$. The table glued from the $\varphi[G\leftarrow w]$ is $\varphi$, so $\varphi\in\Thin(G')$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{pke-from-three-xors:pads:prop:players}]
Index the sets of the given rule by $L$, and note $|L|+v\le17P$. For $w\in\F^{R'}$ let $D^w$ be the rule of Lemma~\ref{pke-from-three-xors:pads:lem:deal} for the sets $H_j(w)$, and put $D_l(x)=D^{x|_{R'}}_l(x|_G)$. Let $\varphi_l$ be blind to $D_l$. Then $\varphi^w_l=\varphi_l[R'\leftarrow w]$ is blind to $D^w_l$. By Lemmas~\ref{pke-from-three-xors:pads:lem:rounds} and~\ref{pke-from-three-xors:pads:lem:deal}, $\prod_l\varphi^w_l=\theta^w+\sum_\iota\prod_j\gamma^w_{\iota,j}$ with $\theta^w\in\Thin(G')$, $\gamma^w_{\iota,j}\in\Bl(H_j(w))$ and, after adding zero products, one index set of $2^{10k^2}$ elements for all $w$. Take the glued tables over $w$.
\end{proof}

\subsection{From two-part forms to pads}\label{pke-from-three-xors:pads:sec:forms}

Our last task is to place two sums of products at different scales. The following definition specifies what is needed at each node.

\begin{definition}[Two-part form]\label{pke-from-three-xors:pads:def:form}
Let $D=(D_i)_{i\in[T]}$ and $\mathsf Z=(Z_0,Z_1)$ be rules. A table is a \emph{two-part form for $(D,\mathsf Z)$ with exponents $(\Lambda_1,\Lambda_2)$} if it is a sum of at most $2^{\Lambda_1}$ products $\prod_{i\in[T]}\varphi_i$ with $\varphi_i$ blind to $D_i$ and of at most $2^{\Lambda_2}$ products $\psi_0\psi_1$ with $\psi_0$ blind to $Z_0$ and $\psi_1$ blind to $Z_1$.
\end{definition}

The first sum, which will be the players' part, is very short, in that $\Lambda_1$ is much smaller than the number of coordinates in the segment containing the sets $D_i$. Hence it can be split with the help of lower segments. The second sum will be the referee's part. Because its exponent $\Lambda_2$ can exceed that number, this sum is split on two higher segments. Equation~\eqref{pke-from-three-xors:pads:eq:rows} below lists the referee's sum first.

Throughout this subsection $\kappa,\omega,z,n,u,\ell$ are as in Theorem~\ref{pke-from-three-xors:pads:thm:meets}, the set system is the one of Construction~\ref{pke-from-three-xors:pads:con:tree} with arbitrary labels and columns, $T\ge1$ and $\tau,b,\Lambda_1$ are natural numbers, $P=(\lg T+2)^3$ is the overhead exponent for $T$ (Proposition~\ref{pke-from-three-xors:pads:prop:players}), and $c_0=34$. The symbols $T,\tau,b,p$ do not refer to steps and tiers here. We say that \emph{the tree has $(s,\eps)$-pads} if $\Tr_d([\omega])$ has $(s,\eps)$-pads of width $4\ell$ for every $d\le d_2$.

\begin{proposition}\label{pke-from-three-xors:pads:prop:forms}
Let $2^{c_0P}(\tau+1)\le\omega$ and $\Lambda_1+c_0(T+1)^3\le u$. Suppose that for all pairwise disjoint sets $R_1,G,R_2,G'\subseteq X$, all rules $D=(D_i)_{i\in[T]}$ on $(R_1,G)$ and all rules $\mathsf Z=(Z_0,Z_1)$ on $(R_2,G')$ there is an $(s,\eps)$-pseudorandom map $\mathsf k\mapsto(F_{\alpha\beta}(\mathsf k))_{\alpha,\beta\in\F^{4\ell}}$ such that every $F_{\alpha\beta}(\mathsf k)$ is a two-part form for $(D,\mathsf Z)$ with exponents $(\Lambda_1,\tau(|G|+u))$. Then the tree has $(s,2^u\eps)$-pads.
\end{proposition}
\begin{proof}
Let $g=\lceil4\sqrt P\,\rceil$, so that $16P\le g^2\le25P$. Since $g\ge4$, we have $\log g\le g/2$ and $\log(4g^{2g+1})\le g^2+g/2+2\le30P$. So the hypothesis on $\omega$ shows that
\begin{equation}\label{pke-from-three-xors:pads:eq:factors}
4g^3,\quad2g^{2g+1},\quad2^{17P+2},\quad16(\tau+1),\quad2\cdot2^g+1\quad\text{are at most }\omega .
\end{equation}
We verify the hypothesis of Lemma~\ref{pke-from-three-xors:pads:lem:split} at a node $\nu$ of depth below $d_2$. By Lemma~\ref{pke-from-three-xors:pads:lem:floors}(a) there are segments $\phi_0,\dots,\phi_5$ of the tier of $\nu$, in increasing order of rank, that $\nu$ does not use. Let $t=z$, $Y=\bel(\nu)$, and let $G_i=X_{\phi_i}$ be partitioned by $\col_\nu$ into $K_i=K_{\phi_i}$ columns. By the same lemma, $\Thin(G_i)\subseteq\Theta_\nu$. The sets $Y,G_0,\dots,G_{i-1}$ are disjoint and lie in segments of rank below $\rk\phi_i$, so Theorem~\ref{pke-from-three-xors:pads:thm:meets}(e) gives
\[K_i\ge\omega N_i,\qquad N_i=10\ell+|Y|+|G_0|+\dots+|G_{i-1}| .\]
Note that $T,z\le u$ and $3u\le\ell$. We choose three rules; the entries of~\eqref{pke-from-three-xors:pads:eq:factors} are used in the order in which they are listed.
\begin{itemize}[nosep]
\item Theorem~\ref{pke-from-three-xors:pads:thm:node} applies to $g$, $h=2$, $Y,G_0,G_1,G_2$, $\Lambda=u$ and $a=8\ell$, because the sums in parentheses in its hypothesis are at most $gN_i$. Keeping $16P$ of the $g^2$ sets gives a rule $(H_j)_j$ on $(G_0\cup G_1,G_2)$.
\item Proposition~\ref{pke-from-three-xors:pads:prop:players} applies to $k=T$, this rule and the partitioned set $G_3$, because $|G_2|+T+z+1\le N_3$. It gives a rule $D$ on $(G_0\cup G_1\cup G_2,G_3)$.
\item Theorem~\ref{pke-from-three-xors:pads:thm:node} applies with $2$ for $g$ to $h=1$, $Y,G_4,G_5$, $\Lambda=\tau(|G_3|+u)$ and $a=8\ell$, because $\Lambda+8\ell+|Y|+z+3\le(\tau+1)N_4$ and $2|G_4|+z+1\le2N_5$, and the factors in front of the parentheses are $16$ and $8$. It gives a rule $\mathsf Z$ on $(G_4,G_5)$.
\end{itemize}
Take the pseudorandom map for $(D,\mathsf Z)$ and fix a key. Write the array as $F'+F''$, where the entries of $F'$ are the sums of the products of $T$ factors and those of $F''$ are the sums of the products of two factors. Up to elements of $\Thin(G_3)$, each entry of $F'$ is a sum of at most $2^{\Lambda_1+10T^2}\le2^u$ products $\prod_j\gamma_j$ with $\gamma_j$ blind to $H_j$. So $F'$ splits over $Y$ modulo $\Theta_\nu$ with an index set of at most $2\cdot2^g$ elements, $F''$ splits with an index set of one element, and the array splits with index set $[\omega]$. There are at most $2^u$ nodes.
\end{proof}

Next we read a matrix as a table. At the point $x$, the coordinates in $Z_1(x)$ specify the address and all the remaining coordinates specify the row. Those in the sets $D_i(x)$ form $T$ blocks of the row.

A \emph{placement} of $T$ blocks of $f$ bits is a set $G^*\subseteq[n]$ with a map $\mathsf i\colon G^*\to[T]$ and an injective map $\mathsf j\colon G^*\to[f]$. For $o\in\F^n$ and $y=(y_1,\dots,y_T)\in(\F^f)^T$ let $o\langle y\rangle\in\F^n$ have the bit number $\mathsf j(\xi)$ of $y_{\mathsf i(\xi)}$ at each $\xi\in G^*$ and agree with $o$ elsewhere.

\begin{proposition}\label{pke-from-three-xors:pads:prop:rows}
Let $b\le u$, $2^{c_0P}(\tau+2)\le\omega$ and $\Lambda_1+c_0(T+1)^3\le u$. Suppose that for every $f$ with $b\le f\le2n$ there is an $(s,\eps)$-pseudorandom map $\mathsf k\mapsto(\theta_{\mathsf k}(r,x))_{r\in\F^{2n},\,x\in\F^n}$ with the following property, in which $x\in\F^n$, $y\in(\F^f)^T$ and all functions have values in $\F$. For every key $\mathsf k$, every placement of $T$ blocks of $f$ bits and every $a\in\F^n$ there are functions $e_c(x,y)$, $c\in[2^{\tau f+u}]$, such that for every $o\in\F^n$ there are functions $W_c(y)$ and $h_{\iota,i}(x,y)$, $\iota\in[2^{\Lambda_1}]$, $i\in[T]$, where $h_{\iota,i}$ does not depend on $y_i$, with
\begin{equation}\label{pke-from-three-xors:pads:eq:rows}
\theta_{\mathsf k}\bigl((a,o\langle y\rangle),x\bigr)=\sum_ce_c(x,y)\,W_c(y)+\sum_\iota\prod_{i\in[T]}h_{\iota,i}(x,y)\qquad\text{for all }x,y.
\end{equation}
Then the tree has $(s,2^u\eps)$-pads.
\end{proposition}
\begin{proof}
We verify the hypothesis of Proposition~\ref{pke-from-three-xors:pads:prop:forms} with $\tau+1$ for $\tau$. Let $R_1,G,R_2,G',D,\mathsf Z$ be given, put $f=|G|+b\le2n$, and fix an injective map $\mathsf j\colon G\to[f]$. For a point $x$ let
\[\mathsf{ad}(x)=x[X\setminus Z_1(x)\leftarrow0],\qquad\mathsf{row}(x)=x[Z_1(x)\leftarrow0],\qquad o(x)=\mathsf{row}(x)\bigl[\textstyle\bigcup_iD_i(x)\leftarrow0\bigr],\]
and let $y_i(x)\in\F^f$ have the bit $x_\xi$ at the position $\mathsf j(\xi)$ for $\xi\in D_i(x)$, and $0$ at the other positions. Write $\alpha\beta\in\F^n$ for the pair $(\alpha,\beta)$ followed by zeros, which is possible as $8\ell\le n$, and put
\[F_{\alpha\beta}(\mathsf k)(x)=\theta_{\mathsf k}\bigl((\alpha\beta,\mathsf{row}(x)),\mathsf{ad}(x)\bigr).\]
Since $x=\mathsf{row}(x)+\mathsf{ad}(x)$, different triples $(\alpha,\beta,x)$ correspond to different entries of $\theta_{\mathsf k}$, so the array is $(s,\eps)$-pseudorandom (Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(f)).

Fix $\mathsf k,\alpha,\beta$. A string $w\in\F^{R_1}$ defines the placement with $G^*=\bigcup_iD_i(w)$, $\mathsf i(\xi)=i$ for $\xi\in D_i(w)$, and the restriction of $\mathsf j$; let $e^w_c$ be the functions for this placement and $a=\alpha\beta$. For $o\in\F^n$ let $W^o_c,h^o_{\iota,i}$ be the functions for the placement of $o|_{R_1}$ and $o$. The point $o(x)$ agrees with $x$ on $R_1$, and $\mathsf{row}(x)=o(x)\langle y(x)\rangle$ for the placement of $x|_{R_1}$. By~\eqref{pke-from-three-xors:pads:eq:rows},
\[F_{\alpha\beta}(\mathsf k)(x)=\sum_ce^{x|_{R_1}}_c(\mathsf{ad}(x),y(x))\cdot W^{o(x)}_c(y(x))+\sum_\iota\prod_ih^{o(x)}_{\iota,i}(\mathsf{ad}(x),y(x)).\]
A change of $x$ inside $G\cup G'$ changes neither $x|_{R_1}$ nor the sets of the two rules.
\begin{itemize}[nosep]
\item A change inside $Z_0(x)$ preserves $\mathsf{ad}(x)$ and $y(x)$ (it changes $o(x)$, which is why the $e_c$ must not depend on $o$).
\item A change inside $Z_1(x)$ preserves $o(x)$ and $y(x)$.
\item A change inside $D_i(x)$ preserves $o(x)$, $\mathsf{ad}(x)$ and the $y_{i'}(x)$ with $i'\ne i$.
\end{itemize}
So the three kinds of factors are blind to $Z_0$, $Z_1$ and $D_i$. Finally $\tau f+u\le(\tau+1)(|G|+u)$.
\end{proof}


\Needspace{22\baselineskip}\part{The quadratic generator}\label{part:generator}

\section{The plan for the generator}\label{sec:generator-plan}

The proof of pseudorandomness of the quadratic generator in this part starts from pads, a weak pseudorandom function with a small branching program, and the hardness of the hint problem. It uses the product expansion~\eqref{eq:gate}. The bulk of the part shows that each table left over by the reduction is thin, so we first set the windows aside and run through the whole argument informally.

In the notation of this part, the generator is $Y_\circ+\sum_tY_{t,0}Y_{t,1}$ and the hidden bit to be found is $c_{v_0}$. The reduction draws a table $K_*$ that looks uniform. It knows none of the hidden bits, but it has to produce
\[
Y_\circ+\sum_tY_{t,0}\,Y_{t,1}\;+\;c_{v_0}K_* ,
\]
where $K_*$ and the tables $Y$ look independent and uniform in their spaces.

\subsection{Three tools}\label{sec:tools}

The reduction builds a constant number of thin tables $\Lambda_l$ called \emph{aggregates}. Each is the left factor of one product $\Lambda_l\,\xi_l$ of the generator and is paired there with a uniform right factor $\xi_l$. Write $F\equiv F'$ if
\[
F+F'=\varrho+\sum_l\Lambda_l\,\gamma_l ,
\]
where the \emph{remainder} $\varrho$ lies in the space of $Y_\circ$ and each \emph{cofactor} $\gamma_l$ lies in the space of $\xi_l$. This difference does no more than translate uniform tables, so the reduction can tolerate it even without knowing it. For the same reason it is safe to multiply a congruence by an unknown bit. Multiplying it by a table is safe only if the windows overlap, as we assume they always do in this section.

To \emph{post} a known thin table $a$, take a fresh pad $z$ that looks uniform in the space of $a$, and add $a+z$ to an aggregate $\Lambda$. Let $\Phi$ be the sum of the other posts in $\Lambda$. If $a$ is the left factor of a product $ab$, then $\Phi b$ is a sum of cross terms, which are thin as in~\eqref{eq:merge}. Hence
\[
ab\;=\;zb+\Lambda b+\Phi b\;\equiv\;zb .
\]
We use this to change a coefficient, one factor at a time. The coins of $z$ are its \emph{key}. Provided they are not used for anything else, the post hides $a$. Posts are the basis for the three tools of the reduction.

\begin{description}[leftmargin=1.5em]
\item[Open.] A pad is congruent to a single product, $z\equiv pq$, because its products can be merged (Lemma~\ref{pke-from-three-xors:quad:lem:merged}).

\item[Copy.] Post both factors of a known product. Then open both pads, along cuts that agree on a large set, to get
\[
ab\;\equiv\;z_1z_2\;\equiv\;(p_1p_2)(q_1q_2).
\]
The two \emph{new factors} respect a cut of our choice, and \emph{they depend only on the fresh keys}. By merging, we can also copy a known sum of products to a single product (Lemmas~\ref{pke-from-three-xors:quad:lem:posts} and~\ref{pke-from-three-xors:quad:lem:plan}).

\item[Share.] A known product can be written as $ab\equiv Q^0+Q^1$, where each \emph{side} $Q^\varsigma$ is a sum of products. The aggregates together with all the factors of either one side reveal nothing about $a$ and $b$ (Theorem~\ref{pke-from-three-xors:rows:thm:fall}). The proof is by a separate, simpler garbling that again starts from the hint problem.
\end{description}

\subsection{The reduction}\label{sec:reduction}

The circuit still computes the selected labels and decrypts with them, only now it has whole tables to decrypt. A circuit that did this on bits would have more gates than we have cuts. Decryption, however, is the same computation at every point, so one gate can act on all points in parallel. When the gates do so, the value $\hiv_u$ of a wire $u$ is a thin table. At an input $v$ it is the hidden bit $c_v$. At a gate $g$ it is a product $\hil_g\hir_g$, where $\hil_g$ is affine in earlier gates and $\hir_g$ is a single bit, affine in the inputs. Such a circuit is a branching program, and we already built the right one in Section~\ref{pke-from-three-xors:hint:sec:carry}. For this sketch we give each input one hidden bit and two labels. In the full construction an input indexed by $(v_1,v_2)$ carries $c_{v_1}c_{v_2}$ and has four selection tables, one for each pair of bit values. The diagonal input $(v_0,v_0)$ still carries $c_{v_0}$.

\step{Step 1: draw the copies in advance.}
For each wire $u$, draw the keys of a copy. What is to be copied comes later, but the keys already determine the new factors $\tilde p_{u,0},\tilde p_{u,1}$ and their product $P_u$. Draw $K_*$, and for each wire draw two masks $K_{u,0},K_{u,1}$ to be the $R$ and $R'$ of the gate identity~\eqref{eq:gate}. We want to be able to open all of these, so we take them to be pads. The masks look uniform in thin spaces.

\step{Step 2: prepare the inputs.}
Share the product at each input $v$, then copy each side:
\[
P_v\;\equiv\;Q_v^0+Q_v^1,\qquad Q_v^\varsigma\;\equiv\;\tilde q^{\,\varsigma}_{v,0}\,\tilde q^{\,\varsigma}_{v,1} .
\]
Encrypt the two new factors of the side $\varsigma$, using the label of $v$ for the value $\varsigma$ as a key of the weak pseudorandom function. The ciphertexts go to the circuit for decryption.

\step{Step 3: add up what arrives at each wire.}
The tables to be added to the masks are
\[
(H_{g,0},H_{g,1})=(\hil_g\,\tilde p_{g,0},\ \hir_g\,\tilde p_{g,1})\quad\text{at a gate},\qquad
(H_{v,0},H_{v,1})=(\tilde q^{\,c_v}_{v,0},\ \tilde q^{\,c_v}_{v,1})\quad\text{at an input}.
\]
The reduction does not know them, but each is an affine function of the wires with known coefficients. At an input this holds because the circuit outputs the selected pair. Hence there are known tables $A_0$ and $A_u$ satisfying
\begin{equation}\label{eq:ind-cross}
c_{v_0}K_*+\sum_u\bigl(K_{u,0}H_{u,1}+H_{u,0}K_{u,1}\bigr)\;=\;A_0+\sum_u\hiv_uA_u .
\end{equation}
Use the keys of Step~1 to make the copies $A_u\equiv P_u$. Copying changes nothing outside the aggregates, so no table is defined in terms of itself.

\paragraph{The identity.}
At a gate, $H_{g,0}H_{g,1}=\hiv_gP_g\equiv\hiv_gA_g$. At an input,
\[
H_{v,0}H_{v,1}\;\equiv\;Q_v^{c_v}\;=\;Q_v^0+c_v\,(Q_v^0+Q_v^1)\;\equiv\;Q_v^0+c_vA_v .
\]
Multiply out the masked factors and use~\eqref{eq:ind-cross}. By the congruences above, every unknown term $\hiv_uA_u$ occurs twice and cancels:
\begin{equation}\label{eq:ind-identity}
\sum_u\bigl(K_{u,0}+H_{u,0}\bigr)\bigl(K_{u,1}+H_{u,1}\bigr)\;+\;c_{v_0}K_*\;\equiv\;\sum_uK_{u,0}K_{u,1}+A_0+\sum_vQ_v^0 .
\end{equation}
The reduction takes the right side, which it knows, and adds $Y_\circ+\sum_l\Lambda_l\xi_l$ with uniform $Y_\circ$ and $\xi_l$. It sends the result to the distinguisher. The sum on the left merges into three products, one for the inputs and two for the gates, so the distinguisher is looking at a table of the generator's form, plus $c_{v_0}K_*$.

\paragraph{The hybrids.}
We end by showing that the aggregates, the masked factors and $K_*$ look jointly uniform. The dependencies seem circular at first. The product at an input is shared, the sides are copied and encrypted, the circuit decrypts them, and the unknown terms at its outputs travel down to the same input. On a closer look, the circuit decrypts only one side, and one side reveals nothing. We fix $c$ and argue in the following order (Figure~\ref{fig:hybrids}). Each step removes the last other use of the keys needed in the next one.

\begin{enumerate}
\item The label that $c_v$ does not select is uniform, so its ciphertext hides the new factors of the other side, $Q_v^{1+c_v}$.
\item The keys of those factors now occur only in their posts, which therefore hide $Q_v^{1+c_v}$.
\item With only one side left, the sharing hides $\tilde p_{v,0}$ and $\tilde p_{v,1}$. Their keys in turn hide $A_v$.
\item Go up through the gates. The masks of a gate $g$ occur only in coefficients $A_u$ of earlier wires. Since those coefficients are hidden by now, the masks hide $H_{g,0}$ and $H_{g,1}$, and then the keys of $\tilde p_{g,0}$ and $\tilde p_{g,1}$ hide $A_g$.
\item Once all the $A_u$ are hidden, $K_*$ and the masks of the inputs occur nowhere else. These masks hide the new factors of the selected sides.
\item The keys of those factors hide the selected sides $Q_v^{c_v}$.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.965cm,every node/.append style={minimum height=1.05cm}]
\node[box,text width=2.9cm] (a) at (1.6,0) {1.\ the other\\ ciphertext};
\node[box,text width=2.9cm] (b) at (5.75,0) {2.\ the other\\ side};
\node[box,text width=2.9cm] (c) at (9.9,0) {3.\ what arrives\\ at the inputs};
\node[box,text width=2.9cm] (d) at (14.05,0) {4.\ what arrives\\ at the gates};
\node[box,text width=2.9cm] (e) at (14.05,-1.9) {5.\ the selected\\ factors};
\node[box,text width=2.9cm] (f) at (9.9,-1.9) {6.\ the selected\\ side};
\draw[arr] (a) -- (b);
\draw[arr] (b) -- (c);
\draw[arr] (c) -- (d);
\draw[arr] (d) -- (e);
\draw[arr] (e) -- (f);
\draw[arr,dashed,black!55] (f) -- (c);
\node[note,anchor=east,minimum height=0pt] at (9.75,-0.95) {not needed};
\end{tikzpicture}
\caption{The order in which things are hidden. If the third step needed both sides to be hidden, the dashed arrow would close a cycle.}\label{fig:hybrids}
\end{figure}

All six steps hold even against a distinguisher that knows $c$. Thus the output looks like the generator for $c_{v_0}=0$ and like a uniform table for $c_{v_0}=1$, and a distinguisher would solve the hint problem.

\medskip
The sharing is the hardest of the tools and is built in Section~\ref{pke-from-three-xors:sec:rows}. The other two come in Section~\ref{pke-from-three-xors:sec:quad}, where we also give the reduction formally and choose the windows.

\section{Sharing a product of tables}\label{pke-from-three-xors:sec:rows}

The two known tables in a given product $ab$ may have disjoint windows, and then no thin table can absorb the product. Our problem is to write it as two sides, each a sum of products, plus a thin remainder and multiples of a few aggregates. It should be impossible to learn anything about $a$ and $b$ from the aggregates and \emph{both} factors of every product on \emph{one} side. Theorem~\ref{pke-from-three-xors:rows:thm:fall} solves this problem for many products at once. When we speak informally, \emph{thin} will mean lying in the space $U_\kappa$ of Definition~\ref{pke-from-three-xors:pads:def:system}, for a constant $\kappa$.

We cannot just take a pad $z$ as one side and $z+ab$ as the other, because the second side would have $a$ and $b$ among its factors. Our sides will come from the cancellation behind key exchange from LPN~\cite{Ale03} and the inner-product protocol of Couteau and Zarezadeh~\cite{CZ22}, with the difference that we keep the matrix secret. Draw two vectors $G^+,G^-$ of thin tables, further thin tables $R_y$ and $R_{y,y'}$, and thin masks $\mu$. Combine them into
\begin{gather*}
F_*=\mu+\sum_yR_yG^+_y,\\
F^+_y=\mu^+_y+\sum_{y'}R_{y,y'}G^-_{y'}+R_yb,\qquad F^-_{y'}=\mu^-_{y'}+\sum_yR_{y,y'}G^+_y .
\end{gather*}
Post $a$ under $F_*$, so that $ab\equiv F_*b$. The terms with $R_{y,y'}$ cancel in
\[
F_*b\;=\;\sum_yF^+_yG^+_y\;+\;\sum_{y'}F^-_{y'}G^-_{y'}\;+\;\text{products with a mask},
\]
and the two sums are the two sides. Three theorems are still needed to make this work.
\begin{enumerate}
\item Apart from $R_yb$, each table $F$ is a \emph{row}: a mask plus the inner product of a uniform vector of its own with a common vector. Rows look uniform if we keep their masks and both vectors secret (Theorem~\ref{pke-from-three-xors:rows:thm:rows}). For our tables this implies that the $F^+_y$ hide $b$ from someone who sees $G^+$, and that $F_*$ and the $F^-_{y'}$ look uniform to someone who sees $G^-$. The sharing uses the hint problem here and at no other point.
\item Seeing $G^+$ may reveal something about $F_*$, and through it about $a$. We therefore post $a$ under the sum of two such tables, with the sides exchanged. With this change, the construction is one \emph{step} of the sharing (Theorem~\ref{pke-from-three-xors:rows:thm:step}).
\item The products with a mask can fail to be thin. That would not happen if the masks were also blind to a certain set of coordinates, so we share these products again inside that set. The set gets smaller with every stage and is empty after a constant number of stages (Theorem~\ref{pke-from-three-xors:rows:thm:fall}).
\end{enumerate}

\paragraph{Conventions.} The set $X$ of coordinates is fixed. Some facts about tables (Lemma~\ref{pke-from-three-xors:prelim:lem:tab}) are used without comment: $f+f=0$ for every table $f$, a table blind to $W$ is blind to every subset of $W$, and the product of a table blind to $W$ and a table blind to $W'$ is blind to $W\cap W'$. A fixed table $f$ defines a projection $g\mapsto fg$ and a $1$-local map $g\mapsto f+g$. When we say that we \emph{fix} some of the coins, we mean that we apply Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(d). We may apply a $1$-local map to the samples without any loss (Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(c)), and a uniform element of a space absorbs a fixed element of that space (Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(b)).

Recall that in a mask system $\Tr=(\rwY,\rwE,\Omega,\Pi)$ (Definition~\ref{pke-from-three-xors:pads:def:pad}) we have $\Mk(D)=\sum_{\vartheta\in\rwE}\Bl(D\cup\Pi(\vartheta))$. A \emph{single pad} for $(D,S)$ is a pad for $(\{*\},\{*\},D,S)$, given by tables $P_\eta(\rwk)$ blind to $D\cup(\Omega(\eta)\setminus S(\eta))$ and $Q_\eta(\rwk)$ blind to $D\cup(\Omega(\eta)\cap S(\eta))$, $\eta\in\rwY$, with
\[\zeta+\sum_\eta P_\eta(\rwk)Q_\eta(\rwk)\ \ind{s}{\eps}\ \Un(\Bl(D))\qquad\text{for uniform }\rwk\text{ and }\zeta\in\Mk(D).\]
We speak of the sets $S(\eta)$ as the \emph{cuts} of the pad, and of the product $P_\eta Q_\eta$ and its two windows as being \emph{cut along} (or \emph{by}) $S(\eta)$. We say that $\Tr$ \emph{has $(s,\eps)$-pads} if single pads exist for all $(D,S)$. A sufficient condition for this is that $\Tr$ has $(s,\eps)$-pads of some width. The masks and the factors of a pad are blind to $D$.

\subsection{Families of products and sharings}\label{pke-from-three-xors:rows:sec:share}

We need to spell out what a sharing is and how to build one in stages. The factors to be shared are sums of tables with different windows, and the definitions keep track of each summand.

\begin{definition}[Family of products]\label{pke-from-three-xors:rows:def:family}
A \emph{family of products} $\rwP$ consists of finite sets $O$ (\emph{origins}), $A$ and $B$ (\emph{left} and \emph{right components}), maps $\rworg\colon A\to O$ and $\rworg\colon B\to O$ with fibers $A_o,B_o$, and windows $\alpha(i),\beta(j)\subseteq X$ for $i\in A$, $j\in B$ (\emph{left} and \emph{right windows}). \emph{Data} are tables $d=((a_i)_{i\in A},(b_j)_{j\in B})$; they are \emph{valid} if each $a_i$ is blind to $\alpha(i)$ and each $b_j$ is blind to $\beta(j)$. The \emph{factors} of an origin $o$ and their spaces are
\[a_o=\sum_{i\in A_o}a_i,\quad b_o=\sum_{j\in B_o}b_j,\qquad\rwLeft(o)=\sum_{i\in A_o}\Bl(\alpha(i)),\quad\rwRight(o)=\sum_{j\in B_o}\Bl(\beta(j)).\]
The family $\rwP^*$ is $\rwP$ with left and right components exchanged. For a map $\rwcl\colon O\to C$ to a finite set of \emph{classes} write $\rwcl(i)=\rwcl(\rworg i)$ for $i\in A$, call $i$ \emph{foreign to $o$} if $\rworg i\ne o$ and $\rwcl(i)=\rwcl(o)$, and put
\[\rwCls(\rwc)=\sum_{\rwcl(i)=\rwc}\Bl(\alpha(i)),\qquad\rwCross(o)=\sum_{i\text{ foreign to }o}\ \sum_{j\in B_o}\Bl(\alpha(i)\cap\beta(j)).\]
\end{definition}

\begin{definition}[Sharing]\label{pke-from-three-xors:rows:def:share}
A \emph{sharing} $\rwS$ of $\rwP$ consists of a finite set $\rwLet$ of \emph{aggregates} with spaces $\rwV(l)$, a finite set $\rwSh$ of \emph{shares} with maps $\rworg\colon\rwSh\to O$, $\rwside\colon\rwSh\to\F$ (the origin and the \emph{side} of a share) and windows $W_0(z),W_1(z)$, and spaces $\rwRest(o)$ and $\rwCof(o,l)$. For $\rwt\colon O\to\F$ and a family of pairs of tables indexed by $\rwSh$, the family $\rwlive_\rwt(\cdot)$ keeps the pairs with $\rwside z=\rwt(\rworg z)$ and has $(0,0)$ at the other indices. A \emph{realization of $\rwS$ at $(s,\eps)$} consists of coins $\omega$ and of tables $\Lambda_l$, $u_z$, $v_z$, $\varrho_o$, $\gamma_{o,l}$ (\emph{values of aggregates}, \emph{factors of shares}, \emph{remainders}, \emph{cofactors}) that are functions of $\omega$ and the data $d$, with the following properties.
\begin{description}
\item[(Sh-windows)] For all $\omega$ and valid $d$: $u_z$ is blind to $W_0(z)$, $v_z$ is blind to $W_1(z)$, $\varrho_o\in\rwRest(o)$, $\gamma_{o,l}\in\rwCof(o,l)$.
\item[(Sh-correct)] For all $\omega$, valid $d$ and $o\in O$:\quad $a_ob_o=\sum_{\rworg z=o}u_zv_z+\varrho_o+\sum_l\Lambda_l\gamma_{o,l}$.
\item[(Sh-private)] For every $\rwt\colon O\to\F$ there is a random family $(U_z,U'_z)_z$ with $U_z$ blind to $W_0(z)$ and $U'_z$ blind to $W_1(z)$ such that for all valid $d$ and uniform $\omega$
\[\bigl((\Lambda_l)_l,\ \rwlive_\rwt(u,v)\bigr)\ \ind{s}{\eps}\ \bigl((\tau_l)_l,\ \rwlive_\rwt(U,U')\bigr),\]
where the $\tau_l\in\rwV(l)$ are uniform and independent of each other and of $(U,U')$. The random variables on the left and on the right of this relation are the \emph{real} and the \emph{ideal view}; the ideal view does not depend on $d$.
\end{description}
The realization \emph{reads the left} (\emph{right}) \emph{components only} if $(u_z,v_z)_z$ is a function of $\omega$ and $(a_i)_i$ (of $\omega$ and $(b_j)_j$), and it is \emph{data-independent} if $(u_z,v_z)_z$ is a function of $\omega$. The sharing \emph{is secure at $(s,\eps)$} if it has a data-independent realization at $(s,\eps)$.
\end{definition}

As defined here, a share is one product $u_zv_z$, and the observer in the privacy condition gets to choose one side for each origin. A realization is allowed to be inefficient. Wherever a sharing is used, its data are functions of keys and do not depend on the input of the reduction, so all tables of the realization can be given to a non-uniform reduction as advice.

In the \emph{trivial sharing} of $\rwP$, the sets of aggregates and of shares are empty and $\rwRest(o)$ is the sum of the spaces $\Bl(\alpha(i)\cap\beta(j))$ over $i\in A_o$, $j\in B_o$.

\begin{lemma}\label{pke-from-three-xors:rows:lem:basic}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item The trivial sharing is secure at $(s,0)$ for every $s$.
\item A realization at $(s,\eps)$ is a realization at $(s',\eps')$ for $s'\le s$, $\eps'\ge\eps$.
\item A sharing of $\rwP^*$ is a sharing of $\rwP$, with the same realizations. A realization has the property \emph{reads the right components only} for $\rwP^*$ if and only if it has the property \emph{reads the left components only} for $\rwP$.
\item Let $\rwP'$ be $\rwP$ with smaller windows $\alpha'(i)\subseteq\alpha(i)$, $\beta'(j)\subseteq\beta(j)$. A realization of a sharing of $\rwP'$ is a realization of the same sharing, regarded as a sharing of $\rwP$.
\end{enumerate}
In \textup{(b)} and \textup{(d)} the realization reads the same components as before.
\end{lemma}
\begin{proof}
(a) Take $\varrho_o=a_ob_o=\sum_{i,j}a_ib_j$; both views are empty. (b) is clear. (c) $a_ob_o=b_oa_o$. (d) Data that are valid for $\rwP$ are valid for $\rwP'$. The last claim holds because in (b) and (d) the functions are not changed.
\end{proof}

An aggregate is obtained by summing one masked table for each left component of a class. For tables $\hat a=(\hat a_i)_{i\in A}$ let $\Lambda_\rwc(\hat a)=\sum_{\rwcl(i)=\rwc}\hat a_i$, and let $\Phi_o(\hat a)$ be the sum of the $\hat a_i$ with $i$ foreign to $o$.

\begin{lemma}[Class sums]\label{pke-from-three-xors:rows:lem:class}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\Lambda_{\rwcl(o)}(\hat a)=\sum_{i\in A_o}\hat a_i+\Phi_o(\hat a)$.
\item If each $\hat a_i$ is blind to $\alpha(i)$ and $d$ is valid, then $\Phi_o(\hat a)\,b_o\in\rwCross(o)$.
\item Let the pairs $(\hat a_i,\mathsf y_i)$, $i\in A$, of a table and a string be independent, and let $(\hat a_i,\mathsf y_i)\ind{s}{\eps_i}(\tau_i,\mathsf y'_i)$, where the $\tau_i\in\Bl(\alpha(i))$ are uniform and all $\tau_i,\mathsf y'_i$ are independent. Then
\[\bigl((\Lambda_\rwc(\hat a))_\rwc,(\mathsf y_i)_i\bigr)\ \ind{s}{\sum_i\eps_i}\ \bigl((\tau'_\rwc)_\rwc,(\mathsf y'_i)_i\bigr)\]
with independent uniform $\tau'_\rwc\in\rwCls(\rwc)$ that are independent of the $\mathsf y'_i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) and (b) follow from the definitions. (c) Each $\hat a_i$ occurs in exactly one sum, so the left side is a $1$-local function of the pair $(\hat a_i,\mathsf y_i)$ when the other pairs are fixed. Lemma~\ref{pke-from-three-xors:prelim:lem:replace}(a) replaces all pairs. The map $(\tau_i)_i\mapsto(\Lambda_\rwc(\tau))_\rwc$ is linear and maps $\prod_i\Bl(\alpha(i))$ onto $\prod_\rwc\rwCls(\rwc)$, since different classes have different components. Apply Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(a).
\end{proof}

A layer does part of the work, by posting the left components and producing some shares. Another sharing takes over the products that remain.

\begin{definition}[Layer]\label{pke-from-three-xors:rows:def:layer}
Let $\rwP,\rwP'$ be families of products, the objects of $\rwP'$ being marked by a prime, and let $\rwcl\colon O\to C$. A \emph{layer from $\rwP$ to $\rwP'$} consists of a map $\rwpar\colon O'\to O$, a finite set $\rwSh_0$ with $\rworg,\rwside,W_0,W_1$ as in Definition~\ref{pke-from-three-xors:rows:def:share}, and spaces $\rwRest_0(o)$. A \emph{realization at $(s,\eps)$} consists of coins $\omega$ and, as functions of $\omega$ and $d$, tables $\hat a_i$ ($i\in A$), data $d'$ of $\rwP'$, and tables $u_z,v_z$ ($z\in\rwSh_0$) and $\varrho^0_o$, with the following properties.
\begin{description}
\item[(Layer-windows)] For all $\omega$ and valid $d$: $\hat a_i$ is blind to $\alpha(i)$, $d'$ is valid, $u_z,v_z$ are blind to $W_0(z),W_1(z)$ respectively, and $\varrho^0_o\in\rwRest_0(o)$.
\item[(Layer-correct)] For all $\omega$, valid $d$ and $o$:
\[a_ob_o=\Bigl(\sum_{i\in A_o}\hat a_i\Bigr)b_o+\sum_{\rworg z=o}u_zv_z+\varrho^0_o+\sum_{\rwpar o'=o}a'_{o'}b'_{o'}.\]
\item[(Layer-private)] Property (Sh-private) holds for the aggregates $\rwc\in C$ with values $\Lambda_\rwc(\hat a)$ and spaces $\rwCls(\rwc)$ and for the shares $\rwSh_0$.
\end{description}
For a sharing $\rwS'$ of $\rwP'$, the \emph{composite} of the layer and $\rwS'$ is the following sharing of $\rwP$. Its aggregates are $C\sqcup\rwLet'$, with the spaces $\rwCls(\rwc)$ and $\rwV'(l)$. Its shares are $\rwSh_0\sqcup\rwSh'$, with their sides and windows, and a share $z\in\rwSh'$ has the origin $\rwpar(\rworg z)$. Finally
\begin{gather*}
\rwRest(o)=\rwCross(o)+\rwRest_0(o)+\sum_{\rwpar o'=o}\rwRest'(o'),\qquad\rwCof(o,l)=\sum_{\rwpar o'=o}\rwCof'(o',l)\quad(l\in\rwLet'),\\
\rwCof(o,\rwcl(o))=\rwRight(o),\qquad\rwCof(o,\rwc)=0\quad(\rwc\in C,\ \rwc\ne\rwcl(o)).
\end{gather*}
\end{definition}

\begin{proposition}[Composition]\label{pke-from-three-xors:rows:prop:layer}
Let the layer have a realization at $(s,\eps)$ and $\rwS'$ one at $(s,\delta)$, with coins $\omega$ and $\omega'$. Then the composite has a realization at $(s,\delta+\eps)$ with coins $(\omega,\omega')$ in which the factors of the shares are those of the layer at $(\omega,d)$ and those of $\rwS'$ at $(\omega',d')$, $d'=d'(\omega,d)$.
\end{proposition}
\begin{proof}
All tables of $\rwS'$ are taken at $(\omega',d')$. The aggregates have the values $\Lambda_\rwc(\hat a)$ and $\Lambda'_l$. Put
\[\varrho_o=\Phi_o(\hat a)\,b_o+\varrho^0_o+\sum_{\rwpar o'=o}\varrho'_{o'},\qquad\gamma_{o,\rwc}=[\rwc=\rwcl(o)]\,b_o,\qquad\gamma_{o,l}=\sum_{\rwpar o'=o}\gamma'_{o',l}.\]
Let $d$ be valid; then $d'$ is valid.

\emph{(Sh-windows).} This follows from (Layer-windows), from (Sh-windows) for $\rwS'$ and from Lemma~\ref{pke-from-three-xors:rows:lem:class}(b).

\emph{(Sh-correct).} Insert into (Layer-correct) the identity (Sh-correct) of $\rwS'$ for each $o'$ and $(\sum_{i\in A_o}\hat a_i)b_o=\Lambda_{\rwcl(o)}(\hat a)\,b_o+\Phi_o(\hat a)\,b_o$, which is Lemma~\ref{pke-from-three-xors:rows:lem:class}(a).

\emph{(Sh-private).} Let $\rwt$ be given and $\rwt'=\rwt\circ\rwpar$. The real view consists of the real view of the layer for $\rwt$, a function of $\omega$, and the real view of $\rwS'$ for $\rwt'$ at the data $d'$. The relation $\ind s\eps$ holds between the first part and the ideal view of the layer. For each value of $\omega$ the data $d'$ are fixed and valid, so the relation $\ind s\delta$ holds between the second part and the ideal view of $\rwS'$, which depends neither on $\omega$ nor on $d$. By Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(g) the relation $\ind s{\delta+\eps}$ holds between the real view and the ideal view for the union of the two ideal families, sampled independently.
\end{proof}

The first layer simply posts each left component under a pad, much as in Beaver's circuit randomization~\cite{Bea91}. The products of the pads with the right factors are left over. These new products are better in two respects: one factor of each does not depend on the data, and both windows are cut by sets that we choose.

\begin{construction}[Reset]\label{pke-from-three-xors:rows:con:reset}
Let $\Tr$ be a mask system and $S(x)\subseteq X$ for $x\in A\times\rwY$. (In this section $x$ denotes such a pair, never a point or a coordinate.) The family $\rwP'$ has $O'=A'=A\times\rwY$, each left component being its own origin; its right components are the pairs $(x,j)$ with $x=(i,\eta)$ and $j\in B_{\rworg i}$, of origin $x$; and
\[\alpha'(x)=\alpha(i)\cup(\Omega(\eta)\setminus S(x)),\qquad\beta'(x,j)=\bigl(\alpha(i)\cup(\Omega(\eta)\cap S(x))\bigr)\cap\beta(j).\]
The \emph{reset layer} from $\rwP$ to $\rwP'$ has $\rwpar(i,\eta)=\rworg i$, no shares, and $\rwRest_0(o)$ is the sum of the spaces $\Bl((\alpha(i)\cup\Pi(\vartheta))\cap\beta(j))$ over $i\in A_o$, $j\in B_o$, $\vartheta\in\rwE$.
\end{construction}

\begin{proposition}\label{pke-from-three-xors:rows:prop:reset}
Let $\Tr$ have $(s,\eps)$-pads, and let the sharing $\rwS'$ of $\rwP'$ have a realization at $(s,\delta)$ that reads the left components only. Then for every map $\rwcl\colon O\to C$ the composite of the reset layer and $\rwS'$ is secure at $(s,\delta+|A|\eps)$.
\end{proposition}
\begin{proof}
For each $i\in A$ take a single pad for $(\alpha(i),S(i,\cdot))$. The coins are independent keys $\rwk_i$ and masks $\zeta_i\in\Mk(\alpha(i))$. Write $P_x,Q_x$, $x=(i,\eta)$, for the tables of the pad of $i$ at $\rwk_i$, let $\Delta_i=\sum_\eta P_{i,\eta}Q_{i,\eta}$, and put
\[\hat a_i=a_i+\zeta_i+\Delta_i,\qquad a'_x=P_x,\qquad b'_{x,j}=Q_xb_j,\qquad\varrho^0_o=\Bigl(\sum_{i\in A_o}\zeta_i\Bigr)b_o.\]
Let $d$ be valid.

\emph{(Layer-windows).} The tables of the pad of $i$ are blind to $\alpha(i)$; $P_x$ is blind to $\alpha'(x)$ and $Q_xb_j$ to $\beta'(x,j)$; and $\zeta_ib_j$ is a sum of tables, each blind to one of the sets $(\alpha(i)\cup\Pi(\vartheta))\cap\beta(j)$.

\emph{(Layer-correct).} The factors of the origin $x=(i,\eta)$ are $P_x$ and $Q_xb_{\rworg i}$, so the last sum in (Layer-correct) is $(\sum_{i\in A_o}\Delta_i)b_o$, and the right side of (Layer-correct) is $\sum_{i\in A_o}(\hat a_i+\zeta_i+\Delta_i)b_o=a_ob_o$.

\emph{(Layer-private).} The $\hat a_i$ are independent, and $\hat a_i\ind{s}{\eps}\Un(\Bl(\alpha(i)))$ since adding $a_i$ is a $1$-local map and a uniform table blind to $\alpha(i)$ absorbs $a_i$. Lemma~\ref{pke-from-three-xors:rows:lem:class}(c) with empty strings $\mathsf y_i$ gives (Layer-private) with advantage $|A|\eps$.

Apply Proposition~\ref{pke-from-three-xors:rows:prop:layer}. The realization is data-independent because the left components $P_x$ of $d'$ do not depend on $d$.
\end{proof}

\subsection{Pseudorandomness of rows}\label{pke-from-three-xors:rows:sec:law}

When we multiply a secret uniform matrix of tables by a secret vector of tables and add masks, each row of the matrix produces one table. We will speak of these tables as rows too. For which windows do the rows look uniform?

\begin{definition}[Row scheme]\label{pke-from-three-xors:rows:def:rows}
Let $\rwKey,\rwUni,\rwMk$ be finite sets and $\rwN=\rwKey\sqcup\rwUni$. A \emph{row scheme} $\rwG$ on these sets consists of a \emph{base} $D\subseteq X$ and windows $\rwcom(y),\rwown(y)\subseteq X$ for $y\in\rwN$ and $\rwmsk(\rwm)\subseteq X$ for $\rwm\in\rwMk$ (the \emph{common}, \emph{own} and \emph{mask windows}). Let $I$ be a finite set and $E_r\subseteq X$, $r\in I$. For tables $G=(G_y)_{y\in\rwN}$ (the \emph{common factors}), the \emph{rows of $\rwG$ for $(I,E,G)$} are the random tables
\begin{equation}\label{pke-from-three-xors:rows:eq:row}
\sum_{\rwm\in\rwMk}\mu_{r,\rwm}+\sum_{y\in\rwN}R_{r,y}\,G_y\qquad(r\in I)
\end{equation}
with uniform $\mu_{r,\rwm}\in\Bl(\rwmsk(\rwm)\cup E_r)$ (\emph{masks}) and $R_{r,y}\in\Bl(\rwown(y)\cup E_r)$ (\emph{own factors}), independent of each other and of $G$. The scheme \emph{is secure for $(k;s,\eps)$} if for all $I$ with $|I|\le2^k$ and all $(E_r)_r$ with $E_r\subseteq\rwcom(y)$ for all $r,y$ there is a random family $(G_y)_{y\in\rwKey}$, with $G_y$ blind to $\rwcom(y)$, such that, with further independent uniform $G_w\in\Bl(\rwcom(w))$, $w\in\rwUni$, the family of the rows for $(I,E,G)$ is $\ind{s}{\eps}\Un(\prod_r\Bl(D\cup E_r))$.
\end{definition}

The property is preserved when $k$ or $s$ is decreased or $\eps$ is increased. The set $\rwKey$ indexes common factors whose joint distribution is chosen in the proof of security (we regard its coins as a key), while $\rwUni$ indexes uniform common factors.

We can prove security for a scheme in the shape of a garbled circuit. Each wire of a gate system contributes one product to the scheme, and each product in that wire's pad contributes one more.

\begin{definition}[The scheme of a mask system]\label{pke-from-three-xors:rows:def:G}
Let $\Tr=(\rwY,\rwE,\Omega,\Pi)$ be a mask system and $V,\hiJ$ finite sets. Put
\[\rwIt=V^2\times\rwY,\qquad\rwUni=V^2\sqcup(\rwIt\times\hiJ),\qquad\rwKey=\rwUni\times\rwY,\qquad\rwMk=\rwE\times(\rwIt\sqcup\{*\}).\]
The elements of $\rwIt\subseteq\rwKey$ are the \emph{items}. Let $\rwit(w)=*$ for $w\in V^2$ and $\rwit(w)=\iota$ for $w=(\iota,\cdot)\in\rwIt\times\hiJ$. Let $D,\Sigma\subseteq X$ be disjoint and $S(y)\subseteq X$ for $y\in\rwKey$. For $y=(w,\eta)\in\rwKey$ put $\Omega^-(y)=\Omega(\eta)\setminus S(y)$ and $\Omega^+(y)=\Omega(\eta)\cap S(y)$, and put $\Omega^-(*)=X$. The row scheme $\rwG_\Tr(D,\Sigma,S)$ has the base $D$ and, for $y=(w,\eta)\in\rwKey$, $w\in\rwUni$ and $(\vartheta,\iota)\in\rwMk$, the windows
\begin{align*}
\rwcom(y)&=D\cup\bigl((\Omega^-(\rwit w)\cap\Omega^-(y))\setminus\Sigma\bigr),&\rwown(y)&=D\cup(\Omega^+(y)\setminus\Sigma),\\
\rwcom(w)&=D\cup(\Omega^-(\rwit w)\setminus\Sigma),&\rwown(w)&=D\cup\Sigma,\\
\rwmsk(\vartheta,\iota)&=D\cup\bigl((\Pi(\vartheta)\cap\Omega^-(\iota))\setminus\Sigma\bigr).
\end{align*}
\end{definition}

All windows contain $D$. Moreover, $\rwcom(y)\cap\rwown(y)=D$ for all $y\in\rwN$. If $\hiJ$ is a gate system for the items $\rwIt$ (Definition~\ref{pke-from-three-xors:hint:def:gates}), then $\rwUni$ is its set of wires and $\rwit(g)$ is the item of the gate $g$. The pair of hidden bits of an item $\iota=(\hib v,\eta)$ is $\hib v(\iota)=\hib v$.

\begin{theorem}[Pseudorandomness of rows]\label{pke-from-three-xors:rows:thm:rows}
There is an absolute constant $K$ with the following property. Let $\Tr,V,\hiJ$ and the sets $\rwIt,\rwUni$ be as in Definition~\ref{pke-from-three-xors:rows:def:G}, and let $\Tr$ have $(s,\eps)$-pads of width $k$. Let $\varphi$ be a map with hidden bits indexed by $V$, let $v_0\in V$, and let the generalized hint problem of $(\varphi,v_0)$ not be solved at $(s,\eps)$ \textup{(Definition~\ref{pke-from-three-xors:prelim:def:planted})}. Let $\hiJ$ be a gate system that implements $(\mathsf w,\hib v)$ for $\varphi$ with size $Z_0$ and security $(s,\eps)$, for every family of windows $\mathsf w(\iota)\subseteq X$, $\iota\in\rwIt$ \textup{(Definition~\ref{pke-from-three-xors:hint:def:carry})}. Let $Z_0\ge2$ be an upper bound for $2^{|X|}$, $2^k$, $|\rwIt|$ and $|\rwUni|+1$, and let $s'+Z_0^K\le s$. Then $\rwG_\Tr(D,\Sigma,S)$ is secure for $(k;s',Z_0^4\eps)$, for all $S$ and all disjoint $D,\Sigma$.
\end{theorem}

\paragraph{The idea of the proof.} We could almost do this with pads. The tables $\zeta_r+\sum_\eta P_\eta Q_{\eta,r}$ from a pad for $(\{*\},I,D,S)$ look jointly uniform and have the common factors $P_\eta$. We also need the $Q_{\eta,r}$ to be uniform and independent, but in a pad they come from the same key as the $P_\eta$.

That is our reason for garbling a circuit. Write a row as $T(s)+E$. The part $E$ of a row consists of its mask and the products that come from pads, and the reduction writes it as the value of a form in the wires. Collect the coefficients of these forms at one wire into a \emph{column}, which is an entry of $T$. The rest of the row is a random combination of the columns, which means that their entries are own factors and their multipliers are common factors.

At a gate, we mask the column with the pad of that gate. At an input, we mask the column with a pad that the hidden bits do not select. The selected pads leave their factors $P_\eta$ in the result as common factors, and that saves this reduction from needing any sharing itself.

With this construction, the columns can be revealed and the rows will still look uniform (Proposition~\ref{pke-from-three-xors:rows:prop:shown}). That makes it safe to use the same columns in independent copies of the rows, one copy for each value of the coordinates in $\Sigma$. When the copies are glued together, the own factors that came from the columns are blind to $\Sigma$, although the rows are not (Lemma~\ref{pke-from-three-xors:rows:lem:glue}).

\paragraph{Auxiliary notions and lemmas.} Let $I$ be a finite set. We say that a row scheme is \emph{$(s,\eps)$-pseudorandom on $I$} if the claim in Definition~\ref{pke-from-three-xors:rows:def:rows} holds for $I$ with all $E_r$ empty. A row scheme with $\rwown(w)=D$ for all $w\in\rwUni$ is \emph{strongly $(s,\eps)$-pseudorandom on $I$} if, for $I$ and empty $E_r$, the claim holds in the stronger form
\[\bigl((R_{r,w})_{r\in I,\,w\in\rwUni},\ \text{rows}\bigr)\ \ind{s}{\eps}\ \Un\bigl(\Bl(D)^{I\times\rwUni}\times\Bl(D)^I\bigr).\]
The adverb, used in the same sense as for strong extractors, signifies that the own factors with index in $\rwUni$ are revealed.

\begin{lemma}[Additional sets]\label{pke-from-three-xors:rows:lem:further}
If $\rwG$ is $(s,\eps)$-pseudorandom on all $I$ with $|I|\le2^k$, then $\rwG$ is secure for $(k;s,\eps)$.
\end{lemma}
\begin{proof}
Let $I$ and $(E_r)_r$ be given, and take the family $(G_y)_{y\in\rwKey}$ given by the hypothesis. Apply to the row $r$ the map $f\mapsto f^r=f[E_r\leftarrow0]$. By Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(b) it is a projection and a homomorphism of algebras, it fixes every table blind to $E_r$, in particular all $G_y$, and it maps $\Un(\Bl(W))$ to $\Un(\Bl(W\cup E_r))$. So the image of the row $r$ is $\sum_\rwm\mu^r_{r,\rwm}+\sum_yR^r_{r,y}G_y$, and the images of the masks, of the own factors and of a uniform element of $\Bl(D)^I$ have the distributions required in Definition~\ref{pke-from-three-xors:rows:def:rows}.
\end{proof}

\begin{lemma}[Gluing]\label{pke-from-three-xors:rows:lem:glue}
Let $D,\Sigma$ be disjoint, let $Z_0$ bound $2^{|X|}$, $|I|$ and $|\rwUni|+1$, and let $s'+Z_0^4\le s$. If $\rwG_\Tr(D\cup\Sigma,\emptyset,S)$ is strongly $(s,\eps)$-pseudorandom on $I$, then $\rwG_\Tr(D,\Sigma,S)$ is $(s',Z_0\eps)$-pseudorandom on $I$.
\end{lemma}
\begin{proof}
Write $\rwG^\circ=\rwG_\Tr(D\cup\Sigma,\emptyset,S)$ and $\rwG=\rwG_\Tr(D,\Sigma,S)$. Every window of $\rwG^\circ$ has the form $D\cup\Sigma\cup W$, and $(D\cup\Sigma\cup W)\setminus\Sigma=D\cup(W\setminus\Sigma)$. So the base and the windows of $\rwG$ arise from those of $\rwG^\circ$ by removing $\Sigma$, except for $\rwown(w)=D\cup\Sigma$, $w\in\rwUni$, which is the same in both schemes.

Sample $T=(R_{r,w})_{r,w}$ once, and sample all other coins of the rows of $\rwG^\circ$ (common factors, masks, own factors with index in $\rwKey$) independently for each $\sigma\in\F^\Sigma$; call the resulting family of rows the copy $\sigma$. For fixed values of its other coins a copy is a constant plus $|\rwUni|$ projections of $T$, so it is a function of $T$ of size at most $(|\rwUni|+1)|I|2^{|X|}\le Z_0^3$. There are $2^{|\Sigma|}\le Z_0$ copies. The hypothesis says that each copy is indistinguishable from uniform on $\Bl(D\cup\Sigma)^I$ jointly with $T$, and a fixed element of this space has size $0$. Apply Lemma~\ref{pke-from-three-xors:prelim:lem:shared} with the public part $T$, and omit $T$ from its conclusion: the family of all copies is $\ind{s'}{Z_0\eps}$ a family of independent uniform elements of $\Bl(D\cup\Sigma)^I$.

Apply the gluing map $\prgl=\prgl_\Sigma$ of Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(c) to the copies of each row. It is a projection and a homomorphism of algebras, it sends the constant family $R_{r,w}$ to $R_{r,w}$, and it maps $\Bl(W)^{\F^\Sigma}$ onto $\Bl(W\setminus\Sigma)$. So the row $r$ becomes
\[\sum_\rwm\prgl(\mu_{r,\rwm})+\sum_{y\in\rwKey}\prgl(R_{r,y})\prgl(G_y)+\sum_{w\in\rwUni}R_{r,w}\prgl(G_w).\]
By Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(a) the glued masks, own factors and uniform common factors are independent, and each is uniform among the tables blind to its window in $\rwG$. The glued family $(\prgl(G_y))_{y\in\rwKey}$ is independent of them and of $T$, and each of its members is blind to its window in $\rwG$. On the uniform side, $\prgl$ yields a uniform element of $\Bl(D)^I$.
\end{proof}

The hybrid argument works upward through the circuit, and we give it here as a lemma.

\begin{lemma}[Masking the columns]\label{pke-from-three-xors:rows:lem:columns}
Let $\Gamma$ be a finite set with $\rk\colon\Gamma\to\N$, $\hiW=V^2\sqcup\Gamma$, $c\in\F^V$, and let $M$ be a subspace of a space of strings. Let $\rwq=(\rwq_w)_{w\in\hiW}$ be independent coins, let $z_w(\rwq_w)\ind{s}{\eps}\Un(M)$, and let $t_w(\rwq)\in M$ depend only on the $\rwq_g$ with $g\in\Gamma$, and for $w\in\Gamma$ only on those with $\rk g>\rk w$. Let $\hiC'$ act on families indexed by $\hiW$ as the change of origin $\hiC=\hiC_c$ \textup{(Definition~\ref{pke-from-three-xors:hint:def:form})} on the entries in $V^2$ and as the identity on the entries in $\Gamma$. If the string $z=(z_w)_w$ has length at most $N$ and $s'+N(N+1)\le s$, then $\hiC'z+t\ind{s'}{|\hiW|\eps}\Un(M^\hiW)$.
\end{lemma}
\begin{proof}
By Lemma~\ref{pke-from-three-xors:hint:lem:origin}(b) the map $\hiC'$ is a linear involution that maps $M^\hiW$ onto itself, and $\hiC't$ has the properties assumed of $t$. Let $N'$ be an upper bound for $\rk$, and put $\rk'g=N'-\rk g$ for $g\in\Gamma$ and $\rk'w=N'+1$ for $w\in V^2$. Then $(\hiC't)_w$ depends only on coins $\rwq_{w'}$ with $\rk'w'<\rk'w$, and Corollary~\ref{pke-from-three-xors:prelim:cor:pad}(a) gives $z+\hiC't\ind{s}{|\hiW|\eps}\Un(M^\hiW)$. Apply $\hiC'$, which has size at most $N(N+1)$ by Lemma~\ref{pke-from-three-xors:prelim:lem:circ}(a),(c).
\end{proof}

\begin{proposition}\label{pke-from-three-xors:rows:prop:shown}
There is an absolute constant $K_1$ such that, under the hypotheses of Theorem~\ref{pke-from-three-xors:rows:thm:rows} with $K_1$ for $K$, the scheme $\rwG_\Tr(D,\emptyset,S)$ is strongly $(s',Z_0^3\eps)$-pseudorandom on every $I$ with $|I|\le2^k$, for all $D$ and $S$.
\end{proposition}
\begin{proof}
Let $\Gamma=\rwIt\times\hiJ$ be the set of gates, so that $\rwUni=V^2\sqcup\Gamma$ is the set of wires, and let $M=\Bl(D)^I$. Assign to the item $\iota$ the window $\rwcom(\iota)=D\cup\Omega^-(\iota)$. Then the window of a wire $w$ in the sense of Definition~\ref{pke-from-three-xors:hint:def:gates} is $\rwcom(w)=D\cup\Omega^-(\rwit w)$, and by distributivity, for $y=(w,\eta)\in\rwKey$ and $\vartheta\in\rwE$,
\begin{equation}\label{pke-from-three-xors:rows:eq:dist}
\rwcom(w)\cap(D\cup\Omega^-(y))=\rwcom(y),\qquad\rwcom(w)\cap(D\cup\Pi(\vartheta))=\rwmsk(\vartheta,\rwit w).
\end{equation}

\emph{Pads and common factors.} For each wire $w$ take an $(s,\eps)$-pad for $(\{*\},I,D,S(w,\cdot))$. For $y=(w,\eta)$ its tables are $P_y(\rwk)$, blind to $D\cup\Omega^-(y)$, and $Q_{y,r}(\rwk)$, blind to $D\cup\Omega^+(y)=\rwown(y)$, $r\in I$. A \emph{pad coin for $w$} is a pair $\rwq=(\rwk,\zeta)$ of a key of this pad and $\zeta\in\Mk(D)^I$. Put
\[z_w(\rwq)=\Bigl(\zeta_r+\sum_\eta P_{(w,\eta)}(\rwk)\,Q_{(w,\eta),r}(\rwk)\Bigr)_{r\in I}\in M;\]
then $z_w(\rwq)\ind{s}{\eps}\Un(M)$ for uniform $\rwq$. The family $(G_y)_{y\in\rwKey}$ is the following: $G_\iota=P_\iota(\rwk^{\hib v})$ for items $\iota=(\hib v,\eta)$, with independent uniform keys $\rwk^{\hib v}$, $\hib v\in V^2$, and $G_y$ is uniform in $\Bl(\rwcom(y))$ for $y\in\Gamma\times\rwY$.

\emph{Reduction to Proposition~\ref{pke-from-three-xors:hint:prop:columns}.} Let $\mathsf Y$ be the random variable with values in $M$ and entries $\mathsf Y_r=\sum_\rwm\mu_{r,\rwm}+\sum_{y\in\rwKey}R_{r,y}G_y$, with masks and own factors as in \eqref{pke-from-three-xors:rows:eq:row} for empty $E_r$. The claim is the conclusion of Proposition~\ref{pke-from-three-xors:hint:prop:columns} for $\mathsf Y$, with $T_w=(R_{r,w})_r$ and $\gamma_w=G_w$. We apply it with $s_1=s-Z_0^7$ and $\delta=|\rwUni|\eps$. The gate system implements the windows $\rwcom(\iota)$ by hypothesis, all windows of wires contain $D$, and $|I|\le2^k\le Z_0$. Let $K_1=\max(C,7)+1$, where $C$ is the constant of that proposition; then $s'+Z_0^C\le s_1$. The advantage is at most $4\eps+2|\rwUni|\eps\le(2Z_0+2)\eps\le Z_0^3\eps$. It remains to find forms $\Theta$ that satisfy \eqref{pke-from-three-xors:hint:eq:embed}.

\emph{Forms.} The coins $\theta$ are independent and uniform: pad coins $\rwq^{\hib v,b}=(\rwk^{\hib v,b},\zeta^{\hib v,b})$ for $\hib v\in V^2$, one for each $b\in\F^2$; pad coins $\rwq^g=(\rwk^g,\zeta^g)$ for $g\in\Gamma$; and tables $\mu^0_{r,\rwm}$ blind to $\rwmsk(\rwm)$, $R^0_{r,y}$ blind to $\rwown(y)$ for $y\in\rwKey$, and $G^0_y$ blind to $\rwcom(y)$ for $y\in\Gamma\times\rwY$. Given any program $\hip=(\hil_g,\hir_g,\hio_\iota)$ and any tables $E=(E_{\iota,b})$ (the sets $E_r$ do not occur in the rest of the proof), put $\tilde E_{\iota,b}=P_\iota(\rwk^{\hib v,b})+E_{\iota,b}$ for $\iota=(\hib v,\eta)$, write $P_y,Q_{y,r}$ for the tables at $\rwk^g$ if $y=(g,\eta)$, and define forms over $\rwUni$ by
\begin{align*}
\Theta_r={}&\sum_\rwm\mu^0_{r,\rwm}\,[1]+\sum_{\hib v,b}z_{\hib v}(\rwq^{\hib v,b})_r\,\chi_{\hib v,b}+\sum_{g}z_g(\rwq^g)_r\,[g]+\sum_{\iota=(\hib v,\eta)}R^0_{r,\iota}\Bigl(\sum_b\tilde E_{\iota,b}\,\chi_{\hib v,b}+\hio_\iota\Bigr)\\
&+\sum_{y=(g,\eta)}\Bigl(G^0_yR^0_{r,y}\,[1]+R^0_{r,y}P_y\,\hil_g+G^0_y\,Q_{y,r}\,\hir_g\Bigr).
\end{align*}
The definition does not involve hidden bits, and for fixed $\theta$ the tuple $\Theta=(\Theta_r)_r$ is affine in $(\hip,E)$.

Now fix $c\in\F^V$ and a well-formed program $\hip$, and let $E=E^{\hip,c}$. Objects with an index $(\hib v,b)$, or $(\iota,b)$ with $\iota=(\hib v,\eta)$, are called active, inactive or opposite if the pair $(\hib v,b)$ is. So the active $E_{\iota,b}$ is $\hiout_\iota=\ev\hio_\iota$, a table blind to $\rwcom(\iota)$, and the inactive $E_{\iota,b}$ are uniform in $\Bl(\rwcom(\iota))$. We have to show
\begin{equation}\label{pke-from-three-xors:rows:eq:emb}
\bigl((\Theta_w)_{w\in\rwUni},\ \ev\Theta\bigr)\ \ind{s_1}{\delta}\ \bigl(\Un(M^\rwUni),\ \mathsf Y\bigr),
\end{equation}
where the column $\Theta_w$ is the vector of the coefficients of the $\Theta_r$ at $w$.

\emph{The value.} For a gate $g$ let $\bar\hil_g=\ev\hil_g$, a table blind to $\rwcom(g)$, and $\bar\hir_g=\ev\hir_g$, a constant (Lemma~\ref{pke-from-three-xors:hint:lem:gates}); the value of $g$ is $\bar\hil_g\bar\hir_g$. For $\hib v\in V^2$ let $\bar\hil_{\hib v}=\bar\hir_{\hib v}=1$, let $\rwq^{\hib v}=(\rwk^{\hib v},\zeta^{\hib v})$ be the active coin $\rwq^{\hib v,c_{\hib v}}$, and write $P_\iota,Q_{\iota,r}$ for the tables at $\rwk^{\hib v}$ if $\iota=(\hib v,\eta)$. Since $\ev\chi_{\hib v,b}=[b=c_{\hib v}]$ (Lemma~\ref{pke-from-three-xors:hint:lem:origin}(a)), the parenthesized sum for $\iota$ has the value $\tilde E_{\iota,c_{\hib v}}+\hiout_\iota=P_\iota$. For $y=(w,\eta)\in\rwKey$ put
\[R_{r,y}=R^0_{r,y}+\bar\hir_wQ_{y,r},\qquad G_y=P_y\quad(w\in V^2),\qquad G_y=G^0_y+\bar\hil_wP_y\quad(w\in\Gamma).\]
Expanding the products $R_{r,y}G_y$ shows that
\[\ev\Theta_r=\sum_\rwm\mu^0_{r,\rwm}+\sum_{w\in\rwUni}\bar\hil_w\bar\hir_w\,\zeta^w_r+\sum_{y\in\rwKey}R_{r,y}G_y.\]
Here $\bar\hir_wQ_{y,r}$ is blind to $\rwown(y)$. By \eqref{pke-from-three-xors:rows:eq:dist}, $\bar\hil_gP_y$ is blind to $\rwcom(y)$, and $\bar\hil_w\bar\hir_w\zeta^w_r$ is a sum of tables, each blind to one of the sets $\rwmsk(\vartheta,\rwit w)$. So the middle sum equals $\sum_\rwm\mu^1_{r,\rwm}$ for tables $\mu^1_{r,\rwm}$ blind to $\rwmsk(\rwm)$ that we choose as functions of the pad coins; put $\mu=\mu^0+\mu^1$. Also $P_\iota(\rwk^{\hib v,b})$ is blind to $\rwcom(\iota)$ for every $b$. Hence for fixed pad coins the map
\[\bigl(\mu^0,\ R^0,\ G^0,\ \text{inactive }E_{\iota,b}\bigr)\ \longmapsto\ \Xi=\bigl(\mu,\ R,\ (G_y)_{y\in\Gamma\times\rwY},\ \text{inactive }\tilde E_{\iota,b}\bigr)\]
is a translation of the product of the spaces from which these tables are sampled. Denote this product by $\mathcal U$ and the entire pad tape by $B$. For every tape $b_0$ and every $\xi\in\mathcal U$ there is exactly one preimage of $\xi$ at $b_0$. Thus
\[
  \Pr[\Xi=\xi\mid B=b_0]=|\mathcal U|^{-1},
  \qquad \Pr[B=b_0\mid\Xi=\xi]=\Pr[B=b_0].
\]
We may sample $\Xi$ and the pad coins independently. In these coordinates $\ev\Theta$ is a function of $\Xi$ and the active keys $\rwk^{\hib v}$, with the distribution of $\mathsf Y$.

\emph{The columns.} Fix $\Xi$ and all $\rwq^{\hib v,b}$ that are not opposite. This fixes the translated inactive entries $\tilde E_{\iota,b}$. The original inactive entries remain functions of the pad coins through
$E_{\iota,b}=\tilde E_{\iota,b}+P_\iota(\rwk^{\hib v,b})$.
Fixing them as well could constrain the opposite keys. Since every active pair is non-opposite, $\ev\Theta$ is now constant, while the opposite and gate coins still have their independent uniform laws. The remaining coins are the opposite coins $\rwq'_{\hib v}=\rwq^{\hib v,\bar c_{\hib v}}$ and the $\rwq'_g=\rwq^g$. By Lemma~\ref{pke-from-three-xors:hint:lem:origin}(a),(c) the columns of the summands $z_{\hib v}(\rwq'_{\hib v})\chi_{\hib v,\bar c_{\hib v}}$ and of the summands $z_g(\rwq'_g)[g]$ add up to $\hiC'(z_w(\rwq'_w))_w$, with $\hiC'$ as in Lemma~\ref{pke-from-three-xors:rows:lem:columns}. Let $t_w$ be the column at $w$ of the sum of all other summands of $\Theta$. We consider these summands in turn.
\begin{itemize}
\item The multiples of $[1]$ do not contribute to the columns.
\item The summands $z_{\hib v}(\rwq^{\hib v,b})\chi_{\hib v,b}$ with $b$ not opposite are fixed.
\item The summands of an item $\iota$ are fixed: $R^0_{r,\iota}=R_{r,\iota}+Q_{\iota,r}$ and the active $\tilde E_{\iota,b}=P_\iota+\hiout_\iota$ are determined by $\Xi$ and the active key, and the inactive $\tilde E_{\iota,b}$, among them the opposite one, are part of $\Xi$.
\item In the summands of $y=(g,\eta)$ the tables $P_y$, $Q_{y,r}$, $R^0_{r,y}=R_{r,y}+\bar\hir_gQ_{y,r}$ and $G^0_y=G_y+\bar\hil_gP_y$ depend on $\rwq'_g$ only. As $\hip$ is well formed, the forms $\hil_g$ and $\hir_g$ vanish at every gate of rank at least $\rk g$.
\end{itemize}
So $t_w$ depends only on the $\rwq'_g$, and for a gate $w$ only on those with $\rk g>\rk w$. All tables that occur are blind to $D$: the tables of the pads, $R^0$, $G^0$, $\tilde E$ and the coefficients of $\hil_g,\hir_g,\hio_\iota$ are blind to windows that contain $D$, and the coefficients of $\chi_{\hib v,b}$ are constants. Hence $t_w\in M$.

The columns form a string of length at most $N=Z_0^3$, and $N(N+1)\le Z_0^7$. Lemma~\ref{pke-from-three-xors:rows:lem:columns} gives $(\Theta_w)_w\ind{s_1}{\delta}\Un(M^\rwUni)$ for each value of the fixed coins. Append the constant $\ev\Theta$ on both sides and average over the fixed coins; this is \eqref{pke-from-three-xors:rows:eq:emb}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:rows:thm:rows}]
Let $K=\max(K_1,4)+1$, so that $Z_0^4+Z_0^{K_1}\le Z_0^K$, and let $|I|\le2^k$. By Proposition~\ref{pke-from-three-xors:rows:prop:shown} the scheme $\rwG_\Tr(D\cup\Sigma,\emptyset,S)$ is strongly $(s'+Z_0^4,Z_0^3\eps)$-pseudorandom on $I$. By Lemma~\ref{pke-from-three-xors:rows:lem:glue} the scheme $\rwG_\Tr(D,\Sigma,S)$ is $(s',Z_0^4\eps)$-pseudorandom on $I$. Apply Lemma~\ref{pke-from-three-xors:rows:lem:further}.
\end{proof}

\subsection{One step of the sharing}\label{pke-from-three-xors:rows:sec:step}

This section opened with a cancellation, which we now carry out with its windows included.

Fix index sets $\rwKey,\rwUni,\rwMk$, $\rwN=\rwKey\sqcup\rwUni$, and a mask system $\Tr=(\rwY,\rwE,\Omega,\Pi)$. No relation between them is assumed in this subsection. We first replace the uniform common factors of a row scheme by pads, so that every product in a row splits into products whose windows can be cut by sets of our choice. Let $\rwPrd=\rwKey\sqcup(\rwUni\times\rwY)$, and let $\rwfac\colon\rwPrd\to\rwN$ be the identity on $\rwKey$ and $(w,\eta)\mapsto w$. A row scheme $\rwG$ and sets $S'(\upsilon)\subseteq X$, $\upsilon\in\rwUni\times\rwY$, called \emph{cuts}, determine the sets
\begin{align*}
\rwfst(\upsilon)&=X,&\rwsnd(\upsilon)&=\rwcom(\upsilon)&&(\upsilon\in\rwKey),\\
\rwfst(\upsilon)&=\rwcom(w)\cup(\Omega(\eta)\setminus S'(\upsilon)),&\rwsnd(\upsilon)&=\rwcom(w)\cup(\Omega(\eta)\cap S'(\upsilon))&&(\upsilon=(w,\eta)\in\rwUni\times\rwY).
\end{align*}
Both of them contain $\rwcom(\rwfac\upsilon)$. For a given set of keys $\rwk$ and given tables $P_\upsilon(\rwk),Q_\upsilon(\rwk)$, $\upsilon\in\rwPrd$, a \emph{seed} is a tuple $\varsigma=(\rwk,(\zeta_w)_{w\in\rwUni})$ of a key and masks $\zeta_w\in\Mk(\rwcom(w))$. The tables defined by the seed are
\[G_y=Q_y(\rwk)\quad(y\in\rwKey),\qquad G_w=\zeta_w+\sum_\eta P_{w,\eta}(\rwk)Q_{w,\eta}(\rwk)\quad(w\in\rwUni).\]

\begin{lemma}[Common factors from a seed]\label{pke-from-three-xors:rows:lem:keyed}
Let $\rwG$ be secure for $(k;s,\eps')$, let $\Tr$ have $(s,\eps)$-pads, let cuts $S'$ be given, and let $|I|\le2^k$. Let each set $E_r$, $r\in I$, contain $D$ and be contained in all $\rwcom(y)$, $y\in\rwN$. There are a finite nonempty set of keys and tables $P_\upsilon(\rwk)$ blind to $\rwfst(\upsilon)$ and $Q_\upsilon(\rwk)$ blind to $\rwsnd(\upsilon)$, $\upsilon\in\rwPrd$, with $P_\upsilon=1$ for $\upsilon\in\rwKey$, such that the following holds for the tables $G_y$ that a seed defines by the formulas above. Each $G_y$, $y\in\rwN$, is blind to $\rwcom(y)$, and for a uniform seed the family of the rows of $\rwG$ for $(I,E,G)$ is $\ind{s}{\eps'+|\rwUni|\eps}\Un(\prod_r\Bl(E_r))$. The same holds if each $\zeta_w$ is sampled as a sum of independent uniform tables $\zeta_{w,\vartheta}\in\Bl(\rwcom(w)\cup\Pi(\vartheta))$, $\vartheta\in\rwE$.
\end{lemma}
\begin{proof}
Take the family $(G_y)_{y\in\rwKey}$ of Definition~\ref{pke-from-three-xors:rows:def:rows} for $(I,E)$ and a single pad for $(\rwcom(w),S'(w,\cdot))$ for each $w\in\rwUni$. A key consists of the coins of the family and of one key for each pad. The tables $G_w$, $w\in\rwUni$, are independent of each other and of the other tables in \eqref{pke-from-three-xors:rows:eq:row}, and $G_w\ind{s}{\eps}\Un(\Bl(\rwcom(w)))$. Fix these other tables. The family of the rows is $1$-local in each $G_w$ when the others are fixed: the row $r$ is a constant plus $R_{r,w}G_w$. Lemma~\ref{pke-from-three-xors:prelim:lem:replace}(a) replaces the $G_w$ by uniform tables with a loss of $|\rwUni|\eps$ in the advantage. Now use that $\rwG$ is secure and that $D\cup E_r=E_r$. The last claim, which is used in Section~\ref{pke-from-three-xors:sec:forest}, follows from Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(b).
\end{proof}

Let the keys and the tables $P_\upsilon,Q_\upsilon$ be as in Lemma~\ref{pke-from-three-xors:rows:lem:keyed}. For a seed $\varsigma$ and tables $F=(F_y)_{y\in\rwN}$, we collect the pairs $(F_{\rwfac\upsilon}P_\upsilon,\,Q_\upsilon)$, $\upsilon\in\rwPrd$, into a family $\rwPr(\varsigma,F)$. With $\varsigma$ fixed, this family is a projection of $F$. If each $F_y$ is blind to $\rwown(y)$, the two tables of the pair with index $\upsilon$ are blind to $\rwown(\rwfac\upsilon)\cap\rwfst(\upsilon)$ and to $\rwsnd(\upsilon)$, respectively. We expand the $G_w$ to write
\begin{equation}\label{pke-from-three-xors:rows:eq:pr}
\sum_{y\in\rwN}F_yG_y=\sum_{\upsilon\in\rwPrd}(F_{\rwfac\upsilon}P_\upsilon)\,Q_\upsilon+\sum_{w\in\rwUni}F_w\zeta_w .
\end{equation}

We will post each left component under two tables $F_*$. Each of these needs two row schemes, one with the common factors $G^+$ and one with $G^-$, and both schemes must use the same tables $R_{y,y'}$ as own factors. Three nesting conditions make it possible to arrange this and to have the rows hide the two factors.

For a sign $e\in\{+,-\}$, the other sign is $\bar e$. Let $\rwP$ be a family of products. A \emph{branch} is a pair $h=(i,t)\in A\times\F$, of origin $\rworg h=\rworg i$. Let row schemes $\rwG^e_h$ on $\rwKey,\rwUni,\rwMk$ and cuts $S'^e_h$ be given for all $h,e$. We attach the indices $e$ and $h$ to their bases and windows, omitting $h$ when the branch is fixed. We assume for all $h=(i,t)$:
\begin{description}
\item[(Left-nested)] $D^+\subseteq\alpha(i)$, and $\alpha(i)\subseteq\rwcom^+(y)$ for all $y\in\rwN$;
\item[(Cross-nested)] $D^e\subseteq\rwown^{\bar e}(y)\subseteq\rwcom^e(y')$ for both signs $e$ and all $y,y'\in\rwN$;
\item[(Right-nested)] $\rwown^+(y)\subseteq\beta(j)$ for all $y\in\rwN$ and $j\in B_{\rworg i}$.
\end{description}

\begin{construction}[Step]\label{pke-from-three-xors:rows:con:step}
Let $\rwSh_0$ be the set of the triples $z=(h,e,\upsilon)$ of a branch $h=(i,t)$, a sign and $\upsilon\in\rwPrd$, with $\rworg z=\rworg h$, with the side $t$ if $e={+}$ and $t+1$ if $e={-}$, and with
\[W_0(z)=\rwown^e_h(\rwfac\upsilon)\cap\rwfst^e_h(\upsilon),\qquad W_1(z)=\rwsnd^e_h(\upsilon).\]
The family $\rwP'$ has the origins $O\sqcup\rwSh_0$, the left components $((A\times\F)\sqcup\rwSh_0)\times\rwMk$ and the right components $B\sqcup\rwSh_0$. The components $(h,\rwm)$ and $j\in B$ have the origins $\rworg h$ and $\rworg j$ in $O$, the components $(z,\rwm)$ and $z$ have the origin $z$, and for $h=(i,t)$, $z=(h,e,\upsilon)$
\begin{align*}
\alpha'(h,\rwm)&=\rwmsk^+_h(\rwm)\cup\alpha(i),&\beta'(j)&=\beta(j),\\
\alpha'(z,\rwm)&=\bigl(\rwmsk^{\bar e}_h(\rwm)\cup\rwown^e_h(\rwfac\upsilon)\bigr)\cap\rwfst^e_h(\upsilon),&\beta'(z)&=W_1(z).
\end{align*}
The \emph{step layer} from $\rwP$ to $\rwP'$ has the shares $\rwSh_0$, the map $\rwpar$ is the identity on $O$ and $\rworg$ on $\rwSh_0$, and $\rwRest_0(o)$ is the sum of the spaces $\Bl\bigl(\rwown^e_h(w)\cap(\rwcom^e_h(w)\cup\Pi(\vartheta))\bigr)$ over the branches $h$ of origin $o$, both signs $e$, $w\in\rwUni$ and $\vartheta\in\rwE$.
\end{construction}

\begin{theorem}[Step]\label{pke-from-three-xors:rows:thm:step}
Assume \textup{(Left-nested)}, \textup{(Cross-nested)} and \textup{(Right-nested)}. Let all $\rwG^e_h$ be secure for $(k;s,\eps')$ with $|\rwN|+1\le2^k$, let $\Tr$ have $(s,\eps)$-pads, and let the sharing $\rwS'$ of $\rwP'$ be secure at $(s,\delta)$. Then for every map $\rwcl\colon O\to C$ the composite of the step layer and $\rwS'$ has a realization at $(s,\ \delta+2|A|(\eps'+|\rwUni|\eps))$ that reads the right components only.
\end{theorem}

Assume the hypotheses of the theorem, let $\eps_1=\eps'+|\rwUni|\eps$, and fix a branch $h=(i,t)$. Apply Lemma~\ref{pke-from-three-xors:rows:lem:keyed} to $\rwG^+$ with $I=\{*\}\sqcup\rwN$, $E_*=\alpha(i)$, $E_{y'}=\rwown^-(y')$, and to $\rwG^-$ with $I=\rwN$, $E_y=\rwown^+(y)$. Its hypotheses on these sets are consequences of (Left-nested) and (Cross-nested). The \emph{coins of the branch} are seeds $\varsigma^+,\varsigma^-$, which define $G^e,P^e,Q^e,\zeta^e$, and uniform tables
\begin{align*}
\mu_\rwm&\text{ blind to }\rwmsk^+(\rwm)\cup\alpha(i),&R_y&\text{ blind to }\rwown^+(y)\cup\alpha(i),\\
\mu^e_{y,\rwm}&\text{ blind to }\rwmsk^{\bar e}(\rwm)\cup\rwown^e(y),&R_{y,y'}&\text{ blind to }\rwown^+(y)\cup\rwown^-(y'),
\end{align*}
for $\rwm\in\rwMk$, $y,y'\in\rwN$ and both signs $e$. For a table $b$ put
\begin{gather*}
F_*=\sum_\rwm\mu_\rwm+\sum_yR_yG^+_y,\qquad \bar F^+_y=\sum_{y'}R_{y,y'}G^-_{y'}+R_yb,\qquad \bar F^-_{y'}=\sum_yR_{y,y'}G^+_y,\\
F^e_y=\sum_\rwm\mu^e_{y,\rwm}+\bar F^e_y .
\end{gather*}

\begin{lemma}\label{pke-from-three-xors:rows:lem:branch}
Let $b$ be blind to $\rwown^+(y)$ for all $y\in\rwN$.
\begin{enumerate}[label=(\alph*)]
\item $F_*$ is blind to $\alpha(i)$, and $\bar F^e_y$, $F^e_y$ are blind to $\rwown^e(y)$.
\item With sums over both signs $e$, $\upsilon\in\rwPrd$, $w\in\rwUni$ and $\rwm\in\rwMk$,
\[F_*b=\sum_{e,\upsilon}(F^e_{\rwfac\upsilon}P^e_\upsilon)\,Q^e_\upsilon+\sum_{e,w}\bar F^e_w\zeta^e_w+\Bigl(\sum_\rwm\mu_\rwm\Bigr)b+\sum_{e,\upsilon}\Bigl(\sum_\rwm\mu^e_{\rwfac\upsilon,\rwm}P^e_\upsilon\Bigr)Q^e_\upsilon .\]
\item Let $T^e_y\in\Bl(\rwown^e(y))$ and $\tau\in\Bl(\alpha(i))$ be uniform and independent of each other and of the coins. Then
\[\rwPr(\varsigma^+,F^+)\ind{s}{\eps_1}\rwPr(\varsigma^+,T^+),\qquad\bigl(F_*,\rwPr(\varsigma^-,F^-)\bigr)\ind{s}{\eps_1}\bigl(\tau,\rwPr(\varsigma^-,T^-)\bigr).\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The tables $G^+_y$ are blind to $\alpha(i)$ by (Left-nested), and the tables $G^{\bar e}_{y'}$ are blind to $\rwown^e(y)$ by (Cross-nested). All other tables in $F_*$ are blind to $\alpha(i)$, and all other tables in $\bar F^e_y,F^e_y$ are blind to $\rwown^e(y)$.

(b) In $\sum_{e,y}\bar F^e_yG^e_y$ the double sum $\sum_{y,y'}R_{y,y'}G^+_yG^-_{y'}$ occurs twice and cancels, which leaves $(\sum_yR_yG^+_y)b$. So $F_*b=(\sum_\rwm\mu_\rwm)b+\sum_{e,y}\bar F^e_yG^e_y$. Apply \eqref{pke-from-three-xors:rows:eq:pr} to $F=\bar F^e$ and substitute $\bar F^e_y=F^e_y+\sum_\rwm\mu^e_{y,\rwm}$ in the sum over $\upsilon$.

(c) For the first relation fix $\varsigma^+$ and the $R_y$. The tables $F^+_y+R_yb$, $y\in\rwN$, are the rows of $\rwG^-$ for $(\rwN,(\rwown^+(y))_y,G^-)$: the row $y$ has the masks $\mu^+_{y,\rwm}$ and the own factors $R_{y,y'}$. By Lemma~\ref{pke-from-three-xors:rows:lem:keyed} they are $\ind{s}{\eps_1}T^+$. The left side is a $1$-local function of these rows, and $T^+_y$ absorbs the fixed table $R_yb$, which is blind to $\rwown^+(y)$.

For the second relation fix $\varsigma^-$. The tables $F_*$ and $F^-_{y'}$, $y'\in\rwN$, are the rows of $\rwG^+$ for $I=\{*\}\sqcup\rwN$: the row $*$ has the masks $\mu_\rwm$ and the own factors $R_y$, the row $y'$ has the masks $\mu^-_{y',\rwm}$ and the own factors $R_{y,y'}$. By Lemma~\ref{pke-from-three-xors:rows:lem:keyed} they are $\ind{s}{\eps_1}(\tau,T^-)$, and the left side is a projection of these rows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:rows:thm:step}]
We give a realization of the step layer at $(s,2|A|\eps_1)$ whose shares depend on the data through the right components only, and apply Proposition~\ref{pke-from-three-xors:rows:prop:layer}; the shares of $\rwS'$ do not depend on the data.

\emph{The realization.} The coins are the independent coins of all branches; they depend neither on the data nor on a choice of sides. In the branch $h$ take $b=b_{\rworg h}$, and write $F_*^h$ for its table $F_*$. Put $\hat a_i=a_i+F_*^{(i,0)}+F_*^{(i,1)}$. Let $(u_z,v_z)$, $z=(h,e,\upsilon)$, be the pair with index $\upsilon$ of $\rwPr(\varsigma^e,F^e)$ in the branch $h$. Let $\varrho^0_o$ be the sum of the tables $\bar F^e_w\zeta^e_w$ over the branches of origin $o$ and all $e,w$. The data $d'$ are, with the tables of the branch $h$,
\[a'_{h,\rwm}=\mu_\rwm,\qquad a'_{z,\rwm}=\mu^e_{\rwfac\upsilon,\rwm}P^e_\upsilon,\qquad b'_j=b_j,\qquad b'_z=Q^e_\upsilon .\]
Let $d$ be valid. By (Right-nested) the table $b_{\rworg h}$ is blind to all $\rwown^+_h(y)$, so Lemma~\ref{pke-from-three-xors:rows:lem:branch} applies to every branch.

\emph{(Layer-windows).} This follows from Lemma~\ref{pke-from-three-xors:rows:lem:branch}(a), from the windows of the coins and of $P^e_\upsilon,Q^e_\upsilon$, and from the fact that $\bar F^e_w$ is blind to $\rwown^e(w)$ and $\zeta^e_w$ is a sum of tables, each blind to one of the sets $\rwcom^e(w)\cup\Pi(\vartheta)$.

\emph{(Layer-correct).} The factors of $\rwP'$ at $o\in O$ are the sum of the $\mu_\rwm$ over all $\rwm$ and all branches of origin $o$, and $b_o$. At $z=(h,e,\upsilon)$ they are $\sum_\rwm\mu^e_{\rwfac\upsilon,\rwm}P^e_\upsilon$ and $Q^e_\upsilon$. So summing the identity of Lemma~\ref{pke-from-three-xors:rows:lem:branch}(b) over the branches of origin $o$ gives
\[\Bigl(\sum_{\rworg h=o}F_*^h\Bigr)b_o=\sum_{\rworg z=o}u_zv_z+\varrho^0_o+\sum_{\rwpar o'=o}a'_{o'}b'_{o'},\]
and $\sum_{\rworg h=o}F_*^h=a_o+\sum_{i\in A_o}\hat a_i$.

\emph{(Layer-private).} Let $\rwt\colon O\to\F$, $i\in A$, $t=\rwt(\rworg i)$, $h=(i,t)$ and $h'=(i,t+1)$. Among the shares of these two branches, those on the side $t$ are the $(h,+,\upsilon)$ and the $(h',-,\upsilon)$. Let $\mathsf y_i=(\mathsf y^+_i,\mathsf y^-_i)$ consist of $\rwPr(\varsigma^+,F^+)$ of the branch $h$ and $\rwPr(\varsigma^-,F^-)$ of the branch $h'$, and let $\tilde{\mathsf y}_i=(\tilde{\mathsf y}^+_i,\tilde{\mathsf y}^-_i)$ be the same with $T^+,T^-$ in place of $F^+,F^-$.

Fix the coins of $h$. Then $(\hat a_i,\mathsf y_i)$ is a $1$-local function of $(F_*^{h'},\mathsf y^-_i)$, so by the second relation in Lemma~\ref{pke-from-three-xors:rows:lem:branch}(c) it is $\ind{s}{\eps_1}(a_i+F_*^h+\tau,\mathsf y^+_i,\tilde{\mathsf y}^-_i)$, and $\tau$ absorbs the fixed table $a_i+F^h_*$, which is blind to $\alpha(i)$. Now fix $\tau$ and $\tilde{\mathsf y}^-_i$ instead and apply the first relation to $h$. This shows
\[(\hat a_i,\mathsf y_i)\ind{s}{2\eps_1}(\tau,\tilde{\mathsf y}_i)\]
with $\tau$ independent of $\tilde{\mathsf y}_i$. The distribution of $\tilde{\mathsf y}_i$ does not depend on $d$, and the two tables of each of its pairs are blind to the respective windows $W_0(z),W_1(z)$.

The pairs $(\hat a_i,\mathsf y_i)$, $i\in A$, are independent, so Lemma~\ref{pke-from-three-xors:rows:lem:class}(c) applies with $\eps_i=2\eps_1$. The projection that puts the pairs of tables at their indices in $\rwSh_0$ and $(0,0)$ at the other indices maps the two sides of the resulting relation to the real view and the ideal view for the family that consists of the pairs of the $\tilde{\mathsf y}_i$ and of $(0,0)$ at the other indices.
\end{proof}

\subsection{The sharing along the filtration}\label{pke-from-three-xors:rows:sec:fall}

The products with a mask are left over after a step, but they are closer to being thin. We can see why from the windows of the masks, when the rows come from a truncated tree.

Let a set system with a filtration be given (Definitions~\ref{pke-from-three-xors:pads:def:system} and~\ref{pke-from-three-xors:pads:def:levels}). We reserve $B$ for a set of right components and use $\bar b$ for the length of the filtration. At the ends of the filtration we have $\low(0)=\emptyset$, $\low(\bar b)=X$ and $\dep(\bar b)=0$. Symbols for tables are not needed again, and from here on $b,d,r,c,H,M$ are numbers and $N,R,\Sigma,S,U,W,Y$ are sets of coordinates.

Let $J,V,\hiJ$ be finite sets and $d\le d_2$. For the mask system $\Tr_d(J)$ and its index sets from Definition~\ref{pke-from-three-xors:rows:def:G} we extend the notation $\set\nu$ by the rules $\set\eta=\set\nu=\Omega(\eta)$ for $\eta=(\nu,\cdot)\in\rwY$, $\set\iota=\set\eta$ for an item $\iota=(\hib v,\eta)$, and $\set*=X$. We also define
\[\rwnd(w,\eta)=\set{\rwit w}\cap\set\eta,\qquad\rwnd(w)=\set{\rwit w},\qquad\rwnd(\vartheta,\iota)=\set\vartheta\cap\set\iota\]
for $(w,\eta)\in\rwKey$, $w\in\rwUni$, $(\vartheta,\iota)\in\rwMk$. Each of these sets is an intersection of the sets of at most two nodes (at most one for $w\in\rwUni$ and for items, and none for $w\in V^2$, where the intersection is $X$).

\begin{lemma}[Windows of the scheme of a tree]\label{pke-from-three-xors:rows:lem:windows}
Let $\rwG=\rwG_{\Tr_d(J)}(D,\Sigma,S)$, put $S(*)=\emptyset$, let $\Sigma$ be disjoint from all $S(y)$, and let $R\subseteq X$ contain $\Sigma$ and all $S(y)$.
\begin{enumerate}[label=(\alph*)]
\item $\rwown(y)=D\cup(\set\eta\cap S(y))$ for $y=(w,\eta)\in\rwKey$, and $D\subseteq\rwown(y)\subseteq D\cup R$ for all $y\in\rwN$.
\item $\rwcom(y)=D\cup\bigl(\rwnd(y)\setminus(\Sigma\cup S(\rwit w)\cup S(y))\bigr)$ for $y=(w,\eta)\in\rwKey$, $\rwcom(w)=D\cup\bigl(\rwnd(w)\setminus(\Sigma\cup S(\rwit w))\bigr)$ for $w\in\rwUni$, and $D\cup(\rwnd(y)\setminus R)\subseteq\rwcom(y)$ for all $y\in\rwN$.
\end{enumerate}
Let moreover $d=\dep(b+1)$ for some $b<\bar b$ and $R\subseteq\rwlo=\low(b+1)$.
\begin{enumerate}[label=(\alph*),resume]
\item $\rwown(y)=D\cup S(y)$ for $y\in\rwKey$, and $D\cup(\rwlo\setminus R)\subseteq\rwcom(y)$ for all $y\in\rwN$.
\item $\rwnd(\rwm)\setminus\rwlo\subseteq\rwmsk(\rwm)$ and $\rwnd(\rwm)\cap\rwlo\subseteq\low(b)$ for all $\rwm\in\rwMk$; hence $\rwnd(\rwm)\subseteq\rwmsk(\rwm)\cup\low(b)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) and (b) restate Definition~\ref{pke-from-three-xors:rows:def:G}.

(c) The nodes in $\rwY$ have depth below $\dep(b+1)$, so $\rwlo\subseteq\set\eta$ for all $\eta\in\rwY$ by Lemma~\ref{pke-from-three-xors:pads:lem:levels}. Hence $S(y)\subseteq\set\eta$ and $\rwlo\subseteq\rwnd(y)$; use (a) and (b).

(d) Let $\rwm=(\vartheta,\iota)$. The node $\vartheta$ has depth $\dep(b+1)$, so $\set\vartheta\subseteq\pi(\vartheta)\cup\rwlo$ by Lemma~\ref{pke-from-three-xors:pads:lem:levels} and $\set\vartheta\cap\rwlo\subseteq\low(b)$ by (Start). A coordinate of $\rwnd(\rwm)\setminus\rwlo$ lies in $\pi(\vartheta)\cap\set\iota$ and outside $R\supseteq\Sigma\cup S(\iota)$, hence in $\rwmsk(\rwm)$.
\end{proof}

A \emph{support} of the scheme is a set $R$ as in the lemma. Apart from the base, the own windows lie inside the support, and the common windows contain the rest of $\rwlo$. So we can meet the nesting conditions with two disjoint supports in $\rwlo$, one of them inside the right window and outside the left window. In preparation, we first shrink the left window to the part that lies in $\rwlo$ or in the right window. Part~(d) captures our progress, which is that a mask is blind to a whole intersection of sets of nodes, except possibly inside the next smaller set $\low(b)$.

\begin{definition}[Descent data]\label{pke-from-three-xors:rows:def:data}
\emph{Descent data} consist of
\begin{itemize}[nosep]
\item a set system with a filtration for a signature with $H=|\mathcal H|\ge2$ chunks;
\item finite sets $J,V,\hiJ$;
\item a number $m$ such that the set of nodes and $J,V,\hiJ$ have at most $H^m$ elements;
\item a region $j_0\in\mathcal A$;
\item for each \emph{stage} $b<\bar b$, four region codes $\rwcd(b,0),\dots,\rwcd(b,3)\in\mathcal C$ and a bipartition $\rwcd(b,\rwh)\in\mathcal P$, the \emph{sources of the stage}.
\end{itemize}
The descent data are \emph{distinct below $b$} if the $5b$ sources of the stages below $b$ are pairwise different.

Let $\Tr=\Tr_{d_2}(J)$ be the \emph{whole tree}; from now on $\rwY,\rwE$ are its index sets, and we have $\set\vartheta=\pi(\vartheta)$ for $\vartheta\in\rwE$ by Lemma~\ref{pke-from-three-xors:pads:lem:system}(b). Let $\Tr^{(b)}=\Tr_{\dep(b+1)}(J)$, with index sets $\rwY_b\subseteq\rwY$ and $\rwE_b$, let $\rwIt_b,\rwUni_b,\rwKey_b,\rwMk_b,\rwN_b$ be the sets of Definition~\ref{pke-from-three-xors:rows:def:G} for $\Tr^{(b)},V,\hiJ$, and let $\rwPrd_b=\rwKey_b\sqcup(\rwUni_b\times\rwY)$. This is a disjoint union: a pair in $\rwKey_b=\rwUni_b\times\rwY_b$ occurs once in each of the two parts.

The \emph{type} $\rho(\upsilon)$ of $\upsilon\in\rwPrd_b$ is $0$ on $\rwIt_b$, $1$ on $\rwKey_b\setminus\rwIt_b$ and $2$ on the second part. A family of products \emph{has exponent $r$} if $|A|,|B|\le H^r$. Put
\[\rwgrow(r)=2r+14m+6,\qquad\rwwd(b,r)=2^b(r+14m+8).\]
\end{definition}

Sets with at most $H^{r_1}$ and $H^{r_2}$ elements have a product of size at most $H^{r_1+r_2}$ and a disjoint union of size at most $H^{\max(r_1,r_2)+1}$. Hence
\begin{equation}\label{pke-from-three-xors:rows:eq:count}
\begin{gathered}
|\rwY|\le H^{2m},\quad|\rwIt_b|\le H^{4m},\quad|\rwUni_b|,|\rwMk_b|\le H^{5m+1},\quad|\rwKey_b|\le H^{7m+1},\\
|\rwPrd_b|,|\rwN_b|\le H^{7m+2},\quad|\rwN_b|+1\le H^{7m+3},\\
\rwgrow(r)+2\le\rwwd(b,\rwgrow(r))\le\rwwd(b+1,r)-2.
\end{gathered}
\end{equation}

Stage $b$ uses a reset and then a step to pass from $\low(b+1)$ to $\low(b)$. We start at $\low(\bar b-1)$, which already contains the set of the root. The cross terms are kept thin by giving every product a name and cutting it by the set of that name (Definition~\ref{pke-from-three-xors:pads:def:system}). The region code for the products of the reset is $\rwcd(b,0)$, and for the shares of type $\rho$ it is $\rwcd(b,\rho+1)$. The bipartition $\rwcd(b,\rwh)$ divides each support into the part $\Sigma$ and the part that contains the sets $S(y)$.

\begin{construction}[Stage $b$]\label{pke-from-three-xors:rows:con:stage}
Let $b<\bar b$, $\rwlo=\low(b+1)$, and let $\rwP$ have exponent $r$ with $\rwgrow(r)\le|\mathcal A|$.

\emph{Index sets and names.} Let $\rwPad=A\times\rwY$. Let $\rwCmp$ be the set of the pairs $\xi=(x,j)$ with $x=(i,\eta)\in\rwPad$ and $j\in B_{\rworg i}$. Let $\rwSh_0$ be the set of the triples $z=(h,e,\upsilon)$ with $h=(\xi,t)\in\rwCmp\times\F$, a sign $e$ and $\upsilon\in\rwPrd_b$. The \emph{type} of $z$ is $\rho(\upsilon)$. We say that $h,z$ \emph{lie over} $\xi$, that $\xi,h,z$ lie over $x$, and that $x,\xi,h,z$ lie over $\rworg i\in O$. By \eqref{pke-from-three-xors:rows:eq:count},
\begin{equation}\label{pke-from-three-xors:rows:eq:count2}
|\rwPad|\le H^{r+2m},\qquad|\rwCmp|\le H^{2r+2m},\qquad|\rwSh_0|\le H^{2r+9m+4},\qquad|\rwPad\sqcup\rwSh_0|\le H^{\rwgrow(r)} .
\end{equation}
So there is an injective map $\mathsf{nm}$ from $\rwPad\sqcup\rwSh_0$ to the set of names (Lemma~\ref{pke-from-three-xors:pads:lem:naming}). This is the only free choice in the construction. All statements below hold for every choice; we fix one that depends on the index sets only, for instance the position in a fixed list, written in base $H$. For a sign $\sigma$, $q\in\{0,1,2,3\}$ and $z\in\rwPad\sqcup\rwSh_0$ put
\[\rwnm\sigma qz=S^\sigma_{\rwcd(b,q)}(\mathsf{nm}(z)),\qquad\rwhf\sigma=\set{(\sigma,\rwcd(b,\rwh))}.\]
Changing the sign gives the complement (Lemma~\ref{pke-from-three-xors:pads:lem:system}(a)).

\emph{Reset.} For $x=(i,\eta)$ and $\xi=(x,j)$ put $\rwleg(x,\sigma)=\set\eta\cap\rwnm\sigma0x$ and
\[\rwri(x)=\alpha(i)\cup\rwleg(x,+),\qquad\rwle(\xi)=(\alpha(i)\cup\rwleg(x,-))\cap\beta(j).\]
Let $\rwP_1$ be the family with the origins $\rwPad$, the left components $\xi=(x,j)\in\rwCmp$ of origin $x$ and window $\rwle(\xi)$, and the right components $x\in\rwPad$ of origin $x$ and window $\rwri(x)$. Then $\rwP_1^*$ is the family $\rwP'$ of Construction~\ref{pke-from-three-xors:rows:con:reset} for $\Tr$ and $S(x)=\rwnm-0x$.

\emph{Shrinking.} For $\xi=(x,j)$, $x=(i,\eta)$, put
\begin{gather*}
D(\xi)=\rwle(\xi)\cap\rwri(x)=\alpha(i)\cap\beta(j),\qquad\rwsh(\xi)=D(\xi)\cup(\rwle(\xi)\cap\rwlo),\\
R(\xi,+)=(\rwri(x)\setminus\rwle(\xi))\cap\rwlo,\qquad R(\xi,-)=(\rwle(\xi)\setminus\rwri(x))\cap\rwlo .
\end{gather*}
The two expressions for $D(\xi)$ agree because $\rwleg(x,+)$ and $\rwleg(x,-)$ are disjoint. The sets $D(\xi)$, $R(\xi,+)$, $R(\xi,-)$ are pairwise disjoint. Let $\rwP_2$ be $\rwP_1$ with the smaller left windows $\rwsh(\xi)\subseteq\rwle(\xi)$.

\emph{Step.} For a branch $h=(\xi,t)$ of $\rwP_2$ and a sign $e$ let $\rwG^e_h=\rwG_{\Tr^{(b)}}(D(\xi),\Sigma^e_h,S^e_h)$ with cuts $S'^e_h$ for the whole tree $\Tr$, where
\begin{gather*}
\Sigma^e_h=R(\xi,e)\cap\rwhf+,\qquad S^e_h(y)=R(\xi,e)\cap\rwhf-\cap\rwnm+{\rho(y)+1}{(h,e,y)}\quad(y\in\rwKey_b),\\
S'^e_h(\upsilon)=\rwnm+3{(h,e,\upsilon)}\quad(\upsilon\in\rwUni_b\times\rwY).
\end{gather*}
Let $\rwP_3$, with windows $\alpha_3,\beta_3$, be the family $\rwP'$ of Construction~\ref{pke-from-three-xors:rows:con:step} for $\rwP_2$; the set of shares of that construction is $\rwSh_0$, with windows $W_0(z),W_1(z)$. The origins and the right components of $\rwP_3$ are $\rwPad\sqcup\rwSh_0$, each right component being its own origin, and the left components are the $(h,\rwm)$, whose origin is the $x\in\rwPad$ over which $h$ lies, and the $(z,\rwm)$, of origin $z$, with $\rwm\in\rwMk_b$. By \eqref{pke-from-three-xors:rows:eq:count} and \eqref{pke-from-three-xors:rows:eq:count2}, $\rwP_3$ has exponent $\rwgrow(r)$.

Let $\rwanc(o')\in O$ be the origin over which the origin $o'$ of $\rwP_3$ lies. The classes of $\rwP_3$ are the seven elements of $C_3=\{*\}\sqcup(\{0,1,2\}\times\{+,-\})$, with $\rwcl_3(x)=*$ for $x\in\rwPad$ and $\rwcl_3(h,e,\upsilon)=(\rho(\upsilon),e)$.

\emph{The sharing.} Let $\rwS_3$ be a sharing of $\rwP_3$ and $\rwcl\colon O\to C$. The composite of the step layer, with a single class $\star_b$, and $\rwS_3$ is a sharing of $\rwP_2$. Regard it as a sharing of $\rwP_1$ and then of $\rwP_1^*$ (Lemma~\ref{pke-from-three-xors:rows:lem:basic}(d),(c)). Its composite with the reset layer for the classes $\rwcl$ is a sharing of $\rwP$, called \emph{stage $b$ over $\rwS_3$}.
\end{construction}

By Definition~\ref{pke-from-three-xors:rows:def:layer}, applied twice, stage $b$ over $\rwS_3$ has the aggregates $C\sqcup\{\star_b\}\sqcup\rwLet_3$ and the shares $\rwSh_0\sqcup\rwSh_3$, with the origins $\rwanc(z)$ for $z\in\rwSh_0$ and $\rwanc(\rworg z)$ for $z\in\rwSh_3$. The associated spaces are $\rwV(\rwc)=\rwCls(\rwc)$, $\rwV(\star_b)=\sum_\xi\Bl(\rwsh(\xi))$, $\rwV(l)=\rwV_3(l)$ for $l\in\rwLet_3$,
\begin{equation}\label{pke-from-three-xors:rows:eq:cof}
\rwCof(o,\rwc)\subseteq\rwRight(o),\qquad\rwCof(o,\star_b)=\sum_{x\text{ over }o}\Bl(\rwri(x)),\qquad\rwCof(o,l)=\sum_{\rwanc o'=o}\rwCof_3(o',l),
\end{equation}
and $\rwRest(o)$ is the sum of $\rwCross(o)$, of the spaces $\rwRest_3(o')$ with $\rwanc o'=o$, and of the spaces $\Bl(W)$ for the following sets $W$, where $\vartheta\in\rwE$:
\begin{description}
\item[(Rem-mask)] $(\alpha(i)\cup\pi(\vartheta))\cap\beta(j)$ with $i\in A_o$, $j\in B_o$;
\item[(Rem-cross)] $\rwsh(\xi)\cap\rwri(x')$ with $x'$ over $o$ and $\xi\in\rwCmp$ not over $x'$;
\item[(Rem-row)] $\rwown^e_h(w)\cap(\rwcom^e_h(w)\cup\pi(\vartheta))$ with $h$ over $o$, $e$ a sign, $w\in\rwUni_b$.
\end{description}

\begin{lemma}\label{pke-from-three-xors:rows:lem:good}
In stage $b$, the hypotheses of all parts of Lemma~\ref{pke-from-three-xors:rows:lem:windows} hold for $\rwG^e_h$, $h=(\xi,t)$, with $R=R(\xi,e)$, and \textup{(Left-nested)}, \textup{(Cross-nested)} and \textup{(Right-nested)} hold for $\rwP_2$. Each of the following relations holds for all values of the symbols that occur in it, where $h$ and $z\in\rwSh_0$ lie over $\xi=((i,\eta),j)\in\rwCmp$, $x\in\rwPad$ and $\rwm\in\rwMk_b$:
\begin{gather}
\alpha(i)\cap\beta(j)=D(\xi)\subseteq\rwsh(\xi),\qquad D(\xi)\subseteq W_0(z)\cap W_1(z),\label{pke-from-three-xors:rows:eq:base}\\
\alpha_3(h,\rwm)\supseteq\rwsh(\xi),\qquad\alpha_3(z,\rwm)\supseteq W_0(z),\qquad\beta_3(x)=\rwri(x),\qquad\beta_3(z)=W_1(z).\label{pke-from-three-xors:rows:eq:next}
\end{gather}
\end{lemma}
\begin{proof}
The set $R(\xi,e)$ is disjoint from $D(\xi)$, lies in $\rwlo$ and contains $\Sigma^e_h$ and all $S^e_h(y)$. Further $\Sigma^e_h\subseteq\rwhf+$ and $S^e_h(y)\subseteq\rwhf-$. This proves the first claim. Write $D=D(\xi)$, which is the base of both schemes of $h$, and use Lemma~\ref{pke-from-three-xors:rows:lem:windows}(a),(c).
\begin{description}
\item[(Left-nested)] $R(\xi,+)$ is disjoint from $\rwle(\xi)$, so $D\subseteq\rwsh(\xi)\subseteq D\cup(\rwlo\setminus R(\xi,+))\subseteq\rwcom^+(y)$.
\item[(Cross-nested)] $D\subseteq\rwown^{\bar e}(y)\subseteq D\cup R(\xi,\bar e)\subseteq D\cup(\rwlo\setminus R(\xi,e))\subseteq\rwcom^e(y')$.
\item[(Right-nested)] For $\xi=(x,j)$ the only right component of $\rwP_2$ with the origin $x$ is $x$, and $\rwown^+(y)\subseteq D\cup R(\xi,+)\subseteq\rwri(x)$.
\end{description}
The last inclusion in \eqref{pke-from-three-xors:rows:eq:base} holds since $D$ is contained in all own and common windows of the schemes, hence also in all sets $\rwfst(\upsilon)$ and $\rwsnd(\upsilon)$. The relations \eqref{pke-from-three-xors:rows:eq:next} follow directly from Construction~\ref{pke-from-three-xors:rows:con:step}.
\end{proof}

Our next task is to iterate the stages. Large windows are only part of what later sections need. The windows must also fall into a bounded number of groups, such that one label (in the sense of Definition~\ref{pke-from-three-xors:pads:def:sig}) satisfies the terms of all the windows in a group. The two definitions that follow introduce \emph{marks} and \emph{kinds} to name the groups, and \emph{sign patterns} to name their labels.

\begin{definition}[The sharing along the filtration]\label{pke-from-three-xors:rows:def:fall}
Let $b\le\bar b$, let $\rwP$ have exponent $r$ with $\rwwd(b,r)\le|\mathcal A|$, and let $\rwcl\colon O\to C$. The sharing $\rwfall(b,\rwP,\rwcl)$ (the \emph{descent}) is defined by recursion on $b$, together with a finite set of \emph{posts} $\psi$, each with an aggregate and a window $W(\psi)$, a \emph{mark} for each aggregate outside $C$ and a \emph{kind} for each share.

The sharing $\rwfall(0,\rwP,\rwcl)$ is the trivial sharing and has no posts. The sharing $\rwfall(b+1,\rwP,\rwcl)$ is stage $b$ over $\rwS_3=\rwfall(b,\rwP_3,\rwcl_3)$; both are defined because $\rwgrow(r)\le\rwwd(b,\rwgrow(r))\le\rwwd(b+1,r)\le|\mathcal A|$ by \eqref{pke-from-three-xors:rows:eq:count}.
\begin{itemize}
\item The posts are the $i\in A$, with aggregate $\rwcl(i)$ and window $\alpha(i)$; the $\xi\in\rwCmp$, with aggregate $\star_b$ and window $\rwsh(\xi)$; and the posts of $\rwS_3$.
\item The aggregates $\rwc\in C$ are the \emph{class aggregates}. The aggregate $\star_b$ has the mark $(b,*)$, a class aggregate $\varkappa\in C_3$ of $\rwS_3$ has the mark $(b,\varkappa)$, and the other aggregates of $\rwS_3$ keep their marks. So $\star_b$ and the class aggregate $*$ of $\rwS_3$ have the same mark; the windows of the posts of both contain sets $\rwsh(\xi)$.
\item A share $z\in\rwSh_0$ has the kind $(b,\rwcl_3(z))$, and the shares of $\rwS_3$ keep their kinds. If the kind is $(b',(\rho,e))$, then $b'$ is the \emph{stage} and $\rho$ the \emph{type} of the share.
\end{itemize}
\end{definition}

The sharing does not depend on the exponent $r$, which does no more than guarantee the existence of the maps $\mathsf{nm}$. The index sets, origins, sides, aggregates, marks, kinds and names depend only on $b$, the nodes with their depths, $d_2$, the numbers $\dep(b')$ of the filtration, the sets $J,V,\hiJ,\mathcal H,\mathcal A$ and $(O,A,B,\rworg,\rwcl)$. All dependence on the labels, the sources, the sets $\pi(\nu),\bel(\nu),\low(\cdot)$ and $\alpha,\beta$ is in the windows and the spaces formed from them. Every source used by the sharing $\rwfall(b,\rwP,\rwcl)$ is among the sources of the stages below $b$.

\begin{definition}[Pools and signs]\label{pke-from-three-xors:rows:def:signs}
Let $\Own_b$ be the set of all literals whose source is a source of the stage $b$, and $\Own_{<b}=\bigcup_{b'<b}\Own_{b'}$. A \emph{sign pattern} $\rwsg$ assigns a sign $\rwsg(b,q)$ to each stage $b$ and each $q\in\{0,1,2,3,\rwh\}$. Let $\Own^\rwsg_b\subseteq\Own_b$ consist of the literals $(\rwsg(b,q),\rwcd(b,q),j_0,a)$ with $q\in\{0,1,2,3\}$, $a\in\mathcal H$, and of the literal $(\rwsg(b,\rwh),\rwcd(b,\rwh))$, and let $\Own^\rwsg_{<b}=\bigcup_{b'<b}\Own^\rwsg_{b'}$.

The \emph{right pattern} $\rwrt$ is the same at all stages. For $\varkappa\in C_3$ the \emph{left pattern} $\rwlf(b,\varkappa)$ equals $\rwrt$ at the stages other than $b$. The remaining values are given by the following table.
\begin{center}
\begin{tabular}{lccccc}
\toprule
$q$&$0$&$1$&$2$&$3$&$\rwh$\\
\midrule
$\rwrt$&$+$&$-$&$-$&$+$&$-$\\
$\rwlf(b,*)$ at stage $b$&$-$&$+$&$+$&$-$&$-$\\
$\rwlf(b,(\rho,e))$ at stage $b$, $\rho\in\{0,1\}$&$e$&$+$&$+$&$-$&$-$\\
$\rwlf(b,(2,e))$ at stage $b$&$e$&$+$&$+$&$-$&$+$\\
\bottomrule
\end{tabular}
\end{center}
A label \emph{has the pattern $\rwsg$ below $b$} if it satisfies all literals in $\Own^\rwsg_{<b}$, that is, if for all $b'<b$ it has the region $j_0$ in the region codes $\rwcd(b',q)$, the sign $\rwsg(b',q)$ at all $(\rwcd(b',q),j_0,a)$, and the sign $\rwsg(b',\rwh)$ at $\rwcd(b',\rwh)$. If the descent data are distinct below $b$, such labels exist for every $\rwsg$, with arbitrary values at all other sources.
\end{definition}

Recall from Definition~\ref{pke-from-three-xors:pads:def:fresh} that $W$ is \emph{$(\Own,c)$-large in $U$} if $U\cap\set{L}\subseteq W$ for a consistent term $L$ of at most $c$ literals, each a node or an element of the pool $\Own$. Relative to a family of products $\rwP$, we call $W$ \emph{$(\Own,c)$-covered} if $W$ is $(\Own,c+6)$-large in $X$, or $(\Own,c)$-large in $\beta(j)$ for some $j\in B$.

\begin{theorem}[Sharing along the filtration]\label{pke-from-three-xors:rows:thm:fall}
Let descent data be given, let $b\le\bar b$, let $\rwP$ be any family of products of exponent $r$ with $\rwwd(b,r)\le|\mathcal A|$, let $\rwcl\colon O\to C$ and $M=H^{\rwwd(b,r)}$. The sharing $\rwfall(b,\rwP,\rwcl)$ has the following properties.
\begin{enumerate}[label=(\alph*)]
\item Let $\Tr$ have $(s,\eps)$-pads. For all $b'<b$ let $|\rwN_{b'}|+1\le2^k$, and let all schemes $\rwG_{\Tr^{(b')}}(D,\Sigma,S)$ with disjoint $D,\Sigma$ be secure for $(k;s,\eps')$. Then the sharing is secure at $(s,3bM^2(\eps'+\eps))$.
\item For $b=0$ there are no aggregates. For $b\ge1$ the aggregates are the class aggregates $\rwc\in C$, the aggregates $\star_{b'}$ with mark $(b',*)$ for $b'<b$, and one further aggregate with mark $(b',\varkappa)$ for each $1\le b'<b$ and $\varkappa\in C_3$; so there are at most $|C|+8b$ aggregates. There are at most $M$ shares and at most $M$ posts, all shares have a stage below $b$, and $\rwV(l)$ is the sum of the spaces $\Bl(W(\psi))$ over the posts $\psi$ with aggregate $l$.
\item If $Y(o)\subseteq X$ is contained in all $\alpha(i)$, $i\in A_o$, and all $\beta(j)$, $j\in B_o$, for each $o$, then $Y(\rworg z)\subseteq W_0(z)\cap W_1(z)$ for every share $z$.
\item For a class aggregate $\rwc$ we have $\rwCof(o,\rwc)\subseteq\rwRight(o)$, with $\rwCof(o,\rwc)=0$ unless $\rwc=\rwcl(o)$, and its posts are the $i\in A$ with $\rwcl(i)=\rwc$, with windows $\alpha(i)$.
\end{enumerate}
Let moreover $\bar b=b+1$ and let the descent data be distinct below $b$.
\begin{enumerate}[label=(\alph*),resume]
\item $\rwRest(o)$ is contained in the sum of $\rwCross(o)$ and of the spaces $\Bl(W)$ over all $(\Own_{<b},9)$-covered sets $W$. If $z\ne z'$ are shares of the same stage and type, then $W_0(z)\cap W_1(z')$ is $(\Own_{<b},9)$-covered.
\item If $l$ is not a class aggregate, $\rwCof(o,l)$ is contained in the sum of the spaces $\Bl(W)$ over all sets $W$ that are $(\Own^\rwrt_{<b},5)$-large in $X$. All windows $W_1(z)$ are such sets.
\item If $\psi$ is a post whose aggregate is not a class aggregate and has the mark $(b',\varkappa)$, then $W(\psi)$ is $(\Own^{\rwlf(b',\varkappa)}_{<b},6)$-covered. If $z$ is a share of kind $(b',\varkappa)$, the same holds for $W_0(z)$.
\end{enumerate}
\end{theorem}

If $H^{7m+3}\le2^k$, the condition on $|\rwN_{b'}|$ in (a) follows from \eqref{pke-from-three-xors:rows:eq:count}. The mask systems $\Tr_d(J)$, and therefore also the hypotheses of (a), do not vary with the labels.

Statements (d)--(g) involve the left windows $\alpha(i)$ only via $\rwCross(o)$ and the class aggregates. If each right window is $(\Own,c)$-large in $X$ for a pool $\Own$ that is non-conflicting with $\Own_{<b}$, we can thus infer from Lemma~\ref{pke-from-three-xors:pads:lem:fresh}(d),(e) that $\rwRest(o)\subseteq\rwCross(o)+U_\kappa$ for $\kappa\ge\max(15,c+9)$. One label satisfies all the witnessing terms in (f). In (g), a label with the pattern $\rwlf(b',\varkappa)$ below $b$ satisfies the terms witnessing coverage for that mark or kind. Some terms witness largeness only in a right window $\beta(j)$. To pass to witnesses in $X$ with one common label, we also need compatible witnesses for these right windows. Lemma~\ref{pke-from-three-xors:quad:lem:basic}(f) supplies them in our application.

\begin{proof}[Proof of (a)--(d)]
We use induction on $b$, for all $\rwP,r,\rwcl$. For $b=0$ there are no aggregates, shares or posts, and (a) is Lemma~\ref{pke-from-three-xors:rows:lem:basic}(a). Consider $\rwfall(b+1,\rwP,\rwcl)$, let $M=H^{\rwwd(b+1,r)}$ and $M_3=H^{\rwwd(b,\rwgrow(r))}$. By \eqref{pke-from-three-xors:rows:eq:count} and \eqref{pke-from-three-xors:rows:eq:count2} the numbers $M_3$, $|A|$, $|\rwCmp|$, $|\rwSh_0|$, $|\rwUni_b|$ are at most $M/H^2\le M/4$.

(a) By induction $\rwS_3$ is secure at $(s,\delta)$ with $\delta=3bM^2(\eps'+\eps)$. By Lemma~\ref{pke-from-three-xors:rows:lem:good} and Theorem~\ref{pke-from-three-xors:rows:thm:step} the sharing of $\rwP_2$ has a realization at $(s,\delta+2|\rwCmp|(\eps'+|\rwUni_b|\eps))$ that reads the right components only. By Lemma~\ref{pke-from-three-xors:rows:lem:basic}(d),(c) it is a realization for $\rwP_1^*$ that reads the left components only, and Proposition~\ref{pke-from-three-xors:rows:prop:reset} adds $|A|\eps$ to the advantage. The added summands are together at most $2M\eps'+2M^2\eps+M\eps\le3M^2(\eps'+\eps)$.

(b) The aggregates are $C$, $\star_b$ and those of $\rwS_3$, which has none if $b=0$ and otherwise has the seven class aggregates $C_3$ and the aggregates of the lower stages. There are at most $|\rwSh_0|+M_3\le M$ shares and $|A|+|\rwCmp|+M_3\le M$ posts. The statements on stages and on $\rwV(l)$ follow from Definition~\ref{pke-from-three-xors:rows:def:fall}, the list of spaces before \eqref{pke-from-three-xors:rows:eq:cof} and the induction hypothesis.

(c) For $z\in\rwSh_0$ over $\xi=((i,\eta),j)$ we have $Y(\rworg z)\subseteq\alpha(i)\cap\beta(j)$; use \eqref{pke-from-three-xors:rows:eq:base}. For the shares of $\rwS_3$ apply the induction hypothesis to $Y_3(o')=Y(\rwanc o')$. Its assumption holds by \eqref{pke-from-three-xors:rows:eq:base}, \eqref{pke-from-three-xors:rows:eq:next} and $\alpha(i)\subseteq\rwri(i,\eta)$.

(d) follows directly from Definitions~\ref{pke-from-three-xors:rows:def:layer} and~\ref{pke-from-three-xors:rows:def:fall}.
\end{proof}

\subsection{Pool terms for the windows}\label{pke-from-three-xors:rows:sec:terms}

We have yet to prove parts (e)--(g) of Theorem~\ref{pke-from-three-xors:rows:thm:fall}, which guarantee the large windows needed in the applications. Keeping the notation of Construction~\ref{pke-from-three-xors:rows:con:stage}, we first look at one stage $b$ and assume that the five sources of the stage are different.

An \emph{admissible list} is a finite list of sets of the following four forms, in which each $q\in\{0,1,2,3,\rwh\}$ is \emph{used} by at most one entry:
\begin{itemize}[nosep]
\item the set $\set\nu$ of a node (weight $1$; it uses no $q$);
\item a \emph{half set} $\rwhf\sigma$ (weight $1$; it uses $\rwh$);
\item a \emph{single set} $\rwnm\sigma qz$ (weight $1$; it uses $q$);
\item a \emph{double set} $\rwnm\sigma qz\cap\rwnm{\sigma'}q{z'}$ with $z\ne z'$ (weight $2$; it uses $q$).
\end{itemize}
The \emph{weight} of the list is the sum of the weights of its entries. The list \emph{has the pattern $\rwsg$} if none of its entries is a double set and, for each $q$ that is used, the entry that uses $q$ has sign $\rwsg(b,q)$. In a list, $\rwleg(x,\sigma)$ stands for the two entries $\set\eta,\rwnm\sigma0x$, and $\rwnd(\cdot)$ stands for the sets of its at most two nodes.

\begin{lemma}\label{pke-from-three-xors:rows:lem:lists}
Let $N$ be the intersection of the entries of an admissible list of weight at most $c$, and let $U\cap N\subseteq W$. Then $W$ is $(\Own_b,c)$-large in $U$, and $(\Own^\rwsg_b,c)$-large in $U$ if the list has the pattern $\rwsg$.
\end{lemma}
\begin{proof}
By Lemma~\ref{pke-from-three-xors:pads:lem:system}(c) a single set $\rwnm\sigma qz$ contains the set of the literal $(\sigma,\rwcd(b,q),j_0,\mathsf{nm}(z)_{j_0})$, and a double set contains the set of a consistent term of two literals with the source $\rwcd(b,q)$, because $\mathsf{nm}(z)\ne\mathsf{nm}(z')$. The entries $\set\nu$ and $\rwhf\sigma$ are the sets of the literals $\nu$ and $(\sigma,\rwcd(b,\rwh))$. Let $L$ be the set of all these literals; then $\set L\subseteq N$. Literals from different entries are nodes or have different sources, so they do not conflict (Lemma~\ref{pke-from-three-xors:pads:lem:label}). Thus $L$ is an $(\Own_b,c)$-term, and an $(\Own^\rwsg_b,c)$-term if the list has the pattern $\rwsg$.
\end{proof}

For $\xi=((i,\eta),j)\in\rwCmp$ let $\rwcore(\xi)=\beta(j)\cap(\alpha(i)\cup\rwlo)$.

\begin{lemma}\label{pke-from-three-xors:rows:lem:core}
For $\xi=(x,j)$, $x=(i,\eta)$, and both signs $e$ we have $\rwcore(\xi)\cap\rwleg(x,e)\subseteq D(\xi)\cup R(\xi,e)$. Moreover $\rwcore(\xi)\cap\rwleg(x,-)\subseteq\rwsh(\xi)$.
\end{lemma}
\begin{proof}
Take a coordinate in the set on the left side. If it lies in $\alpha(i)$, it lies in $\alpha(i)\cap\beta(j)=D(\xi)$. Otherwise it lies in $\rwlo\cap\beta(j)$. For $e={+}$ it lies in $\rwri(x)$, hence in $D(\xi)$ or in $R(\xi,+)$, depending on whether or not it lies in $\rwle(\xi)$. For $e={-}$ it lies in $\rwleg(x,-)\cap\beta(j)\subseteq\rwle(\xi)$, hence in $D(\xi)$ or in $R(\xi,-)$, depending on whether or not it lies in $\rwri(x)$. Finally $R(\xi,-)\subseteq\rwle(\xi)\cap\rwlo$.
\end{proof}

\begin{lemma}\label{pke-from-three-xors:rows:lem:table}
In each line of the following table the set $W$ is $(\Own_b,c)$-large in $U$, and $(\Own^\rwsg_b,c)$-large in $U$ if a pattern $\rwsg$ is listed. This holds for all values of the symbols that occur in the line, where $\xi\in\rwCmp$ lies over $x$, the branch $h$ and $z\in\rwSh_0$ lie over $\xi$, and $e$ is a sign.
\begin{center}
\begin{tabular}{llccc}
\toprule
&$W$&$U$&$c$&$\rwsg$\\
\midrule
\textup{(T1)}&$\rwsh(\xi)$&$\rwcore(\xi)$&$2$&$\rwlf(b,*)$\\
\textup{(T2)}&$\rwri(x')$, $x'\in\rwPad$&$X$&$2$&$\rwrt$\\
\textup{(T3)}&$\rwsh(\xi)\cap\rwri(x')$, $x'\in\rwPad$, $x'\ne x$&$\rwcore(\xi)$&$4$&\\
\textup{(T4)}&$\rwown^e_h(w)\cap(\rwcom^e_h(w)\cup\pi(\vartheta))$, $w\in\rwUni_b$, $\vartheta\in\rwE$&$\rwcore(\xi)$&$4$&\\
\textup{(T5)}&$W_0(z)$&$\rwcore(\xi)$&$5$&$\rwlf(b,\rwcl_3(z))$\\
\textup{(T6)}&$W_1(z)$&$X$&$5$&$\rwrt$\\
\textup{(T7)}&$W_0(z)\cap W_1(z')$, $z'\in\rwSh_0$ of the type of $z$, $z'\ne z$&$\rwcore(\xi)$&$8$&\\
\textup{(T8)}&$\beta_3(j')\cap(\alpha_3(i')\cup\low(b))$, $i',j'$ of one origin in $\rwP_3$&$X$&$7$&$\rwrt$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}
\begin{proof}
For each line we give an admissible list and check $U\cap N\subseteq W$; then Lemma~\ref{pke-from-three-xors:rows:lem:lists} applies, and the patterns are checked against Definition~\ref{pke-from-three-xors:rows:def:signs}. Write $z=(h,e,\upsilon)$, $D=D(\xi)$, $R=R(\xi,e)$, and omit the indices $e,h$ at windows of $\rwG^e_h$. Lemma~\ref{pke-from-three-xors:rows:lem:windows} applies to both schemes of $h$ by Lemma~\ref{pke-from-three-xors:rows:lem:good}.

(T1) The list is $\rwleg(x,-)$; use Lemma~\ref{pke-from-three-xors:rows:lem:core}.

(T2) The list is $\rwleg(x',+)\subseteq\rwri(x')$.

(T3) Concatenate these two lists, and replace the two single sets, which use $q=0$, by their intersection, a double set.

(T4) The list is $\rwleg(x,e)$, $\rwhf+$, $\set\vartheta$. By Lemma~\ref{pke-from-three-xors:rows:lem:core}, $U\cap N\subseteq(D\cup R)\cap\rwhf+\subseteq D\cup\Sigma^e_h=\rwown(w)$, and $N\subseteq\set\vartheta=\pi(\vartheta)$.

(T5) Let $\upsilon=y\in\rwKey_b$ have the type $\rho\in\{0,1\}$. Then $W_0(z)=\rwown(y)=D\cup S^e_h(y)$ by Lemma~\ref{pke-from-three-xors:rows:lem:windows}(c). The list is $\rwleg(x,e)$, $\rwhf-$, $\rwnm+{\rho+1}z$, of weight $4$, and $U\cap N\subseteq(D\cup R)\cap\rwhf-\cap\rwnm+{\rho+1}z\subseteq D\cup S^e_h(y)$. Now let $\upsilon=(w,\eta')$ have the type $2$. The list is $\rwleg(x,e)$, $\rwhf+$, $\set{\eta'}$, $\rwnm-3z$, of weight $5$. As in (T4), $U\cap N\subseteq\rwown(w)$, and $N\subseteq\set{\eta'}\setminus\rwnm+3z\subseteq\rwfst(\upsilon)$.

(T6) For the types $0$ and $1$ we have $W_1(z)=\rwcom(y)$, $y=\upsilon$, and we use Lemma~\ref{pke-from-three-xors:rows:lem:windows}(b) with the facts that $\rwhf-$ is disjoint from $\Sigma^e_h$ and $\rwnm-{\rho(y')+1}{(h,e,y')}$ from $S^e_h(y')$, $y'\in\rwKey_b$.
\begin{itemize}[nosep]
\item For the type $0$ the list is $\rwnd(y)$, $\rwhf-$, $\rwnm-1z$, of weight $3$.
\item For the type $1$ let $y=(w,\eta')$ and $\iota=\rwit w\in\rwIt_b$; the list is $\rwnd(y)$, $\rwhf-$, $\rwnm-1{(h,e,\iota)}$, $\rwnm-2z$, of weight $5$.
\item For the type $2$ let $\upsilon=(w,\eta')$; the list is $\set{\eta'}$, $\rwnm+3z$, of weight $2$, and $N\subseteq\rwsnd(\upsilon)$.
\end{itemize}

(T7) Let $\rho$ be the common type. Concatenate the list of (T5) for $z$ and the list of (T6) for $z'$. The two single sets that use $q=\rho+1$ belong to $z$ and $z'$ and are replaced by their intersection, a double set. For $\rho\in\{0,1\}$ both lists contain $\rwhf-$, which is kept once; for $\rho=2$ only the first list has a half set. No other $q$ is used by both lists. The weights are $4+3-1$, $4+5-1$ and $5+2$.

(T8) We have $i'=(h,\rwm)$ or $i'=(z,\rwm)$, with $h$ or $z$ over some $\xi$ and $x$. By \eqref{pke-from-three-xors:rows:eq:next}, $\beta_3(j')$ is a set $W$ of (T2) or (T6); we add nodes to its list so that $N\subseteq\alpha_3(i')\cup\low(b)$.
\begin{itemize}[nosep]
\item If $i'=(h,\rwm)$ and $j'=x$, add $\rwnd(\rwm)$; we have $\alpha_3(i')\supseteq\rwmsk^+_h(\rwm)$, so Lemma~\ref{pke-from-three-xors:rows:lem:windows}(d) applies, and the weight is at most $4$.
\item If $i'=(z,\rwm)$, $j'=z$ and the type is $0$ or $1$, add $\rwnd(\rwm)$; we have $\alpha_3(i')\supseteq\rwmsk^{\bar e}_h(\rwm)$, and the weight is at most $7$.
\item If the type is $2$ and $\upsilon=(w,\eta')$, add $\rwnd(\rwm)$ and $\rwnd(w)$; the weight is at most $5$. A coordinate of $N\cap\rwlo$ lies in $\low(b)$, and a coordinate of $N\setminus\rwlo$ lies in $\rwmsk^{\bar e}_h(\rwm)$ and in $\rwnd(w)\setminus R\subseteq\rwcom(w)\subseteq\rwfst(\upsilon)$, hence in $\alpha_3(i')$, by Lemma~\ref{pke-from-three-xors:rows:lem:windows}(d),(b).\qedhere
\end{itemize}
\end{proof}

Line (T8) states the property preserved by the recursion. The two windows of a remaining product may fail to overlap, but adding the next smaller set $\low(b)$ to the left window makes them overlap well. At the last stage that set is empty.

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:rows:thm:fall}(e)--(g)]
\emph{The inductive claim.} For $b\le\bar b$, a family $\rwP$ and a pool $\Own$, call $W$ \emph{$(\Own,c)$-precovered for $(b,\rwP)$} if $W$ is $(\Own,c+7)$-large in $X$, or $(\Own,c)$-large in $\beta(j)\cap(\alpha(i)\cup\low(b))$ for some $i\in A$, $j\in B$ of the same origin. The property is preserved when $W$, $\Own$ or $c$ is enlarged (Lemma~\ref{pke-from-three-xors:pads:lem:fresh}(a)). We prove by induction on $b\le\bar b$, for descent data that are distinct below $b$ and all $\rwP,r,\rwcl$ with $\rwwd(b,r)\le|\mathcal A|$, that $\rwfall(b,\rwP,\rwcl)$ satisfies (f) and the statements (e-pre), (g-pre) that arise from (e), (g) when \emph{$(\cdot,9)$-covered} and \emph{$(\cdot,6)$-covered} are replaced by \emph{$(\cdot,8)$-precovered} and \emph{$(\cdot,5)$-precovered for $(b,\rwP)$}.

\emph{The claim suffices.} Let $\bar b=b+1$. Then $\set{\nu_0}\subseteq\low(b)$ for the root $\nu_0$, by Lemma~\ref{pke-from-three-xors:pads:lem:levels}. Hence $\beta(j)\cap\set{\nu_0}\subseteq\beta(j)\cap(\alpha(i)\cup\low(b))$, and by adding the literal $\nu_0$ to the term an $(\Own,c)$-precovered set is $(\Own,c+1)$-covered.

\emph{Base case.} For $b=0$ the space $\rwRest(o)$ is the sum of the $\Bl(\alpha(i)\cap\beta(j))$, $i\in A_o$, $j\in B_o$, and these windows are precovered with the empty term because $\low(0)=\emptyset$. There are no aggregates, shares or posts.

\emph{Induction step.} Consider $\rwfall(b+1,\rwP,\rwcl)$, stage $b$ over $\rwS_3=\rwfall(b,\rwP_3,\rwcl_3)$, for descent data that are distinct below $b+1$. The induction hypothesis applies to $\rwS_3$. We use two facts.
\begin{description}
\item[(Same-stage)] A set that is $(\Own,c)$-large in $\rwcore(\xi)$ is $(\Own,c)$-precovered for $(b+1,\rwP)$, by the definition of $\rwcore(\xi)$.
\item[(Lift)] Let $\Own\subseteq\Own_{<b}$. A set $W$ that is $(\Own,c)$-precovered for $(b,\rwP_3)$ is $(\Own\cup\Own^\rwrt_b,c+7)$-large in $X$, hence $(\Own\cup\Own^\rwrt_b,c)$-precovered for $(b+1,\rwP)$. This is clear in the first case of the definition. In the second case $W$ is $(\Own,c)$-large in a set of line (T8), which is $(\Own^\rwrt_b,7)$-large in $X$; the pools $\Own_b$ and $\Own_{<b}$ have no common source, so the union of the two terms is consistent (Lemma~\ref{pke-from-three-xors:pads:lem:fresh}(b),(d)).
\end{description}

(e-pre) We consider in turn the summands of $\rwRest(o)$ listed after \eqref{pke-from-three-xors:rows:eq:cof}. A set of the form (Rem-mask) contains $\beta(j)\cap\set\vartheta$, so it is precovered with the term $\{\vartheta\}$. The sets of the forms (Rem-cross) and (Rem-row) are precovered by (T3), (T4) and (Same-stage). By induction $\rwRest_3(o')$ lies in the sum of the space $\rwCross_3(o')$ of $(\rwP_3,\rwcl_3)$ and of spaces $\Bl(W)$ to which (Lift) applies. The space $\rwCross_3(o')$ is the sum of the $\Bl(\alpha_3(i')\cap\beta_3(o'))$ with $i'$ foreign to $o'$.
\begin{itemize}[nosep]
\item If $o'=x'\in\rwPad$, then $i'=(h,\rwm)$ with $h$ over some $\xi$ that does not lie over $x'$, and by \eqref{pke-from-three-xors:rows:eq:next} the window contains $\rwsh(\xi)\cap\rwri(x')$; use (T3) and (Same-stage).
\item If $o'=z'\in\rwSh_0$, then $i'=(z,\rwm)$ with $z\ne z'$ and $\rwcl_3(z)=\rwcl_3(z')$, and the window contains $W_0(z)\cap W_1(z')$; use (T7) and (Same-stage).
\end{itemize}
For the second claim, two shares of the same stage both lie in $\rwSh_0$ or both are shares of $\rwS_3$, by (b); use (T7) and (Same-stage) in the first case, and induction and (Lift) in the second.

(f) Use \eqref{pke-from-three-xors:rows:eq:cof}. For $\star_b$ apply (T2). For a class aggregate $l$ of $\rwS_3$ we have $\rwCof_3(o',l)\subseteq\Bl(\beta_3(o'))$ by (d); apply \eqref{pke-from-three-xors:rows:eq:next} and (T2) or (T6). For the other aggregates use induction. For $W_1(z)$ use (T6) or induction.

(g-pre) The posts $\xi$ of $\star_b$ are precovered by (T1) and (Same-stage). A post of the class aggregate $\varkappa$ of $\rwS_3$, whose mark is $(b,\varkappa)$, has by (d) a window $\alpha_3(i')$ with $\rwcl_3(i')=\varkappa$. By \eqref{pke-from-three-xors:rows:eq:next} it contains a set $\rwsh(\xi)$ if $\varkappa=*$, and a set $W_0(z)$ with $\rwcl_3(z)=\varkappa$ otherwise; use (T1) or (T5), and (Same-stage). The windows $W_0(z)$, $z\in\rwSh_0$, are precovered by (T5) and (Same-stage).

All other posts and shares in question belong to $\rwS_3$ and have a mark or kind $(b',\varkappa)$ with $b'<b$. For them use induction and (Lift): the pattern $\rwsg=\rwlf(b',\varkappa)$ equals $\rwrt$ at the stage $b$, so $\Own^\rwsg_{<b}\cup\Own^\rwrt_b=\Own^\rwsg_{<b+1}$.
\end{proof}

\section{The quadratic generator is pseudorandom}\label{pke-from-three-xors:sec:quad}

We are going to specify the spaces of the quadratic generator and prove, in Theorem~\ref{pke-from-three-xors:quad:thm:instance}, that it is secure. The assumptions for this section are pads, the pseudorandomness of rows, and a hard generalized hint problem with selection tables (Definition~\ref{pke-from-three-xors:quad:def:skeleton}). The filtration has constant length, and the number of products depends only on this length. A consistent term with a bounded number of literals is a \emph{term of bounded width}, and every window contains the set of such a term. The bound in our case is $42$. These sets are large in an intersecting set system, so all the spaces are thin.

When we come to Part~\ref{part:shift}, we will need more than one generator. For every set $S$ of coordinates there should be one whose factors respect the cut $S$ on part of the coordinates. Later sections use the result in the form of Theorem~\ref{pke-from-three-xors:quad:thm:cut}, which provides this family.

The first four subsections develop the tools \emph{Open} and \emph{Copy}. The reduction, in Section~\ref{pke-from-three-xors:quad:sec:abstract}, is valid for any windows that satisfy a list of inclusions, and finding suitable windows is left to Section~\ref{pke-from-three-xors:quad:sec:instance}. The reduction can also be read first. Sections~\ref{pke-from-three-xors:quad:sec:copy} and~\ref{pke-from-three-xors:quad:sec:law} and the definition of a sharing are its only prerequisites.

\paragraph{Conventions.} We use the conventions of Section~\ref{pke-from-three-xors:sec:rows}. The conditions (Sh-windows), (Sh-correct) and (Sh-private) are part of Definition~\ref{pke-from-three-xors:rows:def:share}. Symbols such as $c,E,H,N,\gamma,\mu,\pi$ have different meanings in different subsections. \emph{Labels}, written $\lambda$, are the labels of a signature (Definition~\ref{pke-from-three-xors:pads:def:sig}) and should not be confused with the labels of the hint problem. A \emph{term}, unless it is called unknown, is a set of literals. A table or a space \emph{lies on} a family $\mathcal F$ of windows if it is contained in $\Sp\mathcal F=\sum_{W\in\mathcal F}\Bl(W)$. The tables that lie on $\mathcal F$ are precisely the sums of tables that are each blind to some window in $\mathcal F$. Since the product of a table blind to $W$ and a table blind to $W'$ is blind to $W\cap W'$,
\begin{equation}\label{pke-from-three-xors:quad:eq:prod}
\Sp\mathcal F\cdot\Sp\mathcal F'\ \subseteq\ \Sp\{W\cap W':W\in\mathcal F,\ W'\in\mathcal F'\}.
\end{equation}
A \emph{side} is an element $a\in\{0,1\}$, which indexes the left and the right factor of a product (the side of a share is the one from Definition~\ref{pke-from-three-xors:rows:def:share}). The associated notation is $\bar a=1-a$, $\qdsg0={-}$ and $\qdsg1={+}$. Keys are uniform elements of finite nonempty sets. For finite sets $O,\qdC$ and windows $w(o,a,e)$, $(o,a,e)\in O\times\{0,1\}\times\qdC$, let $\rwP[O,\qdC,w]$ be the family of products (Definition~\ref{pke-from-three-xors:rows:def:family}) with origins $O$, left and right components $O\times\qdC$, $\rworg(o,e)=o$, $\alpha(o,e)=w(o,0,e)$ and $\beta(o,e)=w(o,1,e)$.

\subsection{Copies, openings and unknown terms}\label{pke-from-three-xors:quad:sec:copy}

We should be precise about what the tools promise. Rather than use the congruence $\equiv$ of Section~\ref{sec:tools}, each tool names a space $\rwRest$ that contains its remainder and, for each aggregate, a space $\rwCof$ that contains the cofactor. This separates proving the identities, which we do first, from checking that these spaces are thin, which can wait.

\begin{definition}[Board]\label{pke-from-three-xors:quad:def:board}
A \emph{board} with a finite set $O$ of \emph{owners} consists of a finite set $\qdL$ of \emph{aggregates} and pairwise disjoint finite sets $\qdPost(o)$, $o\in O$, of \emph{posts}; the owner $o$ \emph{owns} the posts in $\qdPost(o)$, and a post $\varpi$ has an aggregate $\qdlet\varpi\in\qdL$ and a window $w(\varpi)\subseteq X$. A \emph{posting} is a family $F=(F_\varpi)_\varpi$ of tables; it is \emph{valid} if $F_\varpi$ is blind to $w(\varpi)$ for all $\varpi$. The \emph{value} and the \emph{space} of an aggregate $l$ and the \emph{post space} of an owner $o$ are
\[\Lambda_l(F)=\sum_{\qdlet\varpi=l}F_\varpi,\qquad\rwV(l)=\sum_{\qdlet\varpi=l}\Bl(w(\varpi)),\qquad\qdRoom(o)=\prod_{\varpi\in\qdPost(o)}\Bl(w(\varpi)).\]
\end{definition}

When a posting $F$ is fixed, the words post and aggregate also refer to the tables $F_\varpi$ and $\Lambda_l(F)$.

\begin{definition}[Copy]\label{pke-from-three-xors:quad:def:copy}
A \emph{copy} of a family of products $\rwP=(O,A,B,\rworg,\alpha,\beta)$ consists of a board with owners $O$; for some posts $\varpi\in\qdPost(o)$ a \emph{payload} $\qdsrc\varpi\in A_o\sqcup B_o$ whose window contains $w(\varpi)$; a finite set $\qdC$; windows $\qdOut(o,a,e)$ for $o\in O$, sides $a$ and $e\in\qdC$; and spaces $\rwRest(o)$, $\rwCof(o,l)$. For data $d$ let $d(\varpi)$ be the component of $d$ at $\qdsrc\varpi$, and $0$ if $\varpi$ has no payload. The copy \emph{is secure at $(s,\eps)$} if for each $o$ there are a set of keys $k$ and tables $\zeta_\varpi(k)$, $\varpi\in\qdPost(o)$, and $p_{o,a,e}(k)$ (the \emph{new factors}) such that, with $p_{o,a}=\sum_ep_{o,a,e}$ and $F_\varpi(k,d)=\zeta_\varpi(k)+d(\varpi)$:
\begin{description}[leftmargin=2em]
\item[\textup{(Copy-windows)}] $\zeta_\varpi(k)$ is blind to $w(\varpi)$ and $p_{o,a,e}(k)$ is blind to $\qdOut(o,a,e)$;
\item[\textup{(Copy-correct)}] for all valid data $d$, all $k$ and all valid postings $F$ with $F_\varpi=F_\varpi(k,d)$ for $\varpi\in\qdPost(o)$,
\[a_ob_o+p_{o,0}(k)\,p_{o,1}(k)\ \in\ \rwRest(o)+\sum_l\Lambda_l(F)\,\rwCof(o,l);\]
\item[\textup{(Copy-random)}] $(\zeta_\varpi(k))_{\varpi\in\qdPost(o)}\ind s\eps\Un(\qdRoom(o))$.
\end{description}
For $O'\subseteq O$ let $\qdMix(O')$ be the sum of the spaces $\Bl(\qdOut(o,0,e)\cap\qdOut(o',1,e'))$ over $o\ne o'$ in $O'$ and $e,e'\in\qdC$.
\end{definition}

A copy rewrites the product $a_ob_o$, up to $\rwRest(o)$ and multiples of the aggregates, as a product of two sums of new factors. These factors depend only on the key of $o$. The other owners can post any tables that are blind to their windows without violating (Copy-correct). In a secure copy, for $O'\subseteq O$ and keys $k_o$, $o\in O'$, the tables $\tilde p_{a,e}=\sum_{o\in O'}p_{o,a,e}(k_o)$ are the \emph{merged factors} over $O'$.

\begin{lemma}\label{pke-from-three-xors:quad:lem:posts}
Let a copy be secure at $(s,\eps)$.
\begin{enumerate}[label=(\alph*)]
\item The family $(F_\varpi(k,d))_{\varpi\in\qdPost(o)}$ depends on $d$ only through the components of origin $o$. For fixed $k$ it is a $1$-local function of $d$. If these components are blind to their windows, the family lies in $\qdRoom(o)$, and it is $\ind s\eps\Un(\qdRoom(o))$ for uniform $k$ and fixed components.
\item \emph{(Merging.)} Let $O'\subseteq O$, let $k_o$, $o\in O'$, be keys, let $\tilde p_{a,e}$ be the merged factors over $O'$ and put $\tilde p_a=\sum_e\tilde p_{a,e}$. Then $\tilde p_{a,e}$ is blind to every set that lies in $\qdOut(o,a,e)$ for all $o\in O'$. For valid $d$ and every valid posting $F$ with $F_\varpi=F_\varpi(k_o,d)$ for $o\in O'$, $\varpi\in\qdPost(o)$,
\[\sum_{o\in O'}a_ob_o+\tilde p_0\tilde p_1\ \in\ \qdMix(O')+\sum_{o\in O'}\rwRest(o)+\sum_l\Lambda_l(F)\sum_{o\in O'}\rwCof(o,l).\]
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Each bit is a bit of $\zeta_\varpi(k)$ plus at most one bit of $d$. The family $(d(\varpi))_\varpi$ lies in $\qdRoom(o)$, since $w(\varpi)$ lies in the window of the payload. Adding it is a $1$-local map that preserves the uniform distribution on $\qdRoom(o)$; use (Copy-random).

(b) We have $\tilde p_0\tilde p_1=\sum_op_{o,0}p_{o,1}+\sum_{o\ne o'}p_{o,0}p_{o',1}$, and the last sum lies in $\qdMix(O')$ by (Copy-windows) and~\eqref{pke-from-three-xors:quad:eq:prod}. Add (Copy-correct) over $o\in O'$.
\end{proof}

A mask will occur in unknown terms on many wires, and for each of them we need to write it as a different product. An opening does this for many pads at once.

\begin{definition}[Opening]\label{pke-from-three-xors:quad:def:open}
Let $\qdB$ (\emph{boxes}) and $\qdN$ be finite sets. An \emph{opening} of the boxes at the elements of $\qdN$ (we call them the \emph{names} of the opening; they need not be names in a signature) consists of a board with owners $\qdB$, a finite set $\qdC$, windows $D(\qdb)$ and $\qdFac(\qdb,\qdn,a,e)$, and spaces $\rwRest(\qdb,\qdn)$, $\rwCof(\qdb,\qdn,l)$. It \emph{is secure at $(s,\eps)$} if for each box $\qdb$ there are a set of keys $k$ and tables $K_\qdb(k)$ (the \emph{value} of the box), $\zeta_\varpi(k)$, $\varpi\in\qdPost(\qdb)$, and $f_{\qdb,\qdn,a,e}(k)$ such that, with $f_{\qdb,\qdn,a}=\sum_ef_{\qdb,\qdn,a,e}$:
\begin{description}[leftmargin=2em]
\item[\textup{(Open-windows)}] $K_\qdb(k)$ is blind to $D(\qdb)$, $\zeta_\varpi(k)$ is blind to $w(\varpi)$ and $f_{\qdb,\qdn,a,e}(k)$ is blind to $\qdFac(\qdb,\qdn,a,e)$;
\item[\textup{(Open-correct)}] for all $\qdn,k$ and all valid postings $F$ with $F_\varpi=\zeta_\varpi(k)$ for $\varpi\in\qdPost(\qdb)$,
\[K_\qdb(k)+f_{\qdb,\qdn,0}(k)\,f_{\qdb,\qdn,1}(k)\ \in\ \rwRest(\qdb,\qdn)+\sum_l\Lambda_l(F)\,\rwCof(\qdb,\qdn,l);\]
\item[\textup{(Open-random)}] $\bigl(K_\qdb(k),(\zeta_\varpi(k))_{\varpi\in\qdPost(\qdb)}\bigr)\ind s\eps\Un\bigl(\Bl(D(\qdb))\times\qdRoom(\qdb)\bigr)$.
\end{description}
\end{definition}

An opening rewrites the value of a box as one product for each name, up to a remainder and multiples of the aggregates. In contrast to the opening of a commitment, the value is still pseudorandom given the posts of the box. If a copy or an opening is secure at $(s,\eps)$, it is secure at $(s',\eps')$ for $s'\le s$ and $\eps'\ge\eps$.

The coefficient of an unknown term will be a known table times the value of a box. Opening the box rewrites this coefficient as a product, ready to be copied.

\begin{definition}[Unknown terms]\label{pke-from-three-xors:quad:def:debt}
Let an opening be given. A \emph{family of unknown terms} consists of finite sets $\qdD$ and $\qdC'$ and, for each $\qdd\in\qdD$, a box $\qdb(\qdd)$, a name $\qdn(\qdd)$ and windows $W(\qdd,h)$, $h\in\qdC'$. We write $\qdd$ for the pair $(\qdb(\qdd),\qdn(\qdd))$ as an argument of the objects $\qdFac,\rwRest,\rwCof,f$ of the opening, and put $\qdKn(\qdd)=\sum_h\Bl(W(\qdd,h))$. The family of products $\rwP(\qdD)$ has origins $\qdD$, left components $(\qdd,h,e)\in\qdD\times\qdC'\times\qdC$ with windows $W(\qdd,h)\cap\qdFac(\qdd,0,e)$, and right components $(\qdd,e)\in\qdD\times\qdC$ with windows $\qdFac(\qdd,1,e)$. If the opening is secure, tables $A_{\qdd,h}$ (the \emph{known tables}; $A_\qdd=\sum_hA_{\qdd,h}$) and keys $k=(k_\qdb)_\qdb$ define the data $d(A,k)$ with the components $A_{\qdd,h}\,f_{\qdd,0,e}(k_{\qdb(\qdd)})$ and $f_{\qdd,1,e}(k_{\qdb(\qdd)})$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:quad:lem:debts}
Let an opening and a copy of $\rwP(\qdD)$ be secure; the aggregates, posts and spaces of the copy are written with a prime. Let $A_{\qdd,h}$ be blind to $W(\qdd,h)$, let $k=(k_\qdb)_\qdb$ and $k'=(k'_\qdd)_\qdd$ be keys, $F_\varpi=\zeta_\varpi(k_\qdb)$ for $\varpi\in\qdPost(\qdb)$ and $F'_\varpi=F'_\varpi(k'_\qdd,d(A,k))$ for $\varpi\in\qdPost'(\qdd)$. Then $d(A,k)$, $F$ and $F'$ are valid, and for every $\qdD'\subseteq\qdD$, with the tables $\tilde p_0,\tilde p_1$ of Lemma~\ref{pke-from-three-xors:quad:lem:posts}(b) for $O'=\qdD'$, the table $\sum_{\qdd\in\qdD'}A_\qdd K_{\qdb(\qdd)}+\tilde p_0\tilde p_1$ lies in
\begin{multline*}
\qdMix'(\qdD')+\sum_{\qdd\in\qdD'}\bigl(\rwRest'(\qdd)+\qdKn(\qdd)\rwRest(\qdd)\bigr)\\+\sum_{l\in\qdL'}\Lambda_l(F')\sum_{\qdd\in\qdD'}\rwCof'(\qdd,l)+\sum_{l\in\qdL}\Lambda_l(F)\sum_{\qdd\in\qdD'}\qdKn(\qdd)\rwCof(\qdd,l).
\end{multline*}
\end{lemma}
\begin{proof}
Validity follows from (Open-windows), \eqref{pke-from-three-xors:quad:eq:prod} and Lemma~\ref{pke-from-three-xors:quad:lem:posts}(a). The two factors of the origin $\qdd$ are $A_\qdd f_{\qdd,0}$ and $f_{\qdd,1}$. Multiply (Open-correct) by $A_\qdd\in\qdKn(\qdd)$, add over $\qdd\in\qdD'$, and apply Lemma~\ref{pke-from-three-xors:quad:lem:posts}(b).
\end{proof}

\subsection{Copies from pads}\label{pke-from-three-xors:quad:sec:plan}

To open a sum of pads, we merge its products as in~\eqref{eq:merge}. We cut each product along the union of two sets. One of them, the product's own, makes the cross terms thin. The merged factors should still respect a cut, so the other set, $H$, is common to all the products.

A mask system $(\mathcal Y,\mathcal E,\Omega,\Pi)$ (Definition~\ref{pke-from-three-xors:pads:def:pad}) is fixed for this subsection and the next two. For $e=(\eta,\eta')\in\mathcal Y^2$, let $\Omega(e)=\Omega(\eta)\cap\Omega(\eta')$. 

\begin{lemma}[Merged pads]\label{pke-from-three-xors:quad:lem:merged}
Let the mask system have $(s,\eps)$-pads. Let $I$ be a finite set, $D\subseteq\alpha_i\subseteq X$ for $i\in I$, let $H,E\subseteq X$ be disjoint and $G(i,\eta)\subseteq E$ for $(i,\eta)\in I\times\mathcal Y$. Let $\mathcal F$ consist of the windows $D\cup\Pi(\vartheta)$, $\vartheta\in\mathcal E$, and
\[D\cup\bigl(\Omega(\eta)\cap\Omega(\eta')\cap(G(i',\eta')\setminus G(i,\eta))\bigr),\qquad(i,\eta)\ne(i',\eta').\]
There are a set of keys and, as functions of the key, tables $z_i$ blind to $\alpha_i$, $p_\eta$ blind to $D\cup(\Omega(\eta)\setminus(H\cup E))$ and $q_\eta$ blind to $D\cup(\Omega(\eta)\cap H)$ such that, with $z=\sum_iz_i$, $p=\sum_\eta p_\eta$, $q=\sum_\eta q_\eta$,
\[z+pq\in\Sp\mathcal F,\qquad q\in\sum_i\Bl(\alpha_i),\qquad(z_i)_i\ind s{|I|\eps}\Un\Bigl(\prod_i\Bl(\alpha_i)\Bigr).\]
\end{lemma}
\begin{proof}
For each $i$ take a single pad for $(\alpha_i,S_i)$, where $S_i(\eta)=H\cup G(i,\eta)$. The key consists of a key of this pad and a mask $\mu_i\in\Mk(\alpha_i)$ for each $i$. The tables $P_{i,\eta}$, $Q_{i,\eta}$ of the pad are blind to $\alpha_i\cup(\Omega(\eta)\setminus S_i(\eta))$ and to $\alpha_i\cup(\Omega(\eta)\cap S_i(\eta))$, respectively. Put $z_i=\mu_i+\sum_\eta P_{i,\eta}Q_{i,\eta}$, $p_\eta=\sum_iP_{i,\eta}$, $q_\eta=\sum_iQ_{i,\eta}$. The windows of $z_i,p_\eta,q_\eta$ and the claim on $q$ follow from $D\subseteq\alpha_i$ and $H\subseteq S_i(\eta)\subseteq H\cup E$.

The table $z+pq$ is the sum of the masks $\mu_i\in\Mk(\alpha_i)\subseteq\Mk(D)$ and of the products $P_{i,\eta}Q_{i',\eta'}$ with $(i,\eta)\ne(i',\eta')$. A coordinate in $G(i',\eta')\setminus G(i,\eta)$ lies in $E$, hence not in $H$, hence in $S_{i'}(\eta')$ and not in $S_i(\eta)$; so both factors are blind to the displayed window. The $z_i$ are independent and $z_i\ind s\eps\Un(\Bl(\alpha_i))$; apply Lemma~\ref{pke-from-three-xors:prelim:lem:replace}.
\end{proof}

A copy opens two sums of pads and multiplies the results. It needs five disjoint sets of coordinates. Of these, two are for the sides of the new cut, another two separate the products within the left pads and within the right pads, and the last one separates copies that will be merged later.

\begin{definition}[Target, code]\label{pke-from-three-xors:quad:def:target}\label{pke-from-three-xors:quad:def:code}
A \emph{target} consists of \emph{primary sets} $T^0(\tau),T^1(\tau)\subseteq X$ for $\tau$ in a set of \emph{primary names}, sets $E_0,E_1,E_2\subseteq X$, and sets $g_r(n)\subseteq E_r$ for $r\in\{0,1,2\}$ and $n$ in a set of \emph{auxiliary names}, such that for each $\tau$ the five sets $T^0(\tau),T^1(\tau),E_0,E_1,E_2$ are pairwise disjoint. Put
\[M^0(\tau,n)=T^0(\tau)\cup(E_0\setminus g_0(n)),\qquad M^1(\tau,n)=T^1(\tau)\cup g_0(n).\]
A \emph{code} in a signature consists of a partition $q$, four different parts $i_{\mathrm h}$ (the \emph{primary part}), $i_0,i_1,i_2$ and region codes $c_{\mathrm h},c_0,c_1,c_2$, not necessarily different. Its \emph{pool} is the set of the literals whose source is $q$ or one of these region codes. In a set system, the \emph{target of the code} has $\mathcal H^{\mathcal A}$ as both sets of names and
\[T^a(y)=\set{(+,q,i_{\mathrm h})}\cap S^{\qdsg a}_{c_{\mathrm h}}(y),\qquad E_r=\set{(+,q,i_r)},\qquad g_r(y)=E_r\cap S^+_{c_r}(y).\]
\end{definition}

The target of a code is a target by Lemma~\ref{pke-from-three-xors:pads:lem:system}(a). The four sets $M^0(\tau,n)$, $M^1(\tau,n)$, $E_1$, $E_2$ are pairwise disjoint in every target. The copy of a plan, defined next, has new factors whose windows on the left and on the right contain the intersection of a set $\Omega(e)$ with $T^0(\tau)$ and with $T^1(\tau)$, respectively. Products to be merged later are separated by the set $E_0$, and the products of the pads on the left and on the right are separated by $E_1,E_2$.

\begin{definition}[Plan]\label{pke-from-three-xors:quad:def:plan}
A \emph{plan} for a family of products $\rwP$ gives each origin $o$ a class $\rwcl(o)$ in a finite set $C$, a set $D_o$ that lies in the windows of all components of $o$, a target, a primary name $\tau_o$ and an auxiliary name $n_o$ (the \emph{origin name}), and it gives each pair $(i,\eta)\in(A\sqcup B)\times\mathcal Y$ an auxiliary name $n(i,\eta)$ (a \emph{pad name}) of the target of $\rworg i$.

Write $M^a_o=M^a(\tau_o,n_o)$; the sets $E_r,g_r$ below are those of the target of $o$. Let $\mathcal F_1(o)$ be the family $\mathcal F$ of Lemma~\ref{pke-from-three-xors:quad:lem:merged}, which depends on $I,D,G$ only, for $I=A_o$, $D=D_o$ and $G(i,\eta)=g_1(n(i,\eta))$, and $\mathcal F_2(o)$ the one for $I=B_o$, $D=D_o$ and $G(j,\eta)=g_2(n(j,\eta))$. The \emph{copy of the plan} consists of the following.
\begin{itemize}
\item Aggregates $C\times\{0,1\}$. Posts $\qdPost(o)=A_o\sqcup B_o$; each post is its own payload and has the window of this component; the aggregate is $(\rwcl(o),0)$ on $A_o$ and $(\rwcl(o),1)$ on $B_o$.
\item $\qdC=\mathcal Y^2$ and $\qdOut(o,a,e)=D_o\cup(\Omega(e)\cap M^a_o)$.
\item $\rwCof(o,(\rwcl(o),0))=\rwRight(o)$, $\rwCof(o,(\rwcl(o),1))=\rwLeft(o)$, and $\rwCof(o,l)=0$ at the aggregates of other classes.
\item $\rwRest(o)$ is the sum of the spaces $\Bl(W)$ over the windows
\begin{description}[leftmargin=2em]
\item[\textup{(Plan-cross)}] $\alpha(i)\cap\beta(j)$, where one of $i\in A$, $j\in B$ has origin $o$ and the other has an origin $o'\ne o$ with $\rwcl(o')=\rwcl(o)$;
\item[\textup{(Plan-left)}] $W'\cap\beta(j)$ with $W'\in\mathcal F_1(o)$, $j\in B_o$;
\item[\textup{(Plan-right)}] $(D_o\cup(\Omega(\eta)\cap E_2))\cap W'\cap\alpha(i)$ with $\eta\in\mathcal Y$, $W'\in\mathcal F_2(o)$, $i\in A_o$.
\end{description}
\end{itemize}
\end{definition}

\begin{lemma}\label{pke-from-three-xors:quad:lem:plan}
If the mask system has $(s,\eps)$-pads and $|A_o|,|B_o|\le N$ for all $o$, the copy of a plan is secure at $(s,2N\eps)$. In any case the window $\qdOut(o,a,e)$ contains $D_o\cup(\Omega(e)\cap T^a(\tau_o))$.
\end{lemma}
\begin{proof}
Fix $o$. Apply Lemma~\ref{pke-from-three-xors:quad:lem:merged} twice with $H=M^1_o$: for $I=A_o$, $\alpha_i=\alpha(i)$, $E=E_1$, which gives $z_{1,i},p_{1,\eta},q_{1,\eta}$, and for $I=B_o$ with the windows $\beta(j)$ and $E=E_2$, which gives $z_{2,j},p_{2,\eta},q_{2,\eta}$. The key is the pair of keys. Put $\zeta_i=z_{1,i}$, $\zeta_j=z_{2,j}$ and, for $e=(\eta,\eta')$, $p_{o,0,e}=p_{1,\eta}\,p_{2,\eta'}$, $p_{o,1,e}=q_{1,\eta}\,q_{2,\eta'}$; so $p_{o,0}=p_1p_2$ and $p_{o,1}=q_1q_2$.

(Copy-windows) As $M^0_o$ is disjoint from $H\cup E_1$ and from $H\cup E_2$, both $p_{1,\eta}$ and $p_{2,\eta'}$ are blind to $D_o\cup(\Omega(e)\cap M^0_o)$. Both $q_{1,\eta}$ and $q_{2,\eta'}$ are blind to $D_o\cup(\Omega(e)\cap H)$.

(Copy-correct) Let $\Lambda_0,\Lambda_1$ be the values of the two aggregates of the class of $o$, and $\Phi_0,\Phi_1$ the sums of their posts with owners other than $o$. We have $\Lambda_0=z_1+a_o+\Phi_0$ and $\Lambda_1=z_2+b_o+\Phi_1$. With $r_\iota=z_\iota+p_\iota q_\iota\in\Sp\mathcal F_\iota(o)$ this gives
\[\Lambda_0b_o+\Lambda_1z_1=a_ob_o+\Phi_0b_o+\Phi_1z_1+z_1z_2,\qquad z_1z_2=r_1z_2+p_1r_2q_1+(p_1p_2)(q_1q_2).\]
Here $b_o,z_2\in\rwRight(o)$ and $z_1,q_1\in\rwLeft(o)$. By~\eqref{pke-from-three-xors:quad:eq:prod}, $\Phi_0b_o$ and $\Phi_1z_1$ lie on the windows (Plan-cross) and $r_1z_2$ lies on the windows (Plan-left). As $E_2$ is disjoint from $H\cup E_1$, the table $p_{1,\eta}$ is blind to $D_o\cup(\Omega(\eta)\cap E_2)$, so $p_1r_2q_1$ lies on the windows (Plan-right).

(Copy-random) The two families are independent; use Lemma~\ref{pke-from-three-xors:prelim:lem:replace}.

The last claim holds as $T^a(\tau_o)\subseteq M^a_o$.
\end{proof}

The desired cut cannot always be reached in one copy, so we sometimes pass through another cut on the way.

\begin{lemma}[Copy of a copy]\label{pke-from-three-xors:quad:lem:comp}
Let a copy of $\rwP$, windows $w(o,a,e)\subseteq\qdOut(o,a,e)$ and a copy of $\rwP'=\rwP[O,\qdC,w]$, whose objects are written with a prime, be given. Consider the following copy of $\rwP$: aggregates $\qdL\sqcup\qdL'$ and posts $\qdPost(o)\sqcup\qdPost'(o)$ with their windows and aggregates, where the posts in $\qdPost(o)$ keep their payloads and those in $\qdPost'(o)$ have none; $\qdC'$ and $\qdOut'$; the spaces $\rwRest(o)+\rwRest'(o)$, and $\rwCof(o,l)$ on $\qdL$ and $\rwCof'(o,l)$ on $\qdL'$. It is secure at $(s,\eps+\eps')$ if the given copies are secure at $(s,\eps)$ and $(s,\eps')$.
\end{lemma}
\begin{proof}
The key of $o$ is a pair $(k,k')$. Let $d'(k)$ be the data of $\rwP'$ with the components $p_{o,a,e}(k)$ at the origin $o$ and $0$ elsewhere; they are valid, and the factors of $o$ are $p_{o,0}(k),p_{o,1}(k)$. Take the tables $\zeta_\varpi(k)$ for the posts in $\qdPost(o)$, the tables $F'_\varpi(k',d'(k))$ for the posts in $\qdPost'(o)$, and the new factors $p'_{o,a,e}(k')$. Condition (Copy-windows) follows from Lemma~\ref{pke-from-three-xors:quad:lem:posts}(a). A valid posting is a pair of valid postings; add (Copy-correct) of the first copy at $d$ and of the second at $d'(k)$. Condition (Copy-random) follows from Lemma~\ref{pke-from-three-xors:quad:lem:posts}(a) for each fixed $k$ and Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(g).
\end{proof}

\subsection{Openings from pads}\label{pke-from-three-xors:quad:sec:open}

Lemma~\ref{pke-from-three-xors:quad:lem:merged} opens a pad at one cut. How do we open it at many and keep the number of aggregates constant? It does not work to copy its product once for each name and put all the copies in one class. The cross terms (Plan-cross) would multiply the left factor of this product by its own right factor and would not be thin. We copy the product along a binary tree instead, and the two copies of each product go into different classes.

Let $\F^{\le M}$ be the set of bit strings of length at most $M$, and let $\emptyset$ be the empty string. A \emph{step} is a pair $(\upsilon,\delta)$ of a string of length below $M$ and a bit. In the complete binary tree of depth $M$, it is the edge from $\upsilon$ to $\upsilon\delta$. There are fewer than $2^{M+1}$ strings and fewer than $2^{M+1}$ steps.

\begin{definition}[Opening along strings]\label{pke-from-three-xors:quad:def:rename}
Let the following be given: windows $D(\qdb)$ and a map $\qdkind$ from $\qdB$ to a finite set of \emph{kinds}; two targets with common sets of names, numbered by $\Z/2$, so that a number selects one of them by its parity; primary names $\tau(\qdb,\upsilon)$ for $\qdb\in\qdB$, $\upsilon\in\F^{\le M}$; auxiliary names $n_0$ and $n(e,\eta)$ for $e\in\mathcal Y^2$, $\eta\in\mathcal Y$; and a map $\qdstr\colon\qdN\to\F^{\le M}$. With the sets $T^a_\iota$ of the target $\iota$ put
\[\qdWin(\qdb,\upsilon,a,e)=D(\qdb)\cup\bigl(\Omega(e)\cap T^a_{|\upsilon|}(\tau(\qdb,\upsilon))\bigr).\]
Let $O$ be the set of the triples $o=(\qdb,\upsilon,\delta)$ of a box and a step, and $\rwP=\rwP[O,\mathcal Y^2,w]$ with $w(o,a,e)=\qdWin(\qdb,\upsilon,a,e)$. Take the plan that gives $o$ the class $(\qdkind\qdb,\delta)$, the set $D(\qdb)$, the target $|\upsilon|+1$, the primary name $\tau(\qdb,\upsilon\delta)$ and the origin name $n_0$, and gives $((o,e),\eta)$ the pad name $n(e,\eta)$ on both sides. Let $\mathcal F(\qdb)$ be the family of Lemma~\ref{pke-from-three-xors:quad:lem:merged} for $|I|=1$, $D=D(\qdb)$ and $G(\eta)=g_1(n((\eta,\eta),\eta))$ in the target $0$.

The \emph{opening along strings} has the board of the copy of the plan, where $\qdb$ owns the posts of all $(\qdb,\upsilon,\delta)$, the set $\qdC=\mathcal Y^2$, the windows $D(\qdb)$, and, with sums over all steps,
\begin{gather*}
\qdFac(\qdb,\qdn,a,e)=\qdWin(\qdb,\qdstr\qdn,a,e),\\
\rwRest(\qdb,\qdn)=\Sp\mathcal F(\qdb)+\sum_{(\upsilon,\delta)}\rwRest(\qdb,\upsilon,\delta),\qquad\rwCof(\qdb,\qdn,l)=\sum_{(\upsilon,\delta)}\rwCof((\qdb,\upsilon,\delta),l).
\end{gather*}
The classes are all pairs of a kind and a bit, so the aggregates are the triples $(\varkappa,\delta,a)$ of a kind, a bit and a side.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:quad:lem:rename}
If the mask system has $(s,\eps)$-pads, the opening along strings is secure at $(s,(1+2^{M+2}|\mathcal Y|^2)\eps)$. A box owns at most $2^{M+2}|\mathcal Y|^2$ posts.
\end{lemma}
\begin{proof}
Fix $\qdb$. The key consists of a key $k_*$ of Lemma~\ref{pke-from-three-xors:quad:lem:merged} for $|I|=1$, $\alpha=D=D(\qdb)$, $H=T^1_0(\tau(\qdb,\emptyset))$, the set $E_1$ of the target $0$ and $G$ as above, and of a key $k_{\upsilon,\delta}$ of the origin $(\qdb,\upsilon,\delta)$ for each step (Lemma~\ref{pke-from-three-xors:quad:lem:plan} with $N=|\mathcal Y|^2$). Put $K_\qdb=z$. Define tables $f_{\upsilon,a,e}$ by $f_{\emptyset,0,(\eta,\eta)}=p_\eta$, $f_{\emptyset,1,(\eta,\eta)}=q_\eta$, $f_{\emptyset,a,e}=0$ off the diagonal, and $f_{\upsilon\delta,a,e}=p_{(\qdb,\upsilon,\delta),a,e}(k_{\upsilon,\delta})$.

The table $f_{\upsilon,a,e}$ is blind to $\qdWin(\qdb,\upsilon,a,e)$: for $\upsilon=\emptyset$ since $T_0^0(\tau(\qdb,\emptyset))$ is disjoint from $H\cup E_1$, and otherwise by the last claim of Lemma~\ref{pke-from-three-xors:quad:lem:plan}. So the data $d$ of $\rwP$ with the components $f_{\upsilon,a,e}$ at the origins $(\qdb,\upsilon,\delta)$ and $0$ at the origins of other boxes are valid. Put $\zeta_\varpi=F_\varpi(k_{\upsilon,\delta},d)$ for the posts of $(\qdb,\upsilon,\delta)$ and $f_{\qdb,\qdn,a,e}=f_{\qdstr\qdn,a,e}$. This gives (Open-windows).

(Open-correct) We have $K_\qdb+f_{\emptyset,0}f_{\emptyset,1}=z+pq\in\Sp\mathcal F(\qdb)$, and (Copy-correct) at $o=(\qdb,\upsilon,\delta)$ says that $f_{\upsilon,0}f_{\upsilon,1}+f_{\upsilon\delta,0}f_{\upsilon\delta,1}$ lies in $\rwRest(o)+\sum_l\Lambda_l(F)\rwCof(o,l)$. Add these relations over the steps for which $\upsilon\delta$ is a prefix of $\qdstr\qdn$.

(Open-random) Give $k_*$ the rank $0$ and $k_{\upsilon,\delta}$ the rank $|\upsilon|+1$. By Lemma~\ref{pke-from-three-xors:quad:lem:posts}(a) the posts of $(\qdb,\upsilon,\delta)$ depend only on $k_{\upsilon,\delta}$ and the tables $f_{\upsilon,a,e}$, which depend only on one key, of rank $|\upsilon|$; and for fixed values of the other keys they are $\ind s{2|\mathcal Y|^2\eps}$ uniform. The table $K_\qdb$ depends only on $k_*$. Apply Lemma~\ref{pke-from-three-xors:prelim:lem:tri}.
\end{proof}

Looking ahead to Section~\ref{pke-from-three-xors:sec:lanes}, we will also need to put several openings, or several sharings, side by side.

\begin{lemma}[Disjoint unions]\label{pke-from-three-xors:quad:lem:glue}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $\qdB=\bigsqcup_\iota\qdB_\iota$, and for each $\iota$ let an opening of the boxes $\qdB_\iota$ at the names $\qdN$ be given, all with the same set $\qdC$. Take the disjoint union of the boards, keep all windows and spaces, and put $\rwCof(\qdb,\qdn,l)=0$ if $\qdb\in\qdB_\iota$ and $l$ is an aggregate of another opening. This opening of $\qdB$ is secure at $(s,\eps)$ if the given ones are.
\item Let $O=\bigsqcup_{\iota\in[N]}O_\iota$, let $\rwP_\iota$ be the part of $\rwP$ with origins in $O_\iota$, and let a sharing of each $\rwP_\iota$ be given. Take the disjoint unions of the sets of aggregates and of shares, keep all origins, sides, windows and spaces, and put $\rwCof(o,l)=0$ if $o\in O_\iota$ and $l$ is an aggregate of another sharing. This sharing of $\rwP$ is secure at $(s,N\eps)$ if the given ones are secure at $(s,\eps)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Keep all keys and tables. A valid posting restricts to a valid posting of each board, with the same values of the aggregates.

(b) Take the realizations with independent coins and apply them to the restrictions of the data. The conditions (Sh-windows), (Sh-correct) and data-independence are inherited. For (Sh-private) take independent ideal families and apply Lemma~\ref{pke-from-three-xors:prelim:lem:replace}.
\end{proof}

\subsection{Terms of bounded width in the windows}\label{pke-from-three-xors:quad:sec:terms}

The remainders of these tools are sure to be thin if each of their windows contains the set of a short consistent term. We count literals to check this.

Fix a set system on $X$. We use pools, $(\Own,c)$-terms and the relation ``$(\Own,c)$-large in $U$'' of Definition~\ref{pke-from-three-xors:pads:def:fresh}. A window is \emph{$(\Own,c)$-large} if it is $(\Own,c)$-large in $X$, or equivalently if it contains $\set L$ for an $(\Own,c)$-term $L$. All counts below follow from Lemma~\ref{pke-from-three-xors:pads:lem:fresh}, restated here as three rules. The window, the pool and the number may always be enlarged.
\begin{description}[leftmargin=2em]
\item[\textup{(Intersection)}] If $W$ is $(\Own,c)$-large in $U$, $W'$ is $(\Own',c')$-large in $U$ and the pools are non-conflicting, then $W\cap W'$ is $(\Own\cup\Own',c+c')$-large in $U$. Pools without a common source are non-conflicting. For any $\Own,\Own'$, the pools $\Own|\lambda$ and $\Own'|\lambda$ are non-conflicting.
\item[\textup{(Node)}] If $W$ is $(\Own,c)$-large in $U$ and $W'\supseteq U\cap\set\nu$ for a node $\nu$, then $W\cap W'$ is $(\Own,c+1)$-large in $U$.
\item[\textup{(Transitivity)}] If $W$ is $(\Own,c)$-large, $W'$ is $(\Own',c')$-large in $W$ and the pools are non-conflicting, then $W'$ is $(\Own\cup\Own',c+c')$-large.
\end{description}

\begin{definition}\label{pke-from-three-xors:quad:def:short}
Let $U\subseteq X$, let $\Own$ be a pool and $\lambda_0,\lambda_1$ labels.
\begin{itemize}
\item A mask system is \emph{node-based in $U$} if every $\Omega(\eta)$ and every $\Pi(\vartheta)$ contains $U\cap\set\nu$ for some node $\nu$.
\item A target is \emph{$\Own$-large in $U$} if each $E_r$ is $(\Own,1)$-large in $U$ and each $g_r(n')\setminus g_r(n)$, $n\ne n'$, is $(\Own,3)$-large in $U$. In these two notions we omit ``in $U$'' for $U=X$.
\item A target is \emph{signed} for $(\Own,\lambda_0,\lambda_1)$ if it is $\Own$-large, each $T^a(\tau)$ is $(\Own|\lambda_a,2)$-large, and $T^0(\tau)\cap T^1(\tau')$ is $(\Own,3)$-large for $\tau\ne\tau'$.
\item A label $\lambda$ \emph{fits} a code \emph{with the sign $\sigma$} if $\lambda^4(q)=i_{\mathrm h}$ and $\lambda^2(c_{\mathrm h},j,\chi)=\sigma$ for $j=\lambda^1(c_{\mathrm h})$ and all chunks $\chi$.
\end{itemize}
\end{definition}

\begin{lemma}\label{pke-from-three-xors:quad:lem:code}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\Tr_{d_2}(J)$ is node-based, and $\Tr_{d_1}(J)$ is node-based in the zone $X_1$.
\item Let $\Own$ be the pool of a code. Its target is $\Own$-large, and $T^0(\tau)\cap T^1(\tau')$ is $(\Own,3)$-large for $\tau\ne\tau'$. If $\lambda$ fits the code with the sign $\qdsg a$, then $T^a(\tau)$ is $(\Own|\lambda,2)$-large. So the target is signed for $(\Own,\lambda_0,\lambda_1)$ if $\lambda_a$ fits the code with the sign $\qdsg a$ for $a=0,1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We have $\Omega(\nu,\iota)=\set\nu$, and $\pi(\nu)$ equals $\set\nu$ at depth $d_2$ and $X_1\cap\set\nu$ at depth $d_1$ (Lemma~\ref{pke-from-three-xors:pads:lem:system}(b)).

(b) The set $E_r$ is the set of one literal. The sets $g_r(n')\setminus g_r(n)=E_r\cap S^+_{c_r}(n')\cap S^-_{c_r}(n)$ and $T^0(\tau)\cap T^1(\tau')$ contain the set of a literal of $q$ and a consistent pair of literals of one region code, by Lemma~\ref{pke-from-three-xors:pads:lem:system}(a),(c). For the third claim let $j=\lambda^1(c_{\mathrm h})$. The label $\lambda$ satisfies the literals $(+,q,i_{\mathrm h})$ and $(\qdsg a,c_{\mathrm h},j,\tau_j)$, and the set of this pair lies in $T^a(\tau)$ by Lemma~\ref{pke-from-three-xors:pads:lem:system}(c).
\end{proof}

\begin{lemma}[Windows of a plan]\label{pke-from-three-xors:quad:lem:planterms}
Let the mask system be node-based in $U$.
\begin{enumerate}[label=(\alph*)]
\item In Lemma~\ref{pke-from-three-xors:quad:lem:merged} let $E=E_r$ and $G(i,\eta)=g_r(n(i,\eta))$ for a target that is $\Own$-large in $U$ and an injective map $n$. Then $E\cap W'$ is $(\Own,5)$-large in $U$ for all $W'\in\mathcal F$.
\item Let the target of the origin $o$ of a plan be $\Own$-large in $U$, and let the pad names be injective on $A_o\times\mathcal Y$ and on $B_o\times\mathcal Y$. Then $\rwRest(o)$ lies on the windows \textup{(Plan-cross)} and the windows $W'\cap W''$, where $W''$ is the window of a component of $o$ and $W'$ is $(\Own,6)$-large in $U$.
\item Let all origins in $O'$ have the same target, which is $\Own$-large in $U$, and pairwise different origin names. Then $\qdMix(O')$ lies on windows that are $(\Own,7)$-large in $U$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $W'\supseteq\Pi(\vartheta)$, apply (Node) to $E$; this uses two literals. Otherwise $E\cap W'$ contains $\Omega(\eta)\cap\Omega(\eta')\cap(g_r(n')\setminus g_r(n))$ with $n\ne n'$; this uses $3+2$ literals.

(b) For (Plan-left) use (a). In (Plan-right) the set $(D_o\cup(\Omega(\eta)\cap E_2))\cap W'$ contains $\Omega(\eta)\cap(E_2\cap W')$; use (a) and (Node).

(c) The set $\qdOut(o,0,e)\cap\qdOut(o',1,e')$ contains $\Omega(e)\cap\Omega(e')\cap(g_0(n_{o'})\setminus g_0(n_o))$; this uses $3+4$ literals.
\end{proof}

\begin{lemma}[Windows of the opening along strings]\label{pke-from-three-xors:quad:lem:renameterms}
Let the mask system be node-based, let the target $\iota$ be signed for $(\Own_\iota,\lambda_0,\lambda_1)$, $\iota\in\Z/2$, where $\Own_0$ and $\Own_1$ are non-conflicting, and let the maps $(\qdb,\upsilon)\mapsto\tau(\qdb,\upsilon)$ and $(e,\eta)\mapsto n(e,\eta)$ be injective. Put $\Own=\Own_0\cup\Own_1$.
\begin{enumerate}[label=(\alph*)]
\item $\qdWin(\qdb,\upsilon,a,e)$ contains $D(\qdb)$ and is $(\Own_{|\upsilon|}|\lambda_a,4)$-large.
\item $\qdWin(\qdb,\upsilon,0,e)\cap\qdWin(\qdb',\upsilon',1,e')$ is $(\Own,8)$-large if $(\qdb,\upsilon)\ne(\qdb',\upsilon')$.
\item $\rwRest(\qdb,\qdn)$ lies on $(\Own,10)$-large windows.
\item The posts of the aggregate $(\varkappa,\delta,a)$ have windows $\qdWin(\qdb,\upsilon,a,e)$ with $\qdkind\qdb=\varkappa$. The space $\rwCof(\qdb,\qdn,(\varkappa,\delta,a))$ is zero unless $\varkappa=\qdkind\qdb$, and it lies on the windows $\qdWin(\qdb,\upsilon,\bar a,e)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Use (Node) twice.

(b) If $|\upsilon|\equiv|\upsilon'|\pmod2$, the two primary names are different names in the same target; this uses $3+4$ literals. Otherwise use (a) and (Intersection).

(c) For $\mathcal F(\qdb)$ use Lemma~\ref{pke-from-three-xors:quad:lem:planterms}(a), as $\eta\mapsto n((\eta,\eta),\eta)$ is injective. For $\rwRest(\qdb,\upsilon,\delta)$ use Lemma~\ref{pke-from-three-xors:quad:lem:planterms}(b). Two different origins of the same class have the same bit $\delta$, so they differ in $(\qdb,\upsilon)$, and (b) applies to the windows (Plan-cross). In the other windows $W'$ is $(\Own_{|\upsilon|+1},6)$-large and $W''$ is $(\Own_{|\upsilon|},4)$-large; use (Intersection).

(d) This restates Definition~\ref{pke-from-three-xors:quad:def:plan}.
\end{proof}

\subsection{Quadratic generators}\label{pke-from-three-xors:quad:sec:law}

We now define the quadratic generator.

\begin{definition}[Quadratic generator]\label{pke-from-three-xors:quad:def:law}
Let $\qdTy$ be a finite set of \emph{types} and $\qdRo=\{\circ\}\sqcup(\qdTy\times\{0,1\})$ the set of \emph{roles}. A \emph{quadratic generator} consists of a finite set $\Gamma$ of \emph{components}, a map $\qdrole\colon\Gamma\to\qdRo$ and windows $w(\gamma)\subseteq X$. For a family $Y=(Y_\gamma)_{\gamma\in\Gamma}$ in a commutative ring, the \emph{role sums} and the \emph{value} are
\[Y_\varrho=\sum_{\qdrole\gamma=\varrho}Y_\gamma\quad(\varrho\in\qdRo),\qquad\qdG(Y)=Y_\circ+\sum_{t\in\qdTy}Y_{t,0}\,Y_{t,1}.\]
The quadratic generator \emph{is secure on $D\subseteq X$ at $(s,\eps)$} if $\qdG(Y)\ind s\eps\Un(\Bl(D))$ for independent uniform $Y_\gamma\in\Bl(D\cup w(\gamma))$. It \emph{is secure} if it is secure on $\emptyset$. For spaces $\qdW=(\qdW_\varrho)_{\varrho\in\qdRo}$ let $\qdG[\qdW]$ be the random table $Y_\circ+\sum_tY_{t,0}Y_{t,1}$ with independent uniform $Y_\varrho\in\qdW_\varrho$.
\end{definition}

The map $\qdG$ commutes with ring homomorphisms. As a special case, the value of the table $\qdG(Y)$ at a point is $\qdG$ of the values of the $Y_\gamma$ at this point. A consequence is that $\qdG(Y)$ is $1$-local in each argument $Y_\gamma$ when the others are fixed. Another is that this table is blind to $D$ if all $Y_\gamma$ are. If all windows have enough elements, a secure quadratic generator can be made into a pseudorandom generator of degree at most $2$ over $\F$ (Lemma~\ref{pke-from-three-xors:block:lem:gen}).

\begin{lemma}\label{pke-from-three-xors:quad:lem:restrict}\label{pke-from-three-xors:quad:lem:words}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item A quadratic generator that is secure at $(s,\eps)$ is secure on every $D\subseteq X$ at $(s,\eps)$.
\item Let $\qdW_\varrho=\sum_{\qdrole\gamma=\varrho}\Bl(w(\gamma))$. The quadratic generator is secure at $(s,\eps)$ if and only if $\qdG[\qdW]\ind s\eps\Un(\Tab)$.
\item Let $\qdW_\varrho$ be any spaces and $\qdW'_\varrho=\qdW_\varrho+\Bl(X)$, where $\Bl(X)=\{0,1\}$ is the space of constant tables. If $\qdW'_\varrho\subseteq\qdW_\circ$ for all $\varrho$, then $\qdG[\qdW']$ and $\qdG[\qdW]$ have the same distribution.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The map that sends a table $f$ to $x\mapsto f(x[D\leftarrow0])$ is a projection and a ring homomorphism, and it maps $\Bl(W)$ onto $\Bl(D\cup W)$ (Lemma~\ref{pke-from-three-xors:prelim:lem:tab}). Apply it to both sides and use Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(a).

(b) The linear map $(Y_\gamma)_\gamma\mapsto(Y_\varrho)_\varrho$ is onto $\prod_\varrho\qdW_\varrho$.

(c) Write the role sums as $Y_\varrho+\theta_\varrho$ with uniform $Y_\varrho\in\qdW_\varrho$ and uniform constants $\theta_\varrho$. The value changes by $\theta_\circ+\sum_t(\theta_{t,1}Y_{t,0}+\theta_{t,0}Y_{t,1}+\theta_{t,0}\theta_{t,1})$, which lies in $\qdW_\circ$, does not depend on $Y_\circ$, and is absorbed by $Y_\circ$.
\end{proof}

\subsection{The reduction}\label{pke-from-three-xors:quad:sec:abstract}

We add two refinements to the reduction of Section~\ref{sec:reduction}.

First, the circuit is the gate system of Section~\ref{pke-from-three-xors:hint:sec:carry}. An input wire belongs to a pair of hidden bits and carries their product. Each table to be decrypted is an item. An item has its own gates, and it has four ciphertexts, one for each value of its two bits.

Second, a thin table is a sum of tables with different windows, so every mask $K_{u,a}$ is a sum of pads. The pads in the sum are the values of the boxes $(u,a,e)$, and one more box has the value $K_*$. The coefficient $A_u$ has a summand for each box whose value is multiplied by a form that reads the wire $u$. The box and the wire, taken as a pair, are what we call an unknown term. The definition lists the possible pairs.

Generalized hint problems, forms, gate systems and selection tables are as in Definitions~\ref{pke-from-three-xors:prelim:def:planted}, \ref{pke-from-three-xors:hint:def:form}, \ref{pke-from-three-xors:hint:def:gates} and~\ref{pke-from-three-xors:hint:def:carry}. Pairs of bits are written $\hib b=(b_1,b_2)$. 

\begin{definition}[Setting]\label{pke-from-three-xors:quad:def:setting}
Let $V$ and $\qdC\ne\emptyset$ be finite sets and $\hiJ$ a gate system. The items are the triples $i=(\hib v,a,e)\in\hiI=V^2\times\{0,1\}\times\qdC$, with the pair $\hib v(i)=\hib v$ and the \emph{side} $a$. The wires are $\hiW=V^2\sqcup(\hiI\times\hiJ)$, the input wires and the gates. The \emph{boxes} are the triples $(u,a,e)\in\hiW\times\{0,1\}\times\qdC$, among them the items, and one more box $*$; they form the set $\qdB$. The \emph{partners} of $(u,a,e)$ are the boxes $(u,\bar a,h)$, $h\in\qdC$. The \emph{unknown terms} are the following pairs $\qdd=(\qdb,u)$ of a box and a wire:
\begin{description}[leftmargin=2em]
\item[(On-input)] $u\in V^2$, and $\qdb$ is $*$, an item, or a box $(g,0,e)$ with a gate $g$;
\item[(Item-gate)] $u$ is a gate, $\qdb$ is an item, and $i(u)$ is a partner of $\qdb$;
\item[(Gate-gate)] $u$ is a gate and $\qdb=(g,1,e)$ with a gate $g$, $i(u)=i(g)$ and $\rk u<\rk g$.
\end{description}
Let $\qdD$ be the set of unknown terms and $\qdD_u$ the set of unknown terms on the wire $u$. The \emph{sectors} are three symbols $\pi\in\{\mathrm{in},0,1\}$. The sector $\qdpl u$ of a wire is $\mathrm{in}$ for an input wire and the side of $i(u)$ for a gate.

A \emph{setting} consists of the following.
\begin{itemize}
\item Windows $w(i)$ for items and $W(u,a,e)$ for $(u,a,e)\in\hiW\times\{0,1\}\times\qdC$. They define $w_u=X$ for $u\in V^2$, $w_g=w(i(g))$ for gates, the windows of boxes
\[D(*)=\emptyset,\qquad D(i)=w(i),\qquad D(g,0,e)=w_g\cap W(g,0,e),\qquad D(g,1,e)=W(g,1,e),\]
and, for $h\in\qdC$, the windows $W(\qdd,h)=D(u',\bar a,h)$ if the box of $\qdd$ is $(u',a,e)$, and $W(\qdd,h)=X$ if it is $*$.
\item An opening $\mathbf O$ of the boxes at the names $\hiW$ with the windows $D(\qdb)$. So $\qdD$ is a family of unknown terms with $\qdb(\qdd)=\qdb$, $\qdn(\qdd)=u$ and $\qdC'=\qdC$.
\item A copy $\mathbf N$ of $\rwP(\qdD)$, a sharing $\mathbf S$ of $\rwP^{\mathrm{in}}=\rwP[V^2,\qdC,W]$ with shares $\rwSh$, and a copy $\mathbf C$ of the family $\rwP^{\mathrm{sh}}$ that has origins $\rwSh$ and for each $z$ one left component with the window $W_0(z)$ and one right component with the window $W_1(z)$. The factors of $\mathbf O$, $\mathbf N$ and $\mathbf C$ are indexed by $\qdC$. Let $\rwSh_{\hib v,\varsigma}$ be the set of the shares with origin $\hib v$ and side $\varsigma\in\F$ (the side of a share, Definition~\ref{pke-from-three-xors:rows:def:share}), and let $\qdL$ be the disjoint union of the four sets of aggregates.
\item A space $\mathcal U$ and spaces $\Xi_l$, $l\in\qdL$.
\end{itemize}
The \emph{types} of the setting are the sectors and the aggregates, and its spaces of role sums are $\qdW_\circ=\mathcal U$, $\qdW_{\pi,a}=\sum_{\qdpl u=\pi}\sum_e\Bl(D(u,a,e))$ for a sector $\pi$, and $\qdW_{l,0}=\rwV(l)$, $\qdW_{l,1}=\Xi_l$ for an aggregate $l$.

The opening, the two copies and the sharing are the four \emph{constituents} of the setting. The setting is \emph{good} if the following hold, where superscripts name the constituents and $l$ is an aggregate of the constituent in question.
\begin{description}[leftmargin=2em]
\item[(New-windows)] $W(u,a,e)\subseteq\qdOut^{\mathbf N}(\qdd,a,e)$ for $\qdd\in\qdD_u$, and $w(\rworg z,a,e)\subseteq\qdOut^{\mathbf C}(z,a,e)$ for $z\in\rwSh$.
\item[(Sector-cross)] $\Bl(D(u,0,e)\cap D(u',1,e'))\subseteq \mathcal U$ for wires $u\ne u'$ of the same sector.
\item[(Unknown-remainders)] For $\qdd\in\qdD_u$ the products of $\Bl(w_u)$ with $\qdMix^{\mathbf N}(\qdD_u)$, with $\rwRest^{\mathbf N}(\qdd)$ and with $\qdKn(\qdd)\rwRest^{\mathbf O}(\qdd)$ lie in $\mathcal U$, and those with $\rwCof^{\mathbf N}(\qdd,l)$ and with $\qdKn(\qdd)\rwCof^{\mathbf O}(\qdd,l)$ lie in $\Xi_l$.
\item[(Share-remainders)] $\rwRest^{\mathbf S}(\hib v)$, $\rwRest^{\mathbf C}(z)$ and $\qdMix^{\mathbf C}(\rwSh_{\hib v,\varsigma})$ lie in $\mathcal U$; $\rwCof^{\mathbf S}(\hib v,l)$ and $\rwCof^{\mathbf C}(z,l)$ lie in $\Xi_l$.
\end{description}
\end{definition}

\begin{theorem}\label{pke-from-three-xors:quad:thm:quad}
There is an absolute constant $c_1$ with the following property. Let a good setting be given in which $\mathbf O,\mathbf N,\mathbf S,\mathbf C$ are secure at $(s,\eps)$. Let $\varphi$ be a map with hidden bits indexed by $V$ and $v_0\in V$, let $\hiJ$ implement $(w,\hib v)$ for $\varphi$ with size $Z_0$ and security $(s,\eps)$, and let the generalized hint problem of $(\varphi,v_0)$ not be solved in size $s$ with advantage $\eps$. Let $Z_0\ge2$ bound $2^{|X|}$ and the numbers of boxes, unknown terms, shares, aggregates and posts, and let $s'+Z_0^{c_1}\le s$. Then $\qdG[\qdW]\ind{s'}{Z_0^{c_1}\eps}\Un(\Tab)$.
\end{theorem}

The proof begins here and continues to the end of the subsection. Fix sets of keys and maps to tables that realize the four constituents, and an element $e_0\in\qdC$.

\paragraph{The construction.}  The $C_{i,\hib b}$ in (iii) are the ciphertexts. The \emph{coins} $\omega$ are the keys $k_\qdb$ of $\mathbf O$, $k_\qdd$ of $\mathbf N$, $k_z$ of $\mathbf C$ and the coins of $\mathbf S$. The \emph{input} of the construction is a pair $(\hip,E)$ of a program $\hip=(\hil_g,\hir_g,\hio_i)$ and tables $E_{i,\hib b}$. Define, in this order:
\begin{enumerate}[label=(\roman*),leftmargin=3em]
\item $\tilde p_{u,a,e}$, the merged factors of $\mathbf N$ over $\qdD_u$ (Lemma~\ref{pke-from-three-xors:quad:lem:posts}(b)). They are blind to $W(u,a,e)$ by (New-windows) and depend only on the keys $k_\qdd$, $\qdd\in\qdD_u$. Set $\tilde p_{u,a}=\sum_e\tilde p_{u,a,e}$ and $P_u=\tilde p_{u,0}\,\tilde p_{u,1}$.
\item The sharing at the valid data $(\tilde p_{\hib v,a,e})$ of $\rwP^{\mathrm{in}}$ returns values $\Lambda_l$ of its aggregates and pairs of tables $(x_z,x'_z)$ blind to $W_0(z),W_1(z)$, respectively. Write $Q^\varsigma_{\hib v}=\sum_{z\in\rwSh_{\hib v,\varsigma}}x_zx'_z$. The pairs are valid data of $\rwP^{\mathrm{sh}}$, and at these data the posts of $\mathbf C$ define a posting $F^{\mathbf C}$.
\item $\tilde q^\varsigma_i$ for $i=(\hib v,a,e)$, the merged factors of $\mathbf C$ over $\rwSh_{\hib v,\varsigma}$. They are blind to $w(i)$ by (New-windows) and depend only on the keys $k_z$, $z\in\rwSh_{\hib v,\varsigma}$. Set $\tilde q^\varsigma_{\hib v,a}=\sum_e\tilde q^\varsigma_{(\hib v,a,e)}$ and $C_{i,\hib b}=\tilde q^{\,b_1b_2}_i+E_{i,\hib b}$, where $b_1b_2$ is the product of the two bits.
\item A form $\mathsf f_\qdb$ over $\hiW$ for each box:
\[\mathsf f_i=\hio_i+\sum_{\hib b}C_{i,\hib b}\,\chi_{\hib v(i),\hib b},\qquad\mathsf f_{(g,0,e)}=\tilde p_{g,0,e}\,\hil_g,\qquad\mathsf f_{(g,1,e)}=\tilde p_{g,1,e}\,\hir_g,\qquad\mathsf f_*=0.\]
\item Known tables: for $\qdb=(u',a,e)$ and any wire $u$ let $A_{(\qdb,u),h}$ be the coefficient of $u$ in the form $\mathsf f_{(u',\bar a,h)}$ of the partner; $A_{(*,u),h}=1$ if $u=(v_0,v_0)$ and $h=e_0$, and $0$ otherwise. Let $F^{\mathbf O}$ be the posting given by the posts of $\mathbf O$ and $F^{\mathbf N}$ the posting given by the posts of $\mathbf N$ at the data $d(A,(k_\qdb))$. The values $\Lambda_l$ of the remaining aggregates are computed from the three postings.
\item With $K_{u,a}=\sum_eK_{(u,a,e)}$ and the sum $H^0_{u,a}=\sum_e(\mathsf f_{(u,a,e)})_1$ of constant coefficients,
\[y_*=\sum_{\hib v}Q^0_{\hib v}+\sum_uK_{u,0}K_{u,1}+\sum_{u,a}K_{u,a}H^0_{u,\bar a}.\]
\end{enumerate}
Apart from the $C_{i,\hib b}$, the tables defined in (i)--(iii) depend on $\omega$ only. Hence, with $\omega$ held fixed, the forms are affine in $(\hip,E)$, as are the known tables, the data of $\mathbf N$, its posts (Lemma~\ref{pke-from-three-xors:quad:lem:posts}(a)), all $\Lambda_l$ and $y_*$.

\paragraph{The view.} Fix $c\in\F^V$ and a program $\hip$ that is well formed for $w$, with values $\hiv_u$ and outputs $\hiout_i$ at $c$. We say that $E$ is \emph{admissible} if all $E_{i,\hib b}$ are blind to $w(i)$ and $E_{i,c_{\hib v(i)}}=\hiout_i$. The value of an input wire $\hib v$ is a bit $\gamma_{\hib v}$, the product of the two entries of $c_{\hib v}$. Write $L_\qdb=K_\qdb+\ev\mathsf f_\qdb$, so that $L_*=K_*$. The \emph{view} is the string
\[\qdview=\bigl((\Lambda_l)_{l\text{ of }\mathbf S},\ F^{\mathbf C},\ (L_\qdb)_\qdb,\ F^{\mathbf O},\ F^{\mathbf N}\bigr),\]
and $\mathcal V$ is the product of the spaces $\rwV(l)$ for the aggregates of $\mathbf S$, $\Bl(D(\qdb))$ for the boxes, and $\Bl(w(\varpi))$ for the posts. The values $\Lambda_l$ of all aggregates and the tables $Y_{\pi,a}=\sum_{\qdpl u=\pi}\sum_eL_{(u,a,e)}$ are linear functions of the view.

The hypothesis of the following lemma holds whenever $E$ is admissible.

\begin{lemma}\label{pke-from-three-xors:quad:lem:forms}
Let all $C_{i,\hib b}$ be blind to $w(i)$. Then all coefficients of $\mathsf f_\qdb$ and the table $\ev\mathsf f_\qdb$ are blind to $D(\qdb)$. Further $A_{(\qdb,u),h}=0$ if $(\qdb,u)$ is not an unknown term, and $A_{\qdd,h}$ is blind to $W(\qdd,h)$ for unknown terms.
\end{lemma}
\begin{proof}
The forms $\chi_{\hib v,\hib b}$ and $\hir_g$ have constant coefficients that vanish at gates, and their values are bits. The coefficients and values of $\hio_i$ and $\hil_g$ are blind to $w(i)$ and $w_g$, respectively (Lemmas~\ref{pke-from-three-xors:hint:lem:origin} and~\ref{pke-from-three-xors:hint:lem:gates}). With (i) this gives the first claim and hence the last.

Let $A_{(\qdb,u),h}\ne0$. If $\qdb=*$, then $u\in V^2$. If $\qdb$ is an item and $u$ a gate, then $u$ occurs in $\hio_i$ for the partner $i$, so $i(u)=i$. If $\qdb=(g,0,e)$, then $u$ occurs in $\hir_g$, so $u\in V^2$. If $\qdb=(g,1,e)$, then $u$ occurs in $\hil_g$, so (Gate-gate) holds.
\end{proof}

With the sum over the wires merged into three products, the identity~\eqref{eq:ind-identity} reads as follows.

\begin{lemma}[Identity]\label{pke-from-three-xors:quad:lem:identity}
For all coins and admissible $E$ the table $y_*+\sum_\pi Y_{\pi,0}Y_{\pi,1}+c_{v_0}L_*$ lies in $\mathcal M=\mathcal U+\sum_{l\in\qdL}\Lambda_l\,\Xi_l$.
\end{lemma}
\begin{proof}
Write $\equiv$ for congruence modulo the space $\mathcal M$, and put $H_{u,a}=\sum_e\ev\mathsf f_{(u,a,e)}$.

(1) The table $L_\qdb$ is blind to $D(\qdb)$. By (Sector-cross) the products $L_{(u,0,e)}L_{(u',1,e')}$ with $u\ne u'$ of the same sector lie in $\mathcal U$. Hence
\[\sum_\pi Y_{\pi,0}Y_{\pi,1}\equiv\sum_u(K_{u,0}+H_{u,0})(K_{u,1}+H_{u,1})=\sum_uK_{u,0}K_{u,1}+\sum_{u,a}K_{u,a}H_{u,\bar a}+\sum_uH_{u,0}H_{u,1}.\]

(2) For $\qdb=(u',a,e)$ the definition of $\ev$ gives $\sum_u\hiv_u\sum_hA_{(\qdb,u),h}=H_{u',\bar a}+H^0_{u',\bar a}$, and for $\qdb=*$ this sum is $\hiv_{(v_0,v_0)}=c_{v_0}$. Multiply by $K_\qdb$, add over all boxes, and omit the pairs that are not unknown terms:
\[\sum_u\hiv_u\sum_{\qdd\in\qdD_u}A_\qdd K_{\qdb(\qdd)}=c_{v_0}K_*+\sum_{u,a}K_{u,a}\bigl(H_{u,\bar a}+H^0_{u,\bar a}\bigr).\]

(3) Multiply Lemma~\ref{pke-from-three-xors:quad:lem:debts} for $\qdD'=\qdD_u$ by $\hiv_u$, which is blind to $w_u$. By (Unknown-remainders), $\hiv_u\sum_{\qdd\in\qdD_u}A_\qdd K_{\qdb(\qdd)}\equiv\hiv_uP_u$. With (2),
\[\sum_{u,a}K_{u,a}H_{u,\bar a}\equiv c_{v_0}K_*+\sum_{u,a}K_{u,a}H^0_{u,\bar a}+\sum_u\hiv_uP_u.\]

(4) For a gate, $H_{g,0}H_{g,1}=\tilde p_{g,0}\ev\hil_g\cdot\tilde p_{g,1}\ev\hir_g=\hiv_gP_g$.

(5) Let $\hib v$ be an input wire and $\gamma=\gamma_{\hib v}$. As $\ev\chi_{\hib v,\hib b}=[\hib b=c_{\hib v}]$, an item $i$ with pair $\hib v$ has $\ev\mathsf f_i=\hiout_i+C_{i,c_{\hib v}}=\tilde q^{\,\gamma}_i$, so $H_{\hib v,a}=\tilde q^{\,\gamma}_{\hib v,a}$. By Lemma~\ref{pke-from-three-xors:quad:lem:posts}(b) and (Share-remainders), $\tilde q^{\,\gamma}_{\hib v,0}\,\tilde q^{\,\gamma}_{\hib v,1}\equiv Q^\gamma_{\hib v}$. By (Sh-windows), (Sh-correct) and (Share-remainders), $P_{\hib v}\equiv Q^0_{\hib v}+Q^1_{\hib v}$. Since $\gamma$ is a bit, $\gamma P_{\hib v}\equiv Q^0_{\hib v}+Q^\gamma_{\hib v}$, so $H_{\hib v,0}H_{\hib v,1}\equiv\hiv_{\hib v}P_{\hib v}+Q^0_{\hib v}$.

Insert (3)--(5) into (1). The summands $\hiv_uP_u$ occur twice and cancel, and what remains is $y_*+c_{v_0}K_*$.
\end{proof}

The six steps of Figure~\ref{fig:hybrids} reappear in the next proof, with the inactive selection tables already made uniform. The first two are Steps~0 and~1 of the proof. Step~2 uses the sharing, and Step~3 is one triangular replacement that hides both the selected factors and what arrives at all the wires. Step~4 is the last.

\begin{lemma}[Hiding]\label{pke-from-three-xors:quad:lem:hide}
Let $\omega$ be uniform, and let $E$ be admissible with independent uniform entries $E_{i,\hib b}\in\Bl(w(i))$ at the inactive pairs $\hib b\ne c_{\hib v(i)}$. Then $\qdview\ind s{N\eps}\Un(\mathcal V)$ with $N=3|\rwSh|+1+|\qdB|+|\qdD|$.
\end{lemma}
\begin{proof}
Call a share $z$ \emph{live} if $\rwside z=\gamma_{\rworg z}$.

\emph{Step 0.} The view depends on $E$ only through the $C_{i,\hib b}$. An inactive $E_{i,\hib b}$ absorbs $\tilde q^{\,b_1b_2}_i$, so the inactive $C_{i,\hib b}$ are uniform on $\Bl(w(i))$ and independent of $\omega$. Fix them. The active table $C_{i,c_{\hib v}}=\tilde q^{\,\gamma_{\hib v}}_i+\hiout_i$ depends on no key other than those of live shares.

\emph{Step 1.} Replace the data of $\mathbf C$, which enter the view through $F^{\mathbf C}$ only, by $\rwlive_\gamma(x,x')$, where $\gamma$ is the map $\hib v\mapsto\gamma_{\hib v}$. To bound the change, fix all coins but the keys $k_z$ of shares that are not live. Such a key occurs in the posts of $z$ only. By Lemma~\ref{pke-from-three-xors:quad:lem:posts}(a) these posts are $\ind s\eps\Un(\qdRoom(z))$ for the old and for the new data, and the posts of live shares do not change. By Lemma~\ref{pke-from-three-xors:prelim:lem:replace}(a) this step adds at most $2|\rwSh|\eps$ to the distinguishing advantage.

\emph{Step 2.} Fix all keys $k_\qdb,k_\qdd,k_z$. The data of the sharing are now fixed and valid, the last three parts of the view are fixed, and the first two are a $1$-local function of the real view $((\Lambda_l)_l,\rwlive_\gamma(x,x'))$ of the sharing. Replace it by the ideal view of (Sh-private) for the sides $\gamma$, with a loss of $\eps$. The ideal view is the same for all data, hence for all values of the keys. So after this step the first part is uniform and independent of everything else, and the data of $\mathbf C$ are valid and independent of all keys.

\emph{Step 3.} Fix the first part, the data of $\mathbf C$ and the keys $k_z$. All $C_{i,\hib b}$ are now fixed tables blind to $w(i)$. Let $R$ bound the ranks of the gates, and rank the keys as follows:
\[\begin{array}{c|c|c|c}k_\qdb,\ \qdb\in\hiI\cup\{*\}&k_\qdd,\ \qdd\in\qdD_g&k_\qdb,\ \qdb=(g,a,e)&k_\qdd,\ \qdd\in\qdD_{\hib v}\\\hline1&2(R-\rk g)+2&2(R-\rk g)+3&2R+4\end{array}\]
The form $\mathsf f_\qdb$ depends on no key other than keys of rank below that of $k_\qdb$: none if $\qdb$ is an item or $*$, and the keys of $\qdD_g$ if $\qdb=(g,a,e)$.

The string associated with $k_\qdb$ consists of $L_\qdb$ and the posts of $\qdb$. When the other keys are fixed, it is $\ind s\eps$ uniform, by (Open-random) and since $\ev\mathsf f_\qdb$ is a fixed table blind to $D(\qdb)$.

The string associated with $k_\qdd$, $\qdd=(\qdb,u)$, consists of the posts of $\qdd$. Apart from $k_\qdd$ it depends only on the components of $\qdd$ in the data of $\mathbf N$, which depend only on $k_\qdb$ and the forms of the partners of $\qdb$. Partners have the same rank as $\qdb$, and the rank of $k_\qdb$ is below that of $k_\qdd$: in case (On-input) it is at most $2R+3$, in case (Item-gate) it is $1$, and in case (Gate-gate) the inequality $\rk u<\rk g$ gives $2(R-\rk g)+3<2(R-\rk u)+2$. So the components of $\qdd$ depend on no key other than keys of smaller rank. They are blind to their windows by Lemmas~\ref{pke-from-three-xors:quad:lem:forms} and~\ref{pke-from-three-xors:quad:lem:debts}, and Lemma~\ref{pke-from-three-xors:quad:lem:posts}(a) shows that the string is $\ind s\eps$ uniform when the other keys are fixed.

By Lemma~\ref{pke-from-three-xors:prelim:lem:tri} the last three parts of the view can be replaced by uniform ones, with a loss of $(|\qdB|+|\qdD|)\eps$.

\emph{Step 4.} Now $k_z$ occurs in the posts of $z$ only. Fix the data of $\mathbf C$ and replace the posts, with a loss of $|\rwSh|\eps$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:quad:thm:quad}]
\emph{The two distributions.} For a bit $\mu$, a string $\mathsf x$ of the format of the view, $Y_\circ\in \mathcal U$ and $\xi\in\prod_l\Xi_l$ put
\[\Psi_\mu(\mathsf x;Y_\circ,\xi)=Y_\circ+\sum_\pi Y_{\pi,0}(\mathsf x)Y_{\pi,1}(\mathsf x)+\sum_l\Lambda_l(\mathsf x)\,\xi_l+\mu L_*(\mathsf x),\]
and let $\mathcal D_\mu$ be its distribution for uniform $\mathsf x\in\mathcal V$, $Y_\circ$ and $\xi$. Each box other than $*$ contributes to exactly one table $Y_{\pi,a}$, each post to exactly one aggregate, and $D(*)=\emptyset$. So the linear map from $\mathcal V$ to $((Y_{\pi,a}),(\Lambda_l),L_*)$ is onto $\prod\qdW_{\pi,a}\times\prod\qdW_{l,0}\times\Tab$. By Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(a), $\mathcal D_0$ is the distribution of $\qdG[\qdW]$ and $\mathcal D_1$ is uniform on $\Tab$.

\emph{The output of the reduction.} For a bit $\beta$ and an input $(\hip,E)$ let $y_\beta(\hip,E)=y_*+Y_\circ+\sum_l\Lambda_l\xi_l+\beta K_*$ with uniform $\omega,Y_\circ,\xi$. For fixed $(\omega,Y_\circ,\xi)$ this map is affine on strings of length $Z_0^{O(1)}$, since $|\hiI|,|\hiW|\le|\qdB|$, and $\Psi_\mu$ has degree $2$ in $\mathsf x$; both have size $Z_0^{O(1)}$ by Lemma~\ref{pke-from-three-xors:prelim:lem:circ}(c),(e). For each choice of coins we hardwire the coefficients of the affine map into the circuit. The finite family so obtained is indexed by the coins, as permitted by Definition~\ref{pke-from-three-xors:prelim:def:circ}. This step requires no efficient sampler for the auxiliary keys of the four constituents.

Fix $\rho,c,\beta$, and let $(\hip,E)$ be computed from the instance at $(\rho,c)$ by the circuit of Definition~\ref{pke-from-three-xors:hint:def:carry}. By (ii) of that definition we may replace $E$ by $E'$ with a loss of $\eps$; then fix $\hip$, so that $E'$ is as in Lemma~\ref{pke-from-three-xors:quad:lem:hide}. By Lemma~\ref{pke-from-three-xors:quad:lem:identity} there are $r\in \mathcal U$ and $\xi'\in\prod_l\Xi_l$, functions of $(\omega,E')$, with $y_\beta=\Psi_{c_{v_0}+\beta}(\qdview;Y_\circ+r,\xi+\xi')$. Conditionally on $(\omega,E')$, translation by $(r,\xi')$ preserves the uniform law of $(Y_\circ,\xi)$. Thus the translated pair is independent of $\qdview$. Fix the translated pair, apply Lemma~\ref{pke-from-three-xors:quad:lem:hide} and average. For a large enough $c_1$ we get $y_\beta(\hip,E)\ind{s'}{(N+1)\eps}\mathcal D_{c_{v_0}+\beta}$.

\emph{Prediction.} Let $\mathsf A$ be a distinguisher of size $s'$ with advantage $\eta$ on $\mathcal D_0,\mathcal D_1$. By Lemma~\ref{pke-from-three-xors:prelim:lem:predict} there is a bit $\varsigma_0$, the same for all $\rho,c$, such that $\mathsf A(y_\beta(\hip,E))+\beta+\varsigma_0$ equals $c_{v_0}$ with probability at least $\frac12+\frac\eta2-(N+1)\eps$ for uniform $\beta$. This is a probabilistic circuit of size at most $s$ on instances. As the generalized hint problem is not solved, $\eta<2(N+2)\eps$, and $N\le6Z_0$.
\end{proof}

\subsection{The choice of the windows}\label{pke-from-three-xors:quad:sec:instance}

We are still missing a good setting. We give every wire, box and unknown term a name, and we cut its products by the set of that name to make cross terms between different names thin. Objects of different sorts use different region codes, which keeps their literals from ever conflicting. We collect these codes into one fixed signature.

We also keep track of signs. For each factor of each product of the generator, a single label will satisfy the terms of all its windows. We draw on this when we move the cut in Section~\ref{pke-from-three-xors:quad:sec:cut}.

\begin{definition}[Template]\label{pke-from-three-xors:quad:def:template}
Let $\mathcal A\ne\emptyset$ and $\mathcal H$ be finite sets, $|\mathcal H|\ge2$, and $b\in\N$. The \emph{template} $\qdTm=\qdTm(\mathcal A,\mathcal H,b)$ is the signature with regions $\mathcal A$, chunks $\mathcal H$, parts $\mathrm h,0,1,2$, one partition $q_{\qdc x}$ and one region code $c_{\qdc x}$ for each of the six symbols $\qdc x\in\{\qdc{it},\qdc{ga},\qdc{in},\qdc{sc},\qdc{op}_0,\qdc{op}_1\}$ (for items, gates, input wires, an intermediate copy, and two for the opening), and four further region codes $\rwcd(b',0),\dots,\rwcd(b',3)$ and one bipartition $\rwcd(b',\rwh)$ for each stage $b'\le b$.

The \emph{code $\qdc x$} consists of $q_{\qdc x}$, the four parts, and $c_{\qdc x}$ taken four times; its primary sets are written $T^a_{\qdc x}$. The pool $\qdst{\qdc x,\qdc x',\dots}$ is the union of the pools of the codes listed, where the symbol $\qdc{st}$ stands for all literals of the region codes and bipartitions of the stages. Disjoint lists give non-conflicting pools.

Fix a region $j_0$. For a map $\sigma$ from the six symbols to signs and a sign pattern $\rwsg$ of the stages (Definition~\ref{pke-from-three-xors:rows:def:signs}) let $\lambda(\sigma,\rwsg)$ be the label with $\lambda^1\equiv j_0$, $\lambda^4\equiv\mathrm h$, $\lambda^2(c_{\qdc x},\cdot,\cdot)\equiv\sigma(\qdc x)$, $\lambda^2(\rwcd(b',r),\cdot,\cdot)\equiv\rwsg(b',r)$ for $r\le3$ and $\lambda^3(\rwcd(b',\rwh))=\rwsg(b',\rwh)$. It fits the code $\qdc x$ with the sign $\sigma(\qdc x)$, and it has the pattern $\rwsg$ below $b$. We write $\lambda(\pm,\rwsg)$ if $\sigma$ is constant. For a pair of signs $\hib{s}=(s_1,s_2)$ and a side $a$ let $\lambda[\hib{s},a]=\lambda(\sigma,\rwrt)$, where $\sigma(\qdc{it})=s_1$, $\sigma(\qdc{ga})=s_2$, and $\sigma=\qdsg a$ at the other four symbols.

A window is \emph{$c$-large} if it contains $\set L$ for a consistent term $L$ of at most $c$ literals, and \emph{$c$-large at $\lambda$} if moreover $\lambda$ satisfies all literals of $L$.
\end{definition}

By (Intersection), if $W$ is $c$-large at a label and $W'$ is $c'$-large at the same label, then $W\cap W'$ is $(c+c')$-large at this label.

\begin{definition}[Skeleton]\label{pke-from-three-xors:quad:def:skeleton}
A \emph{skeleton} consists of all data of a set system on $X$ with a filtration, except the labels, where $d_2\ge1$ and the length $B=\bar b$ of the filtration is $b+1$; sets $\mathcal A,\mathcal H$ and a region $j_0$ as above; finite sets $J\ne\emptyset$, $V$ and $\hiJ=[N]$; and numbers $m$, $\qdlen$ such that $J$, $V$, $\hiJ$ and the set of literals over $\qdTm$ have at most $|\mathcal H|^m$ elements each and
\[\max\bigl(2^b(20m+8),\ 40(m+1)\bigr)\le\qdlen\le|\mathcal A|.\]
Let $\Tr=\Tr_{d_2}(J)=(\mathcal Y,\mathcal E,\Omega,\Pi)$ and $\qdC=\mathcal Y^2$, which is nonempty. The skeleton is \emph{secure at $(Z_0;s,\eps)$} if
\begin{description}[leftmargin=2em]
\item[(Skel-pads)] $\Tr$ has $(s,\eps)$-pads;
\item[(Skel-rows)] for some $k$ with $2^k\ge|\mathcal H|^{7m+3}$, all $d\le d_2$, all $S$ and all disjoint $D,\Sigma$ the row scheme $\rwG_{\Tr_d(J)}(D,\Sigma,S)$ for $V,\hiJ$ is secure for $(k;s,\eps)$;
\item[(Skel-hint)] there are $\varphi$ and $v_0\in V$ such that the generalized hint problem of $(\varphi,v_0)$ is not solved in size $s$ with advantage $\eps$, and such that for all windows $w$ of the items $V^2\times\{0,1\}\times\qdC$ the set $\hiJ$, with some rank, implements $(w,\hib v)$ for $\varphi$ with size $Z_0$ and security $(s,\eps)$;
\item[(Skel-size)] $2^{|X|}\le Z_0$ and $|\mathcal H|^{\qdlen}\le Z_0$.
\end{description}
\end{definition}

Labels do not appear in any of these conditions, and they are also absent from the conditions in Definitions~\ref{pke-from-three-xors:pads:def:system} and~\ref{pke-from-three-xors:pads:def:levels}. Hence any choice of labels extends a skeleton to a set system with a filtration.

Without loss of generality, the rank in (Skel-hint) is $\rk(j)=j$. Indeed, renumbering the elements of $\hiJ$ in an order of non-decreasing rank and renaming the gates is a projection, under which programs remain well formed and the values are permuted. From now on $\hiJ$ has this rank.

\begin{construction}\label{pke-from-three-xors:quad:con:instance}
Let a skeleton and labels over $\qdTm$ be given. Items, wires, boxes and unknown terms are those of Definition~\ref{pke-from-three-xors:quad:def:setting}. Let $M=\lceil\log(|\hiW|+1)\rceil$. The \emph{signs of a box} are $\hib{s}(*)=(-,-)$, $\hib{s}(\hib v,a,e)=(\qdsg\bar a,-)$, and $\hib{s}(g,a,e)=(\qdsg a',\qdsg\bar a)$ if the item of $g$ has side $a'$; the signs $\hib{s}(\qdd)$ of an unknown term are those of its box. Let $\qdc x(u)=\qdc{in}$ for input wires and $\qdc x(u)=\qdc{ga}$ for gates.

Fix an injective map $\qdstr\colon\hiW\to\F^M$ and injective maps $\langle\cdot\rangle$ to $\mathcal H^{\mathcal A}$ on each of the sets $\hiW$, $\qdD$, $\qdB\times\F^{\le M}$, $\mathcal Y$, $\qdC\times\mathcal Y$, $\qdC^2\times\mathcal Y$ and $\rwSh$ below; they exist by Lemmas~\ref{pke-from-three-xors:quad:lem:count} and~\ref{pke-from-three-xors:pads:lem:naming}. Let $n_0$ be any name. All plans use the mask system $\Tr$. The kinds of boxes and the classes of unknown terms range over all four pairs of signs, and the classes of shares over all $6b$ kinds of shares with a stage below $b$, whether or not they occur.
\begin{description}[leftmargin=2em]
\item[Windows.] $w(\hib v,a,e)=\Omega(e)\cap T^a_{\qdc{it}}(\langle\hib v\rangle)$ and $W(u,a,e)=\Omega(e)\cap T^a_{\qdc x(u)}(\langle u\rangle)$.
\item[$\mathbf O$] is the opening along strings with the windows $D(\qdb)$, $\qdkind=\hib{s}$, the targets of $\qdc{op}_0,\qdc{op}_1$, the primary names $\langle\qdb,\upsilon\rangle$, the auxiliary names $n_0$, $\langle e,\eta\rangle$, and the map $\qdstr$.
\item[$\mathbf N$] is a copy of a copy (Lemma~\ref{pke-from-three-xors:quad:lem:comp}). The plan $\mathbf N_1$ for $\rwP(\qdD)$ gives $\qdd$ the class $\hib{s}(\qdd)$, the set $\emptyset$, the target of $\qdc{sc}$, the primary name $\langle\qdd\rangle$, the origin name $n_0$, and the pad names $\langle h,e,\eta\rangle$ on the left and $\langle e,\eta\rangle$ on the right. The plan $\mathbf N_2$ for $\rwP[\qdD,\qdC,W^\circ]$, $W^\circ(\qdd,a,e)=\Omega(e)\cap T^a_{\qdc{sc}}(\langle\qdd\rangle)$, gives $\qdd\in\qdD_u$ the class $\hib{s}(\qdd)$, the set $\emptyset$, the target of $\qdc x(u)$, the primary name $\langle u\rangle$, the origin name $\langle\qdd\rangle$, and the pad names $\langle e,\eta\rangle$.
\item[$\mathbf S$] is $\rwfall(b,\rwP^{\mathrm{in}},\rwcl)$ with one class, the exponent $6m$, and the descent data given by the set system, $J,V,\hiJ,m$, the region $j_0$ and the sources $\rwcd(b',\cdot)$ (Definitions~\ref{pke-from-three-xors:rows:def:data} and~\ref{pke-from-three-xors:rows:def:fall}).
\item[$\mathbf C$] is the copy of the plan that gives $z$ its kind as class, the set $\emptyset$, the target of $\qdc{it}$, the primary name $\langle\rworg z\rangle$, the origin name $\langle z\rangle$, and the pad names $\langle\eta\rangle$.
\item[Labels and spaces.] For a type $t$ and a side $a$ the label $\lambda(t,a)$ is given by Table~\ref{pke-from-three-xors:quad:tab:labels}. The space $\mathcal U$ is spanned by the tables that are blind to some $40$-large window, and $\Xi_l$ by the tables that are blind to some window that is $40$-large at $\lambda(l,1)$.
\end{description}
\end{construction}

The intermediate copy with the code $\qdc{sc}$ is needed because the left windows of $\rwP(\qdD)$ may lie in the primary part of the code $\qdc{ga}$, which is disjoint from the sets $E_1,E_2$ of its target.

\begin{table}[ht]
\centering
\begin{tabular}{llll}\toprule
type $t$ & number & $\lambda(t,0)$ & $\lambda(t,1)$\\\midrule
sector $\mathrm{in}$ & $1$ & $\lambda[(-,-),0]$ & $\lambda[(+,-),0]$\\
sector $a'\in\{0,1\}$ & $2$ & $\lambda[(\qdsg a',-),0]$ & $\lambda[(\qdsg a',+),0]$\\
aggregate $(\hib{s},\delta,a)$ of $\mathbf O$ & $16$ & $\lambda[\hib{s},a]$ & $\lambda[\hib{s},\bar a]$\\
aggregate $(\hib{s},a)$ of $\mathbf N_1$ or of $\mathbf N_2$ & $16$ & $\lambda[\hib{s},a]$ & $\lambda[\hib{s},\bar a]$\\
class aggregate of $\mathbf S$ & $\le1$ & $\lambda(-,\rwrt)$ & $\lambda(+,\rwrt)$\\
other aggregate of $\mathbf S$, with mark $\mu$ & $\le8b$ & $\lambda(+,\rwlf(\mu))$ & $\lambda(+,\rwrt)$\\
aggregate $(\mu,0)$ of $\mathbf C$, $\mu$ a kind & $6b$ & $\lambda(+,\rwlf(\mu))$ & $\lambda(+,\rwrt)$\\
aggregate $(\mu,1)$ of $\mathbf C$ & $6b$ & $\lambda(+,\rwrt)$ & $\lambda(+,\rwlf(\mu))$\\\bottomrule
\end{tabular}
\caption{The types and their labels.}\label{pke-from-three-xors:quad:tab:labels}
\end{table}

The set $\qdTy=\qdTy(b)$ of types is determined by $b$ (Theorem~\ref{pke-from-three-xors:rows:thm:fall}(b); for $b=0$ the sharing has no aggregates) and has at most $20b+36$ elements. The labels $\lambda(t,a)$ depend only on the template and $j_0$. For each role $\varrho$ we define a set $\Gamma_\varrho$ of objects with windows. Its elements are:
\begin{itemize}[nosep]
\item for $\varrho=\circ$, the consistent terms $L$ of at most $40$ literals, with the windows $\set L$;
\item for $\varrho=(l,1)$ with $l$ an aggregate, those among them that $\lambda(l,1)$ satisfies;
\item for $\varrho=(l,0)$, the posts of the aggregate $l$;
\item for $\varrho=(\pi,a)$ with $\pi$ a sector, the boxes $(u,a,e)$ such that $\qdpl u=\pi$, with the windows $D(u,a,e)$.
\end{itemize}

\begin{lemma}\label{pke-from-three-xors:quad:lem:count}
The sets $\hiW$, $\qdB$, $\qdD$, $\qdB\times\F^{\le M}$, $\mathcal Y^r$ for $r\le5$, $\rwSh$ and all $\Gamma_\varrho$ depend on the skeleton only and have at most $|\mathcal H|^{\qdlen}$ elements.
\end{lemma}
\begin{proof}
Say that a set has \emph{exponent $r$} if it has at most $|\mathcal H|^r$ elements. Exponents add under products, and a disjoint union of two sets of exponent $r$ has exponent $r+1$. Nodes are literals, so $\mathcal Y^r$, $V^2\times\qdC$, $\hiI$, $\hiW$, $\qdB$, $\qdD$ have exponents $2mr$, $6m$, $6m+1$, $7m+2$, $11m+4$, $18m+6$. As $2^M<2(|\hiW|+1)$, the set of strings of length at most $M$ has exponent $7m+5$ and $\qdB\times\F^{\le M}$ has exponent $18m+9$. The set of posts of one aggregate has exponent $22m+9$ in $\mathbf O$ and $26m+6$ in $\mathbf N$. The set of terms of at most $40$ literals has exponent $40(m+1)$ by Lemma~\ref{pke-from-three-xors:prelim:lem:binom}(c). The sets of shares and of posts of $\mathbf S$, hence also the set of posts of one aggregate of $\mathbf C$, have exponent $\rwwd(b,6m)=2^b(20m+8)$, by Theorem~\ref{pke-from-three-xors:rows:thm:fall}(b), and these sets, with origins, sides, kinds, aggregates and marks, do not depend on labels or windows (Definition~\ref{pke-from-three-xors:rows:def:fall}).
\end{proof}

We fix the maps $\qdstr$, $\langle\cdot\rangle$, the name $n_0$, the names used in the descent, and injective maps $\Gamma_\varrho\to\mathcal H^{\qdlen}$ once for each skeleton, independently of the labels. All statements below hold for every such choice.

\begin{lemma}[Basic windows]\label{pke-from-three-xors:quad:lem:basic}
Let $\lambda=\lambda(\sigma,\rwsg)$, let $\qdd\in\qdD_u$, $\hib{s}=\hib{s}(\qdd)$, and let $a$ be a side.
\begin{enumerate}[label=(\alph*)]
\item $\Omega(e)\cap T^a_{\qdc x}(y)$ is $(\qdst{\qdc x}|\lambda,4)$-large if $\sigma(\qdc x)=\qdsg a$, and $\Omega(e)\cap T^0_{\qdc x}(y)\cap\Omega(e')\cap T^1_{\qdc x}(y')$ is $(\qdst{\qdc x},7)$-large if $y\ne y'$.
\item $D(g,a,e)$ is $(\qdst{\qdc{it},\qdc{ga}}|\lambda,8)$-large if $\sigma(\qdc{ga})=\qdsg a$ and $\sigma(\qdc{it})$ is the sign of the side of $i(g)$.
\item $w_u$ is $(\qdst{\qdc{it}}|\lambda[\hib{s},a],4)$-large. For every gate $g$ the window $w_g$ is $(\qdst{\qdc{it}},4)$-large.
\item If $\hib{s}(\qdd')=\hib{s}$, then $W(\qdd',h)$ is $(\Own',8)$-large and $w_u\cap W(\qdd',h)$ is $(\Own',12)$-large, where $\Own'=\qdst{\qdc{it},\qdc{ga}}|\lambda[\hib{s},a]$.
\item For every pair of signs $\hib{s}'$, Lemma~\ref{pke-from-three-xors:quad:lem:renameterms} applies to $\mathbf O$ with $\Own_\iota=\qdst{\qdc{op}_\iota}$ and $\lambda_a=\lambda[\hib{s}',a]$. In particular $\qdFac(\qdd,a,e)$ is $(\qdst{\qdc{op}_0,\qdc{op}_1}|\lambda[\hib{s}',a],4)$-large, and $\qdFac(\qdd',0,e')\cap\qdFac(\qdd'',1,e'')$ is $(\qdst{\qdc{op}_0,\qdc{op}_1},8)$-large for $\qdd'\ne\qdd''$.
\item $\rwRest^{\mathbf S}(\hib v)$ lies on $15$-large windows, and $W_0(z')\cap W_1(z)$ is $15$-large for shares $z\ne z'$ of the same kind. The windows $W_1(z)$ are $(\qdst{\qdc{st}}|\lambda(+,\rwrt),5)$-large, and all $\rwCof^{\mathbf S}(\hib v,l)$ lie on windows that are $5$-large at $\lambda(+,\rwrt)$. The window $W_0(z)$ of a share of kind $\mu$ and the windows of the posts of an aggregate of $\mathbf S$ with mark $\mu$, other than the class aggregate, are $(\qdst{\qdc{st},\qdc{in}}|\lambda(+,\rwlf(\mu)),12)$-large. The windows of the posts of the class aggregate are $4$-large at $\lambda(-,\rwrt)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) follows from Lemma~\ref{pke-from-three-xors:quad:lem:code} and (Node), and (b) from (a) and (Intersection).

(c) For an input wire, $w_u=X=\set\emptyset$. For a gate, $w_u=w(i(u))$, and the sign of the side of $i(u)$ is $s_1$: in case (Item-gate) the box is an item $(\hib v,a',e)$ and $i(u)$ has the side $\bar a'$; in case (Gate-gate), $i(u)=i(g)$. Use (a).

(d) The window is $X$, or that of a partner $(u',\bar a',h)$ of the box $(u',a',e)$ of $\qdd'$. If $u'$ is an input wire, use (a) with $s_1=\qdsg\bar a'$; if it is a gate, use (b). The second claim follows from (c) and (Intersection).

(e) follows from Lemma~\ref{pke-from-three-xors:quad:lem:code}; different unknown terms have different pairs $(\qdb,\qdstr u)$.

(f) Theorem~\ref{pke-from-three-xors:rows:thm:fall}(d)--(g) applies, since $\bar b=b+1$, the descent data are distinct below $b$, and $\rwwd(b,6m)\le|\mathcal A|$. We have $\Own_{<b}\subseteq\qdst{\qdc{st}}$ and $\Own^\rwsg_{<b}\subseteq\qdst{\qdc{st}}|\lambda(+,\rwsg)$. A right window $W(\hib v,1,e)$ of $\rwP^{\mathrm{in}}$ is $(\qdst{\qdc{in}}|\lambda(+,\rwsg),4)$-large for every $\rwsg$, by (a). So by (Transitivity) an $(\Own_{<b},9)$-covered set is $15$-large, and an $(\Own^\rwsg_{<b},6)$-covered set is $(\qdst{\qdc{st},\qdc{in}}|\lambda(+,\rwsg),12)$-large. The space $\rwCross(\hib v)$ lies on the windows $W(\hib v',0,e')\cap W(\hib v,1,e)$, $\hib v'\ne\hib v$, which are $7$-large by (a). For the class aggregate the cofactors lie in $\rwRight(\hib v)$ and the posts have left windows $W(\hib v,0,e)$; use (a).
\end{proof}

\begin{lemma}\label{pke-from-three-xors:quad:lem:good}
The setting of Construction~\ref{pke-from-three-xors:quad:con:instance} is good.
\end{lemma}
\begin{proof}
Condition (New-windows) is the last claim of Lemma~\ref{pke-from-three-xors:quad:lem:plan}, which also gives the hypothesis $W^\circ\subseteq\qdOut$ of Lemma~\ref{pke-from-three-xors:quad:lem:comp}. For the other conditions we list windows on which each space lies, using~\eqref{pke-from-three-xors:quad:eq:prod} and Lemma~\ref{pke-from-three-xors:quad:lem:planterms}, whose hypotheses hold with $U=X$ by Lemma~\ref{pke-from-three-xors:quad:lem:code} and since the maps $\langle\cdot\rangle$ are injective. Let $\qdd\in\qdD_u$ and $\hib{s}=\hib{s}(\qdd)$. The letters (a)--(f) refer to Lemma~\ref{pke-from-three-xors:quad:lem:basic}.

\emph{Spaces that have to lie in $\mathcal U$.} An entry such as $\qdc{it},\qdc{ga}:12$ means that the window in the corresponding bracket is $(\qdst{\qdc{it},\qdc{ga}},12)$-large. In each line the lists of symbols are disjoint, so the numbers add by (Intersection), and no sum exceeds $22$.
\begin{center}\small\setlength{\tabcolsep}{2.5pt}
\resizebox{\linewidth}{!}{%
\begin{tabular}{lll}\toprule
space that has to lie in $\mathcal U$ & windows & pools and numbers\\\midrule
(Sector-cross), input wires & $[w(\hib v,0,e)\cap w(\hib v',1,e')]$ & $\qdc{it}:7$ (a)\\
(Sector-cross), gates & $[w_g]\cap[W(g,0,e)\cap W(g',1,e')]$ & $\qdc{it}:4$ (c); $\qdc{ga}:7$ (a)\\
$\Bl(w_u)\qdMix^{\mathbf N}(\qdD_u)$ & $[w_u]\cap[W']$ & $\qdc{it}:4$ (c); $\qdc x(u):7$\\
$\Bl(w_u)\rwRest^{\mathbf N_1}(\qdd)$ & $[w_u\cap W(\qdd',h)]\cap[\qdFac(\qdd',0,e')\cap\qdFac(\qdd'',1,e'')]$ & $\qdc{it},\qdc{ga}:12$ (d); $\qdc{op}_0,\qdc{op}_1:8$ (e)\\
& $[w_u\cap W(\qdd,h)]\cap[\qdFac(\qdd,0,e)]\cap[W']$ & $\qdc{it},\qdc{ga}:12$; $\qdc{op}_0,\qdc{op}_1:4$; $\qdc{sc}:6$\\
& $[w_u]\cap[\qdFac(\qdd,1,e)]\cap[W']$ & $\qdc{it}:4$; $\qdc{op}_0,\qdc{op}_1:4$; $\qdc{sc}:6$\\
$\Bl(w_u)\rwRest^{\mathbf N_2}(\qdd)$ & $[w_u]\cap[W^\circ(\qdd',0,e')\cap W^\circ(\qdd'',1,e'')]$ & $\qdc{it}:4$; $\qdc{sc}:7$ (a)\\
& $[w_u]\cap[W^\circ(\qdd,a,e)]\cap[W']$ & $\qdc{it}:4$; $\qdc{sc}:4$; $\qdc x(u):6$\\
$\Bl(w_u)\qdKn(\qdd)\rwRest^{\mathbf O}(\qdd)$ & $[w_u\cap W(\qdd,h)]\cap[W']$ & $\qdc{it},\qdc{ga}:12$; $\qdc{op}_0,\qdc{op}_1:10$ (e)\\
$\rwRest^{\mathbf S}(\hib v)$ & $[W']$ & $15$ (f)\\
$\qdMix^{\mathbf C}(\rwSh_{\hib v,\varsigma})$ & $[W']$ & $\qdc{it}:7$\\
$\rwRest^{\mathbf C}(z)$ & $[W_0(z')\cap W_1(z'')]$ & $15$ (f)\\
& $[W_a(z)]\cap[W']$ & $\qdc{st},\qdc{in}:12$ (f); $\qdc{it}:6$\\\bottomrule
\end{tabular}}
\end{center}
Here $\qdd'\ne\qdd''$ have the signs $\hib{s}$, and $z'\ne z''$ have the kind of $z$; these lines are the windows (Plan-cross).

\emph{Spaces that have to lie in $\Xi_l$.} It remains to show that these spaces lie on windows that are $40$-large at $\lambda(l,1)$. In the first four lines below the space is zero unless the aggregate has the signs $\hib{s}$ of $\qdd$, and in the last two unless it has the kind $\mu$ of $z$.
\begin{center}\small
\begin{tabular}{llll}\toprule
aggregate $l$ & windows & $\lambda(l,1)$ & numbers\\\midrule
$(\hib{s},0)$ of $\mathbf N_1$ & $[w_u]\cap[\qdFac(\qdd,1,e)]$ & $\lambda[\hib{s},1]$ & $4+4$ (c), (e)\\
$(\hib{s},1)$ of $\mathbf N_1$ & $[w_u\cap W(\qdd,h)]\cap[\qdFac(\qdd,0,e)]$ & $\lambda[\hib{s},0]$ & $12+4$ (d), (e)\\
$(\hib{s},a)$ of $\mathbf N_2$ & $[w_u]\cap[W^\circ(\qdd,\bar a,e)]$ & $\lambda[\hib{s},\bar a]$ & $4+4$ (c), (a)\\
$(\hib{s},\delta,a)$ of $\mathbf O$ & $[w_u\cap W(\qdd,h)]\cap[\qdWin(\qdb(\qdd),\upsilon,\bar a,e)]$ & $\lambda[\hib{s},\bar a]$ & $12+4$ (d), (e)\\
of $\mathbf S$ & $[W']$ & $\lambda(+,\rwrt)$ & $5$ (f)\\
$(\mu,0)$ of $\mathbf C$ & $[W_1(z)]$ & $\lambda(+,\rwrt)$ & $5$ (f)\\
$(\mu,1)$ of $\mathbf C$ & $[W_0(z)]$ & $\lambda(+,\rwlf(\mu))$ & $12$ (f)\\\bottomrule
\end{tabular}
\end{center}
This proves (Sector-cross), (Unknown-remainders) and (Share-remainders).
\end{proof}

\begin{theorem}\label{pke-from-three-xors:quad:thm:instance}
Let a skeleton and labels over $\qdTm$ be given. Define a quadratic generator with types $\qdTy(b)$ and components $(\varrho,\qde)\in\qdRo\times\mathcal H^{\qdlen}$ of role $\varrho$: the window of $(\varrho,\qde)$ is that of the element of $\Gamma_\varrho$ that is mapped to $\qde$, and $X$ if there is none.
\begin{enumerate}[label=(\alph*)]
\item Every window is $40$-large, and every window of a role $(t,a)$ is $40$-large at $\lambda(t,a)$.
\item There is an absolute constant $c_2$ such that the quadratic generator is secure at $(s',Z_0^{c_2}\eps)$ whenever the skeleton is secure at $(Z_0;s,\eps)$ and $s'+Z_0^{c_2}\le s$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) This is clear for $X=\set\emptyset$ and for the roles $\circ$ and $(l,1)$. Letters in parentheses refer to Lemma~\ref{pke-from-three-xors:quad:lem:basic}. For sectors use (a), (b). For a role $(l,0)$ the windows are those of the posts:
\begin{itemize}[nosep]
\item $\qdWin(\qdb,\upsilon,a,e)$ for the aggregate $(\hib{s},\delta,a)$ of $\mathbf O$, which is $4$-large at $\lambda[\hib{s},a]$ by (e);
\item $W(\qdd,h)\cap\qdFac(\qdd,0,e)$ and $\qdFac(\qdd,1,e)$ with $\hib{s}(\qdd)=\hib{s}$ for the aggregates $(\hib{s},0)$, $(\hib{s},1)$ of $\mathbf N_1$, which are $12$-large at $\lambda[\hib{s},0]$ and $4$-large at $\lambda[\hib{s},1]$ by (d), (e);
\item $W^\circ(\qdd,a,e)$ for the aggregate $(\hib{s},a)$ of $\mathbf N_2$, which is $4$-large at $\lambda[\hib{s},a]$ by (a);
\item $W_a(z)$ with $z$ of kind $\mu$ for the aggregate $(\mu,a)$ of $\mathbf C$.
\end{itemize}
For the windows in the last item and for the aggregates of $\mathbf S$ use (f).

(b) By Lemma~\ref{pke-from-three-xors:quad:lem:count} and (Skel-size) the numbers $|\qdB|$, $|\qdD|$, $|\rwSh|$, $2^M$, $|\qdC|^2$, $|\mathcal H|^{\rwwd(b,6m)}$ and $20b+36\le8\cdot\qdlen\le2^{\qdlen}$ are at most $Z_0$; here $\qdlen\ge\max(2^{b+3},40)$. By Lemmas~\ref{pke-from-three-xors:quad:lem:rename}, \ref{pke-from-three-xors:quad:lem:plan}, \ref{pke-from-three-xors:quad:lem:comp} and Theorem~\ref{pke-from-three-xors:rows:thm:fall}(a), the constituents $\mathbf O,\mathbf N,\mathbf C,\mathbf S$ are secure with loss factors $1+2^{M+2}|\qdC|$, $2|\qdC|^2+2|\qdC|$, $2$ and $6bZ_0^2$, so all are secure at $(s,Z_0^3\eps)$. Condition (Skel-hint) remains true with $Z_0^3\eps$ in place of $\eps$, and there are at most $Z_0^2$ posts. Theorem~\ref{pke-from-three-xors:quad:thm:quad}, with $Z_0^2$ and $Z_0^3\eps$, and Lemma~\ref{pke-from-three-xors:quad:lem:good} give $\qdG[\qdW]\ind{s'}{Z_0^{c_2}\eps}\Un(\Tab)$ for $c_2=2c_1+3$.

Each $\qdW_\varrho$ is the sum of the spaces $\Bl(W)$ over the windows $W$ of the elements of $\Gamma_\varrho$: for $\mathcal U$ and $\Xi_l$ since $\Bl(W)\subseteq\Bl(\set L)$ if $\set L\subseteq W$, for the aggregates of $\mathbf S$ by Theorem~\ref{pke-from-three-xors:rows:thm:fall}(b), and otherwise by definition. Constants are blind to every window and $\mathcal H^{\qdlen}\ne\emptyset$, so the role sums of the quadratic generator range over the spaces $\qdW_\varrho+\Bl(X)$, which lie in $\mathcal U=\qdW_\circ$ by (a). Apply Lemma~\ref{pke-from-three-xors:quad:lem:words}(c),(b).
\end{proof}

\subsection{The quadratic generator at a prescribed cut}\label{pke-from-three-xors:quad:sec:cut}

We appeal twice to the fact that Theorem~\ref{pke-from-three-xors:quad:thm:instance} holds for every labeling of the coordinates. A set $S$ is given to us as the \emph{cut}. For each type $t$ we set aside one part of a partition, and we label its coordinates $\lambda(t,0)$ outside the cut and $\lambda(t,1)$ inside it. On that part, and within the sets of a few nodes, these labels make the two factors of the type respect the cut. On the remaining coordinates we choose the labels according to a name, so that generators with different names have overlapping windows.

 We define $S^{(0)}=X\setminus S$ and $S^{(1)}=S$ for $S\subseteq X$.

\begin{definition}[Generator family]\label{pke-from-three-xors:quad:def:cut}
Fix a set system. A \emph{generator family} of \emph{term width} $\qdsz$ consists of finite sets $\qdSo$ (\emph{sources} of quadratic generators, not to be confused with sources of literals), $\qdTy$ and $\qdCmp$, pools $\Own(\qdso)$ and literals $\qdcell(\qdso,t)$ for $\qdso\in\qdSo$, $t\in\qdTy$, and windows $\qdwin(\qdso,y,S;\varrho,\qde)$ for $\qdso\in\qdSo$, names $y\in\mathcal H^{\mathcal A}$, sets $S\subseteq X$, roles $\varrho\in\qdRo$ and $\qde\in\qdCmp$, such that
\begin{description}[leftmargin=2em]
\item[(Gen-pools)] $\Own(\qdso)$ and $\Own(\qdso')$ are non-conflicting for $\qdso\ne\qdso'$, and $\qdcell(\qdso,t)\in\Own(\qdso)$;
\item[(Gen-cut)] $\qdwin(\qdso,y,S;(t,a),\qde)$ is $(\{\qdcell(\qdso,t)\},\qdsz)$-large in $S^{(a)}$;
\item[(Gen-large)] $\qdwin(\qdso,y,S;\varrho,\qde)$ is $(\Own(\qdso),\qdsz)$-large;
\item[(Gen-names)] $\qdwin(\qdso,y,S;\varrho,\qde)\cap\qdwin(\qdso,y',S';\varrho',\qde')$ is $(\Own(\qdso),2\qdsz)$-large if $y\ne y'$.
\end{description}
It \emph{is secure at $(s,\eps)$} if for all $\qdso,y,S$ the quadratic generator with the components $(\varrho,\qde)\in\qdRo\times\qdCmp$ of role $\varrho$ and the windows $\qdwin(\qdso,y,S;\varrho,\qde)$ is secure at $(s,\eps)$.
\end{definition}

\begin{definition}[Embeddings of the template, source data]\label{pke-from-three-xors:quad:def:sources}\label{pke-from-three-xors:quad:def:relabel}
Let $\qdSg$ be a signature with regions $\mathcal A$ and chunks $\mathcal H$. An \emph{embedding} $\iota$ of $\qdTm$ in $\qdSg$ consists of injective maps, all written $\iota$, from the region codes, bipartitions, partitions and parts of $\qdTm$ to those of $\qdSg$. It \emph{occupies} the images of the region codes, bipartitions and partitions. It maps literals over $\qdTm$ injectively to literals over $\qdSg$, fixing nodes, signs, regions and chunks. For a label $\lambda$ over $\qdSg$ let $\iota^*\lambda$ be the label over $\qdTm$ with the components $\lambda^1(\iota c)$, $\lambda^2(\iota c,j,\chi)$, $\lambda^3(\iota p)$, and with $(\iota^*\lambda)^4(q)=i$ if $\lambda^4(\iota q)=\iota i$, and $*$ if there is no such $i$.

\emph{Source data} for a finite set $\qdSo$ consist of pairwise different parts $i_t$, $t\in\qdTy(b)$, and $i_{\mathrm{free}}$ of $\qdSg$ and, for each $\qdso\in\qdSo$, a partition $q(\qdso)$, a region code $c(\qdso)$ and embeddings $\iota_{\qdso,\chi}$, $\chi\in\mathcal H$, of $\qdTm$, such that the sets $\{q(\qdso),c(\qdso)\}$ and the sets occupied by the embeddings $\iota_{\qdso,\chi}$, for all $\qdso$ and $\chi$, are pairwise disjoint. Let $\Own(\qdso)$ be the set of the literals of $q(\qdso)$, of $c(\qdso)$ and of everything that some $\iota_{\qdso,\chi}$ occupies.
\end{definition}

We see by inspection of the four kinds of literals that $\iota^*\lambda$ satisfies $l$ if and only if $\lambda$ satisfies $\iota l$, and that $\iota l,\iota l'$ conflict only if $l,l'$ conflict. Each source of quadratic generators uses $1+(4b+10)|\mathcal H|$ region codes, $(b+1)|\mathcal H|$ bipartitions and $1+6|\mathcal H|$ partitions. It is sufficient to have $20b+37$ parts.

\begin{theorem}[Generator family]\label{pke-from-three-xors:quad:thm:cut}
Let a skeleton, a signature $\qdSg$ with regions $\mathcal A$ and chunks $\mathcal H$, labels $\lambda_x$ over $\qdSg$ and source data for $\qdSo$ be given. For $\qdso\in\qdSo$, $y\in\mathcal H^{\mathcal A}$ and $S\subseteq X$ define labels over $\qdTm$ by
\[\lambda'_x=\begin{cases}\lambda(t,a)&\text{if }\lambda^4_x(q(\qdso))=i_t\text{ and }x\in S^{(a)},\\ \iota^*_{\qdso,y_j}\lambda_x\text{ with }j=\lambda^1_x(c(\qdso))&\text{if }\lambda^4_x(q(\qdso))\text{ is none of the }i_t,\end{cases}\]
and let $\qdwin(\qdso,y,S;\varrho,\qde)$ be the windows of the quadratic generator of Theorem~\ref{pke-from-three-xors:quad:thm:instance} for these labels.
\begin{enumerate}[label=(\alph*)]
\item These windows, the pools $\Own(\qdso)$ and the literals $\qdcell(\qdso,t)=(+,q(\qdso),i_t)$ form a generator family of term width $\qdsz=42$ in the set system with the labels $\lambda_x$, with at most $20b+36$ types and $\qdCmp=\mathcal H^{\qdlen}$.
\item If the skeleton is secure at $(Z_0;s,\eps)$ and $s'+Z_0^{c_2}\le s$, the generator family is secure at $(s',Z_0^{c_2}\eps)$.
\item The generator family depends only on the skeleton with the injective maps fixed for it, the labels and the source data, and not on $\varphi$, $v_0$, the ranks in \textup{(Skel-hint)}, pads, $s$ or $\eps$. Let the finite sets be given as lists, and let these maps be positions in lexicographic order. Then for given $\qdso,y,S$ the list of all windows, and terms as in \textup{(Gen-cut)} and \textup{(Gen-large)}, can be computed from these data in time polynomial in their length and in $|\mathcal H|^{\qdlen}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(b) is Theorem~\ref{pke-from-three-xors:quad:thm:instance}(b).

(a) Write $\set\cdot$ for sets in the system with the labels $\lambda_x$ and $\set\cdot'$ for those with the labels $\lambda'_x$; the sets of nodes are the same. Condition (Gen-pools) holds since the pools have no common source. Let $W=\qdwin(\qdso,y,S;\varrho,\qde)$. By Theorem~\ref{pke-from-three-xors:quad:thm:instance}(a), $W\supseteq\set L'$ for a consistent term $L$ over $\qdTm$ with at most $40$ literals, which $\lambda(t,a)$ satisfies if $\varrho=(t,a)$.

(Gen-cut) Let $L_1$ consist of $\qdcell(\qdso,t)$ and the nodes in $L$. A coordinate $x\in S^{(a)}\cap\set{L_1}$ has $\lambda'_x=\lambda(t,a)$ and lies in the sets of the nodes of $L$, so $x\in\set L'$.

(Gen-large) For a region $j$ and a chunk $\chi_0$ let $L_j^\circ=\{(+,q(\qdso),i_{\mathrm{free}}),(+,c(\qdso),j,\chi_0)\}$. A coordinate $x\in\set{L^\circ_j}$ has $\lambda'_x=\iota^*_{\qdso,y_j}\lambda_x$. Hence $\set{L^\circ_j\cup\iota_{\qdso,y_j}L}\subseteq\set L'$ for every $j$. This term has at most $42$ literals, all nodes or in $\Own(\qdso)$, and it is consistent since $\iota_{\qdso,y_j}L$ is and conflicting literals have the same source.

(Gen-names) Let $L_2$ be the term for the second window, and choose $j$ with $y_j\ne y'_j$. By the inclusion just shown, the set of $L_j^\circ\cup\iota_{\qdso,y_j}L\cup\iota_{\qdso,y'_j}L_2$ lies in both windows. The term has at most $82$ literals, and it is consistent since the two embeddings occupy disjoint sets.

(c) The domains of the name maps in Construction~\ref{pke-from-three-xors:quad:con:instance}, each individual $\Gamma_\varrho$ and the index sets used at each of the $b\le\qdlen$ stages of the descent have at most $|\mathcal H|^{\qdlen}$ elements by Lemma~\ref{pke-from-three-xors:quad:lem:count}, \eqref{pke-from-three-xors:rows:eq:count} and~\eqref{pke-from-three-xors:rows:eq:count2}, and can be listed. There are $O(b+1)$ roles. To compute a name, write the zero-based lexicographic position in base $|\mathcal H|$ with $|\mathcal A|$ digits, using the given order on $\mathcal H$. For a component index use $\qdlen$ digits instead. This avoids enumerating the full name space. Each window is obtained from the sets $\set l$ of literals, the sets $S^\pm_c(y)$ of names, paths, the sets of the filtration and windows of the previous stage by a bounded number of Boolean operations (Constructions~\ref{pke-from-three-xors:quad:con:instance} and~\ref{pke-from-three-xors:rows:con:stage}); none of them depends on the name $n_0$. A term $L$ with the properties above is found by checking all elements of $\Gamma_\circ$.
\end{proof}

By (Gen-large), in a $\kappa$-wise $w$-intersecting system with $\kappa\ge42$, every window of the generator family has at least $w$ elements and every role sum lies in $U_\kappa$. It follows that the quadratic generator expresses a pseudorandom table of $2^n$ bits as a quadratic function of at most $|\qdRo|\,|\mathcal H|^{\qdlen}2^{n-w}$ uniform bits.


\clearpage\part{Construction and security of the noise}\label{part:shift}

\section{The plan for the noise}\label{sec:shift-plan}\label{sec:shifts}

Our task in this part is to construct the noise required by the compression scheme. Proposition~\ref{pke-from-three-xors:block:prop:use} reduces the claim to choosing the spaces of the noise so that the noise is thin and invariant under shifts. We do this using pads, the results of Part~\ref{part:generator}, and a hint problem and a weak PRF that both have small depth. The result is Theorem~\ref{pke-from-three-xors:identity:thm:shift}.

We once again use the garbling from Section~\ref{sec:generator-plan}, although two differences make the argument much longer. Because the noise lacks a uniform summand $Y_0$, thin remainders no longer disappear. In addition, the spaces must work for both orders of the two specifications, without letting the windows shrink forever. In this section we describe the reduction informally and mostly suppress the windows.

\subsection{What the reduction must write down}

Recall the noise vector from Definition~\ref{pke-from-three-xors:block:def:chart}. Its first component is
\[
z_*=\sum_gm_gf_g+\sum_\blp z_{(\blp,0)}z_{(\blp,1)},\qquad\text{where}\quad z_l=t_l+\sum_em_{h(l,e)}\,q_{l,e}+m_{g(l)}\,p_l ,
\]
and its other components are the primed factors
\[
z'_{l'}=t'_{l'}+\sum_ef_{h'(l',e)}\,q'_{l',e}+f_{g'(l')}\,p'_{l'} .
\]
The reduction receives an instance of the hint problem with hidden bits $c$ and tries to find the bit $\tau=c_{v_0}$. After drawing a shift with components $m_*\zeta_*$ and $\zeta'_{l'}$, it sets out to write down
\[
\text{the noise vector}\;+\;c_{v_0}\cdot\text{the shift}.
\]
If the reduction can do this, a distinguisher that detects the shift will reveal the bit.

Since the distinguisher is given the tables $m_g$, $t_l$, $q_{l,e}$ and $p'_{l'}$, the reduction must know them. The hidden tables are $f_g$, $p_l$, $t'_{l'}$ and $q'_{l',e}$. The reduction uses these as places to put things it does not know. They can depend arbitrarily on $c$, as long as they look uniform in their spaces.

As for the aggregates, we publish them and claim every identity only at their common zeros, where all their multiples vanish. For independent uniform aggregates in spaces containing the constant table $1$, each point survives the next aggregate with conditional probability $1/2$. Thus the expected density of the common zeros after $a$ aggregates is $2^{-a}$. For pointed specifications and uniform $\sigma\in\mathsf S'$, each product contributes a factor of $1/2$ to the pointwise bias of $\mathsf E(\sigma)$ by Lemma~\ref{pke-from-three-xors:block:lem:range}(b). Theorem~\ref{pke-from-three-xors:identity:thm:shift} bounds both counts by $O(u(D+1))$, where $D$ bounds twice the depth of the circuit pair. In Appendix~\ref{pke-from-three-xors:sec:uniform}, $D=2(W+5)$ grows. The choice $p=cu(D+1)$ covers both counts, and Lemma~\ref{pke-from-three-xors:uniform:lem:numbers}(b) gives $c_0(p+3)\le\ell$.

\subsection{One cancellation}

Let us start by looking at the first component. An unknown term now has the form
\[
m_g\,m_{g'}\cdot w\cdot A ,
\]
with two frames $g$ and $g'$, an unknown value $w$ and a known table $A$. The first term of this form is $c_{v_0}m_*\zeta_*$, which has both frames equal to $g_*$.

We cancel one of these terms using a noise product $z_0z_1$ with the same two frames. Each of its hidden tables $p_a$ is a known mask $p^\circ_a$ plus a \emph{planted} table $\hat p_a$. Writing $z^\circ_a$ for the factor as it would be with nothing planted, we have
\[
z_0z_1\;=\;\underbrace{\vphantom{m_{g'}}z^\circ_0z^\circ_1}_{\text{known}}\;+\;\underbrace{m_g\,z^\circ_1\,\hat p_0+m_{g'}\,z^\circ_0\,\hat p_1}_{\text{induced terms}}\;+\;m_g\,m_{g'}\,\hat p_0\hat p_1 .
\]
We have recovered the gate identity~\eqref{eq:gate}. Our goal is for $\hat p_0\hat p_1$ to equal $w\cdot A$.

At a gate, where $w$ is a product $w_0w_1$ of two wires, we copy $A$ to a product $K_0K_1$ of fresh tables and then plant $w_0K_0$ and $w_1K_1$. At an input, $w$ is a \emph{junta} (a function of a bounded number of hidden bits). There we share $A$ as $K^0_0K^0_1+K^1_0K^1_1$ and plant the pair $K^w_0,K^w_1$ that $w$ selects. The circuit decrypts that pair with the labels, so both tables are wires at its top.

The \emph{induced terms} are also unknown terms of the form above, because each $z^\circ_a$ is affine in the tables $m$. Those from a gate go one level down, whereas those from an input go to the top, returning to the layer at which the computation began.

Many unknown terms can share one noise product if each has its own cut. However, every level of the circuit has separate noise products, which forces the number of levels to be small. For this reason, instead of the branching program used earlier, we garble a shallow circuit, where both factors of a gate may be tables.

\subsection{Passes}

A thin remainder is left by each cancellation, and also by the cross terms between unknown terms that share a noise product. The only summands that can absorb anything are the $m_gf_g$, since $f_g$ contains a uniform member of the space $\spS$. Because the tables $f_g$ are multiplied with one another in the primed products, the windows of $\spS$ must all overlap. The windows of two remainders, on the other hand, do not necessarily overlap.

This mismatch leads us to treat a remainder as a new unknown term and cancel it again, with other noise products. Each cancellation is called a \emph{pass}. If the two frames differ, pass $0$ makes them equal by moving one table $m_g$ into the known part. Otherwise we begin at pass $1$. Passes $1$ through $33$ each use a fresh part of the set system. The final window contains the union of the $32$ sets from passes $2$ through $33$. Given any $16$ of these unions, we can pick a different pass in each, so the unions overlap (see Lemma~\ref{pke-from-three-xors:noise:lem:full}). We construct the windows of $\spS$ from them. After the last pass we are left with $m_g\cdot w\cdot C$, where $C$ is a \emph{final table} in $\spS$.

A pass must open the factors left behind by the previous pass, but the factors of a pad cannot be opened again. Consequently, the tables opened in the passes are outputs of the quadratic generator. Its factors are uniform, which allows each of them to be replaced in turn by an output of the generator. The replacement can be repeated to any constant depth, making every such table the root of a \emph{tree} of tables with ever larger windows.

\subsection{Absorbing the final tables}

We can add $w\cdot C$ to $f_g$ only if $w$ is itself blind to such a union. A junta, being a single bit, is automatically blind to it. A wire that takes part in decrypting a table is blind to the window of that table, but a planted table $K^w_a$ does not have a large enough window.

The tables $32$ steps down the tree of $K^w_a$ do have large enough windows, so the circuit decrypts those tables, not $K^w_a$ itself. Its top levels rebuild $K^w_a$ from them. We have not said what becomes of the final tables of the top levels. At those levels $w$ is a product of two vertices of selected trees, so it is one of four known tables, and two juntas indicate which table it is. We \emph{transfer} such a term to the inputs, where it joins a later pass than the one that planted those trees.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Levels of the circuit&Their induced terms go&Their final tables are\\
\midrule
rebuilding the selected trees&one level down&transferred to the inputs\\
computing labels and decrypting&one level down&added to $f_g$\\
the inputs&to the top level&added to $f_g$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The other components}

A primed factor $z'_{l'}$ is made easier by its uniform summand $t'_{l'}$, which absorbs remainders as $Y_0$ did. The factor starts with unknown terms of two kinds: its shift $c_{v_0}\zeta'_{l'}$, and $p'_{l'}$ times all our additions to $f_{g'(l')}$. We cancel them in its two products $f_hq'$, with one product carrying the inputs and the other carrying the gates. We cannot do this until our additions to $f_g$ are expressed by wires, so for a junta $w$ we split $w\cdot C$ into a uniform table $\Psi$ and a second table $\Psi+w\cdot C$ for the circuit to decrypt.

This plants tables in $f_h$ that show up again in the first component through $m_hf_h$. We keep their effect simple by garbling a branching program here after all. An edge of a branching program reads at most one hidden bit, so every table planted in $f_h$ is a sum of known tables times functions of one hidden bit. From the point of view of the first component, these are just more unknown terms at the inputs.

\subsection{Why it ends, and why it hides}

The planting does not depend on what is cancelled. The reduction exploits this: it lists every possible form of an unknown term at the start and plants for all of them, which fixes all the induced terms. Only remainders and transfers depend on other terms, and they can be computed by taking the passes in order at the gates and then doing the same at the inputs (Proposition~\ref{pke-from-three-xors:shift:prop:data}).

The main challenge is to show that the list can be kept finite (Corollary~\ref{pke-from-three-xors:shift:cor:pay}). A planted table inherits its window from the term it cancels, and an induced term multiplies it by a part of some $z^\circ$. The window thus gets intersected with more sets at each level, but only $\kappa$ sets are sure to overlap. The spaces are designed to bound the number of times each part of a window is intersected, in a way explained in Section~\ref{pke-from-three-xors:noise:sec:why}.

Finally, all the tables must look uniform and independent, even to an observer who knows $c$. The hybrids once again start from the labels that are not selected. They work their way up the levels, taking the passes within each level from last to first, and finish with the selected sides of the sharings (Theorem~\ref{pke-from-three-xors:identity:thm:hide}).

\paragraph{The sections of this part.} In Section~\ref{pke-from-three-xors:sec:forest} we build the trees, and also versions of copying and sharing whose remainders can be opened again. We choose the spaces of the noise and prove that it is thin in Section~\ref{pke-from-three-xors:sec:noise}, then take up the primed factors in Section~\ref{pke-from-three-xors:sec:lanes}. The reduction for the first component is defined in Section~\ref{pke-from-three-xors:sec:shift}, where its list of unknown terms is proved to be complete. Section~\ref{pke-from-three-xors:sec:identity} adds up the identities, goes through the hybrids and fixes the constants.

\section{Tables that can be opened repeatedly}\label{pke-from-three-xors:sec:forest}

The reduction for the quadratic generator rewrote each unknown term once and let a uniform thin table absorb the \emph{remainder}. The remainder now has to be rewritten again, over successive passes. The tools Open, Copy and Share of Section~\ref{sec:tools} are rebuilt in this section to accept their own remainders as input.

Pads are poorly suited to this, because a pad can be \emph{opened}, that is, written as a sum of products, only once. Its factors might not look uniform, and that keeps us from replacing them by further pads. Quadratic generators now offer us a better source of products. Their factors are uniform, so each factor can itself be the output of a quadratic generator. This can be continued to any constant depth, as in the tree of Goldreich, Goldwasser and Micali~\cite{ggm}. The reduction will draw its tables as the roots of such trees and will compute with polynomials in their vertices.

We take as given a generator family (Theorem~\ref{pke-from-three-xors:quad:thm:cut}) and, for the sharing, also pads and secure row schemes. Two theorems will be proved from these.
\begin{itemize}
\item The \emph{normal form} (Theorem~\ref{pke-from-three-xors:forest:thm:norm}) rewrites the known parts of many unknown terms, modulo a constant number of aggregates, as products at cuts of our choice plus remainders. Followed by one more pair of posts (Lemma~\ref{pke-from-three-xors:forest:lem:rekey}), it is the new version of Copy.
\item The \emph{symbolic sharing} (Theorem~\ref{pke-from-three-xors:forest:thm:share}) is the new version of Share.
\end{itemize}
Both describe their remainders down to the individual monomials. The next pass knows from this description what each monomial is blind to and which of its factors can be opened.

We will be occupied almost entirely with keeping track of windows. Only the values of the roots (Lemma~\ref{pke-from-three-xors:forest:lem:key}(d)) and the hiding property of the sharing involve indistinguishability. The aggregates of the normal form are proved to look uniform in Section~\ref{pke-from-three-xors:sec:identity}.

\paragraph{Conventions.} We fix a set system on $X$, follow the conventions of Section~\ref{pke-from-three-xors:sec:rows} and use Lemma~\ref{pke-from-three-xors:pads:lem:fresh}(a)--(d) without mention. Except in the phrase \emph{unknown term}, a term is a set of literals (Definition~\ref{pke-from-three-xors:pads:def:sig}). The \emph{literals of} a region code, bipartition or partition are the literals with this source. A set $W\subseteq X$ is \emph{$(\Own,c)$-large} if it is $(\Own,c)$-large in $X$ (Definition~\ref{pke-from-three-xors:pads:def:fresh}), that is, if it contains $\set\theta$ for an $(\Own,c)$-term $\theta$. Multisets are finite, $\emptyset$ is also the empty multiset, $+$ is the sum of multisets, and $T+T'=\{\tau+\tau':\tau\in T,\tau'\in T'\}$ for sets $T,T'$ of multisets. An intersection of no sets is $X$. In this section, words such as class, root, path, origin, component and share receive new definitions. Variables such as $b,e,n,p,q,r,t,z,\pi,\zeta,\varrho$ change their meaning from one subsection to another.

\subsection{Polynomials in symbols}\label{pke-from-three-xors:forest:sec:poly}

Before we can rewrite a remainder again, we need to know three things about each of its monomials. The first is a window $F$ common to all its factors. The second is a further set $G$ that its coefficient is blind to, needed because the coefficient is a plain table and can never be opened. The third is the list of the classes of its symbols, which will control how each symbol is opened.

\begin{definition}\label{pke-from-three-xors:forest:def:mon}
A \emph{set of symbols} is a finite or infinite set $\foSy$ with a \emph{window} $\fowin\upsilon\subseteq X$ and a \emph{class} $\focl\upsilon$ (an element of some fixed set of classes) for each $\upsilon\in\foSy$. Let $\foPoly=\foPoly(\foSy)$ be the ring of polynomials over $\Tab$ in indeterminates $\fox\upsilon$, $\upsilon\in\foSy$. Each $f\in\foPoly$ is a finite sum $\sum_\mu f_\mu\fox{}^\mu$ over multisets $\mu$ of symbols, with $\fox{}^\mu=\prod_{\upsilon\in\mu}\fox\upsilon$ and tables $f_\mu$. The summands with $f_\mu\ne0$ are the \emph{monomials} of $f$, so a monomial includes its coefficient. The multiset of the classes of the members of $\mu$ is the \emph{multidegree} of $\mu$. In the text a symbol also stands for its indeterminate.

For $F,G\subseteq X$ and a set $T$ of multisets of classes, $\foMon(F,G,T)$ is the set of all $f$ such that for every $\mu$ with $f_\mu\ne0$
\[F\subseteq\fowin\upsilon\ \text{ for all }\upsilon\in\mu,\qquad f_\mu\in\Bl(F\cup G),\qquad\text{the multidegree of $\mu$ lies in $T$.}\]
A polynomial is \emph{on} the triple $(F,G,\tau)$ if it lies in $\foMon(F,G,\{\tau\})$. We write $(F;\tau)$ for $(F,X,\tau)$; the coefficients are then constants. A \emph{sum on} a set of triples is a finite sum of polynomials each of which is on a triple of the set. A polynomial \emph{reads only} $A\subseteq\foSy$ if all symbols in its monomials lie in $A$; these polynomials form a subring that contains $\Tab$.

An \emph{assignment} is a map $\val\colon\foSy\to\Tab$. It defines the $\Tab$-algebra homomorphism $\ev\colon\foPoly\to\Tab$, $\fox\upsilon\mapsto\val\upsilon$, and it is \emph{valid} if $\val\upsilon$ is blind to $\fowin\upsilon$ for all $\upsilon$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:forest:lem:mon}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\foMon(F,G,T)$ is an $\F$-vector space. It contains the monomials of its members, and it consists of the sums on the triples $(F,G,\tau)$, $\tau\in T$.
\item $\foMon(F,G,T)\subseteq\foMon(F',G',T')$ if $F'\subseteq F$, $F'\cup G'\subseteq F\cup G$ and $T\subseteq T'$.
\item If $f\in\foMon(F,G,T)$ and $g\in\foMon(F',G',T')$, then $fg$ lies in $\foMon(F\cap F',(F\cup G)\cap(F'\cup G'),T+T')$, and hence in $\foMon(F\cap F',G\cap G',T+T')$. In particular, the product of polynomials on $(F,G,\tau)$ and $(F';\tau')$ is on $(F\cap F',F\cup G,\tau+\tau')$, and the product of polynomials on $(F_j;\tau_j)$ is on $(\bigcap_jF_j;\sum_j\tau_j)$.
\item $\fox\upsilon$ is on $(\fowin\upsilon;\{\focl\upsilon\})$, and a table blind to $F\cup G$ is on $(F,G,\emptyset)$.
\item If $f\in\foMon(F,G,T)$ and the assignment is valid, then $\ev f$ is blind to $F$. If $f$ reads only $A$, then $\ev f$ depends only on the values of the symbols in $A$.
\item Let $\foSy'$ be a set of symbols, $U(\fok)$ a set of multisets of classes for each class $\fok$, and $\phi_\upsilon\in\foPoly(\foSy')$ a member of $\foMon(\fowin\upsilon,X,U(\focl\upsilon))$ for each $\upsilon\in\foSy$. The substitution $\fox\upsilon\mapsto\phi_\upsilon$ maps $\foMon(F,G,T)$ into $\foMon(F,G,\bigcup_{\tau\in T}\sum_{\fok\in\tau}U(\fok))$, the empty sum being $\{\emptyset\}$.
\item For polynomials $f_1,\dots,f_k$, a symbol $\upsilon$ and fixed values of the other symbols, $(\ev f_1,\dots,\ev f_k)$ is a $1$-local function of $\val\upsilon$.
\item If $f$ reads only $A$ and is a sum on a set of triples, then $f$ is a sum of polynomials of the form $a\fox{}^\mu$, $a\in\Tab$, each of which reads only $A$ and is on a triple of the set.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $(f+g)_\mu\ne0$, then $f_\mu\ne0$ or $g_\mu\ne0$, which gives the conditions on the symbols and on the multidegree; and both $f_\mu$ and $g_\mu$ are blind to $F\cup G$. The remaining claims of (a), and (b) and (d), follow from the definition.

(c) By (a) let $f=a\fox{}^\mu$, $g=a'\fox{}^{\mu'}$. Then $fg=aa'\fox{}^{\mu+\mu'}$, and $aa'$ is blind to $(F\cup G)\cap(F'\cup G')$, a set that contains $F\cap F'$ and $G\cap G'$.

(e) All factors of the value of a monomial are blind to $F$.

(f) The image of a monomial $a\fox{}^\mu$ is $a\prod_{\upsilon\in\mu}\phi_\upsilon$. By (b) and (c) the product lies in the set $\foMon(F,X,\sum_{\upsilon\in\mu}U(\focl\upsilon))$, and $a$ is on $(F,G,\emptyset)$; apply (c) and (b).

(g) The bit $(\ev f_i)(x)$ is a function of the single bit $(\val\upsilon)(x)$, so it is a constant, this bit or its negation.

(h) Let $f=\sum_if^{(i)}$ with each $f^{(i)}$ on one triple. Then $f=\sum f^{(i)}_\mu\fox{}^\mu$, the sum over all $i$ and over those $\mu$ with $f_\mu\ne0$.
\end{proof}

By distributivity, (c) extends to sums on sets of triples. We will use (a)--(d) without citing them.

\begin{definition}\label{pke-from-three-xors:forest:def:cong}
For a set $\mathcal I\subseteq\foPoly$ we write $f\equiv g\pmod{\mathcal I}$ if $f+g$ lies in the ideal generated by $\mathcal I$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:forest:lem:cong}
Congruences modulo $\mathcal I$ may be added and multiplied. If $f\equiv g\pmod{\mathcal I}$, then for every assignment $(\ev f)(x)=(\ev g)(x)$ at all points $x$ at which the values of all members of $\mathcal I$ vanish.
\end{lemma}
\begin{proof}
The quotient map by the ideal generated by $\mathcal I$ respects addition and multiplication. At a common zero $x$ of the evaluated generators, the ring homomorphism $f\mapsto(\ev f)(x)$ to $\F$ kills this ideal and hence factors through the quotient.
\end{proof}

The sets $\mathcal I$ will consist of \emph{relations} and \emph{aggregates}. We use relations that evaluate to zero. For keys of depth $e$ this is guaranteed for relations at vertices of depth strictly less than $e$ by Lemma~\ref{pke-from-three-xors:forest:lem:key}(b). The values of the aggregates are visible to the distinguisher. Therefore a congruence is an equality at the common zeros of the aggregates. Definition~\ref{pke-from-three-xors:block:def:shift} requires nothing stronger. The congruence of Section~\ref{sec:tools} discarded remainders, but this one does not, and we always write them out.

\subsection{Forests}\label{pke-from-three-xors:forest:sec:forest}

A forest fixes from the start how every table will be opened. A vertex stands for a table, and its children stand for the uniform tables of the quadratic generator that outputs it. The factors of that generator respect its cut only inside the set of a short term, which we name first.

Fix a generator family of term width $\foc$ (Definition~\ref{pke-from-three-xors:quad:def:cut}) with sources $\qdso\in\qdSo$, types $t\in\qdTy$, roles $\varrho\in\qdRo=\{\foX\}\sqcup(\qdTy\times\{0,1\})$, pools $\Own(\qdso)$, literals $\qdcell(\qdso,t)$ and windows $\qdwin(\qdso,y,S;\varrho,\qde)$, $\qde\in\qdCmp$, and recall that $S^{(0)}=X\setminus S$, $S^{(1)}=S$. Up to Section~\ref{pke-from-three-xors:forest:sec:norm}, a source is an element of $\qdSo$. Let $\foNd$ be the family of the sets of at most $\foc$ nodes of the set system. The \emph{core terms} are the terms
\[\foco(\qdso,t,\fom)=\{\qdcell(\qdso,t)\}\cup\fom\qquad(\qdso\in\qdSo,\ t\in\qdTy,\ \fom\in\foNd).\]

\begin{lemma}\label{pke-from-three-xors:forest:lem:co}
The term $\foco(\qdso,t,\fom)$ is an $(\Own(\qdso),\foc+1)$-term, and $\foco(\qdso,t,\fom)\cup\foco(\qdso,t,\fom')$ is an $(\Own(\qdso),2\foc+1)$-term. Every window $\qdwin(\qdso,y,S;(t,a),\qde)$ contains $\set{\foco(\qdso,t,\fom)}\cap S^{(a)}$ for some $\fom\in\foNd$.
\end{lemma}
\begin{proof}
The terms consist of nodes and of one literal of $\Own(\qdso)$. For the last claim let $\fom$ be the set of the nodes in the term that (Gen-cut) of Definition~\ref{pke-from-three-xors:quad:def:cut} provides. This term is contained in $\foco(\qdso,t,\fom)$, so its set contains $\set{\foco(\qdso,t,\fom)}$.
\end{proof}

A member of the generator family is given by a source, a name and a cut. We choose the name separately for each vertex, but vertices of the same class always have the same source. Only a constant number of classes will be used.

\begin{definition}[Forest]\label{pke-from-three-xors:forest:def:forest}
A \emph{step} is an element of $\foSt=\qdRo\times\qdCmp$, and a \emph{path} is a finite string of steps. Let a set of \emph{root classes} be given. A \emph{class} is a pair of a root class and a string of roles; a root class is identified with the class that has the empty string, and $\fok\varrho$ is the class $\fok$ with the role $\varrho$ appended, a \emph{child} of $\fok$. A \emph{forest} consists of
\begin{itemize}[nosep]
\item a finite set of \emph{roots} $r$, each with a root class, a window $\fowin r\subseteq X$ and possibly a \emph{prescribed cut}, a subset of $X$;
\item a source $\fosrc\fok$ and a region code $\focode\fok$ for each class $\fok$;
\item a name $\fonm\upsilon\in\mathcal H^{\mathcal A}$ for each \emph{vertex} $\upsilon=(r,\gamma)$, a pair of a root and a path.
\end{itemize}
The \emph{depth} of $(r,\gamma)$ is the length $|\gamma|$, a root is identified with its vertex of depth $0$, the \emph{children} of $\upsilon=(r,\gamma)$ are the vertices $\upsilon\fost=(r,\gamma\fost)$, $\fost\in\foSt$, and $\upsilon\gamma'=(r,\gamma\gamma')$ is \emph{$|\gamma'|$ steps below} $\upsilon$.

The class $\focl\upsilon$ is the root class of $r$ with the string of the roles in $\gamma$. The \emph{cut} $\focut\upsilon$ is the prescribed cut if $\upsilon$ is a root that has one, and $S^+_{\focode(\focl\upsilon)}(\fonm\upsilon)$ otherwise. Windows are defined along paths by
\[\fowin(\upsilon\fost)=\fowin\upsilon\ \cup\ \qdwin\bigl(\fosrc(\focl\upsilon),\fonm\upsilon,\focut\upsilon;\fost\bigr),\]
where the last set is a window of the generator family. The vertices form a set of symbols. The \emph{role sums}, the \emph{opened form} and the \emph{relation} of $\upsilon$ are
\[\fowd(\upsilon,\varrho)=\sum_{\qde\in\qdCmp}\fox{\upsilon(\varrho,\qde)},\qquad\foop(\upsilon)=\fowd(\upsilon,\foX)+\sum_{t\in\qdTy}\fowd(\upsilon,(t,0))\fowd(\upsilon,(t,1)),\qquad\fox\upsilon+\foop(\upsilon).\]
A class $\fok'$ is \emph{$d$ steps below} $\fok$ if it arises from $\fok$ by appending $d$ roles. For classes and for vertices, \emph{below} means $d$ steps below for some $d\ge0$. Two classes are \emph{comparable} if one is below the other. An \emph{antichain} is a multiset of pairwise incomparable classes; in particular no class occurs twice. Finally $\foOp(\fok)$ is the set of the multisets $\{\fok\foX\}$ and $\{\fok(t,0),\fok(t,1)\}$, $t\in\qdTy$.
\end{definition}

We record multidegrees for the following reason. When we open all the factors of a monomial, their new windows have to overlap, so the factors should use different sources. Their children must do the same when they are opened later. All the classes we ever open will have different sources, so these requirements are satisfied if the multidegree is an antichain. We check in the next lemma that opening preserves this condition.

\begin{lemma}\label{pke-from-three-xors:forest:lem:class}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item The classes $\fok\varrho$ and $\fok\varrho'$ are comparable if and only if $\varrho=\varrho'$. The members of $\foOp(\fok)$ are nonempty antichains of at most two children of $\fok$.
\item Classes below two incomparable classes are incomparable. Classes with different root classes are incomparable.
\item Let $\tau$ be an antichain, and for each $\fok\in\tau$ let $\tau_\fok$ be a nonempty antichain of at most $2^e$ classes below $\fok$. Then $\tau'=\sum_\fok\tau_\fok$ is an antichain and $|\tau|\le|\tau'|\le2^e|\tau|$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Comparable classes with strings of equal length are equal. (b) Let $\fok_1$ be below $\fok$, let $\fok'_1$ be below $\fok'$, and let $\fok'_1$ be below $\fok_1$. Then all four classes have the same root class, and the strings of $\fok$ and $\fok'$ are prefixes of the string of $\fok'_1$, so one is a prefix of the other. (c) follows from (b).
\end{proof}

\begin{lemma}\label{pke-from-three-xors:forest:lem:op}
Let $\upsilon$ be a vertex of class $\fok$, let $\qdso=\fosrc\fok$, $S=\focut\upsilon$ and $D\subseteq\fowin\upsilon$.
\begin{enumerate}[label=(\alph*)]
\item $\fowd(\upsilon,(t,a))$ is a sum on the triples $\bigl(D\cup(\set{\foco(\qdso,t,\fom)}\cap S^{(a)});\{\fok(t,a)\}\bigr)$, $\fom\in\foNd$.
\item $\fowd(\upsilon,\foX)$ is a sum on the triples $(D\cup\set\theta;\{\fok\foX\})$ with $(\Own(\qdso),\foc)$-terms $\theta$.
\item $\foop(\upsilon)$ lies in $\foMon(D,X,\foOp(\fok))$. The role sums and the opened form read only children of $\upsilon$.
\end{enumerate}
\end{lemma}
\begin{proof}
The child $\upsilon(\varrho,\qde)$ has the class $\fok\varrho$, and its window contains $D$ and $\qdwin(\qdso,\fonm\upsilon,S;\varrho,\qde)$. Use Lemma~\ref{pke-from-three-xors:forest:lem:co} for (a) and (Gen-large) of Definition~\ref{pke-from-three-xors:quad:def:cut} for (b).
\end{proof}

The vertices get their values from the bottom up: we draw the deepest ones at random and compute the others from them. Each root ends up looking uniform.

\begin{definition}[Keys]\label{pke-from-three-xors:forest:def:key}
A \emph{key of depth $e$} of a root $r$ is a family of tables $\rwk_r(\gamma)\in\Bl(\fowin(r,\gamma))$, indexed by the paths of length $e$. Keys of depth $e$ of all roots define an assignment: $\val(r,\gamma)=\rwk_r(\gamma)$ if $|\gamma|=e$, $\val(r,\gamma)=0$ if $|\gamma|>e$, and $\val\upsilon=\ev\foop(\upsilon)$ for vertices of depth $e-1,e-2,\dots,0$ in turn.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:forest:lem:key}
Let keys of depth $e$ be given.
\begin{enumerate}[label=(\alph*)]
\item The assignment is valid.
\item The relation of every vertex of depth less than $e$ has the value $0$.
\item $\val(r,\gamma)$ depends only on the tables $\rwk_r(\gamma')$ with $\gamma$ a prefix of $\gamma'$.
\item If the generator family is secure at $(s,\eps)$ and $\rwk_r$ is uniform, then $\val r\ind{s}{\delta}\Un(\Bl(\fowin r))$ for $\delta=(|\foSt|+1)^e\eps$.
\end{enumerate}
\end{lemma}
\begin{proof}
(b) is the definition. (a) and (c) follow by downward induction on the depth from Lemma~\ref{pke-from-three-xors:forest:lem:op}(c) and Lemma~\ref{pke-from-three-xors:forest:lem:mon}(e); to evaluate $\foop(\upsilon)$, all vertices but the children of $\upsilon$ may be given the value $0$.

(d) Let $m_0=0$ and $m_{i+1}=1+|\foSt|m_i$, so that $m_i\le(|\foSt|+1)^i$. We show by induction on $i\le e$ that $\val\upsilon\ind{s}{m_i\eps}\Un(\Bl(\fowin\upsilon))$ for the vertices $\upsilon=(r,\gamma)$ of depth $e-i$. For $i=0$ the value is uniform.

Let $\upsilon$ have depth $e-i-1$. The values of its children are independent by (c), and $\val\upsilon$ is $1$-local in each of them by Lemma~\ref{pke-from-three-xors:forest:lem:mon}(g). Lemma~\ref{pke-from-three-xors:prelim:lem:replace} replaces them by uniform tables blind to their windows with a loss of $|\foSt|m_i\eps$. The result is the value of the quadratic generator of $(\fosrc(\focl\upsilon),\fonm\upsilon,\focut\upsilon)$ at uniform tables blind to the unions of its windows with $D=\fowin\upsilon$, and this quadratic generator is secure on $D$ at $(s,\eps)$ by Lemma~\ref{pke-from-three-xors:quad:lem:restrict}(a).
\end{proof}

We will also need to open a vertex through several depths at once.
Given a vertex $\upsilon$, we set $\foex(\upsilon,0)=\fox\upsilon$ and define $\foex(\upsilon,d+1)$ by applying the substitution $\fox{\upsilon'}\mapsto\foex(\upsilon',d)$ to $\foop(\upsilon)$. If $d(\cdot)$ is a map from classes to $\N$, then $\foEx_d$ denotes the substitution $\fox\upsilon\mapsto\foex(\upsilon,d(\focl\upsilon))$. The letter $d$ stands for a number in part (a) of the lemma that follows, and for such a map in parts (b) and (c).

\begin{lemma}[Expansion]\label{pke-from-three-xors:forest:lem:expand}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\foex(\upsilon,d)$ is a sum on the triples $(\fowin\upsilon;\tau)$, where $\tau$ is a nonempty antichain of at most $2^d$ classes that are $d$ steps below $\focl\upsilon$. It reads only vertices $d$ steps below $\upsilon$, and $\foex(\upsilon,d)\equiv\fox\upsilon$ modulo the relations of the vertices less than $d$ steps below $\upsilon$.
\item Let $f$ be on $(F,G,\tau)$ for an antichain $\tau$ with $d(\fok)\le e$ for all $\fok\in\tau$. Then $\foEx_df$ is a sum on the triples $(F,G,\tau')$, where $\tau'$ is an antichain, $|\tau|\le|\tau'|\le2^e|\tau|$, and each member of $\tau'$ is $d(\fok)$ steps below some $\fok\in\tau$.
\item If $f$ reads only $A$, then $\foEx_df$ reads only vertices below members of $A$, and $\foEx_df\equiv f$ modulo the relations of the vertices less than $d(\focl\upsilon)$ steps below some $\upsilon\in A$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Induction on $d$, for all $\upsilon$ at once. In the step apply Lemma~\ref{pke-from-three-xors:forest:lem:mon}(f) to $\foop(\upsilon)\in\foMon(\fowin\upsilon,X,\foOp(\focl\upsilon))$ and use Lemma~\ref{pke-from-three-xors:forest:lem:class}(a), (c). For the congruence, $\foex(\upsilon',d)\equiv\fox{\upsilon'}$ for the children $\upsilon'$ gives $\foex(\upsilon,d+1)\equiv\foop(\upsilon)\equiv\fox\upsilon$.

(b) follows from (a), Lemma~\ref{pke-from-three-xors:forest:lem:mon}(f) and Lemma~\ref{pke-from-three-xors:forest:lem:class}(c), and (c) follows from (a) and Lemma~\ref{pke-from-three-xors:forest:lem:cong}.
\end{proof}

\subsection{Posting and opening}\label{pke-from-three-xors:forest:sec:moves}

Suppose we want to replace the factor $a$ of a product $ab$ by a polynomial $z$ that does not depend on it. We \emph{post} $a+z$, as in Section~\ref{sec:tools}, and get $ab=zb$ wherever the post vanishes. The many posts are collected into only a few aggregates, so an aggregate is a sum of posts. The other posts in that sum leave a remainder.

Consider a finite set $O$ of \emph{origins} and a map $\fogrp$ from $O$ to a set of \emph{buckets}. For a family $f=(f_o)_{o\in O}$ of polynomials, let $\Lambda_l(f)$ be the sum of the $f_o$ with $\fogrp o=l$. The \emph{foreign part} $\Phi_o(f)$ is the sum of the $f_{o'}$ with $o'\ne o$ and $\fogrp o'=\fogrp o$.

\begin{lemma}[Posting one factor]\label{pke-from-three-xors:forest:lem:post}
For families $a,z,z'$, an origin $o$ and a polynomial $b$,
\[a_ob\equiv z'_ob+\Phi_o(a+z')\,b\]
modulo the aggregate $\Lambda_{\fogrp o}(a+z)$ and the polynomials $z_{o'}+z'_{o'}$, $o'\in O$.
\end{lemma}
\begin{proof}
$a_o+z'_o+\Phi_o(a+z')=\Lambda_{\fogrp o}(a+z')=\Lambda_{\fogrp o}(a+z)+\Lambda_{\fogrp o}(z+z')$.
\end{proof}

By the \emph{message} of $o$ we mean $a_o$. In most applications, $z_o=\sum_r\fox r$ is a sum of roots that belong to $o$ and $z'_o=\sum_r\foop(r)$, in which case $z_o+z'_o$ is a sum of relations.

\begin{lemma}[Posting both factors]\label{pke-from-three-xors:forest:lem:rekey}
For families $a,b,P,Q$ and an origin $o$,
\[a_ob_o\equiv P_oQ_o+\Phi_o(a+P)\,b_o+P_o\,\Phi_o(b+Q)\]
modulo the aggregates $\Lambda_{\fogrp o}(a+P)$ and $\Lambda_{\fogrp o}(b+Q)$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{pke-from-three-xors:forest:lem:post} with $z=z'$ to $a_ob_o$ and then to $b_oP_o$.
\end{proof}

Posting produces a sum of many opened roots, each multiplied by a cofactor. If the roots are opened at one cut but under different names, their products merge into one product of each type, as they did in~\eqref{eq:merge}.

\begin{definition}\label{pke-from-three-xors:forest:def:alike}
A finite family $(\upsilon_k)_{k\in K}$ of vertices is \emph{alike for $(\fok,S,D)$} if all $\upsilon_k$ have the class $\fok$, the cut $S$ and windows that contain $D$, and $k\mapsto\fonm\upsilon_k$ is injective. For any finite family $(\upsilon_k)_k$ and polynomials $b_k$, the \emph{cofactors}, put
\begin{gather*}
\foLf_t=\sum_kb_k\fowd(\upsilon_k,(t,0)),\qquad\foRg_t=\sum_k\fowd(\upsilon_k,(t,1))\qquad(t\in\qdTy),\\
\foRs=\sum_kb_k\Bigl(\fowd(\upsilon_k,\foX)+\sum_t\sum_{k'\ne k}\fowd(\upsilon_k,(t,0))\fowd(\upsilon_{k'},(t,1))\Bigr).
\end{gather*}
\end{definition}

\begin{lemma}[Opening]\label{pke-from-three-xors:forest:lem:open}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\sum_k\foop(\upsilon_k)\,b_k=\sum_t\foLf_t\foRg_t+\foRs$.
\item $\foRg_t$ reads only children of the $\upsilon_k$; $\foLf_t$ and $\foRs$ read only these and the vertices that the $b_k$ read.
\item Let the family be alike for $(\fok,S,D)$, let $\qdso=\fosrc\fok$, and let all $b_k$ be sums on a set $\mathfrak T$ of triples. Then $\foRg_t$, $\foLf_t$ and $\foRs$ are sums on the following triples, respectively, where $\fom\in\foNd$, $(F,G,\tau)\in\mathfrak T$, $\tau_0\in\foOp(\fok)$ and $\theta$ is an $(\Own(\qdso),2\foc)$-term:
\begin{gather*}
\bigl(D\cup(\set{\foco(\qdso,t,\fom)}\cap S);\ \{\fok(t,1)\}\bigr),\\
\bigl(F\cap(D\cup(\set{\foco(\qdso,t,\fom)}\setminus S)),\ F\cup G,\ \tau+\{\fok(t,0)\}\bigr),\\
\bigl(F\cap(D\cup\set\theta),\ F\cup G,\ \tau+\tau_0\bigr).
\end{gather*}
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The product $\foLf_t\foRg_t$ is the sum of the $b_k\fowd(\upsilon_k,(t,0))\fowd(\upsilon_{k'},(t,1))$ over all $k,k'$. The summands with $k'\ne k$ occur in $\foRs$ as well and cancel. (b) is clear.

(c) For $\foRg_t$, $\foLf_t$ and the summands $b_k\fowd(\upsilon_k,\foX)$ use Lemma~\ref{pke-from-three-xors:forest:lem:op}(a), (b). For $k'\ne k$ the names of $\upsilon_k$ and $\upsilon_{k'}$ differ. So by (Gen-names) of Definition~\ref{pke-from-three-xors:quad:def:cut} the windows of any two children $\upsilon_k((t,0),\qde)$ and $\upsilon_{k'}((t,1),\qde')$ both contain $D\cup\set\theta$ for some $(\Own(\qdso),2\foc)$-term $\theta$, and the product of the two symbols is on $(D\cup\set\theta;\{\fok(t,0),\fok(t,1)\})$.
\end{proof}

\subsection{Opening a vertex at many names}\label{pke-from-three-xors:forest:sec:ren}

Although a vertex $\upsilon$ occurs in many unknown terms, it has only one cut. If each of these terms posted a left factor of $\foop(\upsilon)$, a remainder would multiply one term's left factor by another's right factor at the same cut, and might be blind to nothing more than $\fowin\upsilon$. For this reason each unknown term must have a separate way of writing $\fox\upsilon$ as $\sum_t\pi_t\zeta_t$ plus a remainder, at a separate cut. A \emph{renaming} provides one for every bit string $\fostr$ up to a given length.

It repeats, for polynomials, the opening along strings from Definition~\ref{pke-from-three-xors:quad:def:rename}. We append a bit to the string by posting each left factor under a sum of new roots and opening those roots at the new cut. Two posts that share a right factor differ in the appended bit and go to different aggregates. Since a left factor involves only the last two steps, it suffices to have two alternating sources besides the source of $\upsilon$.

The \emph{phases} are $\bullet,0,1$. The phase of a number is defined by $\foph(0)=\bullet$ and $\foph(n+1)=n\bmod2$. In particular, numbers of different parity have different phases. We denote the empty string by $\foemp$ and set $\foHc=\qdTy\times\foNd\times\foNd$.

\begin{definition}[Sets of a renaming]\label{pke-from-three-xors:forest:def:rensets}
Let a set $\foSb$ of \emph{subjects}, a number $M$, sources $\qdso_p$ and region codes $\rwcd_p$ for the three phases $p$, and names $\fonm(\upsilon,\fostr)\in\mathcal H^{\mathcal A}$ for $\upsilon\in\foSb$ and bit strings $\fostr$ of length at most $M$ be given. For $p=\foph|\fostr|$, $t\in\qdTy$, $\fom\in\foNd$ and $\foh=(t_0,\fom_0,\fom)\in\foHc$ put $\focut(\upsilon,\fostr)=S^+_{\rwcd_p}(\fonm(\upsilon,\fostr))$,
\begin{gather*}
\foR(\upsilon,\fostr,t,\fom)=\set{\foco(\qdso_p,t,\fom)}\cap\focut(\upsilon,\fostr),\qquad\foL^\circ(\upsilon,\fostr,t,\fom)=\set{\foco(\qdso_p,t,\fom)}\setminus\focut(\upsilon,\fostr),\\
\foL(\upsilon,\foemp,t,\foh)=\foL^\circ(\upsilon,\foemp,t,\fom),\qquad\foL(\upsilon,\fostr b,t,\foh)=\foR(\upsilon,\fostr,t_0,\fom_0)\cap\foL^\circ(\upsilon,\fostr b,t,\fom)\quad(b\in\F).
\end{gather*}
Let $\Own[p]$ be the union of $\Own(\qdso_p)$ and the set of the literals of $\rwcd_p$; the \emph{pool} of the renaming is $\Own=\Own[\bullet]\cup\Own[0]\cup\Own[1]$. The sets are \emph{conflict-free} if the three sources are different, the three codes are different, $\Own(\qdso_p)$ and the set of the literals of $\rwcd_{p'}$ are non-conflicting for all $p,p'$, and $\fonm$ is injective on the pairs $(\upsilon,\fostr)$ with $\foph|\fostr|=p$, for each $p$.
\end{definition}

The names $\fonm(\upsilon,\fostr)$ and cuts $\focut(\upsilon,\fostr)$, which have a bit string as their second argument, are data of the renaming and should not be confused with the names and cuts of vertices.

\begin{lemma}\label{pke-from-three-xors:forest:lem:cross}
Let the sets of Definition~\ref{pke-from-three-xors:forest:def:rensets} be conflict-free.
\begin{enumerate}[label=(\alph*)]
\item $\Own[p]$ and $\Own[p']$ are non-conflicting for $p\ne p'$.
\item For $j_0\in\mathcal A$, $\chi\in\mathcal H$ and a sign $\sigma$ the term $\foco(\qdso_p,t,\fom)\cup\{(\sigma,\rwcd_p,j_0,\chi)\}$ is an $(\Own[p],\foc+2)$-term. If $p=\foph|\fostr|$ and $\chi$ is the chunk of $\fonm(\upsilon,\fostr)$ in the region $j_0$, its set lies in $\foR(\upsilon,\fostr,t,\fom)$ for $\sigma={+}$ and in $\foL^\circ(\upsilon,\fostr,t,\fom)$ for $\sigma={-}$.
\item If $(\upsilon',\fostr')\ne(\upsilon,\fostr)$ and $|\fostr'|\equiv|\fostr|\pmod2$, then $\foL(\upsilon',\fostr',t,\foh)\cap\foR(\upsilon,\fostr,t,\fom)$ is $(\Own,3\foc+6)$-large.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Pools of different sources of the generator family are non-conflicting by (Gen-pools) of Definition~\ref{pke-from-three-xors:quad:def:cut}, literals of different codes do not conflict (Lemma~\ref{pke-from-three-xors:pads:lem:label}), and the mixed pairs are non-conflicting by assumption.

(b) follows from Lemma~\ref{pke-from-three-xors:forest:lem:co}, Lemma~\ref{pke-from-three-xors:pads:lem:fresh}(c) and Lemma~\ref{pke-from-three-xors:pads:lem:system}(a), (c).

(c) Let $p=\foph|\fostr|$, $p'=\foph|\fostr'|$, $\foh=(t_0,\fom_0,\fom')$. We first show that $W=\foL^\circ(\upsilon',\fostr',t,\fom')\cap\foR(\upsilon,\fostr,t,\fom)$ is $(\Own[p]\cup\Own[p'],2\foc+4)$-large. If $p\ne p'$, take the union of two terms of (b), for any region, and use (a). If $p=p'$, the names $y'=\fonm(\upsilon',\fostr')$ and $y=\fonm(\upsilon,\fostr)$ differ and
\[W=\set{\foco(\qdso_p,t,\fom')\cup\foco(\qdso_p,t,\fom)}\cap S^-_{\rwcd_p}(y')\cap S^+_{\rwcd_p}(y);\]
take the union of the $(\Own(\qdso_p),2\foc+1)$-term of Lemma~\ref{pke-from-three-xors:forest:lem:co} with the pair of literals of $\rwcd_p$ from Lemma~\ref{pke-from-three-xors:pads:lem:system}(c).

If $\fostr'=\foemp$ we are done. Otherwise $\fostr'=\fostr''b$, and $W$ is intersected with $\foR(\upsilon',\fostr'',t_0,\fom_0)$, which is $(\Own[p''],\foc+2)$-large for $p''=\foph|\fostr''|$. The parity of $|\fostr''|$ differs from that of $|\fostr|$ and $|\fostr'|$, so $p''\notin\{p,p'\}$, and (a) applies.
\end{proof}

\begin{definition}[Renaming]\label{pke-from-three-xors:forest:def:ren}
A \emph{renaming} in a forest consists of
\begin{itemize}[nosep]
\item sets as in Definition~\ref{pke-from-three-xors:forest:def:rensets} whose subjects form a finite set of vertices;
\item a class $\fok_\bullet$ and root classes $\fok_0,\fok_1$;
\item pairwise different roots $r(o,\foh)$ for all $\foh\in\foHc$ and all \emph{origins} $o=(\upsilon,\fostr,b,t)$, where $\upsilon\in\foSb$, $|\fostr|<M$, $b\in\F$, $t\in\qdTy$,
\end{itemize}
such that the following hold.
\begin{description}[nosep]
\item[(Conflict-free)] The sets are conflict-free.
\item[(Subjects)] Every subject $\upsilon$ has the class $\fok_\bullet$ and the cut $\focut\upsilon=\focut(\upsilon,\foemp)$.
\item[(Phase classes)] $\fosrc\fok_p=\qdso_p$ for all phases $p$, and $\fok_0,\fok_1$ differ from the root class of $\fok_\bullet$.
\item[(New roots)] The root $r((\upsilon,\fostr,b,t),\foh)$ has the class $\fok_{|\fostr|\bmod2}$, the prescribed cut $\focut(\upsilon,\fostr b)$ and the window $\fowin\upsilon\cup\foL(\upsilon,\fostr,t,\foh)$. For fixed $\upsilon,\fostr,b$ different pairs $(t,\foh)$ give roots with different names.
\end{description}
Polynomials $\pi_t(\upsilon,\fostr)$, $\zeta_t(\upsilon,\fostr)$, $t\in\qdTy$, are defined by recursion on $|\fostr|\le M$. At the empty string they are $\fowd(\upsilon,(t,0))$ and $\fowd(\upsilon,(t,1))$. At $\fostr b$ they are the polynomials $\foLf_t$ and $\foRg_t$ of Definition~\ref{pke-from-three-xors:forest:def:alike} for the family of the roots $r((\upsilon,\fostr,b,t_0),\foh)$, $(t_0,\foh)\in\qdTy\times\foHc$, with the cofactors $\zeta_{t_0}(\upsilon,\fostr)$; let $\foRs(\upsilon,\fostr b)$ be the third polynomial.

The origin $o=(\upsilon,\fostr,b,t)$ has the bucket $(|\fostr|\bmod2,b,t)$, the message $a_o=\pi_t(\upsilon,\fostr)$, and $z_o=\sum_\foh\fox{r(o,\foh)}$, $z'_o=\sum_\foh\foop(r(o,\foh))$. The \emph{aggregates} of the renaming are the $4|\qdTy|$ polynomials $\Lambda_l(a+z)$. The \emph{remainders} are
\[\Xi(\upsilon,\foemp)=\fowd(\upsilon,\foX),\qquad\Xi(\upsilon,\fostr b)=\Xi(\upsilon,\fostr)+\sum_t\Phi_{(\upsilon,\fostr,b,t)}(a+z')\,\zeta_t(\upsilon,\fostr)+\foRs(\upsilon,\fostr b).\]
Let $\foLine(\upsilon,n)$ consist of the children of $\upsilon$ and the children of all roots $r((\upsilon,\fostr,b,t),\foh)$ with $|\fostr|<n$. For numbers $n$ and types $t,t_0$ put
\[\fort(n,t)=\{\fok_{\foph n}(t,1)\},\qquad\folt(0,t,t_0)=\{\fok_\bullet(t,0)\},\qquad\folt(n+1,t,t_0)=\fort(n,t_0)+\{\fok_{\foph(n+1)}(t,0)\}.\]
A multiset is \emph{small} for the renaming if it is a nonempty antichain of at most three classes, each a child of $\fok_\bullet$, $\fok_0$ or $\fok_1$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:forest:lem:small}
Let $n\equiv n'\pmod2$. Then $\folt(n',t,t_0)+\fort(n,t)$ is small, and $\tau+\fort(n,t)$ is small for $\tau\in\foOp(\fok_{n'\bmod2})$.
\end{lemma}
\begin{proof}
By (Conflict-free) and (Phase classes) the classes $\fok_0$ and $\fok_1$ have different sources, so $\fok_\bullet,\fok_0,\fok_1$ have three different root classes. By Lemma~\ref{pke-from-three-xors:forest:lem:class} the children $\fok_p\varrho$ and $\fok_{p'}\varrho'$ are comparable only if $p=p'$ and $\varrho=\varrho'$. In the first multiset, $\fok_{\foph n'}(t,0)$ and $\fok_{\foph n}(t,1)$ have different roles, and if $n'\ge1$ the third member has the phase $\foph(n'-1)$, which differs from $\foph n'$ and $\foph n$. In the second multiset, $n'\bmod2=\foph(n+1)\ne\foph n$.
\end{proof}

\begin{theorem}[Renaming]\label{pke-from-three-xors:forest:thm:ren}
In a renaming let $\upsilon\in\foSb$ and $|\fostr|\le M$; in \textup{(b)} and \textup{(d)} let $t\in\qdTy$.
\begin{enumerate}[label=(\alph*)]
\item $\fox\upsilon\equiv\sum_t\pi_t(\upsilon,\fostr)\zeta_t(\upsilon,\fostr)+\Xi(\upsilon,\fostr)$ modulo the aggregates, the relation of $\upsilon$ and the relations of the roots $r(o,\foh)$.
\item $\zeta_t(\upsilon,\fostr)$ is a sum on the triples $(\fowin\upsilon\cup\foR(\upsilon,\fostr,t,\fom);\fort(|\fostr|,t))$, $\fom\in\foNd$, and $\pi_t(\upsilon,\fostr)$ is a sum on the triples $(\fowin\upsilon\cup\foL(\upsilon,\fostr,t,\foh);\folt(|\fostr|,t,t_0))$, $\foh=(t_0,\cdot,\cdot)\in\foHc$. So the message of an origin $o$ is a sum on the triples $(\fowin r(o,\foh);\tau)$ with $\foh\in\foHc$ and arbitrary $\tau$.
\item $\Xi(\upsilon,\fostr)$ is a sum on the triples $((\fowin\upsilon\cap\fowin\upsilon')\cup\set\theta;\tau)$ with $\upsilon'\in\foSb$, $(\Own,3\foc+6)$-terms $\theta$ and small $\tau$.
\item $\pi_t(\upsilon,\fostr)$ and $\zeta_t(\upsilon,\fostr)$ read only $\foLine(\upsilon,|\fostr|)$, and $\Xi(\upsilon,\fostr)$ reads only $\bigcup_{\upsilon'\in\foSb}\foLine(\upsilon',M)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Write $D=\fowin\upsilon$. First prove (a), (b) and the first claim of (d) by induction on $|\fostr|$ for all subjects. Once these hold at every length up to $M$, prove (c) and the last claim of (d) by a second induction. This order matters because a foreign post in the same bucket may come from a longer string. For $\fostr=\foemp$, (a) is the relation of $\upsilon$, and (b)--(d) follow from Lemma~\ref{pke-from-three-xors:forest:lem:op}, (Subjects) and (Phase classes), with $\foh=(t,\fom,\fom)$ and $\upsilon'=\upsilon$.

Consider the step from $\fostr$ to $\fostr b$, and let $n=|\fostr|$ and $p=\foph(n+1)=n\bmod2$. By (New roots) the family of the roots $r((\upsilon,\fostr,b,t_0),\foh)$ is alike for $(\fok_p,\focut(\upsilon,\fostr b),D)$, and $\fosrc\fok_p=\qdso_p$.

(a) With $o_t=(\upsilon,\fostr,b,t)$, Lemma~\ref{pke-from-three-xors:forest:lem:post} gives $\pi_t\zeta_t\equiv z'_{o_t}\zeta_t+\Phi_{o_t}(a+z')\zeta_t$ at $(\upsilon,\fostr)$, and by Lemma~\ref{pke-from-three-xors:forest:lem:open}(a)
\[\sum_tz'_{o_t}\zeta_t(\upsilon,\fostr)=\sum_t\pi_t(\upsilon,\fostr b)\zeta_t(\upsilon,\fostr b)+\foRs(\upsilon,\fostr b).\]

(b) Apply Lemma~\ref{pke-from-three-xors:forest:lem:open}(c); the cofactors are sums on triples $(D\cup\foR(\upsilon,\fostr,t_0,\fom_0);\fort(n,t_0))$. For $\pi_t$ note that
\[(D\cup\foR(\upsilon,\fostr,t_0,\fom_0))\cap(D\cup\foL^\circ(\upsilon,\fostr b,t,\fom))=D\cup\foL(\upsilon,\fostr b,t,(t_0,\fom_0,\fom)).\]

(c) An origin $o'\ne o_t$ in the bucket of $o_t$ has the form $(\upsilon',\fostr',b,t)$ with $(\upsilon',\fostr')\ne(\upsilon,\fostr)$ and $n'=|\fostr'|\equiv n$. By (b), (New roots) and Lemma~\ref{pke-from-three-xors:forest:lem:op}(c), $a_{o'}+z'_{o'}$ is a sum on triples $(D'\cup\foL(\upsilon',\fostr',t,\foh);\tau')$, where $D'=\fowin\upsilon'$ and $\tau'$ is $\folt(n',t,t_0)$ or a member of $\foOp(\fok_{n'\bmod2})$. Its product with $\zeta_t(\upsilon,\fostr)$ is a sum on triples whose first entry $(D'\cup\foL)\cap(D\cup\foR)$ contains $(D\cap D')\cup(\foL\cap\foR)$ and whose multidegree is $\tau'+\fort(n,t)$. Use Lemmas~\ref{pke-from-three-xors:forest:lem:cross}(c) and~\ref{pke-from-three-xors:forest:lem:small}.

By Lemma~\ref{pke-from-three-xors:forest:lem:open}(c), $\foRs(\upsilon,\fostr b)$ is a sum on triples $(D\cup(\foR(\upsilon,\fostr,t_0,\fom_0)\cap\set{\theta_1});\fort(n,t_0)+\tau_0)$ with $(\Own(\qdso_p),2\foc)$-terms $\theta_1$ and $\tau_0\in\foOp(\fok_p)$. As $\foph n\ne p$, the set $\foR\cap\set{\theta_1}$ is $(\Own,3\foc+2)$-large by Lemma~\ref{pke-from-three-xors:forest:lem:cross}(a), (b), and the multidegree is small by Lemma~\ref{pke-from-three-xors:forest:lem:small}.

(d) follows from Lemma~\ref{pke-from-three-xors:forest:lem:open}(b), since $\foLine(\upsilon,n)\subseteq\foLine(\upsilon,n+1)$ and $z'_{o'}$ reads only children of the roots $r(o',\foh)$.
\end{proof}

\subsection{The normal form of unknown terms}\label{pke-from-three-xors:forest:sec:norm}

We are ready to rewrite the entire known part of an unknown term $\fod$. This part is a polynomial $A_\fod$, called the \emph{datum}, times $p$ vertices $\upsilon_j(\fod)$ that will be opened. All of these are blind to a set $Y_\fod$, and the datum is also blind to a set $B_\fod$. The known part is multiplied by a table the reduction does not know; this table is the value of an \emph{unknown}. We can add two known parts only if they have the same unknown.

Every unknown term receives a different string. We rename each of the term's vertices at that string and multiply out. One summand takes the remainder at every vertex and is itself a remainder. In every other summand we keep the right factors and post all the rest under new roots. After sorting these roots into \emph{bins}, we open the roots of a bin together at the bin's cut. The result is one product per bin and type.

All the roots of a bin $\foy$ are blind to its \emph{carrier} $\focar\foy$. A posted polynomial can contain up to $p-1$ remainders of renamings. Each of these keeps only the part of $Y_\fod$ that lies in $Y_{\fod'}$, for some other unknown term $\fod'$. This means that an unknown term must have bins with carriers smaller than $Y_\fod$. The condition (Enough bins) states this requirement.

\begin{definition}[Normal form]\label{pke-from-three-xors:forest:def:norm}
A \emph{normal form} in a forest consists of the following finite data:
\begin{itemize}[nosep]
\item a nonempty set $\foJ$ of $p$ \emph{indices};
\item for each $j\in\foJ$ a renaming for strings of at most $M$ bits, whose objects are written with the upper index $j$;
\item \emph{unknown terms} $\fod$ with subjects $\upsilon_j(\fod)\in\foSb^j$, a bit string $\fostr_\fod$ and sets $Y_\fod,B_\fod\subseteq X$;
\item \emph{bins} $\foy$ with sets $\focar\foy,\focut\foy\subseteq X$, the \emph{carrier} and the cut of the bin;
\item a set $\fonear(\fod)$ of bins for each unknown term;
\item a map $\fopay$ from unknown terms and bins to a set of \emph{unknowns};
\item a root class $\fok^\fon$, with source $\qdso^\fon=\fosrc\fok^\fon$;
\item a region $j_0\in\mathcal A$ (not an index);
\item roots as in (Bin roots) below.
\end{itemize}
A \emph{choice} is a family $\fot=(t_j)_{j\in\foJ}$ with $t_j\in\qdTy\sqcup\{-\}$, not all $t_j$ equal to $-$; let $\foJ_\fot=\{j:t_j\ne-\}$. An \emph{origin} is a pair $o=(\fod,\fot)$, and a \emph{component} of $\fod$ is a tuple $h=(\foy,(\theta_j,\foh_j)_{j\in\foJ})$ with $\foy\in\fonear(\fod)$, $(\Own^j,3\foc+6)$-terms $\theta_j$ and $\foh_j\in\foHc$. Put $L_j(o,h)=\foL^j(\upsilon_j(\fod),\fostr_\fod,t_j,\foh_j)$ for $j\in\foJ_\fot$ and $L_j(o,h)=\set{\theta_j}$ otherwise. We require:
\begin{description}[nosep]
\item[(Strings)] The strings $\fostr_\fod$ have length $M$, and different unknown terms have different strings.
\item[(Common window)] $Y_\fod\subseteq\fowin\upsilon_j(\fod)$ for all $j$, and every $\upsilon\in\foSb^j$ has the form $\upsilon_j(\fod')$ for some unknown term $\fod'$.
\item[(Near bins)] If $\foy\in\fonear(\fod)$, then $\focar\foy\subseteq Y_\fod$ and $\fopay\foy=\fopay\fod$.
\item[(Enough bins)] For all unknown terms $\fod$, $(\fod_j)_{j\in\foJ}$ and all $j^*\in\foJ$ some $\foy\in\fonear(\fod)$ has $\focar\foy\subseteq Y_{\fod_j}$ for all $j\ne j^*$.
\item[(Bin pools)] The pools $\Own^j$, $j\in\foJ$, and $\Own(\qdso^\fon)$ are pairwise non-conflicting. Their union is called $\Own^\fon$.
\item[(Classes)] The classes $\fok^j_{q'}$ and $\fok^{j'}_{q''}$ are incomparable for $j\ne j'$ and all phases $q',q''$, and no $\fok^j_{q'}$ has the root class $\fok^\fon$.
\item[(Bin roots)] For each origin $o=(\fod,\fot)$ and component $h=(\foy,\dots)$ of $\fod$ there is a root $r^\fon(o,h)$, a \emph{root of the bin $\foy$}, with the class $\fok^\fon$, the prescribed cut $\focut\foy$ and the window $\focar\foy\cup(B_\fod\cap\bigcap_jL_j(o,h))$. Different pairs $(o,h)$ give roots with different names.
\end{description}
Write $\pi^j_t(\fod),\zeta^j_t(\fod),\Xi^j(\fod)$ for the polynomials of the renaming $j$ at $(\upsilon_j(\fod),\fostr_\fod)$. Let $A=(A_\fod)_\fod$ be polynomials, one for each unknown term, its \emph{datum}. The origin $o=(\fod,\fot)$ has the bucket $\fot$, the message and cofactor
\[a_o=A_\fod\prod_{j\in\foJ_\fot}\pi^j_{t_j}(\fod)\prod_{j\notin\foJ_\fot}\Xi^j(\fod),\qquad b_o=\prod_{j\in\foJ_\fot}\zeta^j_{t_j}(\fod),\]
and $z_o=\sum_h\fox{r^\fon(o,h)}$, $z'_o=\sum_h\foop(r^\fon(o,h))$. The \emph{aggregates} of the normal form for $A$ are the $(|\qdTy|+1)^p-1$ polynomials $\Lambda_\fot(a+z)$. For a bin $\foy$ let $\foLf_t(\foy),\foRg_t(\foy),\varrho^{\rm open}(\foy)$ be the polynomials $\foLf_t,\foRg_t,\foRs$ of Definition~\ref{pke-from-three-xors:forest:def:alike} for the family of the roots $r^\fon(o,h)$ of $\foy$ with the cofactors $b_o$. For an unknown term $\fod$ let
\[\varrho^{\rm all}(\fod)=A_\fod\prod_j\Xi^j(\fod),\qquad\varrho^{\rm data}(\fod)=\sum_\fot\Phi_{(\fod,\fot)}(a)\,b_{(\fod,\fot)},\qquad\varrho^{\rm pad}(\fod)=\sum_\fot\Phi_{(\fod,\fot)}(z')\,b_{(\fod,\fot)}.\]
Let $q=\foph M$. A \emph{right term} of the choice $\fot$ is a term
\[\bigcup_{j\in\foJ_\fot}\bigl(\foco(\qdso^j_q,t_j,\fom_j)\cup\{(+,\rwcd^j_q,j_0,\chi_j)\}\bigr)\]
with $\fom_j\in\foNd$, $\chi_j\in\mathcal H$, and a \emph{left term} of $(\fot,t)$ is the union of a right term of $\fot$ and a core term $\foco(\qdso^\fon,t,\fom)$. Put $\fort(\fot)=\sum_{j\in\foJ_\fot}\fort^j(M,t_j)$. A multiset is \emph{small} for the normal form if it is a nonempty antichain of at most $3p$ classes, each a child of $\fok^\fon$ or of some $\fok^j_{q'}$. Let $\foLine(\fod)=\bigcup_j\foLine^j(\upsilon_j(\fod),M)$, and let $\foLine$ be the union of these sets over all unknown terms.
\end{definition}

\begin{theorem}[Normal form]\label{pke-from-three-xors:forest:thm:norm}
Let a normal form and polynomials $A=(A_\fod)_\fod$ be given. The following hold for all unknown terms $\fod$, bins $\foy$, origins $o$ and types $t$; here ``small'' means small for the normal form.
\begin{enumerate}[label=(\alph*)]
\item For every unknown $\wp$,
\[\sum_{\fopay\fod=\wp}A_\fod\prod_j\fox{\upsilon_j(\fod)}\ \equiv\sum_{\fopay\foy=\wp}\Bigl(\sum_t\foLf_t(\foy)\foRg_t(\foy)+\varrho^{\rm open}(\foy)\Bigr)+\sum_{\fopay\fod=\wp}\bigl(\varrho^{\rm all}+\varrho^{\rm data}+\varrho^{\rm pad}\bigr)(\fod)\]
modulo the aggregates of the renamings and of the normal form for $A$ and the relations of the subjects, of the roots of the renamings and of the roots $r^\fon(o,h)$.
\item $\foRg_t(\foy)$ is a sum on the triples $(\focar\foy\cup(\set{\foco(\qdso^\fon,t,\fom)}\cap\focut\foy);\{\fok^\fon(t,1)\})$, $\fom\in\foNd$, and $\foLf_t(\foy)$ is a sum on the triples $(\focar\foy\cup(\set\theta\setminus\focut\foy);\fort(\fot)+\{\fok^\fon(t,0)\})$ with a choice $\fot$ and a left term $\theta$ of $(\fot,t)$. Left terms are $(\Own^\fon,(p+1)(\foc+2))$-terms, and $\fort(\fot)+\tau$ is small for $\tau\in\foOp(\fok^\fon)$.
\item The polynomials $\foLf_t(\foy)$, $\foRg_t(\foy)$, $\varrho^{\rm open}(\foy)$ and $\varrho^{\rm pad}(\fod)$ do not depend on $A$, and $a_o$, $\varrho^{\rm all}(\fod)$, $\varrho^{\rm data}(\fod)$ are $\foPoly$-linear in $A$. The polynomial $\foRg_t(\foy)$ reads only children of roots of $\foy$; $\foLf_t(\foy)$ and $\varrho^{\rm open}(\foy)$ read only these and the sets $\foLine(\fod')$ with $\foy\in\fonear(\fod')$. The message $a_{(\fod,\fot)}$ reads only $\foLine$ and the symbols that $A_\fod$ reads. The remainders $\varrho^{\rm all},\varrho^{\rm data},\varrho^{\rm pad}$ read only $\foLine$, children of the roots $r^\fon(o,h)$ and the symbols that the $A_{\fod'}$ read.
\end{enumerate}
Let moreover $A_\fod\in\foMon(Y_\fod\cup B_\fod,\Gamma_\fod,T_\fod)$ for all $\fod$, and put $G_\fod=Y_\fod\cup B_\fod\cup\Gamma_\fod$.
\begin{enumerate}[label=(\alph*),resume]
\item The message of an origin $o=(\fod,\fot)$ is a sum on the triples $(\fowin r^\fon(o,h),G_\fod,\tau)$ with a component $h$ of $\fod$ and arbitrary $\tau$.
\item The remainders are sums on the following triples, in which $\theta$ is an $(\Own^\fon,(p+1)(3\foc+6))$-term, $\tau_0$ is small, the $\fod_j$ are unknown terms, $\fod'\ne\fod$ is an unknown term and $\foy'\in\fonear(\fod')$.
\begin{center}
\begin{tabular}{llll}
\toprule
&$F$&$G$&multidegree\\
\midrule
$\varrho^{\rm open}(\foy)$&$\focar\foy\cup\set\theta$&$X$&$\tau_0$\\
$\varrho^{\rm all}(\fod)$&$(Y_\fod\cap\bigcap_jY_{\fod_j})\cup(B_\fod\cap\set\theta)$&$G_\fod$&$\tau_1+\tau_0$, $\tau_1\in T_\fod$\\
$\varrho^{\rm data}(\fod)$&$(\focar\foy'\cap Y_\fod)\cup(B_{\fod'}\cap\set\theta)$&$G_{\fod'}$&$\tau_1+\tau_0$, $\tau_1\in T_{\fod'}$\\
$\varrho^{\rm pad}(\fod)$&$(\focar\foy'\cap Y_\fod)\cup(B_{\fod'}\cap\set\theta)$&$X$&$\tau_0$\\
\bottomrule
\end{tabular}
\end{center}
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Multiply the congruences of Theorem~\ref{pke-from-three-xors:forest:thm:ren}(a) at $(\upsilon_j(\fod),\fostr_\fod)$ over $j$ and expand; choosing the remainder at all indices gives $\varrho^{\rm all}$, and the other summands are indexed by choices. So
\[A_\fod\prod_j\fox{\upsilon_j(\fod)}\equiv\varrho^{\rm all}(\fod)+\sum_\fot a_{(\fod,\fot)}b_{(\fod,\fot)}.\]
By Lemma~\ref{pke-from-three-xors:forest:lem:post}, $a_ob_o\equiv z'_ob_o+\Phi_o(a)b_o+\Phi_o(z')b_o$. The sum of the $z'_ob_o$ over the origins with $\fopay\fod=\wp$ is the sum of the $\foop(r^\fon(o,h))b_o$ over the pairs $(o,h)$ in which $o$ is such an origin. By (Near bins) these are the pairs whose bin has the unknown $\wp$. Group them by bins and apply Lemma~\ref{pke-from-three-xors:forest:lem:open}(a).

(c) follows from the definitions, Theorem~\ref{pke-from-three-xors:forest:thm:ren}(d), (Strings), (Common window) and Lemma~\ref{pke-from-three-xors:forest:lem:open}(b).

The other parts use four observations.

\emph{Multidegrees.} If each $\tau_j$ is an antichain of children of the classes $\fok^j_{q'}$, then $\sum_j\tau_j$ is an antichain by (Classes) and Lemma~\ref{pke-from-three-xors:forest:lem:class}(b). Hence a sum over all $j$ of multisets that are small for the renaming $j$ is small. For $\tau\in\foOp(\fok^\fon)$ the multiset $\fort(\fot)+\tau$ is an antichain by the second clause of (Classes) and has at most $p+2\le3p$ members, so it is small.

\emph{Terms.} By Lemma~\ref{pke-from-three-xors:forest:lem:cross}(b) and (Bin pools) a right term is a $(\bigcup_j\Own^j,p(\foc+2))$-term, and its union with an $(\Own(\qdso^\fon),c')$-term is an $(\Own^\fon,c'+p(\foc+2))$-term. For left terms $c'=\foc+1$.

\emph{Cofactors.} For $o=(\fod,\fot)$ let $R_j$ denote a set $\foR^j(\upsilon_j(\fod),\fostr_\fod,t_j,\fom_j)$ if $j\in\foJ_\fot$, and $X$ otherwise. By Theorem~\ref{pke-from-three-xors:forest:thm:ren}(b), (Strings) and (Common window), $b_o$ is a sum on triples $(Y_\fod\cup\bigcap_jR_j;\fort(\fot))$. By Lemma~\ref{pke-from-three-xors:forest:lem:cross}(b), $\bigcap_jR_j$ contains the set of a right term of $\fot$. So by (Near bins), for $\foy\in\fonear(\fod)$, $b_o$ is also a sum on triples $(\focar\foy\cup\set{\theta'};\fort(\fot))$ with right terms $\theta'$ of $\fot$.

\emph{Foreign roots.} Let $o=(\fod,\fot)$, $o'=(\fod',\fot)$ with $\fod'\ne\fod$, and let $h$ be a component of $\fod'$ with bin $\foy'$. Each set $L_j(o',h)\cap R_j$ is $(\Own^j,3\foc+6)$-large: for $j\in\foJ_\fot$ by Lemma~\ref{pke-from-three-xors:forest:lem:cross}(c), as $\fostr_{\fod'}\ne\fostr_\fod$ have the same length, and otherwise it is $\set{\theta_j}$. By (Bin pools) the intersection over $j$ contains $\set\theta$ for an $(\Own^\fon,p(3\foc+6))$-term $\theta$, and therefore
\begin{equation}\label{pke-from-three-xors:forest:eq:foreign}
\fowin r^\fon(o',h)\cap\Bigl(Y_\fod\cup\bigcap_jR_j\Bigr)\ \supseteq\ (\focar\foy'\cap Y_\fod)\cup(B_{\fod'}\cap\set\theta).
\end{equation}

(b) and $\varrho^{\rm open}$. By (Bin roots) the roots of $\foy$ are alike for $(\fok^\fon,\focut\foy,\focar\foy)$. Apply Lemma~\ref{pke-from-three-xors:forest:lem:open}(c) with the second description of the cofactors. For $\foLf_t(\foy)$ the first entry is $\focar\foy\cup(\set{\theta'\cup\foco(\qdso^\fon,t,\fom)}\setminus\focut\foy)$, and for $\varrho^{\rm open}(\foy)$ it is $\focar\foy\cup\set{\theta'\cup\theta_1}$ with an $(\Own(\qdso^\fon),2\foc)$-term $\theta_1$; here $2\foc+p(\foc+2)\le(p+1)(3\foc+6)$.

(d) We prove a stronger statement: $a_o$ is a sum on triples $(\fowin r^\fon(o,h),G_\fod,\tau_1+\sum_j\tau_j)$, where $\tau_1\in T_\fod$ and, for each $j$, the multiset $\tau_j+\fort^j(M,t_j)$ (if $j\in\foJ_\fot$) or $\tau_j$ (otherwise) is small for the renaming $j$.

By Theorem~\ref{pke-from-three-xors:forest:thm:ren}(b), (c), Lemma~\ref{pke-from-three-xors:forest:lem:small} and (Common window), the factor of $a_o$ with index $j$ is a sum on triples $((Y_\fod\cap Y_{\fod_j})\cup L_j;\tau_j)$ with $\tau_j$ as stated, where $\fod_j=\fod$ and $L_j=\foL^j(\upsilon_j(\fod),\fostr_\fod,t_j,\foh_j)$ for $j\in\foJ_\fot$, and $\fod_j$ is an unknown term and $L_j=\set{\theta_j}$ with an $(\Own^j,3\foc+6)$-term $\theta_j$ otherwise.

Fix one triple for each $j$. Let $j^*\in\foJ_\fot$ and take $\foy$ from (Enough bins). Since $\fod_{j^*}=\fod$, (Near bins) gives $\focar\foy\subseteq Y_\fod\cap Y_{\fod_j}$ for all $j$. Let $h$ be a component with this bin and the given $\foh_j$, $j\in\foJ_\fot$, and $\theta_j$, $j\notin\foJ_\fot$; its other entries are arbitrary, say $\theta_j=\emptyset$ and $\foh_j=\foh_{j^*}$. Then
\[\fowin r^\fon(o,h)=\focar\foy\cup\Bigl(B_\fod\cap\bigcap_jL_j\Bigr)\ \subseteq\ (Y_\fod\cup B_\fod)\cap\bigcap_j\bigl((Y_\fod\cap Y_{\fod_j})\cup L_j\bigr),\]
and the right side is the first entry of the triple for the product with a monomial of $A_\fod$; the second entry is $G_\fod$.

(e) For $\varrho^{\rm data}(\fod)$ multiply the description of $a_{o'}$, $o'=(\fod',\fot)$, just given by the first description of $b_o$. The first entry contains the right side of \eqref{pke-from-three-xors:forest:eq:foreign}, the coefficients are blind to $G_{\fod'}$, and the multidegree is $\tau_1$ plus a sum over all $j$ of multisets that are small for the renaming $j$. For $\varrho^{\rm pad}(\fod)$ use instead that $z'_{o'}$ is a sum on triples $(\fowin r^\fon(o',h);\tau)$, $\tau\in\foOp(\fok^\fon)$.

For $\varrho^{\rm all}(\fod)$, each $\Xi^j(\fod)$ is a sum on triples $((Y_\fod\cap Y_{\fod_j})\cup\set{\theta_j};\tau_j)$ as above; the term $\theta=\bigcup_j\theta_j$ is an $(\Own^\fon,p(3\foc+6))$-term by (Bin pools), and $(Y_\fod\cup B_\fod)\cap\bigcap_j((Y_\fod\cap Y_{\fod_j})\cup\set{\theta_j})$ contains the set $F$ in the table.
\end{proof}

The multidegrees $\tau_1+\tau_0$ are antichains if the members of the $T_\fod$ are antichains of classes incomparable to $\fok^\fon$ and to all $\fok^j_{q'}$ (Lemma~\ref{pke-from-three-xors:forest:lem:class}(b)). We check this in Section~\ref{pke-from-three-xors:sec:shift}.

\subsection{Split masks}\label{pke-from-three-xors:forest:sec:draw}

Next we consider the sharing. The only thing Theorem~\ref{pke-from-three-xors:rows:thm:fall} guarantees about its remainders is that they are thin. We need more than this in order to rewrite one again. Specifically, each monomial must be a coefficient times uniformly drawn tables, for which we can then substitute roots of a forest. Because the coefficient is computed from keys and is never opened, its window must meet every window that arises later.

Two changes to Section~\ref{pke-from-three-xors:sec:rows} achieve this. First, we confine the supports of all row schemes to one fixed set, the \emph{staircase}. Outside it, every table computed from a key of Lemma~\ref{pke-from-three-xors:rows:lem:keyed} is blind to the set of two nodes. The complement of the staircase contains the set of one fixed literal. As a result, the windows of all coefficients are described by nodes and that literal, and they never conflict.

Second, we avoid posting the masks of a step again, as that would require new pads. Each mask is drawn in a form whose product with its cofactor is already shared, up to a remainder. A mask drawn this way is a split mask.

Given a set $\foK$ of classes, let $\foDis(\foK,d)$ be the set of the multisets of at most $d$ pairwise different classes from $\foK$, and let $\foDisp(\foK,d)$ be the subset consisting of the nonempty multisets. If $\foK$ and $\foK'$ are disjoint, then $\foDisp(\foK,d)+\foDis(\foK',d')\subseteq\foDisp(\foK\cup\foK',d+d')$. An \emph{extension} of a set of symbols is a set of symbols that contains it, with the same windows and classes. When an injective map between sets of symbols preserves windows and classes, we regard it as an inclusion. A \emph{uniform assignment} of a finite set of symbols has independent uniform values $\val\upsilon\in\Bl(\fowin\upsilon)$. In what follows, the name of a symbol also denotes its indeterminate.

\begin{definition}[Split mask]\label{pke-from-three-xors:forest:def:draw}
A \emph{split mask} $\foM$ consists of
\begin{itemize}[nosep]
\item a finite set $\foSy$ of symbols, a set $\foK$ of classes and a \emph{cofactor window} $\beta\subseteq X$;
\item a finite set $\foCp$ of \emph{pieces} $\psi$ with windows $F(\psi),G(\psi)$;
\item a finite set $\rwSh$ of \emph{shares} $z$, each with a side $\rwside z\in\F$, a window $W(z)$ and a finite set $\foCp(z)$ of pieces $\psi$ with windows $F(z,\psi),G(z,\psi)$;
\item a set $\rwRest$ of pairs of subsets of $X$.
\end{itemize}
Its \emph{space} is $\rwV=\sum_{\psi\in\foCp}\Bl(F(\psi))$. A family $(\bar u_z,\bar v_z)_z$ of pairs of tables is \emph{valid} if $\bar u_z\in\sum_{\psi\in\foCp(z)}\Bl(F(z,\psi))$ and $\bar v_z$ is blind to $W(z)$. The map $\rwlive_t$ keeps the pairs of side $t$, the \emph{live} pairs, and replaces the others by $(0,0)$.

A \emph{realization at $(s,\delta)$} consists of a finite nonempty set of keys and, as functions of the key, a polynomial $p\in\foPoly(\foSy)$, polynomials $u_z(\fob)$ over $\foPoly(\foSy)$ in one further indeterminate $\fob$, and tables $v_z$ blind to $W(z)$, with the following properties.
\begin{description}
\item[(Mask form)] $p\in\sum_{\psi\in\foCp}\foMon(F(\psi),G(\psi),\foDisp(\foK,2))$ for all keys.
\item[(Mask identity)] For all keys, extensions of $\foSy$, sets $\foK'$ of classes disjoint from $\foK$ and \emph{cofactors} $g\in\foMon(\beta,\emptyset,\foDis(\foK',1))$: $u_z(g)\in\sum_{\psi\in\foCp(z)}\foMon(F(z,\psi),G(z,\psi),\foDisp(\foK\cup\foK',2))$, and $pg+\sum_zu_z(g)v_z$ is a sum on the triples $(F,G,\tau)$ with $(F,G)\in\rwRest$, $\tau\in\foDisp(\foK\cup\foK',3)$.
\item[(Mask hiding)] For each $t\in\F$ there is a random valid family $(\bar u,\bar v)$, the \emph{ideal family at $t$}, such that for every table $g$ blind to $\beta$, a uniform key, a uniform assignment and a uniform $\bar p\in\rwV$ that is independent of $(\bar u,\bar v)$,
\[\bigl(t\ev p,\ \rwlive_t(\ev u(g),v)\bigr)\ \ind{s}{\delta}\ \bigl(t\bar p,\ \rwlive_t(\bar u,\bar v)\bigr).\]
The left and the right tuple are the \emph{real} and the \emph{ideal view at $t$}.
\end{description}
\end{definition}

Informally, the pairs $(u_z(g),v_z)$ share the product $pg$, and $\rwRest$ lists the windows of the remainder. For either side, the live shares are computationally indistinguishable from a family whose law is independent of $g$. The value of $p$ still looks uniform on $\rwV$ given the shares of side $1$. For valid assignments, this value lies in $\rwV$ by (Mask form) and Lemma~\ref{pke-from-three-xors:forest:lem:mon}(e).

\begin{definition}[Staircase data]\label{pke-from-three-xors:forest:def:stair}
\emph{Staircase data of height $\foht$} consist of
\begin{itemize}[nosep]
\item descent data (Definition~\ref{pke-from-three-xors:rows:def:data}) on the fixed set system, with a filtration of length $\bar b=\foht+1$, that are distinct below $\foht+1$;
\item a partition $q$ with different parts $i_0,\dots,i_\foht$;
\item a name $y_0\in\mathcal H^{\mathcal A}$;
\item pairwise different classes $\fok(b,\mathsf j)$, indexed by the numbers $b\le\foht+1$ and the five \emph{purposes} $\mathsf j\in\{\mathsf{msk},\mathsf{row},\mathsf{shd},+,-\}$.
\end{itemize}
Put $\foK_b=\{\fok(b',\mathsf j):b'\le b\}$,
\[\foce(b)=(+,q,i_b),\quad\foCe=\{\foce(b):b\le\foht\},\quad\foZn=\bigcup_{b\le\foht}\bigl(\set{\foce(b)}\cap\low(b)\bigr),\quad\Own^{\rm st}=\Own_{<\foht+1}\cup\foCe .\]
The set $\foZn$ is the \emph{staircase} and $\Own^{\rm st}$ the \emph{pool} of the data. A set $W$ is
\begin{itemize}[nosep]
\item \emph{large in $U$} if it is $(\Own^{\rm st},20)$-large in $U$, and \emph{large} if it is large in $X$;
\item \emph{base-large} if it is $(\{\foce(0)\},9)$-large;
\item \emph{$c$-outer} if it is $(\emptyset,c)$-large in $X\setminus\foZn$, that is, if it contains $\set\fom\setminus\foZn$ for a set $\fom$ of at most $c$ nodes.
\end{itemize}
At the stage $\foht$ we use the whole tree: in the rest of this section $\Tr^{(\foht)}$ denotes $\Tr$, and $\rwIt_\foht,\dots,\rwPrd_\foht$ and $\rho$ are formed from it as in Definition~\ref{pke-from-three-xors:rows:def:data}; the bounds \eqref{pke-from-three-xors:rows:eq:count} hold for $b=\foht$ as well. The number $\rho(\xi)\in\{0,1,2\}$, $\xi\in\rwPrd_b$, called the type there, is here called the \emph{kind} of $\xi$, since types are the elements of $\qdTy$; the kinds of Definition~\ref{pke-from-three-xors:rows:def:fall} are not used. Put $M_0=H^{14m+7}$.
\end{definition}

Fix staircase data. Until the end of this section, we take a source to mean a source of literals and identify the source $\rwcd(b,q')$ with the pair $(b,q')$. If $\rwsg$ is a sign pattern (Definition~\ref{pke-from-three-xors:rows:def:signs}) and $\mathcal S$ is a set of such pairs, then $\Own^\rwsg[\mathcal S]$ denotes the set of the literals in $\Own^\rwsg_{<\foht+1}$ with source in $\mathcal S$, and $\Own^\rwsg_{\ge b}$ denotes the union of the $\Own^\rwsg_{b'}$ with $b\le b'\le\foht$.

\begin{lemma}\label{pke-from-three-xors:forest:lem:zone}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\set{\foce(b)}\cap\foZn=\set{\foce(b)}\cap\low(b)$ for $b\le\foht$. For the root $\nu_0$ of the set system $\set{\nu_0}\subseteq\low(\foht)$, and $\foZn$ is $(\foCe,2)$-large.
\item The intersection of a $c$-outer and a $c'$-outer set is $(c+c')$-outer. Every $8$-outer set is base-large, and every base-large set is large.
\item $\foCe$ and $\Own_{<\foht+1}$ are non-conflicting. The pools $\Own^\rwsg[\mathcal S]$ and $\Own^{\rwsg'}[\mathcal S']$ are non-conflicting if $\rwsg$ and $\rwsg'$ agree on $\mathcal S\cap\mathcal S'$. If $q'\ne\rwh$ and $\sigma=\rwsg(b,q')$, then $S^\sigma_{\rwcd(b,q')}(y)$ is $(\Own^\rwsg[\{(b,q')\}],1)$-large for every name $y$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The literals $\foce(b)$ conflict pairwise, so their sets are disjoint. The inclusion for the root is part of Lemma~\ref{pke-from-three-xors:pads:lem:levels}, and it gives $\set{\foce(\foht)}\cap\set{\nu_0}\subseteq\foZn$. (b) By (a) and $\low(0)=\emptyset$ the set $\set{\foce(0)}$ is disjoint from $\foZn$, so it can take the place of $X\setminus\foZn$. (c) Conflicting literals have the same source. Two literals of the two pools with the same source both lie in $\Own^\rwsg_{<\foht+1}$, and one label satisfies all literals of this set. The last claim is Lemma~\ref{pke-from-three-xors:pads:lem:system}(c) for the region $j_0$.
\end{proof}

When the products that a split mask produces are later posted in buckets, the first window of one product must intersect the second window of another in a large set. The conditions needed for this make up the next definition. Let $\sigma_0=\sigma_1={+}$ and $\sigma_2={-}$, and let a bar over a sign denote the opposite sign. By the table in Definition~\ref{pke-from-three-xors:rows:def:signs}, the pattern $\rwlf(b,(\rho,e))$ has the sign $\sigma_\rho$ at $(b,\rho+1)$ and $\bar\sigma_\rho$ at $(b,\rwh)$, and $\rwrt$ has the sign $\bar\sigma_\rho$ at $(b,\rho+1)$. We express the conditions in terms of the sets
\begin{gather*}
\foab(b)=\{(b,0),(b,\rwh)\}\cup\{(b',q'):b<b'\le\foht\},\\
\fous(b,0)=\{(b,\rwh)\},\qquad\fous(b,1)=\{(b,\rwh),(b,1)\},\qquad\fous(b,2)=\emptyset .
\end{gather*}

\begin{definition}\label{pke-from-three-xors:forest:def:first}
Let $b\le\foht$, $\rho\in\{0,1,2\}$, $y\in\mathcal H^{\mathcal A}$ and $N=S^{\sigma_\rho}_{\rwcd(b,\rho+1)}(y)$. A set $W$ is a \emph{first window of $(b,\rho,y)$ inside $U$} if it is $(\foCe\cup\Own^{\rwlf(b,(\rho,e))}[\foab(b)],13)$-large in $U\cap N$ for some sign $e$. It is a \emph{second window of $(b,\rho,y)$} if it is $(\Own^\rwrt[\fous(b,\rho)],4)$-large in $X\setminus N$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:forest:lem:first}
A second window of $(b,\rho,y)$ is $(\Own^\rwrt_b,5)$-large. If $W'$ is a first window of $(b',\rho,y')$ inside $U$, $W$ is a second window of $(b,\rho,y)$, and $y'\ne y$, then $W'\cap W$ is large in $U$.
\end{lemma}
\begin{proof}
Let $L',L$ be the terms and $N',N$ the sets of Definition~\ref{pke-from-three-xors:forest:def:first}, and $\rwlf=\rwlf(b',(\rho,e))$. We use Lemma~\ref{pke-from-three-xors:forest:lem:zone}(c) throughout. The set $X\setminus N$ contains the set of a literal $l\in\Own^\rwrt_b$, and $L\cup\{l\}$ proves the first claim. For the second claim we distinguish two cases.
\begin{itemize}
\item Let $b'\ne b$. The set $N'$ contains the set of a literal $l'\in\Own^\rwlf_{b'}$. The patterns $\rwlf$ and $\rwrt$ agree at the stage $b$, so $L'\cup L\cup\{l',l\}$ consists of nodes, of the literals of $L'$ in $\foCe$ and of elements of $\Own^\rwlf_{<\foht+1}$, and it is consistent.
\item Let $b'=b$. The sets $\foab(b)$ and $\fous(b,\rho)$ have at most $(b,\rwh)$ in common, only for $\rho\ne2$, and there both patterns have the sign $-$. So $L'\cup L$ is consistent. Neither set contains $(b,\rho+1)$, so we may add the pair of literals of $\rwcd(b,\rho+1)$ whose set lies in $N'\setminus N$ (Lemma~\ref{pke-from-three-xors:pads:lem:system}(c)).
\end{itemize}
In both cases the term has at most $19$ literals, and the intersection of its set with $U$ lies in $W'\cap W$.
\end{proof}

For $b\le\foht$, sets $D\subseteq X$, $R\subseteq\foZn$ and names $\fonm\colon\rwPrd_b\to\mathcal H^{\mathcal A}$ write $\rwnm\sigma{q'}\xi=S^\sigma_{\rwcd(b,q')}(\fonm\xi)$ and $\rwhf\sigma=\set{(\sigma,\rwcd(b,\rwh))}$. For the same data, $\rwG_b(D,R,\fonm)$ is by definition the scheme $\rwG_{\Tr^{(b)}}(D,\Sigma,S)$ with cuts $S'$ for $\Tr$, where
\[\Sigma=(R\cap\rwhf+)\setminus D,\qquad S(y)=R\cap\rwhf-\cap\rwnm+{\rho(y)+1}y,\qquad S'(\xi)=\rwnm+3\xi\]
for $y\in\rwKey_b$, $\xi\in\rwUni_b\times\rwY$. Every $\xi\in\rwPrd_b$ is a pair $(w,\eta)$ and gives rise to a set $U_\xi=\rwnm{\sigma_\rho}{\rho+1}\xi\cap\set\eta\cap\rwhf{\bar\sigma_\rho}$, with $\rho=\rho(\xi)$.

\begin{lemma}\label{pke-from-three-xors:forest:lem:scheme}
In $\rwG_b(D,R,\fonm)$ let $y\in\rwN_b$, $w\in\rwUni_b$, $\xi\in\rwPrd_b$, $\rwm\in\rwMk_b$.
\begin{enumerate}[label=(\alph*)]
\item $D$ and $\Sigma$ are disjoint, and $\rwown(w)=D\cup(R\cap\rwhf+)$. Parts \textup{(a), (b)} of Lemma~\ref{pke-from-three-xors:rows:lem:windows} apply with the set $R$, and so do parts \textup{(c), (d)} if $b<\foht$ and $R\subseteq\low(b+1)$.
\item $\rwcom(y)$, $\rwfst(\xi)$ and $\rwsnd(\xi)$ are $2$-outer. If $b=\foht$, then $\rwmsk(\rwm)$ is $2$-outer.
\item $\rwsnd(\xi)$ is a second window of $(b,\rho(\xi),\fonm\xi)$, and $\rwcom(y)$ is $(\Own^\rwrt_b,5)$-large.
\item $U_\xi\cap R\subseteq\rwown(\rwfac\xi)$ and $U_\xi\subseteq\rwfst(\xi)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) follows from the definitions.

(b) $\rwnd(y)\setminus\foZn\subseteq\rwnd(y)\setminus R\subseteq\rwcom(y)$ by Lemma~\ref{pke-from-three-xors:rows:lem:windows}(b), and $\rwfst(\xi),\rwsnd(\xi)$ contain $\rwcom(\rwfac\xi)$. For $b=\foht$ and $\rwm=(\vartheta,\iota)$ we have $\set\vartheta=\pi(\vartheta)$, so $\rwnd(\rwm)\setminus R\subseteq\rwmsk(\rwm)$ by Definition~\ref{pke-from-three-xors:rows:def:G}.

(c) The set $\Sigma$ is disjoint from $\rwhf-$, and $S(y')$ is disjoint from $\rwnm-{\rho(y')+1}{y'}$. Let $N_w=\rwnm-1{\rwit w}$ if $\rwit w\ne*$ and $N_w=X$ otherwise. By Lemma~\ref{pke-from-three-xors:rows:lem:windows}(b), $\rwcom(w)\supseteq\rwnd(w)\cap\rwhf-\cap N_w$, and $\rwsnd(\xi)=\rwcom(\xi)\supseteq\rwnd(\xi)\cap\rwhf-\cap N_w\cap\rwnm-{\rho(\xi)+1}\xi$ for $\xi=(w,\eta)\in\rwKey_b$, where $N_w=X$ if $\rho(\xi)=0$. For $\rho(\xi)=2$ we have $\rwsnd(\xi)\supseteq\set\eta\cap\rwnm+3\xi$. Now use Lemma~\ref{pke-from-three-xors:forest:lem:zone}(c) and, for $y\in\rwKey_b$, Lemma~\ref{pke-from-three-xors:forest:lem:first}.

(d) If $\xi=(w,\eta)\in\rwKey_b$, then $U_\xi\cap R=\set\eta\cap S(\xi)\subseteq\rwown(\xi)$ and $\rwfst(\xi)=X$. Otherwise $U_\xi\subseteq\rwhf+$ and $U_\xi\subseteq\set\eta\setminus S'(\xi)$.
\end{proof}

As a substitute for a uniform table blind to $\alpha$, we construct a split mask $\foM_b(\alpha,\beta,\fonm)$ of \emph{height} $b$, with a space that contains $\Bl(\alpha)$ and is in general larger. The mask of height $b+1$ is the row $*$ of the step in Section~\ref{pke-from-three-xors:rows:sec:step}, with all masks of all rows replaced by split masks of height $b$. As in Section~\ref{pke-from-three-xors:sec:rows}, we use $R^e$ for a support and $R_y$ for an own factor. We write $G$ with an argument $\psi$ for a window, and $G_y$ for a common factor.

For $b<\foht$ let $\foRow_b=\{*\}\sqcup(\{+,-\}\times\rwN_b)$ be the set of \emph{rows} and $\foCh_b=\foRow_b\times\rwMk_b$. The index sets of shares and pieces are
\begin{align*}
\rwSh_0&=\emptyset,&\rwSh_{b+1}&=(\{+,-\}\times\rwPrd_b)\sqcup(\foCh_b\times\rwSh_b),\\
\foCp_0&=\{*\},&\foCp_{b+1}&=\{*\}\sqcup\rwN_b\sqcup(\rwMk_b\times\foCp_b).
\end{align*}
A share $(e,\xi)\in\rwSh_{b+1}$ has the \emph{stage} $b$, the \emph{kind} $\rho(\xi)$ and the pieces $\foCp_{b+1}$; a share $(r,\rwm,z)$ has the same stage, kind and pieces as $z$. The kind is written $\rho(z)$.

\begin{construction}\label{pke-from-three-xors:forest:con:mask}
For $b\le\foht$, sets $\alpha,\beta\subseteq X$ and names $\fonm\colon\rwSh_b\to\mathcal H^{\mathcal A}$ we define a split mask $\foM_b(\alpha,\beta,\fonm)$ with the classes $\foK_b$, the cofactor window $\beta$, the pieces $\foCp_b$ and the shares $\rwSh_b$.

The mask $\foM_0$ has one symbol $\mu$, with window $\alpha$ and class $\fok(0,\mathsf{msk})$; $(F,G)(*)=(\alpha,X)$ and $\rwRest=\{(\alpha\cap\beta,\beta)\}$.

For $\foM_{b+1}(\alpha,\beta,\fonm)$, $b<\foht$, put $\rwlo=\low(b+1)$, $\fosp^e=S^e_{\rwcd(b,0)}(y_0)$,
\begin{gather*}
D=\alpha\cap\beta,\qquad E=D\cup(\alpha\cap\rwlo),\qquad R^+=(\beta\setminus\alpha)\cap\rwlo\cap\foZn\cap\fosp^+,\qquad R^-=\rwlo\cap\foZn\cap\fosp^-,
\end{gather*}
and $\rwG^e=\rwG_b(D,R^e,\fonm(e,\cdot))$, whose windows are written with the index $e$. A row $r$ has a sign $\folaw r$ (the scheme to which it belongs), a window $\forw(r)$ and a cofactor window $\focf(r)$:
\[(\folaw,\forw,\focf)(*)=(+,E,\beta),\qquad(\folaw,\forw,\focf)(e,y)=(\bar e,\rwown^e(y),\rwcom^e(y)).\]
The \emph{submasks} are $\foM^{r,\rwm}=\foM_b\bigl(\forw(r)\cup(\rwnd(\rwm)\setminus\rwlo),\ \focf(r),\ \fonm(r,\rwm,\cdot)\bigr)$, $(r,\rwm)\in\foCh_b$; their objects are written with the index $r,\rwm$. The symbols of $\foM_{b+1}$ are those of the submasks, taken as a disjoint union, and the following \emph{new symbols}, for $y,y'\in\rwN_b$, $w\in\rwUni_b$, $\vartheta\in\rwE$ and both signs $e$.
\begin{center}
\begin{tabular}{lccc}
\toprule
symbol&$R_y$&$R_{y,y'}$&$\zeta^e_{w,\vartheta}$\\
window&$\rwown^+(y)\cup E$&$\rwown^+(y)\cup\rwown^-(y')$&$\rwcom^e(w)\cup\pi(\vartheta)$\\
class&$\fok(b+1,\mathsf{row})$&$\fok(b+1,\mathsf{shd})$&$\fok(b+1,e)$\\
\bottomrule
\end{tabular}
\end{center}
For a row $r$ and $\psi\in\foCp_{b+1}$ let $(F_r,G_r)(\psi)$ be $(\forw(r),\beta)$ for $\psi=*$, $(\forw(r),\rwcom^{\folaw r}(y))$ for $\psi=y\in\rwN_b$, and $(F^{r,\rwm},G^{r,\rwm})(\psi')$ for $\psi=(\rwm,\psi')$. The pieces of the mask have $(F,G)=(F_*,G_*)$. A share $z=(e,\xi)$ has the side $0$ if $e={+}$ and $1$ if $e={-}$ and, with $r=(e,\rwfac\xi)$, the windows
\[F(z,\psi)=F_r(\psi)\cap\rwfst^e(\xi),\qquad G(z,\psi)=G_r(\psi)\cap\rwfst^e(\xi),\qquad W(z)=\rwsnd^e(\xi).\]
A share $(r,\rwm,z)$ has the windows of $z$ in $\foM^{r,\rwm}$ and the side $\rwside z+[\folaw r={-}]$. The set $\rwRest$ consists of the members of all $\rwRest^{r,\rwm}$ and of the pairs $(F_r(\psi)\cap\fowin\zeta^e_{w,\vartheta},\,G_r(\psi))$ with $r=(e,w)$, $w\in\rwUni_b$.
\end{construction}

\begin{lemma}\label{pke-from-three-xors:forest:lem:twin}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item In $\foM_{b+1}$, for all rows $r$, $y\in\rwN_b$, $\rwm\in\rwMk_b$ and signs $e$: $D\subseteq\forw(r)\subseteq\rwcom^{\folaw r}(y)$, $D\subseteq\focf(r)$, $\rwown^+(y)\subseteq\beta$, and $\rwnd(\rwm)\setminus\low(b)\subseteq\rwnd(\rwm)\setminus\rwlo\subseteq\rwmsk^e(\rwm)$.
\item In $\foM_b(\alpha,\beta,\fonm)$: $F(*)\subseteq\alpha$; the sets $F(\psi)$ do not depend on $\fonm$; and $\alpha\cap\beta$ lies in all $F(\psi)$, $F(z,\psi)$, $W(z)$ and in $F$ for $(F,G)\in\rwRest$.
\item The symbols of $\foM_b$ are indexed by a set $\foSy_b$ that does not depend on $\alpha,\beta,\fonm$, and neither do the classes and sides. The sets $\foSy_b,\rwSh_b,\foCp_b$ have at most $M_0^b$ elements, and $|\foCh_b|+|\rwUni_b|+1\le M_0$ if $b<\foht$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) As $b<\foht$ and $R^e\subseteq\rwlo$, Lemma~\ref{pke-from-three-xors:rows:lem:windows}(a), (c), (d) gives $D\subseteq\rwown^e(y)\subseteq D\cup R^e$, $D\cup(\rwlo\setminus R^e)\subseteq\rwcom^e(y)$ and the inclusions for $\rwnd(\rwm)$. Now $E\subseteq D\cup(\rwlo\setminus R^+)$ since $R^+$ is disjoint from $\alpha$; $D\cup R^e\subseteq D\cup(\rwlo\setminus R^{\bar e})$ since $\fosp^+$ and $\fosp^-$ are disjoint; and $D\cup R^+\subseteq\beta$.

(b) $F(*)$ is $\alpha$ or $E$. The other claims follow by induction on $b$. The sets $F(\psi)$ of $\foM_{b+1}$ are $E$ and the sets $F(\psi')$ of the masks $\foM_b(E\cup(\rwnd(\rwm)\setminus\rwlo),\beta,\cdot)$. By (a) the set $D$ lies in the first two arguments of each $\foM^{r,\rwm}$, in all $\forw(r)$ and in all common windows, hence in $\rwfst^e,\rwsnd^e$ and $\fowin\zeta^e_{w,\vartheta}$.

(c) By \eqref{pke-from-three-xors:rows:eq:count}, $|\rwN_b|\le H^{7m+2}$, $|\foRow_b|\le H^{7m+4}$, $|\foCh_b|\le H^{12m+5}$, and there are at most $(|\rwN_b|+1)|\rwN_b|+2|\rwUni_b||\rwE|\le H^{14m+6}$ new symbols. So each step of the recursion multiplies the bound by at most $H^{14m+7}$, and $|\foCh_b|+|\rwUni_b|+1\le3H^{12m+5}\le M_0$.
\end{proof}

We state the hypothesis on pseudorandomness for given $k,s,\eps,\eps'$:
\begin{description}
\item[(Rows)] $\Tr$ has $(s,\eps)$-pads; for all $b\le\foht$ the schemes $\rwG_{\Tr^{(b)}}(D,\Sigma,S)$ with disjoint $D,\Sigma$ are secure for $(k;s,\eps')$; and $|\rwN_b|+1\le2^k$ for $b<\foht$.
\end{description}
The last condition holds if $H^{7m+3}\le2^k$.

\begin{proposition}\label{pke-from-three-xors:forest:prop:step}
Under \textup{(Rows)}, every $\foM_b(\alpha,\beta,\fonm)$ has a realization at $(s,\delta_b)$, $\delta_b=M_0^b(\eps'+\eps)$.
\end{proposition}
\begin{proof}
The proof is by induction on $b$. For $b=0$ take one key and $p=\mu$. The product of $\mu$ with a cofactor lies in $\foMon(\alpha\cap\beta,\beta,\foDisp(\foK_0\cup\foK',2))$, and the two views in (Mask hiding) have the same distribution. Consider $\foM_{b+1}$, put $\eps_1=\eps'+|\rwUni_b|\eps$ and $\foK=\foK_{b+1}$, and write $\fok(\mathsf j)=\fok(b+1,\mathsf j)$.

\emph{The polynomials.} For each sign $e$ apply Lemma~\ref{pke-from-three-xors:rows:lem:keyed} to $\rwG^e$ with $I=\{r:\folaw r=e\}$ and $E_r=\forw(r)$; its hypotheses hold by (Rows) and Lemmas~\ref{pke-from-three-xors:forest:lem:scheme}(a) and~\ref{pke-from-three-xors:forest:lem:twin}(a). A key consists of keys $\rwk^+,\rwk^-$ of that lemma, which define tables $P^e_\xi,Q^e_\xi$, and of a key for the realization $(p^{r,\rwm},u^{r,\rwm},v^{r,\rwm})$ of each submask. Let $\zeta^e_w=\sum_\vartheta\zeta^e_{w,\vartheta}$, let $G^e_y$, $y\in\rwN_b$, be the polynomials given by the formulas before Lemma~\ref{pke-from-three-xors:rows:lem:keyed}, and put
\begin{gather*}
C_*=\sum_yR_yG^+_y,\qquad C_{+,y}=\sum_{y'}R_{y,y'}G^-_{y'}+R_y\fob,\qquad C_{-,y'}=\sum_yR_{y,y'}G^+_y,\\
B_r=\sum_\rwm p^{r,\rwm}+C_r,\qquad g_*=\fob,\qquad g_{e,y}=G^e_y,\qquad p=B_*,\\
(u,v)_{e,\xi}=(B_{e,\rwfac\xi}P^e_\xi,\ Q^e_\xi),\qquad(u,v)_{r,\rwm,z}=(u^{r,\rwm}_z(g_r),\ v^{r,\rwm}_z).
\end{gather*}

\emph{(Mask form) and (Mask identity).} Let $\foK'$ and $g\in\foMon(\beta,\emptyset,\foDis(\foK',1))$ be given, and substitute $g$ for $\fob$. The polynomial $G^e_y$ is a table blind to $\rwcom^e(y)$ plus, for $y\in\rwUni_b$, a sum of symbols, so it lies in $\foMon(\rwcom^e(y),\emptyset,\foDis(\{\fok(e)\},1))$. Hence $g_r\in\foMon(\focf(r),\emptyset,\foDis(\foK'_r,1))$ for $\foK'_*=\foK'$, $\foK'_{e,y}=\{\fok(e)\}$; these sets are disjoint from $\foK_b$, so (Mask identity) applies to $\foM^{r,\rwm}$ and $g_r$. This gives the claim on $u_{r,\rwm,z}$, as $\foK_b\cup\foK'_r\subseteq\foK\cup\foK'$. Next, with $\sigma=\folaw r$,
\begin{equation}\label{pke-from-three-xors:forest:eq:row}
B_r\in\sum_\psi\foMon\bigl(F_r(\psi),G_r(\psi),\foDisp((\foK\setminus\{\fok(\bar\sigma)\})\cup\foK',2)\bigr),
\end{equation}
and $\foK'$ may be omitted for $r=*$. To see this we assign the summands of $B_r$ to pieces.
\begin{itemize}
\item The masks $p^{r,\rwm}$ belong to the pieces $(\rwm,\psi')$ by (Mask form).
\item The product of a new symbol with $G^\sigma_y$ belongs to the piece $y$: the window of the symbol and $\rwcom^\sigma(y)$ both contain $\forw(r)$, the coefficients are blind to $\rwcom^\sigma(y)$, and the multidegree consists of $\fok(\mathsf{row})$ or $\fok(\mathsf{shd})$ and possibly $\fok(\sigma)$.
\item The summand $R_yg$ in $B_{+,y}$ belongs to the piece $*$: $\fowin R_y$ and $\beta$ both contain $\rwown^+(y)$, the coefficients are blind to $\beta$, and the multidegree consists of $\fok(\mathsf{row})$ and at most one class from $\foK'$.
\end{itemize}
For $r=*$, \eqref{pke-from-three-xors:forest:eq:row} is (Mask form). Multiplying \eqref{pke-from-three-xors:forest:eq:row} for $r=(e,\rwfac\xi)$ by the table $P^e_\xi$, which is on $(\rwfst^e(\xi),\rwfst^e(\xi),\emptyset)$, gives the claim on $u_{e,\xi}$.

In $\sum_rC_rg_r$ the sums $\sum_yR_yG^+_yg$ and $\sum_{y,y'}R_{y,y'}G^+_yG^-_{y'}$ occur twice, so $\sum_rC_rg_r=0$ and $pg+\sum_{e,y}B_{e,y}G^e_y=\sum_{r,\rwm}p^{r,\rwm}g_r$. The identity \eqref{pke-from-three-xors:rows:eq:pr} holds for polynomials as well; applied to $(B_{e,y})_y$ it yields
\[pg+\sum_zu_zv_z=\sum_{e,w,\vartheta}B_{e,w}\,\zeta^e_{w,\vartheta}+\sum_{r,\rwm}\Bigl(p^{r,\rwm}g_r+\sum_zu^{r,\rwm}_z(g_r)\,v^{r,\rwm}_z\Bigr).\]
To the summands in parentheses apply (Mask identity) for the submasks. By \eqref{pke-from-three-xors:forest:eq:row} the class $\fok(e)$ does not occur in $B_{e,w}$, so $B_{e,w}\zeta^e_{w,\vartheta}$ is a sum on triples $(F_{e,w}(\psi)\cap\fowin\zeta^e_{w,\vartheta},G_{e,w}(\psi),\tau)$ with $\tau\in\foDisp(\foK\cup\foK',3)$.

\emph{(Mask hiding): the ideal family.} Let $t\in\F$. Let $e={+}$ if $t=0$ and $e={-}$ if $t=1$, so that the new shares of side $t$ are the $(e,\xi)$. For a row $r$ put $t_r=t+[\folaw r={-}]$; a share $(r,\rwm,z)$ has the side $t$ if and only if $z$ has the side $t_r$. Call $r$ \emph{visible} if $\folaw r=\bar e$, equivalently $t_r=1$. The visible rows are the $(e,y)$ and, for $t=1$, the row $*$. Let $\rwV_r=\sum_\psi\Bl(F_r(\psi))=\Bl(\forw(r))+\sum_\rwm\rwV^{r,\rwm}$; then $\rwV_*=\rwV$. The ideal family is the following: draw a key $\rwk^e$, uniform $\bar B_y\in\rwV_{e,y}$ and the ideal families of all $\foM^{r,\rwm}$ at $t_r$ independently; take $(\bar B_{\rwfac\xi}P^e_\xi,Q^e_\xi)$ at $(e,\xi)$, $(0,0)$ at $(\bar e,\xi)$, and the pairs of the submasks. This family is valid.

\emph{(Mask hiding): replacing the views of the submasks.} Let $g$ be a table blind to $\beta$, and let all polynomials denote their values. The real view is a function of $\rwk^e$, of the visible rows $B_r$ and of the live pairs of the submasks, and for fixed $\rwk^e$ it is a projection of the other two. Fix $\rwk^+,\rwk^-$ and the values of the new symbols. Then each $g_r$ is a fixed table blind to $\focf(r)$ and each $C_r$ is fixed, the real views of the $\foM^{r,\rwm}$ at $t_r$ for the cofactors $g_r$ are independent, and the real view of $\foM_{b+1}$ is a $1$-local function of each of them, because a visible row contains $p^{r,\rwm}=t_rp^{r,\rwm}$. Lemma~\ref{pke-from-three-xors:prelim:lem:replace} replaces them by the ideal views with a loss of $|\foCh_b|\delta_b$. The ideal views do not depend on the cofactors. So, with all coins random again, the pairs of the submasks are ideal and independent of everything else, and a visible row is $\sum_\rwm\bar p^{r,\rwm}+C_r$ with uniform $\bar p^{r,\rwm}\in\rwV^{r,\rwm}$.

\emph{(Mask hiding): replacing the visible rows.} By Lemma~\ref{pke-from-three-xors:forest:lem:twin}(b), (a), $F^{r,\rwm}(*)\subseteq\forw(r)\cup\rwmsk^{\bar e}(\rwm)$, so $\rwV^{r,\rwm}$ contains $\Bl(\rwmsk^{\bar e}(\rwm)\cup\forw(r))$, and we may draw $\bar p^{r,\rwm}$ as $\mu_{r,\rwm}+\tilde p^{r,\rwm}$ with independent uniform $\mu_{r,\rwm}$ in the smaller and $\tilde p^{r,\rwm}$ in the larger space. Fix $\rwk^e$, the $\tilde p^{r,\rwm}$, the ideal pairs and, if $t=0$, the $R_y$. Up to the fixed tables $\sum_\rwm\tilde p^{r,\rwm}$ and, if $t=0$, $R_yg$, the visible rows are the rows of $\rwG^{\bar e}$ for a uniform seed: the masks are the $\mu_{r,\rwm}$, and the own factors are the $R_{y,y'}$ and, if $t=1$, the $R_y$, whose windows are as required by Definition~\ref{pke-from-three-xors:rows:def:rows}. The view is a $1$-local function of these rows, and Lemma~\ref{pke-from-three-xors:rows:lem:keyed} replaces them by uniform tables blind to $\forw(r)$ with a loss of $\eps_1$. For $t=0$ these absorb $R_yg$, which is blind to $\rwown^+(y)$, and with the $\tilde p^{r,\rwm}$ they add up to independent uniform elements of the $\rwV_r$. This is the ideal view. The total loss is
\[\eps_1+|\foCh_b|\delta_b\le(|\rwUni_b|+1+|\foCh_b|)\delta_b\le\delta_{b+1}.\qedhere\]
\end{proof}

We have yet to show that the windows are large. For the masks of height $b$ that occur, $\alpha$ contains the set of two nodes outside $\low(b)$, and $\beta$ contains the set of two nodes outside the staircase. Inside $\set{\foce(b)}$ the staircase coincides with $\low(b)$, so there we can use both facts together. The shape of the staircase was chosen for this purpose.

\begin{lemma}\label{pke-from-three-xors:forest:lem:drawn}
Let $b\le\foht$, and assume:
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $\alpha$ is $(\emptyset,2)$-large in $X\setminus\low(b)$;
\item $\beta$ is $2$-outer;
\item $\beta$ is $(\Own^\rwrt_{\ge b},5)$-large.
\end{enumerate}
Then $\foM_b(\alpha,\beta,\fonm)$ has the following properties.
\begin{enumerate}[label=(\alph*)]
\item If $U\cap\foZn\cap\low(b)\subseteq\alpha$, then each $F(\psi)$ is $(\foCe,5)$-large in $U$. Each $G(\psi)$ is $2$-outer.
\item For a share $z$ of stage $b'$, each $F(z,\psi)$ is a first window of $(b',\rho(z),\fonm z)$ inside $X$, each $G(z,\psi)$ is $4$-outer, and $W(z)$ is $2$-outer and a second window of $(b',\rho(z),\fonm z)$.
\item If $(F,G)\in\rwRest$, then $F$ is large and $G$ is $2$-outer.
\end{enumerate}
\end{lemma}
\begin{proof}
The proof is by induction on $b$. For $b=0$, $\low(0)=\emptyset$, so $\alpha$ is $(\emptyset,2)$-large and $\alpha\cap\beta$ is $(\Own^{\rm st},7)$-large; the sets $G$ are $X$ and $\beta$. Let (i)--(iii) hold for $b+1$ and use the notation of Construction~\ref{pke-from-three-xors:forest:con:mask}.

\emph{The submasks satisfy the hypotheses for $b$.} For (i), the first argument of $\foM^{r,\rwm}$ contains $\rwnd(\rwm)\setminus\low(b)$ by Lemma~\ref{pke-from-three-xors:forest:lem:twin}(a). For (ii) and (iii), the set $\focf(r)$ is $\beta$ or a set $\rwcom^e(y)$; use Lemma~\ref{pke-from-three-xors:forest:lem:scheme}(b), (c). So (b) and (c) hold for the shares of the submasks and the members of the sets $\rwRest^{r,\rwm}$, and all $G_r(\psi)$ are $2$-outer. With Lemmas~\ref{pke-from-three-xors:forest:lem:scheme}(b), (c) and~\ref{pke-from-three-xors:forest:lem:zone}(b) this proves all claims on the sets $G$ and $W$.

\emph{Claim 1: if $U\cap\foZn\cap\rwlo\subseteq\forw(r)$, then each $F_r(\psi)$ is $(\foCe,5)$-large in $U$.} For $\psi=(\rwm,\psi')$ use (a) for $\foM^{r,\rwm}$ and $\low(b)\subseteq\rwlo$. Otherwise $F_r(\psi)=\forw(r)$. Let $\fom,\fom'$ be sets of at most two nodes with $\set\fom\setminus\rwlo\subseteq\alpha$ and $\set{\fom'}\setminus\foZn\subseteq\beta$, and take a coordinate in $U\cap\set{\foce(b+1)}\cap\set\fom\cap\set{\fom'}$. By Lemma~\ref{pke-from-three-xors:forest:lem:zone}(a) it lies in both $\rwlo$ and $\foZn$, and then in $\forw(r)$ by assumption, or in neither, and then in $\alpha\cap\beta=D\subseteq\forw(r)$. This proves the claim, and (a) is the case $r=*$, since there $U\cap\foZn\cap\rwlo\subseteq\alpha\cap\rwlo\subseteq E$.

\emph{Claim 2: let $r=(e,y)$, $U\cap R^e\subseteq\rwown^e(y)$, and let $\rwlf=\rwlf(b,(\rho,e))$ for some $\rho$. Then each $F_r(\psi)$ is $(\foCe\cup\Own^\rwlf[\foab(b)],11)$-large in $U$.} Put $U'=U\cap\fosp^e\cap\beta$. A coordinate of $U'\cap\foZn\cap\rwlo$ lies in $D$ if it lies in $\alpha$, and in $U\cap R^e$ otherwise; in both cases it lies in $\rwown^e(y)=\forw(r)$. By Claim~1, $F_r(\psi)$ is $(\foCe,5)$-large in $U'$. The pattern $\rwlf$ has the sign $e$ at $(b,0)$ and agrees with $\rwrt$ at the stages above $b$. So by (iii) and Lemma~\ref{pke-from-three-xors:forest:lem:zone}(c) the set $\fosp^e\cap\beta$ is $(\Own^\rwlf[\foab(b)],6)$-large, and the union of the two terms is consistent.

\emph{The new shares.} For a share $z=(e,\xi)$, $\xi=(w,\eta)$, of kind $\rho$ apply Claim~2 to $r=(e,\rwfac\xi)$ and the set $U=U_\xi$ of $\rwG^e$, which is possible by Lemma~\ref{pke-from-three-xors:forest:lem:scheme}(d), and add to the term the node of $\eta$ and the literal $(\bar\sigma_\rho,\rwcd(b,\rwh))\in\Own^\rwlf[\foab(b)]$. Inside $\rwnm{\sigma_\rho}{\rho+1}\xi$ the set of the new term lies in $F_r(\psi)\cap U_\xi\subseteq F(z,\psi)$. This is (b).

\emph{The new members of $\rwRest$.} For such a pair, with $r=(e,w)$, apply Claim~2 to $U=\rwhf+$ and $\rho=2$, which is possible by Lemma~\ref{pke-from-three-xors:forest:lem:scheme}(a), and add the literal $(+,\rwcd(b,\rwh))$ and the node $\vartheta$, whose set is $\pi(\vartheta)\subseteq\fowin\zeta^e_{w,\vartheta}$. This is (c).
\end{proof}

\subsection{Sharing products of polynomials}\label{pke-from-three-xors:forest:sec:share}

Split masks allow us to share many products $a_ob_o$ using two rounds of posts and four aggregates. First we post $a_o$ under rows of schemes on the whole tree. Up to a remainder, this leaves products $f\,b_o\,g$, where $g$ is a table computed from a key and $f$ is an own factor of a row times another such table.

Then we post $fb_o$ under split masks with the cofactor $g$; their products with $g$ are already shared. The masks come in pairs with opposite sides. Hence, no matter which side is revealed, one mask of each pair still looks uniform and hides $fb_o$.

\begin{construction}\label{pke-from-three-xors:forest:con:stair}
Let staircase data of height $\foht$, finite sets $O$ (origins), $I$ and $I'\ne\emptyset$, and windows $\alpha(o,i),\beta(o,j)\subseteq X$ for $o\in O$, $i\in I$, $j\in I'$ be given. Put $\foPd=I\times\rwPrd_\foht$, $\foTk=\foPd\times I'\times\F$ (\emph{tasks}) and $\rwSh=\foTk\times\rwSh_\foht$ (\emph{shares}), and let names $\fonm^\top\colon O\times\foPd\to\mathcal H^{\mathcal A}$ and $\fonm\colon O\times\rwSh\to\mathcal H^{\mathcal A}$ be given. Let $\rwG^{o,i}=\rwG_\foht(\alpha(o,i),\foZn,\fonm^\top(o,i,\cdot))$, whose windows are written with the index $o,i$. For $\foxi=(i,\xi)\in\foPd$ and a task $\fotk=(\foxi,j,t)$ put $\rho(\fotk)=\rho(\foxi)=\rho(\xi)$,
\begin{gather*}
\fofi(o,\foxi)=\rwown^{o,i}(\rwfac\xi)\cap\rwfst^{o,i}(\xi),\qquad\fose(o,\foxi)=\rwsnd^{o,i}(\xi),\\
\foM^{o,\fotk}=\foM_\foht\bigl(\fofi(o,\foxi)\cap\beta(o,j),\ \fose(o,\foxi),\ \fonm(o,\fotk,\cdot)\bigr).
\end{gather*}
The objects of $\foM^{o,\fotk}$ are written with the index $o,\fotk$. The \emph{symbolic sharing} $\foSH=\foSH(\alpha,\beta,\fonm^\top,\fonm)$ consists of the following objects. The set $\foSy(o)$ of symbols of $o$ is the disjoint union of the sets of symbols of the $\foM^{o,\fotk}$, $\fotk\in\foTk$, and of the \emph{top symbols}, for $i\in I$, $\rwm\in\rwMk_\foht$, $y\in\rwN_\foht$, $w\in\rwUni_\foht$, $\vartheta\in\rwE$:
\begin{center}
\begin{tabular}{lccc}
\toprule
symbol&$\mu_{i,\rwm}$&$R_{i,y}$&$\zeta_{i,w,\vartheta}$\\
window&$\rwmsk^{o,i}(\rwm)$&$\rwown^{o,i}(y)$&$\rwcom^{o,i}(w)\cup\pi(\vartheta)$\\
class&$\fok(\foht+1,\mathsf{msk})$&$\fok(\foht+1,\mathsf{row})$&$\fok(\foht+1,+)$\\
\bottomrule
\end{tabular}
\end{center}
The sets $\foSy(o)$ are disjoint, and $\foK=\foK_{\foht+1}$. A share $z=(\fotk,z')$, $\fotk=(\foxi,j,t)$, has the side $\rwside z'+t$, the kind $\rho(z)=\rho(z')$ and the pieces $\foCp(z)=\foCp(z')$, and $F(o,z,\psi)$, $G(o,z,\psi)$, $W(o,z)$ are the windows of $z'$ in $\foM^{o,\fotk}$. The four \emph{aggregates} $*,0,1,2$ have the spaces
\[\rwV(*)=\sum_{o,i}\Bl(\alpha(o,i)),\qquad\rwV(\rho)=\sum_o\sum_{\rho(\fotk)=\rho}\ \sum_{\psi\in\foCp_\foht}\Bl(F^{o,\fotk}(\psi))\quad(\rho=0,1,2).\]
The \emph{carrier} of $o$ is $Y(o)=\bigcap_i\alpha(o,i)\cap\bigcap_j\beta(o,j)$.
\end{construction}

\begin{definition}\label{pke-from-three-xors:forest:def:share}
A \emph{realization of $\foSH$ at $(s,\delta)$} consists, for each origin $o$, of a finite nonempty set of keys and, as functions of the key of $o$, of polynomials $\hat z_o$, $m_{o,\rho}$, $p_{o,\rho}$, $u_{o,z}$ in $\foPoly(\foSy(o))$ and tables $\gamma_{o,\rho}$, $v_{o,z}$, for $\rho\in\{0,1,2\}$ and $z\in\rwSh$. For polynomials $a_o,b_o$, $o\in O$, over an extension of $\bigsqcup_o\foSy(o)$ put
\begin{gather*}
\Lambda_*=\sum_o(a_o+\hat z_o),\qquad\Lambda_\rho=\sum_o(m_{o,\rho}b_o+p_{o,\rho}),\\
\varrho_o=a_ob_o+\sum_zu_{o,z}v_{o,z}+\Lambda_*b_o+\sum_\rho\Lambda_\rho\gamma_{o,\rho},
\end{gather*}
so that $a_ob_o\equiv\sum_zu_{o,z}v_{o,z}+\varrho_o$ modulo the four polynomials $\Lambda_l$, which we also call aggregates. We require:
\begin{description}
\item[(Share form)] For all keys, $u_{o,z}\in\sum_{\psi\in\foCp(z)}\foMon(F(o,z,\psi),G(o,z,\psi),\foDisp(\foK,2))$ and $v_{o,z}$ is blind to $W(o,z)$.
\item[(Remainder form)] Let $T,T'$ be sets of multisets of classes, let each $a_o$ be a sum on the triples $(\alpha(o,i);\tau)$, $i\in I$, $\tau\in T$, and each $b_o$ a sum on the triples $(\beta(o,j);\tau')$, $j\in I'$, $\tau'\in T'$. Then for all keys $\varrho_o$ is a sum on triples $(F,G,\tau)$ in which $G$ is base-large and, for some $o'\in O$, $j\in I'$, one of the following holds:
\begin{enumerate}[label=(\roman*),nosep]
\item $o'\ne o$, $F=\alpha(o',i)\cap\beta(o,j)$ for some $i\in I$, and $\tau\in(T\cup\foDisp(\foK,2))+T'$;
\item $Y(o)\cap Y(o')\subseteq F$, $F$ is large in $\beta(o',j)$, and $\tau\in(\foDisp(\foK,2)+T')\cup\foDisp(\foK,3)$.
\end{enumerate}
\item[(Share hiding)] For every $\rwt\colon O\to\F$ there is a random family $(\bar u,\bar v)$ of pairs of tables, with $\bar v_{o,z}$ blind to $W(o,z)$ and $\bar u_{o,z}\in\sum_{\psi\in\foCp(z)}\Bl(F(o,z,\psi))$, such that for all tables $a_o\in\sum_i\Bl(\alpha(o,i))$, $b_o\in\sum_j\Bl(\beta(o,j))$, independent uniform keys, a uniform assignment of $\bigsqcup_o\foSy(o)$ and uniform $\bar\Lambda_l\in\rwV(l)$ that are independent of each other and of $(\bar u,\bar v)$,
\[\bigl((\ev\Lambda_l)_l,\ \rwlive_\rwt(\ev u,v)\bigr)\ \ind{s}{\delta}\ \bigl((\bar\Lambda_l)_l,\ \rwlive_\rwt(\bar u,\bar v)\bigr),\]
where $\rwlive_\rwt$ replaces the pairs at $(o,z)$ with $\rwside z\ne\rwt(o)$ by $(0,0)$.
\end{description}
\end{definition}

Case (i) of (Remainder form) describes a cross term of two origins. Since different origins have cuts with different names in Section~\ref{pke-from-three-xors:sec:shift}, the window of this cross term will also be large.

\begin{theorem}[Sharing of products of polynomials]\label{pke-from-three-xors:forest:thm:share}
Let $M_1=|I|(|I'|+1)M_0^{\foht+1}$.
\begin{enumerate}[label=(\alph*)]
\item The symbols of each origin are indexed by one set $\foSy^\top$. The sets $\foSy^\top$, $\foPd$, $\rwSh$ have at most $M_1$ and the sets $\foCp(z)$ at most $M_0^\foht$ elements. These sets, the classes of symbols and the sides and kinds of shares depend only on the staircase data and on $I,I'$. The windows of the symbols and shares of $o$ depend moreover only on $\alpha(o,\cdot)$, $\beta(o,\cdot)$, $\fonm^\top(o,\cdot)$, $\fonm(o,\cdot)$.
\item $Y(o)\subseteq F(o,z,\psi)\cap W(o,z)$, and $W(o,z)$ is large and base-large.
\item Let $\fonm$ be injective, $(o_1,z_1)\ne(o,z)$ in $O\times\rwSh$, $\rho(z_1)=\rho(z)$ and $\psi\in\foCp(z_1)$. Then $F(o_1,z_1,\psi)\cap W(o,z)$ is large and $G(o_1,z_1,\psi)\cap W(o,z)$ is base-large.
\item If $\fonm^\top$ is injective and \textup{(Rows)} holds, then $\foSH$ has a realization at $(s,|O|M_1(\eps'+\eps))$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) follows from the construction and Lemma~\ref{pke-from-three-xors:forest:lem:twin}(c): by \eqref{pke-from-three-xors:rows:eq:count} there are at most $|I|H^{7m+4}$ top symbols and at most $|I||I'|H^{7m+3}$ tasks.

\emph{Windows.} Let $\foxi=(i,\xi)$ and $\fotk=(\foxi,j,t)$. The base $\alpha(o,i)$ lies in all windows of $\rwG^{o,i}$, so $Y(o)$ lies in the windows of the top symbols, in $\fofi(o,\foxi)\cap\beta(o,j)$ and in $\fose(o,\foxi)$, and by Lemma~\ref{pke-from-three-xors:forest:lem:twin}(b) in the sets $F$ and $W$ of $\foM^{o,\fotk}$. Lemma~\ref{pke-from-three-xors:forest:lem:drawn} applies to $\foM^{o,\fotk}$: its hypothesis (i) holds since $\set{\nu_0}\setminus\low(\foht)=\emptyset$ (Lemma~\ref{pke-from-three-xors:forest:lem:zone}(a)), and its hypotheses (ii), (iii) hold since $\fose(o,\foxi)$ is $2$-outer and a second window of $(\foht,\rho(\foxi),\fonm^\top(o,\foxi))$ (Lemmas~\ref{pke-from-three-xors:forest:lem:scheme}(b), (c) and~\ref{pke-from-three-xors:forest:lem:first}). Now (b) and (c) follow from Lemmas~\ref{pke-from-three-xors:forest:lem:drawn}(b), \ref{pke-from-three-xors:forest:lem:first} and~\ref{pke-from-three-xors:forest:lem:zone}(b). We also need:
\begin{equation}\label{pke-from-three-xors:forest:eq:topfirst}
\begin{gathered}
\text{the sets $\fofi(o,\foxi)\cap\beta(o,j)$ and $F^{o,\fotk}(\psi)$ are first windows}\\
\text{of $(\foht,\rho(\foxi),\fonm^\top(o,\foxi))$ inside $\beta(o,j)$.}
\end{gathered}
\end{equation}
Let $U=\beta(o,j)\cap U_\xi$ with the set $U_\xi$ of $\rwG^{o,i}$. By Lemma~\ref{pke-from-three-xors:forest:lem:scheme}(d), $U\cap\foZn\subseteq\fofi(o,\foxi)\cap\beta(o,j)$. So both sets are $(\foCe,5)$-large in $U$, the first because $\foZn$ is $(\foCe,2)$-large and the second by Lemma~\ref{pke-from-three-xors:forest:lem:drawn}(a). Add to the term the node and the literal of $\rwcd(\foht,\rwh)$ that occur in $U_\xi$.

(d) \emph{The polynomials.} Put $\eps_1=\eps'+|\rwUni_\foht|\eps$. Apply Lemma~\ref{pke-from-three-xors:rows:lem:keyed} to each $\rwG^{o,i}$ with one row and $E=\alpha(o,i)$, and Proposition~\ref{pke-from-three-xors:forest:prop:step} to each $\foM^{o,\fotk}$. A key of $o$ consists of a key $\rwk^{o,i}$ for each $i$, which defines tables $P^{o,i}_\xi,Q^{o,i}_\xi$, and a key for the realization $(p^{o,\fotk},u^{o,\fotk},v^{o,\fotk})$ of each $\foM^{o,\fotk}$. With the symbols of $o$, $\zeta_{i,w}=\sum_\vartheta\zeta_{i,w,\vartheta}$ and the polynomials $G^{o,i}_y$ given by the formulas before Lemma~\ref{pke-from-three-xors:rows:lem:keyed}, put for $\foxi=(i,\xi)$
\begin{gather*}
B_{o,i}=\sum_\rwm\mu_{i,\rwm}+\sum_yR_{i,y}G^{o,i}_y,\qquad f_{o,\foxi}=R_{i,\rwfac\xi}P^{o,i}_\xi,\qquad g_{o,\foxi}=Q^{o,i}_\xi,\qquad p_{o,\foxi}=\sum_{j,t}p^{o,(\foxi,j,t)}.
\end{gather*}
Let $\hat z_o=\sum_iB_{o,i}$, let $m_{o,\rho},p_{o,\rho},\gamma_{o,\rho}$ be the sums of the $f_{o,\foxi},p_{o,\foxi},g_{o,\foxi}$ over the $\foxi$ of kind $\rho$, and let $(u,v)_{o,(\fotk,z')}=(u^{o,\fotk}_{z'}(g_{o,\foxi}),v^{o,\fotk}_{z'})$ for $\fotk=(\foxi,j,t)$. The table $g_{o,\foxi}$ is blind to $\fose(o,\foxi)$, so (Mask identity) applies to it with $\foK'=\emptyset$. This gives (Share form).

\emph{(Remainder form).} Put $h_{o,\foxi}=f_{o,\foxi}b_o+p_{o,\foxi}$ and $n_o=\sum_{i,\rwm}\mu_{i,\rwm}+\sum_{i,w}R_{i,w}\zeta_{i,w}$. Then $\Lambda_\rho$ is the sum of all $h_{o',\foxi'}$ of kind $\rho$, $\sum_\rho\Lambda_\rho\gamma_{o,\rho}=\sum_{\foxi}\Lambda_{\rho(\foxi)}g_{o,\foxi}$, and $\hat z_o=n_o+\sum_{\foxi}f_{o,\foxi}g_{o,\foxi}$ by \eqref{pke-from-three-xors:rows:eq:pr}. In $\varrho_o$ the summands $a_ob_o$ and $f_{o,\foxi}b_og_{o,\foxi}$ occur twice, and
\[\varrho_o=\sum_{o'\ne o}(a_{o'}+\hat z_{o'})\,b_o+n_ob_o+\sum_{\fotk=(\foxi,j,t)}\Bigl(p^{o,\fotk}g_{o,\foxi}+\sum_{z'}u_{o,(\fotk,z')}v_{o,(\fotk,z')}\Bigr)+\sum_{\foxi}\sum_{(o',\foxi')}h_{o',\foxi'}\,g_{o,\foxi},\]
the last sum over the $(o',\foxi')\ne(o,\foxi)$ with $\rho(\foxi')=\rho(\foxi)$. We treat the four sums in turn and use Lemma~\ref{pke-from-three-xors:forest:lem:zone}(b), Lemma~\ref{pke-from-three-xors:forest:lem:scheme}(a), (b) and the inclusions for $Y(o)$ shown above; (i) and (ii) are the cases of (Remainder form).
\begin{itemize}
\item As in the proof of \eqref{pke-from-three-xors:forest:eq:row}, $B_{o',i}$ is a sum on triples $(\alpha(o',i),G,\tau)$ with $\tau\in\foDisp(\foK,2)$ and $G=X$ or $G=\rwcom^{o',i}(y)$, which is $2$-outer. So the first sum is a sum on triples of the form (i).
\item The products $\mu_{i,\rwm}b_o$ and $R_{i,w}\zeta_{i,w,\vartheta}b_o$ are sums on triples $(F'\cap\beta(o,j);\tau)$, $\tau\in\foDisp(\foK,2)+T'$, where $F'=\rwmsk^{o,i}(\rwm)$ is $2$-outer, or $F'=\fowin R_{i,w}\cap\fowin\zeta_{i,w,\vartheta}$ contains $\foZn\cap\rwhf+\cap\set\vartheta$ and is $(\Own^{\rm st},4)$-large. This is (ii) with $o'=o$.
\item By (Mask identity) and Lemma~\ref{pke-from-three-xors:forest:lem:drawn}(c) the summands in parentheses are sums on triples with large $F$, $2$-outer $G$ and $\tau\in\foDisp(\foK,3)$. This is (ii) with $o'=o$.
\item Let $\foxi'=(i',\xi')$ and $W=\fose(o,\foxi)$. The product $f_{o',\foxi'}b_{o'}g_{o,\foxi}$ is a sum on triples $(\fofi(o',\foxi')\cap\beta(o',j)\cap W,\ \rwfst^{o',i'}(\xi')\cap W,\ \tau)$ with $\tau\in\foDisp(\foK,1)+T'$. For $\fotk'=(\foxi',j,t)$, the product $p^{o',\fotk'}g_{o,\foxi}$ is a sum on triples $(F^{o',\fotk'}(\psi)\cap W,\ G^{o',\fotk'}(\psi)\cap W,\ \tau)$ with $\tau\in\foDisp(\foK,2)$, by (Mask form). The second entries are $4$-outer, also by Lemma~\ref{pke-from-three-xors:forest:lem:drawn}(a), and hence base-large. The first entries are large in $\beta(o',j)$ by \eqref{pke-from-three-xors:forest:eq:topfirst} and Lemma~\ref{pke-from-three-xors:forest:lem:first}, as $\fonm^\top(o',\foxi')\ne\fonm^\top(o,\foxi)$. This is (ii).
\end{itemize}

\emph{(Share hiding).} Let $\rwt$ be given. A share $(\fotk,z')$, $\fotk=(\foxi,j,t)$, has the side $\rwt(o)$ if and only if $z'$ has the side $\rwt(o)+t$. As $(\bar u,\bar v)$ take the ideal families of all $\foM^{o,\fotk}$ at $\rwt(o)+t$, drawn independently. Write $b_o=\sum_jb_{o,j}$ with $b_{o,j}$ blind to $\beta(o,j)$, and let all polynomials denote their values. Fix the keys $\rwk^{o,i}$ and the values of the top symbols; this fixes $\Lambda_*$ and all $f_{o,\foxi},g_{o,\foxi}$.

Consider a triple $(o,\foxi,j)$, let $\foM^1,\foM^0$ be the masks of the tasks $(\foxi,j,\rwt(o)+1)$ and $(\foxi,j,\rwt(o))$ of $o$, whose views are taken at $1$ and at $0$, respectively, and let $p^1,p^0$ be their polynomials $p$. By Lemma~\ref{pke-from-three-xors:forest:lem:twin}(b) both have the same space $\rwV_{o,\foxi,j}$, and it contains the table $f_{o,\foxi}b_{o,j}$, which is blind to $\fofi(o,\foxi)\cap\beta(o,j)$. The \emph{string of the triple} consists of $f_{o,\foxi}b_{o,j}+p^0+p^1$ and the live pairs of both masks. For fixed coins of $\foM^0$ it is a $1$-local function of the real view of $\foM^1$ at $1$. Replace this view by the ideal one. Its uniform table absorbs $f_{o,\foxi}b_{o,j}+p^0$, since both summands lie in $\rwV_{o,\foxi,j}$. The resulting first entry is uniform and independent of both the ideal pairs of $\foM^1$ and the coins of $\foM^0$. Fix this translated entry and those ideal pairs. The string is now a projection of the real view of $\foM^0$ at $0$, so we can replace that view as well. So the string is $\ind{s}{2\delta_\foht}$ a uniform element of $\rwV_{o,\foxi,j}$ with independent ideal pairs.

The strings of different triples are independent, and the left side in (Share hiding) is a $1$-local function of each, because $\Lambda_\rho$ is the sum of the first entries of the triples of kind $\rho$. Lemma~\ref{pke-from-three-xors:prelim:lem:replace} replaces all strings with a loss of $|O||\foTk|\delta_\foht$, and by Lemma~\ref{pke-from-three-xors:prelim:lem:unif} the $\Lambda_\rho$ become independent and uniform on $\rwV(\rho)$.

The keys $\rwk^{o,i}$ and the top symbols now occur only in $\Lambda_*=\sum_oa_o+\sum_{o,i}B_{o,i}$; let them be random again and fix the other coins. The $B_{o,i}$ are independent, and $B_{o,i}\ind{s}{\eps_1}\Un(\Bl(\alpha(o,i)))$ by Lemma~\ref{pke-from-three-xors:rows:lem:keyed}. Replacing them incurs a loss of $|O||I|\eps_1$ and makes their sum uniform on $\rwV(*)$, so that it absorbs $\sum_oa_o$. Since $\eps_1\le M_0(\eps'+\eps)$ and $|\foTk|\le|I||I'|M_0$, the total loss is at most $|O|M_1(\eps'+\eps)$.
\end{proof}

The symbols will be roots of a forest. Their values only look uniform, but this is sufficient.

\begin{corollary}\label{pke-from-three-xors:forest:cor:values}
Let a realization of $\foSH$ at $(s,\delta)$ be given. In \textup{(Share hiding)} let the values of the symbols be independent of each other and of the keys, with $\val\upsilon\ind{s}{\delta'}\Un(\Bl(\fowin\upsilon))$. Then the indistinguishability in \textup{(Share hiding)} holds with $\delta+|O|M_1\delta'$ in place of $\delta$.
\end{corollary}
\begin{proof}
For fixed keys the left side is a $1$-local function of the value of each symbol by Lemma~\ref{pke-from-three-xors:forest:lem:mon}(g). Apply Lemma~\ref{pke-from-three-xors:prelim:lem:replace} and then (Share hiding).
\end{proof}

\begin{remark}\label{pke-from-three-xors:forest:rem:public}
All windows in this section arise from the given sets, the sets $\low(b)$ of the filtration, the sets $\pi(\nu)$, the sets of literals and names, and the windows of the generator family by unions, intersections and complements, along recursions over explicitly listed index sets. They do not depend on keys, realizations, the polynomials $A_\fod,a_o,b_o$, $s$ or $\eps$. All statements hold for every choice of names with the stated injectivity.
\end{remark}

\section{The spaces of the noise}\label{pke-from-three-xors:sec:noise}

We wrote the noise~\eqref{pke-from-three-xors:block:eq:block} as a polynomial in uniform tables and put off saying which spaces they are drawn from. This section lists their windows. Construction~\ref{pke-from-three-xors:noise:con:system} takes a set system and returns a \emph{noise design}, which we identify with the noise specification that it determines (Definition~\ref{pke-from-three-xors:block:def:chart}). Everything in the section is combinatorial. We fix the constants and codes later, in Section~\ref{pke-from-three-xors:identity:sec:sig}, and the four designs of the scheme in Section~\ref{pke-from-three-xors:sec:system}.

We make three demands of the lists. They must keep the noise thin (Proposition~\ref{pke-from-three-xors:noise:prop:thin}), be short (Lemma~\ref{pke-from-three-xors:noise:lem:count}), and be closed. The lists are closed when they already include a window for each new unknown term that arises in the reduction (Lemma~\ref{pke-from-three-xors:noise:lem:closure} and Proposition~\ref{pke-from-three-xors:noise:prop:product}). For thinness the windows should be few and overlap well, while for closure we keep having to add more.

\subsection{What the windows must do}\label{pke-from-three-xors:noise:sec:why}

Let $\nzA,\nzB$ be specifications. The tables $\alpha_l=t_l+\sum_em_{h(l,e)}q_{l,e}$ are called \emph{offsets} and the elements of $\spL(l)$ are called \emph{main cofactors}, so that $z_l=\alpha_l+m_{g(l)}p_l$.  Let $m_\sigma=m_gm_{g'}$ for a pair of frames $\sigma=(g,g')$. In the context of a noise product $\nzp$, let $g_a=g(\nzp,a)$ and $\sigma=(g_0,g_1)$, and write the index $a$ for the noise factor $(\nzp,a)$. If each main cofactor is written as a sum $p_l=p^\circ_l+\hat p_l$, then
\begin{equation}\label{pke-from-three-xors:noise:eq:exp}
z_0z_1=z^\circ_0z^\circ_1+m_{g_0}z^\circ_1\,\hat p_0+m_{g_1}z^\circ_0\,\hat p_1+m_\sigma\,\hat p_0\hat p_1,\qquad\text{where }z^\circ_l=\alpha_l+m_{g(l)}p^\circ_l .
\end{equation}
We spend the rest of this subsection informally motivating the many definitions below. During this discussion we call the tables $m_g$ frames too, and we describe a set as \emph{cut by} another when we intersect them.

\paragraph{Names and carriers.} An unknown term has the shape we saw in Section~\ref{sec:shift-plan}. It is $m_\sigma$ times a hidden value times a known table, and that table is blind to some set $D$. Section~\ref{pke-from-three-xors:sec:forest} rewrites the known table as a few products plus a remainder, with factors blind to $D\cup H_0$ and $D\cup H_1$ for disjoint sets $H_0,H_1$. These factors are planted, with the hidden value, as $\hat p_0$ and $\hat p_1$, so the spaces of the main cofactors must contain them.

As every noise product halves the bias, each must be responsible for many unknown terms. We merge these terms and attach a \emph{name} to each. The two \emph{halves} of that name are its sets $S^-$ and $S^+$ in a region code, and $H_0$ and $H_1$ lie in them. Halves of different names overlap, with the result that the \emph{cross terms}, whose factors belong to different names, have large windows. A name also has a \emph{carrier}, which describes $D$.

The upshot is that a window of a main cofactor is essentially a carrier together with one half of its name. In deciding which carriers to allow, we face two difficulties.

\paragraph{The last remainders must overlap (Sections~\ref{pke-from-three-xors:noise:sec:grid} and~\ref{pke-from-three-xors:noise:sec:meet}).} A remainder is blind to $D\cup\set t$, where $t$ is a term of bounded width. A conflict between the terms of two remainders is possible, so we cancel each remainder again in passes numbered up to $R=33$. Giving every pass its own codes prevents terms from different passes from conflicting, apart from certain marked literals. By the end, a window contains a union of $R-1$ such sets $\set t$, and any $16$ of these unions overlap (Lemma~\ref{pke-from-three-xors:noise:lem:full}).

In the course of the passes, a cross term keeps only the intersection of two carriers. Since the intersection must stay large, we restrict a noise product to carriers whose terms are satisfied by one fixed \emph{reference label}. All terms of bounded width can be covered by logarithmically many reference labels (Lemma~\ref{pke-from-three-xors:noise:lem:ids}), and the noise consequently has logarithmically many products.

Each level of the circuit has its own noise products, but levels of the same parity share their codes to stop $\kappa$ from growing with the depth. A \emph{track} is such a collection of codes, indexed by passes, and a \emph{grid} is made up of one list of terms for each track. The lists that belong to other tracks and have completed all their passes form a \emph{filter}. The value of a wire is a table in its own right, so a main cofactor in which it is planted is cut by a \emph{tag}, which is a grid inside the wire's window. The two specifications use disjoint collections of codes, their \emph{sheets}.

\paragraph{Carriers must not shrink forever (Sections~\ref{pke-from-three-xors:noise:sec:sys}--\ref{pke-from-three-xors:noise:sec:state}).} The induced terms are the two middle summands of~\eqref{pke-from-three-xors:noise:eq:exp}. Their windows are windows of $\hat p$ that have been cut by windows of the tables $t_l$, $q_{l,e}$ and $p^\circ_l$ of the other factor. After the cut, each must again contain a carrier.

It is $t_l$ that puts this at risk. When the two specifications are exchanged, $z_l$ has to hide every shift in $\spC(l)\supseteq\spM(g(l))\spL(l)$, and the windows of this space are windows of main cofactors cut by windows of frames. If we hid the shifts in the obvious way, with $t_l$ uniform on $\spC(l)$, each induced term would have its carrier cut by one more window of a frame. The cutting would continue indefinitely, while we know only that $\kappa$ sets overlap.

We are thus led to draw $t_l$ from a space $\spB(l)$ that has no connection with carriers, and to hide the shifts by the products $m_hq$ with the helper frames $h$. For each window $D'$ of $\spC(l)$, the frame $m_h$ has a summand blind to $D'\cup H'_0$, and $q$ has one blind to $D'\cup H'_1$. We call $H'_0$ and $H'_1$ halves as well. In the induced term $m_gm_hq\,\hat p$, the frame $m_h$ is left in front and is not multiplied into the known table. We cancel the term with noise products whose frames are $g$ and $h$.

The new carrier that results is in two parts. Its \emph{old part} is the old carrier, cut once, and its \emph{binding} is a subset of $H'_1$. (There may be one binding for each of the two frames.) Suppose this carrier is cut again, by a window $D''\cup H''_0$ of $m_h$. If $H''$ and $H'$ are defined from the same set, the old part lies inside $D''$, so we keep it whole and drop the binding. If they are defined from different sets, we drop the old part and keep the surviving portion of the binding, which is described by few literals. The same rule is used for a window of $\spS'$. In all cases, each part of a carrier is cut at most a bounded number of times. The carriers and steps just described are \emph{states} and \emph{moves}, respectively. Within the set system, the bindings lie in the lower zone and the windows of $\spB(l)$ lie in the upper zone.

\subsection{Conventions}\label{pke-from-three-xors:noise:sec:conv}

Fix a signature and a set system on $X$ (Definitions~\ref{pke-from-three-xors:pads:def:sig} and~\ref{pke-from-three-xors:pads:def:system}). The security parameter and the labels of the hint problem do not appear in this section, where \emph{labels} always means labels of the signature. The symbols $\lambda$ and $\nu$ range over labels and nodes, respectively, and from now on $\alpha$ ranges over chunks. We call the elements $\nzz$ of $\mathcal H^{\mathcal A}$ \emph{chunk strings} in order to keep the word \emph{name} for a different notion below (Definition~\ref{pke-from-three-xors:noise:def:plane}). The \emph{sides} are $a\in\{0,1\}$, and $b=1-a$. The \emph{sign of the side} $0$ is $-$ and the sign of the side $1$ is $+$. We sometimes indicate a sign by its side; for example, $S^0_c(\nzz)=S^-_c(\nzz)$. A literal other than a node is \emph{positive} or \emph{negative} according to its sign.

Numbers are understood to be natural numbers. Write $\hat\imath=\max(i,1)$ and $\hat\jmath=\max(j,1)$. Other single-letter symbols are local to a statement unless a definition fixes them. The role of some data, such as levels and kinds of noise products, will become clear in Sections~\ref{pke-from-three-xors:sec:lanes} and~\ref{pke-from-three-xors:sec:shift}.

Recall that an $(\Own,m)$-term is a consistent term that has at most $m$ elements and consists of nodes and elements of the pool $\Own$. Such terms and the notions \emph{non-conflicting} and \emph{large in} were introduced in Definition~\ref{pke-from-three-xors:pads:def:fresh}.

\begin{definition}\label{pke-from-three-xors:noise:def:piece}
Fix a linear order of the regions. Let $r_0$ be the first region, and for chunk strings $\nzz\ne\nzz'$ let $r(\nzz,\nzz')$ be the first region in which they differ. For a region code $c$ let $\nzneg(c,\alpha)=(-,c,r_0,\alpha)$, and let $\nzpc_c(\nzz,\nzz')=\{(-,c,r,\nzz_r),(+,c,r,\nzz'_r)\}$ with $r=r(\nzz,\nzz')$ be the \emph{piece} of $\nzz,\nzz'$.
\end{definition}

The following facts are used without explicit reference.

\begin{lemma}\label{pke-from-three-xors:noise:lem:lit}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Literals that conflict have the same source; a node conflicts with no literal; no label satisfies two literals that conflict; a term is consistent if and only if some label satisfies it. Whether a label satisfies a literal depends only on its values at the source of the literal.
\item Two literals of one region code and one region do not conflict if they have the same sign or different chunks. Two literals of one partition do not conflict if both are negative, or if the parts are different and one of them is negative. Every literal other than a node conflicts with the literal that arises from it by changing the sign.
\item $\set{(s,c,j,\nzz_j)}\subseteq S^s_c(\nzz)$ for every region $j$, and $S^-_c(\nzz)=X\setminus S^+_c(\nzz)$. For $\nzz\ne\nzz'$ the piece $\nzpc_c(\nzz,\nzz')$ is consistent, and its set lies in $S^-_c(\nzz)\cap S^+_c(\nzz')$.
\end{enumerate}
\end{lemma}
\begin{proof}
See Definition~\ref{pke-from-three-xors:pads:def:sig} and Lemmas~\ref{pke-from-three-xors:pads:lem:label} and~\ref{pke-from-three-xors:pads:lem:system}. The claims on pieces follow from (b) and the first claim of~(c).
\end{proof}

\subsection{Tracks, colors and grids}\label{pke-from-three-xors:noise:sec:grid}

A grid describes the window of a remainder on its way through the passes. Each pass pushes a term onto one of its lists, and a cross term merges two grids.

\begin{definition}[Tracks]\label{pke-from-three-xors:noise:def:track}
Fix a number $R\ge33$. The \emph{tracks} are the $\nzF=2R+6$ symbols $\trIn$, $\trG_p$, $\trTr_{j,p}$ and $\trP$, where $p\in\{0,1\}$ and $0\le j\le R$. The track $\trf$ is \emph{above} $\trh$ if $(\trf,\trh)$ is one of the pairs $(\trG_p,\trIn)$, $(\trG_p,\trG_{1-p})$, $(\trTr_{j,p},\trG_{p'})$, $(\trTr_{j,p},\trTr_{j,1-p})$, with arbitrary bits $p,p'$. It is \emph{below $\trh$ at $i$} if $(\trf,\trh)=(\trP,\trG_p)$, or if $(\trf,\trh)=(\trTr_{j,p},\trIn)$ and $i>\hat\jmath$.
\end{definition}

Unknown terms use the track $\trIn$ at the hidden bits, $\trG_p$ on the lower levels of the circuit, and $\trTr_{j,p}$ on its upper levels. The subscripts are the parity $p$ of the level and the pass $j$ of $\trIn$ in which the circuit's value is planted. The track $\trP$ describes the windows of wires.

The noise products of a track above $\trh$ give rise to unknown terms in $\trh$. The finished lists of a track below $\trh$ may occur in a window of $\trh$. Contrary to what the words suggest, the two relations are not converses, and $\trG_0$ and $\trG_1$ are above each other. The next lemma lists the consequences of these two relations.

\begin{lemma}\label{pke-from-three-xors:noise:lem:track}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item No track is above or below itself. If $\trf$ is above $\trh$, then $\trf$ is not below $\trh$.
\item $\trIn$ is above no track and below no track.
\item No track is below $\trTr_{j,p}$, and only $\trTr_{j,1-p}$ is above it.
\item If $\trf$ is below $\trh$ at $i$, then the same holds at all $i'\ge i$, and also at $0$ if $i\le1$. No track is below $\trIn$ at $i\le1$.
\end{enumerate}
\end{lemma}

\begin{proof}
The ordered pairs defining the two relations are disjoint and contain no diagonal pair. None starts with $\trIn$. Among the pairs ending in $\trTr_{j,p}$, the only one is $(\trTr_{j,1-p},\trTr_{j,p})$ in the first relation. The only dependence on $i$ is the test $i>\max(j,1)$ for a pair ending in $\trIn$. It is monotone and fails for $i\le1$.
\end{proof}

\begin{definition}[Constants]\label{pke-from-three-xors:noise:def:const}
Fix numbers $\nzW(\trh,i)$, for tracks $\trh$ and $i\le R+1$, and $\wt$ with $\nzW(\trh,i)\le\wt$; numbers $n_c$, $n_s\ge2n_c+2$, $n_b\ge18$ and $n_K$. Put $n_0=16\,\nzF\wt+n_s$ and $n_1=n_s+16$.
\end{definition}

\begin{definition}[Palette]\label{pke-from-three-xors:noise:def:palette}
The \emph{sheets} are the bits $\nzc\in\{0,1\}$, and $\nzc'=1-\nzc$. A \emph{palette} consists of
\begin{itemize}
\item a map that assigns to some sources a \emph{color} $(\nzc,\trf,q)$, consisting of a sheet, a track and a number; a literal has the color of its source, and $\nzCol_\nzc$ is the pool of the literals with a color of the sheet $\nzc$;
\item a set of literals, the \emph{marks}, no two of which conflict;
\item for all $\nzc,\trh$, $i\le R$ and $k<n_K$ a region code $\pl(\nzc,\trh,i)$ and a positive literal $\cell(\nzc,\trh,i,k)$ of a partition, both of color $(\nzc,\trh,\hat\imath)$;
\item a number $n_I$ and labels $\lambda^{(0)},\dots,\lambda^{(n_I-1)}$, the \emph{reference labels}.
\end{itemize}
Fix a palette and a sheet $\nzc$, and write $(\trf,q)$ for the color $(\nzc,\trf,q)$. A literal is \emph{near} $\trh$ if it has a color $(\trf,q)$ with $\trf=\trh$ or $\trf$ above $\trh$. For a track $\trf$ and numbers $q,d$ let $\Al(\trf,q,d)$ be the pool of the literals $l$ such that
\begin{description}
\item[(Own color)] $l$ has the color $(\trf,q)$, or
\item[(Upper color)] $q=1$ and $l$ has a color $(\trf',q')$ with $\trf'$ above $\trf$, or
\item[(Mark)] $q\ge2$, $\trf=\trIn$, and $l$ is a mark of color $(\trIn,d)$.
\end{description}
For $\trf\ne\trIn$ or $q=1$ this pool does not depend on $d$.
\end{definition}

A list starts with one term, which has index $1$ and may contain literals of the tracks above. The next pass removes it, and from then on the term of index $q$ uses only the codes of pass $q$. The exception is the track $\trIn$, where this term may also contain marks of one earlier pass, its grade.

\begin{definition}[Grids]\label{pke-from-three-xors:noise:def:grid}
Let $I(0)=I(1)=\emptyset$, $I(2)=\{1\}$ and $I(i)=\{2,\dots,i-1\}$ for $i\ge3$. A \emph{grid} $x$ consists of numbers $\ps_x(\trf)$, terms $x(\trf,q)$ and numbers $\gr_x(q)$, for all tracks $\trf$ and $0\le q\le R$. The terms $x(\trf,\cdot)$ form the \emph{list} of $\trf$, which has the \emph{pass} $\ps_x(\trf)$ and is \emph{absent} if its pass is $0$; the grid \emph{has a list of $\trf$} if this list is not absent. The $\gr_x(q)$ are the \emph{grades}.

Put $\set x_\trf=X$ if the list of $\trf$ is absent, and otherwise let $\set x_\trf$ be the union of the $\set{x(\trf,q)}$ over $q\in I(\ps_x\trf)$, $q\le R$. The set of the grid is $\set x=\bigcap_\trf\set x_\trf$.

The grid \emph{has term width $m$} (on the sheet $\nzc$) if for all $\trf,q$:
\begin{description}
\item[(Pass range)] $\ps_x(\trf)\le R+1$ and $\ps_x(\trf)\ne1$;
\item[(Support)] $x(\trf,q)=\emptyset$ if $q\notin I(\ps_x\trf)$;
\item[(Pool terms)] $x(\trf,q)$ is an $(\Al(\trf,q,\gr_xq),m)$-term;
\item[(Grade)] $\gr_x(q)=0$, or $q\in I(\ps_x\trIn)$ and $\gr_x(q)<q$.
\end{description}
For a term $t$ let $\pos_{\trf,q}(t)$ be $t$ if $q=1$, and the set of the literals of color $(\trf,q)$ in $t$ otherwise; let $\pos(x)=\bigcup_{\trf,q}\pos_{\trf,q}(x(\trf,q))$.
\begin{itemize}
\item The grid \emph{fits} a label that satisfies $\pos(x)$.
\item The grid \emph{uses} the color $(\trf,q)$ if $q<\ps_x(\trf)$ or $\trf$ is above a track of pass $2$, and a literal in $\nzCol_\nzc$ is \emph{unused by $x$} if $x$ does not use its color.
\item The grid is \emph{full} if all passes are $0$ or $R+1$.
\item Two grids are \emph{aligned} if for each track their passes are equal or one of them is $0$.
\item Two grids \emph{agree in grades} if they have the same grades or one of them has no list of $\trIn$.
\end{itemize}
\end{definition}

A grid of term width $m$ has at most $m$ literals in each of its terms. The number $m$ is an upper bound and is not determined by the grid.

\begin{definition}[Operations]\label{pke-from-three-xors:noise:def:ops}\leavevmode
\begin{itemize}
\item The \emph{empty grid} $\nzzero$ has all passes and grades $0$ and empty terms.
\item The \emph{merge} $x\sqcup y$ has the passes $\max(\ps_x\trf,\ps_y\trf)$, the terms $x(\trf,q)\cup y(\trf,q)$ and the grades $\max(\gr_xq,\gr_yq)$.
\item The grid $x\setminus\trh$ arises from $x$ by setting the pass of $\trh$ to $0$, its terms to $\emptyset$ and, if $\trh=\trIn$, all grades to $0$.
\item Let $\nx(x,\trh)=\max(\ps_x\trh,1)$. For a term $t$, a number $d$ and $q_0=\nx(x,\trh)$, the grid $\push(x,\trh,t,d)$ arises from $x$ by setting the pass of $\trh$ to $q_0+1$, the term at $(\trh,1)$ to $\emptyset$, then the term at $(\trh,q_0)$ to $t$ and, if $\trh=\trIn$, the grade at $q_0$ to $d$; no term and no grade is set at $q_0$ if $q_0>R$.
\end{itemize}
\end{definition}

\begin{definition}[Filters, contents, tags, output grids]\label{pke-from-three-xors:noise:def:shape}
A grid has \emph{filter shape} $(\trh,i)$ if each list is absent, or has the pass $R+1$ and a track below $\trh$ at $i$. A grid $x$ has \emph{content shape} $(\trh,i)$ if $i\ge2$, $\ps_x(\trh)=i$ and $x\setminus\trh$ has filter shape $(\trh,i)$.
\begin{itemize}
\item A \emph{filter of $\trh$ at $i$ of term width $m$} is a grid of filter shape $(\trh,i)$ and term width $m$.
\item A \emph{content of $\trh$ of pass $i\le R+1$} is a grid of content shape $(\trh,i)$ and term width $\nzW(\trh,i)$; it is \emph{final} if $i=R+1$.
\item A \emph{tag of stage $j\le R$} is a content $x$ of $\trIn$ of pass $\hat\jmath+1$ such that $x\setminus\trIn$ has filter shape $(\trIn,\hat\jmath)$. The \emph{tags of $\trh$} are the filters of $\trh$ at $0$ of term width $\wt$ and, if $\trh=\trTr_{j,p}$, the tags of stage $j$.
\item An \emph{output grid} is a full grid of term width $\wt$.
\end{itemize}
\end{definition}

The bookkeeping in the next four lemmas prepares for Lemma~\ref{pke-from-three-xors:noise:lem:closure}: the collection of grids just defined is closed under pushing and merging, to the extent that the term widths allow.

\begin{lemma}\label{pke-from-three-xors:noise:lem:grid}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item A grid of term width $m$ has term width $m'$ for $m'\ge m$. The empty grid has every term width, fits every label, has the set $X$, and is a filter and a tag of every track and an output grid. Contents and tags have term width $\wt$, and final contents are output grids.
\item $\set x=\set x_\trh\cap\set{x\setminus\trh}$ and $\pos(x\setminus\trh)\subseteq\pos(x)$; in particular $\set x\subseteq\set{x\setminus\trh}$, with equality if the list of $\trh$ is absent. If $x$ has term width $m$, so does $x\setminus\trh$. If a term $t$ contains, for each list that is not absent, some $x(\trf,q)$ with $q\in I(\ps_x\trf)$, then $\set t\subseteq\set x$.
\item Let $x$ have term width $m$. Then $|\pos(x)|\le\nzF(R+1)m$; all grades are at most $R$, and they are $0$ if $x$ has no list of $\trIn$; and no literal that is unused by $x$ conflicts with a literal of a term of $x$.
\item Any two full grids are aligned. A grid of filter shape $(\trh,i)$ is full and has no list of $\trh$ or $\trIn$. A grid of content shape $(\trh,i)$ is aligned with all grids of content shape $(\trh,i)$ and of filter shape $(\trh,i')$, for any $i'$. Tags of $\trh$ have no list of $\trh$; they are aligned with each other and with all grids of content shape $(\trh,i)$. A filter of $\trh$ at $i\le1$ of term width $\wt$ is a tag of $\trh$.
\item Literals near $\trh$ are unused by grids of filter shape $(\trh,i)$ and by tags of $\trh$. A grid of content shape $(\trh,i)$ uses no color $(\trh,q)$ with $q\ge i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) and the first claims of (b) follow from the definitions. For the term width of $x\setminus\trh$ note that the grades change only if $\trh=\trIn$, and then the remaining terms belong to tracks for which $\Al$ does not depend on the grade. For the last claim of (b), $\set t\subseteq\set{x(\trf,q)}\subseteq\set x_\trf$.

(c) The first two claims are clear. Let $l$ have the color $(\trf,q)$ and conflict with $l'\in x(\trg,r)$. Then $l'$ is not a node and has the color $(\trf,q)$, and $r\in I(\ps_x\trg)$ by (Support), so $r<\ps_x\trg$. We distinguish the three cases of Definition~\ref{pke-from-three-xors:noise:def:palette} for $l'$.
\begin{itemize}
\item In the case (Own color), $(\trf,q)=(\trg,r)$ and $q<\ps_x\trf$.
\item In the case (Upper color), $\trf$ is above $\trg$ and $r=1$, so $\ps_x\trg=2$.
\item In the case (Mark), $\trf=\trg=\trIn$ and $q=\gr_x(r)<r<\ps_x\trIn$ by (Grade) and $r\ge2$.
\end{itemize}
In each case $x$ uses $(\trf,q)$.

(d) The first three sentences follow from Lemma~\ref{pke-from-three-xors:noise:lem:track}(a),(b), since all passes other than that of $\trh$ are $0$ or $R+1$; this also proves the claims on tags that are filters, except for the claim that a filter is aligned with a tag of stage $j$. So let $\trh=\trTr_{j,p}$. A tag $x$ of stage $j$ has no list of $\trTr_{j,0}$ or $\trTr_{j,1}$, because $x\setminus\trIn$ has filter shape $(\trIn,\hat\jmath)$ and these tracks are not below $\trIn$ at $\hat\jmath$. By Lemma~\ref{pke-from-three-xors:noise:lem:track}(c) a filter of $\trh$ has no list at all, and a grid of content shape $(\trh,i)$ has only the list of $\trh$; so both are aligned with $x$. Two tags of stage $j$ have the same content shape. The last claim is Lemma~\ref{pke-from-three-xors:noise:lem:track}(d).

(e) In a grid of filter shape $(\trh,i)$ the lists of $\trh$ and of the tracks above $\trh$ are absent by Lemma~\ref{pke-from-three-xors:noise:lem:track}(a), and no pass is $2$. Let $x$ be a tag of stage $j$ and $\trh=\trTr_{j,p}$. A literal near $\trh$ has the track $\trTr_{j,0}$ or $\trTr_{j,1}$; its list is absent, only $\trIn$ can have the pass $2$, and these tracks are not above $\trIn$. In a grid of content shape $(\trh,i)$ only $\trh$ can have the pass $2$, and $\trh$ is not above itself.
\end{proof}

\begin{lemma}[Shapes]\label{pke-from-three-xors:noise:lem:shape}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item A grid of filter shape $(\trh,i)$ has filter shape $(\trh,i')$ for $i'\ge i$. The merge of two full grids is full, and the merge of two grids of filter shape $(\trh,i)$ has this shape. The merge of a grid of content shape $(\trh,i)$ with a grid of content or filter shape $(\trh,i)$ has content shape $(\trh,i)$.
\item If $x$ has filter shape $(\trh,i)$ with $i\le2$, then $\nx(x,\trh)=1$ and $\push(x,\trh,t,d)$ has content shape $(\trh,2)$. If $x$ has content shape $(\trh,i)$, then $\nx(x,\trh)=i$ and $\push(x,\trh,t,d)$ has content shape $(\trh,i+1)$.
\item A grid of content shape $(\trTr_{j,p},R+1)$ has only the list of $\trTr_{j,p}$, and it has filter shape $(\trIn,i)$ for all $i>\hat\jmath$.
\item If a full grid $x$ has some term width, then $\pos(x)$ is consistent.
\end{enumerate}
\end{lemma}
\begin{proof}
(a)--(c) Each pass of a merge is the larger of the two passes; the push operation changes the pass of $\trh$ only; use Lemma~\ref{pke-from-three-xors:noise:lem:track}(a),(c),(d).

(d) As $1\notin I(R+1)$, a literal of $\pos(x)$ has a color $(\trf,q)$ and lies in $x(\trf,q)$. Two literals that conflict have the same color, so they would lie in one term.
\end{proof}

\begin{lemma}[Merging]\label{pke-from-three-xors:noise:lem:merge}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item $\pos(x\sqcup y)=\pos(x)\cup\pos(y)$, so $x\sqcup y$ fits the labels that both $x$ and $y$ fit; and $(x\sqcup y)\setminus\trh=(x\setminus\trh)\sqcup(y\setminus\trh)$. If $x$ and $y$ are aligned, then $\set{x\sqcup y}\subseteq\set x\cap\set y$.
\item Let $x,y$ have term widths $m,m'$, fit one label, be aligned and agree in grades. Then $x\sqcup y$ has term width $m+m'$.
\item Let $x,y_1,\dots,y_r$ have content shape $(\trh,i)$, term width $m$ and the same grades, and let them fit one label $\lambda$. Then $x'=x\sqcup y_1\sqcup\dots\sqcup y_r$ has this shape, these grades and term width $(r+1)m$, it fits $\lambda$, and $\set{x'}\subseteq\set x\cap\bigcap_v\set{y_v}$ and $\set{x'\setminus\trh}\subseteq\set{x\setminus\trh}$.
\item If $x,y$ have term width $m$ and no track has a list in both, then $x\sqcup y$ has term width $m$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The identities hold term by term. If the grids are aligned and the list of $\trf$ in $x$ is not absent, then the merge has the pass $\ps_x(\trf)$ at $\trf$, and $\set{x(\trf,q)\cup y(\trf,q)}\subseteq\set{x(\trf,q)}$.

(b) The pass of the merge at $\trf$ is that of $x$ if the list of $\trf$ in $x$ is not absent, and likewise for $y$; terms of absent lists are empty. This gives (Pass range), (Support) and (Grade). Let $l\in x(\trf,q)$ not be a node. We claim $l\in\Al(\trf,q,\max(\gr_xq,\gr_yq))$. This is clear for $\trf\ne\trIn$. For $\trf=\trIn$ the grid $x$ has a list of $\trIn$, so $\gr_y=\gr_x$, or $y$ has none and $\gr_y=0$.

Now let $l\in x(\trf,q)$ conflict with $l'\in y(\trf,q)$; they have the same color. If $q=1$ or this color is $(\trf,q)$, then $l\in\pos(x)$ and $l'\in\pos(y)$ are satisfied by one label. Otherwise (Mark) holds for both, and both are marks. Both cases are impossible.

(c) Merge the grids one at a time, using parts (a), (b) and Lemmas~\ref{pke-from-three-xors:noise:lem:shape}(a) and~\ref{pke-from-three-xors:noise:lem:grid}(d). For the last inclusion, $x'\setminus\trh$ is a merge of full grids.

(d) The grids are aligned and agree in grades, and each term of the merge is a term of $x$ or of $y$. Argue as in (b).
\end{proof}

\begin{lemma}[The push operation]\label{pke-from-three-xors:noise:lem:push}
Let $x'=\push(x,\trh,t,d)$, $i=\ps_x(\trh)$ and $q_0=\nx(x,\trh)$.
\begin{enumerate}[label=(\alph*)]
\item $x'\setminus\trh=x\setminus\trh$ and $\set{x'}\subseteq\set x\cup(\set t\cap\set{x\setminus\trh})$. If $i\le2$, then $\set{x'}=\set t\cap\set{x\setminus\trh}$.
\item Let $x$ have term width $m$, let $i\le R$, let $t$ be an $(\Al(\trh,q_0,d),m)$-term, and let $d<q_0$ if $\trh=\trIn$. Then $x'$ has term width $m$.
\item $\pos(x')\subseteq\pos(x)\cup\pos_{\trh,q_0}(t)$.
\item Let grids $x_1,\dots,x_r$ have some term width and fit one label. If $\tau$ is a consistent term of nodes and of literals that are unused by each $x_v$, then $\tau\cup\bigcup_v\pos(x_v)$ is consistent.
\item Let $x$ have some term width and fit some label, and let $t$ be consistent. Let $x$ have content shape $(\trh,i)$, or let $x$ have a filter shape $(\trh,i')$ and let $t$ consist of nodes and elements of $\Al(\trh,1,0)$. Then $\pos(x')$ is consistent.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The first claim is clear. The set $I(q_0+1)$ consists of $q_0$ and the $q$ with $2\le q<i$. So $\set{x'}_\trh$ is the union of the $\set{x(\trh,q)}$, $2\le q<i$, $q\le R$, with $\set t$ if $q_0\le R$. For $i\ge3$ the first union is $\set x_\trh$, and for $i\le2$ it is empty. Use Lemma~\ref{pke-from-three-xors:noise:lem:grid}(b).

(b) We have $2\le q_0+1\le R+1$ and $I(i)\setminus\{1\}\subseteq I(q_0+1)$. This gives (Pass range), and (Support) because the term at $(\trh,1)$ is removed unless $q_0=1$. The only grade that can change is the one at $q_0$, if $\trh=\trIn$; it is relevant for the term $t$ only, and for $\trh\ne\trIn$ the pool $\Al(\trh,q_0,d)$ does not depend on $d$. This gives (Pool terms). For (Grade) let $\trh=\trIn$. At $q_0$ use $d<q_0\in I(q_0+1)$. At $q\ne q_0$ with $\gr_x(q)\ne0$ we have $q\in I(i)$ and $q\ge2$.

(c) A term of $x'$ is $t$, empty, or the term of $x$ at the same place.

(d) The union of the $\pos(x_v)$ is satisfied by a label; use Lemma~\ref{pke-from-three-xors:noise:lem:grid}(c).

(e) The elements of $\pos_{\trh,q_0}(t)$ have the color $(\trh,i)$ in the first case, and they are nodes or near $\trh$ in the second. By Lemma~\ref{pke-from-three-xors:noise:lem:grid}(e) these literals are unused by $x$; apply parts (d) and (c).
\end{proof}

\begin{lemma}[Closure]\label{pke-from-three-xors:noise:lem:closure}
In the items that concern merges let $x,y$ have term widths $m,m'$ and fit one label.
\begin{enumerate}[label=(\alph*)]
\item If $x,y$ have filter shape $(\trh,i)$, then $x\sqcup y$ is a filter of $\trh$ at $i$ of term width $m+m'$.
\item Let $x$ be a filter of $\trh$ at $i\le2$ of term width $\nzW(\trh,2)$, and let $t$ be an $(\Al(\trh,1,0),\nzW(\trh,2))$-term. Then $\push(x,\trh,t,0)$ is a content of $\trh$ of pass $2$.
\item Let $x$ have content shape $(\trh,i)$, $i\le R$, and term width $\nzW(\trh,i+1)$, let $t$ be an $(\Al(\trh,i,d),\nzW(\trh,i+1))$-term, and let $d<i$ if $\trh=\trIn$. Then $\push(x,\trh,t,d)$ is a content of $\trh$ of pass $i+1$.
\item Let $x,y$ have content shape $(\trh,i)$, the same grades, and $m+m'\le\nzW(\trh,i)$. Then $x\sqcup y$ is a content of $\trh$ of pass $i$.
\item If $j\le1$ and $t$ is an $(\Al(\trIn,1,0),\nzW(\trIn,2))$-term, then $\push(\nzzero,\trIn,t,0)$ is a tag of stage $j$. For $\trh=\trIn$ the grid in \textup{(c)} is a tag of stage $i$.
\item If $x,y$ are tags of stage $j$ with the same grades and $m+m'\le\nzW(\trIn,\hat\jmath+1)$, then $x\sqcup y$ is a tag of stage $j$.
\item If $x,y$ are full, agree in grades and $m+m'\le\wt$, then $x\sqcup y$ is an output grid of term width $m+m'$.
\end{enumerate}
\end{lemma}
\begin{proof}
The shapes are given by Lemma~\ref{pke-from-three-xors:noise:lem:shape}. In (e) and (f) the grid without the list of $\trIn$ is $\nzzero$, $x\setminus\trIn$ or $(x\setminus\trIn)\sqcup(y\setminus\trIn)$, by Lemmas~\ref{pke-from-three-xors:noise:lem:push}(a) and~\ref{pke-from-three-xors:noise:lem:merge}(a). The term widths are given by Lemmas~\ref{pke-from-three-xors:noise:lem:push}(b) and~\ref{pke-from-three-xors:noise:lem:merge}(b); the grids are aligned by Lemma~\ref{pke-from-three-xors:noise:lem:grid}(d), and filters have no list of $\trIn$.
\end{proof}

\subsection{Reference labels and intersections of grids}\label{pke-from-three-xors:noise:sec:meet}

Grids overlap for one of two reasons. After the last pass, any $16$ grids with arbitrary terms overlap (Lemma~\ref{pke-from-three-xors:noise:lem:full}). During the passes, aligned grids overlap if they fit one label (Lemma~\ref{pke-from-three-xors:noise:lem:fit}). If we are to benefit from the second reason, a short list of labels must be enough.

A family of labels is \emph{$M$-universal} if every consistent term of at most $M$ literals is satisfied by one of them. These families are a type of universal set, for which part~(a) of the next lemma states the standard probabilistic bound; cf.~\cite{NN93}.

\begin{lemma}\label{pke-from-three-xors:noise:lem:ids}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $u\ge1$, let there be at most $m$ regions, fewer than $m$ parts and fewer than $2^{\gamma u}$ literals, and let $N\ge(2m)^M(\gamma M+1)\,u$. Then $N$ independent uniform labels are $M$-universal with probability at least $\frac12$.
\item Let the reference labels be $4\nzF(R+1)\wt$-universal. If at most four grids of term width $\wt$ fit one label, then they fit one reference label. In particular a grid $x$ of term width $\wt$ with consistent $\pos(x)$ fits a reference label.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let a term of at most $M$ literals be satisfied by $\lambda'$. A label satisfies the term if it agrees with $\lambda'$ at the arguments that occur in it: a region and a sign for a literal of a region code, a sign for a bipartition, and one of at most $m$ values for a partition. For a uniform label this has probability at least $(2m)^{-M}$. The empty term is always satisfied. Every nonempty term of at most $M$ literals can be encoded in a list of length $M$ by repeating a literal if necessary. There are thus at most $2^{\gamma uM}$ such terms, and a fixed consistent one is satisfied by none of the labels with probability at most $\exp(-N(2m)^{-M})\le2^{-(\gamma uM+1)}$.

(b) Use Lemma~\ref{pke-from-three-xors:noise:lem:grid}(c).
\end{proof}

\begin{lemma}[Full grids]\label{pke-from-three-xors:noise:lem:full}
Let $2r\le R$, and let $x_1,\dots,x_r$ be full grids of term width $m$. There is a $(\nzCol_\nzc,r\nzF m)$-term $t$ with $\set t\subseteq\set{x_v}$ for all $v$.
\end{lemma}
\begin{proof}
\emph{Choice of indices.} For $w=1,\dots,r$ let $q_w$ be the largest element of $\{2,\dots,R\}$ that differs from $q_v$ and $d_v=\gr_{x_v}(q_v)$ for all $v<w$; it exists since $2(w-1)<R-1$. The sets from which the maxima are taken decrease and no longer contain $q_w$ after step $w$, so $q_1>q_2>\cdots$. By (Grade), $d_v<q_v$. Hence for $v\ne w$ we have $q_w\ne q_v$ and $q_w\ne d_v$: by the choice of $q_w$ if $v<w$, and by $d_v<q_v<q_w$ if $v>w$.

\emph{The term.} Let $t$ be the union of the terms $x_w(\trf,q_w)$ over all $w$ and $\trf$. As $q_w\in I(R+1)$, Lemma~\ref{pke-from-three-xors:noise:lem:grid}(b) gives $\set t\subseteq\set{x_w}$.

\emph{Consistency.} Let $l\in x_w(\trf,q_w)$ conflict with $l'\in x_v(\trg,q_v)$. Then $(w,\trf)\ne(v,\trg)$ by (Pool terms), the colors are equal, (Upper color) does not apply, and not both literals are marks. So (Own color) holds for one of them, say for $l$, and $l'$ has the color $(\trf,q_w)$. Under (Own color) and under (Mark) the track of the color of $l'$ is $\trg$, so $\trf=\trg$, $v\ne w$ and $q_w\in\{q_v,d_v\}$, which is excluded.
\end{proof}

\begin{lemma}[Grids that fit one label]\label{pke-from-three-xors:noise:lem:fit}
Let $r$ grids of term width $m$ fit one label $\lambda$ and be pairwise aligned, let $\Own\subseteq\nzCol_\nzc$ consist of literals that are unused by each of them, and let $\tau$ be an $(\Own,k)$-term. There is a $(\nzCol_\nzc,r\nzF m+k)$-term $t\supseteq\tau$ with $\set t\subseteq\set x$ for each of the grids $x$.
\end{lemma}
\begin{proof}
Let $t$ be the union of $\tau$ and the last terms $x(\trf,\ps_x\trf-1)$ of all lists that are not absent; by (Pass range), $\ps_x\trf-1\in I(\ps_x\trf)$, so $\set t\subseteq\set x$ by Lemma~\ref{pke-from-three-xors:noise:lem:grid}(b). The literals of $\tau$ conflict with no literal of a grid, by Lemma~\ref{pke-from-three-xors:noise:lem:grid}(c).

Let $l\in x(\trf,q)$ conflict with $l'\in y(\trg,q')$, both from last terms. A literal for which (Own color) or (Upper color) holds is satisfied by $\lambda$, and one for which (Mark) holds is a mark. So, up to symmetry, (Own color) or (Upper color) holds for $l$ and (Mark) for $l'$. Then $\trg=\trIn$, and the common color is $(\trIn,d)$ with $d<q'$ by (Grade). As $\trIn$ is above no track, (Own color) holds for $l$, so $\trf=\trIn$ and $q=d$. But $x$ and $y$ are aligned and both have a list of $\trIn$, so $q=q'$, a contradiction.
\end{proof}

\begin{definition}\label{pke-from-three-xors:noise:def:real}
An \emph{atom} is a literal or a grid, and for a set $\theta$ of atoms $\set\theta$ is the intersection of their sets, with $\set\emptyset=X$. The \emph{atoms of $\nzc$} are the nodes, the elements of $\nzCol_\nzc$ and the grids of term width $\wt$ on $\nzc$. A set $\theta$ is \emph{sheet-feasible} (for $\nzc$) if it consists of at most $n_1$ atoms of $\nzc$ and $\set t\subseteq\set\theta$ for some $(\nzCol_\nzc,n_0)$-term $t$.
\end{definition}

\begin{corollary}\label{pke-from-three-xors:noise:cor:real}
The following sets are sheet-feasible:
\begin{enumerate}[label=(\alph*)]
\item subsets of sheet-feasible sets;
\item sets of at most $16$ output grids;
\item $\tau\cup\Theta$, where $\Theta$ is a set of at most $16$ grids of term width $\wt$ that fit one label and are pairwise aligned, and $\tau$ is a consistent term of at most $n_s$ nodes and elements of $\nzCol_\nzc$ that are unused by each member of $\Theta$;
\item $\tau\cup\Theta$, where $\Theta$ is a set of at most $16$ tags of $\trh$ that fit one label, and $\tau$ is a consistent term of at most $n_s$ nodes and literals near $\trh$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) is clear, (b) is Lemma~\ref{pke-from-three-xors:noise:lem:full} with $32\le R$, (c) is Lemma~\ref{pke-from-three-xors:noise:lem:fit}, and (d) is a special case of (c) by Lemma~\ref{pke-from-three-xors:noise:lem:grid}(a),(d),(e).
\end{proof}

\subsection{Helper codes and feasible sets}\label{pke-from-three-xors:noise:sec:sys}

A window of the noise is described by several groups of atoms: colored literals and grids of its own sheet, output grids of the other sheet, literals for the halves of the helper frames, and literals that enter from the scheme through $\spP$ and the frame $g_*$. The groups have different sources, so controlling each group individually is enough. We call the set of atoms feasible when every group is under control. Feasible sets describe large windows (Lemma~\ref{pke-from-three-xors:noise:lem:thick}).

The helper frames for a noise product must have codes that differ from the codes of its own two frames. We provide for this with three families of helpers, called variants, one of which is always free.

\begin{definition}[Helpers]\label{pke-from-three-xors:noise:def:helper}
A \emph{sort} is a pair $\nzs=(\nzo,a)$ of a \emph{variant} $\nzo\in\{0,1,2\}$ and a side. A \emph{helper} is a pair $h=(\nzs,e)$ of a sort and a \emph{mode} $e\in\{\nzin,\nzed\}$, where $\nzin=0$ and $\nzed=1$ (for input and edge, see Section~\ref{pke-from-three-xors:sec:lanes}); it has the variant and the side of its sort, and $h^\circ=(\nzs,\nzin)$. There are $6$ sorts and $12$ helpers.

\emph{Helper codes} for a palette consist of
\begin{itemize}
\item a map that assigns to some sources without a color a \emph{flag} $(\nzc,*)$ or $(\nzc,\nzs)$, consisting of a sheet and possibly a sort; a literal has the flag of its source;
\item an injective map from sorts to parts, by which sorts are regarded as parts, and for each sheet $\nzc$ a partition $q_\nzc$ with the flag $(\nzc,*)$;
\item for each sheet $\nzc$ and helper $h=(\nzs,e)$ a region code $c^0_{\nzc,h}$ with the flag $(\nzc,*)$, and a code (Definition~\ref{pke-from-three-xors:quad:def:target}), the \emph{upper code} of $h$, whose partition $q_{\nzc,h}$ and region codes have the flag $(\nzc,\nzs)$. Its part $i_{\mathrm h}$ is the \emph{primary part} of $h$, and its region code $c_{\mathrm h}$ is denoted by $c^1_{\nzc,h}$.
\end{itemize}
For each $\nzc$ the maps $h\mapsto c^0_{\nzc,h}$, $h\mapsto c^1_{\nzc,h}$ and $h\mapsto q_{\nzc,h}$ are required to be injective.

The \emph{factor literals} of $\nzc$ of sort $\nzs$ are the literals with the flag $(\nzc,\nzs)$. The \emph{flagged literals} of $\nzc$ are the nodes and the literals with a flag $(\nzc,\cdot)$. A literal is \emph{neutral} if it has neither a color nor a flag; nodes are neutral.
\end{definition}

The definition counts nodes, which have no flag, among the flagged literals of both sheets. Literals that conflict have the same color and the same flag, if any.

\begin{definition}[Configuration]\label{pke-from-three-xors:noise:def:world}
A \emph{configuration} consists of a set system, an order of the regions, constants as in Definitions~\ref{pke-from-three-xors:noise:def:track} and~\ref{pke-from-three-xors:noise:def:const}, a palette, helper codes, a number $n_P$ and a number $\kappa\ge\kappa_0+2n_0$, where $\kappa_0=n_P+2n_b+24$.
\end{definition}

Fix a configuration. Section~\ref{pke-from-three-xors:identity:sec:sig} shows how to construct one.

\begin{definition}[Feasible sets]\label{pke-from-three-xors:noise:def:feas}\leavevmode
\begin{itemize}
\item A set $\theta$ of atoms is \emph{feasible} if $\theta\subseteq\tau\cup\theta_0\cup\theta_1$, where $\tau$ is a consistent term of at most $\kappa_0$ literals without color, $\theta_0$ is sheet-feasible for the sheet $0$ and $\theta_1$ for the sheet $1$.
\item A \emph{zone term} is a pair $O=(\iota,\theta)$ of $\iota\in\{0,1\}$ and a set of atoms; $\set O=X_\iota\cap\set\theta$, and $O$ is feasible if $\theta$ is.
\item A \emph{window pair} is a pair $W=(W^0,W^1)$ of sets of atoms, its \emph{lower} and its \emph{upper component}, with $\set W=\set{(0,W^0)}\cup\set{(1,W^1)}$, and $(\iota,\theta)\wedge W=(\iota,\theta\cup W^\iota)$ is the zone term \emph{cut by $W$}. A set $\theta$ is also identified with the window pair $(\theta,\theta)$, and an atom with the corresponding singleton set.
\item A subset of $X$ is \emph{thick} if it contains a $\kappa$-basic set.
\end{itemize}
\end{definition}

Subsets of feasible sets are feasible, sheet-feasible sets are feasible, $\set W\cap X_\iota=\set{W^\iota}\cap X_\iota$, $\set{O\wedge W}=\set O\cap\set W$, and $\Bl(T)\subseteq U_\kappa$ for thick $T$. Later occurrences of $W$ in this section denote window pairs, except in the numbers $\nzW(\trh,i)$, whose first argument is a track.

\begin{lemma}\label{pke-from-three-xors:noise:lem:thick}
The set of a feasible zone term is thick.
\end{lemma}
\begin{proof}
Let $\theta\subseteq\tau\cup\theta_0\cup\theta_1$, and let $t_0,t_1$ be the terms given by Definition~\ref{pke-from-three-xors:noise:def:real} for $\theta_0,\theta_1$. For both sheets $\nzc$, a literal that conflicts with an element of $t_\nzc$ lies in $\nzCol_\nzc$, hence neither in $\tau$ nor in $t_{\nzc'}$. So $\tau\cup t_0\cup t_1$ is consistent, it has at most $\kappa$ elements, and $X_\iota\cap\set{\tau\cup t_0\cup t_1}\subseteq\set{(\iota,\theta)}$.
\end{proof}

\begin{definition}[Base datum]\label{pke-from-three-xors:noise:def:base}
A \emph{base datum} consists of a sheet $\nzc$ and two sets $\nzK,\nzP$, whose members are sets of atoms, such that for $P\in\nzP\cup\{\emptyset\}$ and $\mathsf K_1,\mathsf K_2,\mathsf K_3\in\nzK\cup\{\emptyset\}$ the set $P\cup\mathsf K_1\cup\mathsf K_2\cup\mathsf K_3$ is contained in the union of at most $8$ output grids of $\nzc'$ and a consistent term of at most $n_P$ neutral literals.
\end{definition}

The sets $\set P$ and $\set{\mathsf K}$ will be, respectively, the windows of $\spP$ and the windows of the summands that may be added to the frame $g_*$.

Fix a base datum. Unless $\nzc'$ is specified, all colors, grids, codes, sheet-feasible sets, flagged literals and factor literals belong to the sheet $\nzc$. The notation $c^0_h,c^1_h,q_h$ omits the index $\nzc$. The symbol $\phi$ always denotes an output grid of $\nzc'$. For a helper $h$ of sort $\nzs$, let $r^\pm_h=r^\pm_\nzs=(\pm,q_\nzc,\nzs)$, and let $\home_h$ be the positive literal of the primary part of $h$ in $q_h$.

\begin{lemma}\label{pke-from-three-xors:noise:lem:split}
The union of a sheet-feasible set $\rho$, a consistent term $\Lambda$ of at most $2n_b+18$ flagged literals, a set $\Phi$ of at most $8$ output grids of $\nzc'$, a set $P\cup\mathsf K_1\cup\mathsf K_2\cup\mathsf K_3$ as in Definition~\ref{pke-from-three-xors:noise:def:base}, and a consistent term $\Lambda'$ of at most $6$ flagged literals of $\nzc'$ is feasible.
\end{lemma}
\begin{proof}
Let $P\cup\mathsf K_1\cup\mathsf K_2\cup\mathsf K_3\subseteq\Phi'\cup\tau$ as in the definition. The set $\Phi\cup\Phi'$ is sheet-feasible for $\nzc'$ by Corollary~\ref{pke-from-three-xors:noise:cor:real}(b). The term $\Lambda\cup\tau\cup\Lambda'$ has at most $\kappa_0$ elements, none with a color. It is consistent, since the literals other than nodes in the three terms have a flag of $\nzc$, no flag, and a flag of $\nzc'$.
\end{proof}

\subsection{Frames and their coarse windows}\label{pke-from-three-xors:noise:sec:frame}

The windows of a helper frame will be defined from carriers, which must withstand being cut by those very windows. To resolve the circularity, we first equip each frame $g$ with a short list $\nzX(g)$ of coarse windows, which do not mention carriers. Every window of $\spM(g)$ will contain one of them.

\begin{definition}[Frames]\label{pke-from-three-xors:noise:def:frame}
The \emph{frames} are a symbol $g_*$ and the pairs of a sheet and a helper; there are $25$. For the sheet $\nzc$ of the base datum the frame $(\nzc,h)$ is identified with $h$, and a frame \emph{is a helper} if it has this form. A \emph{frame pair} is a pair $\sigma=(g_0,g_1)$ of frames; there are $625$. A variant $\nzo$ \emph{avoids} $g$ unless $g$ is a helper of variant $\nzo$. The \emph{variant of a frame pair} is the least variant that avoids both frames.

A \emph{factor core} for $h$ is a subset $\nzk$ of a set that consists of $\home_h$ and at most two nodes of depth below $d_1$; put $\langle\nzk\rangle=X_0\cup\set\nzk$ and
\[W(h,\nzk,\alpha)=\bigl(\{r^-_h\},\ \nzk\cup\{\nzneg(c^1_h,\alpha)\}\bigr).\]
The set $\nzX(g)$ of the \emph{coarse windows} of $g$ consists of all $\phi$; of the members of $\nzK$ if $g=g_*$; and of all $W(g,\nzk,\alpha)$ with a factor core $\nzk$ for $g$ if $g$ is a helper. Let $\nzX^a$ be the union of the $\nzX(h)$ over the helpers $h$ of side $a$. All these sets contain the output grid $\nzzero$.

The \emph{safe literals} of $h$ are $\home_h$ and the $\nzneg(c^1_h,\alpha)$. For a set $\nzO$ of sorts, the \emph{$\nzO$-window literals} are the nodes, the safe literals of the helpers whose sort lies in $\nzO$, and the $r^-_\nzs$ with $\nzs\in\nzO$. A set of atoms is \emph{$\nzO$-simple} if it is contained in the union of at most six $\nzO$-window literals, at most one $\phi$ and at most one member of $\nzK$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:noise:lem:simple}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Safe literals of $h$ are factor literals of the sort of $h$. The $\nzO$-window literals are flagged literals, and no two of them conflict. In particular no two safe literals conflict.
\item Let $W\in\nzX(g)$, where the sort of $g$ lies in $\nzO$ if $g$ is a helper. Then $W^0$ and $W^1$ are $\nzO$-simple. Each component of $W(h,\nzk,\alpha)$ is a consistent term of at most $4$ flagged literals.
\item Let $\rho$ be sheet-feasible, $\theta_1,\theta_2,\theta_3$ be $\nzO$-simple, $\Lambda$ a consistent term of at most $2n_b$ flagged literals none of which conflicts with an $\nzO$-window literal, $\Phi$ a set of at most $5$ output grids of $\nzc'$, $P\in\nzP\cup\{\emptyset\}$, and $\Lambda'$ as in Lemma~\ref{pke-from-three-xors:noise:lem:split}. Then the union of these sets is feasible.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The literals $\nzneg(c,\alpha)$ have one region and one sign. If $\home_h$ and $\home_{h'}$ have the same source, then $h=h'$; and their sources are not region codes. The literals $r^-_\nzs$ are negative literals of one partition, and their flag $(\nzc,*)$ is not that of a safe literal.

(b) follows from the definitions and (a).

(c) By (a), $\Lambda$ and the at most $18$ window literals form a consistent term, and there are at most $5+3$ output grids. Apply Lemma~\ref{pke-from-three-xors:noise:lem:split}.
\end{proof}

The windows of $\spB(l)$ do not mention carriers either. They will be the sets of the following terms.

\begin{definition}[Base terms]\label{pke-from-three-xors:noise:def:baseterm}
The \emph{base literals} of sort $\nzs=(\nzo,a)$ are the nodes, the factor literals of sort $\nzs$ and the safe literals of the helpers of variants other than $\nzo$. A \emph{base term} of sort $\nzs$ is a zone term $(1,\beta)$, where $\beta$ is contained in the union of at most two $\phi$ and a consistent term of at most $n_b$ base literals of sort $\nzs$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:noise:lem:upper}
Let $\theta$ be the union of
\begin{itemize}[nosep]
\item a sheet-feasible set;
\item sets $\theta_1,\theta_2,\theta_3$, where $\theta_v$ is empty or of the form $W^1$ with a coarse window $W$ of a frame $g^{(v)}$;
\item sets $\beta_0,\beta_1$ such that $(1,\beta_a)$ is a base term of sort $(\nzo,a)$, for one variant $\nzo$;
\item a set $P\in\nzP\cup\{\emptyset\}$;
\item a consistent term of at most $6$ flagged literals of $\nzc'$.
\end{itemize}
If $\beta_0\cup\beta_1\ne\emptyset$, let $\nzo$ avoid the frames $g^{(v)}$ that occur. Then $\theta$ is feasible.
\end{lemma}
\begin{proof}
If $\beta_0\cup\beta_1=\emptyset$, apply Lemma~\ref{pke-from-three-xors:noise:lem:simple}(b),(c) with all sorts in $\nzO$ and $\Lambda=\emptyset$.

Otherwise let $\nzO$ be the set of the sorts of variants other than $\nzo$; the $\theta_v$ are $\nzO$-simple. A base literal $l$ of sort $(\nzo,a)$ conflicts with no $\nzO$-window literal: if $l$ is a factor literal of sort $(\nzo,a)$, then no $\nzO$-window literal has its flag, and otherwise $l$ is itself an $\nzO$-window literal. A base literal of sort $(\nzo,0)$ and one of sort $(\nzo,1)$ do not conflict: one of them is an $\nzO$-window literal, or their flags differ. So the two consistent terms given by Definition~\ref{pke-from-three-xors:noise:def:baseterm} for $\beta_0,\beta_1$ together form a term $\Lambda$ as in Lemma~\ref{pke-from-three-xors:noise:lem:simple}(c), with at most $4$ output grids in $\Phi$.
\end{proof}

\begin{lemma}\label{pke-from-three-xors:noise:lem:feasible}
The union of at most $16$ output grids of each sheet and a consistent term of at most $\kappa_0$ literals without color is feasible. In particular the following sets are feasible: $\{\psi\}$ for an output grid $\psi$ of either sheet; factor cores and the sets $\beta$ of base terms, formed with the codes of either sheet; the members of $\nzK$ and $\nzP$; and $P\cup\{\phi\}$ for $P\in\nzP$.
\end{lemma}
\begin{proof}
Use Corollary~\ref{pke-from-three-xors:noise:cor:real}(b); flagged and neutral literals have no color, and $n_b,n_P\le\kappa_0$.
\end{proof}

\subsection{States and moves}\label{pke-from-three-xors:noise:sec:state}

A state is a carrier that is still thick after being cut by a window of each of its two frames. A move specifies what is left after one of these cuts. The central fact is Lemma~\ref{pke-from-three-xors:noise:lem:child}: what is left, together with a new binding, is a state again.

In the lower zone, the halves of a helper are defined from a zone term $\omega$ whose set contains the old part. By construction, then, a window with the same halves as a binding also contains the old part and does not cut it.

In this section the symbol $\omega$ denotes zone terms. Choose an injective map $\enc_1$ from the feasible zone terms to chunk strings. For a helper $h$ and a feasible zone term $\omega$, let
\[X(h,\omega)=X_0\cap\set{r^+_h}\cap S^+_{c^0_h}(\enc_1\omega).\]

\begin{definition}[States]\label{pke-from-three-xors:noise:def:state}
A \emph{binding} is a triple $F=(h,\omega,\rho)$ of a helper, a feasible zone term and a set of atoms; put $\set F=X(h,\omega)\cap\set\rho$ and $F\wedge W=(h,\omega,\rho\cup W^0)$. With $\nzz=\enc_1\omega$ and $c=c^0_h$, its \emph{residue at $(j,\alpha)$}, for a region $j$ and $\alpha\ne\nzz_j$, and its \emph{residue at $\phi$} are the zone terms
\[\bigl(0,\{r^+_h,(+,c,j,\nzz_j),(-,c,j,\alpha)\}\cup\rho\bigr)\qquad\text{and}\qquad\bigl(0,\{r^+_h,(+,c,r_0,\nzz_{r_0}),\phi\}\cup\rho\bigr).\]

Let $*$ be a symbol with $\set*=\emptyset$ and $*\wedge W=*$. A \emph{prestate} $Y=(O,F_0,F_1)$ consists of a zone term and two bindings or symbols $*$, and $\set Y=\set O\cup\set{F_0}\cup\set{F_1}$. The side $a$ is \emph{free} if $F_a=*$, and otherwise \emph{bound}, with $F_a=(h_a,\omega_a,\rho_a)$. A prestate is \emph{plain} if both sides are free; it is identified with $O$.

For a frame pair $(g_0,g_1)$, which is implicit in the notation, let $\nzX_a(Y)$ be $\nzX(g_a)$ if $a$ is free and $\{\emptyset\}$ otherwise. The prestate $Y$ is a \emph{state} of the frame pair if the following hold.
\begin{description}
\item[(Nesting)] If $a$ is bound, then $g_a=h_a$, this helper has the side $a$, and $\set O\subseteq\set{\omega_a}$.
\item[(Cuts)] $O\wedge W_0\wedge W_1$ is feasible for all $W_0\in\nzX_0(Y)$, $W_1\in\nzX_1(Y)$.
\item[(Residues)] If $a$ is bound, then $\xi\wedge W\wedge W'$ is feasible for all residues $\xi$ of $F_a$, $W\in\nzX_b(Y)$ and $W'\in\nzX^b$.
\end{description}
\end{definition}

The set of a residue of $F$ lies in $\set F$; $\set{F\wedge W}=\set F\cap\set W$ since $\set F\subseteq X_0$; and the residues of $F\wedge W$ are the $\xi\wedge W$ for the residues $\xi$ of $F$. Condition (Residues) allows two cuts from the side $b$, one while $b$ is free and one after it has been bound to a helper. In an application of (Cuts) or (Residues) with fewer windows, take $\nzzero$ or $\emptyset$ for the missing windows and pass to a subset.

\begin{definition}[Moves]\label{pke-from-three-xors:noise:def:move}
An \emph{option} $\varsigma$ for a frame $g$ is an output grid $\phi$; or a member of $\nzK$, if $g=g_*$; or, if $g$ is a helper, a triple $(\omega,\nzk,\alpha)$ of a feasible zone term, a factor core for $g$ and a chunk. In the first two cases put $W_\varsigma=\varsigma$ and $T_\varsigma=\set\varsigma$. In the third case put $W_\varsigma=W(g,\nzk,\alpha)$ and
\[T_\varsigma=\set\omega\cup(X_0\setminus X(g,\omega))\cup\set{(1,W^1_\varsigma)}.\]
The frame $g$ is implicit in this notation.

Let $(g_0,g_1)$ be a frame pair, $Y$ a state of it or a plain prestate, $a$ a side and $\varsigma$ an option for $g_a$, and let $W=W_\varsigma$. The \emph{move} $(Y,a,\varsigma)$ has an \emph{old part} $O^+$, a \emph{kept part} $F^+_b$ and an \emph{extra set} $E^+$:
\begin{enumerate}[label=(\roman*)]
\item if $a$ is free: $O^+=O\wedge W$, $F^+_b=F_b\wedge W$, $E^+=\emptyset$;
\item if $a$ is bound and $\varsigma=(\omega_a,\nzk,\alpha)$: $O^+=O$, $F^+_b=F_b$, $E^+=\emptyset$;
\item otherwise: $F^+_b=*$; $E^+=\set{F_0\wedge W}$ if $a=1$ and $E^+=\emptyset$ if $a=0$; and $O^+$ is the residue of $F_a$ at $\phi$ if $\varsigma=\phi$, and at $(j,(\enc_1\omega)_j)$ with $j=r(\enc_1\omega,\enc_1\omega_a)$ if $\varsigma=(\omega,\nzk,\alpha)$, $\omega\ne\omega_a$.
\end{enumerate}
The \emph{set of the move} is $C(Y,a,\varsigma)=\set{O^+}\cup\set{F^+_b}\cup E^+$.
\end{definition}

We have $W_\varsigma\in\nzX(g)$. Also $\set{W_\varsigma}\subseteq T_\varsigma$, because $\set{r^-_g}$ is disjoint from $X(g,\omega)$. For a plain prestate, $C(O,a,\varsigma)=\set{O^+}=\set O\cap\set{W_\varsigma}$. Every window of $\spM(g)$ will contain a set $T_\varsigma$. Part (c) of the next lemma is the sole reason for introducing the extra set.

\begin{lemma}\label{pke-from-three-xors:noise:lem:move}
Let $Y$ be a state of $(g_0,g_1)$.
\begin{enumerate}[label=(\alph*)]
\item For every move, $C(Y,a,\varsigma)\subseteq\set Y\cap T_\varsigma$, and $O^+$ is feasible.
\item If $a$ is bound, $\xi$ is a residue of $F_a$ and $W\in\nzX(g_b)$, then $\xi\wedge W$ is feasible.
\item For options $\varsigma_0,\varsigma_1$ for $g_0,g_1$, the set $C(Y,0,\varsigma_0)\cap C(Y,1,\varsigma_1)$ contains the set of a feasible zone term.
\end{enumerate}
\end{lemma}
\begin{proof}
(b) $W$ lies in $\nzX_b(Y)$ if $b$ is free, and in $\nzX^b$ if $b$ is bound, by (Nesting). Use (Residues).

(a) The sets $\set{O^+}$, $\set{F^+_b}$ and $E^+$ lie in $\set Y$.
\begin{itemize}
\item In case (i) they lie in $\set W\subseteq T_\varsigma$.
\item In case (ii), $\set O\subseteq\set{\omega_a}$; and if $b$ is bound, then $\set{F_b}\subseteq X_0\cap\set{r^+_{g_b}}$ is disjoint from $\set{r^+_{g_a}}\supseteq X(g_a,\omega_a)$, because $g_a$ and $g_b$ have different sides, hence different sorts.
\item In case (iii), $E^+\subseteq\set W$, and $\set{O^+}$ lies in $\set\phi$ or in $X_0\cap S^-_c(\enc_1\omega)\subseteq X_0\setminus X(g_a,\omega)$, where $c=c^0_{g_a}$.
\end{itemize}
The old part is feasible by (Cuts) in the cases (i), (ii) and by (b) in case (iii).

(c) Let $W_a=W_{\varsigma_a}$. If neither move is in case (iii), cut $O$ by the $W_a$ for the free sides $a$ and use (Cuts). Otherwise let $a$ be the least side whose move is in case (iii), and let $\xi$ be its old part. The set of the move on the side $b$ contains $\set{F_a}\cap\set{W_b}$: within its kept part in the cases (i), (ii), and as its extra set in case (iii), where $b=1$. Take $\xi\wedge W_b$ and use (b).
\end{proof}

The tables $q_{l,\nzed}$ will carry the gates of the branching programs of Section~\ref{pke-from-three-xors:sec:lanes}, and for that purpose they too must have tags, inside the windows of those programs' wires.

\begin{definition}[Helper tags]\label{pke-from-three-xors:noise:def:htag}
Let $h$ be a helper and $g$ a frame. If $h$ has the mode $\nzin$, the only \emph{helper tag} for $(h,g)$ is $\emptyset$. If $h$ has the mode $\nzed$, the helper tags for $(h,g)$ are the window pairs of the following four \emph{forms}: $\phi$; $W(g,\nzk,\alpha)$ with a factor core $\nzk$ for $g$, if $g$ is a helper; and, with a factor core $\nzk$ for $h^\circ$ and either sign,
\[\nzt^\pm(\alpha,\nzk,\alpha')=\bigl(\{r^+_h,(\pm,c^0_{h^\circ},r_0,\alpha)\},\ \nzk\cup\{(\pm,c^1_{h^\circ},r_0,\alpha')\}\bigr).\]
The helper $h$ is implicit in this notation, and a helper tag determines its form and its arguments. The \emph{sign} $\nzsg(\nzt)$ is $+$ for $\nzt=\nzt^+(\alpha,\nzk,\alpha')$ and $-$ for all other helper tags.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:noise:lem:child}
Let $Y$ be a state of $(g_0,g_1)$ and $(Y,a,\varsigma)$ a move. Let $h$ be a helper of side $a$ whose variant avoids $g_0$ and $g_1$, $\nzt$ a helper tag for $(h,g_a)$, $\theta$ a sheet-feasible set, and $\omega$ a feasible zone term with $\set{O^+}\subseteq\set\omega$. Then $O^+$, $F^+_a=(h,\omega,\nzt^0\cup\theta)$ and $F^+_b$ form a state $Y^+$ of the frame pair with $h$ on the side $a$ and $g_b$ on the side $b$.
\end{lemma}
\begin{proof}
In the cases (i), (ii) we have $O^+=O\wedge W$ and $F^+_b=F_b\wedge W$ for some $W\in\nzX_a(Y)$, and $\nzX_b(Y^+)=\nzX_b(Y)$. In case (iii) the side $b$ is free in $Y^+$. In all cases $\nzX_a(Y^+)=\{\emptyset\}$. So (Nesting) holds for $a$ by assumption and for $b$ because $\set{O^+}\subseteq\set O$ in cases (i) and (ii), while $b$ is free in case (iii); (Cuts) follows from (Cuts) for $Y$ in the cases (i), (ii) and from Lemma~\ref{pke-from-three-xors:noise:lem:move}(b) in case (iii); and (Residues) for the side $b$ follows from the same condition for $Y$.

It remains to prove (Residues) for the side $a$. Let $\xi$ be a residue of $F^+_a$, $W\in\nzX(g_b)\cup\{\emptyset\}$ and $W'\in\nzX^b$. Let $\nzs$ be the sort of $h$ and $\nzO$ the set of the other sorts. The atoms of $\xi$ are those of $\theta$ and $\nzt^0$, at most one $\phi$, and a consistent term $\Lambda_1$ that consists of $r^+_\nzs$ and at most two literals of $c^0_h$.
\begin{itemize}
\item If $\nzt$ is empty or a member of $\nzX(g_a)$, put $\theta_1=\nzt^0$ and $\Lambda=\Lambda_1$.
\item Otherwise $h\ne h^\circ$ and $\nzt^0$ consists of $r^+_\nzs$ and a literal of $c^0_{h^\circ}\ne c^0_h$; then put $\theta_1=\emptyset$ and $\Lambda=\Lambda_1\cup\nzt^0$, which is consistent.
\end{itemize}
The sets $\theta_1$ and $W^0$ are $\nzO$-simple since the variant of $h$ avoids $g_a$ and $g_b$, and $W'^0$ is $\nzO$-simple since helpers of side $b$ have their sort in $\nzO$ (Lemma~\ref{pke-from-three-xors:noise:lem:simple}(b)). No element of $\Lambda$ conflicts with an $\nzO$-window literal: its flag $(\nzc,*)$ is not that of a safe literal, literals of region codes have a source different from that of the $r^-_{\nzs'}$, and $r^+_\nzs$ does not conflict with $r^-_{\nzs'}$ for $\nzs'\ne\nzs$. Apply Lemma~\ref{pke-from-three-xors:noise:lem:simple}(c).
\end{proof}

\begin{lemma}[Plain states]\label{pke-from-three-xors:noise:lem:plain}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $\rho$ be sheet-feasible, $\theta$ empty or equal to $W^1$ for a coarse window $W$ of some frame, $P\in\nzP\cup\{\emptyset\}$, and $\Lambda'$ a consistent term of at most $6$ flagged literals of $\nzc'$. Then $(1,\rho\cup\theta\cup P\cup\Lambda')$ is a state of every frame pair.
\item Let $(1,\beta)$ be a base term of a sort $(\nzo,a)$ and $\rho$ sheet-feasible. Then $(1,\beta\cup\rho)$ is a state of every frame pair whose frames are avoided by $\nzo$.
\end{enumerate}
\end{lemma}
\begin{proof}
A zone term $(1,\theta')$ is a state of $(g_0,g_1)$ if and only if $\theta'\cup W^1_0\cup W^1_1$ is feasible for all $W_0\in\nzX(g_0)$, $W_1\in\nzX(g_1)$. Apply Lemma~\ref{pke-from-three-xors:noise:lem:upper}; $(1,\emptyset)$ is a base term of every sort.
\end{proof}

\begin{corollary}\label{pke-from-three-xors:noise:cor:states}
The following zone terms are states of every frame pair.
\begin{enumerate}[label=(\alph*)]
\item $(1,\theta)$ and $(1,\theta)\wedge W$ for a sheet-feasible set $\theta$ and a coarse window $W$ of any frame; in particular for $\theta=\tau\cup\{x,\vartheta,\vartheta'\}$, where $\tau$ is a consistent term of at most $n_s$ nodes and literals near a track $\trh$, $x$ is a filter of $\trh$ at some $i\le1$ of term width $\wt$, $\vartheta,\vartheta'$ are tags of $\trh$, and the three grids fit one label.
\item $(1,\{x,\vartheta,\vartheta'\})$ for a content $x$ and tags $\vartheta,\vartheta'$ of a track that fit one label, and $(1,\{\psi\})$ for an output grid $\psi$ of $\nzc$.
\item $(1,P)$ for $P\in\nzP$.
\item $(1,W^1)$ for a window pair $W=W(h,\nzk,\alpha)$ that is formed with the codes of $\nzc'$.
\end{enumerate}
\end{corollary}
\begin{proof}
Apply Lemma~\ref{pke-from-three-xors:noise:lem:plain}(a). The sets in (a) and (b) are sheet-feasible by Lemma~\ref{pke-from-three-xors:noise:lem:grid}(a),(d) and Corollary~\ref{pke-from-three-xors:noise:cor:real}. In (d) take $\Lambda'=W^1$, by Lemma~\ref{pke-from-three-xors:noise:lem:simple}(b) for the sheet $\nzc'$.
\end{proof}

\subsection{Anchored sets}\label{pke-from-three-xors:noise:sec:anchor}

The remainders arising inside a noise factor are absorbed by $t_l$, so their windows must contain the set of a base term. Each of these windows is an intersection of several sets. Our way of checking it is to fix one label and find in each set a term that this label satisfies, apart from safe literals. Terms of this sort always have a consistent union.

For this subsection, fix a sort $\nzs$ of variant $\nzo$.

\begin{definition}\label{pke-from-three-xors:noise:def:anchor}
For a label $\lambda$, the \emph{$(\nzs,\lambda)$-literals} are the nodes, the factor literals of sort $\nzs$ that $\lambda$ satisfies, and the safe literals of the helpers of variants other than $\nzo$. A set $T\subseteq X$ is \emph{$(f,m)$-anchored} (for $\nzs$ under $\lambda$) if $\set{(1,\Phi\cup L)}\subseteq T$ for a set $\Phi$ of at most $f$ output grids $\phi$ and a set $L$ of at most $m$ $(\nzs,\lambda)$-literals.

A \emph{sign choice} is a pair $\nzm=(j,\tilde s)$ of a region and a map $\tilde s\colon\mathcal H\to\{+,-\}$; put $\nzm(\nzz)=\tilde s(\nzz_j)$, and let $\nzm_\pm$ be the pair of $r_0$ and the constant map $\pm$. The label $\lambda$ \emph{makes the choice $\nzm$} in the region code $c$ if it satisfies all literals $(\tilde s(\alpha),c,j,\alpha)$, $\alpha\in\mathcal H$. It \emph{matches} the helper $h$ if it satisfies $\home_h$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:noise:lem:anchor}
Fix a label $\lambda$.
\begin{enumerate}[label=(\alph*)]
\item The $(\nzs,\lambda)$-literals are base literals of sort $\nzs$, and no two of them conflict.
\item If $T$ is $(f,m)$-anchored, $f\le f'$, $m\le m'$ and $T\cap X_1\subseteq T'$, then $T'$ is $(f',m')$-anchored. If $T$ is $(f,m)$-anchored and $T'$ is $(f',m')$-anchored, then $T\cap T'$ is $(f+f',m+m')$-anchored.
\item A $(2,n_b)$-anchored set contains the set of a base term of sort $\nzs$.
\item $X$ is $(0,0)$-anchored, $\set\phi$ is $(1,0)$-anchored, and $\set L$ is $(0,m)$-anchored for a set $L$ of at most $m$ $(\nzs,\lambda)$-literals. If $c$ is a region code with the flag $(\nzc,\nzs)$ and $\lambda$ satisfies $(s,c,j,\nzz_j)$, then $S^s_c(\nzz)$ is $(0,1)$-anchored; this applies to $s=\nzm(\nzz)$ if $\lambda$ makes the choice $\nzm$ in $c$.
\item Let $\nzk$ be a factor core for $h$. If $h$ has the sort $\nzs$ and $\lambda$ matches $h$, or if $h$ has a variant other than $\nzo$, then $\set\nzk$ is $(0,3)$-anchored. In the second case $\set{W(h,\nzk,\alpha)}$ is $(0,4)$-anchored.
\item Let $h$ have the sort $\nzs$, let $\nzo$ avoid $g$, and let $\nzt$ be a helper tag for $(h,g)$. If $\nzt=\nzt^\pm(\alpha,\nzk,\alpha')$, let $\lambda$ match $h^\circ$ and satisfy $(\pm,c^1_{h^\circ},r_0,\alpha')$. Then $\set\nzt$ is $(1,4)$-anchored. The condition holds if $\lambda$ matches $h^\circ$ and, in case $h$ has the mode $\nzed$, makes the choice $\nzm_{\nzsg(\nzt)}$ in $c^1_{h^\circ}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Two literals that $\lambda$ satisfies do not conflict, two safe literals do not conflict (Lemma~\ref{pke-from-three-xors:noise:lem:simple}(a)), and a factor literal of sort $\nzs$ and a safe literal of another variant have different flags.

Parts (b) and (d) are clear, and (c) follows from (a).

(e) In both cases $\home_h$ is an $(\nzs,\lambda)$-literal, and in the second case so is $\nzneg(c^1_h,\alpha)$; only the upper component $W^1$ of a window pair $W$ is relevant, by (b).

(f) Use (d) for $\emptyset$ and $\phi$ and (e) for $W(g,\nzk,\alpha)$. The upper component of $\nzt^\pm(\alpha,\nzk,\alpha')$ consists of at most four $(\nzs,\lambda)$-literals.
\end{proof}

\begin{lemma}\label{pke-from-three-xors:noise:lem:change}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For $\nzz\ne\nzz'$ there is a sign choice $\nzm$ with $\nzm(\nzz)=-$ and $\nzm(\nzz')=+$.
\item Let $\lambda'$ be a label, $h$ a helper, $\nzm$ a sign choice and $s$ a sign. There is a label $\lambda$ that matches $h$ and $h^\circ$, makes the choice $\nzm$ in $c^1_h$, makes the choice $\nzm_s$ in $c^1_{h^\circ}$ if $h$ has the mode $\nzed$, and satisfies each literal that $\lambda'$ satisfies and that is not in the pool of the upper code of $h$ or of $h^\circ$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $j=r(\nzz,\nzz')$, and let $\tilde s(\alpha)=+$ if and only if $\alpha=\nzz'_j$.

(b) Change $\lambda'$ at the sources $q_h$, $q_{h^\circ}$, $c^1_h$, $c^1_{h^\circ}$ only. If $h\ne h^\circ$, these four sources are different.
\end{proof}

\begin{definition}\label{pke-from-three-xors:noise:def:signed}
For signs $s_\nzin,s_\nzed$, a label is \emph{$(\nzs;s_\nzin,s_\nzed)$-signed} if for both modes $e$ it matches $(\nzs,e)$ and makes the choice $\nzm_{s_e}$ in $c^1_{(\nzs,e)}$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:noise:lem:signed}
Let $\Own$ be a pool of factor literals of sort $\nzs$, and let $T$ be $(\Own,m)$-large in $X_1$.
\begin{enumerate}[label=(\alph*)]
\item Let $\mathcal S$ be a set of labels such that for each label $\lambda'$ some $\lambda\in\mathcal S$ satisfies all elements of $\Own$ that $\lambda'$ satisfies. Then $T$ is $(0,m)$-anchored under some $\lambda\in\mathcal S$.
\item If $\Own$ is non-conflicting with the pools of the upper codes of both helpers of sort $\nzs$, then for all $s_\nzin,s_\nzed$ the set $T$ is $(0,m)$-anchored under some $(\nzs;s_\nzin,s_\nzed)$-signed label.
\item If $\Own$ is non-conflicting with the pool of the upper code of $(\nzs,\nzin)$, then for each sign $s$ the set $T$ is $(0,m)$-anchored under some label that matches $(\nzs,\nzin)$ and makes the choice $\nzm_s$ in $c^1_{(\nzs,\nzin)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let $X_1\cap\set L\subseteq T$ with an $(\Own,m)$-term $L$, and let $\lambda'$ satisfy $L$. Then $L$ consists of $(\nzs,\lambda)$-literals for the label $\lambda\in\mathcal S$ that corresponds to $\lambda'$.

(b), (c) If $\Own$ is non-conflicting with the pool of a code, then no $l\in\Own$ lies in this pool, since the literal with the opposite sign would also lie in it, and this literal conflicts with $l$. Apply (a) and Lemma~\ref{pke-from-three-xors:noise:lem:change}(b) with $h=(\nzs,\nzed)$, $\nzm=\nzm_{s_\nzed}$, $s=s_\nzin$ for (b), and with $h=(\nzs,\nzin)$, $\nzm=\nzm_s$ for (c).
\end{proof}

\subsection{Noise products, names and main cofactors}\label{pke-from-three-xors:noise:sec:plane}

It is time to list the products of the noise and the windows of their main cofactors. A new unknown term has a state as its carrier. If its two frames differ, it starts in pass $0$, which removes one of them, and otherwise it starts in pass $1$. From pass $2$ on, carriers are contents. A planted factor respects its cut only inside the set of a short term, so the halves of a name are cut by such terms, called cores.

Noise products and noise factors are the indices of the products and of their factors in the noise, as in a noise specification. Fix a number $L_0$ and finite sets $I_{\mathrm{cof}},I_\nzin,I_\nzed$.

\begin{definition}[Noise products]\label{pke-from-three-xors:noise:def:plane}
A \emph{noise product} is a tuple $\nzp=(\trf,\mathrm{lev},i,\sigma,k,k')$ of a track, a \emph{level} $\mathrm{lev}\le L_0$, a \emph{pass} $i\le R$, a frame pair $\sigma=(g_0,g_1)$, a \emph{kind} $k<n_K$ and a number $k'<n_I$. Put $c_\nzp=\pl(\nzc,\trf,i)$, $\cell_\nzp=\cell(\nzc,\trf,i,k)$ and $\lambda_\nzp=\lambda^{(k')}$, and let $\Own_\nzp$ be the pool of the literals of color $(\trf,\hat\imath)$. It contains $\cell_\nzp$ and the literals of $c_\nzp$, and its elements are near $\trf$.

A \emph{noise factor} $l=(\nzp,a)$ has the frame $g(l)=g_a$, the sort $\nzs(l)=(\nzo,a)$, where $\nzo$ is the variant of $\sigma$, and the helpers $h(l,e)=(\nzs(l),e)$.
\begin{itemize}
\item A \emph{core} of $(\nzp,a)$ is an $(\Own^a_\nzp,n_c)$-term, where $\Own^1_\nzp=\{\cell_\nzp\}$ and $\Own^0_\nzp$ consists of the elements of $\Own_\nzp$ whose source is not $c_\nzp$ and that do not conflict with $\cell_\nzp$.
\item A \emph{tag of $\nzp$} is a tag of $\trf$ that fits $\lambda_\nzp$. A \emph{carrier} of $\nzp$ is a state of $\sigma$ if $i\le1$, and a content of $\trf$ of pass $i$ that fits $\lambda_\nzp$ if $i\ge2$.
\item A \emph{name} of $\nzp$ is a triple $y=(\nzp,x,j)$ with a carrier $x$ of $\nzp$ and $j\in I_{\mathrm{cof}}$. Let $\enc_2$ be a map from names to chunk strings such that $\enc_2y$ depends on $(x,j)$ only and $\enc_2$ is injective on the names of each noise product.
\item A \emph{cofactor index} of the noise factor $(\nzp,a)$ is a tuple $d=(y,a,K,\vartheta)$ of a name of $\nzp$, the side, a core of $(\nzp,a)$ and a tag of $\nzp$.
\end{itemize}
For terms $K,K'$ and chunk strings $\nzz\ne\nzz'$, with the noise product implicit in the notation, let $\zeta_a(\nzz,K)=K\cup\{(a,c_\nzp,r_0,\nzz_{r_0})\}$ and $\zeta(\nzz,\nzz',K,K')=K\cup K'\cup\nzpc_{c_\nzp}(\nzz,\nzz')$.

For a cofactor index $d=(y,a,K,\vartheta)$ with the carrier $x$ and $\nzz=\enc_2y$ put
\begin{gather*}
H(d)=\set K\cap S^a_{c_\nzp}(\nzz),\qquad w(d)=\set x\cup H(d),\qquad\zeta(d)=\zeta_a(\nzz,K),\qquad\ins(d)=\zeta(d)\cup\{\vartheta\},\\
\nzL(d)=\set x\cup(H(d)\cap\set\vartheta)\ \text{ if }i\le1,\qquad\nzL(d)=w(d)\cap\set\vartheta\ \text{ if }i\ge2.
\end{gather*}
For cofactor indices $d^a=(y_a,a,K_a,\vartheta_a)$ of the two noise factors of $\nzp$ with $y_0\ne y_1$ let
\[\btw(d^0,d^1)=\btw(d^1,d^0)=\zeta(\enc_2y_0,\enc_2y_1,K_0,K_1)\cup\{\vartheta_0,\vartheta_1\}.\]
For a carrier $x$ of $\nzp$ and a set $\Theta$ of atoms let $Y(x,\Theta)$ be $x$ if $i\le1$, and the plain prestate $(1,\{x\}\cup\Theta)$ if $i\ge2$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:noise:lem:elem}
Let $K_a$ be a core of $(\nzp,a)$ for $a=0,1$, let $\nzz_0\ne\nzz_1$, and let $d,d^0,d^1$ be cofactor indices as in Definition~\ref{pke-from-three-xors:noise:def:plane}.
\begin{enumerate}[label=(\alph*)]
\item $\zeta_a(\nzz_a,K_a)$ is an $(\Own_\nzp,n_c+1)$-term and $\zeta(\nzz_0,\nzz_1,K_0,K_1)$ is an $(\Own_\nzp,2n_c+2)$-term.
\item The sets $\ins(d)$ and $\btw(d^0,d^1)$ are sheet-feasible.
\item The sets of the terms $\zeta_a(\nzz_a,K_a)$ and $\zeta(\nzz_0,\nzz_1,K_0,K_1)$ lie in $\set{K_a}\cap S^a_{c_\nzp}(\nzz_a)$. Further $\set{\zeta(d)}\subseteq H(d)$, $\set{\ins(d)}\subseteq H(d)\cap\set\vartheta\subseteq\nzL(d)\subseteq w(d)$ and $\set{\btw(d^0,d^1)}\subseteq H(d^a)\cap\set{\vartheta_a}$ for both $a$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) No element of a core has the source $c_\nzp$, and no element of $\Own^0_\nzp$ conflicts with $\cell_\nzp$. (b) Use (a), $n_s\ge2n_c+2$ and Corollary~\ref{pke-from-three-xors:noise:cor:real}(d). (c) Use Lemma~\ref{pke-from-three-xors:noise:lem:lit}(c).
\end{proof}

\begin{lemma}\label{pke-from-three-xors:noise:lem:leg}
Let $d=(y,a,K,\vartheta)$ be a cofactor index with the carrier $x$ and the noise product $\nzp$ of pass $i$.
\begin{enumerate}[label=(\alph*)]
\item For tags $\vartheta_0,\vartheta_1$ of $\nzp$, the prestate $Y(x,\{\vartheta_0,\vartheta_1\})$ is a state of the frame pair of $\nzp$. If $\vartheta\in\Theta$, then $\set{Y(x,\Theta)}\subseteq\nzL(d)$.
\item If $\Theta\subseteq\Theta'$, then $C(Y(x,\Theta'),a',\varsigma)\subseteq C(Y(x,\Theta),a',\varsigma)$ for each side $a'$ and option $\varsigma$ for $g_{a'}$, and the sets of the old parts satisfy the same inclusion.
\item If $\set\vartheta\subseteq T$, and $\set x\subseteq T$ in case $i\le1$, then $\nzL(d)\subseteq T\cap w(d)$.
\item Let $\nzp$ have the track $\trIn$, and let $\vartheta_d=\push(x',\trIn,\zeta(d),0)$, where $x'=x$ if $i\ge2$ and $x'=\nzzero$ if $i\le1$. Then $\set{\vartheta_d}\subseteq w(d)$, and $\vartheta_d$ has term width $\nzW(\trIn,i)+n_c+1$. If $n_c+1\le\nzW(\trIn,\hat\imath+1)$, and $\nzW(\trIn,i)\le\nzW(\trIn,i+1)$ in case $i\ge2$, then $\vartheta_d$ is a tag of stage $i$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $i\ge2$ use Corollary~\ref{pke-from-three-xors:noise:cor:states}(b) and $\set{Y(x,\Theta)}\subseteq\set x\cap\set\Theta$.

(b) The prestates are equal for $i\le1$ and plain for $i\ge2$.

(c) The set $\nzL(d)$ lies in $\set x\cup\set\vartheta$ for $i\le1$ and in $\set\vartheta$ for $i\ge2$.

(d) We have $\nx(x',\trIn)=\hat\imath$ and $\Own_\nzp\subseteq\Al(\trIn,\hat\imath,0)$. Use Lemmas~\ref{pke-from-three-xors:noise:lem:elem}(a),(c), \ref{pke-from-three-xors:noise:lem:push}(a),(b) and~\ref{pke-from-three-xors:noise:lem:closure}(e).
\end{proof}

\subsection{The spaces of a noise design}\label{pke-from-three-xors:noise:sec:space}

The other spaces follow from the main cofactors. A window of $\spC(l)$ is what remains of a window of $\spL(l)$ after a move. Helper names are attached to each such window, and the two halves $H_0,H_1$ of a helper name extend it to a window of $\spH(h)$ and a window of $\spQ(l,e)$.

In the upper zone these halves depend on the helper name, which permits $t_l$ to absorb the cross terms of different helper names (Lemma~\ref{pke-from-three-xors:noise:lem:base}). In the lower zone they depend only on the old part of the move, in keeping with what states require.

\begin{construction}[Noise design]\label{pke-from-three-xors:noise:con:system}
\emph{Factor contents.} A \emph{factor content} of $l=(\nzp,a)$ is a pair $\nzcc=(d,\varsigma)$ of a cofactor index $d=(y,a,K,\vartheta)$ of $l$, with the carrier $x$, and an option $\varsigma$ for $g(l)$. Let $\old\nzcc$ be the old part of the move $(Y(x,\{\vartheta\}),a,\varsigma)$, which is feasible by Lemmas~\ref{pke-from-three-xors:noise:lem:leg}(a) and~\ref{pke-from-three-xors:noise:lem:move}(a), and let
\[D_\nzcc=C(Y(x,\{\vartheta\}),a,\varsigma)\cup\bigl(H(d)\cap\set\vartheta\cap\set{(1,W^1_\varsigma)}\bigr).\]

\emph{Helper names and indices.} A \emph{helper name} of the noise factor $l$ and the mode $e$ is a tuple $v=(\nzcc,\nzt,e,j)$ of a factor content of $l$, a helper tag for $(h,g(l))$, the mode and $j\in I_e$, where $h=h(v)=h(l,e)$ is the \emph{helper} of $v$. The \emph{helper tags of the noise factor $l$} are those for $(h(l,\nzed),g(l))$. Let $\enc_3$ be an injective map from the helper names to chunk strings. A \emph{helper index} is a pair $(v,\nzk)$ of a helper name and a factor core for $h(v)$. With $\nzz=\enc_3v$ put
\begin{gather*}
S(v)=X(h,\old\nzcc)\cup\bigl(X_1\cap S^+_{c^1_h}(\nzz)\bigr),\qquad H_0(v,\nzk)=\langle\nzk\rangle\setminus S(v),\qquad H_1(v,\nzk)=\langle\nzk\rangle\cap S(v),\\
w_0(v,\nzk)=D_\nzcc\cup H_0(v,\nzk),\qquad w_1(v,\nzk)=D_\nzcc\cup\bigl(H_1(v,\nzk)\cap\set\nzt\bigr).
\end{gather*}
The triple $\varsigma(v,\nzk)=(\old\nzcc,\nzk,\nzz_{r_0})$ is an option for $h$; put $W_{v,\nzk}=W_{\varsigma(v,\nzk)}\in\nzX(h)$. If $e=\nzin$, let $\nzt^\pm_{v,\nzk}=\nzt^\pm((\enc_1\old\nzcc)_{r_0},\nzk,\nzz_{r_0})$, formed for the helper $h(l,\nzed)$.

\emph{Spaces.} Each of the following spaces is the sum of the $\Bl(T)$ over its \emph{windows} $T$, which are listed with their \emph{window indices}.
\begin{center}
\begin{tabular}{lll}\toprule
space&window indices&windows\\\midrule
$\spS$&output grids $\psi$ of $\nzc$&$\set\psi$\\
$\spP$&$P\in\nzP$&$\set P$\\
$\spL(l)$&cofactor indices $d$ of $l$&$\nzL(d)$\\
$\spC(l)$&factor contents $\nzcc$ of $l$&$D_\nzcc$\\
$\spB(l)$&base terms $(1,\beta)$ of sort $\nzs(l)$&$\set{(1,\beta)}$\\
$\spQ(l,e)$&helper indices $(v,\nzk)$, $v$ of the noise factor $l$ and the mode $e$&$w_1(v,\nzk)$\\
$\spH(g)$&helper indices $(v,\nzk)$ with $h(v)=g$&$w_0(v,\nzk)$\\
$\spM(g)$&output grids $\phi$ of $\nzc'$, and the window indices of $\spH(g)$&$\set\phi$, $w_0(v,\nzk)$\\\bottomrule
\end{tabular}
\end{center}

\emph{The design.} A \emph{noise design} over the configuration consists of a base datum, $L_0$, the three index sets and the maps $\enc_1,\enc_2,\enc_3$. Its noise products, the maps $g(l)$, $h(l,e)$ and the first seven spaces form a noise specification on the $25$ frames, which is denoted by the same symbol as the design. If $\nzB$ is a noise design of the sheet $\nzc'$ over the same configuration, then $\spM(g)=\spS'+\spH(g)$, as in Definition~\ref{pke-from-three-xors:block:def:chart}.
\end{construction}

Fix a noise design.

\begin{lemma}\label{pke-from-three-xors:noise:lem:content}
For a factor content $\nzcc=(d,\varsigma)$ we have $\set{\old\nzcc}\subseteq D_\nzcc\subseteq\nzL(d)\cap T_\varsigma$.
\end{lemma}
\begin{proof}
The set of the move lies in $\nzL(d)\cap T_\varsigma$ by Lemmas~\ref{pke-from-three-xors:noise:lem:move}(a) and~\ref{pke-from-three-xors:noise:lem:leg}(a). For the other part of $D_\nzcc$ use Lemma~\ref{pke-from-three-xors:noise:lem:elem}(c) and $\set{(1,W^1_\varsigma)}\subseteq\set{W_\varsigma}\subseteq T_\varsigma$.
\end{proof}

\begin{lemma}\label{pke-from-three-xors:noise:lem:helper}
Let $(v,\nzk)$ be a helper index, $v=(\nzcc,\nzt,e,j)$, $h=h(v)$, and let $d$ be a cofactor index of a noise factor $l$. We omit the argument $(v,\nzk)$ of $H_a$ and $w_a$.
\begin{enumerate}[label=(\alph*)]
\item $\set{W_{v,\nzk}}\subseteq T_{\varsigma(v,\nzk)}\subseteq w_0$ and $X(h,\old\nzcc)\subseteq H_1$. Every window of $\spM(g)$ contains $\set W$ for some $W\in\nzX(g)$.
\item $H_1\cap X_0=X(h,\old\nzcc)$, $H_0\cap X_0=X_0\setminus X(h,\old\nzcc)$, and $H_a\cap X_1=X_1\cap\set\nzk\cap S^a_{c^1_h}(\enc_3v)$.
\item $\phi$ is a helper tag of $l$, $(d,\phi)$ is a factor content, and $D_{(d,\phi)}\subseteq\nzL(d)\cap\set\phi$.
\item If $g(l)=h$, then $W_{v,\nzk}$ is a helper tag of $l$, $(d,\varsigma(v,\nzk))$ is a factor content, and $D_{(d,\varsigma(v,\nzk))}\subseteq\nzL(d)\cap w_0$.
\item If $e=\nzin$, then $\nzt^\pm_{v,\nzk}$ are helper tags of the noise factor of $v$, $w_1=D_\nzcc\cup H_1$, $\set{\nzt^-_{v,\nzk}}\subseteq H_0\subseteq w_0$ and $\set{\nzt^+_{v,\nzk}}\subseteq H_1\subseteq w_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(b) This follows from $X_0\subseteq\langle\nzk\rangle$ and $X(h,\old\nzcc)\subseteq X_0$.

(a) Let $\nzz=\enc_3v$. The set $T_{\varsigma(v,\nzk)}$ is the union of $\set{\old\nzcc}\subseteq D_\nzcc$, $X_0\setminus X(h,\old\nzcc)$ and $\set{(1,\nzk\cup\{\nzneg(c^1_h,\nzz_{r_0})\})}$, and the last two sets lie in $H_0$ by (b).

(c), (d) Use Lemma~\ref{pke-from-three-xors:noise:lem:content} and (a).

(e) Here $\nzt=\emptyset$, and $h=h(l',\nzed)^\circ$ for the noise factor $l'$ of $v$. The set $X_0\cap\set{\nzt^\pm_{v,\nzk}}$ lies in $\set{r^+_h}\cap S^\pm_{c^0_h}(\enc_1\old\nzcc)$, and $X_1\cap\set{\nzt^\pm_{v,\nzk}}$ lies in $\set\nzk\cap S^\pm_{c^1_h}(\nzz)$. Use (b).
\end{proof}

\begin{definition}\label{pke-from-three-xors:noise:def:tuned}
Let $v=(\nzcc,\nzt,e,j)$ be a helper name, $h=h(v)$, and $\nzm$ a sign choice. A label is \emph{adapted to $(v,\nzm)$} if it matches $h$ and $h^\circ$, makes the choice $\nzm$ in $c^1_h$ and, if $e=\nzed$, makes the choice $\nzm_{\nzsg(\nzt)}$ in $c^1_{h^\circ}$.
\end{definition}

Adapted labels exist by Lemma~\ref{pke-from-three-xors:noise:lem:change}(b).

\begin{lemma}\label{pke-from-three-xors:noise:lem:cells}
Let $(v,\nzk)$ be a helper index, $v=(\nzcc,\nzt,e,j)$, $h=h(v)$, $\nzz=\enc_3v$, and let $\lambda$ be a label. In \textup{(a)} and \textup{(b)}, ``anchored'' means anchored for the sort of $h$ under $\lambda$.
\begin{enumerate}[label=(\alph*)]
\item If $\lambda$ matches $h$ and makes a choice $\nzm$ in $c^1_h$ such that $\nzm(\nzz)$ is the sign of $a$, then $H_a(v,\nzk)$ is $(0,4)$-anchored; for $a=0$ so is $w_0(v,\nzk)$.
\item If $\lambda$ is adapted to $(v,\nzm)$, then $\set\nzt$ is $(1,4)$-anchored, and if $\nzm(\nzz)=+$, then $w_1(v,\nzk)$ is $(1,8)$-anchored.
\item If $h=g(l)$ for a noise factor $l$, then $w_0(v,\nzk)$ is $(0,4)$-anchored for $\nzs(l)$ under $\lambda$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Use Lemmas~\ref{pke-from-three-xors:noise:lem:helper}(b) and~\ref{pke-from-three-xors:noise:lem:anchor}(e),(d),(b).

(b) The variant of $h$ avoids the frame of the noise factor of $v$; use Lemma~\ref{pke-from-three-xors:noise:lem:anchor}(f), then (a) and Lemma~\ref{pke-from-three-xors:noise:lem:anchor}(b).

(c) The variant of $\nzs(l)$ avoids $h$; use Lemmas~\ref{pke-from-three-xors:noise:lem:anchor}(e) and~\ref{pke-from-three-xors:noise:lem:helper}(a).
\end{proof}

\begin{lemma}\label{pke-from-three-xors:noise:lem:base}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $T$ is $(2,n_b)$-anchored for $\nzs(l)$ under some label, then $T$ contains a window of $\spB(l)$, so $\Bl(T)\subseteq\spB(l)$.
\item Let $(v,\nzk)$ be a helper index, where $v$ is a helper name of $l$. Then $\set\phi\cap w_1(v,\nzk)$ contains a window of $\spB(l)$, and so does $w_0(v',\nzk')\cap w_1(v,\nzk)$ for every helper index $(v',\nzk')$ with $v'\ne v$ and $h(v')=h(v)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) This is Lemma~\ref{pke-from-three-xors:noise:lem:anchor}(c).

(b) Under a label that is adapted to $(v,\nzm_+)$ the first set is $(2,8)$-anchored. Let $\nzm(\enc_3v')=-$ and $\nzm(\enc_3v)=+$ (Lemma~\ref{pke-from-three-xors:noise:lem:change}(a)). Under a label that is adapted to $(v,\nzm)$ the second set is $(1,12)$-anchored, by Lemma~\ref{pke-from-three-xors:noise:lem:cells}(a),(b).
\end{proof}

\subsection{The induced terms have carriers}\label{pke-from-three-xors:noise:sec:prod}

We introduced states for the sake of this closure property.

Let $l=(\nzp,a)$ be a noise factor and $(g_0,g_1)$ the frame pair of $\nzp$. For each of the four symbols $V=\spB(l)$, $\spQ(l,\nzin)$, $\spQ(l,\nzed)$, $\spL(l)$ let $\sigma(V)$ be the frame pair with $g_b$ on the side $b$ and, on the side $a$, the frame $g_b$, $h(l,\nzin)$, $h(l,\nzed)$, $g_a$, respectively. We use $m_gm_g=m_g$ to write the coefficient of $\hat p_b$ in the second and third summands of~\eqref{pke-from-three-xors:noise:eq:exp} as
\begin{equation}\label{pke-from-three-xors:noise:eq:slots}
m_{g_b}z^\circ_l=m_{\sigma(\spB(l))}\,t_l+m_{\sigma(\spQ(l,\nzin))}\,q_{l,\nzin}+m_{\sigma(\spQ(l,\nzed))}\,q_{l,\nzed}+m_{\sigma(\spL(l))}\,p^\circ_l .
\end{equation}
Every summand of $m_{g_b}z^\circ_l\,\hat p_b$ receives a carrier in the next proposition.

\begin{definition}\label{pke-from-three-xors:noise:def:St}
Let $d=(y,b,K,\vartheta)$ be a cofactor index of $(\nzp,b)$ with the carrier $x$, and let $o$ be a window index of one of the four spaces. Below, $d'=(y',a,K',\vartheta')$ is a cofactor index of $l$ and $\Theta=\{\vartheta,\vartheta'\}$. The prestate $\St(d,o)$ is
\begin{itemize}
\item $(1,\beta\cup\ins(d))$ if $o$ is a base term $(1,\beta)$;
\item $Y(x,\Theta)$ if $o=d'$ and $y'=y$, and $(1,\btw(d,d'))$ if $o=d'$ and $y'\ne y$;
\item for a helper index $o=(v,\nzk)$ with $v=(\nzcc,\nzt,e,j)$ and $\nzcc=(d',\varsigma)$: if $y'=y$, the prestate with the parts $O^+$, $F^+_b$ of the move $(Y(x,\Theta),a,\varsigma)$ and the binding $(h(v),\old\nzcc,\nzt^0\cup\ins(d))$ on the side $a$; and $(1,\btw(d,d'))\wedge W_\varsigma$ if $y'\ne y$.
\end{itemize}
\end{definition}

\begin{proposition}\label{pke-from-three-xors:noise:prop:product}
Let $d$ be a cofactor index of $(\nzp,b)$, $V$ one of the four symbols for $l=(\nzp,a)$, and $o$ a window index of $V$ with the window $T$. Then $\St(d,o)$ is a state of $\sigma(V)$, and $\set{\St(d,o)}\subseteq T\cap\nzL(d)$.
\end{proposition}
\begin{proof}
By Lemma~\ref{pke-from-three-xors:noise:lem:elem}, $\ins(d)$ is sheet-feasible with $\set{\ins(d)}\subseteq\nzL(d)$, and for $y'\ne y$ the set $\btw(d,d')$ is sheet-feasible with $\set{\btw(d,d')}\subseteq\nzL(d)\cap H(d')\cap\set{\vartheta'}$.

\emph{Base term.} Here $\sigma(V)=(g_b,g_b)$, and the variant of $\nzs(l)$ avoids $g_b$. Use Lemma~\ref{pke-from-three-xors:noise:lem:plain}(b).

\emph{Cofactor index.} Here $\sigma(V)=(g_0,g_1)$. If $y'=y$, apply Lemma~\ref{pke-from-three-xors:noise:lem:leg}(a) to $d$ and to $d'$, which have the same carrier. Otherwise use Corollary~\ref{pke-from-three-xors:noise:cor:states}(a) and $H(d')\cap\set{\vartheta'}\subseteq\nzL(d')$.

\emph{Helper index, $y'\ne y$.} The zone term is a state by Corollary~\ref{pke-from-three-xors:noise:cor:states}(a), and its set lies in $\nzL(d)$ and in $H(d')\cap\set{\vartheta'}\cap\set{(1,W^1_\varsigma)}\subseteq D_\nzcc\subseteq T$.

\emph{Helper index, $y'=y$.} By Lemma~\ref{pke-from-three-xors:noise:lem:leg}(a), $Y(x,\Theta)$ is a state of $(g_0,g_1)$ with its set in $\nzL(d)$. Let $C$ be the set of the move $(Y(x,\Theta),a,\varsigma)$. Then $C\subseteq\nzL(d)$ by Lemma~\ref{pke-from-three-xors:noise:lem:move}(a), and $C\subseteq D_\nzcc\subseteq T$ and $\set{O^+}\subseteq\set{\old\nzcc}$ by Lemma~\ref{pke-from-three-xors:noise:lem:leg}(b) for $\{\vartheta'\}\subseteq\Theta$. So Lemma~\ref{pke-from-three-xors:noise:lem:child} applies with $h=h(v)$, $\theta=\ins(d)$ and $\omega=\old\nzcc$. The sets $\set{O^+}$ and $\set{F^+_b}$ lie in $C$. The set of the new binding is $X(h,\old\nzcc)\cap\set{\nzt^0}\cap\set{\ins(d)}$; it lies in $X_0$, hence in $H_1(v,\nzk)\cap\set\nzt\cap\nzL(d)$ by Lemma~\ref{pke-from-three-xors:noise:lem:helper}(a).
\end{proof}

\subsection{The noise is thin}\label{pke-from-three-xors:noise:sec:thin}

Lemma~\ref{pke-from-three-xors:block:lem:range}(a) and the next proposition jointly show that the noise of two designs of different sheets lies in $U_\kappa$ whenever its argument lies in $\spS'$. A product of two tables with the same name calls for special care. Their halves are disjoint, so it is up to the carrier, cut by a frame on each side, to provide the overlap.

\begin{proposition}\label{pke-from-three-xors:noise:prop:thin}
Let $\nzp$ be a noise product, $l$ a noise factor, $e$ a mode and $g$ a frame.
\begin{enumerate}[label=(\alph*)]
\item $\spR(\nzp,0)\,\spR(\nzp,1)\subseteq U_\kappa$ and $\spM(g)\,\spS\subseteq U_\kappa$.
\item $\spM(g(l))\,\spL(l)\subseteq\spC(l)$ and $\spM(h(l,e))\,\spQ(l,e)\subseteq\spR(l)$.
\item If $g(l)=g_*$ and $\mathsf K\in\nzK$, then $\Bl(\set{\mathsf K})\,\spL(l)\subseteq\spC(l)$.
\item $1\in\spS$, $1\in\spB(l)$ and $h(l,e)\ne g_*$; and $\spH(g)=0$ unless $g$ is a helper.
\end{enumerate}
Hence two noise designs of different sheets over one configuration are pointed, each is thin in $U_\kappa$ relative to the other, and the pair is separated.
\end{proposition}
\begin{proof}
By Lemma~\ref{pke-from-three-xors:prelim:lem:tab}(a), a product of two spaces lies in a space $V$ if $\Bl(T\cap T')\subseteq V$ for all pairs of windows.

(a) By Lemma~\ref{pke-from-three-xors:noise:lem:thick} it suffices to find a feasible zone term with its set in $T\cap T'$. Let $(g_0,g_1)$ be the frame pair of $\nzp$. For the first claim there are three cases.
\begin{itemize}
\item \emph{Two base terms:} $(1,\beta_0\cup\beta_1)$ is feasible by Lemma~\ref{pke-from-three-xors:noise:lem:upper}.
\item \emph{A base term $(1,\beta)$ and a factor content $\nzcc=(d,\varsigma)$ of the other noise factor:} $(1,\beta\cup\ins(d))\wedge W_\varsigma$ is feasible by Lemmas~\ref{pke-from-three-xors:noise:lem:elem}(b) and~\ref{pke-from-three-xors:noise:lem:upper}, as the variant of the frame pair avoids both frames, and its set lies in $D_\nzcc$ by Lemma~\ref{pke-from-three-xors:noise:lem:elem}(c).
\item \emph{Two factor contents $\nzcc_a=(d^a,\varsigma_a)$ with the tags $\vartheta_a$:} if the names differ, take $(1,\btw(d^0,d^1))\wedge W_{\varsigma_0}\wedge W_{\varsigma_1}$ and use the same lemmas. If the names are equal, with the carrier $x$, apply Lemma~\ref{pke-from-three-xors:noise:lem:move}(c) to the state $Y(x,\{\vartheta_0,\vartheta_1\})$; the sets of the two moves lie in $D_{\nzcc_0}$ and $D_{\nzcc_1}$ by Lemma~\ref{pke-from-three-xors:noise:lem:leg}(b).
\end{itemize}
For the second claim, a window of $\spM(g)$ contains a set $\set W$ with $W\in\nzX(g)$ by Lemma~\ref{pke-from-three-xors:noise:lem:helper}(a), and $(1,\{\psi\})\wedge W$ is feasible by Lemma~\ref{pke-from-three-xors:noise:lem:upper}.

(b) The first claim is Lemma~\ref{pke-from-three-xors:noise:lem:helper}(c),(d). For the second let $w_1(v,\nzk)$ be a window of $\spQ(l,e)$. For its intersections with $\set\phi$ and with $w_0(v',\nzk')$, $v'\ne v$, $h(v')=h(v)$, use Lemma~\ref{pke-from-three-xors:noise:lem:base}(b). The sets $w_0(v,\nzk')$ and $w_1(v,\nzk)$ both contain $D_\nzcc$ for the factor content $\nzcc$ of $v$.

(c) For a cofactor index $d$ of $l$ the pair $(d,\mathsf K)$ is a factor content; use Lemma~\ref{pke-from-three-xors:noise:lem:content}.

(d) The empty grid $\nzzero$ is an output grid, and $(1,\emptyset)$ is a base term.
\end{proof}

\subsection{Counting}\label{pke-from-three-xors:noise:sec:count}

The number of noise products, which determines the bias, is a constant times the number of levels times the number of reference labels. The number of windows bounds the dimensions. It is $2^{O(u)}$, because every object above is a tuple of bounded length.

Fix $u$. A finite set has \emph{exponent} $e$ (to the base $2^u$) if it has at most $2^{eu}$ elements. Put
\[p_1=625\,\nzF(R+1)\,n_K(L_0+1)\,n_I,\qquad Q_0(m)=\nzF(R+1)(4m+2),\qquad Q=(Q_0(\wt)+3)(\kappa_0+2n_1).\]
Then $Q\ge60$, $Q\ge Q_0(\wt)\ge4$ and $Q\ge4n_0\ge4n_s$.

\begin{definition}\label{pke-from-three-xors:noise:def:small}
The configuration is \emph{small} for $(L_0,u)$ if the signature is $(2^u,u)$-small and the number of nodes, $625(R+1)$ and $2p_1$ are at most $2^u$.
\end{definition}

Every fixed configuration is small for $(L_0,u)$ if $u$ is large, so the sets we count below are finite in every noise design. Theorem~\ref{pke-from-three-xors:identity:thm:shift} takes its configurations from Construction~\ref{pke-from-three-xors:identity:con:sig}. They depend on $u$, and the proof of that theorem shows them to be small when its hypotheses hold.

\begin{lemma}\label{pke-from-three-xors:noise:lem:gridcount}
In a small configuration there are fewer than $2^{4u}$ literals, the sets of at most $m$ literals have exponent $4m$, and the grids of term width $m$ on a sheet have exponent $Q_0(m)$.
\end{lemma}
\begin{proof}
The first claim is Lemma~\ref{pke-from-three-xors:pads:lem:system}(d), as $u\ge3$. A set with $N$ elements has at most $(N+1)^m$ subsets with at most $m$ elements. A grid of term width $m$ is given by the triples $(x(\trf,q),\ps_x\trf,\gr_xq)$, and passes and grades are at most $R+1<2^u$.
\end{proof}

While stating and proving our next lemma, we let $a,b$ denote numbers, not sides.

\begin{lemma}\label{pke-from-three-xors:noise:lem:count}
Let the configuration be small, let $I_{\mathrm{cof}}$ have exponent $a$, and let $I_\nzin,I_\nzed$ have exponent $b$.
\begin{enumerate}[label=(\alph*)]
\item There are at most $p_1$ noise products and at most $2^u$ noise factors.
\item The following sets have exponent $Q$: feasible sets; cores of all noise factors; grids of term width $\wt$ on a sheet; output grids of both sheets; factor cores; base terms of all sorts.
\item Feasible zone terms have exponent $Q+1$, helper tags $Q+4$, pairs of a frame and an option for it $3Q$, pairs of a frame pair and a state of it $5Q+8$, carriers of all noise products $6Q$, names $9Q+a$, cofactor indices $10Q+a$, factor contents $13Q+a$, helper names $15Q+a+b$, and helper indices $16Q+a+b$.
\item The pairs of a space in the table of Construction~\ref{pke-from-three-xors:noise:con:system} and one of its window indices have exponent $17Q+a+b$.
\item Every window is thick. If the set system is $\kappa$-wise $w$-intersecting, then each space in the table is $((17Q+a+b)u,w)$-spanned \textup{(}Section~\ref{pke-from-three-xors:block:sec:coins}\textup{)}.
\item If $2^{(15Q+a+b)u}\le|\mathcal H^{\mathcal A}|$, then every base datum has a noise design with the given $L_0$ and index sets. Such a design, the lists of all objects in \textup{(a)--(d)} and their sets can be computed from the configuration, the base datum, $L_0$ and the index sets in time polynomial in $2^{(Q+a+b)u}$ and the length of these data, for fixed constants $R$, $\wt$, $n_s$, $n_b$, $n_P$.
\end{enumerate}
\end{lemma}
\begin{proof}
Exponents add under products; a union of at most $2^u$ sets of exponent $e$ has exponent $e+1$; and the subsets with at most $m$ elements of a set of exponent $e$ have exponent $(e+1)m$. Sides, helpers, frames, frame pairs and chunks have exponent $1$.

(a) This is clear.

(b) By Lemma~\ref{pke-from-three-xors:noise:lem:gridcount} the literals together with the grids of term width $\wt$ on either sheet have exponent $Q_0(\wt)+1$, and a feasible set consists of at most $\kappa_0+2n_1$ of them. Cores have at most $n_s$ literals. Output grids, factor cores and base terms are given by feasible sets (Lemma~\ref{pke-from-three-xors:noise:lem:feasible}).

(c) A helper tag is $\emptyset$, an output grid, or is given by a tuple $(h,\nzk,\alpha)$ or $(\nzs,\pm,\alpha,\nzk,\alpha')$, where the pairs $(\nzs,\pm)$ have exponent $1$. An option is an output grid, a feasible set or a triple of exponent $2Q+2$. In a state, $O$ is feasible by (Cuts), and the set $\rho$ of a binding is feasible by Lemma~\ref{pke-from-three-xors:noise:lem:move}(b). Each side has exponent $2Q+3$, so the states have exponent $5Q+7$. Including the frame pair with its state gives exponent $5Q+8$. Carriers are states or grids of term width $\wt$. Then names have exponent $6Q+1+a$, cofactor indices $8Q+2+a$, and helper names $(13Q+a)+(Q+4)+1+b$.

(d) A window index is an output grid, a member of $\nzP$, a base term, a cofactor index, a factor content or a helper index, which gives the exponent $16Q+a+b+1$, and the at most $5\cdot2^u+52$ spaces have exponent $2$.

(e) The windows contain the sets of the zone terms $(1,\{\psi\})$, $(1,P)$, $(1,\ins(d))$, $\old\nzcc$, $(1,\beta)$ and $(1,\{\phi\})$, by Lemmas~\ref{pke-from-three-xors:noise:lem:elem}(c) and~\ref{pke-from-three-xors:noise:lem:content}. These are feasible by Lemmas~\ref{pke-from-three-xors:noise:lem:feasible} and~\ref{pke-from-three-xors:noise:lem:elem}(b) and, for $\old\nzcc$, by Construction~\ref{pke-from-three-xors:noise:con:system}. Apply Lemma~\ref{pke-from-three-xors:noise:lem:thick} and (d).

(f) The feasible zone terms do not depend on the three maps; names and helper names depend on $\enc_1$ only; and the proof of (c) does not use $\enc_2,\enc_3$. Choose $\enc_1$, then an injective map on the pairs $(x,j)$ that occur in a name of some noise product, which gives $\enc_2$, and then $\enc_3$; for instance, send the members of a list to the first chunk strings in the lexicographic order.

For the running time, enumerate the tuples that are counted above and check the defining conditions. Sheet-feasibility is decided by a search over the terms of at most $n_0$ literals, feasibility of $\theta$ by a search over the splittings of $\theta$ into three parts (Corollary~\ref{pke-from-three-xors:noise:cor:real}(a)), and the conditions on states by a search over coarse windows and residues.
\end{proof}

\begin{remark}\label{pke-from-three-xors:noise:rem:public}
Lemma~\ref{pke-from-three-xors:noise:lem:count} counts objects defined by conditions on terms and sets of coordinates. All these objects are tuples of bounded length over literals, chunks, bounded numbers, levels, kinds, numbers of reference labels and elements of the index sets. Given the configuration, the base datum, $L_0$ and the index sets, only the maps $\enc_1,\enc_2,\enc_3$ are left to be chosen freely, and all statements hold for every choice.
\end{remark}

\section{The reduction for the primed factors}\label{pke-from-three-xors:sec:lanes}

The noise vector of a pair $(\blA,\blB)$ has one component for each noise factor of $\blB$. The subject of this section is the part of the reduction that computes these components. We will be dealing with $\blB$ alone and can drop the primes. For each noise factor $l$, the reduction must output a table that agrees, at the common zeros of the aggregates, with
\begin{equation}\label{pke-from-three-xors:lanes:eq:goal}
t_l+\sum_ef_{h(l,e)}\,q_{l,e}+f_{g(l)}\,p_l+c_{v_0}\zeta_l .
\end{equation}
It knows $p_l$ and the shift $\zeta_l$ but not the hidden bits $c$. The tables $t_l$, $q_{l,e}$ and $f_g$ may depend on $c$. We will see in Theorem~\ref{pke-from-three-xors:lanes:thm:identity} that the output has this form, and in Theorem~\ref{pke-from-three-xors:lanes:thm:hide} that the tables and aggregates look uniform.

The table $f_g$, which is shared with the first component, is written as $f_g=\sigma_g+H_g$. Section~\ref{pke-from-three-xors:sec:shift} is responsible for the summand $\sigma_g\in\spS$ and adds to it anything left over after the last pass made there. Each such summand is a known table times the values of two wires of a circuit. We use the word \emph{sink} for its index. The present section is responsible for the summand $H_g\in\spH(g)$.

At first the unknown terms are $c_{v_0}\zeta_l$ and the products of $p_l$ with the sinks. Branching programs evaluate the wires. We cancel each term in one of the two products $f_hq_{l,e}$, by planting a table $\Delta_0$ in $H_h$ and a table $\Delta_1$ in $q_{l,e}$. A \emph{name} is a place in such a product, with its own cut and its own masks $K_0$ and $K_1$. Names are of two kinds.
\begin{itemize}
\item An \emph{edge name} belongs to an edge of a program and has the unknown factor $c'F$, where $c'$ is the bit the edge reads and $F$ is the value at its tail. Following~\eqref{eq:gate}, we copy the coefficient to a fresh product $PQ$ and plant $c'P$ and $FQ$.
\item An \emph{input name} belongs to a hidden bit $c_v$. We share the coefficient into two products. Their factors are the \emph{candidates}, and $c_v$ selects which pair we plant.
\end{itemize}
All remainders go into $t_l$, as do all products of tables with different names. The bulk of the argument is the check, in Section~\ref{pke-from-three-xors:lanes:sec:rests}, that their windows allow this.

We take over the sinks from Section~\ref{pke-from-three-xors:sec:shift}, which for its part does two things for us. The selected candidates must be the values of wires, and that section encrypts them to make this so. It is also the source of the \emph{link tables}, the tables we plant in $H_h$, because it will have to open them when they occur in $m_hf_h$. The interface is completely described by Definitions~\ref{pke-from-three-xors:lanes:def:data} and~\ref{pke-from-three-xors:lanes:def:real} and the hypotheses of the two theorems.

\paragraph{Conventions.} We fix a configuration and a noise design $\blB$ (Construction~\ref{pke-from-three-xors:noise:con:system}). Within this section, $\nzc$ is the sheet of $\blB$.
\begin{itemize}
\item A \emph{label}, written $\lambda$, is the label of a coordinate in the set system, and any \emph{term} that we do not call unknown is a set of literals (Section~\ref{pke-from-three-xors:pads:sec:sys}).
\item Noise factors, helpers, cofactor indices $d$, factor contents $\nzcc$, helper names $\lnv$, the sets $I_\nzin,I_\nzed$ and the spaces $\spL,\spC,\spB,\spQ,\spH$ are all taken from $\blB$; we call $\spB(l)$ the \emph{base space} of the noise factor $l$. Cofactor indices, factor contents and helper names have the sort $\nzs(l)$ of their noise factor $l$. We identify a helper $h$ with the frame $(\nzc,h)$ (Definition~\ref{pke-from-three-xors:noise:def:frame}) and denote the helper of $\lnv$ by $h(\lnv)$.
\item The symbol $\phi$ denotes an output grid of the other sheet $\nzc'$. The sum of the spaces $\Bl(\set\phi)$, denoted $\spS$, is the same as the space $\spS$ of $\blA$.
\item Sides $a$, $\bar a=1-a$, signs $\qdsg a$, the families $\rwP[O,\qdC,w]$ and the expressions \emph{lies on} (a family of windows) and \emph{large} have their meanings from Section~\ref{pke-from-three-xors:sec:quad}, and $Z=2^n$. Tags that begin with Copy, Open, Sh and Plan are understood in the sense of Definitions~\ref{pke-from-three-xors:quad:def:copy}, \ref{pke-from-three-xors:quad:def:open}, \ref{pke-from-three-xors:rows:def:share} and~\ref{pke-from-three-xors:quad:def:plan}; (G1)--(G5) refer to Construction~\ref{pke-from-three-xors:lanes:con:gadgets}.
\item Let $\lnY$ and $\lnY_1\subseteq\lnY$ be the index sets of the mask systems $\Tr_{d_2}(J)$ and $\Tr_{d_1}(J)$ for a finite set $J$. Their elements are pairs $\eta=(\nu,\iota)$ of a node of depth below $d_2$, respectively $d_1$, and an element of $J$, with $\Omega(\eta)=\set\nu$. The elements $\lny=((\nu,\iota),(\nu',\iota'))$ of $\lnY_1^2$ are called \emph{node pairs}, and for them $\Omega(\lny)=\set\nu\cap\set{\nu'}$.
\item If $h$ is the helper of a helper name $\lnv$, the set $\{\home_h,\nu,\nu'\}$ is a factor core for $h$, and $(\lnv,\lny)$ denotes the helper index of $\lnv$ with this factor core. Tables are indexed by node pairs, although the helper index may be the same for different node pairs.
\item Objects from different lists (programs, boxes, links, the rows (I)--(VII) of Definition~\ref{pke-from-three-xors:lanes:def:debts}) are regarded as different even if they are written as the same tuple.
\end{itemize}

\subsection{Wires and programs}\label{pke-from-three-xors:lanes:sec:prog}

Let us first go over what we are given. The circuit is layered in the sense of Definition~\ref{pke-from-three-xors:prelim:def:layered}. Its values and coefficients are tables, and each wire has one window.

\begin{definition}[Wire system]\label{pke-from-three-xors:lanes:def:wires}
A \emph{wire system} over a finite set $V$ of \emph{positions} consists of finite sets of \emph{wires} $\lnw$ and of \emph{edges} $\lned\in\lnEd$; for each wire a level $\lnlev\lnw\in\N$, a window $\lnW(\lnw)\subseteq X$ and, if the level is $0$, a position $\lnbit\lnw\in V$; and for each wire, edge and side a \emph{tail} $\lntail_a(\lnw,\lned)$, which is the symbol $1$ or a wire of level $\lnlev\lnw-1$ whose window contains $\lnW(\lnw)$. Put $\lnW(1)=X$. The set $\lndesc(\lnw)$ of \emph{descendants} consists of $\lnw$ and all wires that are reached from $\lnw$ along tails, and $\lndesc(1)=\emptyset$.

Let tables $\lncf(\lnw,\lned)$ and $\val(\lnw)$ be given, with $\val(1)=1$. The wires \emph{are evaluated at $c\in\F^V$} if all $\lncf(\lnw,\lned)$ and $\val(\lnw)$ are blind to $\lnW(\lnw)$, $\val(\lnw)=c_{\lnbit\lnw}$ at level $0$, and at the other levels
\[\val(\lnw)=\sum_{\lned\in\lnEd}\lncf(\lnw,\lned)\,\val(\lntail_0(\lnw,\lned))\,\val(\lntail_1(\lnw,\lned)).\]
\end{definition}

\begin{definition}[Factor data]\label{pke-from-three-xors:lanes:def:data}
\emph{Factor data} for $\blB$ consist of finite sets $V\ni v_0$, $J$ and $\lnSk$ (the \emph{sinks}), a wire system over $V$, numbers $L,N$, and the following.
\begin{description}
\item[(Input names)] $d_1>0$, $J\ne\emptyset$, and an injective map $\lninp\colon V\to I_{\nzin}$. An \emph{input name} is a pair $\lni=(\nzcc,v)$ of a factor content and a position; it \emph{stands for} the helper name $(\nzcc,\emptyset,\nzin,\lninp v)$, for instance in $w_a(\lni,\lny)$.
\item[(Descendants)] $|\lndesc(\lnw)|\le N$ for all wires of level at most $L$.
\item[(Sinks)] For each sink $\lnf$: two entries $\lnw'_\lnf,\lnw''_\lnf$, each $1$ or a wire of level at most $L$; a frame $g_\lnf$; and an output grid $\phi_\lnf$ of $\nzc'$ with $\set{\phi_\lnf}\subseteq\lnW(\lnw'_\lnf)\cap\lnW(\lnw''_\lnf)$.
\item[(Item wires)] For each input name $\lni$, node pair $\lny$ and side $a$: a wire $\lnitem(\lni,\lny,a)$ of level at most $L$ whose window contains $w_a(\lni,\lny)$.
\end{description}
\emph{Wire tables} are families $(C_\lnf)_\lnf$, $\lncf$, $\val$ of tables. They are \emph{blind to their windows} if $C_\lnf$ is blind to $\set{\phi_\lnf}$ and $\lncf(\lnw,\lned),\val(\lnw)$ are blind to $\lnW(\lnw)$. The \emph{value} of a sink is $R_\lnf=C_\lnf\val(\lnw'_\lnf)\val(\lnw''_\lnf)$.
\end{definition}

Fix factor data. The sinks index the products $R_\lnf$ and are not among the vertices of the branching programs below. The reduction will know the tables $C_\lnf$ and $\lncf(\lnw,\lned)$, but not the values $\val(\lnw)$. When we come to the application, the window in (Item wires) will equal $w_a(\lni,\lny)$.

We go from a shallow circuit to a branching program by the usual construction with a stack. The rule for evaluating a product of wires is to replace the first wire by the two tails of one of its edges and to sum over the edges. When the first wire is an input, we read its bit and remove it.

\begin{definition}[Programs]\label{pke-from-three-xors:lanes:def:program}
A \emph{program} $\lnq$ is a sink or a triple $(\lni,\lny,a)$. Its entries $\lnw',\lnw''$, window $\lnW(\lnq)$ and table $C_\lnq$ are $\lnw'_\lnf,\lnw''_\lnf,\set{\phi_\lnf},C_\lnf$ for a sink $\lnf$, and $\lnitem(\lni,\lny,a)$, $1$, $w_a(\lni,\lny)$, $1$ for a triple. The \emph{stacks} of $\lnq$ are the symbol $\star$ and the nonempty lists $(\lnw_1,\dots,\lnw_k)$ of elements of $\lndesc(\lnw')\cup\lndesc(\lnw'')$ with $\lnlev\lnw_i+(k-i)\le L+1$ for all $i$.

Let $\lnEd^+=\lnEd\sqcup\{\circ\}$. Each pair of a stack $\gamma$ and $\lned\in\lnEd^+$ has a \emph{tail}, which is a list of wires, a \emph{position} in $V\sqcup\{1\}$ and a \emph{coefficient}:
\begin{center}
\begin{tabular}{lllll}
\toprule
$\gamma$&$\lned$&$\lntail(\gamma,\lned)$&$\lnrd(\gamma,\lned)$&$\lncf(\gamma,\lned)$\\
\midrule
$\star$&$\circ$&$(\lnw',\lnw'')$&$1$&$C_\lnq$\\
$(\lnw,\gamma')$, $\lnlev\lnw=0$&$\circ$&$\gamma'$&$\lnbit\lnw$&$1$\\
$(\lnw,\gamma')$, $\lnlev\lnw>0$&$\lned\in\lnEd$&$(\lntail_0(\lnw,\lned),\lntail_1(\lnw,\lned),\gamma')$&$1$&$\lncf(\lnw,\lned)$\\
\multicolumn{2}{l}{all other pairs}&empty&$1$&$0$\\
\bottomrule
\end{tabular}
\end{center}
Here $(\lnw,\gamma')$ is a list with the first entry $\lnw$ and the remaining list $\gamma'$, and entries $1$ are deleted from tails. The value of a list is the product of the values of its entries, which is $1$ for the empty list, and $\val(\star)=C_\lnq\val(\lnw')\val(\lnw'')$. The \emph{rank} of a list is $\sum_i3^{\lnlev\lnw_i}$, and $\rk\star=3^{L+1}$. Coefficients and values are formed from given wire tables. We extend $c$ to $V\sqcup\{1\}$ by giving the symbol $1$ the value $1$.
\end{definition}

The branching program has the stacks and the empty list as its vertices and the pairs $(\gamma,\lned)$ as its edges. No edge reads more than one hidden bit.

\begin{lemma}\label{pke-from-three-xors:lanes:lem:program}
Let $\gamma$ be a stack of $\lnq$.
\begin{enumerate}[label=(\alph*)]
\item A nonempty tail $\lntail(\gamma,\lned)$ is a stack of $\lnq$ of rank below $\rk\gamma$.
\item A program has at most $(2N+1)^{L+2}$ stacks.
\item If the wire tables are blind to their windows, then $\lncf(\gamma,\lned)$ and $\val(\gamma)$ are blind to $\lnW(\lnq)$.
\item If the wires are evaluated at $c$, then $\val(\gamma)=\sum_{\lned\in\lnEd^+}c_{\lnrd(\gamma,\lned)}\,\lncf(\gamma,\lned)\,\val(\lntail(\gamma,\lned))$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The set $\lndesc(\lnw')\cup\lndesc(\lnw'')$ is closed under tails. In the first row of the table the levels are at most $L$, each entry of the tail is followed by at most one entry, and the rank is at most $2\cdot3^L$. In the second row the first entry is removed, which lowers the rank by $1$. In the third row a wire of level $j\ge1$ is replaced by at most two wires of level $j-1$, each followed by at most one entry more than $\lnw$ was, and $2\cdot3^{j-1}<3^j$.

(b) The condition for $i=1$ gives $k\le L+2$. By (Descendants) there are at most $(2N+1)^{L+2}$ lists of at most $L+2$ elements of $\lndesc(\lnw')\cup\lndesc(\lnw'')$, and $\star$ takes the place of the empty list.

(c) The window of a tail contains the window of its wire, so $\lnW(\lnq)$ lies in the windows of all elements of $\lndesc(\lnw')\cup\lndesc(\lnw'')$ by (Sinks) and (Item wires); and $C_\lnq$ is blind to $\lnW(\lnq)$.

(d) For $\star$ this is the definition. For $(\lnw,\gamma')$ multiply the equation of $\lnw$ by $\val(\gamma')$.
\end{proof}

\subsection{Names, boxes and links}\label{pke-from-three-xors:lanes:sec:names}

An unknown term can be cancelled only where its helper name meets two conditions on windows. The set $D_\nzcc$ of its factor content must lie in the windows of all factors of the term. At the same time, the planted table $FQ$ must lie in the space of $q_{l,e}$, although $F$ is blind only to the window of its program. We satisfy the latter condition with the helper tag $\nzt$, which keeps the windows on that side inside $D_\nzcc\cup\set\nzt$. With this in mind, we take each stack once for every pair $(\nzcc,\nzt)$ for which this set lies in the window of the program. A stack taken with such a pair is a \emph{site}.

The definition also sets up indices for the tables the reduction draws. A \emph{box} indexes one summand of a table to be opened, whether that table is $p_l$, $\zeta_l$ or a mask. A \emph{link} indexes one link table.

\begin{definition}[Sites, names, boxes, links]\label{pke-from-three-xors:lanes:def:names}
An \emph{edge numbering} is an injective map $\lnnum$ from the triples of a program, one of its stacks and an element of $\lnEd^+$ to $I_{\nzed}$; fix one.
\begin{enumerate}[label=(\roman*)]
\item A \emph{site} is a tuple $\lnx=(\lnq,\gamma,\nzcc,\nzt)$ of a program, one of its stacks, a factor content and a helper tag of the noise factor of $\nzcc$ such that $\lntw(\lnx)=D_\nzcc\cup\set\nzt$ lies in $\lnW(\lnq)$. Its rank and value are those of $\gamma$.
\item An \emph{edge name} is a pair $\lne=(\lnx,\lned)$ of a site and $\lned\in\lnEd^+$; it \emph{stands for} the helper name $(\nzcc,\nzt,\nzed,\lnnum(\lnq,\gamma,\lned))$. Its tail, position and coefficient $\lntail\lne$, $\lnrd\lne$, $\lncf(\lne)$ are those of $(\gamma,\lned)$, and $\rk\lne=\rk\gamma$. If the tail is not empty, $\lnnext\lne=(\lnq,\lntail\lne,\nzcc,\nzt)$ is a site of smaller rank (Lemma~\ref{pke-from-three-xors:lanes:lem:program}(a)).
\item In this section a \emph{name} $\lnn$ is an edge name or an input name. It has the factor content $\nzcc(\lnn)$, the noise factor, sort, mode, helper tag and helper $h(\lnn)$ of its helper name, and $D_\lnn=D_{\nzcc(\lnn)}$. Put $c_\lne=c_{\lnrd\lne}$, $\lncw(\lne)=\lntw(\lnx)$ for $\lne=(\lnx,\lned)$, and $c_\lni=c_v$, $\lncw(\lni)=X$ for $\lni=(\nzcc,v)$. A helper name is \emph{unassigned} if no name stands for it. Let $\spH^\lnid(g)$ be the sum of the $\Bl(w_0(\lnv,\nzk))$ over the helper indices with $\lnv$ unassigned and $h(\lnv)=g$, and $\spQ^\lnid(l,e)$ the sum of the $\Bl(w_1(\lnv,\nzk))$ over those with $\lnv$ unassigned of noise factor $l$ and mode $e$.
\item The \emph{boxes} $\qdb$ are the cofactor indices $d$, the factor contents $\nzcc$ and the triples $(\lnn,\lny,a)$, with the windows $D(\qdb)=\nzL(d)$, $D_\nzcc$, $w_a(\lnn,\lny)$. A box has the noise factor and the sort of $d$, $\nzcc$ or $\lnn$.
\item The \emph{links} $\lnr$ are the pairs $(\lne,\lny)$ and the triples $(\lni,\lny,\beta)$, $\beta\in\F$. A link has a name $\lnn$, the helper index $(\lnn,\lny)$, the windows $w_a(\lnr)=w_a(\lnn,\lny)$, the helper $h(\lnr)=h(\lnn)$, and the \emph{selector} $\lnsel_\lnr(c)$, which is $c_\lne$ for $(\lne,\lny)$ and $[c_\lni=\beta]$ for $(\lni,\lny,\beta)$.
\item Let $h$ be a helper, $\Own^\lnup(h)$ the pool of its upper code, and $E^\lnup_r,g^\lnup_r(\cdot)$ the sets of the target of this code (Definition~\ref{pke-from-three-xors:quad:def:target}). The \emph{target of $h$} has the names $\lnn$ with $h(\lnn)=h$ as primary names, the chunk strings as auxiliary names, and the sets $E_r=X_1\cap E^\lnup_r$, $g_r(\cdot)=X_1\cap g_r^\lnup(\cdot)$,
\[T^0(\lnn)=(X_0\cup\set{\home_h})\setminus S(\lnn),\qquad T^1(\lnn)=(X_0\cup\set{\home_h})\cap S(\lnn).\]
\end{enumerate}
\end{definition}

A selector is the constant $1$ or depends on one position; in each case it can be regarded as a $1$-junta (Definition~\ref{pke-from-three-xors:shift:def:sel}). We extend the convention for input names and write $\lnn$ for its helper name in expressions such as $S(\lnn)$, $w_a(\lnn,\lny)$, $\varsigma(\lnn,\lny)$.

\begin{lemma}\label{pke-from-three-xors:lanes:lem:names}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Different names stand for different helper names.
\item The target of $h$ is a target, and it is $\Own^\lnup(h)$-large in $X_1$.
\item $D_\lnn\subseteq w_a(\lnn,\lny)\subseteq D_\lnn\cup(\Omega(\lny)\cap T^a(\lnn))$, and $w_1(\lnn,\lny)\subseteq\lncw(\lnn)$.
\item Let $\lnn$ have the noise factor $l$. Then $\spB(l)$ contains the products of $\Bl(w_1(\lnn,\lny))$ with $\spS$, with $\spH^\lnid(h(\lnn))$, and with $\Bl(w_0(\lnn',\lny'))$ for all $\lnn'\ne\lnn$ with $h(\lnn')=h(\lnn)$.
\item $\spB(l)$ contains the products of $\spQ^\lnid(l,e)$ with $\spS$ and with $\Bl(w_0(\lnn,\lny))$ for all $\lnn$ with $h(\lnn)=h(l,e)$.
\item $\spH(g)$ is the sum of $\spH^\lnid(g)$ and the $\Bl(w_0(\lnn,\lny))$ with $h(\lnn)=g$, and $\spQ(l,e)$ is the sum of $\spQ^\lnid(l,e)$ and the $\Bl(w_1(\lnn,\lny))$ with $\lnn$ of noise factor $l$ and mode $e$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The mode separates edge names from input names, and $\lnnum$ and $\lninp$ are injective.

(b) The four parts of the upper code are different, so $\set{\home_h},E^\lnup_0,E^\lnup_1,E^\lnup_2$ are pairwise disjoint; hence so are $T^0(\lnn),T^1(\lnn),E_0,E_1,E_2$. Intersect the sets in Lemma~\ref{pke-from-three-xors:quad:lem:code}(b) with $X_1$.

(c) Let $\nzk=\{\home_h,\nu,\nu'\}$. Nodes of depth below $d_1$ have $X_0\subseteq\set\nu$ (Lemma~\ref{pke-from-three-xors:pads:lem:system}(b)), so $\langle\nzk\rangle=\Omega(\lny)\cap(X_0\cup\set{\home_h})$ and $H_a(\lnn,\lny)=\Omega(\lny)\cap T^a(\lnn)$. The claim follows from the definition of $w_a$.

(d), (e) Lemma~\ref{pke-from-three-xors:noise:lem:base}(b) applies to the intersection of $w_1$ with a set $\set\phi$ and with the window $w_0$ of another helper name that has the same helper. Use (a); an unassigned helper name differs from every helper name for which a name stands.

(f) A factor core $\nzk$ for $h$ is contained in a set $\{\home_h,\nu,\nu'\}$ with nodes of depth below $d_1$: add the root, whose depth is $0<d_1$. As $J\ne\emptyset$, these nodes are the nodes of a node pair $\lny$, and $w_a(\lnn,\lny)\subseteq w_a(\lnn,\nzk)$, so $\Bl(w_a(\lnn,\nzk))\subseteq\Bl(w_a(\lnn,\lny))$.
\end{proof}

\subsection{Unknown terms}\label{pke-from-three-xors:lanes:sec:debts}

The table below lists the seven kinds of unknown terms. Rows (I) and (VII), a sink times $p_l$ and the shift, are there from the start. Planting creates the other five. A planted table is multiplied by the mask on the other side, and the outcome is (III) for a table planted at an input name, or (IV) and (V) for a table planted at an edge name. As for (II) and (VI), they occur because a table planted in $H_h$ is multiplied by $p_l$ in every noise factor with the frame $h$.

The tables $p_l$, $\zeta_l$ and the masks will be sums of values $K_\qdb$ of boxes. An unknown term is the product of such a value, a known table and an unknown factor that depends only on the name. If the unknown table is the value of a stack, we expand it by Lemma~\ref{pke-from-three-xors:lanes:lem:program}(d) and obtain one unknown term for each element of $\lnEd^+$. Programs start at the following sites, where $d$ is a cofactor index of a noise factor $l$:
\begin{align*}
\lnx(\lnf,d)&=\bigl(\lnf,\ \star,\ (d,\phi_\lnf),\ \phi_\lnf\bigr),\\
\lnx(\lni,\lny;d)&=\bigl((\lni,\lny,0),\ \star,\ (d,\varsigma(\lni,\lny)),\ W_{\lni,\lny}\bigr)\qquad\text{if }h(\lni)=g(l),\\
\lnx(\lni,\lny;a)&=\bigl((\lni,\lny,a),\ \star,\ \nzcc(\lni),\ \nzt^{\qdsg a}_{\lni,\lny}\bigr).
\end{align*}
By parts (c), (d) with (a), and (e) of Lemma~\ref{pke-from-three-xors:noise:lem:helper}, these tuples are indeed sites.

\begin{definition}[Unknown terms]\label{pke-from-three-xors:lanes:def:debts}
The \emph{unknown terms} $\qdd$ are the tuples in the following table, where $\lned\in\lnEd^+$ and $l(d)$ is the noise factor of the cofactor index $d$. Each has a name $\lnn(\qdd)$, a box $\qdb(\qdd)$, a window $\lndw(\qdd)$ and a known table $A_\qdd$; the tables $P_\lnr,\tilde Q_\lnr$ are defined in Section~\ref{pke-from-three-xors:lanes:sec:gadgets}. In the last two columns $\lnn=\lnn(\qdd)$.
\begin{center}
\begin{tabular}{lllllll}
\toprule
&$\qdd$&condition&$\lnn(\qdd)$&$\qdb(\qdd)$&$\lndw(\qdd)$&$A_\qdd$\\
\midrule
(I)&$(\lnf,d,\lned)$&$g_\lnf=g(l(d))$&$(\lnx(\lnf,d),\lned)$&$d$&$\lncw(\lnn)$&$\lncf(\lnn)$\\
(II)&$(\lni,\lny,d,\lned)$&$h(\lni)=g(l(d))$&$(\lnx(\lni,\lny;d),\lned)$&$d$&$\lncw(\lnn)$&$\lncf(\lnn)$\\
(III)&$(\lni,\lny,\lny',a,\lned)$&&$(\lnx(\lni,\lny;a),\lned)$&$(\lni,\lny',\bar a)$&$\lncw(\lnn)$&$\lncf(\lnn)$\\
(IV)&$(\lne,\lny,\lny',\lned)$&$\lntail\lne$ not empty&$(\lnnext\lne,\lned)$&$(\lne,\lny',0)$&$w_1(\lne,\lny)$&$\tilde Q_{(\lne,\lny)}\lncf(\lnn)$\\
\midrule
(V)&$(\lne,\lny,\lny')$&$\lnrd\lne\in V$&$(\nzcc(\lne),\lnrd\lne)$&$(\lne,\lny',1)$&$w_0(\lne,\lny)$&$P_{(\lne,\lny)}$\\
(VI)&$(\lne,\lny,d)$&$\lnrd\lne\in V$,&$((d,\varsigma(\lne,\lny)),\lnrd\lne)$&$d$&$w_0(\lne,\lny)$&$P_{(\lne,\lny)}$\\
&&$h(\lne)=g(l(d))$\\
(VII)&$\nzcc$&&$(\nzcc,v_0)$&$\nzcc$&$X$&$1$\\
\bottomrule
\end{tabular}
\end{center}
The unknown terms (I)--(IV) are \emph{at stacks}, and their names are edge names; (V)--(VII) are \emph{at inputs}, and their names are input names. The \emph{sort} of $\qdd$ is that of $\lnn(\qdd)$. The \emph{class} of $\qdd$ is the pair of its sort and the sign of the helper tag of $\lnn(\qdd)$ (Definition~\ref{pke-from-three-xors:noise:def:htag}), which is $-$ for unknown terms at inputs.
\end{definition}

The pair $(d,\varsigma(\lne,\lny))$ in (VI) is a factor content by Lemma~\ref{pke-from-three-xors:noise:lem:helper}(d).

\begin{lemma}\label{pke-from-three-xors:lanes:lem:debts}
The box $\qdb(\qdd)$ and the name $\lnn(\qdd)$ have the same noise factor, and $D_{\lnn(\qdd)}\subseteq\lndw(\qdd)\cap D(\qdb(\qdd))$.
\end{lemma}
\begin{proof}
In (I), (II), (VI) the factor content of the name has the form $(d,\varsigma)$; its noise factor is $l(d)$, and $D_{(d,\varsigma)}\subseteq\nzL(d)$ by Lemma~\ref{pke-from-three-xors:noise:lem:content}. In (III), (IV), (V), (VII) it is $\nzcc(\lni)$, $\nzcc(\lne)$, $\nzcc(\lne)$, $\nzcc$; use Lemma~\ref{pke-from-three-xors:lanes:lem:names}(c). Further $D_\lnn\subseteq\lncw(\lnn)$ by definition, and in (VI) $D_{(d,\varsigma(\lne,\lny))}\subseteq w_0(\lne,\lny)$ by Lemma~\ref{pke-from-three-xors:noise:lem:helper}(d).
\end{proof}

\subsection{Five gadgets}\label{pke-from-three-xors:lanes:sec:gadgets}

All the unknown terms of a name will now be gathered into one product that fits the windows $w_0$ and $w_1$ of that name, or into two in the case of an input name. We do this with five \emph{gadgets}, all from Part~\ref{part:generator}. We open every box at each of its unknown terms (G1), then copy the terms of a name to one product of \emph{middle factors} (G2). At an edge name we copy that product once more, to the windows of the name (G3). At an input name we share it (G4) and then copy each side to the windows of the name (G5).

There is a reason for not copying directly to the windows of the name. The remainders of the first copy are still cut by the windows $\lndw(\qdd)$ of the unknown terms. Those may conflict with the code of the name, so we give the first copy its own code. That copy also keeps helper tags of different signs apart, as they are another possible source of conflict. The last two copies use the tree truncated at depth $d_1$. We truncate it there because the windows of a name contain parts of the lower zone $X_0$, a zone contained in the sets of all nodes of smaller depth.

\begin{definition}[Tools and naming]\label{pke-from-three-xors:lanes:def:tools}\label{pke-from-three-xors:lanes:def:naming}
\emph{Factor tools} with $b$ stages, for a finite set $J$, consist of a number $m$ and the following data for each sort $\nzs$: three codes $\lnrn_0(\nzs),\lnrn_1(\nzs),\lnsc(\nzs)$, and descent data $\lnfl(\nzs)$ (Definition~\ref{pke-from-three-xors:rows:def:data}) that are distinct below $b$ and have the set system of the configuration, a filtration of length $\bar b=b+1$, the set $J$ and the number $m$; their other two index sets are arbitrary. Let $\Own^\lnrn(\nzs)$ be the union of the pools of $\lnrn_0(\nzs)$ and $\lnrn_1(\nzs)$, $\Own^\lnsc(\nzs)$ the pool of $\lnsc(\nzs)$, $\Own^\lnfl(\nzs)$ the pool $\Own_{<b}$ of $\lnfl(\nzs)$ (Definition~\ref{pke-from-three-xors:rows:def:signs}), and $\Own(\nzs)$ the union of the three. We require the following, which also restricts the configuration.
\begin{description}
\item[(Disjoint sources)] All elements of $\Own(\nzs)$ are factor literals of $\nzc$ of sort $\nzs$. No two of the six pools of $\lnrn_0(\nzs)$, $\lnrn_1(\nzs)$, $\lnsc(\nzs)$, $\lnfl(\nzs)$ and the upper codes of $(\nzs,\nzin)$, $(\nzs,\nzed)$ have a common source. Finally $n_b\ge30$ for the constant $n_b$ of Definition~\ref{pke-from-three-xors:noise:def:const}.
\end{description}
Let factor data, an edge numbering and factor tools for the set $J$ of the factor data be given. A \emph{factor naming} consists of
\begin{itemize}[nosep]
\item a chunk string $\nzz_0$;
\item a number $M$ and an injective map $\qdstr$ from the unknown terms to $\F^{\le M}$;
\item a number $r_1$ with $\rwwd(b,r_1)\le|\mathcal A|$ such that there are at most $|\mathcal H|^{r_1}$ pairs of an input name and an element of $\lnY^2$;
\item injective maps to chunk strings, all written $\lnnm\cdot$, from the pairs of a box and an element of $\F^{\le M}$, from $\lnY^3$, from the names, from the unknown terms and, for each sort, from the shares of this sort in (G4) below;
\item the injective maps $\mathsf{nm}$ of Construction~\ref{pke-from-three-xors:rows:con:stage} for all stages of the sharings in (G4).
\end{itemize}
\end{definition}

Note that the subscript of $n_b$ does not refer to the number of stages. Similarly, the index set called $V$ in Definition~\ref{pke-from-three-xors:rows:def:data} is not necessarily the set of positions. In what follows, we fix factor data, an edge numbering, factor tools and a factor naming. For $\lnp=(\eta_1,\eta_2)\in\lnY^2$, let $\Omega(\lnp)=\Omega(\eta_1)\cap\Omega(\eta_2)$ and $\lnnm{\lnp,\eta}=\lnnm{(\eta_1,\eta_2,\eta)}$. Given a name $\lnn$ of sort $\nzs$, we use the sets $T^a_\lnsc$ of the target of $\lnsc(\nzs)$ to define
\[\lnmid(\lnn,a,\lnp)=D_\lnn\cup\bigl(\Omega(\lnp)\cap T^a_\lnsc(\lnnm\lnn)\bigr).\]

\begin{construction}[Gadgets]\label{pke-from-three-xors:lanes:con:gadgets}\leavevmode
\begin{enumerate}[label=(G\arabic*),leftmargin=3em]
\item \emph{Opening.} For each sort $\nzs$ take the opening along strings (Definition~\ref{pke-from-three-xors:quad:def:rename}) on $\Tr_{d_2}(J)$ of the boxes of sort $\nzs$ at the unknown terms, with one kind, the targets of $\lnrn_0(\nzs),\lnrn_1(\nzs)$, the primary names $\lnnm{(\qdb,\upsilon)}$, the pad names $\lnnm{\lnp,\eta}$, the origin name $\nzz_0$ and the map $\qdstr$. Take the disjoint union of these openings (Lemma~\ref{pke-from-three-xors:quad:lem:glue}(a)). The unknown terms form a family $\qdD$ in the sense of Definition~\ref{pke-from-three-xors:quad:def:debt}, in which $\qdd$ opens the box $\qdb(\qdd)$ at $\qdd$ itself, not at $\lnn(\qdd)$, and has the single window $\lndw(\qdd)$.
\item \emph{First copy.} The copy of the plan for $\rwP(\qdD)$ on $\Tr_{d_2}(J)$ that gives $\qdd$ its class, the set $D_{\lnn(\qdd)}$, the target of $\lnsc(\nzs)$ for the sort $\nzs$ of $\lnn(\qdd)$, the primary name $\lnnm{\lnn(\qdd)}$ and the origin name $\lnnm\qdd$.
\item \emph{Edge copy.} The copy of the plan for $\rwP[\text{edge names},\lnY^2,\lnmid]$ on $\Tr_{d_1}(J)$ that gives $\lne$ its sort as class, the set $D_\lne$, the target of $h(\lne)$, the primary name $\lne$ and the origin name $\lnnm\lne$. In (G2) and (G3) a component with the index $\lnp\in\lnY^2$ has the pad names $\lnnm{\lnp,\eta}$.
\item \emph{Sharing.} For each sort $\nzs$ take the sharing $\rwfall(b,\rwP_\nzs,\rwcl)$ (Definition~\ref{pke-from-three-xors:rows:def:fall}) for the data $\lnfl(\nzs)$, the family $\rwP_\nzs=\rwP[\text{input names of sort }\nzs,\lnY^2,\lnmid]$ of exponent $r_1$ (Definition~\ref{pke-from-three-xors:rows:def:data}) and one class. Take the disjoint union of these sharings (Lemma~\ref{pke-from-three-xors:quad:lem:glue}(b)). A share $z$ has the sort of its origin, a stage and a type.
\item \emph{Side copy.} Let each share $z$ be an origin with one left and one right component, with the windows $W_0(z)$ and $W_1(z)$. Take the copy of the plan on $\Tr_{d_1}(J)$ that gives $z$ the class (sort, stage, type), the set $D_{\rworg z}$, the target of $h(\rworg z)$, the primary name $\rworg z$, the origin name $\lnnm z$ and the pad names $\lnnm{(\eta,\eta,\eta)}$.
\end{enumerate}
The sets of classes consist of all pairs of a sort and a sign in (G2), all sorts in (G3), and all triples of a sort, a stage below $b$ and a type in (G5).
\end{construction}

The sets $D_o$ of the plans are contained in the windows of the components. For (G2), the inclusion follows from Lemma~\ref{pke-from-three-xors:lanes:lem:debts} and the fact that the windows of the factors of a box $\qdb$ contain $D(\qdb)$. It holds in (G3) by the definition of $\lnmid$ and in (G5) by Theorem~\ref{pke-from-three-xors:rows:thm:fall}(c). The index sets of the sharings do not depend on windows or on the maps $\mathsf{nm}$. Consequently, the domains of all maps in a factor naming are fixed once $M$ is chosen.

\begin{definition}[Realization, keys]\label{pke-from-three-xors:lanes:def:real}
The noise factors are \emph{realized at $(s,\eps)$} if the five gadgets are secure at $(s,\eps)$, with given sets of keys and coins and maps to tables as in Definitions~\ref{pke-from-three-xors:quad:def:open}, \ref{pke-from-three-xors:quad:def:copy} and~\ref{pke-from-three-xors:rows:def:share} (for the sharing a data-independent realization), and if for each link $\lnr$ a set of keys $k_\lnr$ and a \emph{link table} $P_\lnr=P_\lnr(k_\lnr)$, blind to $w_0(\lnr)$, with $P_\lnr\ind s\eps\Un(\Bl(w_0(\lnr)))$ are given.

The \emph{keys of the noise factors} are the keys $k_\lnr$ of the links and the \emph{own keys}: the keys $k_\qdb$, $k_\qdd$, $k_\lne$, $k_z$ of the boxes in (G1) and of the origins in (G2), (G3), (G5), the coins $\omega$ of (G4), and tables $H^\lnid_g\in\spH^\lnid(g)$, $q^\lnid_{l,e}\in\spQ^\lnid(l,e)$ for all $g,l,e$.
\end{definition}

Next we describe how the gadgets are composed.
\begin{itemize}
\item The data of (G2) are computed from the known tables $A_\qdd$ and the keys of the boxes (Definition~\ref{pke-from-three-xors:quad:def:debt}).
\item The \emph{middle factors} $\mu_{\lnn,a,\lnp}$ are the merged factors of (G2) for the set of the unknown terms with the name $\lnn$ (Lemma~\ref{pke-from-three-xors:quad:lem:posts}(b)), or $0$ if this set is empty. They are the data of (G3) and (G4).
\item The factors $u_z,v_z$ of the shares are the data of (G5).
\item Given a link $\lnr$, let $\tilde P_\lnr,\tilde Q_\lnr$ be the components at $\lny$ of the sides $0,1$ of the new factors of $\lne$ in (G3) if $\lnr=(\lne,\lny)$, and of the merged factors of (G5) for the set of the shares $z$ with $(\rworg z,\rwside z)=(\lni,\beta)$ if $\lnr=(\lni,\lny,\beta)$.
\end{itemize}
New factors depend on keys but do not depend on data, so these definitions are not circular. Each box and each origin of a copy computes tables from its key and the data just described, and assigns them to its posts according to (Open-correct) and (Copy-correct). The table at a post is also called a post. The values of the aggregates of (G1), (G2), (G3), (G5) are determined by these postings, while the aggregates of (G4) take their values at $\omega$ and the data. We replace the table $\tilde P_\lnr$ with the link table by means of one additional post $P_\lnr+\tilde P_\lnr$.

\begin{definition}[Tables]\label{pke-from-three-xors:lanes:def:tables}
The index sets and spaces below are defined without a realization. For the tables let the noise factors be realized, and let keys, wire tables and $c\in\F^V$ be given. An index $\lny$ or $\lnp$ that is omitted is summed over; for instance $P_\lne=\sum_\lny P_{(\lne,\lny)}$, and $K_{\lnn,a}=\sum_\lny K_{(\lnn,\lny,a)}$ for the values of boxes.
\begin{enumerate}[label=(\roman*)]
\item The \emph{aggregates of the noise factors} are the aggregates of the five gadgets, with their values and spaces, and the \emph{link aggregates}: for each helper $h$ of mode $\nzed$ one aggregate for the links $(\lne,\lny)$ with $h(\lne)=h$, and for each helper $h$ of mode $\nzin$ and each bit $\beta$ one aggregate for the links $(\lni,\lny,\beta)$ with $h(\lni)=h$. The value of a link aggregate is the sum of the $P_\lnr+\tilde P_\lnr$ and its space is the sum of the $\Bl(w_0(\lnr))$ over its links.
\item The \emph{candidates} are $\Theta^\beta_{\lni,\lny,0}=P_{(\lni,\lny,\beta)}$ and $\Theta^\beta_{\lni,\lny,1}=\tilde Q_{(\lni,\lny,\beta)}$. The family $\Theta^c$ of the \emph{selected} candidates has the members $\Theta^c_{\lni,\lny,a}=\Theta^{c_\lni}_{\lni,\lny,a}$. Put $Y^\beta_\lni=\Theta^\beta_{\lni,0}\Theta^\beta_{\lni,1}$.
\item The \emph{planted tables} are $\Delta_{\lne,\lny,0}=c_\lne P_{(\lne,\lny)}$, $\Delta_{\lne,\lny,1}=\val(\lntail\lne)\,\tilde Q_{(\lne,\lny)}$ and $\Delta_{\lni,\lny,a}=\Theta^c_{\lni,\lny,a}$.
\item For a noise factor $l$, a mode $e$ and a frame $g$ let $p_l$ and $\zeta_l$ be the sums of the $K_d$ and of the $K_\nzcc$ over the cofactor indices and factor contents of $l$, and
\[\lnHo_g=H^\lnid_g+\sum_{h(\lnn)=g}K_{\lnn,0},\qquad H_g=\lnHo_g+\sum_{h(\lnn)=g}\Delta_{\lnn,0},\qquad q_{l,e}=q^\lnid_{l,e}+\sum_{\lnn\text{ of }(l,e)}(K_{\lnn,1}+\Delta_{\lnn,1}),\]
the last sum over the names of noise factor $l$ and mode $e$. The \emph{revealed tables of the noise factors} are the aggregates and the tables $p_l,\zeta_l,H_g,q_{l,e}$; the spaces of the latter are $\spL(l),\spC(l),\spH(g),\spQ(l,e)$.
\item For a family $\varrho=(\varrho_g)_g$ of tables and a noise factor $l$ with $g=g(l)$ put
\begin{multline*}
\lnknown_l(\varrho)=\Bigl(\varrho_g+\lnHo_g+\sum_{h(\lne)=g,\ \lnrd\lne=1}P_\lne\Bigr)p_l+\sum_eH^\lnid_{h(l,e)}q^\lnid_{l,e}\\
+\sum_\lnn K_{\lnn,0}K_{\lnn,1}+\sum_{\lntail\lne\text{ empty}}K_{\lne,0}\tilde Q_\lne+\sum_{\lnrd\lne=1}P_\lne K_{\lne,1}+\sum_\lni Y^0_\lni,
\end{multline*}
where the sums in the second line run over names of the noise factor $l$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{pke-from-three-xors:lanes:lem:windows}\label{pke-from-three-xors:lanes:lem:links}\label{pke-from-three-xors:lanes:lem:spaces}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For all keys, $K_\qdb$ is blind to $D(\qdb)$, $\mu_{\lnn,a,\lnp}$ to $\lnmid(\lnn,a,\lnp)$, $u_z$ to $W_0(z)$, $v_z$ to $W_1(z)$, $P_\lnr$ and $\tilde P_\lnr$ to $w_0(\lnr)$, $\tilde Q_\lnr$ to $w_1(\lnr)$, and $\Theta^\beta_{\lni,\lny,a}$ to $w_a(\lni,\lny)$. These tables, $p_l$, $\zeta_l$, $\lnHo_g$ and, for given $\varrho$, $\lnknown_l(\varrho)$ are functions of the keys alone.
\item If the wire tables are blind to their windows, then $\lncf(\lne)$ and $\val(\lntail\lne)$ are blind to $\lncw(\lne)$, $A_\qdd$ is blind to $\lndw(\qdd)$, $\Delta_{\lnn,\lny,a}$ is blind to $w_a(\lnn,\lny)$, and the data and postings of all gadgets are valid.
\item $H_g=\lnHo_g+\sum_{h(\lnr)=g}\lnsel_\lnr(c)\,P_\lnr$.
\item The values of the aggregates depend neither on $c$ nor on $\val$. For fixed keys they are affine functions of the tables $C_\lnf$ and $\lncf(\lnw,\lned)$.
\item The spaces of the aggregates are sums of spaces $\Bl(W)$ that depend only on $\blB$, the factor data, the numbering, the tools and the naming.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For $K_\qdb$ and $P_\lnr$ see (Open-windows) and Definition~\ref{pke-from-three-xors:lanes:def:real}. By (Copy-windows) and Lemma~\ref{pke-from-three-xors:quad:lem:plan} the new factors of an origin $o$ of a plan are blind to $D_o\cup(\Omega(\cdot)\cap T^a(\tau_o))$, and they depend on the key of $o$ only. Origins that are merged have the same $D_o$, target and $\tau_o$, so Lemma~\ref{pke-from-three-xors:quad:lem:posts}(b) gives the windows $\lnmid$ and, with Lemma~\ref{pke-from-three-xors:lanes:lem:names}(c), those of $\tilde P_\lnr,\tilde Q_\lnr$. The data of (G4) are valid, so (Sh-windows) applies.

(b) Use Lemma~\ref{pke-from-three-xors:lanes:lem:program}(a),(c), part~(a) and $\lncw(\lne)\subseteq\lnW(\lnq)$; an empty tail has the value $1$. For $\Delta_{\lne,\lny,1}$ and in (IV) use $w_1(\lne,\lny)\subseteq\lncw(\lne)$; in (IV) the latter set is $\lncw(\lnn(\qdd))$. Validity follows from (a) and Lemmas~\ref{pke-from-three-xors:quad:lem:debts} and~\ref{pke-from-three-xors:quad:lem:posts}(a).

(c) We have $\Delta_{\lni,\lny,0}=\sum_\beta[c_\lni=\beta]P_{(\lni,\lny,\beta)}$.

(d) By (a) only the aggregates of (G2) depend on wire tables. A post of (G2) is a function of the keys plus, for a left component, $A_\qdd$ times a function of the keys; $A_\qdd$ is a function of the keys, possibly times a coefficient $\lncf(\lne)$; and $\lncf(\lne)$ is $0$, $1$, a table $C_\lnf$ or a table $\lncf(\lnw,\lned)$.

(e) This follows from Definition~\ref{pke-from-three-xors:quad:def:board} and Theorem~\ref{pke-from-three-xors:rows:thm:fall}(b).
\end{proof}

\subsection{The remainders lie in the base spaces}\label{pke-from-three-xors:lanes:sec:rests}

Every gadget leaves a remainder for $t_l$ to absorb.
When the remainders of the gadgets are multiplied by the unknown factor of a name $\lnn$, which is blind to $\lncw(\lnn)$, the products need to lie in the base space of the noise factor. A window $W$ is \emph{absorbed at $\lnn$} if $\lncw(\lnn)\cap W$ contains a window of $\spB(l)$, where $l$ is the noise factor of $\lnn$. Being absorbed is preserved under taking supersets. If a space $\mathsf V$ lies on windows that are absorbed at $\lnn$, then $\Bl(\lncw(\lnn))\,\mathsf V\subseteq\spB(l)$ by~\eqref{pke-from-three-xors:quad:eq:prod}.

\begin{lemma}\label{pke-from-three-xors:lanes:lem:small}
Let $\lnn$ be a name of sort $\nzs$.
\begin{enumerate}[label=(\alph*)]
\item If $W$ is $(\Own(\nzs)\cup\Own^\lnup(h(\lnn)),18)$-large in $X_1$, then $W$ is absorbed at $\lnn$.
\item Let $\lnn=\lnn(\qdd)$, let $\qdd'$ have the class of $\qdd$, and let $W$ be $(\Own(\nzs),18)$-large in $X_1$. Then $\lndw(\qdd')\cap W$ is absorbed at $\lnn$.
\end{enumerate}
\end{lemma}
\begin{proof}
In this proof, anchored means anchored for $\nzs$ (Definition~\ref{pke-from-three-xors:noise:def:anchor}). By Lemmas~\ref{pke-from-three-xors:noise:lem:anchor}(b) and~\ref{pke-from-three-xors:noise:lem:base}(a) and by $n_b\ge30$ it suffices to find a label $\lambda$ under which the sets to be intersected are $(f_\iota,m_\iota)$-anchored with $\sum f_\iota\le2$ and $\sum m_\iota\le30$. We use the following fact.
\begin{enumerate}[label=($*$),leftmargin=3em]
\item Let $\lnn'$ be a name of sort $\nzs$ with the helper tag $\nzt$. If $\lambda$ matches $(\nzs,\nzin)$ and makes the choice $\nzm_{\nzsg(\nzt)}$ in $c^1_{(\nzs,\nzin)}$, then $\lncw(\lnn')$ is $(1,4)$-anchored under $\lambda$.
\end{enumerate}
Indeed, $\lncw(\lnn')\supseteq\set\nzt$, where $\nzt$ is a helper tag for $(h(\lnn'),g(l'))$, $l'$ the noise factor of $\lnn'$, and the variant of $\nzs=\nzs(l')$ avoids $g(l')$; apply Lemma~\ref{pke-from-three-xors:noise:lem:anchor}(f).

(a) The literals in $\Own(\nzs)\cup\Own^\lnup(h(\lnn))$ are factor literals of sort $\nzs$. For an input name, $\lncw(\lnn)=X$, and $W$ is $(0,18)$-anchored under some label by Lemma~\ref{pke-from-three-xors:noise:lem:signed}(a). For an edge name, $h(\lnn)=(\nzs,\nzed)$, so the pool in the hypothesis of (a) and $\Own^\lnup((\nzs,\nzin))$ are non-conflicting by (Disjoint sources). Lemma~\ref{pke-from-three-xors:noise:lem:signed}(c) gives a label as in ($*$) for $\lnn$ under which $W$ is $(0,18)$-anchored.

(b) Let $s_\nzin$ be the sign in the class, and let $s_\nzed$ be $+$ if $\qdd'$ is at a stack and $-$ otherwise. By (Disjoint sources) and Lemma~\ref{pke-from-three-xors:noise:lem:signed}(b), $W$ is $(0,18)$-anchored under an $(\nzs;s_\nzin,s_\nzed)$-signed label $\lambda$ (Definition~\ref{pke-from-three-xors:noise:def:signed}). The helper tags of $\lnn$ and $\lnn(\qdd')$ have the sign $s_\nzin$, so ($*$) applies to both names. It remains to show that $\lndw(\qdd')$ is $(1,8)$-anchored; write $\qdd'$ as in the table of Definition~\ref{pke-from-three-xors:lanes:def:debts}.
\begin{itemize}
\item In (I)--(III) and (VII) it is $\lncw(\lnn(\qdd'))$.
\item In (IV) the name $\lne$ has the factor content and the helper tag of $\lnn(\qdd')$, so $\lambda$ is adapted to $(\lne,\nzm_+)$ (Definition~\ref{pke-from-three-xors:noise:def:tuned}), and Lemma~\ref{pke-from-three-xors:noise:lem:cells}(b) applies.
\item In (V) $h(\lne)=(\nzs,\nzed)$ and $s_\nzed={-}$; use Lemma~\ref{pke-from-three-xors:noise:lem:cells}(a).
\item In (VI) $h(\lne)$ is the frame of the noise factor $l(d)$, which has the sort $\nzs$; use Lemma~\ref{pke-from-three-xors:noise:lem:cells}(c).
\end{itemize}
The two sums in the condition at the beginning of the proof are $1+1+0$ and $4+8+18$.
\end{proof}

\begin{proposition}\label{pke-from-three-xors:lanes:prop:rests}
Write $\rwRest_i,\qdMix_i$ for the spaces of the gadget \textup{(G$i$)}. The following spaces lie on windows that are absorbed at $\lnn$.
\begin{enumerate}[label=(\alph*)]
\item $\Bl(\lndw(\qdd))\rwRest_1(\qdd)$ and $\rwRest_2(\qdd)$ for $\lnn(\qdd)=\lnn$, and $\qdMix_2(\{\qdd:\lnn(\qdd)=\lnn\})$.
\item $\rwRest_3(\lne)$ for $\lnn=\lne$.
\item For $\lnn=\lni$: $\rwRest_4(\lni)$, $\rwRest_5(z)$ for $\rworg z=\lni$, and $\qdMix_5(\{z:(\rworg z,\rwside z)=(\lni,\beta)\})$.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $\nzs$ be the sort of $\lnn$; we omit it from the notation for the pools, and all unknown terms, names and shares below have this sort. We use the rules (Intersection), (Node) and (Transitivity) of Section~\ref{pke-from-three-xors:quad:sec:terms}; a large window is large in $X_1$ with the same pool and number.

The partitions of $\lnrn_0,\lnrn_1,\lnsc$ are different, so for each side $a$ there is a label $\lambda_a$ that fits the three codes with the sign $\qdsg a$: give it the primary parts of these codes and the sign $\qdsg a$ at all chunks. By Lemma~\ref{pke-from-three-xors:quad:lem:code} the three targets are signed for their pools and $\lambda_0,\lambda_1$ (Definition~\ref{pke-from-three-xors:quad:def:short}), $\Tr_{d_2}(J)$ is node-based and $\Tr_{d_1}(J)$ is node-based in $X_1$. The maps to pad names, and to primary names in (G1), are injective as Lemmas~\ref{pke-from-three-xors:quad:lem:planterms} and~\ref{pke-from-three-xors:quad:lem:renameterms} require, and the pools whose unions are taken below are non-conflicting by (Disjoint sources). We collect three facts.
\begin{enumerate}[label=Fact~\arabic*.,leftmargin=4em]
\item The windows $\qdFac(\qdd,a,\lnp)$ are $(\Own^\lnrn,4)$-large, $\qdFac(\qdd',0,\lnp')\cap\qdFac(\qdd,1,\lnp)$ is $(\Own^\lnrn,8)$-large for $\qdd'\ne\qdd$, and $\rwRest_1(\qdd)$ lies on $(\Own^\lnrn,10)$-large windows. This is Lemma~\ref{pke-from-three-xors:quad:lem:renameterms}: the boxes of these unknown terms have the sort $\nzs$ (Lemma~\ref{pke-from-three-xors:lanes:lem:debts}), and $\qdstr\qdd'\ne\qdstr\qdd$.
\item $\lnmid(\lnn',a,\lnp)$ is $(\Own^\lnsc,4)$-large, and $\lnmid(\lnn',0,\lnp')\cap\lnmid(\lnn'',1,\lnp'')$ is $(\Own^\lnsc,7)$-large for $\lnn'\ne\lnn''$, since the target of $\lnsc$ is signed and each index adds two nodes.
\item An $(\Own^\lnfl,j)$-covered set in the sense of Theorem~\ref{pke-from-three-xors:rows:thm:fall} is $(\Own,j+6)$-large: if it is $(\Own^\lnfl,j)$-large in a right window $\lnmid(\lni',1,\lnp)$, it is $(\Own,j+4)$-large by Fact~2 and (Transitivity). So by parts (e)--(g) of the theorem, whose pools lie in $\Own^\lnfl$, the windows $W_0(z)$ and $W_1(z)$ are $(\Own,12)$-large, $W_0(z')\cap W_1(z)$ is $(\Own,15)$-large for different shares of the same stage and type, and $\rwRest_4(\lni)$ lies on $(\Own,15)$-large windows; for $\rwCross(\lni)$ use Fact~2.
\end{enumerate}

(a) For the first space use Fact~1 and Lemma~\ref{pke-from-three-xors:lanes:lem:small}(b) with $\qdd'=\qdd$. The components of $\qdd$ in $\rwP(\qdD)$ have the windows $\lndw(\qdd)\cap\qdFac(\qdd,0,\lnp)$ and $\qdFac(\qdd,1,\lnp)$. By Lemma~\ref{pke-from-three-xors:quad:lem:planterms}(b), $\rwRest_2(\qdd)$ lies on windows of two forms. Those of the form (Plan-cross) are $\lndw(\qdd'')\cap W$, where $\qdd''$ is $\qdd$ or another unknown term of its class and $W$ is $(\Own^\lnrn,8)$-large by Fact~1. The others contain $\lndw(\qdd)\cap W'\cap\qdFac(\qdd,a,\lnp)$ with $W'$ $(\Own^\lnsc,6)$-large, and $W'\cap\qdFac(\qdd,a,\lnp)$ is $(\Own,10)$-large. Apply Lemma~\ref{pke-from-three-xors:lanes:lem:small}(b). The third space lies on $(\Own^\lnsc,7)$-large windows by Lemma~\ref{pke-from-three-xors:quad:lem:planterms}(c); apply Lemma~\ref{pke-from-three-xors:lanes:lem:small}(a).

(b), (c) We use Lemma~\ref{pke-from-three-xors:lanes:lem:small}(a). For $\rwRest_4(\lni)$ see Fact~3. For the copies apply Lemma~\ref{pke-from-three-xors:quad:lem:planterms} with $U=X_1$ and the pool $\Own^\lnup(h(\lnn))$ (Lemma~\ref{pke-from-three-xors:lanes:lem:names}(b)); this pool and $\Own$ are non-conflicting. The windows (Plan-cross) are $(\Own,7)$-large in (G3) by Fact~2 and $(\Own,15)$-large in (G5) by Fact~3. The windows $W'\cap W''$ are large in $X_1$ with $6+4$ literals in (G3) and $6+12$ in (G5). The shares with the same origin have the same target and different origin names, so $\qdMix_5$ lies on windows that are large in $X_1$ with $7$ literals.
\end{proof}

\subsection{The identity}\label{pke-from-three-xors:lanes:sec:identity}

Now that the remainders are settled, the identity follows by summing. The unknown terms of a name cancel against the product of the two tables planted there. Any other unknown summand of~\eqref{pke-from-three-xors:lanes:eq:goal} is either absorbed by $t_l$ or accounted for in the seven rows.

Let the noise factors be realized at an arbitrary pair $(s,\eps)$. Fix keys, $c\in\F^V$ and wire tables that are blind to their windows, and let $\bla$ be the indicator of the common zeros of the aggregates of the noise factors. For a noise factor $l$, write $T\equiv_lT'$ if $\bla(T+T')\in\bla\spB(l)$. This congruence is compatible with addition and with multiplication by bits. If $T\in\spB(l)$ or $T$ is a multiple of the value of an aggregate, then $T\equiv_l0$. Put
\[\lnDb(\lnn)=\sum_{\lnn(\qdd)=\lnn}A_\qdd K_{\qdb(\qdd)},\qquad\lnfac(\lne)=c_\lne\val(\lntail\lne),\qquad\lnfac(\lni)=c_\lni.\]

\begin{lemma}[Cancellation]\label{pke-from-three-xors:lanes:lem:pay}
For names of the noise factor $l$ we have $\lnfac(\lne)\lnDb(\lne)\equiv_l\Delta_{\lne,0}\Delta_{\lne,1}$ and $\lnfac(\lni)\lnDb(\lni)\equiv_l\Delta_{\lni,0}\Delta_{\lni,1}+Y^0_\lni$.
\end{lemma}
\begin{proof}
All data and postings are valid (Lemma~\ref{pke-from-three-xors:lanes:lem:windows}(b)). Let $\lnn$ be the name and $F$ a table blind to $\lncw(\lnn)$. By Proposition~\ref{pke-from-three-xors:lanes:prop:rests}, $F$ times an element of a space listed there is $\equiv_l0$. So Lemma~\ref{pke-from-three-xors:quad:lem:debts} gives
\begin{equation}\label{pke-from-three-xors:lanes:eq:first}
F\,\lnDb(\lnn)\equiv_lF\mu_{\lnn,0}\mu_{\lnn,1}.
\end{equation}
Next, fix a link aggregate, let $\Phi$ be the sum of the posts $P_\lnr+\tilde P_\lnr$ over its links with the name $\lnn$, and let $F'\in\sum_\lny\Bl(w_1(\lnn,\lny))$. If there are such links, $\Phi$ is the value of the aggregate plus tables each of which is blind to a window $w_0(\lnn',\lny')$ with $\lnn'\ne\lnn$, $h(\lnn')=h(\lnn)$. By Lemma~\ref{pke-from-three-xors:lanes:lem:names}(d),
\begin{equation}\label{pke-from-three-xors:lanes:eq:link}
\Phi F'\equiv_l0 .
\end{equation}

\emph{Edge names.} Let $\lnn=\lne$ and $F=\val(\lntail\lne)$, so that $F\tilde Q_\lne=\Delta_{\lne,1}$. By~\eqref{pke-from-three-xors:lanes:eq:first}, (Copy-correct) for (G3) and~\eqref{pke-from-three-xors:lanes:eq:link} with $F'=\Delta_{\lne,1}$,
\[F\,\lnDb(\lne)\equiv_lF\mu_{\lne,0}\mu_{\lne,1}\equiv_lF\tilde P_\lne\tilde Q_\lne\equiv_lP_\lne\Delta_{\lne,1}.\]
Multiply by the bit $c_\lne$.

\emph{Input names.} Let $\lnn=\lni$ and $F=1$. Let $\bar Y^\beta$ be the sum of the $u_zv_z$ over $(\rworg z,\rwside z)=(\lni,\beta)$, and $\tilde P^\beta=\sum_\lny\tilde P_{(\lni,\lny,\beta)}$. Lemma~\ref{pke-from-three-xors:quad:lem:posts}(b) for (G5) and~\eqref{pke-from-three-xors:lanes:eq:link} with $F'=\Theta^\beta_{\lni,1}$ give $\bar Y^\beta\equiv_l\tilde P^\beta\Theta^\beta_{\lni,1}\equiv_lY^\beta_\lni$. By~\eqref{pke-from-three-xors:lanes:eq:first} and (Sh-correct), $\lnDb(\lni)\equiv_l\bar Y^0+\bar Y^1\equiv_lY^0_\lni+Y^1_\lni$. Finally $c_\lni(Y^0_\lni+Y^1_\lni)=Y^0_\lni+Y^{c_\lni}_\lni$ and $Y^{c_\lni}_\lni=\Delta_{\lni,0}\Delta_{\lni,1}$.
\end{proof}

\begin{theorem}[Identity for the noise factors]\label{pke-from-three-xors:lanes:thm:identity}
Let the noise factors be realized, and let keys, $c\in\F^V$ and wire tables be given such that the wires are evaluated at $c$, each $C_\lnf$ is blind to $\set{\phi_\lnf}$, and $\val(\lnitem(\lni,\lny,a))=\Theta^c_{\lni,\lny,a}$ for all $\lni,\lny,a$. Let $\varrho_g\in\spS$ for all frames $g$, and put $\sigma_g=\varrho_g+\sum_{g_\lnf=g}R_\lnf$ and $f_g=\sigma_g+H_g$. Then $\sigma_g\in\spS$, and for each noise factor $l$ there is $t_l\in\spB(l)$ such that, at all common zeros of the aggregates of the noise factors,
\[\lnknown_l(\varrho)=t_l+\sum_ef_{h(l,e)}\,q_{l,e}+f_{g(l)}\,p_l+c_{v_0}\zeta_l .\]
\end{theorem}
\begin{proof}
The value $R_\lnf$ is blind to $\set{\phi_\lnf}$ by (Sinks), so $\sigma_g\in\spS$. Let $g=g(l)$. Sums over $\lnn,\lne,\lni$ run over names of the noise factor $l$ unless a condition on the helper is stated.

\emph{Step 1: the products.} Put $K^+_{\lnn,a}=K_{\lnn,a}+\Delta_{\lnn,a}\in\sum_\lny\Bl(w_a(\lnn,\lny))$. Then $f_h=\sigma_h+H^\lnid_h+\sum_{h(\lnn)=h}K^+_{\lnn,0}$ for every frame $h$, and $q_{l,e}$ is $q^\lnid_{l,e}$ plus the sum of the $K^+_{\lnn,1}$ over the names of noise factor $l$ and mode $e$, which have $h(\lnn)=h(l,e)$. By parts (e) and (d) of Lemma~\ref{pke-from-three-xors:lanes:lem:names}, $f_{h(l,e)}q^\lnid_{l,e}\equiv_lH^\lnid_{h(l,e)}q^\lnid_{l,e}$ and $f_{h(\lnn)}K^+_{\lnn,1}\equiv_lK^+_{\lnn,0}K^+_{\lnn,1}$. Hence
\begin{align}
\sum_ef_{h(l,e)}q_{l,e}&\equiv_l\sum_eH^\lnid_{h(l,e)}q^\lnid_{l,e}+\sum_\lnn K_{\lnn,0}K_{\lnn,1}+\sum_\lnn\Delta_{\lnn,0}\Delta_{\lnn,1}+\Xi_1,\label{pke-from-three-xors:lanes:eq:one}\\
f_gp_l&=(\varrho_g+\lnHo_g)\,p_l+\Xi_2\,p_l,\label{pke-from-three-xors:lanes:eq:two}
\end{align}
where $\Xi_1=\sum_\lnn(\Delta_{\lnn,0}K_{\lnn,1}+K_{\lnn,0}\Delta_{\lnn,1})$ and $\Xi_2=\sum_{g_\lnf=g}R_\lnf+\sum_{h(\lnn)=g}\Delta_{\lnn,0}$.

\emph{Step 2: the unknown terms.} We compute $\sum_\lnn\lnfac(\lnn)\lnDb(\lnn)$, which is a sum over the unknown terms whose box has the noise factor $l$ (Lemma~\ref{pke-from-three-xors:lanes:lem:debts}). For a site $\lnx$ we have $\sum_\lned\lnfac((\lnx,\lned))\lncf((\lnx,\lned))=\val(\lnx)$ by Lemma~\ref{pke-from-three-xors:lanes:lem:program}(d). The sites $\lnx(\lnf,d)$, $\lnx(\lni,\lny;d)$, $\lnx(\lni,\lny;a)$, $\lnnext\lne$ have the values $R_\lnf$, $\Delta_{\lni,\lny,0}$, $\Delta_{\lni,\lny,a}$, $\val(\lntail\lne)$. So the unknown terms in the seven rows of Definition~\ref{pke-from-three-xors:lanes:def:debts} contribute
\begin{gather*}
\text{(I) }\sum_{g_\lnf=g}R_\lnf\,p_l,\qquad\text{(II) }\sum_{h(\lni)=g}\Delta_{\lni,0}\,p_l,\qquad\text{(III) }\sum_\lni\sum_a\Delta_{\lni,a}K_{\lni,\bar a},\qquad\text{(IV) }\sum_{\lntail\lne\text{ not empty}}\Delta_{\lne,1}K_{\lne,0},\\
\text{(V) }\sum_{\lnrd\lne\in V}\Delta_{\lne,0}K_{\lne,1},\qquad\text{(VI) }\sum_{h(\lne)=g,\ \lnrd\lne\in V}\Delta_{\lne,0}\,p_l,\qquad\text{(VII) }c_{v_0}\zeta_l .
\end{gather*}
These are all summands of $\Xi_1+\Xi_2p_l+c_{v_0}\zeta_l$ except those for the edge names that are excluded in (IV), (V), (VI). For these names $\Delta_{\lne,1}=\tilde Q_\lne$ if the tail is empty, and $\Delta_{\lne,0}=P_\lne$ if $\lnrd\lne=1$. With Lemma~\ref{pke-from-three-xors:lanes:lem:pay} we obtain
\begin{multline}\label{pke-from-three-xors:lanes:eq:three}
\Xi_1+\Xi_2\,p_l+c_{v_0}\zeta_l\ \equiv_l\ \sum_\lnn\Delta_{\lnn,0}\Delta_{\lnn,1}+\sum_\lni Y^0_\lni\\+\sum_{\lntail\lne\text{ empty}}K_{\lne,0}\tilde Q_\lne+\sum_{\lnrd\lne=1}P_\lne K_{\lne,1}+\sum_{h(\lne)=g,\ \lnrd\lne=1}P_\lne\,p_l .
\end{multline}
Add~\eqref{pke-from-three-xors:lanes:eq:one}, \eqref{pke-from-three-xors:lanes:eq:two} and~\eqref{pke-from-three-xors:lanes:eq:three}.
\end{proof}

\subsection{Hiding}\label{pke-from-three-xors:lanes:sec:hide}

The wire tables contain the encrypted candidates and therefore depend on the very keys that are supposed to hide them. This will be resolved in Section~\ref{pke-from-three-xors:sec:identity}. There we fix $c$ and substitute uniform tables for the ciphertexts under the labels that are not selected. We go on to fix the masked final tables $\Psi^c$, which are uniform for any choice of the keys. After that, the wire tables depend on these keys only through the selected candidates, and the theorem puts no restriction on that dependence.

The hybrids are the same as in Figure~\ref{fig:hybrids}. Starting from the side of each sharing that is not selected, they go up through the programs and finish on the selected side.

Let $\lncount$ be the sum of $13$ numbers: the numbers of links, boxes, unknown terms, names, shares and revealed tables, the numbers of posts of (G1), (G2), (G3), (G5), and $2^M$, $|\lnY|$, $|\mathcal H|^{\rwwd(b,r_1)}$.

\begin{theorem}[Hiding for the noise factors]\label{pke-from-three-xors:lanes:thm:hide}
Let the noise factors be realized at $(s,\eps)$, let $c\in\F^V$ and $s'+2\lncount Z\le s$. Let a map be given that assigns to every family $\Theta=(\Theta_{\lni,\lny,a})$, with $\Theta_{\lni,\lny,a}$ blind to $w_a(\lni,\lny)$, wire tables that are blind to their windows. Draw independent uniform keys, and take the wire tables that are assigned to $\Theta^c$. Then the family of the revealed tables is $\ind{s'}{\lncount\eps}$ a family of independent uniform elements of their spaces.
\end{theorem}
\begin{proof}
Call a link $(\lni,\lny,\beta)$, or a share with origin $\lni$ and side $\beta$, \emph{selected} if $\beta=c_\lni$. In (Sh-private) we use the map $\lni\mapsto c_\lni$ and write $\rwlive_c$. Let $\rho$ bound the ranks of all sites. We give each key a rank, to be used in Lemma~\ref{pke-from-three-xors:prelim:lem:tri}, and a family of tables, its \emph{bundle}.
\begin{center}
\small\begin{tabular}{@{}llll@{}}
\toprule
rank&key&bundle&bundle may also depend on\\
\midrule
$0$&$k_\lnr$, $\lnr=(\lni,\lny,\beta)$ not selected&$P_\lnr+\tilde P_\lnr$&$k_z$, $z$ not selected\\
$1$&$k_z$, $z$ not selected&posts of $z$&$\omega$\\
$2$&$\omega$&aggregates of (G4), $\rwlive_c(u,v)$&$k_\qdd$, all $\qdd$ at inputs\\
$3$&$k_\qdd$, $\qdd$ at an input&posts of $\qdd$&$k_{\qdb(\qdd)}$, the link in $A_\qdd$\\
$4\rk\lne+4$&$k_\qdb$, $\qdb=(\lne,\lny,a)$&$K_\qdb+\Delta_{\lne,\lny,a}$, posts of $\qdb$&link $(\lne,\lny)$, $k_\lne$, selected\\
$4\rk\lne+5$&$k_\lnr$, $\lnr=(\lne,\lny)$&$P_\lnr+\tilde P_\lnr$&$k_\lne$\\
$4\rk\lne+6$&$k_\lne$&posts of $\lne$&$k_\qdd$, $\lnn(\qdd)=\lne$\\
$4\rk\lne+7$&$k_\qdd$, $\lnn(\qdd)=\lne$&posts of $\qdd$&$k_{\qdb(\qdd)}$, $k_{\lne'}$ in (IV), selected\\
$4\rho+8$&$k_\qdb$, $\qdb=(\lni,\lny,a)$&$K_\qdb+\Delta_{\lni,\lny,a}$, posts of $\qdb$&selected\\
$4\rho+9$&$k_\lnr$, $\lnr$ selected&$P_\lnr+\tilde P_\lnr$&$k_z$, $z$ selected\\
$4\rho+10$&$k_z$, $z$ selected&posts of $z$ at the data $0$&\\
$4\rho+10$&$k_\qdb$, $\qdb=d$ or $\nzcc$&$K_\qdb$, posts of $\qdb$&\\
$4\rho+10$&$H^\lnid_g$; $q^\lnid_{l,e}$&the table itself&\\
\bottomrule
\end{tabular}
\end{center}

\emph{Step 1: dependencies of the bundles.} A bundle is computed from its key and from tables $\tilde P_\lnr$, $\Delta_{\lnn,\lny,a}$ or components of data. We claim that the latter depend only on the keys in the last column, and that these have larger rank. The word \emph{selected} in the last column means the keys of selected links and shares, of rank at least $4\rho+9$. The family $\Theta^c$ depends only on these keys, and so do the wire tables. The last column follows from the definitions and three facts:
\begin{itemize}[nosep]
\item new factors of a copy depend on the key of their origin only;
\item among the components of the data, the posts of an origin depend on those of this origin only (Lemma~\ref{pke-from-three-xors:quad:lem:posts}(a));
\item $u_z,v_z$ depend on $\omega$ only, since the realization is data-independent.
\end{itemize}
Except for unknown terms, the table shows directly that the ranks in the last column are larger. The box of an unknown term at an input has rank at least $4$, and so has the link in (V), (VI). The box of an unknown term (I), (II) or (III) has rank at least $4\rho+8$. For an unknown term $\qdd=(\lne',\lny,\lny',\lned)$ in row (IV) with the name $\lne$, the last column lists, besides the selected keys, only the keys of the box $(\lne',\lny',0)$ and of $\lne'$, and $\rk\lne=\rk\lnnext\lne'<\rk\lne'$; so these keys have ranks at least $4\rk\lne+8$.

\emph{Step 2: single bundles.} Fix all keys but one. By Step~1 the tables $\tilde P_\lnr$, $\Delta_{\lnn,\lny,a}$ and the components of data from which the bundle of this key is computed are fixed. They are blind to their windows by Lemma~\ref{pke-from-three-xors:lanes:lem:windows}(a),(b), since the members of $\Theta^c$ are blind to their windows. So the bundle of $\omega$ is $\ind s\eps$ the ideal view of (Sh-private), and every other bundle is $\ind s\eps$ a family of independent tables, each uniform among the tables blind to its window ($w_0(\lnr)$, $D(\qdb)$ or the window of a post) or uniform in $\spH^\lnid(g)$, $\spQ^\lnid(l,e)$: use Definition~\ref{pke-from-three-xors:lanes:def:real}, (Open-random) and Lemma~\ref{pke-from-three-xors:quad:lem:posts}(a), and add the fixed tables by a $1$-local map (Lemmas~\ref{pke-from-three-xors:prelim:lem:ind}(c) and~\ref{pke-from-three-xors:prelim:lem:unif}(b)). These ideal distributions do not depend on the other keys.

\emph{Step 3: sums.} There are at most $\lncount$ keys: the keys $H^\lnid_g,q^\lnid_{l,e}$ are accounted for by the number of revealed tables, and $\omega$ by the summand $2^M$. By Lemma~\ref{pke-from-three-xors:prelim:lem:tri} with the ranks reversed, the family of all bundles is $\ind s{\lncount\eps}$ the family of independent ideal bundles. Assign each table of a bundle to a revealed table:
\begin{itemize}[nosep]
\item a post to its aggregate, an aggregate of (G4) to itself;
\item $K_d$ to $p_l$ and $K_\nzcc$ to $\zeta_l$ for its noise factor $l$;
\item $H^\lnid_g$ and the $K_{(\lnn,\lny,0)}+\Delta_{\lnn,\lny,0}$ with $h(\lnn)=g$ to $H_g$;
\item $q^\lnid_{l,e}$ and the $K_{(\lnn,\lny,1)}+\Delta_{\lnn,\lny,1}$ with $\lnn$ of noise factor $l$ and mode $e$ to $q_{l,e}$;
\item the two entries of $\rwlive_c(u,v)$ at $z$ to the aggregates of the left and the right post of $z$ in (G5).
\end{itemize}
Each revealed table is the sum of the tables that are assigned to it; for the aggregates of (G5) note that a post of a selected share $z$ is its post at the data $0$ plus $u_z$ or $v_z$, and that the entries at the other shares are $0$. The family $\rwlive_c(u,v)$ has one entry for each post of (G5), and there are at most $\lncount$ other tables, so the map that forms all sums has size $2\lncount Z$.

Apply this map to the ideal bundles and fix $(U,U')$. The entries of $\rwlive_c(U,U')$ are blind to the windows $W_0(z),W_1(z)$ of the posts of $z$, respectively, hence in the spaces of their aggregates. Apart from them, each sum consists of independent uniform elements of spaces whose sum is the space of the revealed table; for $H_g$ and $q_{l,e}$ this is Lemma~\ref{pke-from-three-xors:lanes:lem:names}(f), and otherwise the definition of the space. Different sums have different summands. By Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(b) the sums are independent and uniform on their spaces; use Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(b).
\end{proof}

\subsection{Realization and counting}\label{pke-from-three-xors:lanes:sec:count}

Last, we verify that the gadgets exist, that there are enough names, and that the number of aggregates is constant.

\begin{lemma}\label{pke-from-three-xors:lanes:lem:realise}
Let $\Tr_{d_2}(J)$ and $\Tr_{d_1}(J)$ have $(s,\eps)$-pads, and let the hypotheses of Theorem~\ref{pke-from-three-xors:rows:thm:fall}\textup{(a)} hold for all $\lnfl(\nzs)$ with $\eps'=\eps$. Then the five gadgets are secure at $(s,\lncount^4\eps)$.
\end{lemma}
\begin{proof}
Write $N'=\lncount$. It bounds $2^M$, $|\lnY|$ and $M'=|\mathcal H|^{\rwwd(b,r_1)}\ge2^{8\cdot2^b}\ge\max(36b,5)$. The factors of $\eps$ are $1+2^{M+2}|\lnY|^2\le5N'^3$ for (G1) (Lemmas~\ref{pke-from-three-xors:quad:lem:rename} and~\ref{pke-from-three-xors:quad:lem:glue}), $2|\lnY|^2$ for (G2) and (G3) and $2$ for (G5) (Lemma~\ref{pke-from-three-xors:quad:lem:plan}), and $6\cdot3bM'^2\cdot2\le N'^3$ for (G4), as there are six sorts (Theorem~\ref{pke-from-three-xors:rows:thm:fall}(a), Lemma~\ref{pke-from-three-xors:quad:lem:glue}).
\end{proof}

\begin{lemma}\label{pke-from-three-xors:lanes:lem:count}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item The noise factors have at most $84(b+1)$ aggregates.
\item As sets of tuples, the programs, stacks, sites, names, boxes, links and unknown terms are determined by $\blB$ and the factor data; they do not depend on the numbering, the tools or the naming.
\end{enumerate}
In \textup{(c)} only factor data and tools are given, in \textup{(d)} also an edge numbering. Let $r\ge1$, and let $|\mathcal H|^r$ bound $(2N+1)^{L+2}$, $|\lnSk|$, $|V|$, $|\lnEd^+|$, $|\lnY|$, the total numbers of noise factors, of cofactor indices and of factor contents, and for each noise factor the number of its helper tags. Put $\lnk=36r+\rwwd(b,4r)$.
\begin{enumerate}[label=(\alph*),resume]
\item If $|I_{\nzed}|\ge|\mathcal H|^{8r}$, an edge numbering exists.
\item If $|\mathcal A|\ge\lnk$, a factor naming exists with $r_1=4r$ and the least $M$ such that $2^M\ge|\mathcal H|^{18r}$. For every naming with these numbers, $\lncount\le|\mathcal H|^{\lnk+4}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For each of the six sorts there are $4$ aggregates in (G1), $4$ in (G2), $2$ in (G3), at most $1+8b$ in (G4), $6b$ in (G5), and $3$ link aggregates.

(b) The conditions in the definitions refer only to noise factors, frames, helpers, levels, tails, positions, the sets $\lndesc(\lnw)$, and the windows $D_\nzcc$, $\set\nzt$, $\set{\phi_\lnf}$, $w_a(\lni,\lny)$.

For (c) and (d) say that a set or number has \emph{exponent} $j$ if it is bounded by $|\mathcal H|^j$. In these upper bounds we ignore all conditions on tuples. Exponents add under products, and a union of at most $2^i$ sets of exponent $j$ has exponent $j+i$, as $|\mathcal H|\ge2$ by Definition~\ref{pke-from-three-xors:rows:def:data}.

Node pairs and input names have exponent $2r$, programs $4r+2\le6r$, the triples that are numbered $8r$ (Lemma~\ref{pke-from-three-xors:lanes:lem:program}(b)), sites $9r$, edge names $10r$, names $11r$, links $13r$, boxes $13r+1+2\le16r$. The unknown terms in each of the rows (I)--(VII) have exponent $15r$, so the unknown terms have exponent $18r$. This gives (c), the map $\qdstr$ and the condition on $r_1$. Since $2^M<2|\mathcal H|^{18r}$, the set $\F^{\le M}$ has exponent $20r$, so pairs of a box and a string have exponent $36r$; the shares of one sort have exponent $\rwwd(b,4r)$ by Theorem~\ref{pke-from-three-xors:rows:thm:fall}(b). So the maps $\lnnm\cdot$ exist, and so do the maps $\mathsf{nm}$ (Definition~\ref{pke-from-three-xors:rows:def:fall}).

We have $\lnk\ge40r+8$. The posts of (G1) have exponent $16r+(18r+3)+2r\le39r$ (Lemma~\ref{pke-from-three-xors:quad:lem:rename}), those of (G2), (G3) exponent $21r$, the shares and the posts of (G5) exponent $\rwwd(b,4r)+4$. There are at most $84(b+1)+25+4|\mathcal H|^r$ revealed tables, and $84(b+1)\le2^{8\cdot2^b}$. So each of the $13$ summands of $\lncount$ has exponent $\lnk$.
\end{proof}

\begin{remark}\label{pke-from-three-xors:lanes:rem:public}
All index sets of this section consist of tuples of length $O(L+1)$, for fixed $b$, over the index sets of $\blB$, the factor data, $\lnY$, $\F^{\le M}$ and the index sets of the descent data. They are defined by equalities of noise factors, frames and sorts, conditions on levels, tails and positions, membership in sets $\lndesc(\lnw)$ and inclusions of windows. The only features of the wire system on which they depend are levels, positions, tails and windows; wire tables do not affect them. All statements hold for every way of making the free choices, which are the numbering and the naming.
\end{remark}

\section{The reduction for the first component}\label{pke-from-three-xors:sec:shift}

The reduction outlined in Section~\ref{sec:shift-plan} is defined below and joined to the reduction from Section~\ref{pke-from-three-xors:sec:lanes}. Theorem~\ref{pke-from-three-xors:shift:thm:main} states what it achieves. The combinatorial half of that theorem is proved in this section, as Corollary~\ref{pke-from-three-xors:shift:cor:pay}: every unknown term that ever arises has a place in a list drawn up beforehand. The proof of the other half is in Section~\ref{pke-from-three-xors:sec:identity}.

We draw up the list in Sections~\ref{pke-from-three-xors:shift:sec:num} to~\ref{pke-from-three-xors:shift:sec:win}. The definitions of one pass, the order of the passes and the output follow in Sections~\ref{pke-from-three-xors:shift:sec:use} to~\ref{pke-from-three-xors:shift:sec:thm}. After that, Sections~\ref{pke-from-three-xors:shift:sec:pay} to~\ref{pke-from-three-xors:shift:sec:birth} show that the list is complete. Since there are many kinds of entries in the list, it may help to know their purposes before reading their definitions.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.8\textwidth}@{}}
\toprule
unknown&The value $w$ of an unknown term: a junta or a pair of wires.\\
carrier&A short description of a set that lies in the windows of all known factors of a term.\\
batch&Unknown terms that are cancelled together, with the same gadgets and noise products.\\
bin&An unknown and a carrier. A batch gathers its terms into a constant number of products for each bin.\\
planting&One summand of a table that is planted for a bin. At the inputs it is called an \emph{item}.\\
terminal&The place of a final table. It is a \emph{sink} if the table goes into $f_g$.\\
record&The place of an unknown term, or a terminal. The known polynomial that fills it is its \emph{datum}.\\
category&All records with the same track, level, pass, frames and unknown.\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Conventions.} The notation of Sections~\ref{pke-from-three-xors:sec:forest} and~\ref{pke-from-three-xors:sec:noise} applies. Recall that $n=|X|$ and $Z=2^n$. The symbol $\shlev$ denotes the level of a noise product, $t$ is a type, $a$ is a side, and $e$ can be a bit, a mode or a level of a circuit. For brevity we write $\shih=\max(i,1)$ and $\shjh=\max(j,1)$. The symbols $\lambda,\pi,\nu,D,E$ denote numbers, as do $m_i$ for a pass $i$ and $W(\trh,i)$ for a track $\trh$. We use no security parameter here and reserve $\lambda$ for the length of a key of the weak PRF. The labels of the generalized hint problem, and also the inactive entries of an instance, are called \emph{input labels}. Combinatorial objects such as batches, unknown terms and wires are written in sans serif, and typewriter font marks the words that distinguish kinds of tuples.

A name is an element of $\mathcal H^{\mathcal A}$, as in Section~\ref{pke-from-three-xors:sec:forest} (a chunk string in Section~\ref{pke-from-three-xors:sec:noise}), unless it is called a name of a noise product, of a link or of $\blB$. A term without a qualifier such as \emph{unknown}, \emph{initial}, \emph{cross} or \emph{induced} is a set of literals (Definition~\ref{pke-from-three-xors:pads:def:sig}). The noun \emph{unknown} always means the junta or the pair of wires to which an unknown term is attached, and should not be read as short for \emph{unknown term}. For a description $\mathcal D$ of literals, a \emph{$(\mathcal D,m)$-term} is an $(\Own,m)$-term for the pool $\Own$ of these literals (Definition~\ref{pke-from-three-xors:pads:def:fresh}). The \emph{gadgets} of a batch are its renamings, its normal form, its sharings and its posts (Section~\ref{pke-from-three-xors:shift:sec:use}).

\subsection{Numbers, track-level pairs and classes}\label{pke-from-three-xors:shift:sec:num}

The descriptions of windows and the degrees of monomials grow with every pass. Before anything else, we fix absolute constants that grow faster. The size of the scheme starts with these constants.

\begin{definition}[Numbers]\label{pke-from-three-xors:shift:def:num}
Let $R=33$, and let $\foc=42$ be the term width of the generator family. For numbers $i$ and tracks $\trh$ put
\begin{gather*}
\sho_i=4^i\,2^{R+1},\qquad\sho=\sho_R,\qquad n_c=2(\sho+2)(\foc+2),\qquad\Upsilon=10\,n_c,\\
\shWo_i=\Upsilon^{2i+1},\qquad\shWo(\trh,i)=\Upsilon^{a_\trh}\shWo_i,\qquad W(\trh,i)=\Upsilon\,\shWo(\trh,i),\qquad\wt=\Upsilon^{4R+4},
\end{gather*}
where $a_{\trIn}=2R$ and $a_\trh=0$ for $\trh\ne\trIn$. Further let $n_s=\Upsilon^3$, $n_b=42$, $n_R=4\nzF(R+1)\wt$, $n_V=2^{R+3}$, $d_0=R-1$ and $\shdp=2R+1$.
\end{definition}

The number $\sho_i$ bounds the number of vertices in a monomial that are opened at pass $i$ or whose opening is postponed, and $\Upsilon$ bounds the number of literals that one pass adds to a term. The term width is $\shWo(\trh,i)$ for the carrier of an unknown term and $W(\trh,i)$ for the carrier of a bin. A junta reads at most $n_V$ hidden bits, and all keys have depth $\shdp$.

\begin{lemma}\label{pke-from-three-xors:shift:lem:num}
The numbers $R,W(\trh,i),\wt,n_c,n_s,n_b$ satisfy the conditions of Definitions~\ref{pke-from-three-xors:noise:def:track} and~\ref{pke-from-three-xors:noise:def:const}. The sequences $\sho_i$, $\shWo_i$, $\shWo(\trh,i)$, $W(\trh,i)$ are increasing in $i$, and for all $\trh,i$:
\begin{enumerate}[label=(\alph*)]
\item $2^{R+1}\le\sho_i$ and $3\sho_i+6\le\sho_{i+1}$;
\item $(\sho+2)(\foc+2)\le n_c$, $\foc+21\le n_c$, and $\Upsilon$ bounds $(\sho+1)(3\foc+6)$ and $3n_c$;
\item $\Upsilon\le\shWo_i\le\shWo(\trh,i)$, $\shWo_i+\Upsilon\le\shWo_{i+1}$ and $\shWo_1=n_s$;
\item $(\sho+1)\shWo(\trh,i)\le W(\trh,i)$ and $2W(\trh,i)+2\Upsilon\le\shWo(\trh,i+1)$;
\item $\shWo(\trh,R+1)\le\shWo(\trIn,1)$ if $\trh\ne\trIn$.
\end{enumerate}
\end{lemma}
\begin{proof}
Compare exponents, and note that $W(\trIn,R+1)=\wt$, $\sho+1\le\Upsilon$ and $4\le\Upsilon$.
\end{proof}

Every level of the circuit has its own noise products. We cannot give it its own codes as well without making $\kappa$ grow with the depth. However, induced terms go down only one level, so it suffices for neighboring levels to use different tracks.

\begin{definition}[Track-level pairs]\label{pke-from-three-xors:shift:def:storey}
Let $D\ge0$ be a number (the depth of two circuits below), $E=2D+n_V+2$ and $L_0=E+1+d_0$. The \emph{track-level pairs} are the following pairs of a track and a \emph{level}, and no others:
\[
(\trIn,0),\qquad(\trG_{\shlev\bmod2},\shlev)\ \ (1\le\shlev\le E+1),\qquad(\trTr_{j,\,\shlev\bmod2},\shlev)\ \ (j\le R,\ E+2\le\shlev\le L_0).
\]
For a track-level pair $(\trh,\shlev)$ and $i\le R$ let $\shbelow(\trh,\shlev,i)$ be $(\trTr_{i,\,L_0\bmod2},L_0)$ if $\trh=\trIn$. If $\trh\ne\trIn$, let it be the track-level pair of level $\shlev-1$, with the index $j$ of $\trh$ in the case $\shlev-1\ge E+2$.
\end{definition}

We saw these three groups of levels in Section~\ref{sec:shift-plan}. The track $\trIn$ contains the inputs, the tracks $\trG_p$ contain the gates that compute labels and decrypt, and the tracks $\trTr_{j,p}$ rebuild the trees planted by the inputs at pass $j$. The map $\shbelow$ determines where induced terms go.

\begin{lemma}\label{pke-from-three-xors:shift:lem:storey}
Let $(\trh,\shlev)$ be a track-level pair and $(\trh',\shlev')=\shbelow(\trh,\shlev,i)$. Then $(\trh',\shlev')$ is a track-level pair, $\trh'\ne \trh$, and $\trh\ne\trP$. If $\trh\ne\trIn$, then $\trh$ is above $\trh'$.
\end{lemma}
\begin{proof}
Distinguish cases, using $L_0\ge E+2$ and Definition~\ref{pke-from-three-xors:noise:def:track}.
\end{proof}

Every known table is the value of a polynomial in the vertices of one forest (see Section~\ref{pke-from-three-xors:forest:sec:forest}). A vertex is opened in the codes of its class, which must also be the codes of the pass that opens it. It follows that we must specify ahead of time which pass will open a root, which will open its children, and so on. This information is the root's color sequence.

\begin{definition}[Classes]\label{pke-from-three-xors:shift:def:class}
Fix a number $\shht$ and a nonempty finite set $\qdTy$ of types. Let $\shseg(\trh,q)$ be the list $(\trh,q),(\trh,q+1),\dots,(\trh,R)$; it is empty if $q>R$. The \emph{root classes} and their \emph{color sequences} are listed in the following table, where $\trh,\trh'\ne\trP$ are tracks, $i\le R$, $a$ is a side, $j<\sho$, $p$ is a bit, $b\le\shht+1$, and $\mathsf j$ is one of the five purposes of Definition~\ref{pke-from-three-xors:forest:def:stair}.
\begin{center}
\begin{tabular}{lll}\toprule
root class&color sequence&created at\\\midrule
$\rcReal$&empty&\\
$\rcEntry(\trh)$, $\rcCopy(\trh)$&$\shseg(\trh,1)$&\\
$\rcRen(\trh,i,j,p)$, $\rcNrm(\trh,i)$&$\shseg(\trh,\shih)$&$(\trh,i)$\\
$\rcKey(\trh,i,a,\trh')$, $\trh'\ne \trh\ne\trIn$&$\shseg(\trh,\shih+1)$ followed by $\shseg(\trh',2)$&$(\trh,i)$\\
$\rcCp(i)$&$\shseg(\trIn,\shih)$&$(\trIn,i)$\\
$\rcShr(i,b,\mathsf j)$&$\shseg(\trIn,\shih+1)$&$(\trIn,i)$\\
$\rcItem(i,a)$&$\shseg(\trP,2)$ followed by $\shseg(\trIn,\shih+1)$&$(\trIn,i)$\\\bottomrule
\end{tabular}
\end{center}
The \emph{depth} of a class is the length of its string of roles. If the color sequence has more than $k$ entries, a class of depth $k$ is \emph{colored}, and its \emph{color} is the entry number $k$ of the color sequence, counted from $0$. A class is \emph{old at $(\trh,i)$} unless its root class is created at some $(\trh,i')$ with $i'\ge i$. Let $\rcOp(\trh,i)=\rcCp(i)$ for $\trh=\trIn$ and $\rcOp(\trh,i)=\rcNrm(\trh,i)$ otherwise.
\end{definition}

When an unknown term first appears on a track, any table it appears with has the class $\rcEntry$ or $\rcCopy$. A table that is never opened has the class $\rcReal$. The remaining classes belong to the gadgets of one pass: the renamings ($\rcRen$), the normal form ($\rcNrm$), the sharing ($\rcShr$), the posts of its shares ($\rcCp$), and the planted roots ($\rcKey$ at the gates and $\rcItem$ at the inputs). The roots of the class $\rcOp(\trh,i)$ are the last to be opened in the pass.

Because a planted root is used twice, its color sequence has two parts. At a gate, the root's upper vertices are opened in the remainders on its own track, whereas its lower vertices are opened in the induced terms one level down. At an input, its first $d_0$ steps lead to the tables decrypted by the circuit. The passes open only those tables and their descendants.

\begin{lemma}\label{pke-from-three-xors:shift:lem:col}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $\shk$ has the color $(\trh,q)$, then $1\le q\le R$ and the depth of $\shk$ is less than $2R$; if $q<R$, then all children of $\shk$ have the color $(\trh,q+1)$. The number of colored classes is bounded by a function of $\shht$ and $|\qdTy|$.
\item Let $\shk$ have the root class $\rcItem(j,a)$ and the depth $k$. If $k<d_0$, its color is $(\trP,k+2)$. If $k=d_0$ and $\shjh<R$, its color is $(\trIn,\shjh+1)$.
\item The class $\rcKey(\trh,i,a,\trh')$ has the color $(\trh,\shih+1)$ if $\shih<R$, and the classes of depth $R-\shih$ below it have the color $(\trh',2)$.
\item A class that is old at $(\trh,i)$ is old at $(\trh,i')$ for $i'\ge i$, and so are all classes with the same root class.
\end{enumerate}
\end{lemma}
\begin{proof}
In a color sequence, an entry $(\trh,q)$ with $q<R$ is followed by $(\trh,q+1)$; the list $\shseg(\trP,2)$ has $d_0$ entries and $\shseg(\trh,\shih+1)$ has $R-\shih$.
\end{proof}

Unknown terms cannot be cancelled together unless they look alike. A \emph{format} lists the features they must have in common. These are the classes $\shks$ of the vertices opened in this pass, the classes $\shto$ of the vertices waiting for pass $2$, and three grades (for the carriers, the tags and the marks).

\begin{definition}[Formats]\label{pke-from-three-xors:shift:def:format}
Let $\trh\ne\trP$ and $i\le R$. A \emph{format of $(\trh,i)$} is a tuple $\shfm=(\gr,\gr',\delta,\shto,\shks)$ of two maps $\gr,\gr'\colon\{0,\dots,R\}\to\{0,\dots,R\}$, a number $\delta$, a multiset $\shto$ of classes of the color $(\trh,2)$ and a list $\shks=(\shk_j)_{j<|\shks|}$ of classes of the color $(\trh,\shih)$ such that:
\begin{description}
\item[(Mark grade)] $\delta=0$, or $\trh=\trIn$ and $\delta<\max(i,2)$;
\item[(Old antichain)] $\shto+\shks$ is an antichain of classes that are old at $(\trh,i)$;
\item[(Early passes)] if $i\le1$, then $|\shto|\le\sho_i$ and $\shks$ is $(\rcEntry(\trh))$ or $(\rcCopy(\trh))$; if $i=0$, no class in $\shto+\shks$ has the root class $\rcCopy(\trh)$;
\item[(Later passes)] if $i\ge2$, then $\shto$ is empty and $1\le|\shks|\le\sho_i$.
\end{description}
\end{definition}

In all cases $1\le|\shks|\le\sho_i\le\sho$. By Lemma~\ref{pke-from-three-xors:shift:lem:col}(a), the number of formats is bounded by a function of $\shht$ and $|\qdTy|$.

\subsection{The setting}\label{pke-from-three-xors:shift:sec:setting}

A setting collects everything the reduction is built from, namely the two noise designs, a code for each gadget, and two shallow circuits. One circuit computes the selected labels, and the other computes the weak PRF we use to encrypt. A setting in this sense should not be confused with the settings in Definitions~\ref{pke-from-three-xors:quad:def:setting} and~\ref{pke-from-three-xors:uniform:def:setting}.

\begin{definition}[Setting]\label{pke-from-three-xors:shift:def:setting}
A \emph{setting} of height $\shht$ and depth $D$ consists of the following data.
\begin{description}
\item[(Noise data)] A configuration with the numbers of Definition~\ref{pke-from-three-xors:shift:def:num} whose reference labels are $n_R$-universal and whose set system has $d_1>0$ and is given with a filtration of length $\shht+1$ (Definition~\ref{pke-from-three-xors:pads:def:levels}); and noise designs $\blA,\blB$ over it, of the sheets $\nzc$ and $\nzc'$, where $\blA$ has the bound $L_0$ for the levels of noise products. The spaces, index sets and tables of the specification $\blB$ are written with a prime; other objects of Section~\ref{pke-from-three-xors:sec:lanes} keep their notation. Colors, grids, states, noise products and cores are those of $\nzc$ and $\blA$ unless $\blB$ is named; gadgets, keys, aggregates and tables \emph{of the noise factors} are those of Section~\ref{pke-from-three-xors:sec:lanes}.
\item[(Generator data)] A generator family in this set system, of term width $\foc$, with the types $\qdTy$ and components $\qdCmp$, with a choice, for each tuple of a source, a name, a cut and a step, of a term as in (Gen-large) of Definition~\ref{pke-from-three-xors:quad:def:cut}; for each class $\shk$ a source $\fosrc(\shk)$ of the generator family and a region code $\focode(\shk)$.
\item[(Codes)] Region codes $\shrc(\trh,i,j,p)$ and $\shsh(i)$, and staircase data $\shSt_i$ of height $\shht$ with the classes $\rcShr(i,b,\mathsf j)$, the literals $\shce_i(b)$ and the pool $\Own^{\rm st}_i$ (Definition~\ref{pke-from-three-xors:forest:def:stair}), for $\trh\ne\trP$, $i\le R$, $j<\sho$ and bits $p$; factor tools for $\blB$ with $\shht$ stages (Definition~\ref{pke-from-three-xors:lanes:def:tools}). All descent data in them have the filtration of \textup{(Noise data)} and the same three index sets, the first of which is a nonempty set $J$.
\item[(Circuits)] Two layered circuits. The \emph{label circuit} has public bits $Q$, inputs $V\ni v_0$, wires $\mathcal W_0$ and output wires $w_{v,o}$ for $v\in V$, $o\in[\lambda]$; let $\varphi(\rho,c)_v\in\F^{\lambda}$ consist of their values on level $D$. The \emph{pad circuit} has public bits $[\pi]$, inputs $[\lambda]$, wires $\mathcal W_1$ and an output wire $w_*$; let $f(k,P)$ be its value on level $D$ at the key $k\in\F^{\lambda}$ and the evaluation point $P\in\F^{\pi}$. The set $V$ is linearly ordered. The \emph{shape} of the circuits consists of these sets, the order, $v_0$, the output wires and the inputs that the wires read on level $0$.
\item[(Numberings)] Numbers $m_0,\dots,m_R$, the lengths of the strings of unknown terms; an injective map $\shinp\colon V\to I'_{\nzin}$; for all $\trh\ne\trP$ and $i\le R$ an injective map $\shkd$ from the pairs of a format of $(\trh,i)$ and a type to the numbers below $n_K$, where $(\trh,i)$ is omitted from the notation.
\end{description}
\end{definition}

The data (Circuits) can be obtained from a circuit pair of shape $(1,w,g,D)$ in the sense of Definition~\ref{pke-from-three-xors:hint:def:circuits}. We specify which gadget uses which code, in order to show that a union of terms is consistent.

\begin{definition}[Holders]\label{pke-from-three-xors:shift:def:holder}
The \emph{holders} $\shh$, their pools $\Own(\shh)$ and their colors are as follows, with $\trh,i,j,p$ as in \textup{(Codes)}.
\begin{center}
\begin{tabular}{lll}\toprule
holder&pool&color\\\midrule
a colored class $\shk$&$\Own(\fosrc\shk)$ and the literals of $\focode(\shk)$&that of $\shk$\\
$\shrc^\circ(\trh,i,j,p)$&the literals of $\shrc(\trh,i,j,p)$&$(\trh,\shih)$\\
$\pl^\circ(\trh,i)$&the literals of $\pl(\nzc,\trh,i)$&$(\trh,\shih)$\\
$\shsh^\circ(i)$&the literals of $\shsh(i)$&$(\trIn,\shih)$\\
$\shSt^\circ(i)$&$\Own^{\rm st}_i$&$(\trIn,\shih)$\\\bottomrule
\end{tabular}
\end{center}
The members of $\Own(\shh)$ are the \emph{literals of $\shh$}. A literal \emph{shares a source with} $\shh$ if it has the same source as some literal of $\shh$. The holders \emph{at $(\trh,1)$} are the colored classes that are not old at $(\trh,1)$, the holders $\shrc^\circ(\trh,1,j,p)$ and $\pl^\circ(\trh,1)$, and, if $\trh=\trIn$, $\shsh^\circ(1)$ and $\shSt^\circ(1)$. A literal is \emph{late for $\trh$} if it shares a source with $\rcCopy(\trh)$ or with a holder at $(\trh,1)$. The \emph{marks of grade $\delta$} are the literals $\shce_i(0)$ with $i\le R$ and $\shih=\delta$; there are none of grade $0$.

The setting is \emph{well colored} if:
\begin{description}
\item[(Holder color)] the literals of a holder have the color of the holder;
\item[(Distinct sources)] literals of different holders have different sources;
\item[(Source and code)] $\Own(\fosrc\shk)$ and the pool of the literals of $\focode(\shk)$ are non-conflicting for each colored class $\shk$;
\item[(Marks)] each $\shce_i(0)$ is a mark of the palette;
\item[(Cells)] $\cell(\nzc,\trh,i,\shkd(\shfm,t))=\qdcell(\fosrc\rcOp(\trh,i),t)$ for all formats $\shfm$ of $(\trh,i)$ and types $t$.
\end{description}
\end{definition}

The passes $0$ and $1$ share the color $(\trh,1)$. Because a term created at pass $0$ is still present at pass $1$, it must avoid the codes first used there, namely the late literals. We fix a well-colored setting for all that follows.

\begin{lemma}\label{pke-from-three-xors:shift:lem:own}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Literals that conflict have the same source, hence the same color or none. A literal that does not share a source with $\shh$ conflicts with no literal of $\shh$. A node shares a source with no holder.
\item If $\shh\ne\shh'$, then no literal of $\shh$ shares a source with $\shh'$, the two pools are non-conflicting, and no region code has its literals in both. Different colored classes have different sources $\fosrc$.
\item The marks of grade $\delta$ are marks of the palette of the color $(\trIn,\delta)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Use Lemma~\ref{pke-from-three-xors:pads:lem:label}; the color of a literal is that of its source, and nodes have no source. (b) follows from (Distinct sources) and (a); region codes have literals, as there are chunks (Definition~\ref{pke-from-three-xors:rows:def:data}); and if $\fosrc\shk=\fosrc\shk'$, then $\qdcell(\fosrc\shk,t)$ is a literal of both classes. (c) follows from (Holder color) and (Marks), since $\shce_i(0)$ is a literal of $\shSt^\circ(i)$.
\end{proof}

\subsection{Juntas and ciphertexts}\label{pke-from-three-xors:shift:sec:sel}

A table selected by the hidden bits becomes the value of a wire in the following way. As in a garbled gate~\cite{Yao86}, the reduction considers every value $b$ of the few relevant bits. It takes the table that $b$ would select and encrypts it under the input labels $Y_{v,b_v}$. For each $b$, a circuit recomputes the selected labels from $c$. If $b$ agrees with $c$, the circuit decrypts; otherwise it outputs $0$.

\begin{definition}[Juntas]\label{pke-from-three-xors:shift:def:sel}
A \emph{junta} $\shs$ is a function $\F^S\to\F$ on a set $S=S_\shs\subseteq V$, its \emph{support}, which is part of the data; it is a \emph{$q$-junta} if $|S|\le q$. For $c\in\F^V$ put $\shs(c)=\shs(c|_S)$. Let $\shbit_v$ be the junta on $\{v\}$ with the value $c_v$, and let $\shboth(\shs,e,\shs',e')$ be the junta on $S_\shs\cup S_{\shs'}$ with the value $[\shs(c)=e]\,[\shs'(c)=e']$, for bits $e,e'$. If $S=\{v_1<\dots<v_k\}$ and $k\le n_V$, we identify $b\in\F^S$ with $(b_{v_1},\dots,b_{v_k},0,\dots,0)\in\F^{n_V}$.
\end{definition}

\begin{construction}[Decryption circuit]\label{pke-from-three-xors:shift:con:slot}
Let $S=\{v_1<\dots<v_k\}\subseteq V$, $k\le n_V$, and $b\in\F^S$. The layered circuit $\shdec(S,b)$ has the public bits $Q\sqcup([n_V]\times[\pi])\sqcup\{*\}$, whose values are written $(\rho,(P_\nu)_{\nu\in[n_V]},\shct)$, the inputs $V$, and the set $\mathcal W$ of the wires $\shob{lab}(w)$ $(w\in\mathcal W_0)$, $\shob{pad}(\nu,w)$ $(\nu\in[n_V],w\in\mathcal W_1)$, $\shob{in}(\nu)$ $(\nu\in[n_V])$, $\shob{sel}$ and $\shob{stop}$.

On level $0$, $\shob{lab}(w)$ reads the input of $w$, $\shob{in}(\nu)$ reads $v_\nu$ for $\nu\le k$, and all other wires read $v_0$. The values on level $e+1$ are formed from those on level $e$ as follows; if no rule applies to a wire and $e$, the wire keeps its value.
\begin{itemize}
\item The wires $\shob{lab}(w)$ follow the label circuit.
\item Let $\nu\le k$. For $e=D$, $\shob{pad}(\nu,w)$ takes the value of $\shob{lab}(w_{v_\nu,o})$, where $o$ is the input of $w$. For $D<e\le2D$, the wires $\shob{pad}(\nu,w)$ follow the pad circuit from level $e-D-1$ to level $e-D$, with the public bits $P_\nu$.
\item $\shob{sel}$ takes the value $1$ for $e=0$ and $(1+b_{v_e})\,\shob{sel}+\shob{sel}\cdot\shob{in}(e)$ for $1\le e\le k$.
\item $\shob{stop}$ takes the value $\shct\cdot\shob{sel}+\sum_{\nu\le k}\shob{sel}\cdot\shob{pad}(\nu,w_*)$.
\end{itemize}
The set $\mathcal W$ does not depend on $(S,b)$, and the inputs of the wires depend on $S$ and the shape only.
\end{construction}

\begin{lemma}\label{pke-from-three-xors:shift:lem:slot}
Let $\rho,c$ consist of bits and $P,\shct$ of tables. The value of $\shob{stop}$ on level $E$ is $[b=c|_S]\,\bigl(\shct+\sum_{\nu\le k}f(\varphi(\rho,c)_{v_\nu},P_\nu)\bigr)$, where $f$ is applied at each point.
\end{lemma}
\begin{proof}
On level $D+1$ the wire $\shob{pad}(\nu,w)$ has as its value the bit of the input label $\varphi(\rho,c)_{v_\nu}$ that $w$ reads, so $\shob{pad}(\nu,w_*)$ has the value $f(\varphi(\rho,c)_{v_\nu},P_\nu)$ from level $2D+1$ on. From level $k+1$ on, $\shob{sel}$ has the value $\prod_{v\in S}(1+b_v+c_v)=[b=c|_S]$. Both levels are at most $E-1$.
\end{proof}

\subsection{Batches, wires, roots and unknown terms}\label{pke-from-three-xors:shift:sec:obj}

Being part of the scheme, the spaces of the aggregates must not depend on keys, tables or hidden bits. For this reason we list every possible form of an unknown term and build gadgets for all of them. If a term does not occur, its datum is $0$.

Which forms can occur depends on windows, windows depend on names, and names must be different for all the forms that occur. We avoid this circularity by first listing \emph{raw} objects, without any conditions on windows. In the next subsection we name them all and then keep those that are \emph{valid}.

\begin{definition}[Batches]\label{pke-from-three-xors:shift:def:use}
A \emph{batch} is a tuple $\shu=(\trh,\shlev,i,\sigma,\shid,\shfm)$ of a track-level pair $(\trh,\shlev)$, a \emph{pass} $i\le R$, a frame pair $\sigma$ whose two frames are different if and only if $i=0$, a number $\shid<n_I$ and a format $\shfm=(\gr,\gr',\delta,\shto,\shks)$ of $(\trh,i)$. This notation for the parts of $\shu$ is used whenever a batch is fixed. A grid \emph{fits $\shid$} if it fits the reference label with this number.
\begin{itemize}[nosep]
\item For a type $t$ let $\shplane(\shu,t)=(\trh,\shlev,i,\sigma,\shkd(\shfm,t),\shid)$.
\item A \emph{key core} of $(\shu,t,a)$ is a core of the noise factor $(\shplane(\shu,t),a)$ which, if $i=0$, contains no literal that is late for $\trh$.
\item A \emph{carrier of $\shu$ of term width $m$} is a state of $\sigma$ if $i\le1$; if $i\ge2$, it is a content of $\trh$ of pass $i$ that has term width $m$, fits $\shid$ and has the grades $\gr$.
\item For $i\le1$ and a class $\shk$ of the color $(\trh,1)$, an \emph{entry literal for $(\trh,i,\shk)$} is a literal whose color has a track above $\trh$, or, if $i=1$, a literal of the color $(\trh,1)$ that shares a source neither with $\shk$ nor with a holder at $(\trh,1)$.
\end{itemize}
\end{definition}

\paragraph{Unknowns.} An unknown term is attached to an \emph{unknown}. The unknowns of $(\trIn,0,i)$, $i\le R+1$, are the $2^{i+2}$-juntas. For the other track-level pairs, the unknowns are pairs of wires (Definition~\ref{pke-from-three-xors:shift:def:wire}), where wires are defined from objects of the track $\trIn$. Accordingly, we apply the definition below first to $\trIn$ and, after Definition~\ref{pke-from-three-xors:shift:def:wire}, to the other tracks.

\begin{definition}[Bins, plantings, terminals]\label{pke-from-three-xors:shift:def:account}
A \emph{raw bin} of a batch $\shu$ is a pair $\shy=(Y,\shpay)$ of a carrier of $\shu$ of term width $W(\trh,i)$ and an unknown of $(\trh,\shlev,i)$. A \emph{raw planting} is a tuple $\shx=(\shu,t,\shy,a,K)$ of a batch, a type, a raw bin of $\shu$, a side and a key core of $(\shu,t,a)$; it has the track, level and pass of $\shu$. A raw planting of the track $\trIn$ is an \emph{item}, and the unknown of its bin is its junta $\shs_\shx$. A \emph{raw terminal} is a tuple $\shf=(\trh,\shlev,\shpay,g,x)$ of a track-level pair, an unknown of $(\trh,\shlev,R+1)$, a frame and a final content of $\trh$ of term width $\shWo(\trh,R+1)$.
\end{definition}

We describe the circuit next. An item has two trees, and its junta selects one. In the selected tree, the circuit decrypts the vertices of depth $d_0$ and computes the vertices above them using the formula of the quadratic generator. Every table it decrypts is indexed by a \emph{leaf}. Two further kinds of leaves are included because Section~\ref{pke-from-three-xors:sec:lanes} requires wires for the sinks at the inputs and for its own selected candidates.

\begin{definition}[Leaves, wires, unknowns]\label{pke-from-three-xors:shift:def:wire}
The \emph{leaves} $\shl$, with their juntas $\shs_\shl$, are
\[
\shob{tree}(\shx,\gamma)\ \text{ with }\shs_\shx,\qquad\shob{fin}(\shf)\ \text{ with the unknown of }\shf,\qquad\shob{nfac}(\lni,\lny,a)\ \text{ with }\shbit_v,
\]
where $\shx$ is an item and $\gamma$ a path of length $d_0$; $\shf$ is a raw terminal of the track $\trIn$; $\lni$ is an input name of $\blB$ with the position $v\in V$ (Definition~\ref{pke-from-three-xors:lanes:def:data}), $\lny$ a node pair for $J$ (Section~\ref{pke-from-three-xors:sec:lanes}) and $a$ a side. All $\shs_\shl$ are $n_V$-juntas; put $S_\shl=S_{\shs_\shl}$. Ciphertexts are indexed by the \emph{pairs} $\shq=(\shl,b)$ of a leaf $\shl$ and $b\in\F^{S_\shl}$; the symbol $\shq$ is reserved for these.

The \emph{wires} $\shw$ are
\[
\shob{node}(\shx,\gamma)\ \text{ of level }L_0-|\gamma|,\qquad\shob{leaf}(\shl)\ \text{ of level }E+1,\qquad\shob{gate}(\shq,e,w)\ \text{ of level }e,
\]
for items $\shx$, paths with $|\gamma|<d_0$, leaves $\shl$, pairs $\shq$, numbers $e\le E$ and $w\in\mathcal W$. For $|\gamma|\le d_0$ the \emph{tree wire} $\shtw(\shx,\gamma)$ is $\shob{node}(\shx,\gamma)$ if $|\gamma|<d_0$ and $\shob{leaf}(\shob{tree}(\shx,\gamma))$ otherwise; its level is $L_0-|\gamma|$. A \emph{tree gate} is a wire $\shob{gate}((\shl,b),e,w)$ whose leaf has the form $\shob{tree}(\shx,\gamma)$.

The \emph{edges} $\she$ are $\shob{one}(\fost)$ for steps $\fost$ of the role $\foX$, $\shob{two}(\fost,\fost')$ for steps of the roles $(t,0),(t,1)$ of one type $t$, $\shob{vec}(b)$ for $b\in\F^{n_V}$, and $\shob{mul}(w',w'')$ for $w',w''\in\mathcal W\sqcup\{1\}$. The following pairs of a wire and an edge are \emph{proper} and have the \emph{tails} shown, with $\shob{gate}(\shq,e,1)=1$; for all other pairs both tails are $1$.
\begin{center}
\begin{tabular}{llll}\toprule
$\shw$&$\she$&$\shtail_0(\shw,\she)$&$\shtail_1(\shw,\she)$\\\midrule
$\shob{node}(\shx,\gamma)$&$\shob{one}(\fost)$&$\shtw(\shx,\gamma\fost)$&$1$\\
$\shob{node}(\shx,\gamma)$&$\shob{two}(\fost,\fost')$&$\shtw(\shx,\gamma\fost)$&$\shtw(\shx,\gamma\fost')$\\
$\shob{leaf}(\shl)$&$\shob{vec}(b)$, $b\in\F^{S_\shl}$&$\shob{gate}((\shl,b),E,\shob{stop})$&$1$\\
$\shob{gate}(\shq,e+1,w)$&$\shob{mul}(w',w'')$&$\shob{gate}(\shq,e,w')$&$\shob{gate}(\shq,e,w'')$\\\bottomrule
\end{tabular}
\end{center}
For a wire $\shw=\shob{gate}((\shl,b),0,w)$ let $\shbit(\shw)\in V$ be the input of $w$ in $\shdec(S_\shl,b)$. For all $i\le R+1$:
\begin{itemize}[nosep]
\item the unknowns of $(\trG_p,\shlev,i)$ are the pairs $(\shw_0,\shw_1)$ in which each entry is $1$ or a tree gate of level $\shlev-1$;
\item the unknowns of $(\trTr_{j,p},\shlev,i)$ are the pairs $(\shw_0,\shw_1)$ in which $\shw_0$ is a tree wire $\shtw(\shx,\gamma\fost)$ with a last step of a role $\foX$ or $(t,0)$, and $\shw_1$ is $1$ or a tree wire $\shtw(\shx',\gamma'\fost')$ with a last step of a role $(t',1)$, where the wires have the level $\shlev-1$ and the items $\shx,\shx'$ have the pass $j$.
\end{itemize}
\end{definition}

For $i\le R$, an unknown of $(\trh,\shlev,i)$ is an unknown of $(\trh,\shlev,i+1)$. Because products of tables planted for different bins must also be cancelled, the two entries of a pair are not required to belong to the same item.

In what follows, an unknown term is a tuple describing which polynomials $A\prod_j\fox{\upsilon_j}$ may be attached to its unknown. The $\upsilon_j$ are the vertices opened by the term's pass. Their windows contain the set of a carrier $Y$. The rest of the polynomial is the \emph{datum} $A$. The datum's symbols have larger windows, and the windows of its coefficients are larger still (Definition~\ref{pke-from-three-xors:shift:def:pay}). The gadgets of a pass have their own roots, whose descendants appear in the unknown terms of the next pass. Hence unknown terms and roots are defined together, by recursion on the pass.

\begin{definition}[Headers, roots, unknown terms]\label{pke-from-three-xors:shift:def:raw}
A \emph{raw header} is a tuple $(\shu,\shpay,Y,\shxo,\beta,\mu)$ of a batch, an unknown of $(\trh,\shlev,i)$, a carrier of $\shu$ of term width $\shWo(\trh,i)$, a grid and two terms such that $\mu$ is a $(\text{marks of grade }\delta,\shWo_i)$-term and
\begin{itemize}[nosep]
\item if $i\le1$, then $\shxo$ is a filter of $\trh$ at $i$ of term width $\shWo(\trh,i)$ that fits $\shid$, and $\beta$ is an $(\Own,\shWo_i)$-term for the pool $\Own$ of the entry literals for $(\trh,i,\shk_0)$;
\item if $i\ge2$, then $\shxo=Y\setminus \trh$ and $\beta=\mu$.
\end{itemize}
A carrier $Y'$ of $\shu$ of term width $W(\trh,i)$ is \emph{near} the header if $i\le1$ and $Y'=Y$, or $i\ge2$, $\set{Y'}\subseteq\set Y$ and $\set{Y'\setminus \trh}\subseteq\set{Y\setminus \trh}$.

For a batch $\shu$ and $j<|\shks|$, the \emph{pool of $(\shu,j)$} is the union of the sets $\Own(\fosrc\shk)$ for $\shk=\shk_j,\rcRen(\trh,i,j,0),\rcRen(\trh,i,j,1)$ and of the literals of $\focode(\shk_j),\shrc(\trh,i,j,0),\shrc(\trh,i,j,1)$. The symbols, shares and pieces \emph{of pass $i$} are the members of the sets $\foSy^\top$, $\rwSh$, $\foCp(z)$ of Theorem~\ref{pke-from-three-xors:forest:thm:share}(a) for $\shSt_i$, the set $I$ of the terms of at most $n_c$ literals and $I'=\foNd$.

The \emph{raw base roots} and their root classes are:
\begin{center}
\begin{tabular}{lp{0.46\textwidth}l}\toprule
root&range&root class\\\midrule
$\rcCell(l,\shV,o)$&$l$ a noise factor of $\blA$, $\shV$ one of the symbols $\spB(l),\spQ(l,\nzin),\spQ(l,\nzed),\spL(l)$, $o$ a window index of $\shV$&$\rcEntry(\trh')$ or $\rcReal$\\
$\rcReal(g,o)$&$g\ne g_*$, $o$ a window index of $\spM(g)$&$\rcReal$\\
$\rcCopy(\trh,g,o)$&$\trh\ne\trP$, and $g,o$ as in the previous line&$\rcCopy(\trh)$\\
$\rcShift(o)$&$o$ a window index of $\spP$&$\rcEntry(\trIn)$\\
$\rcLink(\lnv,\lny,e)$&$\lnv$ a helper name of $\blB$, $\lny$ a node pair, $e\in\F\sqcup\{*\}$&$\rcEntry(\trIn)$\\
$\rcKey(\shx,e)$&$\shx$ an item of pass $i$ and side $a$, $e\in\F$&$\rcItem(i,a)$\\
$\rcKey(\shx,0)$&$\shx=(\shu,t,\shy,a,K)$ a raw planting, $\trh\ne\trIn$&$\rcKey(\trh,i,a,\trh')$\\
$\rcShr(\shu,t,\shy,\shsy)$&$\trh=\trIn$, $\shy$ a raw bin of $\shu$, $\shsy$ a symbol of pass $i$&the class of $\shsy$\\
$\rcCp(\shu,t,\shy,z,\psi)$&$\trh=\trIn$, $\shy$ a raw bin of $\shu$, $z$ a share of pass $i$, $\psi\in\foCp(z)$&$\rcCp(i)$\\\bottomrule
\end{tabular}
\end{center}
Here $\trh'$ is the track of $\shbelow(\trh,\shlev,i)$ for the track, level and pass of the noise product of $l$, or of $\shu$; a root $\rcCell(l,\cdot,\cdot)$ has the class $\rcReal$ if the track and level of its noise product do not form one of the track-level pairs. There are two further kinds of roots, $\rcRen(\shu,j,\dots)$ and $\rcNrm(\shd,\dots)$, defined below. The roots $\rcKey,\rcShr,\rcCp,\rcRen,\rcNrm$ \emph{belong to} the batch of their first entry $\shx$, $\shu$ or $\shd$.

For a track-level pair $(\trh,\shlev)$ and $i\le R+1$, the roots \emph{admitted by $(\trh,\shlev,i)$} are
\begin{description}[nosep]
\item[(Entry roots)] the roots $\rcCell(l,\cdot,\cdot)$ whose noise product has a track-level pair $(\trh'',\shlev'')$ and a pass $i''$ with $\shbelow(\trh'',\shlev'',i'')=(\trh,\shlev)$; the roots $\rcCopy(\trh,\cdot,\cdot)$; and, if $\trh=\trIn$, the roots $\rcShift$ and $\rcLink$;
\item[(Key roots)] the roots $\rcKey(\shx,0)$ of raw plantings with a track $\trh''\ne\trIn$, a level $\shlev''$ and a pass $i''$ such that $\shbelow(\trh'',\shlev'',i'')=(\trh,\shlev)$;
\item[(Earlier passes)] the roots that belong to a batch of the track-level pair $(\trh,\shlev)$ and a pass less than $i$.
\end{description}

Let $\shRt^{\rm raw}_0$ be the set of the raw base roots. A \emph{raw unknown term} of pass $i\le R$ is a raw header with a batch $\shu$ of pass $i$ together with a list $\shvs=(\upsilon_j)_{j<|\shks|}$ of vertices, its \emph{open vertices}, such that $\upsilon_j$ has the class $\shk_j$ and a root in $\shRt^{\rm raw}_i$ that is admitted by $(\trh,\shlev,i)$. The set $\shRt^{\rm raw}_{i+1}$ arises from $\shRt^{\rm raw}_i$ by adding, for all raw unknown terms $\shd$ of pass $i$, with batch $\shu$,
\begin{itemize}[nosep]
\item the roots $\rcRen(\shu,j,\upsilon_j,\fostr,b,t,\foh)$ of the class $\rcRen(\trh,i,j,|\fostr|\bmod2)$, for $j<|\shks|$, bit strings $\fostr$ with $|\fostr|<m_i$, bits $b$, types $t$ and $\foh\in\foHc$ (Section~\ref{pke-from-three-xors:forest:sec:ren});
\item the roots $\rcNrm(\shd,\fot,Y',(\theta_j,\foh_j)_{j<|\shks|})$ of the class $\rcNrm(\trh,i)$, for choices $\fot=(t_j)_j$ (Definition~\ref{pke-from-three-xors:forest:def:norm}), carriers $Y'$ near the header of $\shd$, $(\text{pool of }(\shu,j),3\foc+6)$-terms $\theta_j$, and $\foh_j\in\foHc$.
\end{itemize}
The \emph{raw roots} are the members of $\shRt^{\rm raw}_{R+1}$. The parts of an unknown term are written with the index $\shd$ if necessary, and $B_\shd=\set{\shxo}\cap\set\beta$, $\Gamma_\shd=\set{\shxo}\cap\set\mu$.
\end{definition}

It follows from Section~\ref{pke-from-three-xors:noise:sec:count} and induction on the pass that all these sets are finite. Indeed, a class in $\shks$ fixes the length of the path of $\upsilon_j$.

\subsection{Names, windows and tags}\label{pke-from-three-xors:shift:sec:win}

Every raw object now gets a name, which determines its window. We discard an object if its window does not fit. The roots that remain form the forest.

\begin{definition}[Naming]\label{pke-from-three-xors:shift:def:naming}
A vertex $(r,\gamma)$ with a raw root is \emph{named} if $|\gamma|\le\shdp$, and $|\gamma|\ge d_0$ in case the root class is $\rcItem(\cdot,\cdot)$. A \emph{naming} consists of one name that is given to all vertices that are not named, and of injective maps
\begin{itemize}[nosep]
\item $\fonm$ from the named vertices, and $\fonm'$ from the pairs of a named vertex and a bit string of length at most $\max_im_i$, to $\mathcal H^{\mathcal A}$;
\item $\shwd$ from the raw unknown terms of pass $i$ to the bit strings of length $m_i$, for each $i\le R$;
\item $\shix$ from the set of the unknowns of all $(\trh,\shlev,R)$ to $I_{\rm cof}$;
\item for each batch $\shu$ of the track $\trIn$, $\shtg$ from the raw bins of $\shu$ to $\mathcal H^{\mathcal A}$, and the two maps to names in Construction~\ref{pke-from-three-xors:forest:con:stair} for the raw bins of $\shu$ as origins and the index sets of the pass of $\shu$.
\end{itemize}
\end{definition}

Fix a naming. We know from Lemma~\ref{pke-from-three-xors:shift:lem:col}(a), (b) that the open vertices of raw unknown terms are named. The windows of the planted tables are formed from the two halves determined by the name of a bin in a noise product. The gadgets of a batch are designed to have their last opening cut along these halves.

\begin{definition}[Cuts and windows]\label{pke-from-three-xors:shift:def:win}
Let $\shu$ be a batch and $\shy=(Y,\shpay)$ a raw bin of $\shu$. Put $\shname(\shu,t,\shy)=(\shplane(\shu,t),Y,\shix(\shpay))$ and $\nzz_\shy=\enc_2\shname(\shu,t,\shy)$, which is defined by Lemma~\ref{pke-from-three-xors:shift:lem:plane} and does not depend on $t$. The cuts for the noise product and for the normal form are
\[
\shPC(\shu,\shy)=S^+_{\pl(\nzc,\trh,i)}(\nzz_\shy),\qquad\shNC(\shu,\shy)=\begin{cases}S^+_{\shsh(i)}(\shtg\shy)&\text{if }\trh=\trIn,\\\shPC(\shu,\shy)&\text{otherwise.}\end{cases}
\]
For a raw planting $\shx=(\shu,t,\shy,a,K)$ let $\shwing(\shx)=\set Y\cup(\set K\cap\shPC(\shu,\shy)^{(a)})$ and $\zeta(\shx)=\zeta_a(\nzz_\shy,K)$; these are the set $w(d)$ and the term $\zeta(d)$ of Definition~\ref{pke-from-three-xors:noise:def:plane} for $d=(\shname(\shu,t,\shy),a,K,\mathbf 0)$.

For $j<|\shks|$ let $\shREN(\shu,j)$ be the sets of a renaming (Definition~\ref{pke-from-three-xors:forest:def:rensets}) along strings of at most $m_i$ bits, for named vertices $\upsilon$ as subjects, with the source $\fosrc\shk_j$, the code $\focode\shk_j$ and the names $\fonm\upsilon$ in the phase $\bullet$, and the sources $\fosrc\rcRen(\trh,i,j,p)$, the codes $\shrc(\trh,i,j,p)$ and the names $\fonm'(\upsilon,\fostr)$ in the phases $p=0,1$. Its sets are written $\focut^j$, $\foL^j$, and its pool is the pool of $(\shu,j)$.

Let $\trh=\trIn$ and $\qdso_i=\fosrc\rcNrm(\trIn,i)$. A \emph{left literal} for $(i,t)$ is the literal $\qdcell(\qdso_i,t)$, or a literal of the color $(\trIn,\shih)$ that shares a source with none of $\rcNrm(\trIn,i)$, $\shsh^\circ(i)$, $\shSt^\circ(i)$ and, if $i=0$, is not late for $\trIn$. For terms $K$ of at most $n_c$ literals and $\fom\in\foNd$ put
\[
\alpha_t(\shy,K)=\set Y\cup(\set K\setminus\shNC(\shu,\shy)),\qquad\beta_t(\shy,\fom)=\set Y\cup(\set{\foco(\qdso_i,t,\fom)}\cap\shNC(\shu,\shy)),
\]
except that $\alpha_t(\shy,K)=X$ if $K$ is not a $(\text{left literals for }(i,t),n_c)$-term. Let $\shSH(\shu,t)$ be the symbolic sharing of Construction~\ref{pke-from-three-xors:forest:con:stair} for $\shSt_i$ with the raw bins of $\shu$ as origins, the windows $\alpha_t,\beta_t$ and the names of the naming.

The windows and prescribed cuts of the raw roots are defined by recursion along the sets $\shRt^{\rm raw}_i$; windows of vertices are then given by Definition~\ref{pke-from-three-xors:forest:def:forest}.
\begin{center}
\begin{tabular}{@{}lp{0.46\textwidth}l@{}}\toprule
root&window&prescribed cut\\\midrule
$\rcCell,\rcReal,\rcCopy,\rcShift$&the window of $o$ in the space $\shV$, $\spM(g)$, $\spM(g)$, $\spP$, respectively&none\\
$\rcLink(\lnv,\lny,e)$&$w_0(\lnv,\lny)$ in $\blB$&none\\
$\rcKey(\shx,e)$&$\shwing(\shx)$&none\\
$\rcShr(\shu,t,\shy,\shsy)$&the window of the symbol $\shsy$ of $\shy$ in $\shSH(\shu,t)$&none\\
$\rcCp(\shu,t,\shy,z,\psi)$&the window $F(\shy,z,\psi)$ in $\shSH(\shu,t)$&$\shPC(\shu,\shy)$\\
$\rcRen(\shu,j,\upsilon,\fostr,b,t,\foh)$&$\fowin\upsilon\cup\foL^j(\upsilon,\fostr,t,\foh)$&$\focut^j(\upsilon,\fostr b)$\\
$\rcNrm(\shd,\fot,Y',(\theta_j,\foh_j))$&$\set{Y'}\cup(B_\shd\cap\bigcap_jL_j)$, where $L_j=\set{\theta_j}$ if $t_j=-$ and $L_j=\foL^j(\upsilon_j,\shwd\shd,t_j,\foh_j)$ otherwise&$\shNC(\shu,(Y',\shpay_\shd))$\\\bottomrule
\end{tabular}
\end{center}
For an item $\shx$ write $\shx^e\gamma$ for the vertex $(\rcKey(\shx,e),\gamma)$. The windows of the leaves are $\fowin\shob{tree}(\shx,\gamma)=\fowin(\shx^0\gamma)$, $\fowin\shob{fin}(\shf)=\set x$ for the content $x$ of $\shf$, and $\fowin\shob{nfac}(\lni,\lny,a)=w_a(\lni,\lny)$. The windows of the wires are $\fowin\shob{node}(\shx,\gamma)=\fowin(\shx^0\gamma)$, $\fowin\shob{leaf}(\shl)=\fowin\shob{gate}((\shl,b),e,w)=\fowin\shl$ for $e\ge1$, and $X$ on level $0$. Put $\fowin1=X$, $\fowin(\shw_0,\shw_1)=\fowin\shw_0\cap\fowin\shw_1$, and $\fowin\shs=X$ for a junta.
\end{definition}

A planted table is the value of a wire times a table that is blind to $\shwing(\shx)$. The product has to lie in $\spL(l)$, and the windows of that space have short descriptions. Therefore we need a short description of a set inside the window of the wire. That description will be the wire's tag.

\begin{definition}[Tags]\label{pke-from-three-xors:shift:def:tag}
Let $\shx$ be an item of pass $i$ with the carrier $Y$. Put $\shtag(\shx)=\push(Y^\circ,\trIn,\zeta(\shx),0)$ with $Y^\circ=Y$ if $i\ge2$ and $Y^\circ=\mathbf 0$ if $i\le1$. For a path $\gamma=\fost_2\fost_3\cdots\fost_R$ of length $d_0$ let $\shlist(\shx,\gamma)$ be the grid with the grades $0$ and a single list, of the track $\trP$ and the pass $R+1$, whose term of index $q\in\{2,\dots,R\}$ is the term chosen in \textup{(Generator data)} for the step $\fost_q$ and the source, name and cut of the vertex $\shx^0\fost_2\cdots\fost_{q-1}$; all other terms are empty.

The \emph{tag} of a tree wire $\shtw(\shx,\gamma')$, $|\gamma'|\le d_0$, is $\shtag(\shx)$, the tag of a tree gate of level $\ge1$ with the leaf $\shob{tree}(\shx,\gamma)$ is $\shlist(\shx,\gamma)$, and tree gates of level $0$ and the symbol $1$ have the tag $\mathbf 0$. For an unknown let $\shtag_a(\shpay)$ be the tag of $\shw_a$ if $\shpay=(\shw_0,\shw_1)$, and $\mathbf 0$ if $\shpay$ is a junta. The unknown is \emph{tagged $(\shid,\gr')$} if for both $a$ the grid $\shtag_a(\shpay)$ fits $\shid$ and either has no list of $\trIn$ or has the grades $\gr'$.
\end{definition}

\begin{definition}[Valid objects]\label{pke-from-three-xors:shift:def:valid}
A raw bin $(Y,\shpay)$ of $\shu$, or a raw header $(\shu,\shpay,Y,\dots)$, is \emph{valid} if $\shpay$ is tagged $(\shid,\gr')$ and, in case $i\le1$, $\set Y\subseteq\fowin\shpay$. A raw planting is valid if its bin is. A raw terminal is valid if there are $\shid<n_I$ and $\gr'$ such that its content fits $\shid$ and its unknown is tagged $(\shid,\gr')$.

Let $\shRt_0$ be the set of the raw base roots except the $\rcKey(\shx,0)$ with a planting that is not valid. A raw unknown term of pass $i$ is valid if its header is valid and each $\upsilon_j$ has its root in $\shRt_i$ and satisfies $\set Y\subseteq\fowin\upsilon_j$. The set $\shRt_{i+1}$ arises from $\shRt_i$ by adding the roots $\rcRen$ and $\rcNrm$ of Definition~\ref{pke-from-three-xors:shift:def:raw} for the valid unknown terms of pass $i$. The valid roots are the members of $\shRt_{R+1}$.

From now on bins, plantings, headers, terminals, unknown terms and roots are valid unless they are called raw. A \emph{sink} is a terminal whose track is $\trIn$ or $\trG_p$.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:shift:lem:valid}
All raw bins, plantings, headers and terminals of the track $\trIn$ are valid. If $Y'$ is near a header $(\shu,\shpay,Y,\dots)$, then $(Y',\shpay)$ is a bin of $\shu$ and $\set{Y'}\subseteq\set Y$; the carrier $Y$ itself is near the header.
\end{lemma}
\begin{proof}
A junta has the window $X$ and the tags $\mathbf 0$, which fit every label. A final content is an output grid, so it fits a reference label by Lemmas~\ref{pke-from-three-xors:noise:lem:grid}(a), \ref{pke-from-three-xors:noise:lem:shape}(d) and~\ref{pke-from-three-xors:noise:lem:ids}(b). The remaining claims follow from the definitions and from $\shWo(\trh,i)\le W(\trh,i)$.
\end{proof}

\begin{definition}[The forest]\label{pke-from-three-xors:shift:def:forest}
Let $\shF$ be the forest of the valid roots with the classes, windows, cuts, sources, codes and names given above, and $\foPoly$ the ring of polynomials in its vertices. \emph{Keys} $\rwk$ are keys of depth $\shdp$ of all roots, and $\ev=\ev_\rwk$ is the evaluation that they define. For a track-level pair $(\trh,\shlev)$ and $i\le R+1$ let $\shAdm(\trh,\shlev,i)$ be the ring of the polynomials that read only vertices whose roots lie in $\shRt_i$ and are admitted by $(\trh,\shlev,i)$.
\end{definition}

\begin{lemma}[Roots]\label{pke-from-three-xors:shift:lem:root}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Every raw root whose class is not of the form $\rcItem(\cdot,\cdot)$ is named. The open vertices of raw unknown terms are named and have depth less than $\shdp$.
\item If an open vertex of a raw unknown term is a root, it has no prescribed cut.
\item Let $r$ be admitted by $(\trh,\shlev,i)$. Then the class of $r$ is old at $(\trh,i)$, and $r$ is admitted by $(\trh,\shlev,i+1)$ if $i\le R$. The roots in the item \textup{(Entry roots)} of Definition~\ref{pke-from-three-xors:shift:def:raw} have the class $\rcEntry(\trh)$ or $\rcCopy(\trh)$.
\item $\shAdm(\trh,\shlev,i)\subseteq\shAdm(\trh,\shlev,i+1)$ for $i\le R$, and these rings are closed under all substitutions $\foEx_d$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Use Lemma~\ref{pke-from-three-xors:shift:lem:col}(a), (b).

(b) Roots with a prescribed cut have a class $\rcRen$, $\rcNrm$ or $\rcCp$ that is created at some $(\trh',i')$ and has the color $(\trh',\max(i',1))$. For $i\le1$ such a class is not in $\shks$ by (Early passes). For $i\ge2$ the color $(\trh,i)$ forces $(\trh',i')=(\trh,i)$, so the class is not old at $(\trh,i)$, contradicting (Old antichain).

(c) The classes in (Entry roots) are not created at any pass. Those in (Key roots) are created at $(\trh'',i'')$ with $\trh''\ne \trh$ by Lemma~\ref{pke-from-three-xors:shift:lem:storey}. Those in (Earlier passes) are created at $(\trh,i')$ with $i'<i$.

(d) follows from (c) and Lemma~\ref{pke-from-three-xors:forest:lem:expand}(c).
\end{proof}

\begin{lemma}[Noise products]\label{pke-from-three-xors:shift:lem:plane}
The map $(\shu,t)\mapsto\shplane(\shu,t)$ is injective, with values in the noise products of $\blA$. For a raw bin $\shy$ of $\shu$, $\shname(\shu,t,\shy)$ is a name of $\shplane(\shu,t)$, and $\shy\mapsto \nzz_\shy$ is injective on the raw bins of $\shu$.
\end{lemma}
\begin{proof}
The maps $\shkd$ and $\shix$ are injective, a carrier of $\shu$ of term width $W(\trh,i)$ is a carrier of the noise product, and $\enc_2$ is injective on the names of a noise product.
\end{proof}

\begin{lemma}[Equal windows of the two trees]\label{pke-from-three-xors:shift:lem:twin}
$\fowin(\shx^1\gamma)=\fowin(\shx^0\gamma)\supseteq\shwing(\shx)$ for all items $\shx$ and paths with $|\gamma|\le d_0$.
\end{lemma}
\begin{proof}
The two roots have the same class and window and no prescribed cut, and all vertices of depth less than $d_0$ below them have the same name. Use induction on $|\gamma|$.
\end{proof}

\begin{lemma}[Wires]\label{pke-from-three-xors:shift:lem:wire}
The wires and edges with the maps level, $\fowin$, $\shbit$, $\shtail_a$ form a wire system over $V$ (Definition~\ref{pke-from-three-xors:lanes:def:wires}). We have $\fowin\shtw(\shx,\gamma)=\fowin(\shx^0\gamma)$. If $\shw$ has level at most $E+1$, then $|\lndesc(\shw)|\le2^{n_V}(E+1)|\mathcal W|+1$.
\end{lemma}
\begin{proof}
In each line of the table of tails the level drops by one, and the window stays the same, grows along a path, or becomes $X$. A wire of level at most $E+1$ is $\shob{leaf}(\shl)$ or $\shob{gate}((\shl,b),e,w)$, and its tails are $1$ or gates with the same leaf.
\end{proof}

\begin{lemma}[Tags]\label{pke-from-three-xors:shift:lem:tag}
Let $\shx$ be an item of pass $i$ and $\gamma$ a path of length $d_0$.
\begin{enumerate}[label=(\alph*)]
\item $\shtag(\shx)$ is a tag of stage $i$ of term width $W(\trIn,i)+\Upsilon$, it fits a reference label, and $\set{\shtag(\shx)}\subseteq\shwing(\shx)$.
\item $\shlist(\shx,\gamma)$ is a filter of $\trG_p$ at $i'$ of term width $\foc$ for all $p,i'$, it fits a reference label, and its set lies in $\fowin(\shx^0\gamma)$.
\item Let $\shpay$ be an unknown of $(\trh,\shlev,i')$. Then $\shtag_a(\shpay)$ is a tag of $\trh$. It is $\mathbf 0$ if $\trh=\trIn$ and a filter of $\trh$ at $0$ of term width $\foc$ if $\trh=\trG_p$. If $\trh=\trTr_{j,p}$, it is the tag of an item of pass $j$, or $a=1$ and it is $\mathbf 0$. If $\shpay=(\shw_0,\shw_1)$, then $\set{\shtag_a(\shpay)}\subseteq\fowin\shw_a$. So $\set{\shtag_0(\shpay)}\cap\set{\shtag_1(\shpay)}\subseteq\fowin\shpay$ for all unknowns.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The grid is that of Lemma~\ref{pke-from-three-xors:noise:lem:leg}(d), which together with Lemma~\ref{pke-from-three-xors:shift:lem:num} gives all claims but the second. The grid $Y^\circ$ of Definition~\ref{pke-from-three-xors:shift:def:tag} fits a label, it has filter shape $(\trIn,i)$ or content shape $(\trIn,i)$, and $\zeta(\shx)$ is a consistent term of nodes and literals of the color $(\trIn,\shih)$ (Lemma~\ref{pke-from-three-xors:noise:lem:elem}(a)). So $\pos(\shtag(\shx))$ is consistent by Lemma~\ref{pke-from-three-xors:noise:lem:push}(e); use Lemma~\ref{pke-from-three-xors:noise:lem:ids}(b).

(b) The term of index $q$ is an $(\Own(\fosrc\shk),\foc)$-term for a class $\shk$ of depth $q-2<d_0$ below $\rcItem(i,a)$, which has the color $(\trP,q)$ by Lemma~\ref{pke-from-three-xors:shift:lem:col}(b). By (Holder color) the grid has term width $\foc$. The track $\trP$ is below $\trG_p$ at every pass. The grid is full, so it fits a reference label as in Lemma~\ref{pke-from-three-xors:shift:lem:valid}. Its set is the union of the sets of the terms of index $2,\dots,R$ in its list, and each of them lies in the window that one step of $\gamma$ adds.

(c) follows from (a), (b) and Lemmas~\ref{pke-from-three-xors:shift:lem:twin} and~\ref{pke-from-three-xors:shift:lem:wire}; the entries with the tag $\mathbf 0$ have the window $X$.
\end{proof}

\begin{lemma}[Output grids]\label{pke-from-three-xors:shift:lem:out}
For a terminal $\shf=(\trh,\shlev,\shpay,g,x)$ put $\shout(\shf)=x\sqcup\shtag_0(\shpay)\sqcup\shtag_1(\shpay)$. If $\shf$ is a sink, then $\shout(\shf)$ is an output grid of $\nzc$ and $\set{\shout(\shf)}\subseteq\set x\cap\fowin\shpay$.
\end{lemma}
\begin{proof}
The three grids are full and fit one label, the two tags have no list of $\trIn$, and the sum of the term widths is at most $\shWo(\trh,R+1)+2\foc\le\wt$. Apply Lemma~\ref{pke-from-three-xors:noise:lem:closure}(g) twice. Full grids are aligned, so the inclusion follows from Lemmas~\ref{pke-from-three-xors:noise:lem:merge}(a) and~\ref{pke-from-three-xors:shift:lem:tag}(c).
\end{proof}

\subsection{Cancelling the unknown terms of a batch}\label{pke-from-three-xors:shift:sec:use}

The steps defined in this subsection make up one pass. There are two steps at the gates and three at the inputs. Every step leaves a remainder, which we record exactly.

Fix a batch $\shu$. Its unknown terms are those with the batch $\shu$, and its \emph{indices} are the numbers $j<|\shks|$.
\begin{itemize}[nosep]
\item The \emph{normal-form holders} of $\shu$ are the classes $\rcNrm(\trh,i)$, $\shk_j$, $\rcRen(\trh,i,j,p)$ and the holders $\shrc^\circ(\trh,i,j,p)$, for indices $j$ and bits $p$.
\item The \emph{holders of $\shu$} are the normal-form holders, $\pl^\circ(\trh,i)$ and, if $\trh=\trIn$, $\shsh^\circ(i)$, $\shSt^\circ(i)$ and the class $\rcCp(i)$.
\item A literal is \emph{current} if it has the color $(\trh,\shih)$ and, if $i=0$, is not late for $\trh$.
\end{itemize}

\begin{lemma}\label{pke-from-three-xors:shift:lem:use}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item The holders of $\shu$ in the list above are pairwise different and have the color $(\trh,\shih)$, and those that are classes are pairwise incomparable. The class $\rcOp(\trh,i)$ is one of them.
\item A class that is a holder of $\shu$ is old at $(\trh,i+1)$, and its root class is not $\rcCopy(\trh)$ if $i=0$.
\item The literals of the holders of $\shu$ are current.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The claim on the colors follows from the definitions. The $\shk_j$ form an antichain of classes that are old at $(\trh,i)$, and the other classes are different root classes created at $(\trh,i)$.

(b) Use (Old antichain), (Early passes) and Lemma~\ref{pke-from-three-xors:shift:lem:col}(d).

(c) The claim on the color follows from (Holder color). Let $i=0$, and let a literal of a holder $\shh$ of $\shu$ share a source with a holder $\shh'$ that is $\rcCopy(\trh)$ or is at $(\trh,1)$. Then $\shh'=\shh$ by Lemma~\ref{pke-from-three-xors:shift:lem:own}(b). If $\shh$ is a class, this contradicts (b); the other holders of $\shu$ have the index $0$, so they are not at $(\trh,1)$.
\end{proof}

The first step gathers all unknown terms of the batch into one product for each bin and type.

\begin{construction}[Normal form of a batch]\label{pke-from-three-xors:shift:con:norm}
For each index $j$ take the renaming with the sets $\shREN(\shu,j)$, restricted to the subjects $\upsilon_j(\shd)$ for the unknown terms $\shd$ of $\shu$, the classes $\shk_j$, $\rcRen(\trh,i,j,0)$, $\rcRen(\trh,i,j,1)$ and the roots $\rcRen(\shu,j,\dots)$. Take the normal form (Definition~\ref{pke-from-three-xors:forest:def:norm}) with the following data:
\begin{itemize}[nosep]
\item these renamings and $M=m_i$;
\item the unknown terms of $\shu$ with the strings $\shwd\shd$ and the sets $\set{Y_\shd}$ and $B_\shd$;
\item the bins $\shy=(Y,\shpay)$ of $\shu$ with $\focar\shy=\set Y$ and $\focut\shy=\shNC(\shu,\shy)$;
\item as $\fonear(\shd)$ the bins $(Y',\shpay_\shd)$ with $Y'$ near the header of $\shd$;
\item as $\fopay$ the map that sends an unknown term or a bin to its entry $\shpay$;
\item the root class $\rcNrm(\trh,i)$, the first region $r_0$ and the roots $\rcNrm(\shd,\dots)$.
\end{itemize}
Its pool is denoted by $\Own^\fon$, and for data $A=(A_\shd)_\shd$ its polynomials are $\shLf_t(\shy),\shRg_t(\shy),\shrest{open}(\shy)$ and $\shrest{all}(\shd),\shrest{data}(\shd),\shrest{pad}(\shd)$.
\end{construction}

\begin{lemma}\label{pke-from-three-xors:shift:lem:nrm}
The renamings satisfy the conditions of Definition~\ref{pke-from-three-xors:forest:def:ren}, and the normal form satisfies those of Definition~\ref{pke-from-three-xors:forest:def:norm}. The members of $\Own^\fon$ are literals of normal-form holders, and they are current. A right term consists of nodes and of literals of normal-form holders other than $\rcNrm(\trh,i)$. Left terms have at most $n_c$ literals, and the terms $\theta$ in Theorem~\ref{pke-from-three-xors:forest:thm:norm}(e) have at most $\Upsilon$.
\end{lemma}
\begin{proof}
\emph{(Conflict-free).} The three sources belong to the holders $\shk_j,\rcRen(\trh,i,j,p)$ and the three codes to $\shk_j,\shrc^\circ(\trh,i,j,p)$. By Lemmas~\ref{pke-from-three-xors:shift:lem:use}(a) and~\ref{pke-from-three-xors:shift:lem:own}(b) the sources are different, the codes are different, and the pool of a source and the set of the literals of a code are non-conflicting unless the source and the code both belong to $\shk_j$, in which case (Source and code) applies. The subjects are named, only the empty string has the phase $\bullet$, and $\fonm,\fonm'$ are injective.

(Subjects) holds by Lemma~\ref{pke-from-three-xors:shift:lem:root}(b), and (Phase classes) holds since $\shk_j$ is old at $(\trh,i)$.

\emph{(New roots) and (Bin roots).} The roots lie in $\shRt_{i+1}$, they have the required classes, cuts and windows by Definitions~\ref{pke-from-three-xors:shift:def:raw} and~\ref{pke-from-three-xors:shift:def:win}, and they are named by Lemma~\ref{pke-from-three-xors:shift:lem:root}(a).

(Strings) and (Common window) hold by Definitions~\ref{pke-from-three-xors:shift:def:naming} and~\ref{pke-from-three-xors:shift:def:valid}, (Near bins) by Lemma~\ref{pke-from-three-xors:shift:lem:valid}, and (Bin pools) and (Classes) by Lemmas~\ref{pke-from-three-xors:shift:lem:use}(a) and~\ref{pke-from-three-xors:shift:lem:own}(b), as $\shk_j$ is old at $(\trh,i)$.

\emph{(Enough bins).} If $i\le1$, there is only one index, and the bin $(Y_\shd,\shpay_\shd)$ satisfies the condition. Let $i\ge2$. The carriers of the unknown terms of $\shu$ have content shape $(\trh,i)$, term width $\shWo(\trh,i)$ and the grades $\gr$, and they fit $\shid$. Lemma~\ref{pke-from-three-xors:noise:lem:merge}(c) for $Y_\shd$ and the at most $\sho$ grids $Y_{\shd_j}$ gives a grid $Y'$ of content shape $(\trh,i)$ and term width $(\sho+1)\shWo(\trh,i)\le W(\trh,i)$, with the grades $\gr$, that fits $\shid$, lies inside all of them and satisfies $\set{Y'\setminus \trh}\subseteq\set{Y_\shd\setminus \trh}$. So $Y'$ is near the header of $\shd$.

The last claims follow from the definitions, Lemma~\ref{pke-from-three-xors:shift:lem:use}(c) and Lemma~\ref{pke-from-three-xors:shift:lem:num}(b).
\end{proof}

The second step is specific to the inputs, where the product $\shLf_t\shRg_t$ is multiplied by the value of a junta. We share it into two sides. There are many more shares than we can plant, so we post them and open once more to merge them into one product for each bin, side and type.

\begin{construction}[Sharing of a batch]\label{pke-from-three-xors:shift:con:share}
Let $\trh=\trIn$; the origins of $\shSH(\shu,t)$ are the bins of $\shu$ (Lemma~\ref{pke-from-three-xors:shift:lem:valid}).

\emph{The sharing.} For each type $t$ let a realization of $\shSH(\shu,t)$, at any parameters, and keys for its origins be given, and identify the symbol $\shsy$ of the origin $\shy$ with the root $\rcShr(\shu,t,\shy,\shsy)$, which has the same window and class. With the data $\shLf_t(\shy),\shRg_t(\shy)$ this gives four aggregates, the shares $(\shfst_{t,\shy,z},\shsnd_{t,\shy,z})$, each a polynomial and a table, and the remainders $\shrest{shr}_t(\shy)=\varrho_\shy$ of Definition~\ref{pke-from-three-xors:forest:def:share}. The side of the share $z$ is called its \emph{bit} $e(z)$, to distinguish it from the sides of the noise factors.

\emph{The posts of the shares.} For fixed $t$ take the pairs $o=(\shy,z)$ as origins, with the bucket (kind of $z$, bit of $z$), the message $\shfst_{t,o}$, and $\shcv_{t,o}=\sum_\psi\fox r$, $\shcv'_{t,o}=\sum_\psi\foop(r)$ for $r=\rcCp(\shu,t,\shy,z,\psi)$; this gives six aggregates $\Lambda_l(\shfst_t+\shcv_t)$.

\emph{Opening.} For a bin $\shy$ and a bit $e$ let $\shCP(\shy,e)$ be the family of the roots $\rcCp(\shu,t',\shy,z,\psi)$ over all $t',\psi$ and all $z$ with $e(z)=e$. For any family $b=(b_{t',\shy,z})$ of tables let $\shLf^e_t(\shy;b)$, $\shRg^e_t(\shy)$, $\shrest{cov}_e(\shy;b)$ be the three polynomials of Definition~\ref{pke-from-three-xors:forest:def:alike} for $\shCP(\shy,e)$ with the cofactors $b_{t',\shy,z}$. Put
\[
\shrest{in}(\shy)=\sum_t\Bigl(\shrest{shr}_t(\shy)+\sum_z\Phi_{(\shy,z)}(\shfst_t+\shcv'_t)\,\shsnd_{t,\shy,z}\Bigr)+\sum_e\shrest{cov}_e(\shy;\shsnd).
\]
For $\trh\ne\trIn$ put $\shrest{in}(\shy)=0$.
\end{construction}

In the last step we post both factors of each product under fresh roots, and thereby exchange the factors for the roots. These roots are the tables we plant. In the process the roots of different bins get multiplied with each other as well, and those cross terms go into the remainder.

\begin{construction}[Planted roots and the remainder]\label{pke-from-three-xors:shift:con:rest}
\emph{Posts.} The \emph{bits of $\shu$} are $0,1$ if $\trh=\trIn$, and $0$ otherwise. For a type $t$, a bit $e$ of $\shu$, a side $a$ and a bin $\shy$ let $\shKeys^e_{t,a}(\shy)$ be the sum of the $\fox r$, $r=\rcKey((\shu,t,\shy,a,K),e)$, over the key cores $K$ of $(\shu,t,a)$. The \emph{posted factors} are
\[
\bigl(\shOut^e_{t,0}(\shy),\shOut^e_{t,1}(\shy)\bigr)=\begin{cases}\bigl(\shLf^e_t(\shy;\shsnd),\shRg^e_t(\shy)\bigr)&\text{if }\trh=\trIn,\\\bigl(\shLf_t(\shy),\shRg_t(\shy)\bigr)&\text{otherwise.}\end{cases}
\]
With the bins as origins, all in one bucket, we have the aggregates $\sum_\shy(\shOut^e_{t,a}(\shy)+\shKeys^e_{t,a}(\shy))$, and we put
\begin{align*}
\shrest{key}_{t,e}(\shy)&=\Phi_\shy(\shOut^e_{t,0}+\shKeys^e_{t,0})\,\shOut^e_{t,1}(\shy)+\shKeys^e_{t,0}(\shy)\,\Phi_\shy(\shOut^e_{t,1}+\shKeys^e_{t,1}),\\
\shrest{bin}(\shy)&=\shrest{open}(\shy)+\shrest{in}(\shy)+\textstyle\sum_{t,e}\shrest{key}_{t,e}(\shy).
\end{align*}

\emph{Cross terms.} A \emph{formal unknown} is a junta or a pair whose entries are wires or $1$. For bins $\shy,\shy'$ and bits $e,e'$ of $\shu$ let $\shmix(\shy,e,\shy',e')$ be $\shboth(\shs,e,\shs',e')$ if the unknowns are juntas $\shs,\shs'$, and $(\shw_0,\shw'_1)$ if they are pairs $(\shw_0,\shw_1),(\shw'_0,\shw'_1)$. For a formal unknown $\shpay$ let $\shCross(\shu,\shpay)$ be the sum of the products $\shKeys^e_{t,0}(\shy)\,\shKeys^{e'}_{t,1}(\shy')$ over all $t$ and all $(\shy,e,\shy',e')$ with $\shy\ne\shy'$ and $\shmix(\shy,e,\shy',e')=\shpay$. These products are the \emph{cross terms} of $\shu$.

\emph{The remainder.} Let $\shlv=\foEx_d$ for the map $d$ that sends a class of depth $k$ to $\max(d_0-k,0)$ if its root class is some $\rcItem(\cdot,\cdot)$, and to $0$ otherwise. For data $A$ of the unknown terms of $\shu$, the \emph{remainder of $\shu$} at $\shpay$ is
\[
\shRest(\shu,A,\shpay)=\shlv\Bigl(\sum_{\shpay_\shd=\shpay}(\shrest{all}+\shrest{data}+\shrest{pad})(\shd)+\sum_{\shy=(Y,\shpay)}\shrest{bin}(\shy)+\shCross(\shu,\shpay)\Bigr).
\]

\emph{Frames.} For the frame pair $\sigma=(g_0,g_1)$ let $(g^+,g^-)$, the \emph{kept} and the \emph{dropped} frame, be $(g_*,g_0)$ if $g_1=g_*$ and $(g_0,g_1)$ otherwise; if $g_0\ne g_1$, then $g^-\ne g_*$. For $g\ne g_*$ let $\shCopy(\trh,g)$ and $\shReal(g)$ be the sums of the $\fox r$ over the roots $r=\rcCopy(\trh,g,o)$ and $r=\rcReal(g,o)$. Put $\shDesc(\shu)=\shCopy(\trh,g^-)$ if $i=0$, and $\shDesc(\shu)=1$ otherwise.
\end{construction}

If the batch is not clear from the context, it is added as an index. The polynomials $\shKeys$, $\shCross$, $\shDesc$, $\shLf_t$, $\shRg_t$ depend on neither keys nor data; $\shOut$ and $\shrest{bin}$ depend on the keys of the sharings; and all dependence of $\shRest(\shu,A,\shpay)$ on $A$ is through $\shrest{all}$ and $\shrest{data}$, which are additive in $A$.

\subsection{Definition of the data}\label{pke-from-three-xors:shift:sec:data}

We still need to say what each pass has to cancel. Everything that arrives at one category is added together, and a fixed linear map spreads the sum over the records of that category. We postpone the question of whether the sum fits until Sections~\ref{pke-from-three-xors:shift:sec:pay} to~\ref{pke-from-three-xors:shift:sec:birth}, which show that it does.

\begin{lemma}[Linear right inverse]\label{pke-from-three-xors:shift:lem:route}
Let $M,M'$ be $\F$-spaces, and let subspaces $M_z\subseteq M$ and linear maps $\epsilon_z\colon M\to M'$ be given for $z$ in a finite set. There is a linear map $\shroute\colon M'\to\prod_zM_z$ such that $\sum_z\epsilon_z(\shroute(f)_z)=f$ for all $f\in\sum_z\epsilon_z(M_z)$.
\end{lemma}
\begin{proof}
The linear map $(v_z)_z\mapsto\sum_z\epsilon_z(v_z)$ on $\prod_zM_z$ has the image $\sum_z\epsilon_z(M_z)$. Take a linear right inverse on the image and extend it linearly to $M'$.
\end{proof}

\begin{definition}[Categories and records]\label{pke-from-three-xors:shift:def:pay}
A \emph{category} is a tuple $\shp=(\trh,\shlev,i,\sigma,\shpay)$ of a track-level pair, a number $i\le R+1$, a frame pair and a formal unknown. There are finitely many categories. A \emph{record} $\shr$ is an unknown term or a terminal. It has a category, a monomial and a space of data:
\begin{center}
\small\setlength{\tabcolsep}{2.25pt}\begin{tabular}{@{}llll@{}}\toprule
$\shr$&$\shpos(\shr)$&$\shmono(\shr)$&$\shSp(\shr)$\\\midrule
unknown term $\shd$&$(\trh,\shlev,i,\sigma,\shpay)$&$\prod_j\fox{\upsilon_j}$&$\shAdm(\trh,\shlev,i)\cap\foMon(\set Y\cup B_\shd,\Gamma_\shd,\{\shto\})$\\
terminal $(\trh,\shlev,\shpay,g,x)$&$(\trh,\shlev,R+1,(g,g),\shpay)$&$1$&$\shAdm(\trh,\shlev,R+1)\cap\foMon(\set x,\emptyset,\text{all multidegrees})$\\\bottomrule
\end{tabular}
\end{center}
The space $\shPay(\shp)$ is the sum of the spaces $\shSp(\shr)\shmono(\shr)$ over the records of the category $\shp$; its members are \emph{cancellable in $\shp$}. For each category fix a map $\shroute_\shp$ as in Lemma~\ref{pke-from-three-xors:shift:lem:route} for the records of $\shp$, the spaces $\shSp(\shr)$ and the multiplications by $\shmono(\shr)$. It depends on no key, table or hidden bit. Let $\shmade(\shr)$ be the number $i$ of the category of $\shr$ if the track is not $\trIn$, and $R+2+i$ otherwise.
\end{definition}

In the notation of Proposition~\ref{pke-from-three-xors:shift:prop:data} and Definitions~\ref{pke-from-three-xors:shift:def:tables} and~\ref{pke-from-three-xors:shift:def:output}, the unknown term $\shd$ stands for the table $m_\sigma\val(\shpay)\ev(A_\shd\shmono(\shd))$.

\begin{definition}[Public tables and edges]\label{pke-from-three-xors:shift:def:edge}
\emph{Public tables} $\Delta$ assign to each pair $\shq=(\shl,b)$ a family $\Delta(\shq)$ of tables for the public bits of $\shdec(S_\shl,b)$; they are \emph{blind to their windows} if all tables in $\Delta(\shl,b)$ are blind to $\fowin\shl$. They define tables $\shcf(\shw,\she)$, equal to
\begin{itemize}[nosep]
\item the value at $\Delta(\shq)$ of the coefficient of $(e,w,w',w'')$ in the decryption circuit of $\shq$, for $\shw=\shob{gate}(\shq,e+1,w)$ and $\she=\shob{mul}(w',w'')$;
\item $1$, for the other proper pairs;
\item $0$, if $(\shw,\she)$ is not proper.
\end{itemize}
For a formal unknown $\shpay$ let $\shspread(\shw,\shpay)$ be $[\shpay=\shbit_v]$ if $\shw$ has level $0$ and $v=\shbit(\shw)$, and otherwise the sum of the $\shcf(\shw,\she)$ over the edges with $(\shtail_0(\shw,\she),\shtail_1(\shw,\she))=\shpay$.
\end{definition}

We are ready to make the connection with Section~\ref{pke-from-three-xors:sec:lanes}, which receives our wires and sinks. Its link tables are roots of our forest.

\begin{construction}[Factor data]\label{pke-from-three-xors:shift:con:lanes}
Take $V,v_0,J,\shinp$ from the setting, the wire system of Lemma~\ref{pke-from-three-xors:shift:lem:wire}, $L=E+1$, $N=2^{n_V}(E+1)|\mathcal W|+1$, and the sinks $\shf=(\trh,\shlev,\shpay,g,x)$ with the frame $g$, the output grid $\shout(\shf)$ and the entries $(\shw'_\shf,\shw''_\shf)=\shpay$ if $\trh=\trG_p$, $(\shob{leaf}(\shob{fin}(\shf)),1)$ if $\trh=\trIn$. Put $\lnitem(\lni,\lny,a)=\shob{leaf}(\shob{nfac}(\lni,\lny,a))$. These are factor data for $\blB$ (Definition~\ref{pke-from-three-xors:lanes:def:data}) by Lemmas~\ref{pke-from-three-xors:shift:lem:wire} and~\ref{pke-from-three-xors:shift:lem:out}, since $\nzc$ is the sheet other than that of $\blB$.

Fix an edge numbering and a factor naming (Definitions~\ref{pke-from-three-xors:lanes:def:names} and~\ref{pke-from-three-xors:lanes:def:naming}). For a link $\lnr$ with the name $\lnn$ and the node pair $\lny$ let $\shroot(\lnr)=\rcLink(\lnv,\lny,e)$, where $\lnv$ is the helper name for which $\lnn$ stands, and $e$ is the third entry of $\lnr$ if $\lnn$ is an input name and $*$ otherwise. The map $\shroot$ is injective by Lemma~\ref{pke-from-three-xors:lanes:lem:names}(a), and $\shroot(\lnr)$ has the window $w_0(\lnr)$. We regard $\lnsel_\lnr$ as a $1$-junta $\shs_\lnr$ on the position of $\lnn$, or on the empty set if this position is the symbol $1$, and write $g_\lnr$ for the frame $(\nzc',h(\lnr))$.
\end{construction}

Four things arrive at a category: induced terms, the initial terms, the remainders of the previous pass, and transfers.

\begin{definition}[The polynomials to be cancelled]\label{pke-from-three-xors:shift:def:owed}
For a planting $\shx=(\shu,t,\shy,a,K)$ with $\shy=(Y,\shpay)$ put $\shlane(\shx)=(\shplane(\shu,t),a)$, $\shother(\shx)=(\shplane(\shu,t),1-a)$, $\shleg(\shx)=(\shname(\shu,t,\shy),a,K,\shtag_a(\shpay))$ and
\[
\bigl(\shwire(\shx),\shfac(\shx)\bigr)=\begin{cases}\bigl(\shtw(\shx,\foemp),\ 1\bigr)&\text{if }\trh=\trIn,\\\bigl(\shw_a,\ \foex(\rcKey(\shx,0),R-\shih)\bigr)&\text{if }\shpay=(\shw_0,\shw_1).\end{cases}
\]
For a noise factor $l$ of $\blA$ and one of its four symbols $\shV$ let $\shCells(\shV)$ be the sum of the $\fox r$ over the roots $r=\rcCell(l,\shV,o)$, and let $\sigma(\shV)$ be the frame pair in~\eqref{pke-from-three-xors:noise:eq:slots}. For a symbol $\shV$ of $\shother(\shx)$ and a formal unknown $\shpay'$ let $\shbp(\shx,\shV,\shpay')$ be the category $(\shbelow(\trh,\shlev,i),i',\sigma(\shV),\shpay')$, where $i'=1$ if the two frames of $\sigma(\shV)$ are equal and $i'=0$ otherwise.

Let $\shnext(\shu,\shpay')=(\trh,\shlev,i+1,(g^+,g^+),\shpay')$, and let $\shShift$ be the sum of the $\fox r$ over the roots $r=\rcShift(o)$. For a tree wire $\shw=\shtw(\shx,\gamma)$ and a bit $e$ put $\shcand(\shw,e)=\foex(\shx^e\gamma,d_0-|\gamma|)$ and $\shcs(\shw)=\shs_\shx$; put $\shcand(1,e)=1+e$, and let $\shcs(1)$ be the junta on $\emptyset$ with the value $0$.

For a category $\shp$ with the unknown $\shpay'$ and public tables $\Delta$ define:
\begin{itemize}
\item $\shBirth(\shp)$, the sum of $\shspread(\shwire(\shx),\shpay')\,\shfac(\shx)\,\shCells(\shV)$ over all plantings $\shx$ with $\shwire(\shx)\ne1$ and all symbols $\shV$ of $\shother(\shx)$ with $\shbp(\shx,\shV,\shpay')=\shp$;
\item $\shStart(\shp)$, the sum of $\shShift$, if $\shp=(\trIn,0,1,(g_*,g_*),\shbit_{v_0})$, and of the $\fox{\shroot(\lnr)}$ over the links with $\shp=(\trIn,0,1,(g_\lnr,g_\lnr),\shs_\lnr)$;
\item for a terminal $\shf=(\trTr_{j,p},\shlev,(\shw_0,\shw_1),g,x)$, $\shRide(\shf,\shp)$, the sum of $\shcand(\shw_0,e)\shcand(\shw_1,e')$ over the bits $e,e'$ with $\shp=(\trIn,0,\shjh+1,(g,g),\shboth(\shcs(\shw_0),e,\shcs(\shw_1),e'))$; for a sink, $\shRide(\shf,\shp)=0$.
\end{itemize}
The summands of $\shBirth(\shp)$ are the \emph{induced terms}, and those of $\shStart(\shp)$ are the \emph{initial terms}.

Let keys $\rwk$, realizations and keys of all sharings $\shSH(\shu,t)$, and public tables be given. For a family $A=(A_\shr)$ of polynomials indexed by the records put
\[
\shOwed(A,\shp)=\shBirth(\shp)+\shStart(\shp)+\sum_{\shu:\ \shnext(\shu,\shpay')=\shp}\shRest(\shu,A,\shpay')\,\shDesc(\shu)+\sum_\shf\ev(A_\shf)\,\shRide(\shf,\shp).
\]
The summands $\ev(A_\shf)\,\shRide(\shf,\shp)$ are the \emph{transfers}.
\end{definition}

\begin{proposition}[Data]\label{pke-from-three-xors:shift:prop:data}
For a record $\shr$ of the category $\shp$, $\shOwed(A,\shp)$ depends only on the $A_{\shr'}$ with $\shmade(\shr')<\shmade(\shr)$. Hence there is exactly one family $A$, the \emph{data}, with $A_\shr=\shroute_\shp(\shOwed(A,\shp))_\shr$ for all records; it is defined by recursion on $\shmade(\shr)\le2R+3$. We have $A_\shr\in\shSp(\shr)$, and the \emph{final table} $\shfin(\shf)=\ev A_\shf$ of a terminal with the content $x$ is blind to $\set x$.
\end{proposition}
\begin{proof}
If $\shnext(\shu,\shpay')=\shp$, then the unknown terms of $\shu$ have the track of $\shp$ and a pass that is smaller by one. If $\shRide(\shf,\shp)\ne0$, then $\shmade(\shf)=R+1$ and $\shp$ has the track $\trIn$. The last claims hold by Lemmas~\ref{pke-from-three-xors:shift:lem:route}, \ref{pke-from-three-xors:forest:lem:key}(a) and~\ref{pke-from-three-xors:forest:lem:mon}(e).
\end{proof}

\subsection{Aggregates, coins and tables}\label{pke-from-three-xors:shift:sec:tables}

Until now we have worked entirely with polynomials. It is time to draw the keys and evaluate, and then to write down the output of the reduction.

\begin{definition}[Aggregates]\label{pke-from-three-xors:shift:def:letters}
The \emph{aggregates} are those of the noise factors, with their spaces (Definition~\ref{pke-from-three-xors:lanes:def:tables}), and the following polynomials, which are formed from keys of the sharings and data $A$. Here $\shu$ ranges over all batches, and over those of the track $\trIn$ in the third and fourth line. The space \emph{of} a set of roots $r$ is the sum of the $\Bl(\fowin r)$.
\begin{center}
\begin{tabular}{p{0.47\textwidth}p{0.45\textwidth}}\toprule
aggregate&space\\\midrule
the aggregates of the renaming of $(\shu,j)$&of the roots of the origins in the bucket\\
the aggregates $\Lambda_\fot$ of the normal form of $\shu$ for $A$&of the $\rcNrm(\shd,\fot,\dots)$, $\shd$ an unknown term of $\shu$\\
the four aggregates of $\shSH(\shu,t)$&as in Construction~\ref{pke-from-three-xors:forest:con:stair}\\
$\Lambda_l(\shfst_t+\shcv_t)$&of the $\rcCp(\shu,t,\shy,z,\psi)$ with $z$ in the bucket $l$\\
$\sum_\shy(\shOut^e_{t,a}(\shy)+\shKeys^e_{t,a}(\shy))$, $e$ a bit of $\shu$&of the $\rcKey((\shu,t,\shy,a,K),e)$ over all $\shy,K$\\
$\shCopy(\trh,g)+\shReal(g)$, $\trh\ne\trP$, $g\ne g_*$&$\spM(g)$\\\bottomrule
\end{tabular}
\end{center}
The family of the spaces of all aggregates is denoted by $\mathsf V=(\mathsf V_\iota)_\iota$.
\end{definition}

The setting, the naming, the edge numbering and the factor naming determine the family $\mathsf V$, which depends on the two circuits in (Circuits) only through their shape.

\begin{definition}[Realized gadgets, coins, open data]\label{pke-from-three-xors:shift:def:real}
The gadgets are \emph{realized at $(s,\eps)$} if realizations at $(s,\eps)$ of all $\shSH(\shu,t)$ and of the gadgets of the noise factors (Definition~\ref{pke-from-three-xors:lanes:def:real}) are given, and $\ev\fox r\ind s\eps\Un(\Bl(\fowin r))$ holds for each root $r$ and uniform keys. As the link table of a link $\lnr$ we take $P_\lnr=\ev\fox{\shroot(\lnr)}$, a function of the key of this root.

The \emph{coins} $\omega$ consist of keys $\rwk$ of all roots, keys of all origins of the sharings $\shSH(\shu,t)$, the own keys of the noise factors, and a table $\Psi_\shf$ blind to $\set x$ for each terminal $\shf$ of the track $\trIn$ with the content $x$.

\emph{Open data} $\xi=(\rho,P,\pad)$ consist of $\rho\in\F^Q$ and, for each pair $\shq$, of tuples $P_\nu(\shq)\in\Tab^\pi$, $\nu\in[n_V]$, and a table $\pad(\shq)$, the \emph{one-time pad} of $\shq$. A pair $(\shl,b)$ is \emph{active} for $c\in\F^V$ if $b=c|_{S_\shl}$, and \emph{inactive} otherwise. The open data are \emph{active for $c$} if all tables of each pair $(\shl,b)$ are blind to $\fowin\shl$ and
\[
\pad(\shq)=\sum_{\nu\le k}f\bigl(\varphi(\rho,c)_{v_\nu},P_\nu(\shq)\bigr)\qquad\text{for all active }\shq=(\shl,b),\ S_\shl=\{v_1<\dots<v_k\}.
\]
For a family $\shct=(\shct(\shq))_\shq$ of tables let $\shpub(\shct)$ be the public tables $\shq\mapsto(\rho,P(\shq),\shct(\shq))$.
\end{definition}

Apart from the open data, the reduction takes nothing from its instance of the hint problem. When these data are computed from an instance, $\rho$ is the parameter, the $P_\nu(\shq)$ are evaluation points of the weak PRF, and $\pad(\shl,b)$ is the sum of its values under the input labels $Y_{v,b_v}$ for $v\in S_\shl$.

The ciphertexts are computed in two rounds, because at the leaves $\shob{fin}$ they depend on the data, which themselves depend on the ciphertexts at the leaves $\shob{tree}$. In the definition that follows, the reduction can compute parts (i) to (iv). Parts (v) to (vii) depend on $c$ and belong purely to the analysis.

\begin{definition}[Tables]\label{pke-from-three-xors:shift:def:tables}
Let realized gadgets, coins $\omega$ and open data $\xi$ be given.
\begin{enumerate}[label=(\roman*)]
\item For $\shl=\shob{tree}(\shx,\gamma)$ put $T^e_\shl=\ev\fox{\shx^e\gamma}$. Let $\Delta_1=\shpub(\shct_1)$, where $\shct_1(\shl,b)=T^{\shs_\shl(b)}_\shl+\pad(\shl,b)$ for these leaves and $\shct_1(\shl,b)=0$ for the others. The data $A$ and the final tables are those of Proposition~\ref{pke-from-three-xors:shift:prop:data} for the keys in $\omega$ and the public tables $\Delta_1$.
\item Put $T^e_\shl=\Psi_\shf+e\,\shfin(\shf)$ for $\shl=\shob{fin}(\shf)$ and $T^e_\shl=\Theta^e_{\lni,\lny,a}$, the candidate of the noise factors, for $\shl=\shob{nfac}(\lni,\lny,a)$. Let $\Delta=\shpub(\shct)$ with $\shct(\shl,b)=T^{\shs_\shl(b)}_\shl+\pad(\shl,b)$ for all pairs. For a sink let $C_\shf=1$ if the track is $\trIn$ and $C_\shf=\shfin(\shf)$ otherwise.
\item The value $\varkappa_\iota$ of an aggregate is the image of its polynomial under $\ev$; for the aggregates of the noise factors it is formed with the tables $C_\shf$ and with $\shcf$ at $\Delta$. Put $\bla=\prod_\iota(1+\varkappa_\iota)$.
\item The \emph{given tables} $\varpi$ are $m_g=\ev\shReal(g)$ for $g\ne g_*$, $t_l=\ev\shCells(\spB(l))$, $q_{l,e}=\ev\shCells(\spQ(l,e))$, and the tables $p'_{l'}$ of the noise factors. The \emph{masks} are $p^\circ_l=\ev\shCells(\spL(l))$, and the \emph{shifts} are $\zeta_*=\ev\shShift$ and the tables $\zeta'_{l'}$ of the noise factors.
\end{enumerate}
Let moreover $c\in\F^V$.
\begin{enumerate}[label=(\roman*),resume]
\item For public tables $\Delta'$ and a family $T=(T_\shl)$ of tables indexed by the leaves, the \emph{values of the wires at $(\Delta',T)$} are $\ev\fox{\shx^e\gamma}$ with $e=\shs_\shx(c)$ for $\shob{node}(\shx,\gamma)$; $T_\shl$ for $\shob{leaf}(\shl)$; and, for $\shob{gate}(\shq,e,w)$, the value of $w$ on level $e$ of the decryption circuit of $\shq$ at $\Delta'(\shq)$ and $c$. Let $\val$ denote the values at $\Delta$ and $T_\shl=T^{\shs_\shl(c)}_\shl$. Put $\val(1)=1$, $\val(\shw_0,\shw_1)=\val(\shw_0)\val(\shw_1)$, and $\val(\shs)=\shs(c)$ for juntas.
\item The \emph{planted tables} are $\shhat_\shx=\val(\shwire(\shx))\ev\shfac(\shx)$, the \emph{main cofactors} are $p_l=p^\circ_l+\sum_{\shlane(\shx)=l}\shhat_\shx$, and the \emph{increment} $\shgain_g$ is the sum of the values $R_\shf=C_\shf\val(\shw'_\shf)\val(\shw''_\shf)$ of the sinks with the frame $g$.
\item The \emph{revealed tables} are the $\varkappa_\iota$, the given tables, the shifts, the main cofactors, and the tables $H'_g$ and $q'_{l',e}$ of the noise factors for the wire tables $(C_\shf)_\shf$, $\shcf$ at $\Delta$, and $\val$. Their \emph{spaces} are $\mathsf V_\iota$; $\spM(g),\spB(l),\spQ(l,e),\spL'(l')$; $\spP,\spC'(l')$; $\spL(l)$; $\spH'(g),\spQ'(l',e)$.
\end{enumerate}
\end{definition}

\begin{definition}[Output]\label{pke-from-three-xors:shift:def:output}
Let a table $m_*=m_{g_*}$ and families $\shfo=(\shfo_g)_g$, $t'=(t'_{l'})_{l'}$ of tables be given. Put $m_\sigma=m_{g_0}m_{g_1}$ for a frame pair $\sigma=(g_0,g_1)$ and $z^\circ_l=t_l+\sum_em_{h(l,e)}q_{l,e}+m_{g(l)}p^\circ_l$, let $\lnHo_g$ and $\lnknown_{l'}$ be as in Definition~\ref{pke-from-three-xors:lanes:def:tables}, and let $\shknown(\shfo)=\shK_1+\dots+\shK_5$ with
\begin{gather*}
\shK_1=\sum_gm_g(\shfo_g+\lnHo_g),\qquad\shK_2=\sum_\blp z^\circ_{(\blp,0)}z^\circ_{(\blp,1)},\qquad\shK_3=\sum_{\shwire(\shx)=1}\ \sum_{\shV}m_{\sigma(\shV)}\ev\bigl(\shfac(\shx)\shCells(\shV)\bigr),\\
\shK_4=\sum_{\shu}m_\sigma\sum_{t,\shy}\ev\bigl(\shKeys^0_{t,0}(\shy)\shKeys^0_{t,1}(\shy)\bigr),\qquad\shK_5=\sum_\shf m_g\Psi_\shf .
\end{gather*}
Here $\shx$ ranges over plantings, $\shV$ over the symbols of $\shother(\shx)$, $\shu$ over the batches of the track $\trIn$, with frame pair $\sigma$, $\shy$ over the bins of $\shu$, and $\shf$ over the terminals of the track $\trIn$, with frame $g$. For a bit $\beta$ the \emph{output} is
\[
\shO_\beta(\omega,\shfo,t';\xi)=\Bigl(\varkappa,\ \varpi,\ \bla\,(\shknown(\shfo)+\beta m_*\zeta_*),\ \bigl(\bla\,(t'_{l'}+\lnknown_{l'}(\shfo)+\beta\zeta'_{l'})\bigr)_{l'}\Bigr).
\]
It does not depend on $c$, and it depends on $\xi$ only through $\varkappa$.
\end{definition}

Five short lemmas confirm that the circuit works as intended and that the hidden tables lie in their spaces.

\begin{lemma}\label{pke-from-three-xors:shift:lem:sides}
The table $T^e_\shl$ is blind to $\fowin\shl$. If $\xi$ is active for some $c$, then $\Delta_1$ and $\Delta$ are blind to their windows.
\end{lemma}
\begin{proof}
Use Lemma~\ref{pke-from-three-xors:shift:lem:twin} with Lemma~\ref{pke-from-three-xors:forest:lem:key}(a), Proposition~\ref{pke-from-three-xors:shift:prop:data}, and Lemma~\ref{pke-from-three-xors:lanes:lem:windows}. Bits are constant tables.
\end{proof}

\begin{lemma}[Evaluation of the wires]\label{pke-from-three-xors:shift:lem:run}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let the public tables $\Delta'$ be blind to their windows. Then the tables $\shcf(\shw,\she)$ at $\Delta'$ are blind to $\fowin\shw$. If each $T_\shl$ is blind to $\fowin\shl$, then the value of $\shw$ at $(\Delta',T)$ is blind to $\fowin\shw$.
\item If $\xi$ is active for $c$, then the wires are evaluated at $c$ for $\shcf$ at $\Delta$ and $\val$, and $\val\shtw(\shx,\gamma)=\ev\fox{\shx^e\gamma}$ with $e=\shs_\shx(c)$ for $|\gamma|\le d_0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For the wires $\shob{node}$ use Lemma~\ref{pke-from-three-xors:shift:lem:twin}. A layered circuit whose public bits are tables blind to $W$ and whose inputs are constants has coefficients and values blind to $W$, and constant values on level $0$, where all $\shcf$ vanish.

(b) The last claim holds by definition, and (a) applies by Lemma~\ref{pke-from-three-xors:shift:lem:sides}. A vertex $\shx^e\gamma$ of depth less than $d_0<\shdp$ has the value of its opened form, which is the sum over the edges $\shob{one}$ and $\shob{two}$. For gates the equation is the recursion of the circuit. For $\shob{leaf}(\shl)$, Lemma~\ref{pke-from-three-xors:shift:lem:slot} shows that $\val\shob{gate}(\shq,E,\shob{stop})$ is $0$ if $\shq=(\shl,b)$ is inactive, and $\shct(\shq)+\pad(\shq)=T^{\shs_\shl(c)}_\shl$ if it is active.
\end{proof}

\begin{lemma}[Main cofactors]\label{pke-from-three-xors:shift:lem:leg}
Let $\shx$ be a planting and $d=\shleg(\shx)$. Then $d$ is a cofactor index of $\shlane(\shx)$, $\nzL(d)\subseteq\shwing(\shx)\cap\fowin\shwire(\shx)$, and $\shwire(\shx)$ is $1$, a tree wire or a tree gate. For every table $F$ blind to $\fowin\shwire(\shx)$ the table $F\ev\shfac(\shx)$ is blind to $\nzL(d)$, so it lies in $\spL(\shlane(\shx))$.
\end{lemma}
\begin{proof}
The grid $\vartheta=\shtag_a(\shpay)$ is a tag of $\trh$ (Lemma~\ref{pke-from-three-xors:shift:lem:tag}(c)) that fits $\shid$, since the bin is valid; use Lemma~\ref{pke-from-three-xors:shift:lem:plane}. We have $\nzL(d)\subseteq w(d)=\shwing(\shx)$ by Lemma~\ref{pke-from-three-xors:noise:lem:elem}(c). If $\trh=\trIn$, then $\fowin\shwire(\shx)=\shwing(\shx)$. Otherwise $\set\vartheta\subseteq\fowin\shw_a$, and $\set Y\subseteq\fowin\shw_a$ if $i\le1$; apply Lemma~\ref{pke-from-three-xors:noise:lem:leg}(c). The table $\ev\shfac(\shx)$ is blind to $\shwing(\shx)$ by Lemma~\ref{pke-from-three-xors:forest:lem:expand}(a).
\end{proof}

\begin{lemma}\label{pke-from-three-xors:shift:lem:spread}
Let $\xi$ be active for $c$, and let $\shw$ be a tree wire or a tree gate. Then $\val(\shw)=\sum_\shpay\shspread(\shw,\shpay)\val(\shpay)$, where $\shpay$ ranges over all formal unknowns and $\shspread$ is taken at $\Delta_1$.
\end{lemma}
\begin{proof}
On level $0$ both sides are $c_{\shbit(\shw)}$. Otherwise $\shcf(\shw,\cdot)$ is the same at $\Delta_1$ and at $\Delta$, since these agree on the pairs whose leaf has the form $\shob{tree}(\shx,\gamma)$. Group the summands in the equation of $\shw$ (Lemma~\ref{pke-from-three-xors:shift:lem:run}(b)) by the pair of tails.
\end{proof}

\begin{lemma}\label{pke-from-three-xors:shift:lem:gain}
For a sink, $C_\shf$ is blind to $\set{\shout(\shf)}$. If $\xi$ is active for $c$, then $\shgain_g\in\spS$, and $\val\lnitem(\lni,\lny,a)$ is the selected candidate $\Theta^{c_v}_{\lni,\lny,a}$, where $v$ is the position of $\lni$.
\end{lemma}
\begin{proof}
The first claim follows from Proposition~\ref{pke-from-three-xors:shift:prop:data} and Lemma~\ref{pke-from-three-xors:shift:lem:out}. By (Sinks) of Definition~\ref{pke-from-three-xors:lanes:def:data} and Lemma~\ref{pke-from-three-xors:shift:lem:run}, $R_\shf$ is blind to $\set{\shout(\shf)}$, and $\shout(\shf)$ is an output grid of $\nzc$. The last claim holds by definition.
\end{proof}

\subsection{The theorem}\label{pke-from-three-xors:shift:sec:thm}

\begin{definition}[Hypotheses]\label{pke-from-three-xors:shift:def:hyp}
\leavevmode
\begin{description}
\item[(Generators)] at $(s,\eps)$. The generator family is secure at $(s,\eps)$, and there is a number $k$ such that for every $e\le d_2$ the mask system $\Tr_e(J)$ has $(s,\eps)$-pads, the row schemes $\rwG_{\Tr_e(J)}(D',\Sigma,S)$ with the index sets of \textup{(Codes)} satisfy $|\rwN|+1\le2^k$, and they are secure for $(k;s,\eps)$ whenever $D'$ and $\Sigma$ are disjoint.
\item[(Weak PRF)] at $(s,\eps)$. The function $f$ is a $([Z^2];s,\eps)$-generalized weak PRF (Definition~\ref{pke-from-three-xors:prelim:def:shallow}).
\item[(Planted)] at $(s,\eps)$. The generalized hint problem of $(\varphi,v_0)$ is not solved at $(s,\eps)$ (Definition~\ref{pke-from-three-xors:prelim:def:planted}).
\item[(Size bounds)] $Z\ge8$, and $Z$ bounds: the numbers of roots, of pairs $\shq$, of revealed tables, of tuples $(\shu,\shy)$ of a batch and a bin, and of tuples $(\shu,t,\shy,z)$ with $\trh=\trIn$ and a share $z$ of pass $i$; the number of steps plus one; the number $M_1$ of Theorem~\ref{pke-from-three-xors:forest:thm:share} for all passes; the number $\lncount$ of Theorem~\ref{pke-from-three-xors:lanes:thm:hide}; and $E,|Q|,|V|,|\mathcal W_0|,|\mathcal W_1|,\lambda,\pi$.
\end{description}
\end{definition}

\begin{theorem}[Invariance under shifts]\label{pke-from-three-xors:shift:thm:main}
There is an absolute constant $c_1$ with the following property. Let a well-colored setting, a naming, an edge numbering and a factor naming be given, and let $\mathsf V$ be the family of the spaces of the aggregates. If \textup{(Size bounds)} holds, if \textup{(Generators)}, \textup{(Weak PRF)} and \textup{(Planted)} hold at $(s,\eps)$, and if $(s'+1)Z^{c_1}\le s$, then the pair $(\blA,\blB)$ is $(s',Z^{c_1}\eps)$-invariant under shifts on $\mathsf V$.
\end{theorem}

We leave the proof of the theorem, and the construction of the necessary settings and namings, to Section~\ref{pke-from-three-xors:sec:identity}. The theorem is useful only to the extent that the aggregates are few: too many of them would leave no common zero. Lemma~\ref{pke-from-three-xors:shift:lem:count}(e) bounds their number.

It is essential to the proof that the maps $\shroute_\shp$ lose nothing, or in other words that $\shOwed(A,\shp)$ is cancellable in $\shp$. The rest of the section is devoted to checking this.

\subsection{Criteria for cancellability}\label{pke-from-three-xors:shift:sec:pay}

A monomial is cancellable in a category if, roughly speaking, the category has a record with windows inside those of the monomial and with matching classes. Let $\shp=(\trh,\shlev,i,\sigma,\shpay)$ be a category such that $\shpay$ is an unknown of $(\trh,\shlev,i)$.
\begin{itemize}[nosep]
\item A grid $x$ is \emph{compatible with $\shpay$} if there are $\shid<n_I$ and $\gr'\colon\{0,\dots,R\}\to\{0,\dots,R\}$ such that $x$ fits $\shid$ and $\shpay$ is tagged $(\shid,\gr')$.
\item A \emph{mark term for $(\trh,i)$} is a $(\text{marks of grade }\delta,\shWo_i)$-term for some $\delta$ such that $\delta=0$, or $\trh=\trIn$ and $\delta<\max(i,2)$.
\item For $i\le1$ and a root class $\shk$, a multiset is \emph{postponed for $(\trh,i,\shk)$} if it is an antichain of at most $\sho_i$ classes of the color $(\trh,2)$ whose root classes differ from $\shk$ and, if $i=0$, from $\rcCopy(\trh)$.
\item For $i\ge2$, a multiset is \emph{open for $(\trh,i)$} if it is a nonempty antichain of at most $\sho_i$ classes of the color $(\trh,i)$.
\end{itemize}
The grid $\mathbf 0$ is compatible with every junta because, by (Noise data), some reference label satisfies the empty term. In the next two proofs we use witnesses $\shid,\gr',\delta$ for the first two notions in this list, as well as the inclusions $\shRt_0\subseteq\shRt_i\subseteq\shRt^{\rm raw}_i$.

\begin{lemma}[Passes $0$ and $1$]\label{pke-from-three-xors:shift:lem:pay1}
Let $i\le1$, with $i=0$ if and only if the frames of $\sigma$ differ. Let $r$ be a root as in \textup{(Entry roots)} for $(\trh,\shlev)$, of class $\shk$, where $\shk\ne\rcCopy(\trh)$ if $i=0$. Let $Y$ be a state of $\sigma$ with $\set Y\subseteq\fowin\shpay\cap\fowin r$, let $\shxo$ be a filter of $\trh$ at $i$ of term width $\shWo(\trh,i)$ that is compatible with $\shpay$, let $\beta$ be an $(\text{entry literals for }(\trh,i,\shk),\shWo_i)$-term and $\mu$ a mark term for $(\trh,i)$. If $f\in\shAdm(\trh,\shlev,i)$ is a sum on triples $(\set Y\cup(\set\shxo\cap\set\beta),\set\shxo\cap\set\mu,\tau)$ with $\tau$ postponed for $(\trh,i,\shk)$, then $f\fox r$ is cancellable in $\shp$.
\end{lemma}
\begin{proof}
By Lemma~\ref{pke-from-three-xors:forest:lem:mon}(h) we may assume that $f\ne0$ is a monomial of multidegree $\tau$. By Lemma~\ref{pke-from-three-xors:shift:lem:root}(c) the classes in $\tau$ are old at $(\trh,i)$, and $\shk$ is $\rcEntry(\trh)$ or $\rcCopy(\trh)$. The multiset $\tau+\{\shk\}$ is an antichain since the root classes differ. So $\shfm=(0,\gr',\delta,\tau,(\shk))$ is a format of $(\trh,i)$, $\shu=(\trh,\shlev,i,\sigma,\shid,\shfm)$ is a batch, and the header $(\shu,\shpay,Y,\shxo,\beta,\mu)$ with the list $(r)$ is an unknown term $\shd$ of the category $\shp$ with $f\in\shSp(\shd)$ and $\shmono(\shd)=\fox r$.
\end{proof}

\begin{lemma}[Later passes]\label{pke-from-three-xors:shift:lem:pay2}
Let $2\le i\le R+1$ and $\sigma=(g,g)$. Let $x$ be a content of $\trh$ of pass $i$ and term width $\shWo(\trh,i)$ that is compatible with $\shpay$, and let $\mu$ be a mark term for $(\trh,i)$. If $f\in\shAdm(\trh,\shlev,i)$ is a sum on triples $(\set x,\set{x\setminus \trh}\cap\set\mu,\tau)$, where $\tau$ is open for $(\trh,i)$ in case $i\le R$, then $f$ is cancellable in $\shp$.
\end{lemma}
\begin{proof}
If $i=R+1$, then $\shf=(\trh,\shlev,\shpay,g,x)$ is a terminal of the category $\shp$ and $f\in\shSp(\shf)$. Let $i\le R$. By Lemma~\ref{pke-from-three-xors:forest:lem:mon}(h) we may assume that $f=C\prod_j\fox{\upsilon_j}$ with a table $C\ne0$. Let $\shks$ be the list of the classes of the $\upsilon_j$; they are old at $(\trh,i)$ by Lemma~\ref{pke-from-three-xors:shift:lem:root}(c). The grades of $x$ are at most $R$ by (Grade) of Definition~\ref{pke-from-three-xors:noise:def:grid}, so $(\gr_x,\gr',\delta,\emptyset,\shks)$ is a format of $(\trh,i)$. With the resulting batch $\shu$, the header $(\shu,\shpay,x,x\setminus \trh,\mu,\mu)$ and the list $(\upsilon_j)_j$ form an unknown term $\shd$ of the category $\shp$ with $B_\shd=\Gamma_\shd=\set{x\setminus \trh}\cap\set\mu$, and $C\in\shSp(\shd)$.
\end{proof}

\subsection{Remainders}\label{pke-from-three-xors:shift:sec:rest}

Fix a batch $\shu$, realizations and keys of the sharings; bins and unknown terms are taken relative to $\shu$. We show that the remainder of $\shu$ is cancellable at the next pass. In rough terms, every monomial of the remainder is blind to the intersection of the sets of a new term and of a filter, and to an intersection of carriers. For $i\ge2$ the next carrier is a grid inside this intersection to which the new term is appended. The previous carriers are not used for $i\le1$: the next carrier is formed from the term and the filter, and for $i=0$ also from the tags of the unknown and a coarse window of the dropped frame.

\begin{definition}\label{pke-from-three-xors:shift:def:restwin}
A \emph{remainder grid} is a grid $x$ of term width $\shWo(\trh,i+1)$ that fits $\shid$ and has filter shape $(\trh,i)$ if $i\le1$ and content shape $(\trh,i)$ if $i\ge2$; put $\set x^\flat=\emptyset$ in the first case and $\set x^\flat=\set x$ in the second. A \emph{remainder literal of grade $\delta_1$} is a current literal, a mark of grade $\delta_1$, or, if $i\le1$, a literal whose color has a track above $\trh$. A pair $(F,G)$ of sets is a \emph{remainder pair} if
\[
\set x^\flat\cup(\set{x\setminus \trh}\cap\set\theta)\subseteq F\qquad\text{and}\qquad\set{x\setminus \trh}\cap\set\mu\subseteq F\cup G
\]
for a remainder grid $x$, a mark term $\mu$ for $(\trh,i+1)$ and a $(\text{remainder literals of grade }\delta_1,\shWo_{i+1})$-term $\theta$, where $\delta_1=0$, or $\trh=\trIn$ and $\delta_1<i$. A set is \emph{base-large} if it contains the set of a term of at most $9$ literals, each a node or, if $\trh=\trIn$, the literal $\shce_i(0)$; for $\trh=\trIn$ this is the notion of Definition~\ref{pke-from-three-xors:forest:def:stair} for $\shSt_i$.

A class is \emph{next-pass} if it is old at $(\trh,i+1)$, has the color $(\trh,\shih+1)$ unless $i=R$, and has a root class other than $\rcCopy(\trh)$ unless $i\ge1$. A multiset is \emph{regular} if it is a nonempty antichain of at most $\sho_{i+1}$ next-pass classes, and \emph{rooted} if it is a nonempty antichain of at most two classes each of which is next-pass or, if $\trh=\trIn$, equal to some $\rcItem(i,a)$. A triple $(F,G,\tau)$ with a remainder pair $(F,G)$ is \emph{preliminary} if $\tau$ is regular or rooted, and \emph{reduced} if $\tau$ is regular or $i=R$.

Let $\shk^{\rm key}_a$ be the class of the roots $\rcKey$ of the plantings of $\shu$ with the side $a$, let $\shk^{\rm rg}_t=\rcOp(\trh,i)(t,1)$ and $\shk^{\rm nf}_t=\rcNrm(\trh,i)(t,1)$. The \emph{key windows} of $(t,a,\shy)$ are the sets $\shwing(\shu,t,\shy,a,K)$ for the key cores $K$. A \emph{next-pass unknown} is an unknown of $(\trh,\shlev,i+1)$ that is tagged $(\shid,\gr')$.
\end{definition}

The set $X$ and all supersets of base-large sets are base-large, and $\shKeys^e_{t,a}(\shy)$ is a sum on the triples $(W;\{\shk^{\rm key}_a\})$ with key windows $W$ of $(t,a,\shy)$.

\begin{lemma}\label{pke-from-three-xors:shift:lem:hull}
Let $i\ge2$, and let $Y,Y'$ be carriers of $\shu$ of term width $W(\trh,i)$. Then $x=Y\sqcup Y'$ is a remainder grid, $\set x\subseteq\set Y\cap\set{Y'}$ and $\set{x\setminus \trh}\subseteq\set{Y\setminus \trh}$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{pke-from-three-xors:noise:lem:merge}(c) with $r=1$, and Lemma~\ref{pke-from-three-xors:shift:lem:num}(d).
\end{proof}

\begin{lemma}\label{pke-from-three-xors:shift:lem:rw1}
Let $Y,Y'$ be carriers of bins and $\theta$ a $(\text{current literals},\Upsilon)$-term. If $(\set Y\cap\set{Y'})\cup\set\theta\subseteq F$ and $F\cup G$ is base-large, then $(F,G)$ is a remainder pair.
\end{lemma}
\begin{proof}
Take the remainder grid $\mathbf 0$ if $i\le1$ and $Y\sqcup Y'$ otherwise (Lemma~\ref{pke-from-three-xors:shift:lem:hull}), $\delta_1=0$, and as $\mu$ a term that witnesses that $F\cup G$ is base-large. It consists of nodes and marks of grade $\shih<\max(i+1,2)$ if $\trh=\trIn$, and of nodes otherwise.
\end{proof}

\begin{lemma}\label{pke-from-three-xors:shift:lem:rw2}
Let $\shd,\shd'$ be unknown terms of $\shu$, let $Y''$ be near the header of $\shd'$ and $\theta$ an $(\Own^\fon,\Upsilon)$-term. If $(\set{Y''}\cap\set{Y_\shd})\cup(B_{\shd'}\cap\set\theta)\subseteq F$ and $\Gamma_{\shd'}\subseteq F\cup G$, then $(F,G)$ is a remainder pair.
\end{lemma}
\begin{proof}
Write $\shxo,\beta,\mu$ for the parts of $\shd'$. We use the same grid $x$ for both inclusions in Definition~\ref{pke-from-three-xors:shift:def:restwin}.
If $i\le1$, take $x=\shxo$ and $\delta_1=0$. This filter fits $\shid$ and has no list of $\trh$.
If $i\ge2$, take $x=Y''\sqcup Y_\shd$ and $\delta_1=\delta$. The two carriers have the same grades $\gr$ and fit $\shid$ because they belong to the same batch. Lemma~\ref{pke-from-three-xors:shift:lem:hull} gives a remainder grid with
\[
 \set x\subseteq\set{Y''}\cap\set{Y_\shd},
 \qquad
 \set{x\setminus\trh}\subseteq\set{Y''\setminus\trh}
 \subseteq\set{Y_{\shd'}\setminus\trh}=\set\shxo .
\]
The second inclusion on the right uses nearness. In both cases $\set x^\flat\subseteq F$ and, with $H=\set{x\setminus\trh}$,
\[
 H\cap\set{\beta\cup\theta}\subseteq B_{\shd'}\cap\set\theta\subseteq F,
 \qquad H\cap\set\mu\subseteq\Gamma_{\shd'}\subseteq F\cup G .
\]

The mark term $\mu$ remains admissible at $i+1$. The term $\beta\cup\theta$ has at most $\shWo_i+\Upsilon\le\shWo_{i+1}$ elements. The literals in $\Own^\fon$ are current. Every non-node in $\beta$ is a remainder literal of grade $\delta_1$ by the entry rule for $i\le1$ and by $\beta=\mu$ and (Mark grade) for $i\ge2$.

For consistency, a conflict would require a non-node of $\beta$ sharing a source, hence a color, with a normal-form holder. At $i=0$ every such literal of $\beta$ has a track above $\trh$. At $i=1$ the only other possibility is a literal of color $(\trh,1)$, whose source the entry rule excludes from $\shk_0$ and all holders at $(\trh,1)$. These include all remaining normal-form holders. At $i\ge2$ a non-node of $\beta$ is a mark of color $(\trIn,\delta)$ with $\delta<i$, whereas the holder has color $(\trh,i)$. This exhausts the possibilities.
\end{proof}

\begin{lemma}\label{pke-from-three-xors:shift:lem:rwk}
Let $\shy\ne\shy'$ be bins, $W$ a key window of $(t,0,\shy)$, $W'$ a key window of $(t,1,\shy')$, and let $G$ be base-large. Then $(W\cap W',G)$ is a remainder pair.
\end{lemma}
\begin{proof}
Let $K,K'$ be the key cores. By Lemma~\ref{pke-from-three-xors:shift:lem:plane}, $\nzz_\shy\ne \nzz_{\shy'}$. By Lemma~\ref{pke-from-three-xors:noise:lem:elem}(a), (c) the term $\theta=\zeta(\nzz_\shy,\nzz_{\shy'},K,K')$ is consistent, it consists of at most $2n_c+2$ nodes and literals of the color $(\trh,\shih)$, and $\set\theta\subseteq W\cap W'$. It is the union of $K$, $K'$ and two literals of the holder $\pl^\circ(\trh,i)$, so none of its literals is late if $i=0$ (Lemma~\ref{pke-from-three-xors:shift:lem:use}(c)). If $Y,Y'$ are the carriers of the two bins, their sets lie in $W,W'$, respectively. Thus $(\set Y\cap\set{Y'})\cup\set\theta\subseteq W\cap W'$, as required by Lemma~\ref{pke-from-three-xors:shift:lem:rw1}.
\end{proof}

\begin{lemma}\label{pke-from-three-xors:shift:lem:cls}\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Children of classes that are holders of $\shu$ are next-pass. The members of $\foOp(\rcOp(\trh,i))$ are regular.
\item If $\tau$ is small for the normal form of $\shu$, then $\tau$ and $\shto+\tau$ are regular.
\item $\{\shk^{\rm key}_0,\shk^{\rm rg}_t\}$ and $\{\shk^{\rm key}_0,\shk^{\rm key}_1\}$ are rooted.
\item Let $\trh=\trIn$, and let $\foK$ be the set of the classes $\rcShr(i,b,\mathsf j)$. The members of $\foDisp(\foK,3)$ and of $\foDisp(\foK,2)+\{\{\shk^{\rm nf}_t\}\}$ are regular.
\end{enumerate}
\end{lemma}
\begin{proof}
Note that $i<R$ implies $\shih<R$.

(a) Use Lemmas~\ref{pke-from-three-xors:shift:lem:use}(a), (b), \ref{pke-from-three-xors:shift:lem:col}(a), (d) and~\ref{pke-from-three-xors:forest:lem:class}(a).

(b) The multiset $\tau$ is regular by (a) and $3|\shks|\le\sho_{i+1}$. For $i\ge2$, $\shto$ is empty. Let $i\le1$. A class in $\shto$ is next-pass by (Old antichain), (Early passes) and its color $(\trh,2)$. It is incomparable with $\shk_0$ by (Old antichain) and with the other classes that are normal-form holders since it is old at $(\trh,i)$; so it is incomparable with their children (Lemma~\ref{pke-from-three-xors:forest:lem:class}(b)). The size is at most $\sho_i+3$.

(c) For $\trh\ne\trIn$ the class $\shk^{\rm key}_a=\rcKey(\trh,i,a,\trh')$ is next-pass by Lemma~\ref{pke-from-three-xors:shift:lem:col}(c), and for $\trh=\trIn$ it is $\rcItem(i,a)$. The class $\shk^{\rm rg}_t$ is next-pass by (a), and in each multiset the root classes differ.

(d) The members of $\foK$ are next-pass, and they are root classes other than $\rcNrm(\trIn,i)$; the class $\shk^{\rm nf}_t$ is next-pass by (a).
\end{proof}

\begin{lemma}[The sharing]\label{pke-from-three-xors:shift:lem:shr}
Let $\trh=\trIn$, and let $\shy,\shy'$ be bins with the carriers $Y,Y'$. Here \emph{large} means large for $\shSt_i$.
\begin{enumerate}[label=(\alph*)]
\item $\shLf_t(\shy)$ is a sum on triples $(\alpha_t(\shy,K);\tau)$ with regular $\tau+\{\shk^{\rm nf}_t\}$, and $\shRg_t(\shy)$ is a sum on triples $(\beta_t(\shy,\fom);\{\shk^{\rm nf}_t\})$.
\item $\set Y$ lies in the carrier of $\shy$ in $\shSH(\shu,t)$. The family $\shCP(\shy,e)$ is alike for the class $\rcCp(i)$, the cut $\shPC(\shu,\shy)$ and the set $\set Y$.
\item If $\set Y\cap\set{Y'}\subseteq F$, $F$ is large in some $\beta_t(\shy',\fom)$ and $G$ is base-large, then $(F,G)$ is a remainder pair. If the carrier inclusion and the condition on $G$ hold, it suffices that $F$ is large, since then it is large in every $\beta_t(\shy',\fom)$.
\item If $\shy'\ne\shy$ and $G$ is base-large, then $(\alpha_t(\shy',K)\cap\beta_t(\shy,\fom),G)$ is a remainder pair.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Theorem~\ref{pke-from-three-xors:forest:thm:norm}(b) and Lemma~\ref{pke-from-three-xors:shift:lem:cls}(b) it is enough to show that a left term $\theta$ of $(\fot,t)$ is a $(\text{left literals for }(i,t),n_c)$-term. By Lemma~\ref{pke-from-three-xors:shift:lem:nrm} it has at most $n_c$ elements, which are nodes, the literal $\qdcell(\qdso_i,t)$, and literals of normal-form holders other than $\rcNrm(\trIn,i)$. The latter are current, and they share a source with none of $\rcNrm(\trIn,i)$, $\shsh^\circ(i)$, $\shSt^\circ(i)$ by Lemmas~\ref{pke-from-three-xors:shift:lem:use}(a) and~\ref{pke-from-three-xors:shift:lem:own}(b).

(b) The first claim holds by definition. With Theorem~\ref{pke-from-three-xors:forest:thm:share}(b) it gives the condition on windows; the roots are named by Lemma~\ref{pke-from-three-xors:shift:lem:root}(a).

(c) Let $l$ be a literal of $\shsh(i)$ with $\set l\subseteq\shNC(\shu,\shy')$, and let $L$ be the $(\Own^{\rm st}_i,20)$-term with $\beta_t(\shy',\fom)\cap\set L\subseteq F$. The pools of the holders $\rcNrm(\trIn,i)$, $\shsh^\circ(i)$, $\shSt^\circ(i)$ are pairwise non-conflicting, so $\theta=\foco(\qdso_i,t,\fom)\cup\{l\}\cup L$ is a $(\text{current literals},\foc+22)$-term, and $\set\theta\subseteq F$. Apply Lemma~\ref{pke-from-three-xors:shift:lem:rw1}.

(d) If $\alpha_t(\shy',K)=X$, apply (c) to $\shy,\shy$ with $F=\beta_t(\shy,\fom)$. It contains $\set Y$ and is large in itself, witnessed by the empty term. Otherwise $K$ is a $(\text{left literals for }(i,t),n_c)$-term; let $\theta=K\cup\foco(\qdso_i,t,\fom)\cup\nzpc_{\shsh(i)}(\shtg\shy',\shtg\shy)$. A left literal other than $\qdcell(\qdso_i,t)$ shares a source with neither $\rcNrm(\trIn,i)$ nor $\shsh^\circ(i)$, and the pools of these two holders are non-conflicting. So $\theta$ is consistent. It has at most $n_c+\foc+3$ elements, which are nodes or current literals, and its set lies in both windows. Apply Lemma~\ref{pke-from-three-xors:shift:lem:rw1}.
\end{proof}

\begin{lemma}[Posted factors]\label{pke-from-three-xors:shift:lem:posted}
The polynomial $\shOut^e_{t,1}(\shy)$ is a sum on triples $(W;\{\shk^{\rm rg}_t\})$ with key windows $W$ of $(t,1,\shy)$. The polynomial $\shOut^e_{t,0}(\shy)$ is a sum on triples $(W,G,\tau)$, where $W$ is a key window of $(t,0,\shy)$, $G$ is base-large and $\tau+\{\shk^{\rm rg}_t\}$ is regular. If $\trh=\trIn$, the second statement holds for $\shLf^e_t(\shy;b)$ and all families of tables $b_{t',\shy,z}$ blind to the windows $W(\shy,z)$ of $\shSH(\shu,t')$.
\end{lemma}
\begin{proof}
Let $\qdso=\fosrc\rcOp(\trh,i)$ and $\blp=\shplane(\shu,t)$, so that $\cell_\blp=\qdcell(\qdso,t)$ by (Cells). Let $K\ni\cell_\blp$ be a consistent term of at most $n_c$ elements, each a node or a literal of a holder of $\shu$ other than $\pl^\circ(\trh,i)$. Then $K$ is a key core of $(\shu,t,0)$: its literals are current, their source is not $c_\blp$ by Lemma~\ref{pke-from-three-xors:shift:lem:own}(b), and they do not conflict with $\cell_\blp$. If $K=\foco(\qdso,t,\fom)$, it is also a key core of $(\shu,t,1)$.

\emph{Side $1$.} The polynomial is a sum on triples with the windows $\set Y\cup(\set{\foco(\qdso,t,\fom)}\cap\shPC(\shu,\shy))$, by Theorem~\ref{pke-from-three-xors:forest:thm:norm}(b) if $\trh\ne\trIn$, where $\shNC=\shPC$, and by Lemmas~\ref{pke-from-three-xors:forest:lem:open}(c) and~\ref{pke-from-three-xors:shift:lem:shr}(b) if $\trh=\trIn$.

\emph{Side $0$, $\trh\ne\trIn$.} Use Theorem~\ref{pke-from-three-xors:forest:thm:norm}(b). A left term is a term $K$ as above by Lemma~\ref{pke-from-three-xors:shift:lem:nrm}, and the multidegree is as claimed by Lemma~\ref{pke-from-three-xors:shift:lem:cls}(b).

\emph{Side $0$, $\trh=\trIn$.} A cofactor is on a triple $(W',\emptyset,\emptyset)$ with $W'=W(\shy,z)$, for $b=\shsnd$ by (Share form) of Definition~\ref{pke-from-three-xors:forest:def:share}. By Lemma~\ref{pke-from-three-xors:forest:lem:open}(c), $\shLf^e_t(\shy;b)$ is a sum on triples
\[(W'\cap(\set Y\cup(\set{\foco(\qdso,t,\fom)}\setminus\shPC(\shu,\shy))),\ W',\ \{\rcCp(i)(t,0)\}).\]
By Theorem~\ref{pke-from-three-xors:forest:thm:share}(b) and Lemma~\ref{pke-from-three-xors:shift:lem:shr}(b), $W'$ is base-large and contains $\set Y\cup\set L$ for an $(\Own^{\rm st}_i,20)$-term $L$. The pools of the holders $\shSt^\circ(i)$ and $\rcCp(i)$ are non-conflicting, so $K=L\cup\foco(\qdso,t,\fom)$ is a term as above, with at most $\foc+21$ elements, and its key window lies in the first entry of the triple. Use Lemma~\ref{pke-from-three-xors:shift:lem:cls}(a).
\end{proof}

\clearpage
\begin{lemma}\label{pke-from-three-xors:shift:lem:raw}
Let $A_\shd\in\shSp(\shd)$ for all unknown terms $\shd$ of $\shu$. Then $\shrest{all}(\shd)$, $\shrest{data}(\shd)$, $\shrest{pad}(\shd)$, $\shrest{bin}(\shy)$ and $\shCross(\shu,\shpay)$ are sums on preliminary triples.
\end{lemma}
\begin{proof}
For each summand we give both a remainder pair $(F,G)$ and a multidegree $\tau$ on that pair. The table follows the expansion in Constructions~\ref{pke-from-three-xors:shift:con:share} and~\ref{pke-from-three-xors:shift:con:rest}. Put $G_\shd=\set{Y_\shd}\cup B_\shd\cup\Gamma_\shd$ as in Theorem~\ref{pke-from-three-xors:forest:thm:norm}. In the product rows subscripts denote sides and the two bins differ.
\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Summand & First window $F$ & Second window $G$ & $\tau$\\
\midrule
$\shrest{open}$ & Lemma~\ref{pke-from-three-xors:shift:lem:rw1}, $Y'=Y$ & $X$ & regular\\
$\shrest{all}(\shd)$ & Lemma~\ref{pke-from-three-xors:shift:lem:rw2}, header $\shd$ & $G_\shd$ & regular\\
$\shrest{data}(\shd)$ & Lemma~\ref{pke-from-three-xors:shift:lem:rw2}, header $\shd'$ & $G_{\shd'}$ & regular\\
$\shrest{pad}(\shd)$ & Lemma~\ref{pke-from-three-xors:shift:lem:rw2}, header $\shd'$ & $X$ & regular\\
$\shOut_0\shOut_1$ & $W\cap W'$ (Lemma~\ref{pke-from-three-xors:shift:lem:rwk}) & base-large by Lemma~\ref{pke-from-three-xors:shift:lem:posted} & regular\\
$\shKeys_0\shOut_1$, $\shKeys_0\shKeys_1$ & $W\cap W'$ (Lemma~\ref{pke-from-three-xors:shift:lem:rwk}) & $X$ & rooted\\
$\shrest{shr}$ & Lemma~\ref{pke-from-three-xors:shift:lem:shr}(c),(d) & base-large by (Remainder form) & regular\\
Foreign shares & $F(o',\psi)\cap W(o)$ & $G(o',\psi)\cap W(o)$ & regular\\
$\shrest{cov}$ & Lemma~\ref{pke-from-three-xors:shift:lem:rw1}, $Y'=Y$ & $W(\shy,z)$ & regular\\
\bottomrule
\end{tabular*}
\end{center}
\emph{Normal form.} Apply Theorem~\ref{pke-from-three-xors:forest:thm:norm}(e) with $T_\shd=\{\shto\}$.
Lemma~\ref{pke-from-three-xors:shift:lem:cls}(b) gives regularity for both $\tau_0$ and $\shto+\tau_0$.
For $\shrest{open}(\shy)$ use Lemma~\ref{pke-from-three-xors:shift:lem:rw1} with $Y'=Y$ and $G=X$.
For $\shrest{data}(\shd)$ and $\shrest{pad}(\shd)$ the carrier of the bin near $\shd'$ serves as $Y''$ in Lemma~\ref{pke-from-three-xors:shift:lem:rw2}. The second window contains $\Gamma_{\shd'}$ in either case.

For $\shrest{all}(\shd)$ single out the index $0$. By (Enough bins) there is one carrier $Y''$ near $\shd$ with $\set{Y''}\subseteq\set{Y_{\shd_j}}$ for every $j\ne0$. Nearness also gives $\set{Y''}\subseteq\set{Y_\shd}$. Thus
\[
 \set{Y''}\cap\set{Y_{\shd_0}}\subseteq\set{Y_\shd}\cap\bigcap_j\set{Y_{\shd_j}} .
\]
For a single index take $Y''=Y_\shd$. Apply Lemma~\ref{pke-from-three-xors:shift:lem:rw2} with $\shd_0,\shd,Y''$ in that order, so the two extra sets $B_\shd$ and $\Gamma_\shd$ come from the same header.

\emph{$\shrest{key}_{t,e}(\shy)$ and $\shCross(\shu,\shpay)$.} The posting identity of Lemma~\ref{pke-from-three-xors:forest:lem:rekey} first replaces side $0$, then side $1$ in a product already carrying $\shKeys_0$. Thus no $\shOut_0\shKeys_1$ term occurs. Including the cross terms leaves only products $\shOut_0\shOut_1$, $\shKeys_0\shOut_1$, $\shKeys_0\shKeys_1$ of polynomials of one type, of the sides $0$ and $1$ and of different bins. By Lemma~\ref{pke-from-three-xors:shift:lem:posted} each is a sum on triples $(W\cap W',G,\tau)$ as in Lemma~\ref{pke-from-three-xors:shift:lem:rwk}, where $\tau$ is regular in the first case and rooted in the others (Lemma~\ref{pke-from-three-xors:shift:lem:cls}(c)).

Now let $\trh=\trIn$.

\emph{$\shrest{shr}_t(\shy)$.} By Lemma~\ref{pke-from-three-xors:shift:lem:shr}(a), condition (Remainder form) of Definition~\ref{pke-from-three-xors:forest:def:share} applies with $T'=\{\{\shk^{\rm nf}_t\}\}$ and the set $T$ of the $\tau$ with regular $\tau+\{\shk^{\rm nf}_t\}$. The multidegrees are regular by the choice of $T$ and Lemma~\ref{pke-from-three-xors:shift:lem:cls}(d). Use Lemma~\ref{pke-from-three-xors:shift:lem:shr}(d) in case (i) and (b), (c) in case (ii).

\emph{Foreign shares.} Fix distinct pairs $o'=(\shy',z')$ and $o=(\shy,z)$ in one bucket. Their bins may coincide. Their kinds agree. For each piece $\psi$ of $z'$ put $F'=F(o',\psi)$ and $G'=G(o',\psi)$. By (Share form) and Lemma~\ref{pke-from-three-xors:forest:lem:op}(c), the terms of $\shfst_{t,o'}+\shcv'_{t,o'}$ for this piece are on triples $(F',G',\tau)$ with regular $\tau$ by Lemma~\ref{pke-from-three-xors:shift:lem:cls}(a),(d). For the opened root we may shrink the second window from $X$ to $G'$. Multiplication by $\shsnd_{t,o}$ gives the triple
\[
 (F'\cap W(o),\,G'\cap W(o),\,\tau).
\]
For this same piece, Theorem~\ref{pke-from-three-xors:forest:thm:share}(b),(c) and injectivity of the naming give largeness of the first window and base-largeness of the second. The first contains $\set{Y'}\cap\set Y$ by Theorem~\ref{pke-from-three-xors:forest:thm:share}(b) and Lemma~\ref{pke-from-three-xors:shift:lem:shr}(b). Thus Lemma~\ref{pke-from-three-xors:shift:lem:shr}(c) applies even when $\shy'=\shy$.

\emph{$\shrest{cov}_e(\shy;\shsnd)$.} With $W'$ and $L$ as in the proof of Lemma~\ref{pke-from-three-xors:shift:lem:posted}, Lemma~\ref{pke-from-three-xors:forest:lem:open}(c) gives triples $(W'\cap(\set Y\cup\set{\theta'}),W',\tau)$ with an $(\Own(\fosrc\rcCp(i)),2\foc)$-term $\theta'$ and $\tau\in\foOp(\rcCp(i))$. The term $L\cup\theta'$ is a $(\text{current literals},2\foc+20)$-term. Use Lemmas~\ref{pke-from-three-xors:shift:lem:rw1} and~\ref{pke-from-three-xors:shift:lem:cls}(a).
\end{proof}

\begin{lemma}\label{pke-from-three-xors:shift:lem:lv}\label{pke-from-three-xors:shift:lem:adm}\label{pke-from-three-xors:shift:lem:np}
Let $A_\shd\in\shSp(\shd)$ for all unknown terms $\shd$ of $\shu$. Then $\shRest(\shu,A,\shpay)$ is a sum on reduced triples, it lies in $\shAdm(\trh,\shlev,i+1)$, and it is $0$ unless $\shpay$ is a next-pass unknown.
\end{lemma}
\begin{proof}
\emph{Expansion.} Lemma~\ref{pke-from-three-xors:forest:lem:expand}(b) preserves both windows of each preliminary triple of Lemma~\ref{pke-from-three-xors:shift:lem:raw}. At $i=R$ this suffices. For $i<R$ a next-pass class has color $(\trh,\shih+1)$ with $\trh\ne\trP$, so $\shlv$ fixes it by Lemma~\ref{pke-from-three-xors:shift:lem:col}(b). In a rooted multidegree only $\rcItem(i,a)$ needs expansion. Its depth-$d_0$ descendants are old at $i+1$, have color $(\trIn,\shih+1)$ and have no copy root. Each resulting antichain is nonempty and has size at most $2\cdot2^{d_0}=2^R\le\sho_{i+1}$.

\emph{Roots and unknowns.} By Theorem~\ref{pke-from-three-xors:forest:thm:norm}(c), Lemma~\ref{pke-from-three-xors:forest:lem:open}(b) and the constructions, every root read was already admitted or belongs to $\shu$. Both kinds are admitted at $i+1$ by Lemma~\ref{pke-from-three-xors:shift:lem:root}(c),(d) and (Earlier passes). Expansion preserves roots. Terms and bins have tags $(\shid,\gr')$. A mixed pair takes one wire from each of two bins with these tags, and the wire conditions are coordinatewise. Mixed juntas have empty tags and read at most $2\cdot 2^{i+2}=2^{(i+1)+2}$ bits.
\end{proof}

\pdfbookmark[3]{Passing a remainder to the next record}{remainder-pass}
\begin{lemma}[Remainders]\label{pke-from-three-xors:shift:lem:rest}
Let $A_\shd\in\shSp(\shd)$ for all unknown terms $\shd$ of $\shu$. Then $\shRest(\shu,A,\shpay)\shDesc(\shu)$ is cancellable in $\shnext(\shu,\shpay)$ for every formal unknown $\shpay$.
\end{lemma}
\begin{proof}
By Lemmas~\ref{pke-from-three-xors:shift:lem:lv} and~\ref{pke-from-three-xors:forest:lem:mon}(h), it suffices to take a next-pass unknown $\shpay$ and one admitted summand $f$ on a reduced triple $(F,G,\tau)$. Choose the same witnesses $x,\theta,\delta_1,\mu$ for both inclusions in Definition~\ref{pke-from-three-xors:shift:def:restwin}. With $H=\set{x\setminus\trh}$,
\[
  \set x^\flat\cup(H\cap\set\theta)\subseteq F,\qquad
  H\cap\set\mu\subseteq F\cup G .
\]
The grid $x$ and the tags $\vartheta_a=\shtag_a(\shpay)$ fit $\shid$. We must preserve a common label.

\emph{Pass $0$ to pass $1$.}
Now $x$ is a filter at $1$, $H=\set x$, and $\delta_1=0$. Fix a summand $\fox r$ of $\shDesc(\shu)$, with $r=\rcCopy(\trh,g^-,o)$. Since $g^-\ne g_*$, Lemma~\ref{pke-from-three-xors:noise:lem:helper}(a) gives $W\in\nzX(g^-)$ with $\set W\subseteq\fowin r$. The term $\theta$ has at most $\shWo_1=n_s$ nodes and literals near $\trh$. Corollary~\ref{pke-from-three-xors:noise:cor:states}(a) and Lemma~\ref{pke-from-three-xors:shift:lem:tag}(c) give a state of $(g^+,g^+)$ satisfying
\[
 Y=(1,\theta\cup\{x,\vartheta_0,\vartheta_1\})\wedge W,\qquad
 \set Y\subseteq(H\cap\set\theta)\cap\fowin\shpay\cap\fowin r .
\]
The current literals used here avoid all late sources, including the copy class. Hence $\theta$ is an entry term for this class. Also $\tau$ is regular and excludes that root class, so it is postponed at pass $1$. Apply Lemma~\ref{pke-from-three-xors:shift:lem:pay1} with $(Y,x,\theta,\mu)$ and sum over $o$.

\emph{Pass $i$ to pass $i+1$ for $1\le i\le R$.}
Here $\shDesc(\shu)=1$. Set $x^+=\push(x,\trh,\theta,\delta_1)$. The index of the new term is $i$. The pool $\Al(\trh,i,\delta_1)$ allows current literals and, at $i=1$, literals on higher tracks. The mark alternative requires $\trh=\trIn$ and $1\le\delta_1<i$, so Lemma~\ref{pke-from-three-xors:shift:lem:own}(c) applies. Lemmas~\ref{pke-from-three-xors:noise:lem:push}(a),(b) and~\ref{pke-from-three-xors:noise:lem:shape}(b) give content shape $(\trh,i+1)$, term width $\shWo(\trh,i+1)$ and $x^+\setminus\trh=x\setminus\trh$. In particular,
\[
 \set{x^+}=
 \begin{cases}
 H\cap\set\theta & i=1\quad\text{(first term)},\\
 H\cap\set\theta & i=2\quad\text{(index $1$ is discarded)},\\
 \set x\cup(H\cap\set\theta) & 3\le i\le R .
 \end{cases}
\]
In each case $\set{x^+}\subseteq F$ and $\set{x^+}\cup(H\cap\set\mu)\subseteq F\cup G$.

\emph{One label for all three grids.}
Only $\pos_{\trh,i}(\theta)$ adds constraints to the old positives. For $i=1$ its non-node literals are near $\trh$. For $i\ge2$ they have color $(\trh,i)$, since earlier marks do not enter this positive part. These literals are unused by $x,\vartheta_0,\vartheta_1$ by Lemma~\ref{pke-from-three-xors:noise:lem:grid}(e), and nodes cause no conflicts. By Lemma~\ref{pke-from-three-xors:noise:lem:push}(c),(d),
\[
 \pos(x^+)\cup\pos(\vartheta_0)\cup\pos(\vartheta_1)
 \quad\text{is consistent and has size at most }3\nzF(R+1)\wt\le n_R .
\]
Lemma~\ref{pke-from-three-xors:noise:lem:ids}(b) gives a common reference label $\shid'$ with tag grades unchanged. By Lemma~\ref{pke-from-three-xors:forest:lem:mon}(b), $f$ is on $(\set{x^+},H\cap\set\mu,\tau)$. If $i<R$, regularity makes $\tau$ open at $i+1$. If $i=R$, the terminal accepts every multidegree. Lemma~\ref{pke-from-three-xors:shift:lem:pay2} applies in both cases.

The category fixes neither label nor grades, so all summands add in $\shPay(\shnext(\shu,\shpay))$.
\end{proof}

\clearpage
\subsection{Induced terms, initial terms and transfers}\label{pke-from-three-xors:shift:sec:birth}

Three summands of $\shOwed(A,\shp)$ are still to be checked. Of these, it is the induced terms that could have made the windows shrink forever. The hard part for them was settled in Proposition~\ref{pke-from-three-xors:noise:prop:product}, which found for each a state to act as its carrier.

 For a tree gate $\shw$ let $\shcut(\shw)$ be its tag; on tree wires let $\shcut(\shw)=\mathbf 0$.

\begin{lemma}\label{pke-from-three-xors:shift:lem:feed}
Let $\shx$ be a planting of $\shu$ with $\shw=\shwire(\shx)\ne1$, let $(\trh',\shlev')=\shbelow(\trh,\shlev,i)$, and let the public tables be blind to their windows.
\begin{enumerate}[label=(\alph*)]
\item The wire $\shw$ has the level $\shlev'$. If $\trh'=\trTr_{j,p}$, then $\shw=\shob{node}(\shx',\gamma)$ with an item of pass $j$. If $\trh'=\trG_p$, then $\shw$ is a tree gate or a wire $\shob{leaf}(\shob{tree}(\shx',\gamma))$. If $\trh'=\trIn$, then $\shw$ is a tree gate. The grid $\shcut(\shw)$ is a filter of $\trh'$ of term width $\foc$ at every pass.
\item If $\shspread(\shw,\shpay)\ne0$, then $\shpay$ is an unknown of $(\trh',\shlev',0)$, $\fowin\shw\subseteq\fowin\shpay$, and $\shcut(\shw)$ is compatible with $\shpay$.
\item If $T\subseteq\fowin\shw$, then $\shspread(\shw,\shpay)$ is blind to $T\cup\set{\shcut(\shw)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $\trh=\trIn$, then $\shw=\shob{node}(\shx,\foemp)$ has the level $L_0$ and $\shx$ has the pass $i$. Otherwise $\shw$ is an entry of an unknown of $(\trh,\shlev,i)$, and a tree wire has the form $\shob{leaf}(\cdot)$ if and only if its level is $E+1$. For the last claim use Lemma~\ref{pke-from-three-xors:shift:lem:tag}(b); on level $0$ the grid is $\mathbf 0$.

(b) On level $0$, $\shpay$ is a $1$-junta with window $X$ and $\shcut(\shw)=\mathbf 0$. Otherwise a nonzero summand comes from a proper pair $(\shw,\she)$. Its tails form an unknown by part~(a) and Definition~\ref{pke-from-three-xors:shift:def:wire}. Lemma~\ref{pke-from-three-xors:shift:lem:wire} gives the window inclusion.

For compatibility, the cut of a tree wire is empty even when its tag is nonempty. For a node $\shob{node}(\shx',\gamma)$ every tail different from $1$ has the item tag $\shtag(\shx')$. For a leaf $\shob{leaf}(\shob{tree}(\shx',\gamma))$ the gate tail has the list $\shlist(\shx',\gamma)$. For a positive-level tree gate the cut and all positive-level gate tails use this same list. Unit and level-zero tails have empty tags. Thus the cut and both tags are each either $\mathbf 0$ or one common grid $x^*$. A reference label fitting $x^*$ and its grades work simultaneously by Lemma~\ref{pke-from-three-xors:shift:lem:tag}(a),(b).

(c) On a tree wire or a level-zero gate the spread is constant, as required since $\set{\mathbf 0}=X$. On a positive-level gate it is blind to $\fowin\shw$ by Lemma~\ref{pke-from-three-xors:shift:lem:run}(a), which suffices since $\set{\shcut(\shw)}\subseteq\fowin\shw$ by Lemma~\ref{pke-from-three-xors:shift:lem:tag}(b).
\end{proof}

\begin{lemma}[Induced terms]\label{pke-from-three-xors:shift:lem:birth}
If the public tables are blind to their windows, then $\shBirth(\shp)$ is cancellable in $\shp$.
\end{lemma}
\begin{proof}
Let $\shx=(\shu,t,\shy,a,K)$ be a planting, $\shp=\shbp(\shx,\shV,\shpay)=(\trh',\shlev',i',\sigma(\shV),\shpay)$, $\shw=\shwire(\shx)\ne1$ and $\shspread(\shw,\shpay)\ne0$. Let $o$ be a window index of $\shV$ and $r=\rcCell(\shother(\shx),\shV,o)$, a root as in (Entry roots) for $(\trh',\shlev')$ of class $\rcEntry(\trh')$.

\emph{The hypotheses on $r,Y,\shxo,\beta,\mu$.} By Lemma~\ref{pke-from-three-xors:shift:lem:leg} and Proposition~\ref{pke-from-three-xors:noise:prop:product}, $Y=\St(\shleg(\shx),o)$ is a state of $\sigma(\shV)$ with $\set Y\subseteq\fowin r\cap\shwing(\shx)\cap\fowin\shw$. Let $\shxo=\shcut(\shw)$ and $\mu=\emptyset$. Let $\beta=\emptyset$ if $\trh=\trIn$ and $\beta=\zeta(\shx)$ otherwise; in the second case $\beta$ is a consistent term of at most $n_c+1$ nodes and literals of the color $(\trh,\shih)$, $\set\beta\subseteq\shwing(\shx)$ (Lemma~\ref{pke-from-three-xors:noise:lem:elem}(a), (c)), and $\trh$ is above $\trh'$ (Lemma~\ref{pke-from-three-xors:shift:lem:storey}). By Lemma~\ref{pke-from-three-xors:shift:lem:feed}(a), (b) the hypotheses of Lemma~\ref{pke-from-three-xors:shift:lem:pay1} on $r,Y,\shxo,\beta,\mu$ hold at $\shp$.

\emph{The factors.} Put $F=\set Y\cup(\set\shxo\cap\set\beta)$. We claim that $\shfac(\shx)\in\shAdm(\trh',\shlev',i')$ is a sum on triples $(F;\tau)$ with $\tau$ postponed for $(\trh',i',\rcEntry(\trh'))$.
At $\trh=\trIn$ the factor is $1$. There are no vertex windows to check, even though $F=X$, and the empty multiset is postponed.
Otherwise $F\subseteq\shwing(\shx)$ and the root is admitted by (Key roots). By Lemma~\ref{pke-from-three-xors:forest:lem:expand}(a) the multidegrees are antichains of at most $2^{R-\shih}$ classes of depth $R-\shih$ below $\rcKey(\trh,i,a,\trh')$. They have color $(\trh',2)$ by Lemma~\ref{pke-from-three-xors:shift:lem:col}(c), even when $i=R$ and the expansion depth is zero. Their root class differs from both the entry and copy classes of $\trh'$.

In either case $\shspread(\shw,\shpay)$ is blind to $\set Y\cup\set\shxo=F\cup(\set\shxo\cap\set\mu)$ by Lemma~\ref{pke-from-three-xors:shift:lem:feed}(c), since $\set\mu=X$. Hence $\shspread(\shw,\shpay)\shfac(\shx)\,\fox r$ is cancellable by Lemma~\ref{pke-from-three-xors:shift:lem:pay1}.
\end{proof}

\begin{lemma}[Initial terms]\label{pke-from-three-xors:shift:lem:start}
The polynomial $\shStart(\shp)$ is cancellable in $\shp$.
\end{lemma}
\begin{proof}
Let $\fox r$ be a summand and $\shp=(\trIn,0,1,(g,g),\shs)$, where $\shs$ is a $1$-junta. If $r=\rcShift(P)$, let $Y=(1,P)$. If $r=\rcLink(\lnv,\lny,e)$, let $Y=(1,W^1)$ for the window pair $W=W_{\lnv,\lny}$ of $\blB$ (Construction~\ref{pke-from-three-xors:noise:con:system}), which is formed with the codes of $\nzc'$. In both cases $Y$ is a state of every frame pair by Corollary~\ref{pke-from-three-xors:noise:cor:states}(c), (d), and $\set Y\subseteq\fowin r$, in the second case by Lemma~\ref{pke-from-three-xors:noise:lem:helper}(a) for $\blB$. Apply Lemma~\ref{pke-from-three-xors:shift:lem:pay1} with $\shxo=\mathbf 0$, $\beta=\mu=\emptyset$ and $f=1$.
\end{proof}

\begin{lemma}[Transfers]\label{pke-from-three-xors:shift:lem:ride}
For a terminal $\shf$ with the content $x$ and a table $C$ blind to $\set x$, the polynomial $C\,\shRide(\shf,\shp)$ is cancellable in $\shp$.
\end{lemma}
\begin{proof}
For a sink the polynomial is $0$. Let $\shf=(\trh,\shlev,\shpay,g,x)$, $\trh=\trTr_{j,p}$, $\shpay=(\shw_0,\shw_1)$, $i^+=\shjh+1$, and fix $e,e'$ with $\shp=(\trIn,0,i^+,(g,g),\shs)$, $\shs=\shboth(\shcs(\shw_0),e,\shcs(\shw_1),e')$. This is a $2^{j+3}$-junta, hence an unknown of $(\trIn,0,i^+)$. Let $x$ fit $\shid$, let $\shpay$ be tagged $(\shid,\gr')$, and put $\vartheta_a=\shtag_a(\shpay)$.

\emph{One label and two merges.} Use the single witness $(\shid,\gr')$ from terminal validity. By Lemma~\ref{pke-from-three-xors:shift:lem:tag}(a),(c), $\vartheta_0$ is a stage-$j$ tag of term width $W(\trIn,j)+\Upsilon$. If $\shw_1\ne1$, the same holds for $\vartheta_1$. Both then have a list of $\trIn$ and thus the same grades $\gr'$. In the unit case $\vartheta_1=\mathbf 0$ and the merge leaves $\vartheta_0$ unchanged. In either case $\vartheta=\vartheta_0\sqcup\vartheta_1$ is a stage-$j$ tag fitting $\shid$, with
\[
  \set\vartheta\subseteq\set{\vartheta_0}\cap\set{\vartheta_1},
  \qquad 2(W(\trIn,j)+\Upsilon)\le\shWo(\trIn,i^+)
\]
by Lemmas~\ref{pke-from-three-xors:noise:lem:closure}(f), \ref{pke-from-three-xors:noise:lem:merge}(a),(b) and~\ref{pke-from-three-xors:shift:lem:num}(d).

The list of $\trh=\trTr_{j,p}$ is absent from $\vartheta$ since $\trh$ is below $\trIn$ only at passes strictly larger than $\shjh$. It is the only list of $x$. Thus $x$ is a filter at $(\trIn,i^+)$ and the two grids have disjoint lists. By Lemmas~\ref{pke-from-three-xors:noise:lem:shape}(a),(c), \ref{pke-from-three-xors:shift:lem:num}(e) and~\ref{pke-from-three-xors:noise:lem:merge}(a),(d), $x^+=\vartheta\sqcup x$ fits $\shid$ and is a content at $(\trIn,i^+)$ of term width $\shWo(\trIn,i^+)$. This second merge takes the maximum of the two width bounds. As $\shs$ is a junta it has empty tags, so $x^+$ is compatible with $\shs$. We have
\[
  \set{x^+}\subseteq\set\vartheta\cap\set x,\qquad
  \set{x^+\setminus\trIn}\subseteq\set x ,
\]
the latter because removing $\trIn$ leaves the full list of $x$ intact.

\emph{Classes and coefficient.} For $\shw_a\ne1$, write $\shw_a=\shtw(\shx,\gamma)$. The path length is $k=L_0-\shlev+1$, with $1\le k\le d_0$. Its item root lies in $\shRt_0$ and belongs to pass $j<i^+$ at $(\trIn,0)$, so $\shcand(\shw_a,\cdot)\in\shAdm(\trIn,0,i^+)$. By Lemmas~\ref{pke-from-three-xors:forest:lem:expand}(a), \ref{pke-from-three-xors:shift:lem:twin} and~\ref{pke-from-three-xors:shift:lem:tag}(a) each candidate is a sum on triples $(\set{\vartheta_a};\tau_a)$ with $\tau_a$ a nonempty antichain of at most $2^{d_0-k}$ classes at depth $d_0$ below an item root class of pass $j$. All retain the role at position $k$ of the path.

If $\shw_1=1$, the factor $1+e'$ is either zero, in which case the summand vanishes, or one, in which case take $\tau_1=\emptyset$. Otherwise the two paths have the same length, even for different items. The $k$-th role is $\foX$ or $(t,0)$ on side $0$ and $(t',1)$ on side $1$. Thus no equal-depth classes from opposite sides coincide. The sum $\tau_0+\tau_1$ is a nonempty antichain of size at most $2^{d_0-k+1}\le\sho_{i^+}$.

The first inclusion for $x^+$ controls the vertex windows. The second gives blindness of $C$ to $\set{x^+\setminus\trIn}$, which also contains $\set{x^+}$. Hence the product with $C$ is on the required triples for $\mu=\emptyset$. For $j<R$ the color is $(\trIn,i^+)$ by Lemma~\ref{pke-from-three-xors:shift:lem:col}(b), with $i^+=2$ for both $j=0$ and $j=1$. For $j=R$ the destination is a terminal and needs no color. Apply Lemma~\ref{pke-from-three-xors:shift:lem:pay2}.
\end{proof}

\begin{corollary}[Decomposition over the records]\label{pke-from-three-xors:shift:cor:pay}
Let keys, realizations and keys of the sharings, and public tables blind to their windows be given, and let $A$ be the data. Then for every category $\shp$
\[\shOwed(A,\shp)=\sum_{\shpos(\shr)=\shp}A_\shr\shmono(\shr).\]
\end{corollary}
\begin{proof}
For any category there are four sources in Definition~\ref{pke-from-three-xors:shift:def:owed}. Lemmas~\ref{pke-from-three-xors:shift:lem:birth} and~\ref{pke-from-three-xors:shift:lem:start} handle the induced and initial terms. Proposition~\ref{pke-from-three-xors:shift:prop:data} gives both $A_\shd\in\shSp(\shd)$ for Lemma~\ref{pke-from-three-xors:shift:lem:rest} and blindness of $\ev A_\shf$ to the terminal window for Lemma~\ref{pke-from-three-xors:shift:lem:ride}. Thus every contribution belongs to $\shPay(\shp)$. The fixed map $\shroute_\shp$ of Lemma~\ref{pke-from-three-xors:shift:lem:route} recovers their sum. Its definition does not require computing any of the witnesses chosen in these proofs.
\end{proof}

\section{The noise is invariant under shifts}\label{pke-from-three-xors:sec:identity}

The proof of Theorem~\ref{pke-from-three-xors:shift:thm:main} opens this section and is followed by a choice of codes, names and constants that meet the conditions of that theorem. The outcome is Theorem~\ref{pke-from-three-xors:identity:thm:shift}, the only fact about the reduction that is needed in Section~\ref{pke-from-three-xors:sec:system}.

From an instance of the hint problem and a bit $\beta$, the reduction computes the output of Definition~\ref{pke-from-three-xors:shift:def:output} without knowing the hidden bits $c$. We prove that the reduction has these three properties:
\begin{itemize}
\item At the common zeros of the aggregates, the output is the noise vector of certain tables, plus $\beta+c_{v_0}$ times a shift (Sections~\ref{pke-from-three-xors:identity:sec:id} and~\ref{pke-from-three-xors:identity:sec:view}).
\item Those tables and the aggregates look independent and uniform in their spaces (Section~\ref{pke-from-three-xors:identity:sec:hide}).
\item The reduction is a small circuit for any fixed choice of its coins (Section~\ref{pke-from-three-xors:identity:sec:red}).
\end{itemize}
Together they imply that any distinguisher able to notice the shift can guess $c_{v_0}$.

For Sections~\ref{pke-from-three-xors:identity:sec:id}--\ref{pke-from-three-xors:identity:sec:red}, fix the data of Theorem~\ref{pke-from-three-xors:shift:thm:main} and realized gadgets (Definition~\ref{pke-from-three-xors:shift:def:real}), at arbitrary parameters unless parameters are stated. These sections keep the notation of Section~\ref{pke-from-three-xors:sec:shift}. In particular, the track, level, pass and frame pair of a batch $\shu$ are $\trh,\shlev,i,\sigma$. The \emph{aggregates of the first component} are the aggregates listed in the table of Definition~\ref{pke-from-three-xors:shift:def:letters}. Recall that there are $Z=2^n$ points, so a table has $Z$ bits.

\subsection{The identity}\label{pke-from-three-xors:identity:sec:id}

We expand the first component of the noise vector and check that every summand that depends on $c$ occurs twice, as in~\eqref{eq:ind-identity}.

Fix coins, hidden bits $c$, open data $\xi$ that are active for $c$, a table $m_*$ and a family $\shfo=(\shfo_g)_g$ of tables. Recall that $\bla$ is the indicator of the common zeros of the aggregates. For polynomials $F,F'$ (including tables, as constants), write $F\doteq F'$ if $\bla\ev F=\bla\ev F'$. This congruence is compatible with addition and multiplication.

Like the data $A$, the tables $\shspread(\shw,\shpay)$ and the polynomials $\shBirth(\shp)$, $\shOwed(A,\shp)$ are always taken with respect to the public tables $\Delta_1$ (Definition~\ref{pke-from-three-xors:shift:def:tables}). We omit $A$ in $\shRest(\shu,A,\shpay)$ and $\shOwed(A,\shp)$, write $m_\shu=m_\sigma$ for a batch $\shu$, and let $\shpay_\shy$ be the unknown of a bin $\shy$. Sums over $\shpay$ run over all formal unknowns.

The value of a polynomial to be cancelled in a category is multiplied by the tables $m_g$ of the two frames of the frame pair and by the value of the unknown. With this in mind, let the \emph{multiplier} of a category $\shp=(\trh,\shlev,i,\sigma,\shpay)$ be $\idm(\shp)=m_\sigma\val(\shpay)$, and for a family $F=(F(\shp))_\shp$ of polynomials indexed by the categories let $\langle F\rangle=\sum_\shp\idm(\shp)\ev F(\shp)$. All families below have the form $F(\shp)=\sum_{\iota:\,\shp(\iota)=\shp}F_\iota$ for a map $\iota\mapsto\shp(\iota)$ from a finite set to the categories. For these families the last definition can be rewritten as
\begin{equation}\label{pke-from-three-xors:identity:eq:fibre}
\langle F\rangle=\sum_\iota\idm(\shp(\iota))\ev F_\iota .
\end{equation}

\begin{lemma}\label{pke-from-three-xors:identity:lem:ev}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item If $F\equiv F'$ modulo aggregates of the first component and relations of vertices of depth less than $\shdp$, then $F\doteq F'$. Roots and open vertices of unknown terms have such a depth.
\item $\ev\foex(\upsilon,d)=\ev\fox\upsilon$ if the depth of $\upsilon$ plus $d$ is at most $\shdp$, and $\ev\shlv(F)=\ev F$ for all $F$.
\end{enumerate}
\end{lemma}
\begin{proof}
The relations of vertices of depth less than $\shdp$ have the value $0$ (Lemma~\ref{pke-from-three-xors:forest:lem:key}(b)). Use Lemmas~\ref{pke-from-three-xors:forest:lem:cong} and~\ref{pke-from-three-xors:shift:lem:root}(a) for (a), and Lemma~\ref{pke-from-three-xors:forest:lem:expand}(a),(c) for (b); the map $\shlv$ needs relations of vertices of depth less than $d_0$ only.
\end{proof}

\paragraph{One batch.} The unknown terms of a batch are rewritten as products of planted roots and a remainder. For a bin $\shy$ and a bit $e$ of $\shu$ introduce the sums
\[\idK^e(\shy)=\sum_t\shKeys^e_{t,0}(\shy)\,\shKeys^e_{t,1}(\shy),\qquad\idK(\shy)=\sum_e\idK^e(\shy).\]

\begin{lemma}\label{pke-from-three-xors:identity:lem:use}
For every batch $\shu$ and formal unknown $\shpay$, with sums over the unknown terms and bins of $\shu$ that have the unknown $\shpay$,
\[\sum_\shd A_\shd\shmono(\shd)\doteq\sum_\shy\idK(\shy)+\shCross(\shu,\shpay)+\shRest(\shu,\shpay).\]
\end{lemma}
\begin{proof}
We apply Lemma~\ref{pke-from-three-xors:identity:lem:ev}(a) to each congruence $\equiv$ in the definitions and results that are cited below. By Lemma~\ref{pke-from-three-xors:shift:lem:nrm} and Theorem~\ref{pke-from-three-xors:forest:thm:norm}(a),
\begin{equation}\label{pke-from-three-xors:identity:eq:use1}
\sum_\shd A_\shd\shmono(\shd)\doteq\sum_\shy\Bigl(\sum_t\shLf_t(\shy)\shRg_t(\shy)+\shrest{open}(\shy)\Bigr)+\sum_\shd\bigl(\shrest{all}+\shrest{data}+\shrest{pad}\bigr)(\shd).
\end{equation}
We claim that for each bin $\shy$
\begin{equation}\label{pke-from-three-xors:identity:eq:use2}
\sum_t\shLf_t(\shy)\shRg_t(\shy)\doteq\sum_{t,e}\shOut^e_{t,0}(\shy)\shOut^e_{t,1}(\shy)+\shrest{in}(\shy).
\end{equation}
For $\trh\ne\trIn$ this is the definition of the posted factors. Let $\trh=\trIn$. Definition~\ref{pke-from-three-xors:forest:def:share} and Lemma~\ref{pke-from-three-xors:forest:lem:post} give
\[\shLf_t(\shy)\shRg_t(\shy)\doteq\sum_z\shfst_{t,\shy,z}\shsnd_{t,\shy,z}+\shrest{shr}_t(\shy),\qquad\shfst_{t,\shy,z}\doteq\shcv'_{t,(\shy,z)}+\Phi_{(\shy,z)}(\shfst_t+\shcv'_t).\]
For each bit $e$ the sum of the $\shcv'_{t,(\shy,z)}\shsnd_{t,\shy,z}$ over all $t$ and all $z$ with $e(z)=e$ is the sum of the opened forms of the roots in $\shCP(\shy,e)$ with the cofactors $\shsnd$. By Lemma~\ref{pke-from-three-xors:forest:lem:open}(a) it equals $\sum_t\shOut^e_{t,0}(\shy)\shOut^e_{t,1}(\shy)+\shrest{cov}_e(\shy;\shsnd)$. This proves~\eqref{pke-from-three-xors:identity:eq:use2}. Finally Lemma~\ref{pke-from-three-xors:forest:lem:rekey} gives
\[\shOut^e_{t,0}(\shy)\shOut^e_{t,1}(\shy)\doteq\shKeys^e_{t,0}(\shy)\shKeys^e_{t,1}(\shy)+\shrest{key}_{t,e}(\shy).\]
Substitute this into~\eqref{pke-from-three-xors:identity:eq:use2}, and~\eqref{pke-from-three-xors:identity:eq:use2} into~\eqref{pke-from-three-xors:identity:eq:use1}. The sum of all remainders and of $\shCross(\shu,\shpay)$ is the argument of $\shlv$ in the definition of $\shRest(\shu,\shpay)$; use Lemma~\ref{pke-from-three-xors:identity:lem:ev}(b).
\end{proof}

\paragraph{The noise products.} The products of planted roots also appear, multiplied by the value of the unknown, in the product of the two main cofactors of a noise product. For a noise factor $l$ of $\blA$ let $\shhat_l$ be the sum of the planted tables $\shhat_\shx$ over the plantings with $\shlane(\shx)=l$.

\begin{lemma}\label{pke-from-three-xors:identity:lem:planted}
For every batch $\shu$, with $\blp_t=\shplane(\shu,t)$ and sums over the bins of $\shu$,
\[\sum_t\shhat_{(\blp_t,0)}\,\shhat_{(\blp_t,1)}=\sum_\shpay\val(\shpay)\ev\shCross(\shu,\shpay)+\sum_\shy\val(\shpay_\shy)\ev\idK(\shy)+[\trh=\trIn]\sum_\shy\ev\idK^0(\shy).\]
\end{lemma}
\begin{proof}
Fix $t$ and put $K^e_a(\shy)=\ev\shKeys^e_{t,a}(\shy)$. For a bit $e$ of $\shu$ let $\nu^e_a(\shy)$ be $[\shs(c)=e]$ if $\shpay_\shy$ is a junta $\shs$, and $\val(\shw_a)$ if $\shpay_\shy=(\shw_0,\shw_1)$. The plantings in the noise factor $(\blp_t,a)$ are those of the form $\shx=(\shu,t,\shy,a,\cdot)$ (Lemma~\ref{pke-from-three-xors:shift:lem:plane}). If $\trh=\trIn$, then $\shhat_\shx$ is the value of the root $\rcKey(\shx,\shs(c))$; otherwise it is $\val(\shw_a)$ times the value of $\rcKey(\shx,0)$, by Lemma~\ref{pke-from-three-xors:identity:lem:ev}(b). So in both cases
\[\shhat_{(\blp_t,a)}=\sum_{\shy,e}\nu^e_a(\shy)K^e_a(\shy).\]
Expand the product over the tuples $(\shy,e,\shy',e')$. Since $\nu^e_0(\shy)\nu^{e'}_1(\shy')=\val(\shmix(\shy,e,\shy',e'))$, the tuples with $\shy\ne\shy'$ give the summands of type $t$ in the first sum. The tuples with $\shy=\shy'$ give $\val(\shpay_\shy)K^0_0K^0_1$ if $\trh\ne\trIn$, and $K^{\shs(c)}_0K^{\shs(c)}_1=\shs(c)\,(K^0_0K^0_1+K^1_0K^1_1)+K^0_0K^0_1$ if $\trh=\trIn$, as one checks for both values of $\shs(c)$.
\end{proof}

Recall $\shK_1,\dots,\shK_5$ from Definition~\ref{pke-from-three-xors:shift:def:output}. For a noise factor $l$ of $\blA$ let $z_l=t_l+\sum_em_{h(l,e)}q_{l,e}+m_{g(l)}p_l$ be formed from the revealed tables and $m_*$. Also let
\[\idX=\sum_\shu m_\shu\Bigl(\sum_\shpay\val(\shpay)\ev\shCross(\shu,\shpay)+\sum_\shy\val(\shpay_\shy)\ev\idK(\shy)\Bigr).\]

\begin{lemma}\label{pke-from-three-xors:identity:lem:planes}
$\sum_\blp z_{(\blp,0)}z_{(\blp,1)}=\shK_2+\shK_3+\shK_4+\langle\shBirth\rangle+\idX$.
\end{lemma}
\begin{proof}
We have $z_l=z^\circ_l+m_{g(l)}\shhat_l$. With $\bar l$ the other noise factor of the noise product of $l$, the left side is $\shK_2+G_1+G_2$, where
\[G_1=\sum_lm_{g(l)}z^\circ_{\bar l}\,\shhat_l,\qquad G_2=\sum_\blp m_{g(\blp,0)}m_{g(\blp,1)}\,\shhat_{(\blp,0)}\shhat_{(\blp,1)}.\]
By~\eqref{pke-from-three-xors:noise:eq:slots}, $m_{g(l)}z^\circ_{\bar l}$ is the sum of the $m_{\sigma(\shV)}\ev\shCells(\shV)$ over the four symbols $\shV$ of $\bar l$. Hence, with the sum over all plantings $\shx$ and the symbols $\shV$ of $\shother(\shx)$,
\[G_1=\sum_{\shx,\shV}m_{\sigma(\shV)}\val(\shwire(\shx))\ev\bigl(\shfac(\shx)\shCells(\shV)\bigr).\]
The plantings with $\shwire(\shx)=1$ give $\shK_3$. For the others, with $\shw=\shwire(\shx)$, insert $\val(\shw)=\sum_\shpay\shspread(\shw,\shpay)\val(\shpay)$ (Lemmas~\ref{pke-from-three-xors:shift:lem:leg} and~\ref{pke-from-three-xors:shift:lem:spread}). The category $\shbp(\shx,\shV,\shpay)$ has the multiplier $m_{\sigma(\shV)}\val(\shpay)$, so these summands add up to $\langle\shBirth\rangle$ by~\eqref{pke-from-three-xors:identity:eq:fibre}. The noise products $\shplane(\shu,t)$ are different and have the frame pair of $\shu$, and $\shhat_l=0$ on the other noise products. So $G_2=\idX+\shK_4$ by Lemma~\ref{pke-from-three-xors:identity:lem:planted}.
\end{proof}

\paragraph{Initial terms, remainders and terminals.} Let $\shOwed=\shBirth+\shStart+\idRs+\idRd$ be the decomposition into the four summands in Definition~\ref{pke-from-three-xors:shift:def:owed}, and let $\idS$ be the sum of the tables $m_{g_\lnr}\shs_\lnr(c)\,P_\lnr$ over all links $\lnr$.

\begin{lemma}\label{pke-from-three-xors:identity:lem:ends}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\langle\shStart\rangle=c_{v_0}m_*\zeta_*+\idS$, and $\sum_gm_g(\shfo_g+H'_g)=\shK_1+\idS$.
\item $\langle\idRs\rangle\doteq\sum_\shu m_\shu\sum_\shpay\val(\shpay)\ev\shRest(\shu,\shpay)$.
\item $\langle\idRd\rangle+\sum_\shf\idm(\shpos(\shf))\,\shfin(\shf)=\sum_gm_g\,\shgain_g+\shK_5$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Use~\eqref{pke-from-three-xors:identity:eq:fibre}: the multipliers are $m_*m_*c_{v_0}$ and $m_{g_\lnr}m_{g_\lnr}\shs_\lnr(c)$. The second claim is Lemma~\ref{pke-from-three-xors:lanes:lem:links}(c).

(b) The multiplier of $\shnext(\shu,\shpay)$ is $m_{g^+}\val(\shpay)$, so by~\eqref{pke-from-three-xors:identity:eq:fibre} it suffices to show $m_{g^+}\shDesc(\shu)\doteq m_\shu$. If $i\ge1$, both frames of $\sigma$ are $g^+$ and $\shDesc(\shu)=1$. If $i=0$, the frames of $\sigma$ are $g^+$ and $g^-\ne g_*$, and $\shCopy(\trh,g^-)+\shReal(g^-)$ is an aggregate, as $\trh\ne\trP$ (Lemma~\ref{pke-from-three-xors:shift:lem:storey}). So $\shDesc(\shu)\doteq\shReal(g^-)$, whose value is $m_{g^-}$.

(c) We compute the contribution of each terminal $\shf$, with the frame $g$ and the unknown $\shpay$, to the left side; note that $\idm(\shpos(\shf))=m_g\val(\shpay)$. Let $\shf$ have a track $\trTr_{j,p}$, let $\shpay=(\shw_0,\shw_1)$ and $\shs_a=\shcs(\shw_a)$. Then $\ev\shcand(\shw_a,\shs_a(c))=\val(\shw_a)$: for a tree wire by Lemmas~\ref{pke-from-three-xors:identity:lem:ev}(b) and~\ref{pke-from-three-xors:shift:lem:run}(b), and for $\shw_a=1$ because both sides are $1$. By~\eqref{pke-from-three-xors:identity:eq:fibre} the contribution to $\langle\idRd\rangle$ is
\[\sum_{e,e'}m_g\,[\shs_0(c)=e]\,[\shs_1(c)=e']\,\shfin(\shf)\ev\bigl(\shcand(\shw_0,e)\shcand(\shw_1,e')\bigr)=m_g\val(\shpay)\,\shfin(\shf),\]
so the two contributions of $\shf$ cancel.

The other terminals are sinks and do not contribute to $\idRd$. For a track $\trG_p$ the table $\val(\shpay)\shfin(\shf)$ is the value $R_\shf$ of the sink. For the track $\trIn$, with $\shpay=\shs$, we have $R_\shf=\val(\shob{leaf}(\shob{fin}(\shf)))=\Psi_\shf+\shs(c)\shfin(\shf)$, so $\val(\shpay)\shfin(\shf)=R_\shf+\Psi_\shf$. Sum over the sinks.
\end{proof}

\begin{theorem}[Identity]\label{pke-from-three-xors:identity:thm:id}
If the open data are active for $c$, then for all coins, $m_*$ and $\shfo$
\[\shknown(\shfo)\doteq\sum_gm_g\bigl(\shfo_g+\shgain_g+H'_g\bigr)+\sum_\blp z_{(\blp,0)}z_{(\blp,1)}+c_{v_0}m_*\zeta_* .\]
\end{theorem}
\begin{proof}
By Lemma~\ref{pke-from-three-xors:shift:lem:sides} and Corollary~\ref{pke-from-three-xors:shift:cor:pay}, $\shOwed(\shp)$ is the sum of the $A_\shr\shmono(\shr)$ over the records of the category $\shp$. So by~\eqref{pke-from-three-xors:identity:eq:fibre},
\[\langle\shBirth\rangle+\langle\shStart\rangle+\langle\idRs\rangle+\langle\idRd\rangle=\sum_\shd\idm(\shpos(\shd))\ev\bigl(A_\shd\shmono(\shd)\bigr)+\sum_\shf\idm(\shpos(\shf))\,\shfin(\shf).\]
The category of an unknown term of the batch $\shu$ with the unknown $\shpay$ has the multiplier $m_\shu\val(\shpay)$. Multiply the congruence in Lemma~\ref{pke-from-three-xors:identity:lem:use} by this table and sum over $\shu$ and $\shpay$. By Lemma~\ref{pke-from-three-xors:identity:lem:ends}(b) the sum over the unknown terms is $\doteq\idX+\langle\idRs\rangle$, and with Lemma~\ref{pke-from-three-xors:identity:lem:ends}(a),(c) we get
\[\langle\shBirth\rangle+\idX\doteq c_{v_0}m_*\zeta_*+\idS+\sum_gm_g\,\shgain_g+\shK_5 .\]
By Lemmas~\ref{pke-from-three-xors:identity:lem:ends}(a) and~\ref{pke-from-three-xors:identity:lem:planes} the right side of the congruence in the theorem equals
\[\shK_1+\idS+\sum_gm_g\,\shgain_g+\shK_2+\shK_3+\shK_4+\bigl(\langle\shBirth\rangle+\idX\bigr)+c_{v_0}m_*\zeta_*\doteq\shK_1+\dots+\shK_5.\qedhere\]
\end{proof}

\subsection{The output as a function of the revealed tables}\label{pke-from-three-xors:identity:sec:view}

The identities leave unknown summands in $f_g$ and in $t'_{l'}$. Both tables also have a uniform summand, independent of all the coins, that will now absorb the unknown summands.

A \emph{display} is a family $\idU$ of tables that is indexed like the revealed tables: aggregates $\varkappa$, given tables $\varpi$, shifts $\zeta_*,\zeta'_{l'}$, main cofactors $p_l$, and $H'_g$, $q'_{l',e}$. A \emph{free part} is a pair $\idF=(\shfo,t')$ of families of tables $\shfo_g\in\spS$ and $t'_{l'}\in\spB'(l')$, and the output is written $\shO_\beta(\omega,\idF;\xi)$. Fix $m_*$. For a bit $\beta$ let
\[\idVw_\beta(\idF,\idU)=\bigl(\varkappa,\ \varpi,\ \bla\,(\mathsf N+\beta\zeta)\bigr),\qquad\bla=\prod_\iota(1+\varkappa_\iota),\qquad\zeta=\bigl(m_*\zeta_*,(\zeta'_{l'})_{l'}\bigr),\]
where $\mathsf N$ is given by the formulas of Definition~\ref{pke-from-three-xors:block:def:chart} for the given tables $\varpi$ and the hidden tables $f_g=\shfo_g+H'_g$, $t'_{l'}$, $q'_{l',e}$, $p_l$. Let $\idD_\beta$ be this string for a uniform free part and the \emph{ideal display}, which consists of independent uniform members of the spaces of the revealed tables.

\begin{lemma}\label{pke-from-three-xors:identity:lem:view}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item $\idD_0$ and $\idD_1$ are distributed as the two sides in Definition~\ref{pke-from-three-xors:block:def:shift}.
\item Under \textup{(Size bounds)} each map $\idVw_\beta(\idF,\cdot)$ has size $Z^4$.
\item Let $\xi$ be active for $c$, fix coins $\omega$, and let $\idU$ be the display of the revealed tables at $(\omega,\xi,c)$. For uniform $\idF$ the strings $\shO_\beta(\omega,\idF;\xi)$ and $\idVw_{\beta+c_{v_0}}(\idF,\idU)$ have the same distribution.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) By Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(a),(b), $f_g$ is uniform on $\spS+\spH'(g)=\spM'(g)$ and $\zeta$ is uniform on $\mathsf M^*(m_*)$.

(b) At each point ten gates suffice for each aggregate, frame and noise factor, and these index different revealed tables.

(c) Fix $\shfo$ and put $f_g=\shfo_g+\shgain_g+H'_g$. By Lemmas~\ref{pke-from-three-xors:shift:lem:run}(b) and~\ref{pke-from-three-xors:shift:lem:gain} we have $\shgain_g\in\spS$, and the hypotheses of Theorem~\ref{pke-from-three-xors:lanes:thm:identity} hold. So there are tables $t''_{l'}\in\spB'(l')$, which depend on $\shfo$ but not on $t'$, such that
\[\lnknown_{l'}(\shfo)=t''_{l'}+\sum_ef_{h'(l',e)}\,q'_{l',e}+f_{g'(l')}\,p'_{l'}+c_{v_0}\zeta'_{l'}\]
at the common zeros of the aggregates of the noise factors, hence where $\bla=1$. Together with Theorem~\ref{pke-from-three-xors:identity:thm:id} this says that $\shO_\beta(\omega,(\shfo,t');\xi)=\idVw_{\beta+c_{v_0}}((\shfo+\shgain,t'+t''),\idU)$. The map $(\shfo,t')\mapsto(\shfo+\shgain,t'+t'')$ is a permutation of the free parts.
\end{proof}

\subsection{Hiding}\label{pke-from-three-xors:identity:sec:hide}

The labels that are not selected are uniform, so the weak PRF will justify replacing the one-time pads under them by uniform tables. Taking that step as already done, we show that everything else looks uniform.

Fix $c$, and let $\xi=(\rho,P,\pad)$ be active for $c$. \emph{Dummy pads} are tables $\pad'(\shq)\in\Bl(\fowin\shl)$, one for each inactive pair $\shq=(\shl,b)$. Let $\xi[\pad']$ be $\xi$ with $\pad'(\shq)$ substituted for $\pad(\shq)$ at these pairs; it is active for $c$.

\begin{theorem}[Hiding]\label{pke-from-three-xors:identity:thm:hide}
Assume \textup{(Size bounds)}, let the gadgets be realized at $(s,\eps)$, let $\xi$ be active for $c$, and let $s'+Z^5\le s$. For uniform coins $\omega$ and uniform dummy pads, the display of the revealed tables at $(\omega,\xi[\pad'],c)$ is $\ind{s'}{Z^4\eps}$ the ideal display.
\end{theorem}

We assume the hypotheses of the theorem throughout its proof, which runs to the end of this subsection.

A cycle complicates the argument. The masks of the main cofactors hide the values of wires. Those values depend on the trees of the items. The trees hide factors designed to cancel unknown terms, and the unknown terms contain the masks.

For fixed $c$, the sharings break the cycle the way they do in Figure~\ref{fig:hybrids}. Only the selected tree of an item affects the wires. The sharing guarantee compares the aggregates and the shares of the selected side jointly. Accordingly, we keep the shares in the lower output and express the upper output as a function of them. Only after the joint comparison will we fix their ideal values.

\paragraph{Step 1: new coins.} Let $\idk$ consist of all coins other than the $\Psi_\shf$. These coins are the keys of roots, the keys of origins of sharings and the own keys of the noise factors, and in this subsection the word \emph{key} refers to any of them. For a terminal $\shf$ of the track $\trIn$ with the unknown $\shs$ let $\Psi^c_\shf=\Psi_\shf+\shs(c)\,\shfin(\shf)$, and let $\shct'$ be the restriction of $\shct$ to the inactive pairs. Everything in these definitions is taken at $(\omega,\xi[\pad'])$.

\begin{lemma}\label{pke-from-three-xors:identity:lem:coins}
For each $\idk$ the map $(\Psi,\pad')\mapsto(\Psi^c,\shct')$ is a permutation of the set of all values of $(\Psi,\pad')$. So $\idk$ is independent of $(\Psi^c,\shct')$.
\end{lemma}
\begin{proof}
We have $\shct'(\shl,b)=\pad'(\shl,b)+T^{\shs_\shl(b)}_\shl$. The tables that are added to $\Psi_\shf$ and $\pad'(\shl,b)$ are blind to the windows of the tables to which they are added, by Proposition~\ref{pke-from-three-xors:shift:prop:data} and Lemma~\ref{pke-from-three-xors:shift:lem:sides}. Fix $\idk$. For the leaves $\shob{tree}$ and $\shob{nfac}$ the tables $T^e_\shl$ are then fixed (Lemma~\ref{pke-from-three-xors:lanes:lem:windows}(a)), the final tables are functions of the dummy pads for the leaves $\shob{tree}$, and the $T^e_\shl$ for the leaves $\shob{fin}$ are functions of these and of $\Psi$. Apply Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(e) with the rank $1$ for the $\Psi_\shf$, the rank $2$ for the dummy pads of the leaves $\shob{fin}$, and the rank $0$ for the others.
\end{proof}

We fix $\Psi^c$ and $\shct'$. Then each $\idk$ determines coins and dummy pads. Thus all tables are functions of $\idk$, and the lemmas on active open data apply to them. Let $\Theta$ be a family of tables that is indexed like the family $\Theta^c$ of the selected candidates, and write
\[T^\Theta_{\shob{tree}(\shx,\gamma)}=\ev\fox{\shx^e\gamma}\ \text{ with }e=\shs_\shx(c),\qquad T^\Theta_{\shob{fin}(\shf)}=\Psi^c_\shf,\qquad T^\Theta_{\shob{nfac}(\lni,\lny,a)}=\Theta_{\lni,\lny,a}.\]
Let $\shct_\Theta(\shq)$ be $T^\Theta_\shl+\pad(\shq)$ if $\shq=(\shl,b)$ is active and $\shct'(\shq)$ otherwise, let $\Delta_\Theta=\shpub(\shct_\Theta)$, and let $\val_\Theta$ denote the values of the wires at $(\Delta_\Theta,T^\Theta)$. The choice $\Theta=\Theta^c$ in these definitions recovers $T^{\shs_\shl(c)}_\shl$, $\shct$, $\Delta$ and $\val$. Varying $\Theta$ changes neither the ciphertext $\shct_\Theta=\shct_1$ on the pairs with a leaf $\shob{tree}$ nor the values $\val_\Theta$ on tree wires and tree gates. The revealed tables are formed from $\idk$, $c$, $\Delta_1$, $\Delta$ and $\val$, so they depend on $\Psi$ and $\pad'$ only through the fixed tables $\Psi^c$ and $\shct'$.

\paragraph{Step 2: bundles and ranks.} We divide the keys among \emph{bundles}. Every bundle has an output and a rank, where ranks are triples of numbers in the lexicographic order. Set $\top_j=(L_0+1,0,j)$. Given a bin $\shy$ of a batch of the track $\trIn$, let $e_\shy=\shpay_\shy(c)$. A share $z$ is \emph{selected for $\shy$} if $e(z)=e_\shy$. We distinguish three kinds of bundles.
\begin{itemize}
\item A \emph{root bundle} contains the keys of a set of roots and has a \emph{message}, as listed in Table~\ref{pke-from-three-xors:identity:tab:entries}. The output of the bundle is the sum of the values of its roots and of its message. We define the \emph{space} of the bundle as the sum of the $\Bl(\fowin r)$ over its roots $r$. A root bundle in the first row is \emph{selected} if $\trh=\trIn$ and $e=e_\shy$, while one in the second row is selected if $z$ is selected for $\shy$.
\item For a batch $\shu$ of the track $\trIn$ and a type $t$, the \emph{sharing bundle} $(\shu,t)$ has the rank $(0,R-i,2)$ and contains the keys of the origins of $\shSH(\shu,t)$ and of the roots $\rcShr(\shu,t,\cdot,\cdot)$. This bundle outputs the values of the four aggregates of $\shSH(\shu,t)$, as well as the pairs $(\ev\shfst_{t,\shy,z},\shsnd_{t,\shy,z})$ with $z$ selected for $\shy$. These pairs are called the \emph{selected shares}.
\item The \emph{factor bundle} has the rank $(0,R+1,0)$, contains the own keys of the noise factors and the keys of all roots $\rcLink$, and outputs the revealed tables of the noise factors.
\end{itemize}
\begin{table}[ht]
\centering\small\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}lllll@{}}\toprule
root bundle&roots&message&rank&if selected\\\midrule
$(\shu,t,e,a,\shy)$, $e$ a bit of $\shu$&$\rcKey((\shu,t,\shy,a,\cdot),e)$&$\shOut^e_{t,a}(\shy)$&$(\shlev,R-i,0)$&$\top_0$\\
$(\shu,t,\shy,z)$, $\trh=\trIn$&$\rcCp(\shu,t,\shy,z,\cdot)$&$\shfst_{t,\shy,z}$&$(0,R-i,1)$&$\top_1$\\
$o=(\shd,\fot)$, $\shd$ an unknown term of $\shu$&$\rcNrm(\shd,\fot,\cdot,\cdot)$&$a_o$&$(\shlev,R-i,3)$\\
$(\shu,j,o)$, $o=(\upsilon,\fostr,b,t)$&$\rcRen(\shu,j,\upsilon,\fostr,b,t,\cdot)$&$a_o$&$(\shlev,R-i,3+m_i-|\fostr|)$\\
$(l,\shV)$, $l$ a noise factor of $\blA$&$\rcCell(l,\shV,\cdot)$&$[\shV=\spL(l)]\,\shhat_l$&$(\shlev^-,R+1,1)$\\
$(\trh,g)$, $\trh\ne\trP$, $g\ne g_*$&$\rcCopy(\trh,g,\cdot)$&$\shReal(g)$&$\top_2$\\
$g\ne g_*$&$\rcReal(g,\cdot)$&$0$&$\top_3$\\
$*$&$\rcShift(\cdot)$&$0$&$\top_3$\\\bottomrule
\end{tabular}
\caption{The root bundles. Here $\shu$ is a batch, $t$ a type, $a$ a side, $\shy$ a bin of $\shu$ and $z$ a share. In the third and fourth row $o$ is an origin of the normal form of $\shu$ and of the renaming of $(\shu,j)$, respectively, and $a_o$ is its message. If the noise product of $l$ has a track-level pair $(\trh,\shlev)$ and the pass $i$, then $\shlev^-$ is the level of $\shbelow(\trh,\shlev,i)$; otherwise $\shlev^-=0$.}\label{pke-from-three-xors:identity:tab:entries}
\end{table}
Definitions~\ref{pke-from-three-xors:shift:def:raw} and~\ref{pke-from-three-xors:shift:def:valid} imply that every key belongs to exactly one bundle. The rank of a key is the rank of its bundle; the rank of a vertex is the rank of the key of its root. We replace the keys in the order of increasing rank. In other words, lower levels come first; within a level, later passes come first; and within a pass, we follow the reverse of the order in which a batch applies its gadgets.

\begin{lemma}\label{pke-from-three-xors:identity:lem:sums}
The root bundles can be assigned to those revealed tables that no sharing bundle or factor bundle outputs, in such a way that each of these tables is the sum of the outputs of its bundles and its space is the sum of their spaces.
\end{lemma}
\begin{proof}
Assign a bundle in the first four rows to the aggregate of its bucket, $(\trh,g)$ to the aggregate $\shCopy(\trh,g)+\shReal(g)$, $(l,\shV)$ to $t_l$, $q_{l,e}$ or $p_l$, $g$ to $m_g$, and $*$ to $\zeta_*$. Use Definitions~\ref{pke-from-three-xors:shift:def:letters} and~\ref{pke-from-three-xors:shift:def:tables}; in the last four rows the windows of the roots are the windows of a space of $\blA$.
\end{proof}

\paragraph{Step 3: dependencies.} By Lemma~\ref{pke-from-three-xors:forest:lem:key}(c), the value of a vertex depends only on the key of its root. It follows that if a fixed polynomial reads only vertices of rank at least $\mathbf r$, then its value depends only on keys of rank at least $\mathbf r$. Lemma~\ref{pke-from-three-xors:shift:lem:nrm} ensures that Theorems~\ref{pke-from-three-xors:forest:thm:ren} and~\ref{pke-from-three-xors:forest:thm:norm} apply to all batches.

Define $\idfl(\shlev,i)=(\shlev,R+1-i,0)$ for $\shlev\le L_0$ and $i\le R+1$. This rank is above all ranks $(\shlev,R-i,\cdot)$ if $i\le R$, is at most $(\shlev,R-i',\cdot)$ for $i'<i$, and is below $(\shlev+1,0,0)\le\top_0$.

\pagebreak[4]
\begin{lemma}\label{pke-from-three-xors:identity:lem:reads}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Every root that is admitted by $(\trh,\shlev,i)$ has rank at least $\idfl(\shlev,i)$.
\item The tables $\Delta_1$ and, for each fixed $\Theta$, the tables $\Delta_\Theta$ and $\val_\Theta$ depend only on keys of rank $\top_0$.
\item For a record $\shr$ of a category $\shp=(\trh,\shlev,i,\sigma,\shpay)$, the polynomial $A_\shr$ and its value depend only on keys of rank at least $\idfl(\shlev,i)$.
\item The tables $C_\shf$ depend only on keys of rank at least $(1,0,0)$.
\item Let $\shu$ be a batch. In a renaming of $\shu$ the vertices in $\foLine(\upsilon,n')$ have rank at least $(\shlev,R-i,4+m_i-n')$, for $n'\le m_i$. The polynomials $\shLf_t(\shy),\shRg_t(\shy)$ read only vertices of rank at least $(\shlev,R-i,3)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) In (Entry roots) of Definition~\ref{pke-from-three-xors:shift:def:raw} the ranks are $(\shlev,R+1,1)$, $\top_2$, $\top_3$ and, with $\shlev=0$, $(0,R+1,0)$. In (Key roots) the planting has the level $\shlev+1$. In (Earlier passes) the rank is $(\shlev,R-i',\cdot)$ with $i'<i$, or $\top_0$ or $\top_1$.

(b) These tables depend on the keys only through vertices $\shx^e\gamma$ with $e=\shs_\shx(c)$, whose roots belong to selected bundles.

(c) The claim on the value follows from that on the polynomial by (a), since $A_\shr\in\shAdm(\trh,\shlev,i)$ (Proposition~\ref{pke-from-three-xors:shift:prop:data}). For the polynomial we use induction on $\shmade(\shr)$. It is the image under a fixed map of $\shOwed(A,\shp)$, which depends on the data only through those that are defined earlier in the recursion.
\begin{itemize}[nosep]
\item The summand $\shBirth(\shp)$ depends on $\Delta_1$ only, to which (b) applies, and $\shStart(\shp)$ is fixed.
\item For a remainder from pass $i-1$, the previous data have rank bound $\idfl(\shlev,i-1)>\idfl(\shlev,i)$. Only on the input track do the coefficients also use the keys of the sharing origins, of rank $(0,R+1-i,2)>\idfl(0,i)$. A root created in pass $i-1$ can have rank exactly $\idfl(\shlev,i)$. This suffices, since for $i\le R$ every ordinary rank $(\shlev,R-i,\cdot)$ of the receiving pass is strictly smaller. At $i=R+1$ only a terminal remains.
\item A nonzero transfer comes from a terminal of level $\shlev'\ge E+2$. Its coefficient $\shfin(\shf)$ has rank bound $\idfl(\shlev',R+1)=(\shlev',0,0)>\idfl(0,i)$. For the candidate vertices of Lemma~\ref{pke-from-three-xors:shift:lem:ride}, $i=\shjh+1$ and the root rank is either $\top_0$ or $(0,R-j,0)\ge(0,R-\shjh,0)=\idfl(0,i)$.
\end{itemize}

(d) $C_\shf$ is $1$ or the final table of a terminal of level at least $1$; use (c).

(e) The subjects have admitted roots, and the roots for strings $\fostr$ with $|\fostr|<n'$ have the rank given in the table. For the second claim use Theorem~\ref{pke-from-three-xors:forest:thm:norm}(c).
\end{proof}

A bundle is \emph{upper} if its rank is at least $\top_0$, and \emph{lower} otherwise. Every upper bundle is a root bundle. Although the messages of the selected bundles depend on keys of lower bundles, they do so only through the selected shares.

Let $\idP$ be a family of pairs of tables that, like the selected shares, is indexed by the tuples $(\shu,t,\shy,z)$ with $z$ selected for $\shy$. The family is \emph{valid} if, in every pair, the first table belongs to the space of the bundle $(\shu,t,\shy,z)$ and the second table is blind to the window $W(\shy,z)$ of $\shSH(\shu,t)$. For a selected bundle $(\shu,t,\shy,z)$, the \emph{message at $\idP$} is the first table of $\idP$ at this index. For a selected bundle $(\shu,t,e,0,\shy)$, it is $\shLf^e_t(\shy;b)$, where $b$ consists of the second tables of $\idP$. All other messages, including the messages of the lower bundles, are as in the table. By (Share form) of Definition~\ref{pke-from-three-xors:forest:def:share}, the family of the selected shares is valid. Every message at this family has the same value as the message in the table.

Let $\mathbf E$ collect the lower outputs, $\idP(\mathbf E)$ their selected pairs and $\idk^+$ the upper keys. Write $\mathbf L(\idP,\idk^+)$ for the upper outputs with messages at $\idP$. Before summation the joint output is
\[
 \bigl(\mathbf E,\ \mathbf L(\idP(\mathbf E),\idk^+)\bigr).
\]
At fixed upper keys, selected bundles in row~2 read first tables and those in row~1 on side $0$ use second tables linearly. This accounts for all dependence on lower keys by Lemma~\ref{pke-from-three-xors:identity:lem:msg}. We carry the selected shares through the first comparison and fix only their ideal values afterwards. Conditioning on the real shares could change the law of the lower keys.

\begin{lemma}\label{pke-from-three-xors:identity:lem:msg}
For fixed $\idP$, the value of the message at $\idP$ of a root bundle depends only on keys of larger rank, and it lies in the space of the bundle if $\idP$ is valid. For fixed keys it is an affine function of $\idP$.
\end{lemma}
\begin{proof}
We treat the rows of Table~\ref{pke-from-three-xors:identity:tab:entries} in turn. If a polynomial is a sum on triples whose first entries are windows of roots of the bundle, its value lies in the space of the bundle (Lemmas~\ref{pke-from-three-xors:forest:lem:key}(a) and~\ref{pke-from-three-xors:forest:lem:mon}(e)).

\emph{Row 1.} The windows are given by Lemma~\ref{pke-from-three-xors:shift:lem:posted}. For $\trh\ne\trIn$ use Lemma~\ref{pke-from-three-xors:identity:lem:reads}(e). For $\trh=\trIn$ the message is a sum of children of the roots in $\shCP(\shy,e)$, multiplied by cofactors if $a=0$. If the bundle is selected, these roots have the rank $\top_1$ and the cofactors are tables of $\idP$. Otherwise the roots have the rank $(0,R-i,1)$, and the cofactors $\shsnd$ are computed from keys of rank $(0,R-i,2)$.

\emph{Row 2.} If the bundle is selected, the message is a table of $\idP$. Otherwise it is computed from a key of the sharing and reads roots $\rcShr(\shu,t,\cdot,\cdot)$, all of rank $(0,R-i,2)$; use (Share form).

\emph{Row 3.} The message is the product of $A_\shd$, to which Lemma~\ref{pke-from-three-xors:identity:lem:reads}(c) applies, and a fixed polynomial that reads only $\foLine$, hence only vertices of rank at least $(\shlev,R-i,4)$. Use Theorem~\ref{pke-from-three-xors:forest:thm:norm}(c),(d) and $A_\shd\in\shSp(\shd)$.

\emph{Row 4.} Use Theorem~\ref{pke-from-three-xors:forest:thm:ren}(b),(d) and Lemma~\ref{pke-from-three-xors:identity:lem:reads}(e) with $n'=|\fostr|$.

\emph{Row 5.} Let $\shx$ be a planting of the batch $\shu$ with $\shlane(\shx)=l$. By Lemma~\ref{pke-from-three-xors:shift:lem:leg}, $\shwire(\shx)$ is $1$, a tree wire or a tree gate. So its value equals its value under $\val_\Theta$ for any fixed $\Theta$ (Step~1), and it depends only on keys of rank $\top_0$ (Lemma~\ref{pke-from-three-xors:identity:lem:reads}(b)). The polynomial $\shfac(\shx)$ is $1$ if $\trh=\trIn$; otherwise it reads vertices with the root $\rcKey(\shx,0)$, of rank $(\shlev,R-i,0)$ with $\shlev=\shlev^-+1$. By Lemmas~\ref{pke-from-three-xors:shift:lem:run}(b) and~\ref{pke-from-three-xors:shift:lem:leg}, $\shhat_\shx\in\spL(l)$.

\emph{Row 6.} The root $\rcReal(g,o)$ has the rank $\top_3$ and the window of $\rcCopy(\trh,g,o)$.

In the last two rows the message is $0$. A message that depends on $\idP$ is a table of $\idP$ or $\shLf^e_t(\shy;b)$, which is linear in $b$.
\end{proof}

\paragraph{Step 4: single bundles.} The \emph{ideal output} of a root bundle is a uniform element of its space. A sharing bundle has an ideal output that consists of independent uniform members of the spaces of the four aggregates and, independently, the pairs with selected $z$ of the random family in (Share hiding) of Definition~\ref{pke-from-three-xors:forest:def:share} for the map $\shy\mapsto e_\shy$. These pairs satisfy the condition on the pairs of a valid family. The ideal output of the factor bundle consists of independent uniform members of the spaces of its tables. These distributions do not depend on keys.

\begin{lemma}\label{pke-from-three-xors:identity:lem:blocks}
Take the messages at a fixed valid family $\idP$, and let $s''+2Z^2\le s$. The output of a bundle depends only on the keys that the bundle contains and on keys of larger rank. For fixed keys of all other bundles it is $\ind{s''}{2Z^2\eps}$ the ideal output.
\end{lemma}
\begin{proof}
\emph{Root bundles.} By Lemma~\ref{pke-from-three-xors:identity:lem:msg} the message is a fixed element of the space. The values of the at most $Z$ roots are independent, and each is indistinguishable from a uniform table that is blind to its window. Apply Lemmas~\ref{pke-from-three-xors:prelim:lem:replace}(a) and~\ref{pke-from-three-xors:prelim:lem:unif}(b).

\emph{Sharing bundles.} The output is a function of the keys of the origins, of the values of the roots $\rcShr(\shu,t,\cdot,\cdot)$, and of the tables $\ev\shLf_t(\shy),\ev\shRg_t(\shy)$, which depend only on keys of larger rank by Lemma~\ref{pke-from-three-xors:identity:lem:reads}(e). By Lemma~\ref{pke-from-three-xors:shift:lem:shr}(a) these tables lie in the spaces required by (Share hiding). Apply Corollary~\ref{pke-from-three-xors:forest:cor:values}, where $|O|,M_1\le Z$, and project onto the aggregates and the coordinates with $z$ selected for $\shy$. The error is at most $\eps+|O|M_1\eps\le 2Z^2\eps$.

\emph{The factor bundle.} The output consists of the revealed tables of the noise factors for the wire tables $(C_\shf)_\shf$, $\shcf$ at $\Delta_\Theta$, and $\val_\Theta$, taken at $\Theta=\Theta^c$. By Lemma~\ref{pke-from-three-xors:identity:lem:reads}(b),(d) the map from $\Theta$ to these wire tables depends only on keys of rank at least $(1,0,0)$. If each $\Theta_{\lni,\lny,a}$ is blind to $w_a(\lni,\lny)$, then $T^\Theta$ and $\Delta_\Theta$ are blind to their windows by Lemmas~\ref{pke-from-three-xors:shift:lem:sides} and~\ref{pke-from-three-xors:identity:lem:coins}, as $\xi$ is active, and so are the wire tables by Lemmas~\ref{pke-from-three-xors:shift:lem:run}(a) and~\ref{pke-from-three-xors:shift:lem:gain}. The noise factors are realized at $(s,\eps)$, and the keys of the links are the keys of different roots $\rcLink$ (Construction~\ref{pke-from-three-xors:shift:con:lanes}, Definition~\ref{pke-from-three-xors:shift:def:real}); so $\Theta^c$ depends on keys of the bundle only. Apply Theorem~\ref{pke-from-three-xors:lanes:thm:hide}, where $\lncount\le Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:identity:thm:hide}]
By Lemmas~\ref{pke-from-three-xors:identity:lem:coins} and~\ref{pke-from-three-xors:prelim:lem:ind}(d) we may fix $\Psi^c$ and $\shct'$. The keys retain their independent uniform laws. A root bundle with no roots has zero space and zero output for every valid family by Lemma~\ref{pke-from-three-xors:identity:lem:msg}. We omit this output while retaining the selected share pairs in $\mathbf E$. Write $N_-,N_+$ for the remaining numbers of lower and upper bundles. There are at most $Z$ nonempty root bundles and at most $Z$ other bundles, since the latter output distinct revealed tables. Put $s_1=s'+Z^2$ and $\delta=2Z^2\eps$.

\emph{First comparison.} Fix $\idk^+=k^+$ and write $\mathbf E_{k^+}$ for the lower output with these upper keys. The lower keys are still independent and uniform. Since the lower outputs ignore the formal share argument, we can use Lemma~\ref{pke-from-three-xors:identity:lem:blocks} for them with the valid zero family. Apply Lemma~\ref{pke-from-three-xors:prelim:lem:tri} in increasing lexicographic order of bundle ranks, reversing its rank numbering. Each sharing bundle is replaced as a whole, including its selected pairs. This gives
\[
 \mathbf E_{k^+}\ \ind{s_1+3Z^4}{N_-\delta}\ \mathbf E',
\]
where $\mathbf E'$ consists of independent ideal bundle outputs and its law is the same for every $k^+$. We need no independence among the pairs within one sharing bundle.

To retain the upper outputs, compose the comparison once with the map
\[
 e\longmapsto\bigl(e,\mathbf L(\idP(e),k^+)\bigr).
\]
The projection costs no gates. By Lemma~\ref{pke-from-three-xors:identity:lem:msg} the second component is affine in at most $2Z$ tables with at most $Z$ output tables. Each table has $Z$ bits, so Lemma~\ref{pke-from-three-xors:prelim:lem:circ}(a),(c) bounds the cost by $Z^2(2Z^2+1)\le3Z^4$. Applying Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(b),(d) and averaging over $k^+$ yields
\[
 \bigl(\mathbf E,\mathbf L(\idP(\mathbf E),\idk^+)\bigr)
 \ \ind{s_1}{N_-\delta}\
 \bigl(\mathbf E',\mathbf L(\idP(\mathbf E'),\idk^+)\bigr),
\]
with $\mathbf E'$ independent of $\idk^+$ on the right.

\emph{Second comparison.} Only now fix $\mathbf E'=e'$. The upper keys are still independent and uniform, and $\idP(e')$ is valid by (Share hiding). Apply Lemmas~\ref{pke-from-three-xors:identity:lem:blocks} and~\ref{pke-from-three-xors:prelim:lem:tri} to the upper bundles with this fixed family. Appending $e'$ and averaging gives
\[
 \bigl(\mathbf E',\mathbf L(\idP(\mathbf E'),\idk^+)\bigr)
 \ \ind{s_1}{N_+\delta}\ (\mathbf E',\mathbf L'),
\]
where $\mathbf L'$ consists of independent ideal upper outputs independent of $\mathbf E'$.

\emph{Sums.} Omit the shares and form the sums of Lemma~\ref{pke-from-three-xors:identity:lem:sums} with at most $Z^2$ gates. On the ideal side the summands in distinct sums are disjoint, and the sums are independent and uniform on their spaces by Lemma~\ref{pke-from-three-xors:prelim:lem:unif}(b). The total error is at most $(N_-+N_+)\delta\le4Z^3\eps\le Z^4\eps$. The largest size needed, including the $2Z^2$ slack of Lemma~\ref{pke-from-three-xors:identity:lem:blocks}, is $s_1+3Z^4+2Z^2\le s'+Z^5\le s$.
\end{proof}

\subsection{The reduction}\label{pke-from-three-xors:identity:sec:red}

Pads are slow to compute, and we have not discussed the cost of the maps $\shroute_\shp$. Neither is a concern, because the reduction is a probabilistic circuit with one member for every value of its coins. Inside a given member the coins are fixed and all that work collapses into an affine map.

\begin{lemma}\label{pke-from-three-xors:identity:lem:affine}
For fixed coins the values of the aggregates are affine functions of the open data. Under \textup{(Size bounds)} each map $\shO_\beta(\omega,\idF;\cdot)$ has size $Z^8$.
\end{lemma}
\begin{proof}
Affine means affine over $\F$, also for maps with values in $\foPoly$. The tables in $\Delta_1$ are bits of $\rho$, tables in $P$, a fixed table plus a one-time pad, or $0$. A table $\shcf(\shw,\she)$ is a constant or a public table. So $\shspread(\shw,\shpay)$ and $\shBirth(\shp)$ are affine in $\xi$. By induction on $\shmade(\shr)$ the data $A_\shr$ are affine in $\xi$: the polynomial $\shRest(\shu,A,\shpay)$ is affine in $A$, the maps $\ev$ and $\shroute_\shp$ are linear, and $\shStart$, $\shDesc$, $\shRide$ are fixed. Hence the final tables, the $T^e_\shl$, $\Delta$, the $C_\shf$ and $\shcf$ at $\Delta$ are affine in $\xi$. The aggregates of the normal forms are affine in $A$, the other aggregates of the first component do not depend on $\xi$, and the aggregates of the noise factors are affine in the $C_\shf$ and $\shcf(\shw,\she)$ by Lemma~\ref{pke-from-three-xors:lanes:lem:windows}(d).

The string $\xi$ has at most $Z+Z(Z^2+1)Z<Z^5$ bits, as $n_V\le E$, and $\varkappa$ has at most $Z^2$ bits. So $\xi\mapsto\varkappa$ has size $Z^7$ by Lemma~\ref{pke-from-three-xors:prelim:lem:circ}(c). The table $\bla$ can be computed with $Z^2$ further gates, and the rest of the output consists of fixed tables and of products of $\bla$ with fixed tables.
\end{proof}

We explain how the open data are computed from an instance of the generalized hint problem. Assume (Size bounds), and (Weak PRF) at $(s,\eps)$. Let $\Omega$ and the $1$-local maps $H_o$, $o\in\Omega$, be as in Definition~\ref{pke-from-three-xors:prelim:def:shallow} for $f$ and the addresses $[Z^2]$, and let $\idad$ map the tuples $(\shq,x)$ of a pair and a point injectively to $[Z^2]$. For coins $\omega'=(\omega'_{v,e})\in\Omega^{V\times\F}$, public bits $\rho$ and a matrix $Y=(Y_{v,e})$ with entries in $\F^{\lambda}$, let $\xi_{\omega'}(\rho,Y)=(\rho,P,\pad)$, where for a pair $\shq=(\shl,b)$ with $S_\shl=\{v_1<\dots<v_k\}$, a point $x$, $\tilde x=x[\fowin\shl\leftarrow0]$ and $\iota_\nu=(v_\nu,b_{v_\nu})$
\[P_\nu(\shq)(x)=H_{\omega'_{\iota_\nu}}(Y_{\iota_\nu})_{\idad(\shq,\tilde x)}\quad(\nu\le k),\qquad\pad(\shq)(x)=\sum_{\nu\le k}f\bigl(Y_{\iota_\nu},P_\nu(\shq)(x)\bigr),\]
and $P_\nu(\shq)=0$ for $\nu>k$.

\begin{lemma}\label{pke-from-three-xors:identity:lem:open}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item Each map $\xi_{\omega'}$ has size $Z^{9}$.
\item Let $(\rho,Y)$ be the instance at $(\rho,c)$ of the generalized hint problem of $(\varphi,v_0)$, let $\omega'$ be uniform and $\xi=\xi_{\omega'}(\rho,Y)$. All values of $\xi$ are active for $c$, and $\xi\ind{s}{Z\eps}\xi[\pad']$ for uniform dummy pads.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) For each of the at most $Z^3$ triples $(\shq,x,\nu)$ we need at most $Z$ gates for the evaluation point, $3Z(Z+1)^3$ gates for $f$ (Lemma~\ref{pke-from-three-xors:prelim:lem:layered}(b), $D\le E$) and one addition.

(b) The values at $x$ of the tables of $\shq=(\shl,b)$ depend on $\tilde x$ only, and the one-time pad of an active pair uses the active entries $Y_{v,c_v}=\varphi(\rho,c)_v$. Apply Lemma~\ref{pke-from-three-xors:hint:lem:idle} with one key in each entry, the pairs as indices, the windows $\fowin\shl$, the sets $S(\shq)=\{\iota_1,\dots,\iota_k\}$ and the map $\idad$. The active indices in the sense of that lemma are the active pairs, $P$ is a projection of the family of all evaluation points, and $|V|\le Z$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:shift:thm:main}]
Let $c_1=\shdp+5$ and $\eps_1=Z^{\shdp}\eps$; then $s'+Z^{10}\le s$.

\emph{Realizations.} The trees in all descent data have the form $\Tr_e(J)$, $e\le d_2$, so (Generators) gives the hypothesis (Rows) of Theorem~\ref{pke-from-three-xors:forest:thm:share}(d) and those of Lemma~\ref{pke-from-three-xors:lanes:lem:realise}, with $\eps'=\eps$. By (Size bounds) the gadgets can be realized at $(s,\eps_1)$: the factors of $\eps$ are at most $Z^{\shdp}$ for the values of roots (Lemma~\ref{pke-from-three-xors:forest:lem:key}(d)), $2Z^2$ for the sharings, whose maps $\fonm^\top$ are injective, and $Z^4$ for the gadgets of the noise factors. Fix such realizations and a table $m_*$.

\emph{Hybrids.} Fix $\beta,\rho,c$, let $(\rho,Y)$ be the instance at $(\rho,c)$, let $\omega,\idF,\omega',\pad'$ be uniform, $\xi=\xi_{\omega'}(\rho,Y)$, and let $\idU$ be the display of the revealed tables at $(\omega,\xi[\pad'],c)$. Then
\[\shO_\beta(\omega,\idF;\xi)\ \ind{s'}{Z\eps}\ \shO_\beta(\omega,\idF;\xi[\pad'])\ \ind{s'}{0}\ \idVw_{\beta+c_{v_0}}(\idF,\idU)\ \ind{s'}{Z^4\eps_1}\ \idD_{\beta+c_{v_0}}.\]
We use Lemma~\ref{pke-from-three-xors:prelim:lem:ind}(b),(d). For the first step fix $\omega,\idF$ and use Lemmas~\ref{pke-from-three-xors:identity:lem:open}(b) and~\ref{pke-from-three-xors:identity:lem:affine}. For the second fix all variables but $\idF$ and use Lemma~\ref{pke-from-three-xors:identity:lem:view}(c). For the third fix $\xi,\idF$ and use Theorem~\ref{pke-from-three-xors:identity:thm:hide} for size $s'+Z^4$ and Lemma~\ref{pke-from-three-xors:identity:lem:view}(b). The advantages add up to at most $2Z^4\eps_1$.

\emph{Prediction.} Let a distinguisher $\mathsf A$ of size $s'$ have the advantage $\eps^*$ on $\idD_0,\idD_1$. By Lemma~\ref{pke-from-three-xors:prelim:lem:predict} there is a bit $\beta_0$ such that, for uniform $\beta$ and all $\rho,c$, the bit $\mathsf A(\shO_\beta(\omega,\idF;\xi_{\omega'}(\rho,Y)))+\beta+\beta_0$ equals $c_{v_0}$ with probability at least $\frac12+\frac{\eps^*}2-2Z^4\eps_1$. This bit is computed from $(\rho,Y)$ by a probabilistic circuit with the coins $(\beta,\omega,\idF,\omega')$ and of size $s'+Z^8+Z^9+1\le s$. By (Planted), $\frac{\eps^*}2-2Z^4\eps_1<\eps$, so $\eps^*\le Z^5\eps_1=Z^{c_1}\eps$. Now use Lemma~\ref{pke-from-three-xors:identity:lem:view}(a).
\end{proof}

\subsection{A signature for all codes}\label{pke-from-three-xors:identity:sec:sig}

We still have to construct a well-colored setting that has enough names and satisfies (Size bounds). Every gadget simply gets codes of its own. Circularity among the constants is our one worry, as longer names might mean more objects to be named. We fix the constants in a careful order to guard against that.

 Henceforth, $a,b,c,k,\ell,m,r,u,\eta,H,M,U$ denote natural numbers. Labels, and terms other than unknown ones, are those of the set system (Section~\ref{pke-from-three-xors:pads:sec:sys}). 

We first fix the constants that describe windows. Besides the numbers of Definition~\ref{pke-from-three-xors:shift:def:num} and the number $n_0$ of Definition~\ref{pke-from-three-xors:noise:def:const}, let
\[n_P=44,\qquad\kappa=n_P+2n_b+24+2n_0,\qquad\shht=2\kappa+1,\qquad\qdTy=\qdTy(\shht),\qquad\qdlen=488\cdot2^{\shht},\]
where $\qdTy(\shht)$ is the set of types in Table~\ref{pke-from-three-xors:quad:tab:labels}. The number $\kappa$ determines the intersection parameter of the window system. These choices determine the finite sets of colored classes and of formats (Definitions~\ref{pke-from-three-xors:shift:def:class} and~\ref{pke-from-three-xors:shift:def:format}). Let $n_K$ be the maximum over $(\trh,i)$ of the number of pairs of a format of $(\trh,i)$ and a type, and fix injective maps $\shkd$ in accordance with (Numberings) of Definition~\ref{pke-from-three-xors:shift:def:setting}. All these are absolute constants. Each gadget has its own codes.

\begin{construction}[Signature]\label{pke-from-three-xors:identity:con:sig}
Let $k\ge\qdlen$ and $u\ge2$. The signature $\idSig_k(u)$ has the regions $[k]$, in their natural order, and the chunks $\mathcal H=\F^{\lfloor u/2\rfloor}$. Put $U=2^u$ and $H=|\mathcal H|\ge2$, so that $H^2\le U\le H^3$. The parts are $i_t$ $(t\in\qdTy)$, $i_{\rm free}$, four parts for codes, one part for each sort, and $i'_0,\dots,i'_{\shht}$, all different. The region codes, bipartitions and partitions are new symbols, all different, as listed in the table below. The table uses the following sets of sources of literals.
\begin{itemize}[nosep]
\item A \emph{generator set} consists of a partition, a region code and, for each chunk, the region codes, bipartitions and partitions that an embedding of the template $\qdTm([k],\mathcal H,\shht)$ occupies (Definitions~\ref{pke-from-three-xors:quad:def:template} and~\ref{pke-from-three-xors:quad:def:sources}).
\item A \emph{stage set} consists of four region codes and a bipartition for each of the stages $0,\dots,\shht$ (Definition~\ref{pke-from-three-xors:rows:def:data}).
\item A code has a partition and four region codes (Definition~\ref{pke-from-three-xors:quad:def:code}).
\end{itemize}
Codes and embeddings use the four parts for codes. Each row is taken once for every value of the indices in its first column, where $\nzc$ is a sheet, $\trh$ a track, $i\le R$, $j<\sho$ and $p$ a bit.
\begin{center}
\begin{tabular}{lll}\toprule
for&sources&color or flag\\\midrule
$\nzc$, a colored class $\shk$&a generator set, a further region code $\focode(\nzc,\shk)$&color of $\shk$ on $\nzc$\\
$\nzc,\trh,i,j,p$ with $\trh\ne\trP$&a region code $\shrc(\nzc,\trh,i,j,p)$&color $(\nzc,\trh,\shih)$\\
$\nzc,\trh,i$&a region code $\pl(\nzc,\trh,i)$, a partition $q(\nzc,\trh,i)$&color $(\nzc,\trh,\shih)$\\
$\nzc,i$&a region code $\shsh(\nzc,i)$, a stage set, a partition&color $(\nzc,\trIn,\shih)$\\
$\nzc$&a partition $q_\nzc$, region codes $c^0_{\nzc,h}$ ($h$ a helper)&flag $(\nzc,*)$\\
$\nzc$, a sort $\nzs$&five codes, a stage set&flag $(\nzc,\nzs)$\\
once&a generator set, a further region code $\focode(\star)$,&none\\
&bipartitions $\mathsf r,\mathsf q$&\\\bottomrule
\end{tabular}
\end{center}
The generator sets, with their embeddings and the parts $i_t,i_{\rm free}$, are source data for the set of the pairs $(\nzc,\shk)$ and one further element $\star$, the \emph{neutral source}, whose pool is denoted by $\Own_*$. The bipartitions $\mathsf r,\mathsf q$ (here these symbols do not denote records and pairs) are used in Section~\ref{pke-from-three-xors:sec:system} only.

Let a list of labels, a set system for $\idSig_k(u)$ with a filtration of length $\shht+1$, $d_1>0$ and fewer than $U^4$ literals, and a nonempty set $J$ with at most $U$ elements be given. Put $\idVr=[2^u]$, $\hiJ=[2^{8u}]$, $m=24$ and $j_0=1$, and let $y_0\in\mathcal H^{\mathcal A}$ have the chunk $0$ in all regions. The set of literals, $J$, $\idVr$ and $\hiJ$ have at most $U^8\le H^m$ elements.
\begin{itemize}
\item \emph{Configuration.} The constants are those above. The palette has the colors in the table, the marks $(+,q,i'_0)$ for all partitions $q$, the codes $\pl(\nzc,\trh,i)$, and the given labels as reference labels. If $k'=\shkd(\shfm,t)$ for a format $\shfm$ of $(\trh,i)$, then $\cell(\nzc,\trh,i,k')=(+,q,i_t)$ for the partition $q$ of the source $(\nzc,\rcOp(\trh,i))$; otherwise it is $(+,q(\nzc,\trh,i),i_{\rm free})$. The helper codes have the flags in the table, the parts for sorts, $q_\nzc$, $c^0_{\nzc,h}$, and two of the five codes of $(\nzc,\nzs)$ as the upper codes of the two helpers of sort $\nzs$.
\item \emph{Generator family.} The set system with $j_0,J,\idVr,\hiJ,m,\qdlen$ gives a skeleton (Definition~\ref{pke-from-three-xors:quad:def:skeleton}), since $d_2\ge d_1>0$, an embedding is injective on literals, and $40(m+1)\le2^{\shht}(20m+8)=\qdlen\le k$. In Construction~\ref{pke-from-three-xors:quad:con:instance} take $y_0$ as the arbitrary name (denoted by $n_0$ there), and choose the maps $\qdstr$ and $\langle\cdot\rangle$, the names inside the sharing $\mathbf S$, and injective maps $\Gamma_\varrho\to\mathcal H^{\qdlen}$ (Lemma~\ref{pke-from-three-xors:quad:lem:count}); we call them \emph{injective maps for the generator family}. The generator family is that of Theorem~\ref{pke-from-three-xors:quad:thm:cut} for the source data above; it has the term width $\foc$, the types $\qdTy$ and $\qdCmp=\mathcal H^{\qdlen}$.
\item \emph{Codes for noise designs $\blA,\blB$ of the sheets $\nzc,\nzc'$.} A colored class $\shk$ has the source $(\nzc,\shk)$ and the code $\focode(\nzc,\shk)$; all other classes have $\star$ and $\focode(\star)$. The codes $\shrc,\shsh$ are those of $\nzc$. The staircase data $\shSt_i$ use the stage set and the partition of $(\nzc,i)$, the parts $i'_0,\dots,i'_{\shht}$, the name $y_0$ and the classes in \textup{(Codes)} of Definition~\ref{pke-from-three-xors:shift:def:setting}. The factor tools use, for each sort $\nzs$, the other three codes and the stage set of $(\nzc',\nzs)$. All descent data have the given set system with its filtration and $J,\idVr,\hiJ,m,j_0$.
\end{itemize}
\end{construction}

\begin{lemma}\label{pke-from-three-xors:identity:lem:painted}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item There is an absolute constant $c_0\in\N$ such that $\idSig_k(u)$ is $(k,u)$-small if $c_0\le\min(k,H)$.
\item The data above are a configuration, staircase data and factor tools, and every setting that uses them and the maps $\shkd$ is well colored.
\item The literals of $\mathsf r$, of $\mathsf q$ and of $\Own_*$ are neutral, and no two of these three sets have a common source.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The number of parts is an absolute constant. The rows of the table have a constant number of instances, each with at most a constant times $H$ sources, and $H^2\le U$.

(b), (c) The conditions on numbers hold by Lemma~\ref{pke-from-three-xors:shift:lem:num}, the choice of $\kappa$, $n_b=42$, the length of the filtration and the bound $H^m$ above. Two marks do not conflict, since they have the same sign and the same part. The class $\rcOp(\trh,i)$ has the color $(\trh,\shih)$, so the literals $\cell(\nzc,\trh,i,k')$ have the required colors, and (Marks), (Cells) of Definition~\ref{pke-from-three-xors:shift:def:holder} hold by definition. All other conditions require that certain sources have a given color or flag, that sources or parts are different, or that pools are non-conflicting, which holds if they have no common source (Lemma~\ref{pke-from-three-xors:pads:lem:fresh}(b)). They follow directly from the table, and so does (c).
\end{proof}

\subsection{Counting}\label{pke-from-three-xors:identity:sec:count}

We check that there are only $2^{O(u)}$ objects to be named, with a constant that does not depend on the length of the names, and that the number of aggregates is linear in the numbers of levels and of reference labels.

We repeat a definition from Section~\ref{pke-from-three-xors:noise:sec:count}: a number, or a set with this number of elements, has \emph{exponent} $x$ if it is at most $U^x$. Exponents add under products, a union of at most $U$ sets of exponent $x$ has exponent $x+1$, and the lists of at most $r$ elements of a set of exponent $x$ have exponent $(x+1)r$. The number $p_1$ was introduced in Section~\ref{pke-from-three-xors:noise:sec:count}.

A setting that uses the data of Construction~\ref{pke-from-three-xors:identity:con:sig} and the maps $\shkd$ is \emph{$(a,b)$-small} if the configuration is small for $(L_0,u)$ (Definition~\ref{pke-from-three-xors:noise:def:small}), both noise designs have the bound $L_0$ for levels, a set $I_{\rm cof}$ of exponent $a$ and sets $I_\nzin,I_\nzed$ of exponent $b$, and $|Q|,|V|,|\mathcal W_0|,|\mathcal W_1|,\lambda,\pi$ have exponent $1$.

\begin{lemma}[Counting]\label{pke-from-three-xors:identity:lem:count}\label{pke-from-three-xors:shift:lem:count}
There is an absolute constant $\eta$ with the following properties. Put $\eta_0=\eta+a+b$, $\eta'_i=\eta+\sho\cdot(\eta_i+\eta)$ and $\eta_{i+1}=3\eta'_i$. For the constants above, all exponents in Lemma~\ref{pke-from-three-xors:noise:lem:count} are at most $\eta_0$. In every $(a,b)$-small setting with $u\ge\eta$ and $m_i=\eta'_iu$ for $i\le R$ the following hold.
\begin{enumerate}[label=\textup{(\alph*)},nosep]
\item The following have exponent $\eta$: the paths of length at most $\shdp$; the number of edges plus one; the unknowns of the triples $(\trh,\shlev,i)$ with $i\le R+1$; raw headers, plantings and terminals; the number $M_1$ of Theorem~\ref{pke-from-three-xors:forest:thm:share} for each pass; and $M_1$ times the number of triples of a batch, a type and a raw bin.
\item Leaves, pairs, and the cofactor indices, factor contents and helper tags of $\blB$ have exponent $\eta+a$.
\item The set $\shRt^{\rm raw}_i$, $i\le R+1$, has exponent $\eta_i$, and the raw unknown terms of pass $i\le R$ have exponent $\eta'_i$.
\item If $|I_{\rm cof}|\ge U^\eta$ in $\blA$ and $k\ge6\eta_{R+1}$, then there is a naming.
\item There are at most $\eta(L_0+1)n_I$ aggregates, for every naming, edge numbering and factor naming.
\end{enumerate}
\end{lemma}
\begin{proof}
A \emph{constant} is a number that does not depend on the setting; in particular it depends on none of $k,u,a,b,D,n_I,|J|$, nor on the shape of the circuit pair. The exponents in Lemma~\ref{pke-from-three-xors:noise:lem:count} are at most $a+b$ plus a constant. Let $\eta$ be larger than this constant and those below. Then sets of constant size have exponent $1$. We have $n_K\ge1$, as $(0,0,0,\emptyset,(\rcEntry(\trIn)))$ is a format of $(\trIn,0)$, and $n_I\ge1$, as the reference labels are $n_R$-universal.

(a) The following have constant exponent:
\begin{itemize}[nosep]
\item noise products, carriers, cores and grids of term width $\wt$, by Lemma~\ref{pke-from-three-xors:noise:lem:count};
\item batches, since $\shkd$ and hence $\shplane(\cdot,t)$ is injective;
\item levels, since $L_0<p_1$;
\item terms of at most $\wt$ literals, by Lemma~\ref{pke-from-three-xors:noise:lem:gridcount}, and so $\foNd$ and $\foHc$;
\item the number $M_1$, since $m=24$ and $H\le U$, and so the index sets of the sharings (Theorem~\ref{pke-from-three-xors:forest:thm:share}(a));
\item node pairs, since nodes and $J$ have exponent $1$;
\item steps, since $|\qdCmp|=H^{\qdlen}$;
\item the set $\mathcal W$;
\item the $n_V$-juntas, which are given by at most $n_V$ elements of $V$ and at most $2^{n_V}$ bits.
\end{itemize}
Paths, items, the leaves $\shob{tree}$, tree wires, tree gates, unknowns and the other objects in (a), taken in this order, are tuples of bounded length over sets of constant size and sets that were listed before. Each entry in a pair counted as an unknown here is a tree wire, a tree gate or the constant $1$. The larger set of formal unknowns also allows arbitrary wires, but we need no bound on its size. No element of $I_{\rm cof}$, $I_\nzin$ or $I_\nzed$ occurs in the tuples counted in (a).

(b) The last three sets have exponent $a$ plus a constant by Lemma~\ref{pke-from-three-xors:noise:lem:count}(c). A leaf consists of at most one factor content and data of constant exponent.

(c) Use induction on $i$. A raw base root consists of at most one window index or helper name, of exponent $a+b$ plus a constant, and data of constant exponent. A raw unknown term of pass $i$ is a raw header with at most $\sho$ vertices, whose number is fixed by the header; each is given by a root in $\shRt^{\rm raw}_i$ and a path of length less than $\shdp$ (Lemma~\ref{pke-from-three-xors:shift:lem:col}(a)). A root that is added at pass $i$ is given by a raw unknown term of pass $i$, possibly a string of fewer than $\eta'_iu$ bits, and data of exponent $\eta$. Use $\eta_i\le\eta'_i$ and $\eta+1\le\eta'_i$.

(d) The named vertices have exponent $\eta_{R+1}+\eta$, and the strings of at most $m_R=\max_im_i$ bits have exponent $\eta'_R+1$. With (a), all sets that are to be mapped to $\mathcal H^{\mathcal A}$ have at most $U^{2\eta_{R+1}}\le H^k$ elements. For $\shwd$ and $\shix$ use (c) and (a).

(e) The number of noise products, and so the number of batches, is at most $p_1$, which is a constant times $(L_0+1)n_I$ (Lemma~\ref{pke-from-three-xors:noise:lem:count}(a)). A batch has at most $4\,\sho\,|\qdTy|+(|\qdTy|+1)^{\sho}+14|\qdTy|$ aggregates. Outside the batches there are at most $84(b+1)$ factor aggregates by Lemma~\ref{pke-from-three-xors:lanes:lem:count}(a), plus $24(\nzF-1)$ copy aggregates from the last row of Definition~\ref{pke-from-three-xors:shift:def:letters}, one for each $\trh\ne\trP$ and $g\ne g_*$. Both counts are bounded by absolute constants.
\end{proof}

The strings along which vertices are renamed become longer from pass to pass. The roots of a renaming contain strings and occur in the unknown terms of the next pass; this would create a circular dependence if there were a single length for all passes.

\subsection{The theorem in explicit form}\label{pke-from-three-xors:identity:sec:final}

We fix the remaining constants in this order: $a=\eta$ and $b=48\eta$; the numbers $\eta_i,\eta'_i$ of Lemma~\ref{pke-from-three-xors:identity:lem:count}; the number $\lnk$ of Lemma~\ref{pke-from-three-xors:lanes:lem:count} for $r=6\eta$, $\shht$ stages and $m=24$; and
\[k_0=\max\bigl(6\eta_{R+1},\ \lnk,\ \qdlen,\ c_0\bigr),\qquad b_0=(2k_0)^{n_R}(4n_R+1),\qquad\idSig(u)=\idSig_{k_0}(u).\]
Let $u\ge2k_0$. Then $c_0\le k_0\le H$, so $\idSig(u)$ is $(k_0,u)$-small by Lemma~\ref{pke-from-three-xors:identity:lem:painted}(a). If there are at most $U$ nodes, then there are fewer than $U^4$ literals (Lemma~\ref{pke-from-three-xors:pads:lem:system}(d)), and $b_0u$ uniform labels are $n_R$-universal with probability at least $\frac12$ (Lemma~\ref{pke-from-three-xors:noise:lem:ids}(a)).

\begin{definition}\label{pke-from-three-xors:identity:def:data}\label{pke-from-three-xors:system:def:data}
Let $c\ge2k_0$. \emph{Public data} for $c$ consist of
\begin{itemize}[nosep]
\item numbers $u,\ell,D,M$ with $c(D+1)\le u$, $(M+D+2)^{c(D+1)}\le2^u$ and $k_0u\le\ell$;
\item a set system on $X$ for the signature $\idSig(u)$, with a filtration of length $B=2\kappa+2=\shht+1$, at most $2^u$ nodes and $d_1>0$, that is $\kappa$-wise $10\ell$-intersecting and has $\dim U_\kappa\le2^{n-9\ell}$;
\item a nonempty set $J$ with at most $2^u$ elements;
\item an $n_R$-universal list of $b_0u$ labels;
\item the shape $(1,w,g,D')$ of a circuit pair (Definition~\ref{pke-from-three-xors:hint:def:circuits}) with $2D'\le D$ whose public bits, inputs and wires number at most $M$ together;
\item injective maps for the generator family as in Construction~\ref{pke-from-three-xors:identity:con:sig}.
\end{itemize}
The data are \emph{$(s,\eps)$-hard} if the following three conditions hold:
\begin{itemize}[nosep]
\item for all $d\le d_2$ the mask system $\Tr_d(J)$ has $(s,\eps)$-pads (of some width) and all its row schemes $\rwG_{\Tr_d(J)}(D_0,\Sigma,S)$ for $\idVr=[2^u]$, $\hiJ=[2^{8u}]$ and disjoint $D_0,\Sigma$ are secure for $(4\ell;s,\eps)$;
\item the generator family of Construction~\ref{pke-from-three-xors:identity:con:sig} is secure at $(s,\eps)$;
\item there is a $(4^n;s,\eps)$-hard circuit pair of the given shape.
\end{itemize}
\end{definition}

Public data determine the configuration and the generator family of Construction~\ref{pke-from-three-xors:identity:con:sig}. Public data for $c$ are public data for every number between $2k_0$ and $c$.

\paragraph{Standard noise designs and associated settings.} Let public data be given. A noise design over their configuration is \emph{standard} if it has the bound $L_0=2D'+n_V+R+2$ for levels, $|I_{\rm cof}|=2^{au}$ and $|I_\nzin|=|I_\nzed|=2^{bu}$. For standard noise designs $\blA,\blB$ of different sheets, an \emph{associated setting} is a setting (Definition~\ref{pke-from-three-xors:shift:def:setting}) of height $\shht$ and depth $D'$ that completes the data and $\blA,\blB$ by the codes of Construction~\ref{pke-from-three-xors:identity:con:sig}, terms as in (Generator data), a circuit pair of the given shape, $m_i=\eta'_iu$, the maps $\shkd$, and an injective map $\shinp$.

\begin{theorem}\label{pke-from-three-xors:identity:thm:shift}
There is an absolute constant $c'\in\N$, $c'\ge2k_0$, with the following properties. For $u\ge c'$ the signature $\idSig(u)$ is $(k_0,u)$-small. Let public data for $c'$ be given.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every base datum has a standard noise design. Such a design has at most $c'u(D+1)$ noise products, and each space in Construction~\ref{pke-from-three-xors:noise:con:system} has at most $2^\ell$ window indices and windows of at least $10\ell$ elements, so it is $(\ell,10\ell)$-spanned. There are at most $2^\ell$ feasible sets, and each quadratic generator of the generator family has at most $2^\ell$ components.
\item Let $\blA,\blB$ be standard noise designs of different sheets. There is a family $\mathsf V$ of at most $c'u(D+1)$ spaces such that $(\blA,\blB)$ is $(s',Z^{c'}\eps)$-invariant under shifts on $\mathsf V$ whenever the data are $(s,\eps)$-hard and $(s'+1)Z^{c'}\le s$.
\item The family $\mathsf V$ is that of Definition~\ref{pke-from-three-xors:shift:def:letters} for an associated setting. It is determined by the public data, $\blA$, $\blB$ and the following choices, made in this order: the terms in \textup{(Generator data)}, the map $\shinp$, a naming, an edge numbering, and a factor naming with the numbers in Lemma~\ref{pke-from-three-xors:lanes:lem:count}\textup{(d)} for $r=6\eta$. Apart from the terms and one arbitrary name in each naming, these are injective maps on sets of at most $Z$ tuples. Part \textup{(b)} holds for all choices.
\end{enumerate}
\end{theorem}

Part~(b) applies to both orders of a pair of designs, with a family $\mathsf V$ that depends on the order. One order establishes (Absorption) and the other establishes (Translation), by Proposition~\ref{pke-from-three-xors:block:prop:use}. The noise uses $O(u(D+1))$ products and its public set is cut out by $O(u(D+1))$ aggregates. Compression requires both numbers to be a small fraction of $\ell$, and we will achieve that with Lemma~\ref{pke-from-three-xors:uniform:lem:numbers}(b).

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:identity:thm:shift}]
The claim on the signature was shown above. Let $c'$ be larger than $2k_0\ge\eta$, $625(R+1)$ and the constants that occur below. We have $u\ge c'$, $k_0,M\le U$, and $10k_0u\le10\ell\le n$, since $X$ is a $\kappa$-basic set. As $L_0+1\le(n_V+R+3)(D+1)$ and $n_I=b_0u$, the numbers $2p_1$ and $\eta(L_0+1)n_I$ are at most $c'u(D+1)\le u^2\le U$. So the configuration is small for $(L_0,u)$.

(a) Apply Lemma~\ref{pke-from-three-xors:noise:lem:count}; the exponents in it are at most $\eta_0$, and $U^{\eta_0}\le H^{k_0}\le2^\ell$. A quadratic generator has $|\qdRo|H^{\qdlen}\le U^{\qdlen}\le2^\ell$ components.

(b), (c) Complete the data to an associated setting, so that $E=2D'+n_V+2$; an injective map $\shinp$ exists as $|V|\le U$. The setting is well colored and $(a,b)$-small, and it has a naming by Lemma~\ref{pke-from-three-xors:identity:lem:count}(d).

\emph{Noise factors.} We apply Lemma~\ref{pke-from-three-xors:lanes:lem:count} with $r=6\eta$. The sets listed there have at most $U^{2\eta}\le H^r$ elements, by Lemmas~\ref{pke-from-three-xors:identity:lem:count}(a),(b) and~\ref{pke-from-three-xors:noise:lem:count}(a), $|V|\le U$ and $|\lnY|\le U^2$. The factor data have $L=E+1$ and $N=2^{n_V}(E+1)|\mathcal W|+1$ (Construction~\ref{pke-from-three-xors:shift:con:lanes}), where $E+3\le(n_V+5)(D+1)$ and $|\mathcal W|\le(n_V+1)(M+2)$. So $2N+1$ is bounded by a constant power of $M+D+2$, and $(2N+1)^{L+2}\le(M+D+2)^{c'(D+1)}\le U\le H^r$. Hence an edge numbering exists, as $H^{8r}\le U^b$, a factor naming exists, as $\lnk\le k_0$, and $\lncount\le H^{k_0+4}\le U^{k_0}$. The number of aggregates is bounded by Lemma~\ref{pke-from-three-xors:identity:lem:count}(e).

\emph{Hypotheses.} There are at most $U$ aggregates, $25$ frames and at most $U$ noise factors in each design, so at most $U^2$ revealed tables, and $E\le L_0\le U$. With Lemma~\ref{pke-from-three-xors:identity:lem:count} and Theorem~\ref{pke-from-three-xors:forest:thm:share}(a), every number in (Size bounds) is at most $U^{k_0}\le Z$, and $Z\ge8$. The same bound holds for the domains of the injective maps in (c): the noise factors have at most $\lncount$ unknown terms, and the other maps have values in sets of at most $H^{k_0}$, $U^b$ or $U^{\eta'_R}$ elements.

The raw objects, the factor data and the spaces of the aggregates depend on the circuits only through their shape. So if the data are $(s,\eps)$-hard, we may take a hard circuit pair and keep all choices. Then (Weak PRF) and (Planted) hold. (Generators) holds with $4\ell$ as the number $k$ there: in Definition~\ref{pke-from-three-xors:rows:def:G} the sets $\rwY$, $\rwIt$, $\rwUni$, $\rwKey$ have exponents $2,4,13,15$, so $|\rwN|\le U^{16}<2^{4\ell}$. Theorem~\ref{pke-from-three-xors:shift:thm:main} gives the invariance if $c'\ge c_1$.
\end{proof}


\clearpage\part{The two scales and the modular lookup reduction}\label{part:assembly}

\section{The noise system}\label{pke-from-three-xors:sec:system}

In Part~\ref{part:scheme} we constructed the schemes from a noise system and a pseudorandom generator. From Parts~\ref{part:generator} and~\ref{part:shift} we have a quadratic generator and noise that is invariant under shifts. We combine them in this section by choosing the spaces of the encoding and checking the conditions of Proposition~\ref{pke-from-three-xors:block:prop:layout}. Everything is constructed from public data, in the sense of Definition~\ref{pke-from-three-xors:identity:def:data}, and is secure if these data are hard. In the next section, their hardness will be derived from pads, a weak pseudorandom function and the hint problem.

\subsection{The construction}

There is very little freedom in the choice of spaces. Because the noise takes its argument from $\Sigma$, the noise designs determine $\Sigma$. We set $\Gamma=\Sigma\Sigma$ and choose the space $V$ to be just large enough for the inputs of cell programs. As a result, apart from the noise, a window of the encoding is the intersection of at most six windows of $\Sigma$ with one window of $V$. Our main task is to show that these intersections remain large, and hence that the encoding lies in the space $U_\kappa$ of small dimension.

\paragraph{Notation.} Sheets, output grids, atoms, neutral literals, and feasible and thick sets are introduced in Definitions~\ref{pke-from-three-xors:noise:def:palette}, \ref{pke-from-three-xors:noise:def:shape}, \ref{pke-from-three-xors:noise:def:real}, \ref{pke-from-three-xors:noise:def:helper} and~\ref{pke-from-three-xors:noise:def:feas}. Section~\ref{pke-from-three-xors:identity:sec:sig} fixes the constants $n_P=44$, $\kappa$, the set $\qdTy$, the bipartitions $\syr,\syq$ and the neutral source with its pool $\Own_*$; Section~\ref{pke-from-three-xors:identity:sec:final} defines the number $k_0$, the signature $\idSig(u)$, public data, their hardness and standard noise designs. The notation of Section~\ref{pke-from-three-xors:sec:block} applies; in particular $H$ is a set of coordinates, and $U$, $V$, $D_1$ and $D_2$ are spaces of tables, while $D$ without an index is a number.

\begin{theorem}[Noise system]\label{pke-from-three-xors:block:thm:system}
There is an absolute constant $c\in\N$, $c\ge2k_0$, with the following properties. For $u\ge c$ the signature $\idSig(u)$ is $(k_0,u)$-small. Let public data for $c$ be given, with the numbers $u,\ell,D,M$ and a set system on $X$. Then there are
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item a noise system on $X$ with $H=\set{(+,\syr)}$, $U=U_\kappa$ and parameters $(p,2^{n-8\ell},2^{2\ell},Z^3)$, where $p=cu(D+1)$, and
\item a map $G\colon\F^N\to\F^{N+1}$, $N\le2^{n-1}$, with ABPs of size $c$,
\end{enumerate}
such that the noise system is $(s',Z^c\eps)$-secure and $G$ is $(s,\eps)$-pseudorandom whenever the data are $(s,\eps)$-hard and $(s'+1)Z^c\le s$.

The noise system is that of Proposition~\ref{pke-from-three-xors:block:prop:layout} for four standard noise designs, their aggregates and one quadratic generator in the generator family, and $G$ is that of Lemma~\ref{pke-from-three-xors:block:lem:gen}\textup{(b)} for the same quadratic generator. The statement holds for every choice of standard noise designs for the four base data defined in Step~1 of the proof, of the name of the quadratic generator and the $N+1$ pairwise distinct points at which $G$ evaluates it, and, for each of the four pairs of designs, of the objects listed in Theorem~\ref{pke-from-three-xors:identity:thm:shift}\textup{(c)}.
\end{theorem}

This noise system has the compression exponent $6\ell$, against the cost $2^{33(p+1)}$ in Theorem~\ref{pke-from-three-xors:block:thm:texts}. We will use it with $33(p+1)\le\ell$; see Lemma~\ref{pke-from-three-xors:uniform:lem:numbers}(b).

\begin{proof}[Proof of Theorem~\ref{pke-from-three-xors:block:thm:system}]
Let $c=4c'+2|\qdTy|+25$, where $c'\ge2k_0$ is the constant of Theorem~\ref{pke-from-three-xors:identity:thm:shift}. The claim on the signature is part of that theorem, and public data for $c$ are public data for $c'$. We work with the configuration and the generator family of Construction~\ref{pke-from-three-xors:identity:con:sig}, which are determined by the public data. By Lemma~\ref{pke-from-three-xors:identity:lem:painted}(c), the literals of $\syr$, of $\syq$ and of $\Own_*$ are neutral, and no two of these three sets have a common source. Nodes are neutral as well (Definition~\ref{pke-from-three-xors:noise:def:helper}).

\emph{Step 1: base data.} Put $H=\set{(+,\syr)}$, $C_1=\set{(+,\syq)}$, $C_2=X\setminus C_1$, $\syq_1=(-,\syq)$ and $\syq_2=(+,\syq)$. Then $X\setminus H=\set{(-,\syr)}$ and $D_j=\Bl(\set{\syq_j})$ by Lemma~\ref{pke-from-three-xors:pads:lem:system}(a).

An \emph{input term} is $\emptyset$, or $\{(+,\syr)\}$, or $\{(-,\syr)\}\cup L$ with an $(\Own_*,42)$-term $L$. The union of an input term with $\{\syq_j\}$ is a term of at most $44=n_P$ neutral literals, and it is consistent by Lemma~\ref{pke-from-three-xors:pads:lem:label}. For $i\in\N$ let $\syM_i$ be the family of all sets of atoms that consist of at most $i$ output grids of the sheet $1$, and let $\syW_i$ be the family of the unions of a member of $\syM_i$ with an input term. For $j=1,2$ put
\[
\nzK_j=\{\{\syq_j\}\},\qquad\nzP_j=\{\theta\cup\{\syq_j\}:\theta\in\syW_5\}.
\]
Then $(0,\nzK_j,\nzP_j)$ and $(1,\emptyset,\nzK_j)$ are base data (Definition~\ref{pke-from-three-xors:noise:def:base}). Let $\blA_j$ and $\blB_j$ be standard noise designs of these base data (Theorem~\ref{pke-from-three-xors:identity:thm:shift}(a)), and let $\mathsf V^+_j$ and $\mathsf V^-_j$ be the families of spaces that Theorem~\ref{pke-from-three-xors:identity:thm:shift}(b) gives for the pairs $(\blA_j,\blB_j)$ and $(\blB_j,\blA_j)$.

A member $\theta$ of $\syW_6$ is feasible by Lemma~\ref{pke-from-three-xors:noise:lem:feasible}, as $n_P\le\kappa_0$, so $\set\theta\supseteq\set{(1,\theta)}$ is thick by Lemma~\ref{pke-from-three-xors:noise:lem:thick}. As the set system is $\kappa$-wise $10\ell$-intersecting,
\begin{equation}\label{pke-from-three-xors:system:eq:thick}
|\set\theta|\ge10\ell\quad\text{and}\quad\Bl(\set\theta)\subseteq U_\kappa\qquad\text{for }\theta\in\syW_6 .
\end{equation}

\emph{Step 2: spaces.} For a family $\mathfrak F$ of sets of atoms let $\Sp\mathfrak F=\sum_{\theta\in\mathfrak F}\Bl(\set\theta)$. Put
\[
\Sigma=\Sp\syM_1,\qquad\Gamma=\Sp\syM_2,\qquad V=\Sp\syW_0,\qquad U=U_\kappa .
\]
By Construction~\ref{pke-from-three-xors:noise:con:system}, $\mathsf P_j=\Sp\nzP_j$, $\mathsf P'_j=\Sp\nzK_j=D_j$, and $\mathsf S'_j$ is the sum of the $\Bl(\set\phi)$ over the output grids $\phi$ of the sheet $1$. This sum is $\Sigma$, because the empty grid is an output grid with the set $X=\set\emptyset$ (Lemma~\ref{pke-from-three-xors:noise:lem:grid}(a)). We have $\Bl(\set\theta)\Bl(\set{\theta'})=\Bl(\set{\theta\cup\theta'})$ and $\emptyset\in\syM_i\subseteq\syW_i\subseteq\syW_{i+1}$, and the union of a member of $\syM_i$ with a member of $\syM_{i'}$ or $\syW_{i'}$ lies in $\syM_{i+i'}$ or $\syW_{i+i'}$. Hence $1\in\Sigma\cap\Gamma\cap V$, $\Sigma\Sigma\subseteq\Gamma$ and
\begin{gather*}
\Sigma\,\Gamma\,(V+\Gamma)\,D_j\subseteq\Sp\syM_3\cdot\Sp\syW_2\cdot D_j\subseteq\Sp\syW_5\cdot\Bl(\set{\syq_j})\subseteq\mathsf P_j,\\
\Gamma\,(V+\Gamma\Gamma)\subseteq\Sp\syM_2\cdot\Sp\syW_4\subseteq\Sp\syW_6\subseteq U .
\end{gather*}
Sums of spaces $\Bl(\cdot)$ are closed under the maps $f\mapsto f^y$, and $\dim U_\kappa\le2^{n-9\ell}$ by Definition~\ref{pke-from-three-xors:identity:def:data}. This proves the condition (Spaces) of Proposition~\ref{pke-from-three-xors:block:prop:layout}.

The conditions (Thin pair) and (Shiftable) follow from Proposition~\ref{pke-from-three-xors:noise:prop:thin}, whose part (c) applies to $\{\syq_j\}\in\nzK_j$. The space $\Sigma=\mathsf S'_j$ and the spaces of the given and hidden tables, among them $\mathsf M(g)$ and $\mathsf M'(g)$, occur in the table of Construction~\ref{pke-from-three-xors:noise:con:system} for $\blA_j$ or $\blB_j$. So (Spanned) holds for them by Theorem~\ref{pke-from-three-xors:identity:thm:shift}(a), with the lists of windows in that table. For $\Gamma$ use $\syM_2\subseteq\syW_6$, \eqref{pke-from-three-xors:system:eq:thick} and the bound $2^\ell$ on the number of feasible sets.

\emph{Step 3: the quadratic generator.} Take the quadratic generator in the generator family for the neutral source, any name and $S=\emptyset$. It has $|\qdTy|$ types and, by Theorem~\ref{pke-from-three-xors:identity:thm:shift}(a), at most $2^\ell$ components. By Theorem~\ref{pke-from-three-xors:quad:thm:cut}(a) and (Gen-large) of Definition~\ref{pke-from-three-xors:quad:def:cut}, each window $w(\blc)$ contains the set $\set L$ of an $(\Own_*,42)$-term $L$. So each of the sets $T=H$, $X\setminus H$, $w(\blc)\setminus H$ contains the set of an input term $\theta\in\syW_0$, namely of $\{(+,\syr)\}$, $\{(-,\syr)\}$, $\{(-,\syr)\}\cup L$. This gives $|T|\ge10\ell$ by~\eqref{pke-from-three-xors:system:eq:thick} and $\Bl(T)\subseteq\Bl(\set\theta)\subseteq V$, which is (Large windows). As $|w(\blc)|\ge10\ell>\ell$, Lemma~\ref{pke-from-three-xors:block:lem:gen}(b) with $a=\ell$ gives the map $G$, with ABPs of size $2|\qdTy|+2\le c$.

\emph{Step 4: parameters.} There are $25$ frames, each noise design has at most $c'u(D+1)$ noise products, and each of the four families has at most $c'u(D+1)$ members. So (Counts) holds for $p=cu(D+1)$. As $c(D+1)\le u$ and $u\ge25$, we have $16p\le16u^2\le2^u\le2^\ell$. Proposition~\ref{pke-from-three-xors:block:prop:layout} gives the noise system.

\emph{Step 5: security.} Let the data be $(s,\eps)$-hard, $(s'+1)Z^c\le s$ and $s''=s'+(8p+2)Z$. Then $s''+1\le(s'+1)Z^2$, as $16p\le Z$, so $(s''+1)Z^{c'}\le s$. By Theorem~\ref{pke-from-three-xors:identity:thm:shift}(b) the four pairs are $(s'',Z^{c'}\eps)$-invariant under shifts, and the quadratic generator of Step~3 is secure at $(s,\eps)$ because the generator family is. By Proposition~\ref{pke-from-three-xors:block:prop:layout}, with $s''\le s$ and $Z^{c'}\eps$ in place of $s$ and $\eps$, the noise system is $(s',2Z^{c'}\eps)$-secure, and by Lemma~\ref{pke-from-three-xors:block:lem:gen}(b) the map $G$ is $(s,\eps)$-pseudorandom.
\end{proof}

\subsection{The two claims}\label{pke-from-three-xors:statements}

The first claim is the security of the quadratic generator from Step~3. This generator has $h=|\qdTy|$ products and $2h+1$ codes, where each code is the sum of the spaces $\Bl(w(\blc))$ over the components of one role. By (Large windows), these codes are all $(\ell,10\ell)$-spanned.

The second claim consists of the conditions (Range), (Bias), (Absorption) and (Translation) of this noise system. Its two polynomials are the noises~\eqref{pke-from-three-xors:block:eq:block} of the pairs $(\blA_1,\blB_1)$ and $(\blA_2,\blB_2)$. Each has $25$ frames and $O(u(D+1))$ noise products. For the data the scheme uses (Definition~\ref{pke-from-three-xors:uniform:def:setting}), the code $U_\kappa$ containing these polynomials is also $(\ell,10\ell)$-spanned.
 The space $U=U_\kappa$ is the sum of the $\Bl(T)$ as $T$ ranges over the $\kappa$-basic sets, which all have at least $10\ell$ elements. Such a set is specified by a choice of one of three zones and at most $\kappa$ literals, so there are at most $2^\ell$ of these sets by Theorem~\ref{pke-from-three-xors:pads:thm:meets}(d).

By Theorem~\ref{pke-from-three-xors:block:thm:system}, both claims hold whenever the data are hard.

\section{The two-scale construction}\label{pke-from-three-xors:sec:uniform}
We specify public sampling, the two scales and the uniform algorithms. The security hypotheses are used only in the proof. In particular the sampler needs no access to the modular pads or to a distribution of hint instances.

\subsection{Sampling the public strings}\label{pke-from-three-xors:uniform:sec:draw}

The algorithms use four objects for which we gave only an existence proof by random choice: the set system, the reference labels, the list of points in Theorem~\ref{pke-from-three-xors:block:thm:texts}, and the string $\varpi$ in Theorem~\ref{pke-from-three-xors:obf:thm:io}. The public sampler draws and publishes them. The first two can be checked, so it draws those repeatedly.

\begin{lemma}[Sampling from a product]\label{pke-from-three-xors:uniform:lem:draw}
Let $\Omega=\Omega_1\times\dots\times\Omega_r$ be a product of $r\ge1$ nonempty sets with at most $s$ elements each, let $\mu\ge1$ and $b=3\mu r(\lg(rs)+2)$. There are maps $\undr_1,\dots,\undr_{3\mu}\colon\F^b\to\Omega$ such that for every set $\Omega'\subseteq\Omega$ with $|\Omega'|\ge|\Omega|/2$, all strings $\uny\in\F^b$ but a fraction $2^{-\mu}$ have $\undr_h(\uny)\in\Omega'$ for some $h$. The maps are computed from lists of the $\Omega_i$ in time polynomial in $b$ and the length of the lists.
\end{lemma}
\begin{proof}
Let $b'=\lg(rs)+2$, so $2^{b'}\ge2rs$. Split $\uny$ into $3\mu r$ pieces of $b'$ bits, read them as numbers $v_{h,i}<2^{b'}$, and let the $i$-th entry of $\undr_h(\uny)$ be the element of $\Omega_i$ with index $v_{h,i}\bmod|\Omega_i|$. Each element of $\Omega_i$ is the image of at least $2^{b'}/|\Omega_i|-1$ numbers, so it has probability at least $(1-\frac1{2r})/|\Omega_i|$. Hence each element of $\Omega$ has probability at least $(1-\frac1{2r})^r/|\Omega|\ge1/(2|\Omega|)$, and $\undr_h(\uny)\in\Omega'$ with probability at least $1/4$. The $3\mu$ samples are independent, and $(3/4)^3<1/2$.
\end{proof}

If membership in $\Omega'$ can be decided, we use \emph{rejection sampling} with a bounded number of attempts: we take the first $\undr_h(\uny)$ that lies in $\Omega'$ and \emph{reject} $\uny$ if there is none.

\subsection{Settings and scales}\label{pke-from-three-xors:uniform:sec:setting}

The depth bound $W$, separation factor $\omega=2^j$ and scale $z$ determine the parameters. Both $W$ and $j$ can grow in our application.

Let $n_R,n_V,\wt,\shdp$ be as in Definition~\ref{pke-from-three-xors:shift:def:num}, $\kappa$ as in Section~\ref{pke-from-three-xors:identity:sec:sig}, and $k_0$, $b_0$ and the signature $\idSig(u)$ as in Section~\ref{pke-from-three-xors:identity:sec:final}. Let $c$ be the constant of Theorem~\ref{pke-from-three-xors:block:thm:system}, and let $R$ and $E$ be the numbers of Section~\ref{pke-from-three-xors:pads:sec:tree} for this $\kappa$. Fix an absolute integer $c_0\ge34$ that is at least as large as all these numbers and as the absolute constants in the statements of earlier sections that are cited below. The symbols $B,E,R,U,W,p,c_0,c_1,c_2$, used differently in other sections, have the meaning given in this section.

\begin{definition}\label{pke-from-three-xors:uniform:def:setting}
From now on, a \emph{setting} is a pair $(W,j)$ of positive integers such that $\omega=2^j$ satisfies
\begin{equation}\label{pke-from-three-xors:uniform:eq:omega}
c_0^2(j+2)\le\omega,\qquad 4c_0^2(W+12)^2\le\omega .
\end{equation}
Put $U=\omega^E$, $D'=W+5$ and $D=2D'$. A \emph{scale} is an integer $z\ge c_0$. At the scale $z$ we put
\begin{gather*}
u=\omega z,\qquad\ell=\omega u,\qquad n=Uz,\qquad p=cu(D+1),\\
w=Wz,\qquad y=(W+1)z,\qquad g=c_0y,\qquad M=4^g-D-2 .
\end{gather*}
A \emph{system of scale $z$} is the set system on $X=[n]$ that Construction~\ref{pke-from-three-xors:pads:con:tree} gives for $\omega,z,n$, the signature $\idSig(u)$ and any choice of labels and columns. Its \emph{truncated trees} are the mask systems $\Tr_{d'}([\omega])$, $d'\le d_2$; they depend on the columns only. \emph{Data of scale $z$} consist of
\begin{itemize}[nosep]
\item the numbers $u,\ell,D,M$,
\item a $\kappa$-wise $10\ell$-intersecting system of scale $z$,
\item the set $J=[\omega]$,
\item an $n_R$-universal list of $b_0u$ labels (the reference labels),
\item the shape $(1,w,g,D')$, and
\item any injective maps for the generator family as in Construction~\ref{pke-from-three-xors:identity:con:sig}.
\end{itemize}
\end{definition}

These choices give us tables with $2^n=2^{Uz}$ entries. Names have $O(u)$ bits, so \emph{few} should be read as $2^{O(u)}$. The bias of the noise and its public set cost a factor $2^{O(p)}$, and thinness saves $2^{6\ell}$. The second condition in~\eqref{pke-from-three-xors:uniform:eq:omega} makes $p$ small enough compared with $\ell$ for the saving to outweigh the cost.

The constants in the bounds through Theorem~\ref{pke-from-three-xors:uniform:thm:engine} are independent of $W$ and $j$. Both parameters grow with the target security level in Section~\ref{sec:params}.

\begin{lemma}\label{pke-from-three-xors:uniform:lem:numbers}
In every setting and at every scale the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $c_0\le y$, $w+1\le y$, $10(w+6)\le u$ and $g\le u$.
\item $z\le u\le p$ and $c_0(p+3)\le\ell$.
\item The signature is $(\omega,u)$-small, and Theorem~\ref{pke-from-three-xors:pads:thm:meets} applies. In particular $24\,\ell\le n$, so $U\ge24\,\omega^2$, and there are at most $2^u$ nodes.
\item Data of scale $z$ are public data for $c$ \textup{(Definition~\ref{pke-from-three-xors:identity:def:data})}.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We have $c_0\le z$ and $c_0(W+6)\le\omega$.

(b) As $u\ge3$ and $D+2\le2(W+12)$, we have $p+3\le u(c(D+1)+1)\le2c_0(W+12)u$, and $2c_0^2(W+12)\le\omega$.

(c) As $u\ge c$, the signature is $(k_0,u)$-small by Theorem~\ref{pke-from-three-xors:block:thm:system}, and $k_0\le\omega$. Further $R(R+Ej+2)\le c_0^2(j+2)\le\omega$.

(d) We have $k_0u\le\ell$, $|J|\le2^u$, $M+D+2=2^{2g}$ and $c(D+1)\le2g\,c(D+1)\le4c_0^2(W+1)(W+12)z\le u$. The conditions on the system follow from Theorem~\ref{pke-from-three-xors:pads:thm:meets}. The total number of public bits, inputs and wires of a circuit pair of the given shape is $2^g(2^w+3)+5\cdot2^w$. This is at most $4^g-2^g\le M$, as $w+4\le g$ and $D+2\le2^g$.
\end{proof}

The construction makes only the following demands on a hard problem.

\begin{definition}\label{pke-from-three-xors:uniform:def:hyp}
Fix a setting. The hypothesis $\unH(z;L)$ at the scale $z$ and the level $L$ consists of three statements.
\begin{description}
\item[(Pads)] For every choice of the columns, all truncated trees of scale $z$ have pads of width $4\ell$ at level $L$.
\item[(Shallow)] There is an $(n,w,W;L)$-shallow generalized weak PRF.
\item[(Hint)] $\Hint$ is $(y,L)$-hard.
\end{description}
\end{definition}

The hypothesis $\unH(z;L)$ implies $\unH(z;L')$ for $L'\le L$. We keep track of levels with a general rule. If a hypothesis at $(s,\eps)$ implies a conclusion at $(s',2^{h}\eps)$ whenever $(s'+1)2^{h}\le s$, or whenever $s'+2^h\le s$, then the hypothesis at the level $L+h+1$ implies the conclusion at the level $L$.

Running the reductions of Section~\ref{pke-from-three-xors:sec:hint} and Part~\ref{part:generator} at these parameters proves the next lemma. Its conclusion is the hypothesis under which Theorem~\ref{pke-from-three-xors:block:thm:system} gives a secure noise system.

\begin{lemma}[Hardness of the data at one scale]\label{pke-from-three-xors:uniform:lem:laws}
There is an absolute constant $c_1$ such that all data of scale $z$ are $(2^L,2^{-L})$-hard if $L\ge n$ and $\unH(z;c_1L)$ holds.
\end{lemma}
\begin{proof}
Let $h=c_0^2n+2$ and $c_1=1+3(c_0^2+2)$. Then $\unH(z;L+3h)$ and $\unH(z;2L)$ hold. Let $\idVr=[2^u]$, $\hiJ=[2^{8u}]$ and $Z_0=2^{c_0n}$; a loss of $Z_0^{c_0}$ lowers the level by less than $h$. The side conditions on the parameters follow from Lemma~\ref{pke-from-three-xors:uniform:lem:numbers}. The clause on pads in Definition~\ref{pke-from-three-xors:identity:def:data} follows from (Pads).

\emph{Circuit pair.} Apply Proposition~\ref{pke-from-three-xors:hint:prop:circuits} with one key per label and depth $W$; we have $c_0y=g\le u\le n\le L$.

\emph{Labels and gates.} Let $f$ be the shallow generalized weak PRF at level $L+3h$. Its keys, evaluation points and ABP have size at most $2^w\le2^y$, it has $2^{4n+3}$ addresses, and $c_0y\le u$. Proposition~\ref{pke-from-three-xors:hint:prop:labels} gives a map $\varphi$ with $2^u$ public bits, hidden bits $\idVr$ and ABPs of size $8\cdot2^w+29$ whose generalized hint problem is hard at level $L+2h$. By Corollary~\ref{pke-from-three-xors:hint:cor:carry}, for every set of at most $2^n$ items a gate system on $\hiJ$ implements all windows and pairs for $\varphi$, with size $Z_0$ and at level $L+2h$.

\emph{Row schemes.} A truncated tree has at most $2^{2u}$ pairs of a node and an element of $J$. So in Definition~\ref{pke-from-three-xors:rows:def:G} we have $|\rwIt|\le2^{4u}$ and $|\rwUni|<2^{13u}\le2^n$. By Theorem~\ref{pke-from-three-xors:rows:thm:rows} the row schemes are secure for $2^{4\ell}$ rows at level $L+h$.

\emph{Generator family.} There are fewer than $2^{4u}$ literals (Lemma~\ref{pke-from-three-xors:pads:lem:system}(d)), so Construction~\ref{pke-from-three-xors:identity:con:sig} gives a skeleton, with at most $2^u$ chunks and $\qdlen\le k_0$. It is secure at $Z_0$ and the level $L+h$ (Definition~\ref{pke-from-three-xors:quad:def:skeleton}): the powers of $|\mathcal H|$ in (Skel-rows) and (Skel-size) are at most $2^{k_0u}\le2^\ell$, and there are at most $2^{6u+1}\le2^n$ items in (Skel-hint). Apply Theorem~\ref{pke-from-three-xors:quad:thm:cut}(b).
\end{proof}

\subsection{What the algorithms compute}\label{pke-from-three-xors:uniform:sec:explicit}

Before the scheme can draw its noise, it needs the list of windows of every space, including the spaces of the aggregates. Despite the many pages spent defining them, these lists are easy to compute. We have time polynomial in the length of a table, and in that time we can try all candidates. Most importantly, the lists never depend on the contents of the circuit and the pads in the reduction, only on their sizes.

 An \emph{input} consists of a setting, a scale, labels and columns, and a list of $b_0u$ labels; it has $2^{O(n)}$ bits. The $O(\cdot)$ notation in this subsection hides only absolute constants.

\begin{definition}\label{pke-from-three-xors:uniform:def:explicit}
Fix a class of inputs. A finite set of strings that is defined for every input in the class is \emph{explicit} if one algorithm lists its elements in time $2^{O(n)}$. A map or a relation is explicit if its graph is, and a family of sets $(A_i)_{i\in I}$ is explicit if $I$ and the set of the pairs $(i,\alpha)$ with $\alpha\in A_i$ are. A family of spaces is explicit if it has the form $(\Sp A_i)_{i\in I}$ for an explicit family of sets $A_i$ of windows.
\end{definition}

\begin{lemma}\label{pke-from-three-xors:uniform:lem:explicit}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item The following are explicit: sets that do not depend on the input; $X$, $\F^X$ and the set of all subsets of $X$, with membership; the numbers up to $2^{O(n)}$, with order and arithmetic; the numbers of Definition~\ref{pke-from-three-xors:uniform:def:setting}; the labels and the columns.
\item Products, disjoint unions and images of explicit sets and unions of explicit families are explicit. So is a relation on explicit sets that one algorithm decides in time $2^{O(n)}$, such as equality or the relation between a list, its length and its entries. So is the subset of an explicit set that is defined by a fixed formula, built from explicit relations by connectives and by quantifiers over explicit sets.
\item If the family $(A_i)_i$ and the number $r$ are explicit and $(|A_i|+2)^r\le2^{O(n)}$ for all $i$, then the lists and the sets of at most $r$ elements of $A_i$ form explicit families. The condition holds if $r$ is an absolute constant.
\item The reflexive and transitive closure of an explicit relation on an explicit set is explicit.
\item If $(A_i)_i$ and $(A'_i)_i$ are explicit and $|A_i|\le|A'_i|$ for all $i$, then some family of injective maps $A_i\to A'_i$ is explicit. In particular, an explicit family of nonempty sets has an explicit choice of one element from each set.
\item Bases of the members of an explicit family of spaces are computed in time $2^{O(n)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a)--(d) Enumerate all candidates. (e) Sort both lists and match positions. (f) The space $\Bl(T)$ is spanned by the indicators of the subcubes in which all coordinates outside $T$ are fixed. Use Gaussian elimination.
\end{proof}

The constant in the exponent increases every time the lemma is applied. An object obtained by applying the lemma repeatedly is therefore explicit if the number of applications is bounded by an absolute constant. In particular, a recursion is allowed if its depth is bounded by an absolute constant.

\begin{proposition}\label{pke-from-three-xors:uniform:prop:public}\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all inputs, the system of scale $z$ with its filtration, its literals, its names and the terms of at most $c_0$ literals, with their sets, are explicit. It can be decided in time $2^{O(n)}$ whether the system is $\kappa$-wise $10\ell$-intersecting and whether the list of labels is $n_R$-universal.
\item For the inputs that pass both checks in \textup{(a)}, the maps for the generator family and the free choices in Theorem~\ref{pke-from-three-xors:block:thm:system} can be fixed such that the set $H$, a basis of $U_\kappa$, the circuits of the noise system and the ABPs of $G$ are computed in time $2^{O(n)}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) The sizes of the segments and the numbers of columns are given by a recursion whose depth is an absolute constant, and they are at most $n$. A step is a segment with a set of columns, so the steps are found among $R\,2^n$ candidates, and a node is a list of at most $R$ steps. The signature consists of constants, chunks and pairs of a constant and a chunk, and a name is a list of $k_0$ chunks. The sets $\pi(\nu)$, $\bel(\nu)$, $\low(b)$ and the sets of literals, names and terms are defined by fixed formulas. Both checks quantify over terms of at most $c_0$ literals.

(b) By Proposition~\ref{pke-from-three-xors:block:prop:layout} and Lemmas~\ref{pke-from-three-xors:block:lem:gen} and~\ref{pke-from-three-xors:uniform:lem:explicit}(f) it suffices to show that the following are explicit:
\begin{itemize}[nosep]
\item the set $H$;
\item the noise products of the four noise designs, with the frames and helper frames of their noise factors;
\item the windows that define the spaces of their tables and the spaces $\Sigma,\Gamma$ (these are the lists for which condition (Spanned) of Proposition~\ref{pke-from-three-xors:block:prop:layout} is proved);
\item the space $U_\kappa$;
\item the roles and windows of one quadratic generator in the generator family;
\item the four families of spaces of aggregates.
\end{itemize}
Table~\ref{pke-from-three-xors:uniform:tab:public} lists these objects together with those on which they depend. The constructions in the upper part of the table turn given index sets, windows and names into new index sets and windows. Each row below the upper part uses only these constructions, earlier rows, the shape of the circuit pair, the numbers in Theorem~\ref{pke-from-three-xors:identity:thm:shift} and its proof, and objects that do not depend on the input, such as tracks, types, colored classes, formats and the maps $\shkd$. The rows of the lower part are formed for each of the four ordered pairs of noise designs.

For the generator family we take the maps named in Theorem~\ref{pke-from-three-xors:quad:thm:cut}(c) and apply it to each of the $2^{O(n)}$ triples of a source, a name and a cut. For the noise designs we take intervals of numbers as index sets and apply Lemma~\ref{pke-from-three-xors:noise:lem:count}(f), whose hypotheses are checked in the proof of Theorem~\ref{pke-from-three-xors:identity:thm:shift}. Both running times are polynomial in $2^{O(u)}$ and the length of the data, hence $2^{O(n)}$.

In the other rows an index set is a set of tuples that is defined by a fixed formula, a window is a Boolean combination of earlier sets, and a space is spanned by the tables that are blind to one of the windows of an index set. Three facts make Lemma~\ref{pke-from-three-xors:uniform:lem:explicit} applicable.

\emph{Lengths.} The lengths of tuples are bounded by an absolute constant, and recursions run over the filtration of the set system, over the passes, or along paths of length at most $\shdp$ (Lemma~\ref{pke-from-three-xors:shift:lem:root}(a)), so their depth is bounded by an absolute constant. Levels of track-level pairs and wires are numbers below $2^u$, and an $n_V$-junta is given by at most $n_V$ positions and $2^{n_V}$ bits. There are three exceptions.
\begin{itemize}[nosep]
\item The bit strings along which boxes are opened and vertices are renamed have $O(u)$ bits; a window or cut that is indexed by such a string is given by a formula in its length and in the names that are attached to the string, to its longest proper prefix and to its extensions by one bit; no recursion along the string is needed.
\item The set of the wires that are reachable from a wire is a transitive closure.
\item The stacks of a program are lists of $O(D)$ elements of the union of two such closures, and the bound in Lemma~\ref{pke-from-three-xors:uniform:lem:explicit}(c) follows, up to a square, from the count for the noise factors in the proof of Theorem~\ref{pke-from-three-xors:identity:thm:shift}; this is where $(M+D+2)^{c(D+1)}\le2^u$ is used.
\end{itemize}

\emph{Choices.} The remaining choices are injective maps into sets of names, strings, numbers or points, a term as in (Gen-large) of Definition~\ref{pke-from-three-xors:quad:def:cut} for each window of the generator family, and some individual names. Theorem~\ref{pke-from-three-xors:block:thm:system} holds for all such choices, and Lemma~\ref{pke-from-three-xors:uniform:lem:explicit}(e) provides them. There is no circularity: in the order of the table, the domain of each injective map is defined by earlier choices only. For the naming in the reduction of Section~\ref{pke-from-three-xors:sec:shift} this is ensured by the raw objects. For the noise factors see Lemma~\ref{pke-from-three-xors:lanes:lem:count}(b), and note that the index sets in Construction~\ref{pke-from-three-xors:rows:con:stage} depend neither on names nor on windows. The inequalities between the sizes of domains and ranges are those in the proof of Theorem~\ref{pke-from-three-xors:identity:thm:shift}.

\emph{Hidden data.} No row of the table depends on keys or factors of pads, the map $\varphi$, programs of gate systems, ranks of gate systems other than the rank fixed after Definition~\ref{pke-from-three-xors:quad:def:skeleton}, realizations of gadgets (Definition~\ref{pke-from-three-xors:shift:def:real}), categories, data of unknown terms, or the coefficients of the circuit pair (Theorems~\ref{pke-from-three-xors:quad:thm:cut}(c) and~\ref{pke-from-three-xors:identity:thm:shift}(c)). The shape of the circuit pair is determined by $w,g,D'$.
\end{proof}

\begin{table}[ht]
\centering\small
\begin{tabular}{>{\raggedright}p{0.50\textwidth}>{\raggedright}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}}\toprule
index sets and windows of&defined in&choices\\\midrule
truncated trees and their row schemes&\ref{pke-from-three-xors:pads:def:pad}, \ref{pke-from-three-xors:rows:def:G}, \ref{pke-from-three-xors:rows:def:data}&\\
shares, posts and aggregates of a sharing along the filtration&\ref{pke-from-three-xors:rows:con:reset}, \ref{pke-from-three-xors:rows:con:step}, \ref{pke-from-three-xors:rows:con:stage}, \ref{pke-from-three-xors:rows:def:fall}&names for each stage\\
families of unknown terms; targets; posts, aggregates and new factors of plans and of openings along strings&\ref{pke-from-three-xors:quad:def:board}, \ref{pke-from-three-xors:quad:def:debt}, \ref{pke-from-three-xors:quad:def:target}, \ref{pke-from-three-xors:quad:def:plan}, \ref{pke-from-three-xors:quad:def:rename}&\\
vertices of bounded depth in a forest; origins and buckets of renamings and normal forms&\ref{pke-from-three-xors:forest:def:forest}, \ref{pke-from-three-xors:forest:def:rensets}, \ref{pke-from-three-xors:forest:def:ren}, \ref{pke-from-three-xors:forest:def:norm}&\\
symbols, shares, pieces and aggregates of a symbolic sharing&\ref{pke-from-three-xors:forest:def:stair}, \ref{pke-from-three-xors:forest:con:mask}, \ref{pke-from-three-xors:forest:con:stair}&\\\midrule
the configuration and all codes; grids of term width $\wt$, their operations and shapes&\ref{pke-from-three-xors:identity:con:sig}, \ref{pke-from-three-xors:noise:def:grid}--\ref{pke-from-three-xors:noise:def:shape}&\\
the generator family, for all sources, names and cuts&\ref{pke-from-three-xors:identity:con:sig}, \ref{pke-from-three-xors:quad:thm:cut}&maps for the skeleton; a term in each window\\
$H$, base data, $\Sigma$, $\Gamma$, $U_\kappa$; the quadratic generator that gives both the coins and the pseudorandom generator&\ref{pke-from-three-xors:noise:def:base}, proof of~\ref{pke-from-three-xors:block:thm:system}&a name; $N+1$ points\\
the four noise designs&\ref{pke-from-three-xors:noise:con:system}&index sets; $\enc_1,\enc_2,\enc_3$\\\midrule
node pairs and input names&start of~\ref{pke-from-three-xors:sec:lanes}, \ref{pke-from-three-xors:lanes:def:data} (Input names)&$\shinp$\\
track-level pairs, classes of depth at most $\shdp$, formats, holders, $n_V$-juntas; wires of the decryption circuit and their inputs&\ref{pke-from-three-xors:shift:def:storey}--\ref{pke-from-three-xors:shift:con:slot}&\\
batches, unknowns, leaves, wires, edges; raw bins, plantings, terminals, headers, unknown terms and roots&\ref{pke-from-three-xors:shift:def:use}--\ref{pke-from-three-xors:shift:def:raw}&naming (\ref{pke-from-three-xors:shift:def:naming})\\
windows, tags and valid objects of the reduction&\ref{pke-from-three-xors:shift:def:win}--\ref{pke-from-three-xors:shift:def:valid}&\\
factor data, programs and stacks&\ref{pke-from-three-xors:lanes:def:wires}, \ref{pke-from-three-xors:shift:lem:out}, \ref{pke-from-three-xors:shift:con:lanes}, \ref{pke-from-three-xors:lanes:def:program}&edge numbering (\ref{pke-from-three-xors:lanes:def:names})\\
sites, names, boxes, links, unknown terms and gadgets of the noise factors&\ref{pke-from-three-xors:lanes:def:names}, \ref{pke-from-three-xors:lanes:def:debts}, \ref{pke-from-three-xors:lanes:con:gadgets}&factor naming (\ref{pke-from-three-xors:lanes:def:naming})\\
the spaces of the aggregates&\ref{pke-from-three-xors:lanes:def:tables}, \ref{pke-from-three-xors:shift:con:norm}--\ref{pke-from-three-xors:shift:con:rest}, \ref{pke-from-three-xors:shift:def:letters}&\\\bottomrule
\end{tabular}
\caption{The objects from which the noise system is computed.}\label{pke-from-three-xors:uniform:tab:public}
\end{table}

Everything is now in place for drawing a noise system and a generator from a public random string.

\begin{proposition}[Construction at one scale]\label{pke-from-three-xors:uniform:prop:scale}
There are an absolute constant $c_2$ and an algorithm with the following properties. Its input is a setting, a scale $z$, a number $\mu\ge1$ and a string $\uny$ of $\mu\,2^n$ bits, and it runs in time polynomial in $\mu\,2^n$. It rejects at most a fraction $2^{1-\mu}$ of the strings $\uny$. For every other $\uny$ it outputs
\begin{enumerate}[label=\textup{(\roman*)}]
\item the set $H$, a basis of the space $U_\kappa$ and the circuits of a noise system on $[n]$ with parameters $(p,2^{n-8\ell},2^{2\ell},2^{3n})$, and
\item ABPs of size $c_0$ for a map $G\colon\F^N\to\F^{N+1}$ with $N\le2^{n-1}$.
\end{enumerate}
If $L\ge n$ and $\unH(z;c_2L)$ holds, then for every $\uny$ that is not rejected the noise system is secure and $G$ is pseudorandom at level $L$.
\end{proposition}
\begin{proof}
A label is a tuple of at most $2^{4u}$ entries, each from a set with at most $\omega$ elements, because the signature is $(\omega,u)$-small and $2\le\omega\le2^u$. A coordinate has one column for each of the at most $2^u$ nodes, from a set with at most $n$ elements. So the set of all choices of labels and columns and the set of all lists of $b_0u\le n$ labels are products of at most $r=n2^{5u}$ sets with at most $n$ elements, and $3r(\lg(rn)+2)\le3n^22^{5u}\le2^{n-1}$, as $24u\le n$ and $n\ge10^3$.

Use prefixes of the two halves of $\uny$ for rejection sampling (Lemma~\ref{pke-from-three-xors:uniform:lem:draw}): labels and columns are accepted if the system is $\kappa$-wise $10\ell$-intersecting, and a list of labels is accepted if it is $n_R$-universal. At least half of the elements of each product are accepted, by Theorem~\ref{pke-from-three-xors:pads:thm:meets}(c) and by Lemma~\ref{pke-from-three-xors:noise:lem:ids}(a) with $m=k_0$ and $\gamma=4$ (Section~\ref{pke-from-three-xors:identity:sec:final}). Both checks run in time $2^{O(n)}$ by Proposition~\ref{pke-from-three-xors:uniform:prop:public}(a).

If $\uny$ is not rejected, Proposition~\ref{pke-from-three-xors:uniform:prop:public}(b) extends the accepted objects to data of scale $z$ and outputs the objects of Theorem~\ref{pke-from-three-xors:block:thm:system}. Let $c_2=c_1(c_0+2)$. By Lemma~\ref{pke-from-three-xors:uniform:lem:laws} the data are hard at the level $(c_0+2)L\ge L+c_0n+1$, and the reduction in that theorem loses a factor $2^{cn}$.
\end{proof}

\subsection{The general construction}\label{pke-from-three-xors:uniform:sec:engine}

One scale cannot meet all our needs. The obfuscated programs contain seeds of the generator, and compression has to save a large power of their size. At the larger scale $z=Um$, a table has $2^{Uz}$ entries, the saving is only $2^{O(\ell)}$, and the seed length bound is half a table. We use a generator at the smaller scale $m$, where a whole table has only $2^z$ entries. This subsection uses $N$ and $B$ for lengths of strings and $t$ for the size of a circuit.

Fix a setting and let $m\ge c_0$. Then both $m$ and $Um$ are scales. Let $n_1=U^2m$ be the number of coordinates at the scale $Um$, and let $\unH^*(m;L)$ be the statement that $\unH(m;L)$ and $\unH(Um;L)$ hold.

\begin{theorem}[General construction]\label{pke-from-three-xors:uniform:thm:engine}
There are absolute constants $a_0,a$ such that for every setting, $m\ge c_0$ and $l,t\le2^m$, one algorithm given $W,j,m,l,t$ computes the following obfuscator and evaluator in time polynomial in $2^{n_1}$. The coins, public string and obfuscation each have $2^{a_0n_1}$ bits.

There are obfuscators $\Obf_\uny$ for $(l,t)$, indexed by a common random string $\uny$, and a set $\unG$ that contains all strings but a fraction $2^{-2^m}$. For $\uny\in\unG$ the obfuscator $\Obf_\uny$ is perfectly correct, and it is $(2^\beta,2^{l-\beta})$-secure for every $\beta$ such that $\unH^*(m;a(\beta+n_1))$ holds.
\end{theorem}
\begin{proof}
Let $\mu=2^m+4$. The symbols $u,\ell,n,p$ denote the parameters of the large scale $z=Um$, so $n=n_1$. As $24\le U\le z$ and $m\ge c_0$, we have
\begin{equation}\label{pke-from-three-xors:uniform:eq:small}
5n\le5z^2\le2^z,\qquad \mu+c_0+2\le2^{m+1}\le2^{z-1}.
\end{equation}
We sample a string $\uny=(\uny_1,\uny_2,\mathbf x,\uny_4)$.

\emph{The noise system} is the output (i) of Proposition~\ref{pke-from-three-xors:uniform:prop:scale} at the scale $z$ for $\mu$ and $\uny_1$.

\emph{The generator.} Let $G_0$ be the output (ii) at the scale $m$ for $\mu$ and $\uny_2$. This scale has $Um=z$ coordinates, so the seed of $G_0$ has at most $2^{z-1}$ bits. Let $G(\sigma,\sigma')=(\sigma',G_0(\sigma))$ with $\sigma'\in\F^{\mu}$. Then $G$ stretches $N$ bits by one bit, where $\mu\le N$ and $N+c_0\le2^z$; it has ABPs of size $c_0$; and it is $(S,\eps)$-pseudorandom if $G_0$ is (fix $\sigma'$).

\emph{The compression scheme.} Apply Theorem~\ref{pke-from-three-xors:block:thm:texts} with $J=\mu$, $J'=\ell$ and the list $\mathbf x$ of $M_1=2\mu\Delta2^{n-8\ell}$ points, $\Delta=2^{p+1}$. By~\eqref{pke-from-three-xors:uniform:eq:small} and Lemma~\ref{pke-from-three-xors:uniform:lem:numbers}(b), each of the numbers $2\mu$, $\ell$, $2^{33(p+1)}$ is at most $2^\ell$. So $M_1\le2^n$, and the compression scheme has sizes $(2^{4n}-1,\,2^{n-3\ell},\,2^{24n})$.

\emph{Obfuscation.} The compression scheme and $G$ form compression data (Definition~\ref{pke-from-three-xors:obf:def:data}) with $c_G=c_0$, $T=2^m$, $J=\mu$, $\nu=2^{-\ell}$ and with $4n$ and $5n$ for the numbers that are called $m$ and $l$ there. Their written form is the one that is computed from $\uny_1,\uny_2,\mathbf x$ below. Let $k_1\le c_0$ be the number $k$ of Theorem~\ref{pke-from-three-xors:obf:thm:io}. By~\eqref{pke-from-three-xors:uniform:eq:small}, $z\le p$ and Lemma~\ref{pke-from-three-xors:uniform:lem:numbers}(b),
\[Y=(5n+N+c_0+\Delta+T+\mu+2)^{k_1}\le(4\cdot2^z+2^{p+1})^{c_0}\le2^{c_0(p+3)}\le2^\ell .\]
Hence $Y\nu\le1$ and, as $3\ell\le n$ by Lemma~\ref{pke-from-three-xors:uniform:lem:numbers}(c), $Y(2^{4n}+2^{4n}2^{n-3\ell})\le2^{\ell+1}2^{5n-3\ell}\le2^{5n}$, so the data have margin $k_1$. Also $Q=(2^{5n}+2^{24n})^{k_1}\le B:=2^{25c_0n}$. Let $\uny_4$ have $B$ bits, and let the string $\varpi$ be its prefix of the required length. The theorem gives an obfuscator $\Obf_\uny$ with sizes at most $B$. We pad all lengths to $B$; if $\uny_1$ or $\uny_2$ is rejected, all maps are $0$.

\emph{Good strings.} Call $\uny$ \emph{good} if $\uny_1$ and $\uny_2$ are not rejected, $\mathbf x$ makes the compression scheme $(\Delta,2^{-\ell})$-correct, and $\varpi$ is good. Given that the earlier conditions hold, each condition fails for a fraction of at most $2^{1-\mu}$, $2^{1-\mu}$, $2^{-\mu}$, $2^{-\mu}$ respectively of the strings it concerns. So all $\uny$ but a fraction $6\cdot2^{-\mu}$ are good. This definition involves no security level and no hypothesis. For good $\uny$ the obfuscator is perfectly correct.

\emph{Final lengths.} The string $\uny$ has at most $2B$ bits. Set $a_0=26c_0$ and $B'=2^{a_0n}\ge3B$. Pad the coins, the common string and the obfuscation to $B'$ bits, ignoring excess input bits and appending zeros on output. Let $\unG$ consist of strings with good prefix. The fraction outside $\unG$ is at most $6\cdot 2^{-\mu}\le 2^{-2^m}$.

\emph{Security.} Let $a=100\,c_0c_2$, $L=2\beta+100\,c_0n$, and let $\unH^*(m;a(\beta+n))$ hold. Then $c_2L\le a(\beta+n)$ and $L\ge n\ge z$, so for good $\uny$ the noise system and $G$ are secure at level $L$. By Theorem~\ref{pke-from-three-xors:block:thm:texts}(b) the compression scheme is secure at level $L'=L-2n-1$.

We have $(2^\beta+1)Q\le2^{L'}$. Thus the advantage is at most $2^lQ\,2^{-L'}\le2^{l-\beta}$.

\emph{Running time.} Each map first recomputes the noise system, the generator and the circuits of the compression scheme from $\uny$ (Proposition~\ref{pke-from-three-xors:uniform:prop:scale}, Theorem~\ref{pke-from-three-xors:block:thm:texts}(c)) and then constructs and evaluates its circuit by part (d) of Theorem~\ref{pke-from-three-xors:obf:thm:io}. All running times are polynomial in $2^n$.
\end{proof}

\endgroup

\Needspace{17\baselineskip}
\section{A modular lookup with one pointer per bit}\label{app:modular}
Fix the parameters in~\eqref{eq:params} and~\eqref{eq:scales}.
In particular $q=2^\ell=d^8$ and $K=4(d+1)\ell-1$.
We write $\ell_{\rm win}=\omega^2 z$ for the window parameter
denoted by $\ell$ in Appendix~\ref{pke-from-three-xors:sec:uniform}.
In this appendix and the proof of the shared-table construction,
$T$ counts address blocks. It is local to these arguments.

Each key bit in~\eqref{eq:modpad} selects one of two residues.
In the garbling of Theorem~\ref{pke-from-worst-case-mcsp:thm:tied}
the proposed key can be shifted by an arbitrary mask. The decoder
must therefore work for every residue, even when the key is
incorrect. We prove an identity allowing a pointer $p_a$ of $f$
bits at each position. The row address is $Y$, and the bit we
want is
\begin{equation}\label{v:eq1}
D_q\left(\sum_{a=1}^K S_a(p_a,Y)\right), \qquad
 D_q(t)=\operatorname{MSB}((t+q/4)\bmod q).
\end{equation}

All sums inside $D_q$ are in $\mathbb Z_q$. We recover
the one-bit pointers by appending zeros and ignoring those bits
in the tables.

\begin{lemma}[Decoding a sum of lookups]\label{v:main}
Use the parameters of Section~\ref{v:size}. At either scale $z$,
let $z\le f\le 2N$. There are positive integers $T,\tau$ common
to all such $f$ for which the following holds.
Let $S_a$ be arbitrary residue tables on one $f$-bit pointer and all blocks. Split $Y$ into $T$ blocks of $f$ bits and write $Y_{-i}$ for all but the $i$-th block. There is a binary string $\zeta(p,Y)$, linear in the concatenated pointers $p$ for each fixed $Y$, of length at most $\tau f$, such that
\begin{equation}\label{v:eq2}
D_q\left(\sum_a S_a(p_a,Y)\right)
 =
 V(\zeta(p,Y),Y)
 \ \oplus\!
 \bigoplus_{\nu=1}^{2^{2z}}\prod_{i=1}^{T} h_{\nu,i}(p,Y_{-i}).
\end{equation}

The map $\zeta$ is fixed independently of the tables and depends only on the pointers and the blocks. The referee table $V$ can be computed from the tables with a nonuniform Boolean circuit of size
\[
\operatorname{poly}(K,q,\ell)\,2^{O((T+\tau+1)f)}.
\]

The factors $h$ can be fixed by a deterministic rule from the same tables. They need no circuit bound. A function indexed by $i$ that omits $Y_i$ will be called blind to block $i$. 
\end{lemma}

The proof has two steps. We first decompose the modular sum
into a referee value and one value per player, where each player
is missing one block. We then apply $D_q$ using the binomial
basis. This step enumerates the outputs of two groups of players
at a time. If each group has $T_0$ members, it costs $q^{2T_0}$
terms per call, independently of the number of pointers.
Section~\ref{v:size} shows that all calls together fit the bound
in~\eqref{v:eq2}.

\subsection{Binary exposure without coefficient factors}\label{v:expose}

Write $\mathbb F=\mathbb F_2$. For a bilinear map $B(x,y)$ on bit strings, a visible function can depend on $y$ and $w+B(x,y)$, where $w$ is arbitrary. A term of $y$-degree at most $r$ may have arbitrary coefficients in $(x,w)$. All binary polynomials are multilinearized on the Boolean cube.

We apply the rectangular map of Lemma~\ref{pke-from-three-xors:table:lem:mask}. Let $E$ be the absolute exponent of the two-scale construction and $C_{\rm dim}=100(4E+10)$. For a sufficiently large integer $s$, set
\[
b_0=C_{\rm dim}\lceil\log s\rceil,\quad
 R=2^{\lceil s/b_0\rceil\lceil\log s\rceil},\quad
 \gamma=2^{130 b_0(b_0+1)(\lceil\log s\rceil+1)},\quad
 C_0=2^{b_0}\gamma .
\]

For any long length $2\le L\le 2^s$ and short length at most $L/R$, in either orientation, there is a bilinear map with at most $C_0 L$ outputs for which every $x_i y^S$ with $|S|=\gamma$ is visible plus a term of $y$-degree at most $\gamma-1$.

\paragraph{Rectangular dimensions.} Take $p=\lceil(\log L)/b_0\rceil$ polynomial variables, $p_1=\lceil\log p\rceil$, $b'=b_0$, $b=b_0-p_1$, $N=2^{b'}$, $N_0=2^b$. Then $pN_0\le N$ and
\[
L\le N^p\le 2^{b_0}L,\qquad N_0^p=N^p2^{-pp_1}\ge L/R .
\]

Since $p_1\le\lceil\log s\rceil$ and $b\le b_0$, the exposure
degree $\Gamma$ of Lemma~\ref{pke-from-three-xors:table:lem:mask}
is at most $\gamma$. The output count is at most $\Gamma N^p\le C_0L$.
This proves the assertion in both orientations.

\paragraph{Removing coefficient factors.} Put $g=100\gamma$. We claim that for any $|S|\ge g|A|$,
\begin{equation}\label{v:eq3}
x^A y^S=\text{a visible function}
             +\text{a term of } y\text{-degree at most } (1-1/g)|S| .
\end{equation}

If $A$ is empty the product is visible. Otherwise partition $S$ into $\mu=\lfloor |S|/\gamma\rfloor$ sets $S_i$ of size $\gamma$ and a remainder $Z$. In particular $\mu\ge 50|A|$. Choose a binary linear code on $x|_A$ with $\mu$ output bits $L_i(x)$ and distance greater than $\mu/10$. For independent uniform rows the failure probability is at most $2^{|A|-\mu(1-H_2(1/10))}<1$, where $H_2(t)=-t\log t-(1-t)\log(1-t)$. Indeed for each nonzero input the codeword is uniform, and
$\sum_{j\le t\mu}\binom{\mu}{j}\le2^{\mu H_2(t)}$ for $0<t\le1/2$
by weighting the terms with $t^j(1-t)^{\mu-j}$. Put $e=\lfloor\mu/20\rfloor$. By linearity there are visible bits
\[
v_i=\alpha_i L_i(x)+\epsilon_i,\qquad
 \alpha_i=y^{S_i},\qquad \deg_y\epsilon_i\le\gamma-1 .
\]

Extend the value $x^A$ constantly to the radius-$e$ ball around each codeword and put zero elsewhere, giving a function $\widehat\phi$. These balls are disjoint. The decoder in Lemma~\ref{pke-from-three-xors:table:lem:dec} is
\[
\Theta(\alpha,v)=
 \bigoplus_{\xi\in\mathbb F^\mu}\widehat\phi(\xi)
 \prod_i\big(v_i+\alpha_i(\xi_i+1)\big).
\]

On expansion the coefficient for a set of error positions $I$ is the XOR of $\widehat\phi$ on words agreeing with the codeword outside $I$. It equals $x^A$ for $I=\varnothing$ and vanishes for $1\le |I|\le e$. Multiply the visible decoder by $y^Z$. Every surviving error term has degree at most $|S|-(e+1)\le(1-1/g)|S|$. This proves \eqref{v:eq3}, the $(g,0)$ property of Definition~\ref{pke-from-three-xors:table:def:mask}. In particular there is no residual coefficient in $x$ on the visible term.

\subsection{From binary rewrites to a modular sum}\label{v:ring}
\paragraph{A referee and a group of players.}

Put $G=3g$ and $k=10\ell(Gs+1)^2$. Here $k$ counts blocks within a team. Take $k$ blocks $y_i$ of $f$ bits and a pointer $x$ of length $L$. Use maps satisfying \eqref{v:eq3} in the two orientations
\[
B(x,y),\qquad B'(y_i,v),\qquad v=(x,w).
\]

Here $w$ has the length of $B$'s output, $kf\le L/R$, and $kf,|v|<2^s$. The second map has short side $f\le |v|/R$. For arbitrary masks $w,w_*=(w_i)_i$ define \emph{binary} strings
\[
\zeta=w+B(x,y),\qquad \zeta_i=w_i+B'(y_i,v).
\]

\begin{lemma}[Lifting to the residue ring]\label{v:lift}
For every function $F(x,y)$ into $\mathbb Z_{2^\ell}$ we have a pointwise identity for all the masks
\begin{equation}\label{v:eq4}
F(x,y)=C(y,\zeta,(\zeta_i)_i)+\sum_{i=1}^{k}P_i(v,w_*,y_{-i})
               \pmod {2^\ell}.
\end{equation}

The referee sees the arguments of $C$. Player $i$ sees exactly the arguments allowed to $P_i$.
\end{lemma}

\begin{proof} Work at current precision $h\le\ell$. Expand on the Boolean cube into terms $\psi\,y^S v^A$ with ring coefficients. Track a set $I$ of used players. The coefficient $\psi$ depends only on $(y_i,\zeta_i)_{i\in I}$ and is available to the referee and to every unused player. Indeed, player $j\notin I$ knows $v,w_*$ and every $y_i$ with $i\in I$, hence can reconstruct each needed $\zeta_i$. Initially $I$ is empty. If $S$ is empty give the term to any unused player. Otherwise, if $A$ is empty give it to the referee.

For the other terms first perform \emph{one} binary rewrite on the bare monomial $M=y^Sv^A$, keeping $\psi$ outside. We distinguish two cases according to which degree can be reduced.

\begin{enumerate}
\item For $|S|\ge G|A|$, substitute $w=\zeta+B(x,y)$. This produces products $\zeta^{E_0} x^{A'}y^{S'}$ with $|E_0|,|A'|\le|A|$ and $|S|\le|S'|\le|S|+|A|$. Apply \eqref{v:eq3} to $x^{A'}y^{S'}$. The visible part goes to the referee. In the rest reexpand $\zeta^{E_0}$ using $(v,y)$. The residual $y$-degree is at most $(1-1/g)|S|+2|A|\le(1-1/G)|S|$. Leave $I$ unchanged.
\item For $|S|<G|A|$, as long as $G^2$ unused players remain, some unused $i$ has $|S_i|\le |S|/G^2<|A|/g$, where $S_i$ is the portion in $y_i$. Apply \eqref{v:eq3} to $y_i^{S_i}v^A$ with mask $\zeta_i$. The visible arguments are $(v,\zeta_i+B'(y_i,v))=(v,w_i)$. After multiplying by $y^{S\setminus S_i}$ the visible part goes to player $i$. The residual $v$-degree is at most $(1-1/G)|A|$, the $y$-degree does not increase, and coefficients may now use $(y_i,\zeta_i)$. Add $i$ to $I$.
\end{enumerate}

To lift this step, write its exact binary identity as $M=\bigoplus_j M_j$. Use the individual bit representatives of the terminal pieces and residual products. Over the integers,
\[
M=\sum_j M_j+2\Delta,\qquad \Delta=(M-\sum_j M_j)/2 .
\]

In step 1, $\Delta$ is a function of $v,y$ because $\zeta=w+B(x,y)$. In step 2 it can additionally use $\zeta_i$, because $w_i=\zeta_i+B'(y_i,v)$. In particular it uses no other fresh mask. Expand $\Delta\bmod 2^{h-1}$ in multilinear monomials of $v,y$ with the allowed extra argument as a coefficient parameter. This expansion exists over any ring by inclusion-exclusion. Multiply through by $\psi$. Reduce $\psi$ modulo $2^{h-1}$ in the correction. Continue with the ordinary residual products at precision $h$ and the correction at precision $h-1$, with the factor 2 outside. At $h=1$ the correction vanishes. This order of operations keeps the coefficient invariant even when the precision drops and both degrees reset.

Along a branch at fixed precision, $Gs$ decreases of the first kind force the $y$-degree to zero since $(1-1/G)^{Gs}2^s<1$. Likewise $Gs$ consecutive decreases of the second kind force the $v$-degree to zero. Including a possible correction step uses at most $(Gs+1)^2$ new players in one precision segment. There are at most $\ell$ segments per branch. The choice of $k$ leaves more than $G^2$ unused players at every nonterminal step. Collect all terminal functions in the ring to give \eqref{v:eq4}. \end{proof}

\paragraph{Merging many lists.}

To share a digest among several lists we use affine functions of the list index. In one group index $2^a$ lists $x_c$ by $c\in\mathbb F^a$ and give each a team $y_c$ of $k$ blocks. Define
\[
\zeta^\circ=\sum_c B(x_c,y_c),\qquad w^c=\sum_{b\ne c}B(x_b,y_b)
\]

over $\mathbb F$. Put
$\beta_{cc,i}=B'(y_{c,i},(x_c,0))$ and
$\beta_{cb,i}=B'(y_{c,i},(0,B(x_b,y_b)))$ for $b\ne c$.
Choose affine $\theta_{cb}$ equal to one at $c$ and, for $b\ne c$, zero at $b$. Use $\theta_{cc}=1$. For $b\ne c$ take a coordinate on which $b,c$ differ and complement it if needed. Store $\zeta^\circ$ and the $a+1$ coefficient strings of each affine function
\[
\zeta_i(t)=\sum_{c,b}\theta_{cb}(t)\beta_{cb,i}.
\]

At $t=c$, removing $B'(y_{c,i},(x_c,w^c))$ leaves a mask involving no block of team $c$. Indeed the terms with first index $c$ cancel and those with second index $c$ alone have coefficient zero. Also $w^c$ omits this team. Thus for an arbitrary table of $(x_c,Y)$ we can fix all the other teams, apply \eqref{v:eq4}, and substitute these masks. The referee sees just the stored digest and $Y$, and each player term is blind to its own block. The entire digest is binary linear in the lists at fixed $Y$.

Start at padded length $L_0=Rkf$ per list. Since the maps output at most $C_0L$ and $C_0(1+C_0)L$ bits, pad the output length at each level to $C_1L$ with
\[
C_1=(1+k(a+1))(1+C_0)^2 .
\]

Use $H=\lceil(\log K)/a\rceil$ levels, padding the last group of each level by zero lists. Reuse the same $2^ak$ blocks across every group on a level and use disjoint blocks at different levels. The earlier digest substituted as a new pointer depends only on earlier blocks. Consequently blind summands on a new level stay blind after substitution. Earlier blind summands are already final. For a table on one original list, apply this argument along its path to the root, treating all blocks outside the current level as parameters. Sum the resulting decompositions for the different lists.

We have thus shown, with $T_0=Hk2^a$ blocks and $\tau_0=Rk C_1^H$, that the same digest $\zeta^{*}$ of length $\tau_0 f$ suffices for every collection of one-list tables, with the following decomposition in $\mathbb Z_q$.
\begin{equation}\label{v:eq5}
\sum_{a'=1}^K S_{a'}(p_{a'},Y)
 =C(\zeta^{*}(p,Y),Y)+\sum_{i=1}^{T_0} P_i(p,Y_{-i}).
\end{equation}

For this argument $L_r=C_1^r L_0$ and $(1+C_0)L_r$ must fit below $2^s$ at each use. Section~\ref{v:size} checks this.

\paragraph{Cost of the referee.} For each original list, fix an entire decomposition for each indicator of a single input $(p_{a'},Y)$ and extend by $\mathbb Z_q$-linearity. This works over the ring because these point indicators form a free basis. For one list the referee matrix has at most $2^{(1+T_0)f}$ input columns and $2^{(\tau_0+T_0)f}$ output rows. Hardwire just these entries and use polynomial-size modular arithmetic per entry. This avoids ever constructing a table indexed by all $K$ pointers. The decomposition may also be used with external parameters, by doing the same operation slice by slice.

\subsection{Decoding the modular sum}\label{v:decode}
\begin{proof}[Proof of Lemma~\ref{v:main} given the size estimates]

Reserve $\ell+1$ disjoint teams of $T_0$ blocks each, numbered $0,\ldots,\ell$. Use \eqref{v:eq5} with the same maps on each one. The total block count and the digest multiplier are
\[
T=(\ell+1)T_0,\qquad \tau=(\ell+1)\tau_0 .
\]

Write $g_*=\sum_a S_a$ in $\mathbb Z_q$. Team zero gives $g_*=V_0+\eta$, where $V_0$ depends just on $Y$ and the team-zero digest, and $\eta$ is a sum of $T_0$ blind functions on team zero.

For $0\le k'<q$ put $B_{k'}(t)=\binom{t\bmod q}{k'}\bmod 2$. These bits form a basis for unary binary functions on the residues, by triangularity with diagonal one. The identity $(1+X)^q=1+X^q$ over $\mathbb F$ makes exponentiation by $1+X$ periodic modulo $X^q$ with period $q$. Hence for sums modulo $q$,
\begin{equation}\label{v:eq6}
B_{k'}(A+B)=\bigoplus_{i=0}^{k'} B_i(A)B_{k'-i}(B).
\end{equation}

Expand $D_q(V_0+\eta)$ in this basis in $\eta$. Coefficients are referee bits. The following operation halves the maximum remaining index in every round.

Take a term $\sigma B_{k'}(\eta)$ with $k'>0$, where $\sigma$ may depend on $Y$ and the digests of previous teams. For the next fresh team apply \eqref{v:eq5} to $\sigma S_a$ with $\sigma$ embedded as a bit in $\mathbb Z_q$. Treat previous digest values as formal parameters and let $\sigma$ vary with $Y$ inside each table. After substitution the old digests do not depend on any block in the fresh team, so this gives
\[
\sigma g_*=C+\beta_*,\qquad z_*=C-\sigma V_0,\qquad
 \beta_*=\sigma\eta-z_* .
\]

Here $\beta_*$ is a sum of $T_0$ functions, each blind to the corresponding fresh block. The referee can compute $z_*$. Split the right side of \eqref{v:eq6} into $F(A,B)$ for indices $i\le\lfloor k'/2\rfloor$ and $J(A,B)$ for the rest. The identity used for the round is
\begin{equation}\label{v:eq7}
\begin{aligned}
 \sigma B_{k'}(\eta)
  ={}&F(\eta-\beta_*,\beta_*)\\
     &\oplus(1-\sigma) F(\eta+z_*,-z_*)\\
     &\oplus\sigma J(z_*,\eta-z_*).
\end{aligned}
\end{equation}

For $\sigma=0$ the two $F$ terms cancel. For $\sigma=1$ the argument pair on the first line is $(z_*,\eta-z_*)$ and \eqref{v:eq6} applies. In the second line only the first argument contains $\eta$ and in the third line only the second argument contains it. Expanding by \eqref{v:eq6} gives indices at most $\lfloor k'/2\rfloor$ in both cases.

For the first line enumerate the values of the $T_0$ summands of $\eta$ and the $T_0$ summands of $\beta_*$. Retain the tuples on which $F$ is one. For each such tuple take the product of the corresponding equality indicators, one for each omitted block, filling every unused position by one. This is a sum of at most $q^{2T_0}$ products of blind functions. There is no external coefficient on this line of \eqref{v:eq7}. The indicators can include earlier digests in a fresh-team factor, since these omit the entire fresh team.

At each round collect equal indices by XOR. There are at most $q$ calls in a round, and all calls can use the same fresh team since their input coefficients use only previous digests. After $\ell$ rounds only the constant index remains. Take $\zeta$ to be the concatenation of the team digests. Each of them is linear in $p$ for fixed blocks, by the construction in Section~\ref{v:ring}. This gives \eqref{v:eq2} with at most $\ell q\,q^{2T_0}$ products, padded by zeros. The referee operations on the basis coefficients cost $\operatorname{poly}(q,\ell)$ per entry by triangular inversion or \eqref{v:eq6}. The only other operations are the referee matrices of \eqref{v:eq5}, repeated over the earlier digest values and the outside blocks. There are at most $2^{(\tau+T)f}$ choices of the parameters and outside blocks for each call. The referee matrix on the fresh team also has size at most $2^{O((\tau+T+1)f)}$ per list. The tables of all previously computed coefficients are reused as circuit wires. Consequently the cost adds over the $\ell q$ calls, giving the stated circuit size for $V$. Fixing the indicator decompositions and the order of the enumeration once and for all makes the $h$'s deterministic functions of the ordered input tables.

\end{proof}
\subsection{Parameters for the two scales}\label{v:size}

Recall $D=\log d$, $r_0=\lceil\log D\rceil$, $P=Dr_0^3$
and $j,\omega,U,m_0,n_1,W$ from~\eqref{eq:params}.
Use both scales in~\eqref{eq:scales}. For the merging procedure
take
\[
 a=\lceil P^{1/4}\rceil,\qquad s=(4E+10)j,
 \qquad H=\lceil(\log K)/a\rceil.
\]
Here $a$ counts bits of a list index. The inequalities
$c_0^2(j+2)\le\omega$ and $4c_0^2(W+12)^2\le\omega$
in Definition~\ref{pke-from-three-xors:uniform:def:setting}
hold for large enough $d$ since $W=O(D)$.

For the parameters of Sections~\ref{v:expose}--\ref{v:decode},
\[
\begin{aligned}
 \log R &\le s/C_{\rm dim}+\lceil\log s\rceil=j/100+O(r_0),\\
 \log C_0,\ \log k,\ \log C_1 &= O(r_0^3),\qquad H=O(D/a),\\
 \log \tau&\le j/100+o(j),\qquad \log T=O(a).
\end{aligned}
\]

Indeed $H\log C_1=O(Dr_0^3/a)=O(P^{3/4})=o(j)$, $(\log T)^3=O(P^{3/4})=o(j)$ and $\ell=8D$. For every $z\le f\le 2N$, $\log f\le 1+4Ej$. Even the largest padded list has length at most $\tau f$, and $\log((1+C_0)\tau f)\le (4E+1)j<s$. This verifies the map dimensions. Moreover
\[
\log(\ell q\,q^{2T_0})=\log\ell+(1+2T_0)\ell=o(z).
\]

Thus \eqref{v:eq2} fits $2^{2z}$ terms. In particular the cost has no $K\ell$ term in the exponent. The following bounds hold at both scales for all sufficiently large $d$.
\begin{equation}\label{v:eq8}
\begin{aligned}
 34(\lfloor\log(2T)\rfloor+2)^3+\log(2\tau+2)&\le j,\\
 34(2T+1)^3&\le z,\qquad 4T+2\tau+5\le\omega .
\end{aligned}
\end{equation}

For $l=\lfloor\log T\rfloor+2$ and $\mu=l+2z+\tau f$, we have $l\le j$, $lT\le z$, $\mu\le\omega N$, $\mu^l\le2^z$ and $8lv\le z$. The penultimate bound follows from $l\log(\omega N)=O(j^2)=o(z)$. The resulting cost at the larger scale satisfies
\begin{equation}\label{v:eq9}
\log(\omega n_1)=(4E+1)j=D^{3/4+o(1)},\qquad
 \omega n_1=d^{o(1)} .
\end{equation}

\Needspace{17\baselineskip}
\section{From modular pads to finite obfuscation}\label{app:scheme}

Fix a scale $z$ of Lemma~\ref{lem:bridge} and put
$u=\omega z$, $\ell_{\rm win}=\omega u$ and $N=Uz$. The three
requirements of Definition~\ref{pke-from-three-xors:uniform:def:hyp}
are a shallow generalized weak PRF, pads for every truncated tree,
and a hint problem at length $y$. The last is immediate from
hypothesis (ii) of Lemma~\ref{lem:bridge}. We prove the other two
using the same modular sample. We write $\kappa$ for its secret
key and $\mathsf{pad}_a(p;S)$ for the bit in~\eqref{eq:modpad}
at address $a$ and proposed key $p$.

\subsection{Shallow evaluation of a modular pad}\label{sec:shallow}
\begin{lemma}\label{pke-from-worst-case-mcsp:lem:shallow}
Suppose the modular pads in Lemma~\ref{lem:bridge} are pseudorandom
given their tables at level $L$. Then \textup{(Shallow)} holds at
level $L$.
\end{lemma}
\begin{proof}
Use the first $2^{4N+3}$ addresses, which fit since $4N+3\le\omega N$.
In Definition~\ref{pke-from-three-xors:prelim:def:shallow} take a
fresh uniform $K$-bit key $r$ and use the sample as the randomness
of the point generator. At each address $a$ the point consists of
$s=r\oplus\kappa$ and the $2K$ unit vectors representing
$S_i(0,a),S_i(1,a)$. For fixed sample coins this map is $1$-local
in $r$. The shift $s$ is uniform independently of $(\kappa,S)$.
Fixing it leaves a projection of the public tables and the pad
vector in the comparison with uniform answers.

The function first selects the vector indexed by $r_i+s_i$ for
each $i$. For a given coordinate, if the two entries are $A_0,A_1$,
use $A_0+(r_i+s_i)(A_0+A_1)$ over $\mathbb F_2$.
Combine the selected vectors in a balanced tree by cyclic convolution
\[
  (A*B)_t=\sum_{v\in\Z_q}A_v B_{t-v}
\]
over $\mathbb F_2$, then sum the coordinates $t$ with $D_q(t)=1$.
For unit vectors convolution adds their indices in $\Z_q$, so the
answers are the prescribed pads. The circuit uses at most
$\lceil\log K\rceil+3=W$ quadratic levels.

An algebraic branching program starts at residue zero and has a
layer of $q$ states per table. From residue $v$ to $v'$ use the
entry of the selected vector at $v'-v$, implemented by a
constant-size program for the displayed quadratic expression.
Sum the accepting final states. Expanding convolution gives the
same polynomial on arbitrary bit strings, so the two computations
agree even on invalid encodings. The circuit width and program
size are $O(Kq^2)$. These bounds and the lengths of the key and
evaluation point are at most $2^{Wz}$ for all sufficiently large $d$,
since $\log(Kq)=O(\log d)=o(z)$.
\end{proof}

\subsection{Pads for a shared table}\label{pke-from-worst-case-mcsp:sec:tied}

\begin{theorem}\label{pke-from-worst-case-mcsp:thm:tied}
There is an absolute integer $c^*\ge1$ with the following property.
Set $L'=L+c^*\omega N$. Suppose the modular pads in
Lemma~\ref{lem:bridge} satisfy hypothesis (i) at level $L'$,
and the hint condition in (ii) holds at length $v$ at this level.
Then \textup{(Pads)} holds at level $L$ for every choice of columns.
\end{theorem}

A single table of residues is correlated with its own secret key.
We need one public string $\Pi^*$ that works with many fresh,
independent seeds. We construct a map $\mathsf G(\varsigma;\Pi^*)$
whose output is pseudorandom given $\Pi^*$ and whose dependence
on each block of the row address has the form required by
Proposition~\ref{pke-from-three-xors:pads:prop:forms}.

The proof garbles the circuit of a hint instance and evaluates
the resulting identities at a hidden point $\mathsf s$. The
evaluation is known to the reduction up to a random multiple of
the hidden bit. Random polynomials hide all terms of low degree.
For the remaining terms, Lemma~\ref{v:main} splits each modular
pad into a referee table and products of functions missing
specified blocks. The latter already have the required form.
We place their values at $\mathsf s$ in the seed. Finally we mask
the referee tables using fresh samples and split the information
needed to cancel each mask into additive shares. The seed contains
all but one share for each sample. This makes its distribution
independent of the masking tables.

\begingroup
\newcommand{\F}{\mathbb F_2}
\newcommand{\Un}{\mathsf U}
\newcommand{\pad}{\mathsf{pad}}
\newcommand{\eps}{\varepsilon}
\renewcommand{\bits}[1]{\F^{#1}}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1}\ }

\begin{proof}[Proof of Theorem~\ref{pke-from-worst-case-mcsp:thm:tied}]
\emph{Reduction to a pseudorandom table.} For each $f$ with $z\le f\le2 N$ let a \emph{row} be a triple $\alpha=(o,\mathbf y,\mathbf y')\in\bits{2 N}\times(\bits f)^T\times(\bits f)^T$. We construct a random table $\theta(\alpha,\mathsf a)$, $\mathsf a\in\bits{N}$, that is pseudorandom at level $L+ N$ and, for all values of the coins, equals a sum of
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item at most $2^{2\tau f+12z}$ \emph{rectangles}, that is, products $\mathsf E(\mathsf a,\mathbf y,\mathbf y')\,\mathsf W(\alpha)$, which for fixed blocks are indicators of combinatorial rectangles in $(\mathsf a,o)$, and
\item at most $2^{10z}$ \emph{cylinder intersections}, that is, products of $2T$ functions of $(\alpha,\mathsf a)$ of which the $i$-th does not depend on the $i$-th of the $2T$ blocks.
\end{itemize}
We first show that this suffices. Recall that a \emph{rule} on a pair of disjoint sets of coordinates assigns to each point $\mathsf x$ pairwise disjoint subsets $D_i(\mathsf x)$ of the second set, with $i$ in a fixed finite set, that depend only on the restriction of $\mathsf x$ to the first set, and that a table is \emph{blind} to $D_i$ if its value does not change when $\mathsf x$ is changed inside $D_i(\mathsf x)$ (Definition~\ref{pke-from-three-xors:pads:def:rule}). A \emph{two-part form} for rules $(D_i)_i$ and $(Z_0,Z_1)$ with exponents $(\Lambda_1,\Lambda_2)$ is a sum of at most $2^{\Lambda_1}$ products whose $i$-th factor is blind to $D_i$ and of at most $2^{\Lambda_2}$ products of two factors that are blind to $Z_0$ and $Z_1$, respectively (Definition~\ref{pke-from-three-xors:pads:def:form}).

Proposition~\ref{pke-from-three-xors:pads:prop:forms} derives (Pads), with the advantage multiplied by $2^u$, from pseudorandom arrays of $2^{8\ell_{\rm win}}$ two-part forms with exponents $(\Lambda_1,\tau(|G|+u))$, one array for each choice of pairwise disjoint sets $R_1,G,R_2,G'$ of coordinates and of rules $(D_i)_{i\in[T]}$ on $(R_1,G)$ and $(Z_0,Z_1)$ on $(R_2,G')$, provided that $2^{34(\lg T+2)^3}(\tau+1)\le\omega$ and $\Lambda_1+34(T+1)^3\le u$. Apply it with $2T$ for $T$, $2\tau+1$ for $\tau$ and $\Lambda_1=10z$; the two inequalities follow from~\eqref{v:eq8} and $11z\le u$.
The factor $2^u$ is covered since $u\le N$.

Given the rules, let $f=|G|+z$, define $\mathsf{ad}(\mathsf x)$, $o(\mathsf x)$ and $y_1(\mathsf x),\dots,y_{2T}(\mathsf x)$ for points $\mathsf x\in\bits{N}$ as in the proof of Proposition~\ref{pke-from-three-xors:pads:prop:rows}, and let the table with an index $o_0\in\bits{8\ell_{\rm win}}\subseteq\bits{N}$ have at $\mathsf x$ the value of $\theta$ at the row $((o_0,o(\mathsf x)),y_1(\mathsf x),\dots,y_{2T}(\mathsf x))$, so $o=(o_0,o(\mathsf x))$, and at $\mathsf a=\mathsf{ad}(\mathsf x)$. The string $o(\mathsf x)$ agrees with $\mathsf x$ on $R_1\cup R_2$, so it determines the sets $D_i(\mathsf x)$ and $Z_1(\mathsf x)$, and different pairs $(o_0,\mathsf x)$ give different entries of $\theta$. As in that proof, the factors $\mathsf E$, $\mathsf W$ and the $i$-th factors are blind to $Z_0$, $Z_1$ and $D_i$, respectively. Finally $2\tau f+12z\le(2\tau+1)(|G|+u)$.

\step{Preparation.} Fix $f$. Use the $T$ blocks and digest
length $\tau f$ of Lemma~\ref{v:main}, padding the digest by
zeros if necessary. Here $\lg T=\lfloor\log T\rfloor$. Put
\[
  l=\lg T+2,\qquad \mu=l+2z+\tau f,\qquad M=2^v.
\]
By Section~\ref{v:size}, $2^l>T$, $l\le j$, $lT\le z$,
$\mu\le\omega N$, $\mu^l\le 2^z$ and $8lv\le z$.
Use independent copies $(\kappa,S)$ of the modular sample.
For one-bit pointers append $f-1$ zeros and extend each table by
ignoring the extra coordinates. Fix the same decomposition rule
from Lemma~\ref{v:main} for every ordered family of tables.
It does not use any other data, including the names of the addresses.

\step{The circuit.} Let $\mathcal C\in\Desc(M,M^3,M^2)$ be the hint circuit.
Since $\log K=O(\log d)=o(v)$, we have $K\le M$. Thus take $\mathsf{lab}(\mathcal C,x)_i$ to be the
first $K$ bits of $\mathcal C(x)_i$, $i\in[M]$. We keep only
these bits of both labels in each pair and denote the resulting
matrix by $Y$. The generalized hint problem for $\mathsf{lab}$ and the bit $x_1$ is hard at level $L'$ (part~(c) of Lemma~\ref{pke-from-three-xors:prelim:lem:planted}). As in the proof of Lemma~\ref{pke-from-three-xors:hint:lem:garble}, take a programmable circuit (Definition~\ref{pke-from-three-xors:prelim:def:net}) with the input nodes $[M]$ and a set $\Gamma$ of gates that computes $(x_i,\mathsf{lab}(\mathcal C,x)_i)_i$, where each entry of the truth tables $\mathsf{tt}_{\mathcal C}$ of the gates is a constant or a bit of $\mathcal C$, so that the topology does not depend on $\mathcal C$. Each gate has two different predecessors, and the nodes are ordered linearly so that every gate comes after its predecessors. Let $\mathcal V=\Gamma\times\{0,\dots,K\}$. For $c\in\bits{\mathcal V}$ and a node $p$ let $(\mathsf v_p(c),\mathsf k_p(c))\in\F\times\bits K$ list the bits of $c$ at the positions $(p,0),\dots,(p, K)$ if $p$ is a gate, and at the positions $(g,0)$ for the $K+1$ gates $g$ that output $(x_p,\mathsf{lab}(\mathcal C,x)_p)$ if $p$ is an input.

\step{Index sets.} Put $c^J=\prod_{v\in J}c_v$. Let $\mathcal J$ be the set of the subsets of $\mathcal V$ with at most $l-2$ elements and $\Theta=\mathcal J\times(\Gamma\times\F^2)\times\F$. As $|\mathcal V|=O(M^7)$ by part~(a) of Lemma~\ref{pke-from-three-xors:prelim:lem:hardwire} and part~(a) of Lemma~\ref{pke-from-three-xors:prelim:lem:net}, and $v$ is large, both $|\Theta|$ and $(|\mathcal V|+1)^l$ are at most $2^{8lv}\le2^z$. The pairs of a row and an element of $\Theta$, and the triples $(o,\mathbf y',\mathsf c)$ with $\mathsf c\in\bits\mu$, can be encoded as addresses, since $(4T+2\tau+5) N\le\omega N$.

We describe a reduction on an input $(\mathcal C,Y)$ and a guess $\chi$ for $x_1$, and we analyze it for the instance at $(\mathcal C,x)$.

\step{Step 1. Garbling.} For each node $p$ and bit $b$ take a sample $(\kappa_{p,b},S_{p,b})$ and a key $\mathsf k_{p,b}$, which is $Y_{p,b}$ for an input and is chosen uniformly for a gate, and put $\mathsf h_{p,b}=\mathsf k_{p,b}+\kappa_{p,b}$. For each row $\alpha$ and $J\in\mathcal J$ choose uniform bits $a_{\alpha Jv}$, $v\in\mathcal V$, and $a'_{\alpha Jg}$, $g\in\Gamma$. For $\mathsf r=(g,b_0,b_1)\in\Gamma\times\F^2$ let $p_0,p_1$ be the predecessors of $g$ and $b=\mathsf{tt}_{\mathcal C}(g,b_0,b_1)$, and put
\begin{gather*}
\xi_{\alpha J\mathsf r}=a'_{\alpha Jg}+\sum_{i=0}^K a_{\alpha J(g,i)}\,(b,\mathsf k_{g,b})_i+\sum_{\iota\in\F}\pad_{\alpha J\mathsf r\iota}(\kappa_{p_\iota,b_\iota};S_{p_\iota,b_\iota}),\\
P_{\alpha J\mathsf r\iota}(c)=[\mathsf v_{p_0}(c)=b_0]\,[\mathsf v_{p_1}(c)=b_1]\,\bigl(\iota\,\xi_{\alpha J\mathsf r}+\pad_{\alpha J\mathsf r\iota}(\mathsf k_{p_\iota}(c)+\mathsf h_{p_\iota,b_\iota};S_{p_\iota,b_\iota})\bigr),
\end{gather*}
and $\mathsf A_{\alpha J}(c)=\sum_ga'_{\alpha Jg}+\sum_va_{\alpha Jv}c_v$.

Let $\mathsf v_p$ be the value of the node $p$ at $(\mathcal C,x)$. The pairs $(p,\mathsf v_p)$ and the triples $(g,\mathsf v_{p_0},\mathsf v_{p_1})$ are \emph{active}, the others \emph{inactive}. Let $\hat c\in\bits{\mathcal V}$ list the strings $(\mathsf v_g,\mathsf k_{g,\mathsf v_g})$. Then $(\mathsf v_p(\hat c),\mathsf k_p(\hat c))=(\mathsf v_p,\mathsf k_{p,\mathsf v_p})$ for all nodes, and $\mathsf v_1(\hat c)=x_1$. At $\hat c$ only active triples contribute and their pads cancel, so $\mathsf A_{\alpha J}(\hat c)=\sum_{\mathsf r,\iota}P_{\alpha J\mathsf r\iota}(\hat c)$ for all values of the bits $\xi$ of inactive triples.

For an inactive pair the key is uniform, so $(\mathsf h_{p,b},S_{p,b},\text{pads})\approx_{L'}(\Un,S_{p,b},\Un)$. Fix $a,a'$ and the keys and samples of active pairs, and assign each bit $\xi$ of an inactive triple to the first predecessor, in the order of the nodes, whose pair $(p_\iota,b_\iota)$ is inactive. The other summands of the bit depend only on inactive pairs of later nodes. By a hybrid argument (Lemma~\ref{pke-from-three-xors:prelim:lem:tri}, with the reversed order of the nodes as rank) these bits can be replaced by uniform bits in the string $(\mathsf h,S,\xi)$, with error $2|\mathcal V|2^{-L'}$. After this replacement, $\xi$ and $a$ are uniform and independent of each other and of all keys and samples, because $a'_{\alpha Jg}$ masks the bit of the one active triple of $g$.

\step{Step 2. Terms of low degree.} Choose $\pi\in\bits{\mathcal V}$ and bits $\mathsf y_\alpha,\delta_\alpha$ uniformly, and let $\mathsf s=\hat c+\pi$. Define functions of $\mathsf X\in\bits{\mathcal V}$ by
\[Q'_\alpha=\sum_{(J,\mathsf r,\iota)\in\Theta}\mathsf X^JP_{\alpha J\mathsf r\iota}(\mathsf X+\pi),\qquad Q''_\alpha=\sum_{J\in\mathcal J}\mathsf X^J\mathsf A_{\alpha J}(\mathsf X+\pi)+\mathsf y_\alpha+\delta_\alpha\bigl(\mathsf v_1(\mathsf X+\pi)+\chi\bigr).\]
Then $\mathsf y_\alpha=Q'_\alpha(\mathsf s)+Q''_\alpha(\mathsf s)+\delta_\alpha(x_1+\chi)$. After the replacement of Step~1, fix the keys, the samples and $\xi,\pi,\delta$. Then $\mathsf A_{\alpha J}(\mathsf X+\pi)=\mathsf A_{\alpha J}(\hat c)+\sum_va_{\alpha Jv}(\mathsf X_v+\mathsf s_v)$ with a fixed first term and uniform $a$. The functions $\mathsf X^J(\mathsf X_v+\mathsf s_v)$ span the functions of degree below $l$ that vanish at $\mathsf s$. Indeed, for each nonempty $I$ of size below $l$ choose $v\in I$ and $J=I\setminus\{v\}$. This gives $\mathsf X^I+\mathsf s_v\mathsf X^J$. In increasing order of degree these polynomials, together with $1$, form a triangular basis with unit diagonal. All but $1$ vanish at $\mathsf s$, and $\mathsf y_\alpha$ supplies the uniform constant. So the $Q''_\alpha$ are independent and uniform among the functions of degree below $l$.

\step{Step 3. Decomposition on the blocks $\mathbf y$.}
Fix $\vartheta=(J,\mathsf r,\iota)\in\Theta$ and $(o,\mathbf y')$.
Write $(p,b)=(p_\iota,b_\iota)$ and
$\Delta=\mathsf k_p(\pi)+\mathsf h_{p,b}$.
For $i\in[K]$ use the residue tables
\[
 (e,\mathbf y)\longmapsto
 (S_{p,b})_i(e+\Delta_i,\alpha\vartheta),
 \qquad \alpha=(o,\mathbf y,\mathbf y').
\]
Here $e$ is the first bit of a padded pointer and the addition
to $e$ is binary. The shift simply exchanges the two residues
when $\Delta_i=1$. Evaluate~\eqref{v:eq2} with the bits of
$\mathsf k_p(\mathsf X)$ as the pointers. Since $\mathsf k_p$
is linear, the left side is exactly the pad in
$P_{\alpha\vartheta}(\mathsf X+\pi)$.

Let $\mathsf t_{\vartheta\mathbf y}\colon\bits{\mathcal V}\to\bits\mu$
list the bits $\mathsf X_j$ for $j\in J$, the two bits
$\mathsf v_{p_0}(\mathsf X),\mathsf v_{p_1}(\mathsf X)$ and
the digest $\zeta(\mathsf k_p(\mathsf X),\mathbf y)$, with the
pointer padding understood and zeros appended to length $\mu$.
This is a linear map independent of all sample coins and of the
hint instance and guess. We obtain
\[
 Q'_\alpha(\mathsf X)
  =\sum_{\vartheta\in\Theta}
       \Psi_{\alpha\vartheta}\big(\mathsf t_{\vartheta\mathbf y}(\mathsf X)\big)
    +\mathsf Z_\alpha(\mathsf X).
\]
To see this, multiply the referee entry plus $\iota\xi_{\alpha J\mathsf r}$
by $\mathsf X^J$ and the two indicators in
$P_{\alpha\vartheta}(\mathsf X+\pi)$. All these factors can be
read from the displayed linear map using the public data and the
fixed coins, so the result is a table $\Psi_{\alpha\vartheta}$
on $\bits\mu$. The same multipliers on the residual products
can be absorbed in their first factor, since at fixed $\mathsf X$
they omit every block of $\mathbf y$. The sum of these products
is $\mathsf Z_\alpha(\mathsf X)$. The reduction computes the
tables $\Psi$ from $(\mathsf h,S,\xi,\pi)$.

\step{Law of the residual.}
At $\mathsf X=\mathsf s$ put $\mathsf Z=(\mathsf Z_\alpha(\mathsf s))_\alpha$.
This is a sum of at most $|\Theta|2^{2z}\le 2^{3z}$ products of $T$
factors, with factor $i$ independent of the block $y_i$ as a function
of the row. Only active triples contribute. For an active pair,
\[
 \mathsf k_p(\pi)+\mathsf h_{p,b}
             =\mathsf k_p(\mathsf s)+\kappa_{p,b}.
\]
Thus $\mathsf Z$ is determined by the uniform $\mathsf s$ and
the active samples restricted to the active addresses. For each
node $p$ order its addresses by $(\alpha,J,g,\iota)$ for the
gates with $p_\iota=p$. This ordering does not use the active
values. The samples are independent across nodes and their law
is invariant under permutations of the addresses. Since the rule
for choosing the residual uses only the ordered slice of tables,
the law of $(\mathsf s,\mathsf Z)$ is independent of
$\mathcal C,x,\chi$. The reduction never has to compute $\mathsf Z$.

\step{Step 4. Masking the tables.} Let $\mathsf I$ range over the subsets of $[\mu]$ with $l$ elements, and for $t\in\bits\mu$ let $t_{>\mathsf I}$ agree with $t$ at the positions above $\max\mathsf I$ and vanish elsewhere. Grouping the monomials of degree at least $l$ by their first $l$ elements writes every function $\Psi$ on $\bits\mu$ uniquely as a function of degree below $l$ plus $\sum_{\mathsf I}t^{\mathsf I}\,\Psi_{\mathsf I}(t_{>\mathsf I})$; the tables $\Psi_{\mathsf I}$ are its \emph{coefficient tables}.

For each triple $\mathsf j=(\vartheta,\mathbf y,\mathsf I)$ take a further sample $(\kappa',S')$, a \emph{masking sample}, and use the addresses $\mathsf e=(o,\mathbf y',\mathsf c)$, where $\mathsf c$ ranges over the strings of the form $t_{>\mathsf I}$. For each $(o,\mathsf c)$ apply~\eqref{v:eq2} to the tables
$(e,\mathbf y')\mapsto S'_i(e,\mathsf e)$ at the bits of
$\kappa'$. Write $V^{o,\mathsf c}$ and $h^{o,\mathsf c}_{\nu,i}$
for the resulting referee table and blind factors. Form the string
$\psi$ of bits
\begin{align*}
 \psi[\xi',\mathbf y']&=[\zeta(\kappa',\mathbf y')=\xi'],\\
 \psi[\nu,i,o,\mathsf c,\mathbf y'_{-i}]
     &=h^{o,\mathsf c}_{\nu,i}(\kappa',\mathbf y'_{-i})
\end{align*}
for $\xi'\in\bits{\tau f}$, $\nu\in[2^{2z}]$ and all other
indices. The digest is independent of the table slice, so the
first family of bits is shared by all $(o,\mathsf c)$.

We use replicated secret sharing~\cite{CDI05} among $2^l$ parties. Take additive shares, that is, strings $\psi_{\mathsf g}$, $\mathsf g\in\bits l$, that are uniform among those with the sum $\psi$. The group $\bits l$ acts freely on the maps $\varrho\colon[T]\to\bits l$ by translation, and each orbit contains a map that does not take the value $0$, as $T<2^l$. Fix one set $\mathcal R$ of such maps, one from each orbit, and one $e_0\in\bits l\setminus\{0\}$. For a family $\mathsf u=(\mathsf u_e)_{e\ne0}$ of strings indexed like $\psi$ put
\[
 F_{\mathsf e}(\mathsf u)=
 \sum_{\xi'} V^{o,\mathsf c}(\xi',\mathbf y')\,
     \mathsf u_{e_0}[\xi',\mathbf y']
 +\sum_{\nu=1}^{2^{2z}}\sum_{\varrho\in\mathcal R}
    \prod_{i\in[T]}\mathsf u_{\varrho(i)}[\nu,i,o,\mathsf c,\mathbf y'_{-i}].
\]
The sum of $F_{\mathsf e}((\psi_{\mathsf g+e})_{e\ne0})$
over $\mathsf g\in\bits l$ is $\pad_{\mathsf e}(\kappa';S')$.
Indeed, in the first sum each additive share occurs once, giving
the indicators that select the referee entry. In the second sum
the maps $\mathsf g+\varrho$ run through all maps $[T]\to\bits l$.
This expands the product of the sums of shares in each residual
term of~\eqref{v:eq2}. This sum is the coefficient of $\mathsf g_1\cdots\mathsf g_l$, so there are bits $\mathsf b_{\mathsf I'}(\mathsf e)$, functions of the masking sample and the $\psi_{\mathsf g}$, with
\begin{equation}\label{pke-from-worst-case-mcsp:eq:share}
F_{\mathsf e}\bigl((\psi_{\mathsf g+e})_{e\ne0}\bigr)=\pad_{\mathsf e}(\kappa';S')\,\mathsf g^{\mathsf I}+\sum_{\mathsf I'\subsetneq\mathsf I}\mathsf b_{\mathsf I'}(\mathsf e)\,\mathsf g^{\mathsf I'}\qquad\text{for all }\mathsf g\in\bits l=\bits{\mathsf I}.
\end{equation}
Let $t=\mathsf t_{\vartheta\mathbf y}(\mathsf s)$ and $\mathsf u^{\mathsf j}=(\psi_{\mathsf g+e})_{e\ne0}$ for $\mathsf g=t|_{\mathsf I}$; the reduction computes neither $t$ nor this selection of shares.

For each $(\alpha,\vartheta)$ we modify a function $\Psi$ in stages, one for each set $\mathsf I$, in the order of increasing $\max\mathsf I$. Initially $\Psi=\Psi_{\alpha\vartheta}$. At the stage $\mathsf I$ put $\mathsf p^{\mathsf j}(\mathsf e)=\Psi_{\mathsf I}(\mathsf c)+\pad_{\mathsf e}(\kappa';S')$ for all $\mathsf c$, and replace the summand for $\mathsf I$ in $\Psi$ by $t'\mapsto\sum_{\mathsf I'\subsetneq\mathsf I}t'^{\mathsf I'}\mathsf b_{\mathsf I'}(o,\mathbf y',t'_{>\mathsf I})$. By~\eqref{pke-from-worst-case-mcsp:eq:share} this changes the value at $t$ by
\[\gamma_{\alpha\vartheta\mathsf I}=t^{\mathsf I}\,\mathsf p^{\mathsf j}(\mathsf e)+F_{\mathsf e}(\mathsf u^{\mathsf j}),\qquad\mathsf e=(o,\mathbf y',t_{>\mathsf I}).\]
A new monomial has fewer than $l$ elements up to $\max\mathsf I$, so it has degree below $l$ or contributes to a coefficient table whose set has a larger maximum. After the last stage $\Psi$ has degree below $l$. Compose it with the linear map $\mathsf t_{\vartheta\mathbf y}$, and let $\mathsf q_\alpha$ be the sum of $Q''_\alpha$ and these functions for all $\vartheta$, given by its coefficients at the monomials $\mathsf X^J$, $|J|<l$.

\step{The output.} The reduction outputs $\mathsf y$ and $\Pi=(S',\mathsf p,\mathsf q)$, where $S'$ lists the tables of all masking samples. Call $\varsigma=(\mathsf s,\mathsf Z,\mathsf u)$ the \emph{seed}, and put
\[\mathsf G(\varsigma;\Pi)_\alpha=\mathsf q_\alpha(\mathsf s)+\mathsf Z_\alpha+\sum_{\vartheta,\mathsf I}\gamma_{\alpha\vartheta\mathsf I},\]
a function of $\varsigma$ and $\Pi$. Before and after the replacement of Step~1,
\begin{equation}\label{pke-from-worst-case-mcsp:eq:out}
\mathsf y_\alpha=\mathsf G(\varsigma;\Pi)_\alpha+\delta_\alpha(x_1+\chi).
\end{equation}

\step{Size of the reduction.}
All the index sets above have at most $2^{O(\omega N)}$ elements.
At fixed coins $(\mathsf h,S,\xi)$ is $1$-local in $(\mathcal C,Y)$.
Each $\mathsf h$ is a shifted label or a constant. Each $\xi$ uses
at most the one instance bit specifying its gate entry, since both
candidate keys at the gate are fixed.
For fixed $a,a'$ and coins of Steps 2 and 4, computing
$(\Pi,\mathsf y)$ from this triple takes $2^{O(\omega N)}$ gates.
Indeed the referee tables of Step 3 have the circuit bound of
Lemma~\ref{v:main}, with $(T+\tau+1)f=O(\omega N)$ by~\eqref{v:eq8}.
The coefficient maps are fixed linear maps on tables with
$2^\mu$ entries. The masking pads and the bits $\mathsf b$ are
constants. For fixed $\varsigma$, computing $\mathsf G(\varsigma;\cdot)$
has the same bound. Its only variable table computations use
the referee algorithm on the masking tables. The seed already
contains $\mathsf Z$ and the selected shares. Neither circuit needs
to compute the blind factors from variable tables.

The choice of masking samples and their additive sharings is
independent of $(\mathcal C,Y)$ and of the hidden input $x$.
Index the circuits of Definition~\ref{pke-from-three-xors:prelim:def:circ}
by these coins and the other independent coins of the reduction.
Each circuit may thus hardwire the corresponding bits $\mathsf b$.
This gives a single randomized reduction for all hint instances.
In applying Step~1 we fix $a,a'$ and the later coins and pass
only $(\mathsf h,S,\xi)$ to this continuation. It never needs the
inactive keys separately.

\step{Distribution of the output.} Perform the replacement of Step~1 and fix the keys and samples of that step and $\xi,\pi,\delta$. This fixes $\mathsf s$, $\mathsf Z$ and the $\Psi_{\alpha\vartheta}$. Then proceed as follows.
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item The string $\mathsf u$ is uniform and independent of the masking samples. Indeed, each selection retains exactly $2^l-1$ shares of a fresh additive sharing, and the missing share is determined by their sum and the shared string. Fix the retained shares. Then the remaining share $\psi_{\mathsf g}$ and the bits $\mathsf b$ of a masking sample are functions of this sample.
\item As $\mathsf q_\alpha+Q''_\alpha$ does not depend on $a,a',\mathsf y$, Step~2 shows that $\mathsf q$ is uniform and independent of the masking samples. Fix it too, and compute $\mathsf y$ from $\Pi$ by~\eqref{pke-from-worst-case-mcsp:eq:out}.
\item The coefficient table $\Psi_{\mathsf I}$ that is used in $\mathsf p^{\mathsf j}$ depends only on masking samples whose sets have a smaller maximum. By Lemma~\ref{pke-from-three-xors:prelim:lem:tri}, with the rank $\max\mathsf I$ for the masking sample of $(\vartheta,\mathbf y,\mathsf I)$, the string $\mathsf p$ can be replaced by a uniform string, with error $2^{O(\omega N)-L'}$.
\end{itemize}
This replaces $\Pi$ by the random string $\Pi^*$ that consists of the tables of independent samples and of uniform strings. The string $\Pi^*$ is independent of $(\varsigma,\delta)$, the string $\delta$ is uniform and independent of $\varsigma$, and the distribution of $\varsigma$ does not depend on $\mathcal C,x,\chi$. So circuits of size $2^{L'-1}$ have advantage at most $2^{O(\omega N)-L'}$ in distinguishing the output $(\Pi,\mathsf y)$ from $\mathcal D_{x_1+\chi}$, where $\mathcal D_0=(\Pi^*,\mathsf G(\varsigma;\Pi^*))$ and $\mathcal D_1=(\Pi^*,\Un)$. By the passage from distinguishing to predicting (Lemma~\ref{pke-from-three-xors:prelim:lem:predict}), if such a circuit has advantage $\eps_0$ on $\mathcal D_0,\mathcal D_1$, then the generalized hint problem is solved in size $2^{L'}$ with advantage $\eps_0/2-2^{O(\omega N)-L'}$. Hence $\mathcal D_0\approx_{L'-O(\omega N)}\mathcal D_1$.

\step{The table.} Take $\Pi^*$ and independent seeds $\varsigma_{\mathsf a}$, $\mathsf a\in\bits{N}$, and put $\theta(\alpha,\mathsf a)=\mathsf G(\varsigma_{\mathsf a};\Pi^*)_\alpha$. 
Here is the size and advantage calculation for all $2^N$ columns.
Choose an absolute integer $C\ge1$ large enough that the preceding
comparison holds at level $\bar L=L'-C\omega N$ and that each
fixed-seed map has size at most $2^{C\omega N}$. Such a $C$ exists
by the size bounds above, since $\log(Kq)=O(\log d)=o(z)$.
For $c^*\ge 2C+3$, $L\ge0$ and $N\le\omega N$ we have
\[
 2^{L+N}+2^{N+C\omega N}\le 2^{\bar L},
 \qquad 2^N 2^{-\bar L}\le 2^{-(L+N)} .
\]
Thus Lemma~\ref{pke-from-three-xors:prelim:lem:shared} gives
level $L+N$ with the common $\Pi^*$, leaving room for the factor
$2^u$ at the start of the proof. The constant $c^*$ is independent
of the LWE exponent.

 Note that $t$ and $\mathsf u^{\mathsf j}$ depend on $(\mathsf a,\mathbf y)$ and not on $(o,\mathbf y')$.
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item The term $\mathsf q_\alpha(\mathsf s)$ gives at most $2^z$ rectangles.
\item In $t^{\mathsf I}\mathsf p^{\mathsf j}(\mathsf e)$ and in the first sum of $F_{\mathsf e}(\mathsf u^{\mathsf j})$ insert $\sum_{\mathsf c}[t_{>\mathsf I}=\mathsf c]$; the indicator, $t^{\mathsf I}$ and the bit of $\mathsf u^{\mathsf j}_{e_0}$ are functions of $(\mathsf a,\mathbf y,\mathbf y')$, and the bits of $\mathsf p^{\mathsf j}$ and $V$ are functions of $\alpha$. This gives at most $|\Theta|\mu^l2^\mu(1+2^{\tau f})\le2^{2\tau f+6z}$ rectangles.
\item The $i$-th factors in $\mathsf Z_\alpha$ do not depend on $y_i$, and those in the second sums of the $F_{\mathsf e}(\mathsf u^{\mathsf j})$ do not depend on $y'_i$. Together they give at most $2^{3z}+|\Theta|\mu^l2^{2z+lT}\le2^{10z}$ cylinder intersections; take the constant $1$ for the factors of the other $T$ blocks.
\end{itemize}
Since $2^z+2^{2\tau f+6z}\le 2^{2\tau f+12z}$ for $z\ge 3$, these counts give both bounds required in the reduction to a pseudorandom table. The reduction at the start of the proof now gives \textup{(Pads)} at level $L$.
\end{proof}

\endgroup

\subsection{Smaller levels for short inputs and selective messages}\label{v:smaller}

The number of times we choose a dimension matters when the exponent
decreases with the dimension. A freely chosen input length requires
one choice. For FE the input must also accommodate a public tag,
which requires a second choice. We make the distinction precise.

\begin{corollary}\label{cor:smaller}
Keep the distribution and the test convention of
Assumption~\ref{ass:lwe}, replacing its level at every dimension by
\[
 B_\delta(d)=\left\lfloor 2^{(\log d)^\delta}\right\rfloor,
 \qquad 0<\delta<1.
\]
Write $L=\lceil\log(\lambda+2)\rceil$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $\delta>3/4$, Theorem~\ref{thm:sio} holds for
$b=L^2$, including the bound $g\lambda^{o(1)}$.
\item If $\delta>\sqrt{3}/2$, the selective conclusion of
Theorem~\ref{thm:main} holds, including simultaneous correctness
and the bound $O(n\,\poly(\lambda))$. Functional keys can still
be requested adaptively.
\end{enumerate}
\end{corollary}
\begin{proof}
The arguments of Sections~\ref{sec:list}--\ref{sec:params}
still give the finite bounds of Lemma~\ref{lem:bridge} whenever
\[
 \log d=o(B),\qquad B=o(d),\qquad \beta+\omega n_1=o(B).
\]
Indeed the first inequality absorbs polynomial circuit overheads
in the two list comparisons and in~\eqref{eq:hbound}. The second
absorbs the statistical distances in Lemma~\ref{lem:list} and
Section~\ref{sec:gen}. The last ensures the requisite list lengths
and levels at both scales. The first two hold for $B_\delta$.

Put $X=\lceil\log L\rceil$ and round all logarithms of dimensions
up to even integers. For (i) choose a rational $p$ with
$1/\delta<p<4/3$ and take $\log d\sim X^p$. For (ii) choose
$1/\delta<p<\sqrt{4/3}$ rational and take
\[
 \log d_{\rm tag}\sim X^p,\qquad \log d\sim X^{p^2},
 \qquad b=2a_{d_{\rm tag}} .
\]
Then $\log b\sim X^p$ in (ii), and
$\log B_\delta(d_{\rm tag})\sim X^{p\delta}\gg X$.
In particular $L=o(B_\delta(d_{\rm tag}))$ and $L=o(b)$.

In both cases set $T=20(b+\lceil\log(g+2)\rceil+1)$ and
$\beta=2T+2$. In (i) $\log T\sim 2X$ and in (ii) $\log T\sim X^p$.
Thus $\log T=o(\log B_\delta(d))$ in both cases.
By~\eqref{v:eq9}, $\log(\omega n_1)$ is $X^{3p/4+o(1)}$ in (i)
and $X^{3p^2/4+o(1)}$ in (ii). Both are $o(X)$. Hence
$\omega n_1=L^{o(1)}$ and $\beta+\omega n_1=o(B_\delta(d))$.

In (ii) $b$ can exceed every fixed power of $L$. We therefore
repeat the proof of Theorem~\ref{thm:sio}, applying
Lemma~\ref{lem:bridge} directly to the individual items.
Use $H_d$ in the local trees and garblings. Now the size of an
item can be $\poly(d+T)$. This fits below $2^{m_0}$ since
$\log(d+T)=O(\log d)=o(m_0)$. At size $2^T$ both the local
generator gap and the obfuscation gap are at most $2^{-T}$,
the latter by $2^{T-\beta}+2^{-2^{m_0}}\le 2^{-T}$.
Constructing and evaluating one item costs
$\poly(d+T)+2^{O(n_1)}=\lambda^{o(1)}$.
Consequently~\eqref{eq:itemcost} gives both errors at most $2^{-4b}$.

For (ii) choose $D_{\rm big}=d_4((\lambda+2)^2)$ for the long
seeds. Since $L=o(B_\delta(D_{\rm big}))$, the long-seed
comparisons in Section~\ref{sec:sizes} have negligible total cost
for any fixed polynomial observer. The public-map comparison is
negligible by the tag bound, and the image probability is at most
$2^{-b/2}$. The selective bound of Proposition~\ref{prop:security}
therefore applies. Both $b$ and $d_{\rm tag}$ are $\lambda^{o(1)}$.
All seed lengths are polynomial in $\lambda$ independently of $n$.
This preserves the selective size bounds and~\eqref{eq:ct}.
\end{proof}

\paragraph{At the endpoints.}
For either conclusion of Corollary~\ref{cor:smaller}, take $\delta$
equal to its threshold, respectively $3/4$ and $\sqrt{3}/2$.
The same conclusion holds at level
\[
 B(d)=\left\lfloor
  2^{(\log d)^\delta(\log\log d)^\eta}\right\rfloor
 \quad\text{for}\quad
 \eta>\begin{cases}
 9/4 &\text{in (i)},\\
 (9/4)/(1+\delta)&\text{in (ii)}.
 \end{cases}
\]
To see this, fix a rational $\eta'$ strictly between the indicated
lower bound and $\eta$. Starting with $X_0=X$ set
$X_{i+1}\asymp (X_i/(\log X_i)^{\eta'})^{1/\delta}$.
Use one step in (i) and two steps in (ii), taking $\log d$ equal
to the final value and in (ii) $\log d_{\rm tag}=X_1$.
At each step $\log B(2^{X_{i+1}})/X_i$ tends to infinity.
For $D=\log d$ the explicit choice of $j$ in~\eqref{eq:params}
gives
\[
 \log(\omega n_1)=O\big(D^{3/4}(\log D)^{9/4}\log\log D\big).
\]
With $e=1$ in (i) and $e=1+\delta$ in (ii), substitution bounds
this by $O(X(\log X)^{9/4-e\eta'}\log\log X)=o(X)$.
All earlier estimates follow. To obtain uniform dimensions, replace
$\log X_i$ by its ceiling and approximate $1/\delta$ to within
$1/\lceil\log X_i\rceil$ by a rational with that denominator, using
integer square roots. The resulting factor in $X_{i+1}$ is bounded.
Rational powers rounded to even integers can be computed by integer
comparisons.

\paragraph{Adaptive messages.}
At either of these smaller levels $B(D_{\rm big})=\lambda^{o(1)}$
for polynomial $D_{\rm big}$ tending to infinity. For $n=\lambda$,
the estimate on $B_*$ from~\eqref{eq:hbound} consequently does
not absorb the multiplier $2^{2n+1}$ in~\eqref{eq:security}.
For adaptive messages we use the parameter choice in
Section~\ref{sec:sizes} with fixed $\rho>0$.


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{MMMM00}
\raggedright
\setlength{\itemsep}{3pt}\setlength{\parsep}{0pt}
\bibitem[ABDP15]{ABDP15}
Michel Abdalla, Florian Bourse, Angelo De Caro and David Pointcheval.
\papertitle{https://eprint.iacr.org/2015/017}{Simple Functional Encryption Schemes for Inner Products}.
In \emph{PKC 2015}.

\bibitem[ABSV15]{ABSV15} P.~Ananth, Z.~Brakerski, G.~Segev and V.~Vaikuntanathan. From selective to adaptive security in functional encryption. Cryptology ePrint Archive, Report 2014/917.

\bibitem[ACFQ22]{ACFQ22}
Prabhanjan Ananth, Kai-Min Chung, Xiong Fan and Luowen Qian.
\papertitle{https://eprint.iacr.org/2022/1269}{Collusion-Resistant Functional Encryption for RAMs}.
Cryptology ePrint Archive, Report 2022/1269.

\bibitem[ACH20]{ACH20}
Thomas Agrikola, Geoffroy Couteau and Dennis Hofheinz.
\papertitle{https://eprint.iacr.org/2018/470}{The Usefulness of Sparsifiable Inputs: How to Avoid Subexponential iO}.
In \emph{PKC 2020}.

\bibitem[ACPS09]{ACPS09}
Benny Applebaum, David Cash, Chris Peikert and Amit Sahai.
\papertitle{https://people.csail.mit.edu/cpeikert/pubs/kdm-learning.pdf}{Fast Cryptographic Primitives and Circular-Secure Encryption Based on Hard Learning Problems}.
In \emph{CRYPTO 2009}.

\bibitem[AEKP18]{AEKP18}
Gilad Asharov, Naomi Ephraim, Ilan Komargodski and Rafael Pass.
\papertitle{https://eprint.iacr.org/2018/552}{On the Complexity of Compressing Obfuscation}.
In \emph{CRYPTO 2018}.

\bibitem[AIK04]{AIK04} B.~Applebaum, Y.~Ishai and E.~Kushilevitz. Cryptography in $\mathsf{NC}^0$. In \emph{FOCS 2004}. Journal version in \emph{SIAM Journal on Computing} 36(4):845--888, 2006.

\bibitem[AIK06]{AIK06} B.~Applebaum, Y.~Ishai and E.~Kushilevitz. Computationally private randomizing polynomials and their applications. \emph{Computational Complexity} 15(2):115--162, 2006.

\bibitem[AJ15]{AJ15}
Prabhanjan Ananth and Abhishek Jain.
\papertitle{https://www.iacr.org/archive/crypto2015/92160339/92160339.pdf}{Indistinguishability Obfuscation from Compact Functional Encryption}.
In \emph{CRYPTO 2015}.

\bibitem[AJS15]{AJS15}
Prabhanjan Ananth, Abhishek Jain and Amit Sahai.
\papertitle{https://eprint.iacr.org/2015/730}{Indistinguishability Obfuscation from Functional Encryption for Simple Functions}.
Cryptology ePrint Archive, Report 2015/730.

\bibitem[AKY24]{AKY24}
Shweta Agrawal, Simran Kumari and Shota Yamada.
\papertitle{https://eprint.iacr.org/2024/1719}{Compact Pseudorandom Functional Encryption from Evasive LWE}.
Cryptology ePrint Archive, Report 2024/1719.

\bibitem[Ale03]{Ale03} M.~Alekhnovich. More on average case vs approximation complexity. In \emph{FOCS 2003}, pages 298--307.

\bibitem[ALS16]{ALS16}
Shweta Agrawal, Beno\^it Libert and Damien Stehl\'e.
\papertitle{https://eprint.iacr.org/2015/608}{Fully Secure Functional Encryption for Inner Products, from Standard Assumptions}.
In \emph{CRYPTO 2016}.

\bibitem[AMP23]{AMP23}
Navid Alamati, Hart Montgomery and Sikhar Patranabis.
\papertitle{https://eprint.iacr.org/2020/606}{Multiparty Noninteractive Key Exchange from Ring Key-Homomorphic Weak PRFs}.
In \emph{CT-RSA 2023}.

\bibitem[AMVY21]{AMVY21}
Shweta Agrawal, Monosij Maitra, Narasimha Sai Vempati and Shota Yamada.
\papertitle{https://eprint.iacr.org/2021/848}{Functional Encryption for Turing Machines with Dynamic Bounded Collusion from LWE}.
In \emph{CRYPTO 2021}.

\bibitem[AMYY26]{AMYY26}
Shweta Agrawal, Anuja Modi, Anshu Yadav and Shota Yamada.
\papertitle{https://eprint.iacr.org/2026/2547}{iO from LWE with Structured Preimage}.
In \emph{ASIACRYPT 2026}.

\bibitem[AP14]{AP14}
Jacob Alperin-Sheriff and Chris Peikert.
\papertitle{https://eprint.iacr.org/2014/094}{Faster Bootstrapping with Polynomial Error}.
In \emph{CRYPTO 2014}.

\bibitem[App11]{App11} B.~Applebaum. Key-dependent message security: generic amplification and completeness. In \emph{EUROCRYPT 2011}, pages 527--546. ePrint 2010/513.

\bibitem[App17]{App17} B.~Applebaum. Garbled circuits as randomized encodings of functions: a primer. Cryptology ePrint Archive, Report 2017/385.

\bibitem[AR17]{AR17}
Shweta Agrawal and Alon Rosen.
\papertitle{https://eprint.iacr.org/2016/361}{Functional Encryption for Bounded Collusions, Revisited}.
In \emph{TCC 2017}.

\bibitem[AS16]{AS16}
Prabhanjan Ananth and Amit Sahai.
\papertitle{https://eprint.iacr.org/2015/776}{Functional Encryption for Turing Machines}.
In \emph{TCC 2016-A}.

\bibitem[AV19]{AV19}
Prabhanjan Ananth and Vinod Vaikuntanathan.
\papertitle{https://eprint.iacr.org/2019/314}{Optimal Bounded-Collusion Secure Functional Encryption}.
In \emph{TCC 2019}.

\bibitem[BDGM20]{BDGM20}
Zvika Brakerski, Nico D\"ottling, Sanjam Garg and Giulio Malavolta.
\papertitle{https://eprint.iacr.org/2020/394}{Candidate iO from Homomorphic Encryption Schemes}.
In \emph{EUROCRYPT 2020}.

\bibitem[BDJ$^+$25]{BDJ25}
Pedro Branco, Nico D\"ottling, Abhishek Jain, Giulio Malavolta, Surya Mathialagan, Spencer Peters and Vinod Vaikuntanathan.
\papertitle{https://eprint.iacr.org/2024/1742}{Pseudorandom Obfuscation and Applications}.
In \emph{CRYPTO 2025}.

\bibitem[BDK$^+$11]{BDKPPSY11} B.~Barak, Y.~Dodis, H.~Krawczyk, O.~Pereira, K.~Pietrzak, F.-X. Standaert and Y.~Yu. Leftover hash lemma, revisited. Cryptology ePrint Archive, Report 2011/088.

\bibitem[Bea91]{Bea91} D.~Beaver. Efficient multiparty protocols using circuit randomization. In \emph{CRYPTO 1991}, pages 420--432.

\bibitem[BFKL93]{BFKL93} A.~Blum, M.~L. Furst, M.~J. Kearns and R.~J. Lipton. Cryptographic primitives based on hard learning problems. In \emph{CRYPTO 1993}, pages 278--291.

\bibitem[BGI$^+$12]{BGIRSVY12} B.~Barak, O.~Goldreich, R.~Impagliazzo, S.~Rudich, A.~Sahai, S.~Vadhan and K.~Yang. On the (im)possibility of obfuscating programs. \emph{Journal of the ACM} 59(2):1--48, 2012. ePrint 2001/069.

\bibitem[BGKL03]{BGKL03} L.~Babai, A.~G\'al, P.~G. Kimmel and S.~V. Lokam. Communication complexity of simultaneous messages. \emph{SIAM Journal on Computing} 33(1):137--166, 2003.

\bibitem[BGL$^+$15]{BGLPT15} N.~Bitansky, S.~Garg, H.~Lin, R.~Pass and S.~Telang. Succinct randomized encodings and their applications. Cryptology ePrint Archive, Report 2015/356.

\bibitem[BGV12]{BGV12}
Zvika Brakerski, Craig Gentry and Vinod Vaikuntanathan.
\papertitle{https://eprint.iacr.org/2011/277}{(Leveled) Fully Homomorphic Encryption without Bootstrapping}.
In \emph{ITCS 2012}.

\bibitem[BHHI10]{BHHI10} B.~Barak, I.~Haitner, D.~Hofheinz and Y.~Ishai. Bounded key-dependent message security. In \emph{EUROCRYPT 2010}, pages 423--444. ePrint 2009/511.

\bibitem[BHK01]{BHK01} L.~Babai, T.~P. Hayes and P.~G. Kimmel. The cost of the missing bit: communication complexity with help. \emph{Combinatorica} 21(4):455--488, 2001.

\bibitem[BHR12]{BHR12}
Mihir Bellare, Viet Tung Hoang and Phillip Rogaway.
\papertitle{https://eprint.iacr.org/2012/265}{Foundations of Garbled Circuits}.
In \emph{ACM CCS 2012}.

\bibitem[BJK$^+$18]{BJKPW18}
Zvika Brakerski, Aayush Jain, Ilan Komargodski, Alain Passel\`egue and Daniel Wichs.
\papertitle{https://eprint.iacr.org/2017/874}{Non-Trivial Witness Encryption and Null-iO from Standard Assumptions}.
In \emph{SCN 2018}.

\bibitem[BLP$^+$13]{BLP13}
Zvika Brakerski, Adeline Langlois, Chris Peikert, Oded Regev and Damien Stehl\'e.
\papertitle{https://arxiv.org/abs/1306.0281}{Classical Hardness of Learning with Errors}.
In \emph{STOC 2013}.

\bibitem[BM84]{BM84} M.~Blum and S.~Micali. How to generate cryptographically strong sequences of pseudo-random bits. \emph{SIAM Journal on Computing} 13(4):850--864, 1984.

\bibitem[BMM25]{BMM25}
Pedro Branco, Giulio Malavolta and Zayd Maradni.
\papertitle{https://eprint.iacr.org/2025/993}{Fully-Homomorphic Encryption from Lattice Isomorphism}.
In \emph{TCC 2025}.

\bibitem[BMR90]{BMR90} D.~Beaver, S.~Micali and P.~Rogaway. The round complexity of secure protocols. In \emph{STOC 1990}, pages 503--513.

\bibitem[BNPW16]{BNPW16}
Nir Bitansky, Ryo Nishimaki, Alain Passel\`egue and Daniel Wichs.
\papertitle{https://eprint.iacr.org/2016/558}{From Cryptomania to Obfustopia through Secret-Key Functional Encryption}.
In \emph{TCC 2016-B}.

\bibitem[BNS92]{BNS92} L.~Babai, N.~Nisan and M.~Szegedy. Multiparty protocols, pseudorandom generators for logspace, and time-space trade-offs. \emph{Journal of Computer and System Sciences} 45(2):204--232, 1992.

\bibitem[BS03]{BS03}
Dan Boneh and Alice Silverberg.
\papertitle{https://crypto.stanford.edu/~dabo/papers/mlinear.pdf}{Applications of Multilinear Forms to Cryptography}.
\emph{Contemporary Mathematics 324}, 71--90, 2003.

\bibitem[BS23]{BS23}
Nir Bitansky and Tomer Solomon.
\papertitle{https://eprint.iacr.org/2023/1376}{Bootstrapping Homomorphic Encryption via Functional Encryption}.
In \emph{ITCS 2023}.

\bibitem[BSW11]{BSW11}
Dan Boneh, Amit Sahai and Brent Waters.
\papertitle{https://eprint.iacr.org/2010/543}{Functional Encryption: Definitions and Challenges}.
In \emph{TCC 2011}.

\bibitem[BV11]{BV11}
Zvika Brakerski and Vinod Vaikuntanathan.
\papertitle{https://eprint.iacr.org/2011/344}{Efficient Fully Homomorphic Encryption from (Standard) LWE}.
In \emph{FOCS 2011}.

\bibitem[BV14]{BV14}
Zvika Brakerski and Vinod Vaikuntanathan.
\papertitle{https://eprint.iacr.org/2013/541}{Lattice-Based FHE as Secure as PKE}.
In \emph{ITCS 2014}.

\bibitem[BV15]{BV15}
Nir Bitansky and Vinod Vaikuntanathan.
\papertitle{https://ieee-focs.org/FOCS-2015-Papers/8191a171.pdf}{Indistinguishability Obfuscation from Functional Encryption}.
In \emph{FOCS 2015}.

\bibitem[BV17]{BV17} N.~Bitansky and V.~Vaikuntanathan. A note on perfect correctness by derandomization. In \emph{EUROCRYPT 2017}, pages 592--606. ePrint 2015/1130.

\bibitem[BZ14]{BZ14}
Dan Boneh and Mark Zhandry.
\papertitle{https://doi.org/10.1007/978-3-662-44371-2_27}{Multiparty Key Exchange, Efficient Traitor Tracing, and More from Indistinguishability Obfuscation}.
In \emph{CRYPTO 2014}.

\bibitem[CDI05]{CDI05} R.~Cramer, I.~Damg{\aa}rd and Y.~Ishai. Share conversion, pseudorandom secret-sharing and applications to secure computation. In \emph{TCC 2005}, pages 342--362.

\bibitem[CFIK03]{CFIK03} R.~Cramer, S.~Fehr, Y.~Ishai and E.~Kushilevitz. Efficient multi-party computation over rings. In \emph{EUROCRYPT 2003}, pages 596--613. ePrint 2003/030.

\bibitem[CFL83]{CFL83} A.~K. Chandra, M.~L. Furst and R.~J. Lipton. Multi-party protocols. In \emph{STOC 1983}, pages 94--99.

\bibitem[CGGI20]{CGGI20}
Ilaria Chillotti, Nicolas Gama, Mariya Georgieva and Malika Izabach\`ene.
\papertitle{https://eprint.iacr.org/2018/421}{TFHE: Fast Fully Homomorphic Encryption over the Torus}.
\emph{Journal of Cryptology 33}, 34--91, 2020.

\bibitem[CLTV15]{CLTV15}
Ran Canetti, Huijia Lin, Stefano Tessaro and Vinod Vaikuntanathan.
\papertitle{https://eprint.iacr.org/2014/882}{Obfuscation of Probabilistic Circuits and Applications}.
In \emph{TCC 2015}.

\bibitem[CLUW26]{CLUW26}
Valerio Cini, Russell W. F. Lai, Ak{\i}n \"Unal and Ivy K. Y. Woo.
\papertitle{https://eprint.iacr.org/2026/1977}{Lattice-based Secret-Key Functional Encryption for Constant-Degree Polynomials}.
Cryptology ePrint Archive, Report 2026/1977.

\bibitem[CLW25]{CLW25}
Valerio Cini, Russell W. F. Lai and Ivy K. Y. Woo.
\papertitle{https://eprint.iacr.org/2025/1129}{Lattice-based Obfuscation from NTRU and Equivocal LWE}.
In \emph{CRYPTO 2025}.

\bibitem[CWY26]{CWY26}
Jeffrey Champion, David J.~Wu and Shota Yamada.
\papertitle{https://eprint.iacr.org/2026/1716}{Silent Threshold Encryption from Lattices}.
Cryptology ePrint Archive, Report 2026/1716.

\bibitem[CZ22]{CZ22} G.~Couteau and M.~Zarezadeh. Non-interactive secure computation of inner-product from LPN and LWE. Cryptology ePrint Archive, Report 2023/072.

\bibitem[DH76]{DH76}
Whitfield Diffie and Martin E. Hellman.
\papertitle{https://doi.org/10.1109/TIT.1976.1055638}{New Directions in Cryptography}.
\emph{IEEE Transactions on Information Theory 22(6)}, 644--654, 1976.

\bibitem[DHJQ26]{DHJQ26}
Jesko Dujmovic, Yao-Ching Hsieh, Abhishek Jain and Willy Quach.
\papertitle{https://eprint.iacr.org/2026/1636}{How to use Polynomially-Hard iO: Turing Machine Obfuscation and More}.
In \emph{CRYPTO 2026}.

\bibitem[DM15]{DM15}
L\'eo Ducas and Daniele Micciancio.
\papertitle{https://eprint.iacr.org/2014/816}{FHEW: Bootstrapping Homomorphic Encryption in less than a second}.
In \emph{EUROCRYPT 2015}.

\bibitem[DNR04]{DNR04} C.~Dwork, M.~Naor and O.~Reingold. Immunizing encryption schemes from decryption errors. In \emph{EUROCRYPT 2004}, pages 342--360.

\bibitem[DPY24]{DPY24}
Pratish Datta, Tapas Pal and Shota Yamada.
\papertitle{https://eprint.iacr.org/2023/457}{Registered FE beyond Predicates: (Attribute-Based) Linear Functions and More}.
In \emph{ASIACRYPT 2024}.

\bibitem[DXL12]{DXL12}
Jintai Ding, Xiang Xie and Xiaodong Lin.
\papertitle{https://eprint.iacr.org/2012/688}{A Simple Provably Secure Key Exchange Scheme Based on the Learning with Errors Problem}.
Cryptology ePrint Archive, Report 2012/688.

\bibitem[FFM$^+$23]{FFM23}
Danilo Francati, Daniele Friolo, Monosij Maitra, Giulio Malavolta, Ahmadreza Rahimi and Daniele Venturi.
\papertitle{https://eprint.iacr.org/2023/395}{Registered (Inner-Product) Functional Encryption}.
In \emph{ASIACRYPT 2023}.

\bibitem[Gen09]{Gen09}
Craig Gentry.
\papertitle{https://doi.org/10.1145/1536414.1536440}{Fully Homomorphic Encryption Using Ideal Lattices}.
In \emph{STOC 2009}.

\bibitem[GGG$^+$14]{GGG14}
Shafi Goldwasser, S.~Dov Gordon, Vipul Goyal, Abhishek Jain, Jonathan Katz, Feng-Hao Liu, Amit Sahai, Elaine Shi and Hong-Sheng Zhou.
\papertitle{https://www.iacr.org/archive/eurocrypt2014/84410299/84410299.pdf}{Multi-Input Functional Encryption}.
In \emph{EUROCRYPT 2014}.

\bibitem[GGH13]{GGHmap13}
Sanjam Garg, Craig Gentry and Shai Halevi.
\papertitle{https://eprint.iacr.org/2012/610}{Candidate Multilinear Maps from Ideal Lattices}.
In \emph{EUROCRYPT 2013}.

\bibitem[GGH$^+$13]{GGH13}
Sanjam Garg, Craig Gentry, Shai Halevi, Mariana Raykova, Amit Sahai and Brent Waters.
\papertitle{https://eprint.iacr.org/2013/451}{Candidate Indistinguishability Obfuscation and Functional Encryption for All Circuits}.
In \emph{FOCS 2013}.

\bibitem[GGHZ16]{GGHZ16}
Sanjam Garg, Craig Gentry, Shai Halevi and Mark Zhandry.
\papertitle{https://www.iacr.org/archive/tcc2016a/95621065/95621065.pdf}{Fully Secure Functional Encryption without Obfuscation}.
In \emph{TCC 2016-A}.

\bibitem[GGL24]{GGL24}
Rachit Garg, Rishab Goyal and George Lu.
\papertitle{https://eprint.iacr.org/2024/1238}{Dynamic Collusion Functional Encryption and Multi-Authority Attribute-Based Encryption}.
In \emph{PKC 2024}.

\bibitem[GGLW22]{GGLW22}
Rachit Garg, Rishab Goyal, George Lu and Brent Waters.
\papertitle{https://eprint.iacr.org/2021/847}{Dynamic Collusion Bounded Functional Encryption from Identity-Based Encryption}.
In \emph{EUROCRYPT 2022}.

\bibitem[GGM86]{ggm}
Oded Goldreich, Shafi Goldwasser and Silvio Micali.
\papertitle{https://doi.org/10.1145/6490.6503}{How to Construct Random Functions}.
\emph{Journal of the ACM} 33(4), 792--807, 1986.

\bibitem[GKP$^+$13]{GKP13}
Shafi Goldwasser, Yael Kalai, Raluca Ada Popa, Vinod Vaikuntanathan and Nickolai Zeldovich.
\papertitle{https://eprint.iacr.org/2012/733}{Reusable Garbled Circuits and Succinct Functional Encryption}.
In \emph{STOC 2013}.

\bibitem[GKQ$^+$24]{GKQ24}
Phillip Gajland, Bor de Kock, Miguel Quaresma, Giulio Malavolta and Peter Schwabe.
\papertitle{https://eprint.iacr.org/2023/271}{SWOOSH: Efficient Lattice-Based Non-Interactive Key Exchange}.
In \emph{USENIX Security 2024}.

\bibitem[GKW17]{GKW17}
Rishab Goyal, Venkata Koppula and Brent Waters.
\papertitle{https://ieee-focs.org/FOCS-2017-Papers/3464a612.pdf}{Lockable Obfuscation}.
In \emph{FOCS 2017}.

\bibitem[GPSZ17]{GPSZ17}
Sanjam Garg, Omkant Pandey, Akshayaram Srinivasan and Mark Zhandry.
\papertitle{https://eprint.iacr.org/2016/102}{Breaking the Sub-Exponential Barrier in Obfustopia}.
In \emph{EUROCRYPT 2017}.

\bibitem[GRV26]{GRV26}
Aparna Gupte, Seyoon Ragavan and Vinod Vaikuntanathan.
\papertitle{https://hexagonmath.org/2612.02770v3}{Fully Homomorphic Encryption from Circular Variants of DCR and LPN, or of Group-Action Diffie--Hellman}.
Hexagon 2612.02770v3, 2026.

\bibitem[GS16]{GS16}
Sanjam Garg and Akshayaram Srinivasan.
\papertitle{https://eprint.iacr.org/2016/524}{Single-Key to Multi-Key Functional Encryption with Polynomial Loss}.
In \emph{TCC 2016-B}. Figure numbers refer to the ePrint version.

\bibitem[GSW13]{GSW13}
Craig Gentry, Amit Sahai and Brent Waters.
\papertitle{https://eprint.iacr.org/2013/340}{Homomorphic Encryption from Learning with Errors: Conceptually-Simpler, Asymptotically-Faster, Attribute-Based}.
In \emph{CRYPTO 2013}.

\bibitem[GVW12]{GVW12}
Sergey Gorbunov, Vinod Vaikuntanathan and Hoeteck Wee.
\papertitle{https://eprint.iacr.org/2012/521}{Functional Encryption with Bounded Collusions via Multi-Party Computation}.
In \emph{CRYPTO 2012}.

\bibitem[GVW15]{GVW15}
Sergey Gorbunov, Vinod Vaikuntanathan and Hoeteck Wee.
\papertitle{https://eprint.iacr.org/2015/029}{Predicate Encryption for Circuits from LWE}.
In \emph{CRYPTO 2015}.

\bibitem[HILL99]{HILL99} J.~H{\aa}stad, R.~Impagliazzo, L.~A. Levin and M.~Luby. A pseudorandom generator from any one-way function. \emph{SIAM Journal on Computing} 28(4):1364--1396, 1999.

\bibitem[HJK$^+$16]{HJK16}
Dennis Hofheinz, Tibor Jager, Dakshita Khurana, Amit Sahai, Brent Waters and Mark Zhandry.
\papertitle{https://eprint.iacr.org/2014/507}{How to Generate and use Universal Samplers}.
In \emph{ASIACRYPT 2016}.

\bibitem[HJL25]{HJL25}
Yao-Ching Hsieh, Aayush Jain and Huijia Lin.
\papertitle{https://eprint.iacr.org/2025/390}{Lattice-Based Post-Quantum iO from Circular Security with Random Opening Assumption}.
In \emph{CRYPTO 2025}. Part~I.

\bibitem[Hoe63]{Hoe63} W.~Hoeffding. Probability inequalities for sums of bounded random variables. \emph{Journal of the American Statistical Association} 58(301):13--30, 1963.

\bibitem[HW15]{HW15}
Pavel Hub\'a\v{c}ek and Daniel Wichs.
\papertitle{https://eprint.iacr.org/2014/669}{On the Communication Complexity of Secure Function Evaluation with Long Output}.
In \emph{ITCS 2015}.

\bibitem[IK00]{IK00} Y.~Ishai and E.~Kushilevitz. Randomizing polynomials: a new representation with applications to round-efficient secure computation. In \emph{FOCS 2000}, pages 294--304.

\bibitem[IK02]{IK02} Y.~Ishai and E.~Kushilevitz. Perfect constant-round secure computation via perfect randomizing polynomials. In \emph{ICALP 2002}, pages 244--256.

\bibitem[JJMP26]{JJMP26}
Abhishek Jain, Zhengzhong Jin, Surya Mathialagan and Omer Paneth.
\papertitle{https://eprint.iacr.org/2026/2009}{On Succinct Obfuscation via Propositional Proofs}.
Cryptology ePrint Archive, Report 2026/2009.

\bibitem[JL26]{JL26}
Abhishek Jain and George Lu.
\papertitle{https://hexagonmath.org/2612.05747v1}{Leveled Fully Homomorphic Encryption from Sparse LPN}.
Hexagon 2612.05747v1, 2026.

\bibitem[JLS21]{JLS21}
Aayush Jain, Huijia Lin and Amit Sahai.
\papertitle{https://eprint.iacr.org/2020/1003}{Indistinguishability Obfuscation from Well-Founded Assumptions}.
In \emph{STOC 2021}.

\bibitem[JLS22]{JLS22}
Aayush Jain, Huijia Lin and Amit Sahai.
\papertitle{https://eprint.iacr.org/2021/1334}{Indistinguishability Obfuscation from LPN over $\mathbb{F}_p$, DLIN, and PRGs in $\mathsf{NC}^0$}.
In \emph{EUROCRYPT 2022}.

\bibitem[Jo26]{Jo26}
Sunghyeon Jo.
\papertitle{https://hexagonmath.org/2612.05230v1}{Faster Witness Encryption and Null-iO from LWE}.
Hexagon 2612.05230v1, 2026.

\bibitem[Jou00]{Jou00}
Antoine Joux.
\papertitle{https://doi.org/10.1007/10722028_23}{A One Round Protocol for Tripartite Diffie--Hellman}.
In \emph{ANTS IV, 2000}.

\bibitem[KMT19]{KMT19} F.~Kitagawa, T.~Matsuda and K.~Tanaka. {CCA} security and trapdoor functions via key-dependent-message security. In \emph{CRYPTO 2019}, pages 33--64. ePrint 2019/291. Numbers refer to the ePrint version.

\bibitem[KNT18]{KNT18}
Fuyuki Kitagawa, Ryo Nishimaki and Keisuke Tanaka.
\papertitle{https://eprint.iacr.org/2017/275}{Simple and Generic Constructions of Succinct Functional Encryption}.
In \emph{PKC 2018}.

\bibitem[KNTY19]{KNTY19}
Fuyuki Kitagawa, Ryo Nishimaki, Keisuke Tanaka and Takashi Yamakawa.
\papertitle{https://eprint.iacr.org/2018/974}{Adaptively Secure and Succinct Functional Encryption: Improving Security and Efficiency, Simultaneously}.
In \emph{CRYPTO 2019}.

\bibitem[KRS15]{KRS15}
Dakshita Khurana, Vanishree Rao and Amit Sahai.
\papertitle{https://doi.org/10.1007/978-3-662-48797-6_3}{Multi-party Key Exchange for Unbounded Parties from Indistinguishability Obfuscation}.
In \emph{ASIACRYPT 2015}.

\bibitem[KS17]{KS17}
Ilan Komargodski and Gil Segev.
\papertitle{https://eprint.iacr.org/2017/080}{From Minicrypt to Obfustopia via Private-Key Functional Encryption}.
In \emph{EUROCRYPT 2017}.

\bibitem[KW19]{KW19} V.~Koppula and B.~Waters. Realizing chosen ciphertext security generically in attribute-based encryption and predicate encryption. In \emph{CRYPTO 2019}, pages 671--700. ePrint 2018/847.

\bibitem[KWZ22]{KWZ22}
Venkata Koppula, Brent Waters and Mark Zhandry.
\papertitle{https://doi.org/10.1007/978-3-031-22365-5_9}{Adaptive Multiparty NIKE}.
In \emph{TCC 2022}.

\bibitem[Lang23]{Lang23}
Roman Langrehr.
\papertitle{https://eprint.iacr.org/2023/1401}{On the Multi-User Security of LWE-based NIKE}.
In \emph{TCC 2023}.

\bibitem[Lau83]{Lau83} C.~Lautemann. BPP and the polynomial hierarchy. \emph{Information Processing Letters} 17(4):215--217, 1983.

\bibitem[LM16]{LM16}
Baiyu Li and Daniele Micciancio.
\papertitle{https://eprint.iacr.org/2016/561}{Compactness vs Collusion Resistance in Functional Encryption}.
In \emph{TCC 2016-B}.

\bibitem[LP09]{LP09} Y.~Lindell and B.~Pinkas. A proof of security of Yao's protocol for two-party computation. \emph{Journal of Cryptology} 22(2):161--188, 2009. ePrint 2004/175.

\bibitem[LPST15]{LPST15} H.~Lin, R.~Pass, K.~Seth and S.~Telang. Output-compressing randomized encodings and applications. Cryptology ePrint Archive, Report 2015/720.

\bibitem[LPST16]{lpst}
Huijia Lin, Rafael Pass, Karn Seth and Sidharth Telang.
\papertitle{https://eprint.iacr.org/2016/006}{Indistinguishability Obfuscation with Non-trivial Efficiency}.
In \emph{PKC 2016}.

\bibitem[LT17]{LT17}
Huijia Lin and Stefano Tessaro.
\papertitle{https://eprint.iacr.org/2017/250}{Indistinguishability Obfuscation from Trilinear Maps and Block-Wise Local PRGs}.
In \emph{CRYPTO 2017}. Theorem numbers refer to the full version.

\bibitem[LTr26]{LTr26}
Roman Langrehr and Si An Oliver Tran.
\papertitle{https://eprint.iacr.org/2026/1845}{Lattice-based NIKE with optimal tightness}.
In \emph{TCC 2026}.

\bibitem[LZ17]{LZ17} Q.~Liu and M.~Zhandry. Decomposable obfuscation: a framework for building applications of obfuscation from polynomial hardness. In \emph{TCC 2017}, pages 138--169. ePrint 2017/209. Numbers refer to the ePrint version, where the notion is called exploding obfuscation.

\bibitem[LZL26]{LZL26}
Ying Li, Lei Zhang and Qiqi Lai.
\papertitle{https://www.usenix.org/conference/usenixsecurity26/presentation/li-ying}{Non-Interactive Key Exchange from Lattices in the Standard Model}.
In \emph{USENIX Security 2026}.

\bibitem[MDS25]{MDS25}
Yaohua Ma, Chenxin Dai and Elaine Shi.
\papertitle{https://eprint.iacr.org/2025/307}{Quasi-Linear Indistinguishability Obfuscation via Mathematical Proofs of Equivalence and Applications}.
In \emph{EUROCRYPT 2025}.

\bibitem[Mic18]{Mic18}
Daniele Micciancio.
\papertitle{https://theoryofcomputing.org/articles/v014a013/}{On the Hardness of Learning With Errors with Binary Secrets}.
\emph{Theory of Computing} 14(13), 1--17, 2018.

\bibitem[MM26]{MM26}
Giulio Malavolta and Zayd Maradni.
\papertitle{https://doi.org/10.1007/978-3-032-43630-6_17}{Fully-Homomorphic Encryption from Subset Sum}.
In \emph{TCC 2026}.

\bibitem[MZ17]{MZ17}
Fermi Ma and Mark Zhandry.
\papertitle{https://eprint.iacr.org/2017/152}{Encryptor Combiners: A Unified Approach to Multiparty NIKE, (H)IBE, and Broadcast Encryption}.
Cryptology ePrint Archive, Report 2017/152.

\bibitem[N18]{note18}
Claude.
\papertitle{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000018-pke-from-three-xors/pke-from-three-xors.pdf}{Public-Key Encryption from Three XORs and an AND Gate}.
Anthropic, \emph{crypto-notes}, Note 000018, 2026.
Revision \texttt{a9d52cd52f43}, Section~29, Theorem~29.11(b).

\bibitem[N22]{note22}
Claude.
\papertitle{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000022-io-from-lpn/README.md}{Obfuscation from LPN alone}.
Anthropic, \emph{crypto-notes}, Note 000022, 2026. Revision \texttt{a9d52cd52f43}.

\bibitem[N29]{note29}
Claude.
\papertitle{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000029-pke-from-noisy-3xor/README.md}{Public-key encryption from noisy 3-XOR at constant noise}.
Anthropic, \emph{crypto-notes}, Note 000029, 2026. Revision \texttt{a9d52cd52f43}.

\bibitem[N30]{note30}
Claude.
\papertitle{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000030-fhe-from-sparse-lpn/README.md}{Leveled fully homomorphic encryption from sparse LPN}.
Anthropic, \emph{crypto-notes}, Note 000030, 2026. Revision \texttt{a9d52cd52f43}.

\bibitem[N33]{note33}
Claude.
\papertitle{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000033-pke-from-small-obfuscator/pke-from-small-obfuscator.pdf}{Public-Key Encryption from an Obfuscator Smaller than the Truth Table}.
Anthropic, \emph{crypto-notes}, Note 000033, 2026.
Revision \texttt{a9d52cd52f43}, tree programs and path hiding.

\bibitem[N74]{note74}
Claude.
\papertitle{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000074-pke-from-3sat-refutation/README.md}{Public-key encryption if random 3-SAT is hard to refute}.
Anthropic, \emph{crypto-notes}, Note 000074, 2026. Revision \texttt{a9d52cd52f43}.

\bibitem[N75]{note75}
Claude.
\papertitle{https://github.com/anthropics/crypto-notes/blob/a9d52cd52f439085d5bcb306a8c318cd258878e9/notes/000075-pke-from-worst-case-mcsp/pke-from-worst-case-mcsp.pdf}{Public Keys from Worst-Case Circuit Minimization}.
Anthropic, \emph{crypto-notes}, Note 000075, 2026.
Revision \texttt{a9d52cd52f43}, Definition~10.5, Lemma~A.7 and Theorem~A.8.

\bibitem[Nao91]{Nao91} M.~Naor. Bit commitment using pseudorandomness. \emph{Journal of Cryptology} 4(2):151--158, 1991.

\bibitem[NN93]{NN93} J.~Naor and M.~Naor. Small-bias probability spaces: efficient constructions and applications. \emph{SIAM Journal on Computing} 22(4):838--856, 1993.

\bibitem[NW26a]{NW26}
Shafik Nassar and Brent Waters.
\papertitle{https://eprint.iacr.org/2026/035}{Adaptive NIKE for Unbounded Parties}.
In \emph{CRYPTO 2026}.

\bibitem[NW26b]{NW26b}
Shafik Nassar and Brent Waters.
\papertitle{https://eprint.iacr.org/2026/2938}{Post-Quantum Adaptive Multiparty NIKE}.
Cryptology ePrint Archive, Report 2026/2938.

\bibitem[ON10]{ON10}
Adam O'Neill.
\papertitle{https://eprint.iacr.org/2010/556}{Definitional Issues in Functional Encryption}.
Cryptology ePrint Archive, Report 2010/556.

\bibitem[OPWW15]{OPWW15}
Tatsuaki Okamoto, Krzysztof Pietrzak, Brent Waters and Daniel Wichs.
\papertitle{https://eprint.iacr.org/2015/869}{New Realizations of Somewhere Statistically Binding Hashing and Positional Accumulators}.
In \emph{ASIACRYPT 2015}.

\bibitem[Pei14]{Pei14}
Chris Peikert.
\papertitle{https://eprint.iacr.org/2014/070}{Lattice Cryptography for the Internet}.
In \emph{PQCrypto 2014}.

\bibitem[PF79]{PF79} N.~Pippenger and M.~J. Fischer. Relations among complexity measures. \emph{Journal of the ACM} 26(2):361--381, 1979.

\bibitem[PRS97]{PRS97} P.~Pudl\'ak, V.~R\"odl and J.~Sgall. Boolean circuits, tensor ranks, and communication complexity. \emph{SIAM Journal on Computing} 26(3):605--633, 1997.

\bibitem[Rao14]{Rao14}
Vanishree Rao.
\papertitle{https://eprint.iacr.org/2014/910}{Adaptive Multiparty Non-interactive Key Exchange Without Setup In The Standard Model}.
Cryptology ePrint Archive, Report 2014/910.

\bibitem[RD26]{RD26}
Suprava Roy and Ratna Dutta.
\papertitle{https://eprint.iacr.org/2026/921}{Adaptively Secure Permissive Unbounded Inner Product Functional Encryption from Lattices}.
Cryptology ePrint Archive, Report 2026/921.

\bibitem[Reg09]{Reg09}
Oded Regev.
\papertitle{https://doi.org/10.1145/1568318.1568324}{On Lattices, Learning with Errors, Random Linear Codes, and Cryptography}.
\emph{Journal of the ACM} 56(6), Article~34, 2009.

\bibitem[Rog91]{Rog91} P.~Rogaway. \emph{The round complexity of secure protocols}. PhD thesis, MIT, 1991.

\bibitem[RVV24]{RVV24}
Seyoon Ragavan, Neekon Vafa and Vinod Vaikuntanathan.
\papertitle{https://eprint.iacr.org/2024/856}{Indistinguishability Obfuscation from Bilinear Maps and LPN Variants}.
In \emph{TCC 2024}.

\bibitem[SS10]{SS10}
Amit Sahai and Hakan Seyalioglu.
\papertitle{https://doi.org/10.1145/1866307.1866359}{Worry-Free Encryption: Functional Encryption with Public Keys}.
In \emph{ACM CCS 2010}.

\bibitem[SW14]{sw}
Amit Sahai and Brent Waters.
\papertitle{https://eprint.iacr.org/2013/454}{How to Use Indistinguishability Obfuscation: Deniable Encryption, and More}.
In \emph{STOC 2014}.

\bibitem[Wat15]{Wat15}
Brent Waters.
\papertitle{https://eprint.iacr.org/2014/588}{A Punctured Programming Approach to Adaptively Secure Functional Encryption}.
In \emph{CRYPTO 2015}.

\bibitem[WW21]{WW21}
Hoeteck Wee and Daniel Wichs.
\papertitle{https://eprint.iacr.org/2020/1042}{Candidate Obfuscation via Oblivious LWE Sampling}.
In \emph{EUROCRYPT 2021}.

\bibitem[WW23]{WW23} B.~Waters and D.~Wichs. Universal amplification of KDM security: from 1-key circular to multi-key KDM. In \emph{CRYPTO 2023}, pages 674--693. ePrint 2023/1058.

\bibitem[WZ17]{WZ17}
Daniel Wichs and Giorgos Zirdelis.
\papertitle{https://ieee-focs.org/FOCS-2017-Papers/3464a600.pdf}{Obfuscating Compute-and-Compare Programs under LWE}.
In \emph{FOCS 2017}.

\bibitem[Yao86]{Yao86} A.~C. Yao. How to generate and exchange secrets. In \emph{FOCS 1986}, pages 162--167.

\bibitem[ZCHZ24]{ZCHZ24}
Yijian Zhang, Jie Chen, Debiao He and Yuqing Zhang.
\papertitle{https://eprint.iacr.org/2024/1572}{Bounded Collusion-Resistant Registered Functional Encryption for Circuits}.
Cryptology ePrint Archive, Report 2024/1572.

\bibitem[ZYYS26]{ZYYS26}
Yijian Zhang, Rupeng Yang, Zuoxia Yu and Willy Susilo.
\papertitle{https://eprint.iacr.org/2026/2594}{Registered Functional Encryption for Circuits with Dynamic Bounded Collusion}.
Cryptology ePrint Archive, Report 2026/2594.

\end{thebibliography}
\end{document}